\documentclass[11pt,oneside,openany]{amsbook}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathrsfs}
\usepackage[bookmarksnumbered=true,hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Regularity and Singularities of Ricci Limit Spaces},pdfsubject={Differential geometry and metric geometry},pdfauthor={}}
\oddsidemargin=\dimexpr(\paperwidth-\textwidth)/2-1in-\hoffset\relax
\evensidemargin=\oddsidemargin
\topmargin=\dimexpr(\paperheight-\textheight)/2-1in-\voffset-\headheight-\headsep\relax
\newtheorem{maintheorem}{Theorem}[chapter]

\newtheorem{prop}{Proposition}[chapter]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}

\numberwithin{equation}{chapter}
\newcommand{\HH}{\mathcal H}
\newcommand{\Id}{\mathrm{Id}}

\newcommand{\ang}{\mathrm{ang}}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Int}{Int}

\newcommand{\mm}{\mathfrak m}
\newcommand{\RCD}{\mathrm{RCD}}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\supp}{supp}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\reg}{\mathcal R}
\newcommand{\sing}{\mathcal S}
\newcommand{\myd}{\mathrm{d}}
\newcommand{\cb}{\overline B}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\avint}{\mathop{\mathpalette\avgaux\relax}\nolimits}
\newcommand{\avgaux}[2]{\vcenter{\hbox{\ooalign{\hfil$#1\int$\hfil\cr
  \hfil\kern.07em$#1-$\hfil\cr}}}}
\newcommand{\pmGH}{\xrightarrow{\mathrm{pmGH}}}
\newcommand{\dgh}{d_{\mathrm{GH}}}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\hess}{Hess}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Gr}{Gram}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\avg}{avg}
\newcommand{\dimess}{\dim_{\mathrm{ess}}}
\newcommand{\rankE}{\operatorname{rank}_{\mathrm E}}
\newcommand{\minrank}{\rankE^{\min}}
\newcommand{\maxrank}{\rankE^{\max}}
\newcommand{\Ricshift}{\Ric^{(\lambda)}}
\newcommand{\Scalshift}{\Scal^{(\lambda)}}
\newcommand{\scaledRic}{\Ric_{g'}^{(\lambda r^2)}}
\newcommand{\angdef}{\delta_{\mathrm{ang}}}
\newcommand{\angtotal}{\Delta_{\mathrm{ang}}}
\newcommand{\sphcost}{\mathcal C^{\mathrm{sph}}}
\newcommand{\Stop}{\mathcal S_{\mathrm{top}}(X)}
\newcommand{\regflow}{\Phi^{\mathrm{reg}}}
\newcommand{\geoflow}{\Phi^{\mathrm{geo}}}
\newcommand{\Lt}{\mathscr L}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pGH}{\xrightarrow{\mathrm{pGH}}}
\DeclareMathOperator{\diam}{diam}
\newcommand{\Test}{\mathrm{Test}}
\newcommand{\dist}{\mathsf d}
\newcommand{\chapref}[1]{Chapter~\ref{ch:#1}}
\newcommand{\monographpart}[2]{\par\addvspace{11pt}\noindent
  \hyperref[ch:#1]{\textbf{#2}}\par\nobreak\smallskip}
\newcommand{\monographentry}[2]{\noindent
  \hyperref[ch:#1]{\makebox[1.8em][r]{\ref*{ch:#1}.}\enspace #2}%
  \nobreak\enspace\dotfill\makebox[1.9em][r]{\pageref{ch:#1}}\par}
\newcommand{\monographother}[2]{\noindent\hyperref[#1]{#2}\enspace
  \dotfill\makebox[1.9em][r]{\pageref{#1}}\par}
\makeatletter
\newcommand{\monographheading}[1]{\gdef\divisiontitle{#1}}
\let\divisiontitle\@empty
\renewcommand{\@makechapterhead}[1]{%
  \vspace*{6pt}%
  \begingroup
  \centering\normalfont
  \ifx\divisiontitle\@empty\else
    {\large\scshape\divisiontitle\par}\nobreak\vspace{16pt}%
    \global\let\divisiontitle\@empty
  \fi
  {\small\scshape Chapter \thechapter\par}\nobreak\vspace{9pt}%
  {\Large\bfseries #1\par}\nobreak\vspace{18pt}%
  \endgroup}
\makeatother
\newcommand{\notationanchor}[1]{\leavevmode\phantomsection\label{nt:#1}}
\newenvironment{chapterlist}[3]{%
  \clearpage\thispagestyle{plain}%
  \hypersetup{bookmarksdepth=1}%
  \pdfbookmark[1]{#2}{list-#1}%
  \hypersetup{bookmarksdepth=0}%
  \phantomsection\label{list:#1}%
  \begingroup
  \centering{\large\bfseries #2\par}
  \vspace{12pt}%
  \fontsize{9.5}{11.5}\selectfont
  \renewcommand{\arraystretch}{#3}%
  \begin{tabular}{@{}p{.061\linewidth}@{\hspace{.012\linewidth}}p{.209\linewidth}@{\hspace{.012\linewidth}}p{.635\linewidth}@{\hspace{.012\linewidth}}r@{}}
  \hline\noalign{\vskip 3pt}
  \textit{Ch.} & \textit{Symbol} & \textit{Meaning} & \textit{Page}\\
  \noalign{\vskip 2pt}\hline\noalign{\vskip 4pt}
}{%
  \noalign{\vskip 4pt}\hline
  \end{tabular}\par\endgroup
}
\newcommand{\notationrow}[4]{#1 & $#2$ & \raggedright #3 & \pageref{nt:#4}\\}
\newcommand{\notationpages}[6]{#1 & $#2$ &
  \raggedright\hangindent=-1.85em\hangafter=-1 #3 &
  \makebox[0pt][r]{\pageref{nt:#4}\ifnum\getpagerefnumber{nt:#4}=\getpagerefnumber{nt:#6}\relax\else#5\pageref{nt:#6}\fi}\\}
\newcommand{\chaptergap}{\noalign{\vskip 4pt}}
\begin{document}
\frontmatter
\thispagestyle{empty}
\pdfbookmark[0]{Regularity and Singularities of Ricci Limit Spaces}{title}
\null\vspace{52pt}
\begin{center}
{\LARGE\bfseries Regularity and Singularities\\of Ricci Limit Spaces\par}
\vspace{16pt}
\mbox{}\par
\end{center}

\vspace{33pt}
\begin{quote}
\noindent\textsc{Abstract.}
We collect and study open problems and conjectures on the structure of Ricci limit spaces. Our principal sources are Cheeger and Colding's paper on the almost rigidity of warped products, their trilogy on spaces with Ricci curvature bounded below, and Naber's survey. A central theme is the extent to which tangent cones determine local geometry and topology, both with and without volume collapse. We distinguish the original problems from related questions suggested by examples and remarks. We relate our proofs and counterexamples to earlier work and specify which parts of the original questions remain unresolved.
\end{quote}
\vfill
{\small
\par
\smallskip
\noindent\textit{Acknowledgment.}
OpenAI Codex assisted in developing and checking arguments and in preparing and revising the manuscript.\par}
\clearpage
\chapter*{Contents}\markboth{Contents}{Contents}
\begingroup
\small\setlength{\parskip}{1.05pt}
\monographother{notation}{List of notation}
\monographother{list:1}{\hspace*{1.8em}Notation by chapter}
\monographother{intro}{Introduction}
\monographother{guide}{\hspace*{1.8em}Questions by chapter}
\monographother{source-index}{\hspace*{1.8em}Questions by source}
\monographpart{tangent-topology}{Part I. Results, alternative proofs and examples}
\monographentry{tangent-topology}{Nonhomeomorphic tangent cones along a Cantor set}
\monographentry{nested-strata}{Nested singular strata and Euclidean splitting}
\monographentry{measure-codimension}{Measure codimension of the singular set}
\monographentry{regular-dimension}{Pointwise constancy of the regular dimension}
\monographentry{volume-variation}{Variation of small ball volumes along a geodesic}
\monographentry{volume-density}{Constancy of volume density along a minimizing geodesic}
\monographentry{smooth-metrics}{Almost isometric coordinates and smooth metrics}
\monographentry{manifold-region}{A manifold structure outside a set of codimension two}
\monographentry{sphere-stability}{Bi-Lipschitz stability of the round sphere}
\monographentry{terminal-point}{A linear distance blow-up at a conjugate cut point}
\monographentry{curvature-measures}{Singular continuous limits of scalar curvature measures}
\monographentry{curvature-integral}{The scalar curvature integral under noncollapse}
\monographentry{spherical-content}{Failure of spherical Hausdorff content convergence under Ricci collapse}
\monographentry{small-fibers}{Nonmanifold points and the topology of metric balls}
\monographentry{exterior-derivative}{Uniqueness of strong exterior derivatives on Ricci limits}
\monographentry{oscillation}{The segment inequality and base point Poincar\'e constants}
\monographentry{line-factors}{Splitting a prescribed line as a Euclidean factor}
\monographentry{angle-deficits}{Angle deficits and quantitative singular strata}
\monographentry{directional-comparison}{Measure contraction and the Bochner inequality}
\monographentry{alexandrov}{The Cayley plane and smooth approximation}
\monographpart{cone-links}{Part II. Partial results}
\monographentry{cone-links}{Smooth approximation of cone links}
\par\addvspace{12pt}
\noindent\hyperref[ch:published-results]{\textbf{22.\enspace Earlier results on Ricci limit spaces}}\enspace\dotfill\makebox[1.9em][r]{\pageref{ch:published-results}}\par
\medskip
\monographother{bib}{Bibliography}
\endgroup

\chapter*{List of notation}\label{notation}
\markboth{List of notation}{List of notation}
\noindent For notation specific to individual chapters, see pp.~\pageref{list:1}--\pageref{list:20}.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\newcommand{\notationgroup}[1]{\multicolumn{2}{@{}l@{}}{\normalsize\bfseries #1}\\[3pt]}
\noindent\begin{tabular}{@{}p{.22\linewidth}@{\hspace{.03\linewidth}}p{.75\linewidth}@{}}
\notationgroup{Metric spaces and convergence}
$(M_i^n,g_i,p_i)$ & Pointed Riemannian $n$-manifolds with a common Ricci lower bound \\
$(X,d,p)$ & Pointed limit space with distance $d$ and base point $p$ \\
$B_r(x),\,\cb_r(x)$ & Open and closed balls of radius $r$ centered at $x$ \\
$d_p,\,d_r$ & Distance function $d(p,\cdot)$ and rescaled metric $r^{-1}d$, respectively \\
$\dgh$ & Gromov--Hausdorff distance, with marked points when indicated \\
$\pGH$ & Pointed Gromov--Hausdorff convergence \\
$\pmGH$ & Pointed measured Gromov--Hausdorff convergence \\
$C(Y)$ & Metric cone with link $Y$ \\[9pt]
\notationgroup{Measures and volume ratios}
$\vol_g,\,\mm$ & Riemannian volume and the reference measure on a metric space \\
$\nu$ & Renormalized limit measure obtained from $\vol_{g_i}/\vol_{g_i}(B_1(p_i))$ \\
$\HH^j,\,\dim_{\HH}$ & Hausdorff measure of dimension $j$ and Hausdorff dimension \\
$\omega_j$ & Volume of the unit ball in $\R^j$, with $\HH^j$ normalized accordingly \\
$\Theta(x)$ & Volume density $\lim_{r\downarrow0}\HH^n(B_r(x))/(\omega_n r^n)$ on a noncollapsed limit \\
$Q_r(s,t)$ & Ratio $\nu(B_r(\gamma(s)))/\nu(B_r(\gamma(t)))$ along a minimizing geodesic $\gamma$ \\[9pt]
\notationgroup{Regular points and singular strata}
$\reg_j$ & Points at which every metric tangent is isometric to $\R^j$ \\
$\reg,\,\sing$ & Regular set $\bigcup_j\reg_j$ and singular set $X\setminus\reg$ \\
$\dimess X$ & Essential dimension of a nontrivial limit, the integer $k$ with $\nu(X\setminus\reg_k)=0$ \\
$\mathcal T_x$ & Family of pointed tangent cones at $x$ on a noncollapsed limit \\
$\rankE(T)$ & Largest dimension of a Euclidean factor of $T$ \\
$\minrank(x)$ & Minimum Euclidean splitting rank among the cones in $\mathcal T_x$ \\
$\maxrank(x)$ & Maximum Euclidean splitting rank among the cones in $\mathcal T_x$ \\
$\sing^j$ & Classical stratum $\{x\in\sing\mid \maxrank(x)\le j\}$ \\
$N_{\rm top}(X)$ & Points admitting two nonhomeomorphic tangent cones \\[9pt]
\notationgroup{Curvature and analysis}
$\Ric_g,\,\Scal_g$ & Ricci tensor and scalar curvature $\Scal_g=\operatorname{tr}_g\Ric_g$ \\
$\RCD(K,N)$ & Riemannian curvature-dimension condition with lower curvature bound $K$ and upper dimension bound $N$ \\
$\nabla f,\,\hess f$ & Gradient and Hessian of $f$ \\
$\Delta f,\,\Lt f$ & Laplacian $\Delta f=\Div\nabla f$ and measure-valued Laplacian $\Lt f$ \\
$\avint_E f\,\myd\mu$ & Mean value $\mu(E)^{-1}\int_E f\,\myd\mu$ for $0<\mu(E)<\infty$
\end{tabular}\par
\endgroup

\begin{chapterlist}{1}{Notation for Chapters 1--4}{1.11}
\notationrow{\ref{ch:tangent-topology}}{Y,\,S^3_a}{Double of the Hopf disk bundle over $S^2$ and round three-sphere of radius $a$}{link}
\notationrow{}{g(f,h)}{Orbit metric $f^2(\sigma_1^2+\sigma_2^2)+h^2\sigma_3^2$ with Hopf direction dual to $\sigma_3$}{hopf}
\notationrow{}{R_f,\,R_h}{Horizontal and vertical Ricci eigenvalues on the orbits}{orbital}
\notationrow{}{F_{\mathrm{cap}},\,H_{\mathrm{cap}}}{Horizontal and fiber radii of the transverse cap}{profiles}
\notationrow{}{p(t),\,k(t)}{Meridional profiles obtained from $f_0=Up$ and $h_1=Uk$}{meridian}
\notationrow{}{Y(\beta,a,q)}{Link metric $q^2\myd t^2+g(p(t),qk(t))$ on the double}{family}
\notationrow{}{V(\beta,a,q)}{Volume of the corresponding link}{linkvolume}
\notationrow{}{Y_\beta}{Link $Y(\beta,a,1-\beta)$ used at each hole in a row}{rowlink}
\notationrow{}{\ell,\,z_j,\,U_j}{Spacing, center of hole $j$ and radial coordinate about it}{holes}
\notationrow{}{\mathcal C_g v}{Linear term $3\hess_g v+(\Delta_g v)g$ in the conformal Ricci formula in dimension five}{conformal}
\notationrow{}{a_*,\,V_*}{Limiting sphere radius and link volume $\vol(S^4)a_*^3$}{limitlink}
\notationrow{}{b_i,\,\mathcal V_i}{Scale factor in the collar metric $b_i^2g_Y$ and volume of the row link at generation $i$}{collars}
\notationrow{}{T_i,\,D_i,\,N_i}{Child radius, spacing between siblings and total number of pieces at level $i$}{children}
\notationrow{}{r_i^{\mathrm{cone}}}{Scale yielding $C(Y)$. The scale $D_i$ yields $\R\times C(S^3_{a_*})$.}{blowups}
\notationrow{}{\mathcal T_x,\,\mathcal P_x}{Pointed tangent cones at $x$ and the subfamily splitting off $\R^{n-4}$, for $n\ge5$}{tangents}
\chaptergap
\notationrow{\ref{ch:nested-strata}}{\widehat{\sing}^{\,j}}{Proposed cover of $\sing^j$ by images of bi-H\"older maps from $B_1(0^j)$, where $0^j$ is the origin in $\R^j$}{cover}
\chaptergap
\notationrow{\ref{ch:measure-codimension}}{\mm_{-\beta}(E)}{Outer measure from arbitrarily fine covers of $E$ by balls with cost $r^{-\beta}\mm(B_r(x))$ per ball}{content}
\notationrow{}{\codim_{\mm}E\ge1}{The condition $\mm_{-\beta}(E)=0$ for every $\beta<1$}{codim}
\notationrow{}{E_\beta,\,\alpha}{Exceptional set of zero $\mm_{-\beta}$-measure and exponent $(1-\beta)/(16(2N+1))$ in the approximation estimate}{exceptional}
\notationrow{}{\mathcal D_F(q,z)}{Squared distance difference $d(q,z)^2-|F(q)-F(z)|^2$}{defect}
\notationrow{}{d_{p_j},\,\lambda_j}{Distance to the pole $p_j$ and total variation $|\Lt d_{p_j}|$}{poles}
\notationrow{}{U_R,\,\langle w\rangle_R}{Ball $B_R^{d_r}(x)$ and mean of $w$ on it with respect to $\mm$}{rescaled}
\notationrow{}{\Gr(H),\,G_x}{Gram matrix of the gradients of $H$ and limiting matrix of averaged inner products of distance gradients at $x$}{gram}
\notationrow{}{F,\,e_j}{Normalized distance coordinates and the vector giving the first-order expansion of $d_{p_j}$ in those coordinates}{coordinates}
\notationrow{}{F_r,\,H}{Rescaled map $F/r$ and its harmonic approximation}{harmonic}
\notationrow{}{V_\chi,\,\regflow_t}{Cutoff gradient field and its regular Lagrangian flow}{flow}
\notationrow{}{\mathcal D_H,\,\mathcal D_{F_r}}{Squared distance differences for $H,F_r$ in the metric $d_r$}{rescaleddefect}
\chaptergap
\notationrow{\ref{ch:regular-dimension}}{V_r(x),\,L_r(x)}{Volume with weight $\psi(d(x,\cdot)/r)$ and its logarithm}{averages}
\notationrow{}{A_s^x f}{Mean of $f$ with weight $\psi(d(x,\cdot)/s)/V_s(x)$}{averages}
\notationrow{}{W_j(t),\,\mathcal Z_j(v)}{Radial weight and field $W_j(|v|)v$ comparing two scales}{radial}
\notationrow{}{H_C^{1,2}(TX)}{Closure of test vector fields in the covariant Sobolev norm}{covariant}
\notationrow{}{E_f(x,y)}{Sum of the two endpoint pairings of $\nabla f$ with the gradient of distance from the opposite endpoint}{endpoints}
\notationrow{}{\Test_c^\infty(B_6)}{Compactly supported test functions for the RCD calculus}{test}
\end{chapterlist}

\begin{chapterlist}{5}{Notation for Chapters 5--11}{1.05}
\notationrow{\ref{ch:volume-variation}}{r_j,\,\alpha_j,\,\delta_j}{Radius, amplitude and pulse size $\delta_j=\alpha_j\sqrt{r_j}$}{pulses}
\notationrow{}{\theta_j(x),\,B(x,\rho)}{Axial pulse and sum of the radially localized pulses}{transverse}
\notationpages{}{k_x}{Transverse metric with area form $f\,\myd\rho\,\myd\phi$}{slices}{--}{sliceK}
\notationrow{}{K_x}{Gaussian curvature of $k_x$}{sliceK}
\notationrow{}{g_x,\,g_k}{Scaled slice $e^{2h(x)}k_x$ and metric $\myd x^2+g_x$ at stage $k$}{scaled}
\notationrow{}{D_\tau,\,W_\tau}{Radial distance and product ball volume with the profile parameter fixed at $\tau$}{frozen}
\chaptergap
\notationrow{\ref{ch:volume-density}}{P_z,\,f_s}{Heat operator $e^{z\Delta}$ and average of $P_z d_p$ over $s^2\le z\le2s^2$}{heated}
\notationrow{}{\nabla f_s,\,\hess f_s,\,\Ricshift}{Gradient, Hessian and shifted tensor $\Ric+\lambda g$}{derivatives}
\notationrow{}{G_r(t)}{Integral of $\psi(d(\gamma(t),\cdot)/r)$ against $r^{-n}\myd\vol$}{cutoff}
\notationrow{}{w_a,\,J_a(V),\,J_0}{Point at fraction $a$ along the ray to $w$, radial pairing there and center value $J_0=-G_r'(t)$}{pairing}
\notationrow{}{g_r(t)}{Normalized ball volume $r^{-n}\HH^n(B_r(\gamma(t)))$}{ball}
\notationrow{}{M_a}{Mean of $J_b(\nabla f_{ar})$ over $a/2\le b\le a$}{dyadic}
\notationrow{}{\sigma_{\mathrm{rad}}}{Laplacian comparison defect $(n+Cr^2\rho^2)m-\Lt b_0$}{radialmeasure}
\notationrow{}{\mathcal K_\eta,\,\mathcal K}{Truncated and full radial kernels for annular cancellation}{kernels}
\chaptergap
\notationrow{\ref{ch:smooth-metrics}}{u(x),\,G,\,\mathsf M}{Harmonic coordinates, their gradient Gram matrix and Bochner measure $\tfrac12\Lt G+\kappa G\HH^n$}{bochner}
\notationrow{}{D[\xi],\,|\xi|_D^2}{Quadratic form $\xi^T D\xi$}{quadratic}
\notationrow{}{\bar G_i(y),\,Q_i(x)}{Mean of $G$ over $B_{r_i}(y)$ and corrected heat average $P_{r_i^2}(\chi G)(x)+\lambda r_i^2 I$ for $r_i=2^{-i}$, with $\lambda$ from (7.1)}{quadratic}
\notationrow{}{P_t,\,p_t}{Heat operator at time $t$ and its integral kernel}{heatkernel}
\notationrow{}{\mathsf M_i,\,\mathsf F_i,\,\xi_i}{Rescaled mass $r_i^{2-n}\mathsf M(B_{r_i}(x))$, its weighted sum with term $2^{-i/2}I$, and vector $H_i(x)\xi$}{sums}
\notationrow{}{H_i,\,\Delta_i^Q}{Inverse $Q_i^{-1}$ and decrement $Q_i-Q_{i+1}$}{decrement}
\notationrow{}{\mathsf E_i(x)}{Summable error in the directional estimate at scale $r_i$}{directional}
\notationrow{}{\mathsf K_i,\,C_{i,y}}{Heat kernel integrated over $[r_i^2/4,r_i^2]$ and its integral against $\mathsf M$ on $B_{Lr_i}(y)$}{integrated}
\notationrow{}{D_{i,y}}{Matrix $\bar G_i(y)^{-1}C_{i,y}\bar G_i(y)^{-1}$}{integrated}
\notationrow{}{S_i,\,Z_i}{Convex combination and unweighted sum of the matrices $D_{i,y}$ at the selected centers}{combinations}
\notationrow{}{\phi_y,\,\theta_y}{Local cutoff and associated partition of unity weight}{partition}
\notationrow{}{v_i,\,h_i,\,J_i}{Correction field, iterated coordinate map and derivative $J_i=Dh_i$}{correction}
\notationrow{}{\eta_n(\delta)}{Error modulus for approximation by a rigid motion}{rigid}
\notationrow{}{q(x),\,r(x)}{Chart radius capped at one and covering radius $q(x)/100$}{charts}
\chaptergap
\notationrow{\ref{ch:manifold-region}}{E_{\mathrm{exc}}}{Closed complement of the smooth region $U$}{removed}
\chaptergap
\notationrow{\ref{ch:sphere-stability}}{\iota_j,\,\iota}{Approximation map in the gluing theorem}{approxmaps}
\notationrow{}{\Psi(\delta\mid n)}{Error in the bi-Lipschitz bound $1+\Psi$ at deficit $\delta$}{modulus}
\chaptergap
\notationrow{\ref{ch:terminal-point}}{z_1}{Component of $z\in T_qM$ along the terminal velocity}{velocity}
\chaptergap
\notationrow{\ref{ch:curvature-measures}}{\Scal_{g_i}\,\myd\vol_{g_i}}{Scalar curvature measure of the approximating metric}{curvature}
\notationrow{}{R_X,\,\Sigma,\,\theta_x,\,\alpha_x}{Proposed bulk density, surface, half the surface density and transverse circle radius}{decomposition}
\notationrow{}{\sigma_{\mathrm{curv}}}{Limit $\mu\otimes\myd\theta$ with Cantor probability measure $\mu$}{cantormeasure}
\end{chapterlist}

\begin{chapterlist}{12}{Notation for Chapter 12}{1.13}
\notationrow{\ref{ch:curvature-integral}}{T,\,S}{Shifted tensor $\Ricshift=\Ric+\lambda g$ and trace $\Scalshift=\Scal+n\lambda$}{trace}
\notationrow{}{\Gr(f),\,\nu_f}{Gram matrix and the measure with density $\sum_a(|\hess f^a|^2+T(\nabla f^a,\nabla f^a))$}{ya-energy}
\notationrow{}{E(f),\,E_{x,r}(f)}{Coordinate energy at unit scale and at scale $r$ about $x$}{ya-energy}
\notationrow{}{\sigma_a,\,w_k}{Ordered singular values of $\myd F$ and product of the largest $k=n-2$ values}{ya-weight}
\notationrow{}{H_{x,s},\,F_{x,s}}{Mean Gram matrix and normalized map on $B_s(x)$}{ya-gram}
\notationrow{}{J,\,R_H}{Jacobian of $u$ and scalar trace over the normal space of a slice}{ya-slice}
\chaptergap
\notationrow{}{p_t(z,x),\,f_t}{Heat kernel and potential in $p_t=(4\pi t)^{-n/2}\exp(-f_t)$}{ya-entropy}
\notationpages{}{\mathcal W_t,\,D_r}{Corrected local entropy and its drop from $r^2$ to $2r^2$}{ya-entropy}{,\,}{ya-drop}
\notationrow{}{s,\,\Pi}{Squared transverse radius $h-|u|^2$ and map $(u,s)$}{ya-axis}
\notationrow{}{Z,\,W}{Radial gradient $\nabla\sqrt{s}$ and angular field given by Hodge duality}{ya-axis}
\notationrow{}{A_{ab},\,V_a,\,U}{Axial Gram error, mixed pairing with $\nabla s$ and error $|\nabla s|^2-4s$}{ya-axis}
\notationrow{}{\Delta_u,\,D,\,\mathcal L}{Operators $\sum_a\partial_a^2$, $4s\partial_s$ and $\Delta_u+\partial_sD$ on the image of $\Pi$}{ya-operators}
\notationrow{}{F\simeq G}{Distributional error of order $e$ on compact test sets}{ya-weak}
\notationrow{}{K,\,T_0}{Axial and mixed radial curvature contractions}{ya-contract}
\notationpages{}{s_\pm,\,W_\pm,\,\omega}{Shifted squared radii, angular fields and the Hodge dual of the exterior product of the $n-1$ given differentials}{ya-shift}{--}{ya-angularfields}
\chaptergap
\notationrow{}{e(q,s),\,D_*}{Least energy and supremum of curvature mass divided by $s^k e(q,s)$}{ya-ratio}
\notationrow{}{\mu,\,m,\,\Theta_\mu}{Rescaled curvature measure, mass and upper bound for $t^{-k}\mu(B_t(x))$}{ya-density}
\notationrow{}{\nu_0,\,G}{Restriction of $\nu_F$ to $B_3$ and initial Gram matrix}{ya-density}
\notationrow{}{B_Q,\,D_Q,\,V_Q}{Ball of cell $Q$ and concentric dilations by $4$ and $L$}{ya-cells}
\notationpages{}{\theta_Q,\,\Omega_Q}{Density $\mu(D_Q)/r_j^k$ and sum of mean oscillations}{ya-cells}{--}{ya-meanosc}
\notationrow{}{P_Q,\,\mathcal B_\xi,\,\mathcal D_\xi}{Mean entropy drop, concentrated cells and other cells of positive mass}{ya-drop}
\notationrow{}{\psi_Q,\,\Pi_Q}{Harmonic $k$-tuple and projection onto the span of its differentials in $L^2(B_Q)$}{ya-bq}
\notationrow{}{b_Q,\,N_Q}{Local costs of the chosen directions and of the initial map}{ya-bq}
\notationrow{}{h_R}{Squared Hellinger distance on descendants of $R$}{ya-affinity}
\notationrow{}{\eta,\,\mathsf J}{Parameter for the marking probability $\theta_Q/\eta$ and next marked level, possibly infinite}{ya-marks}
\notationrow{}{X_Q,\,Y_Q,\,X_\infty}{Projected energy, a function with that mean and terminal value}{ya-X}
\notationrow{}{\mathcal C,\,\mu_{\mathcal C}}{Neck centers and packing measure $\sum_{x\in\mathcal C}r_x^k\delta_x$}{ya-neck}
\chaptergap
\notationrow{}{\mathcal A_s(x),\,|\mathcal A_s(x)|}{Unit directions minimizing through $x$ on $[-s,s]$ and their probability on the unit tangent sphere}{directions}
\notationrow{}{s_j,\,\mathcal B_j}{Scale $2^{-j}$ and set $\{x\in B_1(p)\mid |\mathcal A_{s_j}(x)|<\alpha\}$}{sparse}
\notationrow{}{N_s(E)}{Open neighborhood $\{x\mid d(x,E)<s\}$}{tube}
\notationpages{}{\geoflow_t,\,\mathcal P,\,\mathcal Q}{Geodesic flow and sets of minimizing directions over $E$ and $N_s(E)$ at radii $s$ and $3s/4$, respectively}{incidence}{--}{liou}
\notationrow{}{\mu_{\mathrm L}}{Liouville measure with probability measure on each unit sphere}{liou}
\end{chapterlist}

\begin{chapterlist}{13}{Notation for Chapters 13--14}{1.21}
\notationrow{\ref{ch:spherical-content}}{\sphcost_k(E)}{Infimum of $\sum_i\omega_k t_i^k$ over countable open ball covers with arbitrary centers and radii}{spherical}
\notationrow{}{g_{a,b},\,f_a,\,h_b,\,u_b}{Metric and warping functions for $S^{64}$, $\R$ and $S^2$}{warps}
\notationrow{}{P,\,d^P_b,\,d^P_0}{Quotient by the $S^{64}$ fibers, its distance and the limiting pseudometric}{distwarp}
\notationrow{}{Q,\,D_b,\,D}{Base half-plane with its distance and limiting Grushin metric}{grushin}
\notationrow{}{Z,\,L,\,\Delta_\lambda}{Axis with distance $L|v-w|^{1/4}$ and dilation $(r,v)\mapsto(\lambda r,\lambda^4v)$ of $Q$}{grushinaxis}
\notationrow{}{\Phi_j,\,\mu_\infty}{Projection $M_j\to X$ and weak limit of $(\Phi_j)_*\vol_{g_j}/(\vol(S^{64})a^{32})$}{rescale}
\notationrow{}{T_b,\,\tau_b}{Slice at $r=b$ and product probability used for the lower bound}{testslice}
\notationrow{}{\sigma_{\mathrm{cov},i},\,\sigma_{\mathrm{cov}}}{Covering cost measure $\sum_j\omega_k r_{ij}^k\delta_{z_{ij}}$ and its weak limit}{cost}
\chaptergap
\notationrow{\ref{ch:small-fibers}}{\Stop}{Points of $X$ with no Euclidean open neighborhood}{topset}
\notationrow{}{Z_{\rm top}}{Compact subset of $\Stop$ of positive $\HH^{n-2}$ measure with infinite-rank homology image in every neighborhood}{topset}
\notationrow{}{F_{\rm top},\,x_i,\,R_i}{Flat torus subset of positive area, centers and excision radii}{topbackground}
\notationrow{}{\delta_i,\,\underline\delta_j}{Exponents $R_i^6$ and the lower cutoff $\delta_j/2$}{topexp}
\notationrow{}{G_j,\,\delta,\,A_{\rm top}}{Metric, circle exponent and horizontal coefficient}{topmetric}
\notationrow{}{\xi_{\rm sm},\,\eta_{\rm sm}}{Smoothing scales $q^{1/\delta}$ and $q^{1/\underline\delta_j}$}{topmetric}
\notationrow{}{U,\,w}{Horizontal metric exponent and circle radius in $G_j$}{topmetric}
\notationrow{}{P,\,Y,\,L_0}{Logarithm of $w/t$, fraction $t^2/(t^2+\xi_{\rm sm}^2)$ and $\log(e/(t+\xi_{\rm sm}))$}{topric}
\notationrow{}{X_0,\,Q}{Terms $\delta/(t^2+\xi_{\rm sm}^2)$ and $A_{\rm top}/\sqrt{t+\eta_{\rm sm}}$ in the Ricci estimates}{topric}
\notationpages{}{W,\,k_p}{Hopf disk bundle and family of metrics on the boundary of the excised ball after scaling}{topcore}{--}{topfamily}
\notationrow{}{\rho_{\rm vol}}{Cube root of the volume ratio of the final boundary metric to the unit round metric}{topvolume}
\notationrow{}{k(z),\,f(s)}{Path of metrics of fixed volume form and annular warping}{topann}
\notationrow{}{K_i^{\rm ins},\,\iota_i,\,\pi_i}{Inserted region, zero section and collapse map}{topmaps}
\notationrow{}{s,\,F_s}{Good radius and associated map at $x$ when $\cb_s(x)$ maps continuously to $\cb_1(0^n)$ with $x\mapsto0$, $\tau$-dense image and fibers of diameter $<\tau s$}{good}
\notationrow{}{E_r^{\mathrm{fib}}}{Points in $B_1(p)$ with no good radius in $[r,1]$}{bad}
\end{chapterlist}

\begin{chapterlist}{14}{Metric balls in Chapter 14}{1.04}
\notationrow{\ref{ch:small-fibers}}{E_r^{\rm ball}}{Centers in $B_1(p)$ with no closed ball of Euclidean topological type at radii in $[r,1]$}{ballset}
\notationrow{}{U_{\rm ball}}{Open subset of $E_r^{\rm ball}$ in the smooth example}{ballopen}
\notationrow{}{S^l_{10},\,\kappa_{\rm rd}}{Round sphere of radius ten and its sectional curvature}{ballround}
\notationrow{}{\mathcal Y,\,\mathcal Z,\,g_0,\,\kappa}{Transverse and longitudinal factors, product metric and common sectional curvature of the factors}{ballaxes}
\notationrow{}{\mathcal A,\,P_a,\,h}{Transverse centers, axes $\{a\}\times {\mathcal Z}$ and separation}{ballaxes}
\notationrow{}{K_0,\,b_0,\,h_0,\,D}{Centers for one layer, lower and upper distances to a nearest axis, and tube radius}{ballaxes}
\notationrow{}{g_*,\,\sigma,\,\mu}{Metric for one layer, relative length tolerance and margin in the distance inequalities}{balllayer}
\notationrow{}{S,\,T,\,B_*}{Core scale, cutoff scale and coefficient $(S/T)^{8/5}$}{ballscales}
\notationrow{}{t,\,\ell_z,\,\lambda}{Transverse, longitudinal and product distances from a target $o=(a,z_o)$}{ballscales}
\notationrow{}{C_o,\,D_o}{Closed background balls about $o$ of radii $S,2T$}{ballscales}
\notationrow{}{s_\kappa,\,\varpi_0,\,\varpi,\,\widehat\varpi}{Model radius and transverse warpings before cutoff, after cutoff and after curvature adjustment}{balltube}
\notationrow{}{h_y,\,M_S,\,K_y}{Transverse metric, curvature weight and $-\varpi''/\varpi$}{balltube}
\notationrow{}{U_{\rm ax},\,\mathcal K_o,\,H}{Common correction on each tube, localized function and longitudinal metric coefficient}{ballwarp}
\notationrow{}{P_S}{Curvature weight $S^{8/5}(S^2+\lambda^2)^{-9/5}$}{ballkernel}
\notationrow{}{\bar g,\,V_y,\,V_z}{Metric before the local changes and scaled product coordinates}{ballmodel}
\notationrow{}{g_{\rm mod},\,\mathcal F,\,E}{Rescaled metric, common fixed set and error from the product metric in Fermi coordinates}{ballfermi}
\notationrow{}{\varrho,\,b,\,J,\,L_b,\,u_b}{Normal radius, offset, $b^2+\varrho^2$, $\log(1+b^{-2})$ and $\log(J/b^2)$}{ballbend}
\notationrow{}{A,\,B,\,\psi}{Normal angular and tangential length factors and cutoff on the fixed set}{ballbend}
\notationrow{}{\mathcal P,\,\gamma}{First change of the metric and lower bound on the angle between the two minimizing directions}{ballperturb}
\notationrow{}{u,\,{\mathfrak h}_u,\,{\mathfrak h}_0}{Normal radius about the target, original angular metric and unit round metric}{ballnormal}
\notationrow{}{F,\,{\mathfrak h}(u),\,\Psi_v}{Polar warping, deformed angular metric and volume-preserving isotopy}{ballpolar}
\notationrow{}{\tau,\,a_1,\,v(u)}{Logarithmic radial variable, slope $\delta/(4L)$ and isotopy parameter}{ballpolar}
\notationrow{}{P_{\rm ang},\,W_{\rm pol}}{Angular part of the shape operator and full shape operator}{ballshape}
\notationrow{}{H_{\rm cap},\,u_*}{Negative second derivative of the warping in the cap and its outer radius}{ballcap}
\notationrow{}{U_0,\,U_1,\,\Sigma_o}{Radii used in the chord comparison and sphere of scaled radius $U_0$}{ballgap}
\notationrow{}{d^{(o)},\,c_*S}{Distance for one target and lower bound on the distance difference between $o$ and its surrounding sphere}{ballgapestimate}
\notationrow{}{t_x,\,\Pi_a,\,L_x,\,G_x}{Distance to the axis, projection, projected distance and distance for the adapted metric}{ballproj}
\notationrow{}{J_*}{Number of metrics needed to approximate the cores}{ballnet}
\notationrow{}{\Lambda T,\,{\mathcal Z}'}{Minimum target separation and sampling region}{ballsep}
\notationrow{}{3\Lambda T,\,6\Lambda T}{Radii for comparing priorities and coloring sites}{ballsample}
\notationrow{}{{\mathcal Y}_j,\,K_j,\,K_\infty}{Transverse set, centers through $j$ and limiting centers}{ballstage}
\notationrow{}{g^{[j]},\,g_j}{Metrics for stage $j$ alone and through stage $j$}{ballerrors}
\notationrow{}{\sigma_j,\,\mu_j}{Relative length tolerance and distance margin at stage $j$}{ballerrors}
\end{chapterlist}

\begin{chapterlist}{14every}{The construction for every center in Chapter 14}{1.22}
\notationrow{\ref{ch:small-fibers}}{d_\infty,\,e_g(x)}{Uniform logarithmic distance between metrics and eccentricity of $x$}{everyspace}
\notationrow{}{\kappa_{\rm Ric},\,\mathscr X_{\kappa_{\rm Ric}}}{Strict Ricci lower bound and closure of the corresponding smooth metrics comparable to $g_0$}{everyspace}
\notationrow{}{\mathscr U(O,p,q,j,K)}{Open condition requiring two disjoint disks in the coordinate ball $O$ for each admissible center and radius}{everyopen}
\notationrow{}{g_b,\,d_b,\,\mathscr P_0}{Background metric, its distance and compact parameter set with reduced margins}{everyparam}
\notationrow{}{Y,\,z,\,\mathbf v_z}{Transverse and longitudinal coordinates and longitudinal part of the background distance gradient}{everyframe}
\notationrow{}{h,\,a,\,K_1,\,g_P}{Normal ball radius, inner radius, curvature of the round factors and their product metric}{everyglue}
\notationrow{}{D,\,R,\,\ell_Q,\,Q_*}{Support scale, comparison radius, half side length and square of possible target locations}{everywindow}
\notationrow{}{o(z)}{Target point $(0,z)$ in the normal chart}{everywindow}
\notationrow{}{t,\,b,\,s_{K_1},\,g_z}{Transverse radius, angular dimension, round warping and longitudinal round metric}{everyproduct}
\notationrow{}{S,\,T,\,p_S,\,r_S}{Core scale, cutoff scale $S^{11/20}$ and functions used in the common background}{everyproduct}
\notationrow{}{W,\,H_0}{Transverse warping and longitudinal coefficient in the common background}{everyproduct}
\notationrow{}{H,\,\bar g}{Longitudinal coefficient and metric after inserting the kernels, before modifying their cores}{everykernel}
\notationrow{}{\ell_i,\,\lambda_i,\,k_i}{Longitudinal distance, product distance and localized kernel for target $i$}{everykernel}
\notationrow{}{P_S(t)}{Weight in the transverse Ricci estimate}{everyreserve}
\notationrow{}{R_0,\,u_o,\,w}{Uniform normal radius, original distance from the target and direction of the perturbed axis}{everyfermi}
\notationrow{}{\sigma,\,\nu,\,l,\,E}{Axial and normal Fermi coordinates, normal radius and deviation from the flat metric}{everyfermi}
\notationrow{}{b_1,\,J,\,L_0,\,U(l)}{Offset $\eta^{5/4}$, regularized square radius, logarithmic normalization and profile}{everyaxial}
\notationrow{}{B_{\rm ax},\,Q_1,\,A_1}{Axial factor, angular warping and its ratio to $l$}{everyaxial}
\notationrow{}{g_w,\,P_1}{Perturbed metric and axial perturbation tensor}{everyaxial}
\notationrow{}{D_\omega,\,\Gamma(w)}{Parameter disk in direction coordinates and compact set of minimizing initial directions}{everydisk}
\notationrow{}{\Delta,\,\beta_0}{Distance increase and compensating radial correction}{everycorrect}
\notationrow{}{\mathscr L_x(z),\,\mathscr G_x(z)}{Distances to $o(z)$ in the common background and with only the kernel at $z$ inserted}{everydist}
\notationrow{}{p_0}{Norm of the conserved longitudinal momentum}{everymoment}
\notationrow{}{C_i,\,\Lambda T}{Region influenced by target $i$ and minimum separation of the target locations}{everyseparate}
\end{chapterlist}

\begin{chapterlist}{15}{Notation for Chapter 15}{1.11}
\notationrow{\ref{ch:exterior-derivative}}{\mathcal E_p^k,\,\mathcal G_{p,k}}{Space of $L^p$ $k$-forms and closed relation of strong exterior differentiation for Lipschitz test pairs}{formpairs}
\notationrow{}{\mathcal G_{p,q,k}}{Closure for $L^p$ inputs and $L^q$ outputs}{formmixed}
\notationrow{}{\Omega,\,\mathcal Q_n,\,\ell_n}{Open unit cube in $\R^3$, dyadic cubes of level $n$ and their side length $2^{-n}$}{newton}
\notationrow{}{z_Q,\,c_n}{Center of $Q$ and weight $\ell_n^3/n^2$ at each center}{newton}
\notationpages{}{V_j,\,V,\,w_j,\,w}{Regularized and limiting Newton potentials and their powers with exponent $4/5$}{newton}{--}{newtonweights}
\notationrow{}{f_j,\,\eps_j}{Radius of the round $S^4$ fiber and its upper bound}{newtonfiber}
\notationpages{}{d_j,\,d,\,\mu}{Base distances for $w_j^2g_{\rm E}$, limit distance and measure $w^2\,\myd x$ proportional to $\nu$}{formmetric}{--}{formmeasure}
\notationpages{}{\Xi,\,T_Q,\,m_Q}{Euclidean volume form, vector measure transporting $F\,\myd x$ to $z_Q$ and signed mass of $Q$}{formflux}{--}{formtransport}
\notationrow{}{W_n,\,\omega_n}{Mollified sum of the vector measures and the two-form $\iota_{W_n}\Xi$}{formmollify}
\notationrow{}{\mathcal G_d}{Linear relation of test pairs in a rectifiable calculus}{forms}
\notationrow{}{\mathcal V_{k+1},\,\mathcal W_k}{Admissible multivector and its boundary}{dual}
\notationrow{}{\overline{\mathcal G_d}}{Closure of the test relation in $\mathcal E_p^k\times\mathcal E_p^{k+1}$}{closure}
\chaptergap
\notationrow{}{\mathcal N_{p,k}}{All strong $L^p$ exterior derivatives of the zero $k$-form}{formsets}
\notationrow{}{\mathcal U_k(X),\,\mathcal U(X)}{Exponents giving uniqueness in degree $k$ and in all positive degrees, respectively}{formsets}
\notationrow{}{K_p,\,\sigma}{Decreasing family of prescribed closed subsets of $S^3$ and round volume}{formregions}
\notationrow{}{Q_*}{Largest output exponent allowing failure of uniqueness in the compact example of Theorem~\ref{forms:mixed}}{formcutoff}
\notationrow{}{\mathcal P,\,t_i}{Rationals and right jumps of $\sigma(K_p)$ in $[1,2)$}{formcount}
\notationrow{}{z_{i,n,Q},\,V_i^S}{Pole in $Q\cap K_{t_i}$ and sum of weighted inverse chordal distances, with constant term one}{formpoles}
\notationrow{}{\rho,\,\alpha(t),\,H_t}{Exponent $m/(m+1)$, critical power and concave function applied to each potential}{formpowers}
\notationpages{}{A_S,\,\lambda_i}{Combined potential and coefficients controlling integrability off each $K_p$}{formsum}{--}{formcoeffchoice}
\notationrow{}{D_h,\,s_h,\,b_h}{Basis ball, supremal index for intersection with that ball (at least one) and associated integrability exponent}{formsum}
\notationrow{}{L_S,\,G_S}{Operator $-\Delta_0+3/4$ on the round sphere and its Green kernel}{formgreen}
\notationrow{}{A_{S,j},\,B_{S,j}}{Smooth approximation and its correction by the Green operator}{formgreen}
\notationrow{}{g_{S,j},\,f_{S,j}}{Warped metric on $S^3\times S^m$ and fiber radius}{formsphere}
\notationrow{}{d_{S,j},\,w_{S,j},\,w_S}{Base distance, smooth conformal factor and its limit}{formround}
\notationrow{}{N_n,\,\delta_{n,h},\,P_n}{Number of annuli, their radii and averaged mollifier at level $n$}{formrings}
\notationrow{}{Y,\,\theta^{(j)}}{Torus product and term with $j$ sphere differentials}{formproduct}
\notationrow{}{V_*^S,\,V_{*,j}^S}{Potential on the full sphere for $Q_*$ and smooth truncations}{formstar}
\end{chapterlist}

\begin{chapterlist}{15joint}{Uniqueness in different degrees on the same space}{1.09}
\notationrow{\ref{ch:exterior-derivative}}{N,\,I_k}{Essential dimension and prescribed interval of uniqueness in input degree $k$}{jointchain}
\notationrow{}{\mathbb T^d,\,g_{\rm fl},\,D_{\rm fl},\,\sigma_d}{Standard torus, flat metric, distance and flat volume in dimension $d$}{jointblocks}
\notationrow{}{J_d,\,W_d}{Disjoint arcs and the strips $J_d\times\mathbb T^{N-1}$}{jointblocks}
\notationrow{}{x,\,y,\,Q_d}{First $d$ and remaining $N-d$ coordinates, and closed cube in the first $d$ variables}{jointblocks}
\notationrow{}{K_{d,p}}{Decreasing family of prescribed closed subsets of $Q_d$}{jointblocks}
\notationrow{}{L,\,\theta_L,\,S_{L,p}}{Increasing index, corresponding coefficient and set outside which it must vanish almost everywhere}{jointsupport}
\chaptergap
\notationrow{}{a,\,m,\,\rho_d}{$d-2$, dimension $N$ of the fiber and exponent $(a+a^2/m)^{-1}$}{jointpowers}
\notationpages{}{\alpha_d(t),\,q_d(p)}{Critical power $d(t-1)/(dt-2)$ and exponent $2+(d-2)p'$}{jointpowers}{--}{jointpowerrange}
\notationrow{}{H_{d,t}}{Concave function applied to a potential in $d$ variables}{jointconcave}
\notationrow{}{\vartheta_i,\,\Lambda_i}{Selected exponents and infinite sets of levels assigned to them}{jointlevels}
\notationrow{}{s_n,\,\kappa_n}{Pole separation $4^{-n}$ and pole weight $s_n^d/n^2$}{jointlevels}
\notationrow{}{\mathcal Z_n,\,A_z}{Poles at level $n$ and the cell assigned to $z$}{jointlevels}
\notationrow{}{R,\,\zeta,\,r_z}{Cutoff radius, radial cutoff and flat distance from $z$}{jointpot}
\notationrow{}{V_{d,i},\,\mathcal B_d,\,w_d}{Potential for $\vartheta_i$, combined function and conformal factor $\mathcal B_d^{\rho_d}$}{jointpot}
\notationpages{}{\eta,\,b_{d,i},\,b_d}{Small parameter, positive coefficients and integrability exponent greater than $d$}{jointintegral}{--}{jointbasis}
\notationrow{}{O_h,\,\tau_h}{Basis ball and supremal index at which the prescribed set meets the ball, with lower bound one}{jointbasis}
\notationrow{}{V_{d,i,j},\,\mathcal B_{d,j},\,w_{d,j}}{Smooth approximations of the potentials, combined function and conformal factor}{jointtrunc}
\chaptergap
\notationrow{}{u_{d,j},\,h_j}{Logarithm of the conformal factor and metric on the base torus}{jointmetric}
\notationrow{}{f_{{\rm tor},j},\,\delta_j,\,g_j}{Radius of the round fiber, its upper bound and warped metric on $\mathbb T^N\times S^N$}{jointmetric}
\notationrow{}{D_j,\,D}{Distances of the smooth base metrics and their uniform limit}{jointdistance}
\notationrow{}{\mu_{\rm tor}}{Measure proportional to $\nu$ with density $w_d^2$ in each strip and one elsewhere}{jointmeasure}
\notationrow{}{\myd z^L,\,j_x}{Coordinate wedge and number of its indices in $\{1,\ldots,d\}$}{jointnorm}
\notationrow{}{r_n,\,R_n,\,E_n,\,F_n}{Inner and outer radii and corresponding unions of balls about the poles}{jointballs}
\notationrow{}{\pi_n,\,\Phi_M}{Radial maps and their infinite composition from level $M$}{jointmaps}
\notationrow{}{\beta_{M,L}}{Closed complementary form with constant coefficients off the outer balls, zero on the inner balls}{jointclosed}
\notationrow{}{\Xi_d,\,\eta_n,\,\tau_n^*}{Coordinate volume form, approximating input and radius $\kappa_n^{1/(d-2)}$}{jointvolume}
\notationrow{}{T_z,\,m_z}{Vector measure for transport to $z$ and signed mass of $A_z$}{jointflux}
\notationrow{}{M_n,\,\delta_h^*,\,P_{d,n}}{Number of annuli, their radii and averaged mollifier}{jointannuli}
\end{chapterlist}

\begin{chapterlist}{16}{Notation for Chapter 16}{1.24}
\notationrow{\ref{ch:oscillation}}{Q,\,A,\,D}{Symmetric set of pairs, projection to one factor and supremum of the distances in $Q$}{segments}
\notationrow{}{\mathcal I_b(x,y)}{Infimum of $\int_\gamma b\,\myd s$ over all minimizing segments between $x$ and $y$}{segments}
\notationrow{}{\mu_U,\,D_U}{Probability $\mu|_U/\mu(U)$ and diameter of $U$}{segments}
\notationrow{}{T,\,C}{Constants in the segment and base point estimates, respectively, in the $p$th power convention}{segments}
\notationrow{}{H,\,B,\,G}{Number of ladders, density of auxiliary edges and spacing on the line}{graphdata}
\notationrow{}{h,\,L,\,\delta,\,M}{Edge length in the complete graphs, rail length, rung length and mass per terminal region}{graphdata}
\notationrow{}{\rho_x,\,W}{Distance to a nearest terminal for $x\in U$ and complement of $U$ in the graph}{graphterm}
\notationrow{}{\ell(z)}{Mass of ordered pairs whose selected path visits $z$, averaged over the choices of path}{graphload}
\notationrow{}{p_s,\,q(u)}{Fraction of triples meeting $s$ given terminals and capacity bound for redistributing mass $u$}{graphcap}
\notationpages{}{e_j,\,\lambda_j,\,x_j}{Mass of $A$ on ladder $j$, bound $6Me_j+e^2$ and mass assigned to its main rail from opposite sides}{graphbalance}{--}{graphrail}
\notationrow{}{\mathsf A,\,\mathsf A^*}{Antisymmetric averaging operator and its $L^2$ adjoint}{averaging}
\notationrow{}{c(t)}{Radial Jacobian distortion bound at fraction $t$}{distortion}
\notationrow{}{\mathsf C_p^{\rm fix}(T),\,\mathsf C_p^{\rm all}(T)}{Optimal uniform base point constants on Ricci limits at scale one and at all scales}{segconstants}
\notationrow{}{\kappa_T,\,V_U}{Half the given segment constant and the union of minimizing segments with both endpoints in $U$}{segint}
\notationrow{}{\mathcal J_b(x,y)}{Integral of $b$ on the unique minimizing segment, set to zero when it is not unique}{segint}
\notationrow{}{\Lambda_U,\,\lambda_U}{Measure obtained by integrating arclength over endpoint pairs, and density of its first marginal}{segmeasure}
\notationrow{}{\mathcal E_U,\,\psi_f(t)}{Normalized energy and mean of $|f-t|^p$ on $U$}{segenergy}
\notationpages{}{M_\tau,\,q_\tau}{Middle portion outside $U$ with $g\ge1/2$ and its $\Lambda_U$-mass for good endpoint pairs}{segmid}{--}{segmidmass}
\notationrow{}{E_i,\,\Gamma_i}{Endpoint set near value $i$ and pairs with the lower bound on the integral to that end}{segends}
\notationrow{}{L_Q(s)}{Mass of ordered pairs in $Q$ crossing $s$ on the interval}{segcross}
\end{chapterlist}

\begin{chapterlist}{16all}{The segment inequality at all scales in Chapter 16}{1.015}
\notationrow{\ref{ch:oscillation}}{\mathcal C(T),\,T_0,\,T_{\rm c}}{Optimal uniform coefficient for $p=1$, least feasible segment constant and threshold for equality}{segcritical}
\notationrow{}{s,\,w,\,\lambda}{Mass coordinate, mass per unit length and length per unit mass}{segmass}
\notationrow{}{c,\,\ell,\,r,\,D}{Cut, available masses on the left and right, and length bound}{segmass}
\notationrow{}{F_c,\,A_c}{Length between two endpoints straddling $c$ and area of the pairs passing the length test}{segmass}
\notationrow{}{m}{Common lower limit $TD/(4\lambda(c))$ in the area criterion}{segcorner}
\notationrow{}{P(\lambda),\,M(T)}{Midpoint ratio and its supremum for positive continuous densities}{segmidratio}
\notationrow{}{z,\,Z(T)}{Independently prescribed midpoint value and its supremum for measurable densities}{segrelax}
\notationrow{}{H}{Upper semicontinuous envelope with the midpoint adjustment}{segenvelope}
\notationrow{}{g_h,\,G_h}{Power mean smoothing and density retaining the prescribed midpoint value}{segsmooth}
\notationrow{}{v_I,\,w_I,\,N_I}{Length of a grid cell, test prefactor and count using outer endpoints}{seggrid}
\notationrow{}{u_n(T),\,a_n}{Largest midpoint value and least parameter allowing equality on grid $n$}{segfinite}
\notationrow{}{U_n(T),\,b_n}{Running upper bounds for $\mathcal C(T)$ and lower bounds for $T_{\rm c}$}{segfinite}
\notationrow{}{L_n(T)}{Lower bounds for $\mathcal C(T)$ from rational interpolation}{seglower}
\notationrow{}{M_*,\,t,\,H_{\rm pow}}{Logarithmic range parameter, reciprocal exponent $1/(1+\gamma)$ and integral for the power test}{segpower}
\notationrow{}{P_\eta,\,\gamma_\eta}{Comparison function near an end and its logarithmic slope}{segbarrier}
\notationrow{}{\lambda_*,\,A,\,B}{Density for $T=3/2$ and widths of its constant parts on either side of the cut after truncation}{segmodel}
\notationrow{}{\alpha,\,\beta,\,E}{Remaining side lengths and total length minus the threshold in the rescaled rectangle}{segcornerarea}
\notationpages{}{\psi,\,G,\,\mathscr A,\,\mathscr Q}{Length measured from an end, inverse at the positive part, allowed area and excluded area}{segcornerarea}{--}{segexcluded}
\notationpages{}{b,\,P_E}{Mean of the two remaining side lengths and function for the final integral estimate}{segshort}{--}{segintegral}
\notationrow{}{d_n}{Rational upper bounds for $T_{\rm c}$ from finite tests}{algaseq}
\notationpages{}{f,\,\mathcal S(f)}{Length density in the algorithm and its least constant for the area inequalities at almost every cut}{algatests}{--}{algaquant}
\notationrow{}{\mathcal M(\delta),\,D_\delta}{Midpoint condition with margin $\delta$ and its reduced length threshold}{algamargin}
\notationrow{}{H_i,\,X_i}{Length from end $i$ as a function of mass and its generalized inverse}{algaend}
\notationrow{}{J(b)}{Optimal area constant for $s^b$ on the positive half-line}{algapower}
\notationrow{}{Y_{i,n},\,Y_i,\,y_i,\,\beta_i}{Rescaled logarithmic inverses, subsequential limits, values and derivatives at a common point}{algainverse}
\notationrow{}{p_i,\,D_i,\,Q_i}{Exponent for the primitive at end $i$, reciprocal exponent and power primitive}{algasplice}
\notationrow{}{R_i,\,U_i}{Joining point and upper endpoint of the interval used to choose it}{algasplice}
\notationpages{}{w_h,\,v_h}{Interior smoothing with the two end powers fixed and the further adjustment near the midpoint}{algasmoothed}{--}{algamidpoint}
\notationpages{}{r_i,\,a_i,\,x_i(h)}{End width, normalized height and mass of the end interval of length $h/4$ in the finite tests}{algacandidate}{--}{algaendmass}
\notationrow{}{A^+_{c,N}}{Upper estimate of the area using lower left vertices of an $N$ by $N$ grid}{algagrid}
\end{chapterlist}

\begin{chapterlist}{17}{Notation for Chapter 17}{1.42}
\notationrow{\ref{ch:line-factors}}{b_\gamma,\,\rho_\gamma}{Forward Busemann function and square root of squared distance minus squared height difference}{lineheight}
\notationrow{}{P_s^\gamma x}{Unique point at height $s$ with zero $\rho_\gamma$ from $x$ under the three-point bound}{lineproj}
\notationrow{}{b_{\gamma_i},\,P_s^i}{Busemann function and projection to height $s$ for the $i$th axis of the embedded Hilbert space}{hilbproj}
\notationrow{}{P_J,\, B_H,\,P_H}{Projection setting the coordinates in $J$ to zero, Hilbert coordinate and projection to the common zero level}{hilbproj}
\notationrow{}{E_F,\,B_u,\,\Pi_F}{Subspace of Euclidean directions, associated linear functional and projection onto $E_F$ in the complete case}{linedirs}
\notationrow{}{G_F,\,F^*,\,J_F(v)}{Half squared norm, dual norm and set of supporting functionals of $G_F$ at $v$}{finsler}
\notationrow{}{\ell_e,\,W_{\ell_e},\,\delta_F(e,\ell_e)}{Chosen functional in $J_F(e)$, its kernel and the supremum of $|\xi(e)-\ell_e(v)|$ for $F(v)=1$ and $\xi\in J_F(v)$}{finsler}
\notationrow{}{\mathcal D(\eta)}{Optimal common Lipschitz bound for the linear product coordinates and their inverse when $\delta_F(e,\ell_e)\le\eta$}{linedist}
\notationrow{}{m_\pm,\,P_\pm}{Derivative bounds and the two functions obtained by integrating them in the proof of Theorem~\ref{line:sharp}}{lineprofiles}
\notationrow{}{p_\eta,\,K_\eta}{Right boundary function and unit ball of the extremal norm in the plane}{linebody}
\notationrow{}{I_\eta,\,S_\eta}{Integral in the critical point equation and the function maximized to compute $\mathcal D(\eta)^2$}{lineparam}
\notationrow{}{u_\eta,\,\eta_*,\,u_0}{Maximizing parameter, transition to the endpoint and limiting maximizer as $\eta\downarrow0$}{lineparam}
\end{chapterlist}

\begin{chapterlist}{18}{Notation for Chapters 18--19}{1.42}
\notationrow{\ref{ch:angle-deficits}}{\sing^{n-2}_\eps}{Points whose rescaled closed unit balls at all $0<r\le1$ have pointed GH distance $\ge\eps$ from every unit vertex ball of an $(n-1)$-symmetric cone}{strata}
\notationrow{}{\sigma_{\mathrm{ref}},\,\eps_j}{Measure $\HH^{n-2}$ on $B_1(p)$ and threshold $2^{-j}$}{strata}
\notationpages{}{S^1_\alpha,\,\angdef}{Circle of length $2\pi\alpha$ and normalized angle deficit $1-\Theta$, equal to $1-\alpha$ at a product tangent}{angle}{--}{anglelength}
\notationrow{}{\mathcal D_{\rm ang}(p)}{Integral of the normalized deficit over $B_1(p)$ against $\HH^{n-2}$}{angle}
\notationrow{}{\angtotal}{Angle deficit in radians at a polyhedral vertex}{absolute}
\notationrow{}{\mu_i^{\rm sc}}{Shifted scalar curvature measure $(\Scal_{g_i}+n\lambda)\,\myd\vol_{g_i}$}{angmass}
\notationrow{}{\delta_{\rm cone}}{Dimensional threshold for the local scalar curvature lower bound at a product cone}{angthreshold}
\notationrow{}{\beta,\,F_\alpha,\,V_\alpha}{Exponent $1/\alpha$, harmonic cone coordinates and their two transverse components}{angchart}
\notationpages{}{F_i,\,u_i,\,v_i,\,J_i}{Harmonic approximations, axial and transverse components and axial Jacobian}{angharmonic}{--}{angjac}
\notationrow{}{L,\,\chi,\,f_{\partial}}{Transverse coordinate radius $|v_i|$ and weights for the interior and boundary of a disk}{angweights}
\notationrow{}{Y_a,\,Z_L,\,q_\alpha,\,E_L}{Axial gradients, gradient of $L$, model squared length of this gradient and its error}{angradial}
\notationrow{}{E_{\rm ang}(d_*)}{Points in $B_1(p)$ with normalized deficit at least $d_*$}{anglarge}
\notationrow{}{E_m,\,K_m}{Dyadic layer of small deficits and a compact subset of that layer}{anglayers}
\chaptergap
\notationrow{\ref{ch:directional-comparison}}{\mathrm{MCP}(0,s)}{Measure contraction with exponent $s$, along minimizing segments from a fixed point}{mcp}
\notationpages{}{\Lt_\mu d_p}{Measure-valued Laplacian of the distance to $p$ for $\myd\mu=w\,\myd x$}{weighted}{--}{weightedlap}
\notationrow{}{L_w,\,\Gamma(u)}{Weighted generator $w^{-1}(wu^\prime)^\prime$ and energy density $|u^\prime|^2$}{generator}
\notationrow{}{V,\,\sigma}{Logarithm of the circle density and singular probability measure in its second derivative}{circleweight}
\end{chapterlist}

\begin{chapterlist}{20}{Notation for Chapters 20--22}{1.18}
\notationrow{\ref{ch:alexandrov}}{Q,\,\operatorname{Susp}(Q)}{Cayley plane with $\min\sec=1$ and its spherical suspension}{caymodel}
\notationrow{}{X_k,\,O}{Product $\R^k\times C(Q)$ and base point $(0,o)$ on its axis}{cayprod}
\notationrow{}{\mathcal B,\,\delta_i^{\rm GH}(r)}{Pointed closed unit ball and its distance from the model after rescaling by $r^{-1}$}{cayerror}
\notationrow{}{a\perp b,\,L_a}{$d_Q(a,b)=\pi/2$ and the projective line of points perpendicular to $a$}{cayline}
\notationrow{}{(\cdot,\cdot)_J,\,P_a(t,u)}{Jordan trace inner product and point at time $t$ on the geodesic from $a$ with initial velocity $u$}{cayline}
\notationrow{}{\pi_a,\,H_b,\,A_{b'b}}{Hopf map to $L_a$, eight-plane over $b$, and normalized orthogonal projection from $H_b$ to $H_{b'}$}{cayhopf}
\notationrow{}{m,\,\rho,\,\ell_\rho}{Realizing measure, its density on a smooth region and the logarithm of that density}{caydensity}
\notationrow{}{G_i,\,\widehat G_i,\,D_i}{Gram matrix of lifted gradients, lift of the limiting Gram matrix and difference $\widehat G_i-G_i$}{caygram}
\notationpages{}{\mathcal D_1,\,\mathcal D_2}{Positive semidefinite measures on bivectors from the Gram matrices and Lie brackets}{caydefects}{--}{caybracket}
\notationrow{}{\mathcal F_i(p)}{Farthest set at distance $\pi/2$ from $p$ in the link $Z_i$}{cayfar}
\notationrow{}{b_y}{Busemann function $\lim_{t\to\infty}(t-d(\cdot,\gamma_y(t)))$ for the chosen ray to $y$}{caybuse}
\notationrow{}{T_a}{Closed totally convex set without intrinsic boundary whose endpoints at infinity form $L_a$}{cayta}
\notationrow{}{D,\,h,\,E_{>t}}{$\{b_a\le1\}$, supremum of the $b_y$ over $L_a$ and the part of $E$ where $h>t$}{cayta}
\notationrow{}{A,\,A_\infty}{Distances to seventeen fixed rays and the corresponding map on the cone at infinity}{caypolar}
\notationrow{}{(s,\Psi),\,V,\,F}{Modified polar coordinates, the region of the product decomposition and its compact fiber}{caybundle}
\notationrow{}{Y_{\rm man}}{Points of $Y$ with a neighborhood homeomorphic to $\R^n$}{caymanifold}
\notationrow{}{\beta,\,c_\beta}{Busemann function of a ray ending at $a$ and its constant value on $T_a$}{caycal}
\notationrow{}{\mathcal U(\gamma)}{Parameters of arcs at infinity realized by calibrated quadrants with fixed base ray $\gamma$}{cayquad}
\notationrow{}{f_a,\,\Pi_a}{Distance and nearest-point projection to $T_a$}{cayfa}
\notationrow{}{S,\,d_S}{Intersection of all $T_a$ and distance to the intersection}{caysoul}
\notationrow{}{W,\,f}{Space of unit normal directions at $s\in S$ and endpoint map $W\to Q$}{caynormal}
\notationrow{}{K_a,\,g_x}{Fiber over $a$ and endpoint of a lifted arc of length $\pi/2$ starting at $x\in K_a$}{caylift}
\notationrow{}{M_\eps}{Approximating hypersurface $F(x)+|z|^2/\eps^2=1$ with $z\in\R^2$}{convex}
\chaptergap
\notationrow{\ref{ch:cone-links}}{b_\eps,\,f_\eps}{Cutoff from $1$ to $\alpha$ and smoothed warping function $\int_0^t b_\eps(s)\cos s\,\myd s$}{smoothlink}
\notationrow{}{S^\ell_\alpha}{Round $\ell$-sphere of radius $\alpha$}{roundsphere}
\chaptergap
\notationrow{\ref{ch:published-results}}{\mathcal O,\,\beta_{\mathrm{orb}}}{Singular orbit with induced distance comparable in suitable coordinates to $|s-t|^{1/(1+\beta_{\mathrm{orb}})}$}{orbit}
\notationrow{}{D_p(r)}{Ambient diameter $\diam_M\partial B_r(p)$ of a distance sphere}{sphere}
\end{chapterlist}

\chapter*{Introduction}\label{intro}
\markboth{Introduction}{Introduction}
On a smooth Riemannian manifold the rescaled spaces $(M,r^{-1}d,x)$ converge to the Euclidean tangent space $T_xM$ as $r\downarrow0$. The exponential map relates the two spaces at positive scales as well. Given any $\eps>0$, it identifies a sufficiently small ball about the origin in $T_xM$ with a neighborhood of $x$ by a $(1+\eps)$-bi-Lipschitz diffeomorphism. How much of this relation between a point and its neighborhoods survives passage to a limit of manifolds?

We consider pointed Gromov--Hausdorff limits
$$
 (M_i^n,g_i,p_i)\pGH (X,d,p),\qquad \Ric_{g_i}\geq-\lambda g_i ,
$$
where the manifolds are complete, connected and without boundary, and $\lambda\geq0$ is fixed. After passing to a subsequence we may also take a measured limit. In a common isometric realization we have local weak convergence
$$
 \nu_i=\frac{\vol_{g_i}}{\vol_{g_i}(B_1(p_i))}\longrightarrow\nu .
$$
A tangent at $x$ is a pointed limit of $(X,r^{-1}d,x)$ along a sequence $r\downarrow0$. Write $\reg_j$ for the set of points at which every tangent is isometric to $\R^j$. If $X$ has more than one point, there is a unique $k$ for which $\nu(X\setminus\reg_k)=0$ \cite[Theorem~1.18]{ColdingNaberHolder}.

Can one construct almost isometric coordinates around a point of $\reg_k$? To see the difficulty, fix $x\in\reg_k$. For small $r$ one can compare $B_r(x)$ with a Euclidean ball of radius $r$ up to an additive error $o(r)$ in distances. Two points of $B_r(x)$ may be much closer to each other than this error. A bi-Lipschitz chart must control their \emph{relative} distance error as well. This requires a single choice of coordinates that works at every smaller scale.

A second question concerns the size of the singular set $\sing=X\setminus\reg$, where $\reg=\bigcup_j\reg_j$. Why ask for more than $\nu(\sing)=0$? Suppose we want to extend an integral estimate across a compact subset of $\sing$. A cutoff that changes from zero to one over a distance $r$ introduces a factor of order $r^{-1}$ on differentiation. To control the resulting error we need to know how rapidly the measure of the transition region tends to zero.

Here the choice of measure matters. If $\inf_i\vol_{g_i}(B_1(p_i))>0$, we call the sequence \emph{noncollapsed}. In this case the unnormalized volumes converge to $\HH^n$ \cite{CheegerColdingI}. If the unit volumes tend to zero, the normalization retains information about the distribution of volume that may depend on the approximating sequence. Does a bound on the size of the singular set with respect to $\nu$ then give a comparable bound with respect to $\HH^k$?

The principal sources are Cheeger and Colding's work on almost rigidity of warped products \cite{CheegerColdingWarped}, their trilogy on Ricci limit spaces \cite{CheegerColdingI,CheegerColdingII,CheegerColdingIII} and Naber's survey \cite{NaberQuestions}. We also study questions suggested by their examples and remarks.

The \hyperref[guide]{chapter guide} lists the questions. The \hyperref[source-index]{index by source} compares our formulations with the original questions and records later results. Part~I includes alternative proofs and examples. Part~II treats smooth approximation of links of tangent cones. The final chapter recalls published work.

\begingroup
\newcommand{\guideheading}[1]{\section*{#1}\markboth{Introduction}{Questions by chapter}}
\newcommand{\guidequestion}[2]{%
  \par\addvspace{8pt}\noindent
  \hyperref[ch:#1]{\textbf{Chapter~\ref*{ch:#1}}\enspace{\small(p.~\pageref*{ch:#1})}}%
  \quad #2\par}
\hypersetup{bookmarksdepth=1}
\clearpage
\phantomsection\label{guide}
\pdfbookmark[1]{Questions by chapter}{intro-guide}
\markboth{Introduction}{Questions by chapter}
\thispagestyle{plain}
\begin{center}
{\large\bfseries Questions by chapter}
\end{center}

\guideheading{Tangent cones and regular dimension}
\guidequestion{tangent-topology}{In a noncollapsed limit, must the set of points admitting two nonhomeomorphic tangent cones have Hausdorff dimension at most $n-5$? \cite[Conjecture~2.9]{NaberQuestions} The same example also tests Conjecture~2.16.}

\guidequestion{nested-strata}{Can the stratum $\sing^j$ be covered by countably many bi-H\"older images of $j$-balls on which every tangent splits $\R^j$? \cite[Conjecture~2.15]{NaberQuestions}}

\guidequestion{measure-codimension}{Does $\sing$ have codimension at least one with respect to every renormalized limit measure, even under collapse? \cite[p.~412]{CheegerColdingI}, \cite[p.~16]{CheegerColdingII}}

\guidequestion{regular-dimension}{Must every regular point have the essential dimension $k$, even when $k$ differs from the Hausdorff dimension of the limit?}

\guideheading{Volumes along a minimizing geodesic}
Let $\gamma:(-2,2)\to X$ be a unit-speed minimizing geodesic. For $-1<s,t<1$ set
$$
 Q_r(s,t)=\frac{\nu(B_r(\gamma(s)))}{\nu(B_r(\gamma(t)))}.
$$
The first part of \cite[Conjecture~3.3]{NaberQuestions} suggests a uniform rate. We measure the deviation from one. The second part fixes the two centers.

\guidequestion{volume-variation}{Is there a constant $C(n,\lambda)$ such that $|\log Q_r(s,t)|\leq C|s-t|$ for all $s,t\in(-1,1)$ and all $0<r<r_0(n,\lambda)$?}

\guidequestion{volume-density}{Under noncollapse, does $Q_r(s,t)$ tend to one as $r\downarrow0$ for each fixed pair of interior points?}

\guideheading{Smooth metrics and distance functions}
The next three questions concern noncollapsed spaces of dimension $n\geq2$.

\guidequestion{smooth-metrics}{Can one choose a smooth structure and a Riemannian metric on the region in \cite[Theorem~5.14 and Remark~5.15]{CheegerColdingI} so that its Riemannian distance is bi-Lipschitz equivalent to the restricted distance? We use estimates from \cite{OpenAICharts} to obtain distortion tending to one.}

\guidequestion{manifold-region}{After deleting a closed set of Hausdorff codimension at least two disjoint from the regular set, is the complement with its restricted distance bi-Lipschitz to a smooth manifold with its Riemannian distance? \cite[Open Problem~2.2]{NaberQuestions}}

\guidequestion{sphere-stability}{For closed connected manifolds with $\Ric\geq(n-1)g$, does almost maximal volume force a diffeomorphism to the unit sphere with both Lipschitz constants tending to one as the volume tends to its maximum? Compare \cite[p.~412]{CheegerColdingI}.}

\guidequestion{terminal-point}{If the centered distance from $p$ has a linear first-order approximation at $q$, must a minimizer extend past $q$? We illustrate \cite[Remark~2.12]{CheegerColdingI} at a conjugate cut point.}

\clearpage
\guideheading{Curvature, measure and local topology}

\guidequestion{curvature-measures}{Under noncollapse, must the singular part of a weak limit of $\Scal_{g_i}\,\myd\vol_{g_i}$ be carried by the union of a countably rectifiable hypersurface and $\sing$? \cite[Conjecture~2.20]{NaberQuestions}}

\guidequestion{curvature-integral}{On a complete smooth $n$-manifold without boundary, do $\Ric_g\geq-\lambda g$ and $\vol_g B_1(p)\geq v>0$ bound the mean scalar curvature of $B_1(p)$ by $C(n,\lambda,v)$? \cite[Conjecture~2.18]{NaberQuestions}}

\guidequestion{spherical-content}{Under collapse to a singular limit of Hausdorff dimension $k$, must the spherical $k$-contents of balls of fixed radius about converging centers tend to the content of the limit ball? Compare \cite[pp.~15, 23]{CheegerColdingII}.}

\guidequestion{small-fibers}{Under noncollapse, can all tangents split $\R^{n-2}$ while the nonmanifold set has positive $\HH^{n-2}$ measure? We build on Nifa's counterexamples \cite{NifaHomology,NifaTopological}. Must small balls at regular points be topological balls?}

\guideheading{Analysis, splitting and quantitative stratification}
\guidequestion{exterior-derivative}{When is the exterior derivative on Lipschitz test forms closable from $L^p$ to $L^q$ on every Ricci limit? For $p=q$, which ranges can occur together? This concerns one aspect of \cite[Remark~6.5]{CheegerColdingIII}.}

\guidequestion{oscillation}{Can the constant in the segment inequality be reduced in the corresponding Poincar\'e inequality when the base point must belong to the set over which one averages? \cite[p.~46]{CheegerColdingIII}}

\guidequestion{line-factors}{Without a curvature assumption, what metric criterion detects whether a given line splits off as a Euclidean factor?}

\guidequestion{angle-deficits}{For $n\ge2$, $\HH^n(B_1(p))\ge v>0$ and $0<\eps\le1$, is $\HH^{n-2}(\sing^{n-2}_\eps\cap B_1(p))\leq C(n,\lambda,v)/\eps$? Are the new layers $\sing^{n-2}_{\eps/2}\setminus\sing^{n-2}_\eps$ summable with weight $\eps=2^{-j}$? The uniform bounds use the proposed Theorem~\ref{ya:main}.}

\guidequestion{directional-comparison}{How can a weighted interval or circle satisfy measure contraction and distance Laplacian comparison with quadratic energy, yet violate every Bochner lower bound?}

\guidequestion{alexandrov}{Can every Alexandrov space of curvature at least $H$ be approximated by smooth manifolds of a fixed dimension with sectional curvature bounded below by $c(X)H>-\infty$? Theorem~\ref{cay:main} gives a proposed counterexample.}

\guideheading{Partial results and earlier work}
\guidequestion{cone-links}{For a noncollapsed tangent cone, can smooth $(n-1)$-manifolds with a uniform Ricci lower bound approximate its link without collapse? This specializes the discussion in \cite[p.~191]{CheegerColdingWarped}.}

\guidequestion{published-results}{What is known about regular dimension, topology, two-sided bounds and limits at infinity? Which synthetic curvature hypothesis gives isometric splitting?}

\clearpage
\phantomsection\label{source-index}
\pdfbookmark[1]{Questions by source}{intro-source-index}
\markboth{Introduction}{Questions by source}
\thispagestyle{plain}
\newcommand{\sourceentry}[2]{\par\addvspace{7pt}\noindent\textbf{#1.}\enspace #2\par}
\newcommand{\sourcetitle}[1]{\par\addvspace{12pt}\noindent{\normalsize\bfseries #1}\par\nobreak}
\newcommand{\sourcepage}[2]{\clearpage\pdfbookmark[2]{#1}{#2}%
  \markboth{Introduction}{Questions by source}%
  \begin{center}{\large\bfseries #1}\end{center}}
\newcommand{\earliersection}[1]{\hyperref[earlier:#1]{\S\ref*{earlier:#1}}}
\begin{center}{\large\bfseries Questions by source}\end{center}
\small
\noindent Page numbers below refer to the original papers. We distinguish numbered conjectures from questions suggested by examples or remarks. For a broader research direction we specify which formulation is treated here. The last two pages of this index cover all twelve numbered problems and conjectures in Naber's survey, together with his proposed Corollary~2.23.

\sourcetitle{Cheeger and Colding on warped products \cite{CheegerColdingWarped}}

\sourceentry{Transverse spaces (p.~191)}{What can one require of the transverse space in an almost warped product? For links of noncollapsed tangent cones, \chapref{cone-links} discusses smooth approximation for three-dimensional limits and for products with a two-dimensional cone.}

\sourceentry{Limits at infinity (p.~234)}{Can the limit in (7.10), based at a moving point and rescaled by the distance sphere diameter, depend on the subsequence? It can, even for sublinear diameter growth as in Theorem~7.11. See \earliersection{infinity}.}

\sourcetitle{Cheeger and Colding, Structure I \cite{CheegerColdingI}}

\sourceentry{Dimension and regularity (p.~408)}{Must $\dim_{\HH}X$ be an integer? If it is an integer $m$, must $\reg=\reg_m$? Both assertions can fail under collapse (\earliersection{dimension}). \chapref{regular-dimension} considers the equality $\reg=\reg_k$ for the essential dimension $k$.}

\sourceentry{Size of the singular set (pp.~408, 412)}{Must $\sing$ have codimension at least one? Its Hausdorff dimension can equal that of $X$ (\earliersection{dimension}). \chapref{measure-codimension} gives a proposed proof for renormalized measures. If the natural measures on p.~408 include locally finite Hausdorff measure in the Hausdorff dimension, even nullity can fail. In \chapref{spherical-content} the locally finite measure $\HH^4$ gives positive mass both to the smooth region and to the singular axis. Nevertheless $\nu(\sing)=0$.}

\sourceentry{Poles and splitting (pp.~409--410)}{Must a limit be polar? Must a Euclidean factor present in one tangent occur in every tangent at that point? See \earliersection{topology} for collapsed counterexamples to both questions. For splitting under noncollapse see \chapref{tangent-topology}.}

\sourceentry{Volume comparison (p.~419, Conjecture~1.34)}{For $m=\dim_{\HH}X$, does $\HH^m$ satisfy Bishop--Gromov comparison for some model dimension between $m$ and $n$ at curvature $-1$? Page~410 singles out $n$. The example in \earliersection{dimension} rules out every such choice.}

\sourceentry{Geodesic extension (p.~422, Remark~2.12)}{Does infinitesimal splitting for a distance function guarantee extension of a minimizing segment? \chapref{terminal-point} treats a linear blow-up at a conjugate cut point.}

\sourceentry{Almost regular sets (pp.~410, 413, 428)}{Under collapse, must the $\eps$-regular set have interior? For every sufficiently small $\eps>0$, must one component of that interior contain the $\delta$-regular set for some $\delta>0$? Both can fail. See \earliersection{topology}.}

\sourceentry{Connectedness and isometries (pp.~408, 413)}{Is the regular set connected? Is the isometry group a Lie group even in the collapsed case? Both answers are affirmative. See \earliersection{dimension} and \cite[pp.~17, 29--30]{CheegerColdingII} for the connection with almost regular sets.}

\sourcepage{Topology and analysis in the structure papers}{intro-structure}
\sourcetitle{Cheeger and Colding, Structure I \cite{CheegerColdingI}, continued}

\sourceentry{Coordinates and spheres (pp.~411--412, 435)}{Can one choose the parametrization in Remark~5.15 to be bi-Lipschitz? Using analytic estimates from \cite{OpenAICharts}, Theorem~\ref{almost:flat} gives local charts with distortion tending to one. Theorem~\ref{almost:global} uses these charts to construct a smooth metric on an open set containing every regular point. In \chapref{sphere-stability} the same local result is used with the round sphere as a prescribed target.}

\sourceentry{Topology (pp.~413--414, 434--435)}{Must the interior of $X\setminus\sing^{n-4}$ be a manifold (Conjecture~0.7)? Nifa's examples \cite{NifaHomology,NifaTopological} give a negative answer. \chapref{small-fibers} studies the splitting of tangents and a weaker estimate for maps with small fibers.}

\sourceentry{Two-sided bounds (p.~414, Conjecture~0.8)}{For noncollapsed limits with $|\Ric_{g_i}|\le n-1$, must $\sing\subseteq\sing^{n-4}$ and $\HH^{n-4}(\sing^{n-4})<\infty$? \earliersection{infinity} distinguishes local from global finiteness.}

\sourceentry{Approximation (p.~470)}{Can one choose a finite dimension and a finite lower sectional curvature bound for each Alexandrov space? \chapref{alexandrov} proposes a negative answer for the spherical suspension of the Cayley plane, allowing collapse in any fixed dimension.}

\sourceentry{Synthetic and Finsler geometry (pp.~471--477)}{How can one derive splitting and almost splitting from synthetic hypotheses? See \earliersection{synthetic} for the $\RCD$ theory. The Finsler question on p.~477 is broader. We study two related problems, a metric criterion for a given line in \chapref{line-factors} and the failure of Bochner bounds under measure contraction in \chapref{directional-comparison}.}

\sourcetitle{Cheeger and Colding, Structure II \cite{CheegerColdingII}}

\sourceentry{Dimension and topology (pp.~13--16)}{Can local Hausdorff dimension vary? Can $\sing$ have larger Hausdorff dimension than $\reg$? Both occur in \earliersection{dimension}. Does one Euclidean tangent imply regularity? Are almost all points locally Euclidean in the topological sense? See \earliersection{topology} and the discussion of Problem~3.4 below.}

\sourceentry{Contents and intervals (pp.~15, 23--24, 32--33)}{For singular targets \chapref{spherical-content} compares ball contents with the content of the limit ball. Theorem~1.40 uses volume on a smooth target. Can a higher-dimensional limit have an open subset isometric to an interval? See \earliersection{dimension}.}

\sourcetitle{Cheeger and Colding, Structure III \cite{CheegerColdingIII}}

\sourceentry{Dimension and constants (pp.~37, 46)}{Can rectifiable pieces of different dimensions carry positive limit measure? See \earliersection{dimension}. Can one lower the coefficient in the base point Poincar\'e inequality deduced from the segment inequality? \chapref{oscillation} fixes the segment constant and distinguishes one scale from all scales. The dimension and curvature bound may vary.}

\sourceentry{Differential forms (p.~63, Remark~6.5)}{Which hypotheses give an a priori estimate for forms on rectifiable spaces? \chapref{exterior-derivative} treats closability for Lipschitz test forms on Ricci limits. The general estimate and the universal range for one-forms with input exponent $1\le p<2$ are not settled here. Spectral convergence is a different issue. The same paper already describes a failure for two-forms on p.~41.}

\sourcepage{Naber on noncollapsed limits}{intro-naber-noncollapsed}
\noindent We follow the numbering in \cite[pp.~3--7]{NaberQuestions}. Here the approximating $n$-manifolds have a uniform lower Ricci bound and a uniform positive lower bound for the volumes of the unit balls at their base points.

\sourcetitle{Manifolds and tangent cones}

\sourceentry{Open Problem 2.2}{Is the complement of a set of codimension at least two bi-Lipschitz to a manifold? For local charts see \cite{OpenAICharts}. In \chapref{manifold-region} the identity from the restricted metric to a smooth length metric is $L$-bi-Lipschitz for each prescribed $L>1$. The exceptional set may depend on $L$.}

\sourceentry{Conjecture 2.4}{Can one always obtain a topological manifold by removing a set of Hausdorff codimension at least three? Nifa gave counterexamples. In the examples of Theorem~\ref{topology:main}, every tangent splits $\R^{n-2}$, yet the nonmanifold set has positive $\HH^{n-2}$ measure.}

\sourceentry{Conjecture 2.7}{Must the set of points with nonisometric tangents have Hausdorff dimension at most $n-3$? The example of Hu, Huang and Liu below gives a set of dimension one, exceeding the proposed bound of zero. Vanishing $\HH^{n-2}$ measure alone would still allow this.}

\sourceentry{Conjecture 2.9}{If one asks for nonhomeomorphic tangents, is the bound $n-5$? \chapref{tangent-topology} proposes a counterexample using local homology to distinguish the two tangents. Different splitting ranks alone do not distinguish their topologies.}

\sourcetitle{The quantifiers in the stratification}

\sourceentry{Conjecture 2.15}{Can countably many bi-H\"older images of $j$-balls cover $\sing^j$ with every tangent on the images splitting $\R^j$? The answer is no for $j=1$ (\chapref{nested-strata}). Splitting can fail even on $\sing^1\setminus\sing^0$ \cite{HuHuangLiu}. We do not settle the general covering question without the splitting condition.}

\sourceentry{Conjecture 2.16}{Does the set where \emph{some} tangent fails to split $\R^{j+1}$ have Hausdorff dimension at most $j$? The classical stratum requires failure for \emph{every} tangent. Theorem~\ref{nonhomeomorphic:main} gives an obstruction at $j=n-5$ for $n\ge5$.}

\smallskip
In their preprint Hu, Huang and Liu \cite[Theorem~1.1]{HuHuangLiu} construct a noncollapsed three-dimensional limit with a Cantor set of Hausdorff dimension one and zero $\HH^1$ measure. At every point of the set one tangent splits a line and another splits no line. This contradicts Conjecture~2.16 for $j=0$ and Conjecture~2.7. Both tangents are homeomorphic to $\R^3$. Taking products with flat tori gives the same obstruction in dimension $n$ at $j=n-3$ \cite[Corollary~9.1]{HuHuangLiu}.

\sourcetitle{Scalar curvature}

\sourceentry{Conjecture 2.18}{Does a volume lower bound on a unit ball bound its mean scalar curvature? \chapref{curvature-integral} gives a proposed proof with the same center in both bounds. A volume bound at a distant center does not suffice.}

\sourceentry{Conjecture 2.20}{Must scalar curvature measures converge to the proposed three terms? In \chapref{curvature-measures} they converge to a singular continuous measure on the regular set. This disproves the decomposition. Whether the limit metric determines the measure for all such sequences is a separate question.}

\sourceentry{Proposed Corollary 2.23}{Does the top quantitative stratum satisfy the $C/\eps$ bound and dyadic summability? \chapref{angle-deficits} reverses the printed differences to count new points. Theorem~\ref{angle-deficits:first} bounds both quantities by the angle integral. Theorem~\ref{angle:sharp} gives sharpness. The uniform bound in Theorem~\ref{angle:total} uses the proposed Theorem~\ref{ya:main}.}

\sourcepage{Naber on collapse and volume}{intro-naber-collapsed}
\noindent In \cite[pp.~7--8]{NaberQuestions}, the rectifiable dimension $k$ is characterized by $\nu(X\setminus\reg_k)=0$. The dimension of the approximating manifolds can be larger than $k$.

\sourceentry{Open Problem 3.2}{Must $\dim_{\HH}X=k$? In the examples of Pan and Wei \cite{PanWei}, the regular region is two-dimensional, while the singular orbit can have Hausdorff dimension greater than two. See \earliersection{dimension}.}

\sourcetitle{Two questions along a minimizing geodesic}

\sourceentry{Conjecture 3.3(1)}{Is the volume ratio $Q_r(s,t)$ Lipschitz in the sense that $|Q_r(s,t)-1|\le C|s-t|$ uniformly at small radii? The printed inequality omits the subtraction of one and fails already at $s=t$. \chapref{volume-variation} treats the variation and exhibits the obstruction to any uniform exponent greater than $1/2$.}

\sourceentry{Conjecture 3.3(2)}{Under noncollapse, must $Q_r(s,t)$ tend to one for each pair of fixed interior points? \chapref{volume-density} gives a proposed proof of constancy of the limiting density. This question concerns the limit in $r$, whereas the first asks for a rate uniform in $r$.}

\sourcetitle{Topology of the regular region}

\phantomsection\label{open-manifold-history}\sourceentry{Open Problem 3.4}{When the unit ball volumes collapse, must there be an open set of full $\nu$ measure homeomorphic to a $k$-manifold? This is the topological reading of the neighborhood question in \cite[p.~13]{CheegerColdingII}. The answer depends on $k$.}

\smallskip
If $k=1$, the limit is a line, ray, circle or compact interval \cite{HondaLow}. A single point of $\reg_1$ suffices \cite{Chen}. The interior contains $\reg_1$. For $k=2$, the preprint of Bru\`e and Deng \cite[Theorem~1.3 and \S\,12.5]{BrueDeng} gives a topological surface with possible boundary. To see that its interior has full measure, fix a point $x$. For almost every $y$, a minimizing segment from $x$ extends through $y$ and contains a regular point strictly between $x$ and $y$. By the geodesic dichotomy its whole interior is regular. Hence $y$ is an interior point of the surface \cite[Proposition~2.27, Theorem~3.3 and Corollary~6.17]{BrueDeng}.

\smallskip
For every $k\ge3$, Shengxuan Zhou constructs a sequence of $(k+2)$-manifolds collapsing to a space $X$ of essential dimension $k$. His preprint \cite[Theorem~1.1]{ZhouHoles} shows that, for each nonempty open subset $U\subset X$, the following map has infinitely generated image
$$
 H_{k-1}(U;\Z)\longrightarrow H_{k-1}(X;\Z).
$$
A coordinate ball would have trivial homology in this degree. Thus there is no nonempty open manifold region. This settles the case $k=3$ left by the four-dimensional example of Hupp, Naber and Wang in \earliersection{topology}.

\smallskip
For $k\ge6$, a second preprint of Zhou \cite[Theorem~1.2]{ZhouBubbles} obtains the same obstruction in degree three with all metrics defined on a single smooth manifold of the form $M^k\times S^2$.

\sourcetitle{The scalar curvature integral without noncollapse}

\sourceentry{Conjecture 3.5}{Does $\Ric_g\ge-\lambda g$ alone imply $\int_{B_1(p)}\Scal_g\,\myd\vol_g\le C(n,\lambda)$? This asks for the integral itself. In a preprint Xu \cite[Theorem~4.2 and Proposition~4.3]{XuCollapse} constructs metrics on $S^3$ of positive Ricci curvature with diameter below $1/2$, volume tending to zero and total scalar curvature tending to infinity. Each unit ball is the entire sphere. The mean diverges as well. The volume hypothesis in Conjecture~2.18 excludes this sequence.}

\hypersetup{bookmarksdepth=0}
\endgroup
\mainmatter

\monographheading{Part I. Results, alternative proofs and examples}
\chapter{Nonhomeomorphic tangent cones along a Cantor set}\label{ch:tangent-topology}

\section{The exceptional set}

Write $N_{\rm top}(X)$ for the points admitting two tangent cones which are not homeomorphic. Naber \cite[Conjecture 2.9]{NaberQuestions} asked whether $\dim_{\HH} N_{\rm top}\le n-5$ for noncollapsed Ricci limits. In dimension five the conjectured bound is zero. We construct a set of dimension one on which the local homology of the tangent cone depends on the sequence of scales.

		\begin{maintheorem}\label{nonhomeomorphic:main}
\notationanchor{link}There is a pointed noncollapsed limit $X^5$ of complete smooth five-manifolds with $\Ric\ge0$. The limit contains a compact Cantor set $E$ with $\dim_{\HH} E=1$ and $\HH^1(E)=0$. At every point of $E$ there are tangent cones
$$
 C(Y),\qquad \R\times C(S^3_a),
$$
where $0<a<1$, $S^3_a$ is the round sphere of radius $a$, and $Y$ is the smooth double of the disk bundle of the Hopf complex line over $S^2$. In particular $H_2(Y;\Z)=\Z^2$.
		\end{maintheorem}

The second cone is homeomorphic to $\R^5$. The local homology of the first at the vertex in degree three is $\widetilde H_2(Y;\Z)$, so these two cones differ topologically. Products with $\R^{n-5}$ give $\dim_{\HH}N_{\rm top}\ge n-4$ for $n\ge5$. Indeed the local homology shifts by $n-5$ degrees and the product dimension lower bound follows from the measures constructed below. The first cone does not split a line, since its smooth link will have Ricci curvature strictly greater than three. Thus the all-tangents splitting hypothesis of \cite[Theorem 1.4(ii)]{BruePigatiSemola} does not hold on $E$.

Colding and Naber \cite[Theorems~1.2 and~1.3]{ColdingNaberCones} constructed examples of varying splitting rank and of distinct tangent cone topologies at a single point. See also Reiser \cite{Rei} for constructions with core metrics. The row of centers, the two radial transitions and the final conformal interpolation below follow the strategy of Hu, Huang and Liu \cite[Sections 2--6]{HuHuangLiu}. Their three-dimensional example changes splitting rank while keeping both cones homeomorphic to Euclidean space. To obtain a topological change we use two Hopf disk bundles in the link. An important feature of the four transverse dimensions is that the axial metric coefficient can recover with an integrable derivative. This allows the number of centers to be chosen \emph{after} both radial transition lengths are fixed.

Here is the order of the construction. At each generation a row with $m$ holes has a fixed outer size and spacing proportional to $1/m$. Its exterior and its holes are joined to nearly fixed cones by two changes of link metric. The ratios of radii needed for these changes may be very large. They are chosen before $m$. At the spacing scale the row approaches the product cone, whereas well inside the individual holes one sees the cone with nontrivial local homology. The last choice of $m$ compensates for the radial losses in the dimension estimate.

\section{Metrics with Hopf orbits}

\notationanchor{hopf}Take the standard left invariant coframe $\sigma_1,\sigma_2,\sigma_3$ on $S^3$ with round metric of curvature one and Hopf direction dual to $\sigma_3$. The circle has period $2\pi$. Write
$$
 g(f,h)=f^2(\sigma_1^2+\sigma_2^2)+h^2\sigma_3^2 .
$$
For a two-dimensional base $(B,g_B)$ use $g=g_B+g(f,h)$. On an axis with normal distance $w$, an even smooth positive $f$ and an odd smooth $h$ with $h_w=1$ at zero extend the metric over the zero section of the Hopf disk bundle, provided the base longitudinal coefficient is even. Indeed $\sigma_3$ is the circle connection and the other two squares sum to a pullback from $S^2$. In a local trivialization the term $\myd w^2+w^2(d\phi+\alpha)^2$ is smooth in the two Cartesian fiber coordinates, as are the higher even corrections.

\notationanchor{orbital}The base Ricci tensor and the two orbit eigenvalues are
\begin{align}
 \Ric_B^{\,g}&=K_B g_B-2f^{-1}\hess_B f-h^{-1}\hess_B h,\label{nonhomeomorphic:base}\\
 R_f&=\frac4{f^2}-\frac{2h^2}{f^4}
 -\frac{\Delta f}{f}-\frac{|df|^2}{f^2}
 -\frac{\ip{df}{dh}}{fh},\label{nonhomeomorphic:rf}\\
 R_h&=\frac{2h^2}{f^4}-\frac{\Delta h}{h}
 -2\frac{\ip{df}{dh}}{fh}.\label{nonhomeomorphic:rh}
\end{align}
Derivatives are on $B$. To check these identities, in an orthonormal orbit frame the cyclic bracket coefficients are $2/h,2/h,2h/f^2$. The intrinsic Ricci eigenvalues are one half of the square of each bracket coefficient minus one half of the square of the difference of the other two. For a base unit vector $v$ the shape operator is diagonal with entries $v\log f,v\log f,v\log h$. The mixed sectional curvatures are $-\hess_B f(v,v)/f$ and $-\hess_B h(v,v)/h$. Substitution in the Gauss equation gives \eqref{nonhomeomorphic:base}--\eqref{nonhomeomorphic:rh}. The base-orbit terms vanish since the orbit shape operators have constant trace and zero orbit divergence, as is also seen in this bracket frame.

\subsection{A transverse cap}

\notationanchor{profiles}Choose a smooth increasing concave function $h_0$ on the half-line which equals one from some $u_1$ onwards, has $h_0'>0$ and $h_0''<0$ on $(0,u_1)$, and equals $u-cu^3$ near zero with $c>0$. Here increasing permits a constant tail. Such a function is obtained by prescribing $-h_0''$ positive on $(0,u_1)$, linear near zero and flat at the far end, of integral one and first moment one, by dilation. Fix a smooth convex function $L$ vanishing near zero with $L'=1$ near and beyond $u_1$, and $L''$ supported in a compact subinterval of $(0,u_1)$. For small $a>0$ set
$$
 F_{\mathrm{cap}}(u)=1+aL(u),\qquad H_{\mathrm{cap}}(u)=h_0(u)+aL(u).
$$
For $u\ge u_1$ both equal $au+b$ with $b=b(a)>0$. We choose $a$ in a fixed small compact interval $I\subset(0,1)$ with nonempty interior. Constants may depend on this interval.

		\begin{lem}\label{nonhomeomorphic:cap}
With $I$ sufficiently close to zero,
$$
 2F_{\mathrm{cap}}''/F_{\mathrm{cap}}+H_{\mathrm{cap}}''/H_{\mathrm{cap}}\le0,\qquad
 F_{\mathrm{cap}}-uF_{\mathrm{cap}}'\ge c_1,\qquad H_{\mathrm{cap}}-uH_{\mathrm{cap}}'\ge0 .
$$
For the metric $\myd w^2+g(F_{\mathrm{cap}}(w),H_{\mathrm{cap}}(w))$ the two orbit Ricci eigenvalues are at least $c_1/(1+w)^2$ for a fixed $c_1>0$.
		\end{lem}

		\begin{proof}
On the support of $L''$ the strict inequality $h_0''<0$ absorbs the terms containing $aL''$. Elsewhere $F_{\mathrm{cap}}''=0$ and $H_{\mathrm{cap}}''\le0$. In particular $H_{\mathrm{cap}}$ is concave. The second inequality follows from the positive affine intercept and convexity of $F_{\mathrm{cap}}$. On $[0,u_1]$ at $a=0$ the orbit eigenvalues are $4-2h_0^2$ and $2h_0^2-h_0''/h_0$, with strictly positive continuous extensions at zero. The same lower bounds up to a fixed factor hold for all sufficiently small $a$. On the tail both eigenvalues are $2(1-a^2)/(aw+b)^2$. This proves the lemma.
		\end{proof}

\subsection{Links of fixed topology}

For $0<\beta\ll1$ use the homogeneous functions on the first quadrant
$$
 f_0(s,w)=\beta s F_{\mathrm{cap}}(w/(\beta s)),\qquad
 h_1(s,w)=\beta s H_{\mathrm{cap}}(w/(\beta s)).
$$
\notationanchor{meridian}Use $s=U\cos t$, $w=U\sin t$ and write these functions as $U p(t),U k(t)$. On the common tail,
$$
 p(t)=k(t)=a\sin t+b\beta\cos t.
$$
\notationanchor{family}Continue this last formula slightly beyond $\pi/2$. Put $t_*=\pi/2-\arctan(b\beta/a)$. Reflect the profiles about their common maximum $t_*$. Both are constant multiples of $\cos(t-t_*)$ near $t_*$ by the common tail formula, so the reflection is smooth. On $0\le t\le2t_*$ the metric
\begin{equation}\label{nonhomeomorphic:links}
 Y(\beta,a,q)=q^2\myd t^2+g(p(t),qk(t)),\qquad 1-q_0\le q\le1 ,
\end{equation}
is smooth on the fixed double, with the same identity gluing of the two principal orbits. Here $q_0$ is a small fixed positive constant. This follows from the even and odd expansions at the two ends in the distance variable $qt$. Both disk bundles retract to $S^2$. In the Mayer--Vietoris sequence for their double the two groups flanking the middle map
$$
 H_2(S^3)\longrightarrow H_2(S^2)\oplus H_2(S^2)
 \longrightarrow H_2(Y)\longrightarrow H_1(S^3)
$$
vanish, giving the asserted second homology with integer coefficients.

		\begin{lem}\label{nonhomeomorphic:linkslemma}
\notationanchor{linkvolume}The links satisfy $\Ric_Y\ge3g_Y$, strictly for $q<1$. Their volume $V(\beta,a,q)$ tends, as $(\beta,q)\to(0,1)$, to $\vol(S^4)a^3$, with convergence also of the derivative in $a$. Their cones tend in pointed Gromov--Hausdorff distance to $\R\times C(S^3_a)$ if $a$ has a fixed limit, using that limit on the right.
		\end{lem}

		\begin{proof}
When $q=1$ the cone has Euclidean base $(s,w)$ on the first half. For $f_0$, its base Hessian is
$$
 (\beta s)^{-1} F_{\mathrm{cap}}''(u)(dw-\beta u\,\myd s)^2,\qquad u=w/(\beta s),
$$
and the analogous formula holds for $h_1$. Equation \eqref{nonhomeomorphic:base} and Lemma~\ref{nonhomeomorphic:cap} give a nonnegative base tensor. In the region $u\le u_1$, multiplying the orbit eigenvalues by $(\beta s)^2$ gives those of Lemma~\ref{nonhomeomorphic:cap} plus $O(\beta^2)$. Indeed the additional first derivatives are $\beta(F_{\mathrm{cap}}-uF_{\mathrm{cap}}')$ and $\beta(H_{\mathrm{cap}}-uH_{\mathrm{cap}}')$ and the scaled pure second derivatives contribute $\beta^2 u^2 F_{\mathrm{cap}}''$ and $\beta^2 u^2 H_{\mathrm{cap}}''$. The apparent quotients by $H_{\mathrm{cap}}$ stay bounded since $H_{\mathrm{cap}}-uH_{\mathrm{cap}}'=O(u^3)$ near zero. On the affine region both eigenvalues equal $2(1-a^2-b^2\beta^2)/f_0^2$. Thus the orbit eigenvalues on the unit cone slice are bounded below by $c/(\beta+\sin t)^2$ on the first half.

The link's meridional Ricci eigenvalue is $-2p''/p-k''/k$ at $q=1$, hence at least three by the cone formula. At $q<1$ it is divided by $q^2$. The orbit eigenvalues on the link are obtained from \eqref{nonhomeomorphic:rf}--\eqref{nonhomeomorphic:rh} with the single variable $qt$ and profiles $p,qk$. The derivative terms are divided by $q^2$ and the algebraic terms involving $k^2/p^4$ acquire $q^2$. The change is bounded by $C(1-q)/(\beta+\sin t)^2$. On the cap set $u=\tan t/\beta$ and use the smooth even and odd expansions, and on the tail use the sine formula. Choosing $q_0$ small retains a strictly positive cone orbit margin. Reflection treats the other half.

Volume is $2\vol(S^3)q^2\int_0^{t_*}p^2 k\,\myd t$. On the cap of length $O(\beta)$ both profiles are $O(\beta)$ with uniformly bounded $a$ derivatives. On the rest use the explicit tail formula. The moving endpoint contributes $O(\beta)$ to the $a$ derivative since $\partial_a t_*=\beta(b-a\partial_a b)/(a^2+b^2\beta^2)$ and the profiles are bounded. Differentiation and dominated convergence give the volume assertions. On compact subintervals of $(0,\pi)$ the limiting link metric is $\myd t^2+a^2\sin^2t\,g_{S^3}$. The two end strips of width $\eta$ have diameter at most $C(\eta+\beta)$, by moving along meridians and then around one orbit. Truncation at both ends proves link convergence and the metric cone formula gives cone convergence.
		\end{proof}

\section{A row of holes with uniform outer radius}

\notationanchor{rowlink}We construct a metric with exact conical collars around $m$ holes. The estimates in this section are uniform in the positive integer $m$. The small parameter is $\beta$ and $q=1-\beta$. Write $Y_\beta=Y(\beta,a,1-\beta)$, and use the same $a\in I$ throughout a single construction. A collar at the exterior or at a hole is measured in the cone radius of that collar.

		\begin{prop}\label{nonhomeomorphic:row}
\notationanchor{holes}There are constants $R_0>2$, $d_*>0$, $C_*>0$ such that for every sufficiently small $\beta$ and every $m\ge2$ the following holds. Set $\ell=1/(16m)$, $z_j=(j-(m+1)/2)\ell$. A smooth five-dimensional region with $\Ric\ge0$ has the following properties.
\begin{enumerate}
\item It is exactly the cone over $(1-C_*\beta)^2 g_{Y_\beta}$ outside radius $R_0$, where the factor multiplies the link metric. At each $z_j$ it is the cone over $Y_\beta$ for $0<U_j<d_*\ell$, with the vertex omitted.
\item Up to exterior radius $2R_0$ its intrinsic diameter is uniformly bounded. In the central region $|z|\le1/12$, $0\le w\le1/12$, the base metric is within a relative $C\beta$ of $\myd z^2+\myd w^2$. In the part $w\le R\ell$ each orbit radius differs from $aw$ by at most $C_R\beta\ell$. At $w=0$ the Hopf circle collapses.
\item There is also a smooth filling with no holes and the same exterior cone.
\end{enumerate}
The coordinate regions in (2) use $U_j=((z-z_j)^2+w^2)^{1/2}$, including where the actual base metric has an angular reparametrization.
		\end{prop}

\subsection{Profiles used in the half-plane}

On $s>0$, $w\ge0$ set $U=(s^2+w^2)^{1/2}$, $\theta=\arctan(w/s)$ and define
\begin{equation}\label{nonhomeomorphic:profiles}
 f(s,w)=U p(\theta/q),\qquad h(s,w)=U q k(\theta/q).
\end{equation}
Here use the continued sine formula past $t_*$ on the first half, before reflection. It agrees with the reflection near the maximum. The flat base cone calculation is valid up to $\theta=\pi/2$, since on the continued tail $p=k$ and the estimates of Lemma~\ref{nonhomeomorphic:linkslemma} continue unchanged.

We list bounds on these functions, using $D=\beta s+w$. For $P=f,h$,
\begin{align}
 f&\asymp D,\qquad h\asymp w,\qquad h_w/h\ge c/w,\label{nonhomeomorphic:profile1}\\
 0&\le P_s/P\le C\beta/D,\qquad
 |P_{ss}|/P\le C\beta/D^2,\label{nonhomeomorphic:profile2}\\
 2 f^{-1}\hess f+h^{-1}\hess h&\le0 .\label{nonhomeomorphic:profile3}
\end{align}
The Hessians here are flat. Wherever $w\ge c_0s$ for fixed $c_0>0$, for $0\le j\le2$,
\begin{equation}\label{nonhomeomorphic:profile4}
 |\nabla^j(P-aw)|\le C_{c_0}\beta(s+w)^{1-j},\qquad P_{ww}\le0 .
\end{equation}
All expressions with zero denominators are used at $w>0$ and continued when applicable.

To verify these facts, for $P=U v(\theta)$ one has
$$
 P_s=v\cos\theta-v'\sin\theta,\enspace
 P_w=v\sin\theta+v'\cos\theta,\enspace
 \hess P=(v+v'')U^{-1}(-\sin\theta\,\myd s+\cos\theta\,\myd w)^2 .
$$
The base Ricci estimate is \eqref{nonhomeomorphic:profile3}. For $h$ the original $k+k''$ is nonpositive by concavity of $H_{\mathrm{cap}}$. Angular shortening makes $v+v''$ nonpositive as well, so $h_s$ increases from zero and $h_w$ is bounded below by its positive value at $\pi/2$. On the cap $f_s\ge c\beta$ for $q$ sufficiently close to one, by $F_{\mathrm{cap}}-uF_{\mathrm{cap}}'\ge c_1$ and continuity in the scaled variable $\theta/\beta$. For the horizontal derivative we use the bound
\begin{equation}\label{nonhomeomorphic:minor}
 f_w/f\ge -C\beta\,w/D^2 .
\end{equation}
Indeed on the cap before shortening the derivative is $F_{\mathrm{cap}}'\ge0$. In the variable $x=w/(\beta s)$ the normalized profile $f/(\beta s)$ is a smooth even function of $x$ up to the end of the cap with $C^2$ change $O(1-q)$ under shortening. This proves \eqref{nonhomeomorphic:minor}. On the tail $v+v''=(1-q^{-2})v\le0$ for both profiles, so $f_s$ stays positive and $f_w$ is bounded below there. Bounds \eqref{nonhomeomorphic:profile2} follow in the cap from the same scaled variables, with $h/(\beta s)$ odd and its quotient by $x$ uniformly positive and smooth. On the tail $P_s=O(\beta)$ and $|P_{ss}|\le C\beta P/U^2$ by the trigonometric formulas. This proves \eqref{nonhomeomorphic:profile4} too. In particular
$$
 c/w\le 2 f_w/f+h_w/h\le C/w,\qquad
 |f_w|/f\le C/D .
$$

We will substitute $s=B(z)$ in \eqref{nonhomeomorphic:profiles}, with $B>0$ and $|B'|\le C$ uniformly. For the flat base the tensor in \eqref{nonhomeomorphic:base} becomes the pullback of its old value plus
\begin{equation}\label{nonhomeomorphic:bend}
 -B''(2f_s/f+h_s/h)\,\myd z^2 .
\end{equation}
Thus the base stays nonnegative if $B''\le0$. The orbit eigenvalues remain nonnegative in that case. In fact before substitution they are at least $c/D^2$ by the cone calculations. The change of the pure $s$ derivative terms other than $B''$ costs at most $C\beta/D^2$ by \eqref{nonhomeomorphic:profile2} and $|B'|\le C$. Each $-B'' P_s/P$ has the good sign. For general $B''$ the full lower bound is $-C\beta (B'')_+/D$.

\subsection{Placing the cones}

Use the half-plane $(z,w)$ with $w\ge0$. On a half-disk of radius $\ell/4$ about $z_j$ put the exact cone over $Y_\beta$. More explicitly write $z-z_j=U_j\cos\theta$, $w=U_j\sin\theta$ and identify the angular variable with the link's meridional arclength by
$$
 \varphi(\theta)=\theta-(\pi-2qt_*)\eta(\theta),
$$
where $\eta$ is a fixed smooth nondecreasing function zero up to $\pi/6$ and one from $5\pi/6$ onwards. For small $\beta$ this is a diffeomorphism onto $[0,2qt_*]$, within $O(\beta)$ of the identity in every fixed derivative norm. The cone base is $dU_j^2+U_j^2d\varphi^2$. Near either axis end the base is flat and the orbit radii are exactly \eqref{nonhomeomorphic:profiles} with $s=|z-z_j|$. At angles away from both ends the metric coefficients in scale $\ell$ on $\ell/4\le U_j\le\ell/3$ differ from those of
\begin{equation}\label{nonhomeomorphic:prod}
 \myd z^2+\myd w^2+(aw)^2 g_{S^3}
\end{equation}
by $O(\beta)$ in $C^2$. This follows directly from the tail formula.

Choose a smooth positive $B(z)$ equal to $|z-z_j|$ when $\ell/8\le|z-z_j|\le\ell/3$ about the closest center. Fill its minima on $|z-z_j|<\ell/8$, and between consecutive cells decrease its derivative from $1$ to $-1$ monotonically. Past the outer cells decrease the outward derivative to zero, leaving the same constant $b_\ell\asymp\ell$ on both ends. These choices use reflection and a fixed smooth interpolation at unit scale, for instance convolution of the respective piecewise linear corners with an even mollifier of radius $\ell/32$, with the minima rounded around zero. We have $c\ell\le B\le C\ell$, $|B^{(j)}|\le C_j\ell^{1-j}$ and $B''\le0$ except within $\ell/8$ of a center.

Use the flat base and profiles \eqref{nonhomeomorphic:profiles} with $s=B(z)$ outside the half-disks of radius $\ell/3$. Interpolate the base tensors and the two radii from the conical metric to these data on $\ell/4\le U_j\le\ell/3$ by a smooth radial cutoff. In an open region $w\le 4d\ell$ of these gluing annuli the two descriptions coincide for a sufficiently small fixed $d>0$. At all other points in the annuli they differ by $O_d(\beta)$ in $C^2$ in rescaled units. In the planar part with $w\le4d\ell$ every exposed interval has $B''\le0$. Thus the preliminary metric has nonnegative Ricci curvature up to that height, and only an error bounded by $C_d\beta/\ell^2$ on the intermediate strip $d\ell\le w\le 3\ell$. In this strip use the comparison with \eqref{nonhomeomorphic:prod}, including the bounds for derivatives of $B$.

For future use, on the entire punctured half-disk the function $w^2$ satisfies
\begin{equation}\label{nonhomeomorphic:Lw}
 \mathcal C_g w^2:=3\hess_g w^2+(\Delta_g w^2)g\ \ge c g .
\end{equation}
Indeed near the axis the base is flat and the orbit Hessian eigenvalues are $2wf_w/f$, $2wh_w/h$, the former bounded below by $-C\beta$ and the latter positive. The base Hessian has trace two. At angles bounded away from either end rescale by $U_j$ and use $C^2$ closeness to \eqref{nonhomeomorphic:prod}. This also proves the estimate on the gluing annuli.

\subsection{Correction in the transverse variable}

We detail the correction on the long strip since a constant depending on $\log m$ would affect the subsequent choice of scales. Let $p_0(z)$ be an even smooth cutoff, one for $|z|\le1/8$ and zero for $|z|\ge1/4$, between zero and one. In the whole band $1/12\le|z|\le1/3$ the planar profile has $B=b_\ell$. In the following formulas temporarily regard $p_0$ as a constant $p\in[0,1]$ in this band. In the region containing the disks take $p=1$.

Write $x=w/\ell$. Let $\chi(x)$ be zero up to $1$, one from $2$ onwards, smooth and between zero and one. For each orbit radius $P$ just constructed, replace it first by
$$
 P^0=(1-p\chi(x))P+p\chi(x)aw .
$$
This affects only the planar part. Let $\lambda(x)$ be smooth nondecreasing from zero to one on $[d,2d]$, constant off this interval. Choose functions $A_0,Q$ zero up to $d$ by
$$
 A_0'(x)=\lambda(x)x^{-2},\qquad Q''(x)=4\lambda(x)x^{-2}.
$$
Thus $A_0$ and $Q'$ are bounded and $0\le Q\le C_d x$. For a fixed large number $K$ put
\begin{equation}\label{nonhomeomorphic:adjust}
 A=1-K\beta p A_0(x),\qquad \widetilde P=P^0-K\beta p\ell Q(x)
 \quad(P=f,h).
\end{equation}
Change the coefficient of $\myd z^2$ by adding $A^2-1$ to the existing coefficient, leaving the other base coefficients unchanged. Write $\widetilde g$ for the new metric. On the planar base it has the form $\myd w^2+A^2\myd z^2$. Where an angular change or interpolation of the base is present, the base need not have that diagonal form. We account for this on the compact strip below. Choose $K$ before decreasing $\beta$. For $w\ge d\ell$ we have $\ell Q(w/\ell)\le C_d w$. Thus the modified orbit radii stay positive for $w>0$, and $A$ remains close to one, uniformly in $\ell$.

\smallskip
\noindent\textit{The compact strip.}
For $d\le x\le3$, rescale by $\ell$ and measure tensors relative to \eqref{nonhomeomorphic:prod} in these units. The initial data after the first replacement are within $C_d\beta$ in $C^2$ of this model. Where $2d\le x\le3$ the lower Ricci error is at most $C_d\beta$ for $p=1$. On the constant-$B$ band with frozen $p$ it is at most $C_d\beta p$, since the initial data at $p=0$ have nonnegative Ricci and $P^0-P=O_d(\beta p)$ in $C^2$. On $[d,2d]$ the initial Ricci tensor is nonnegative everywhere.

For $p=0$ the correction vanishes. The derivative of the base Ricci tensor in \eqref{nonhomeomorphic:adjust} with respect to the amplitude $K\beta p$ at zero, evaluated at the model, is diagonal in the $(w,z)$ frame in rescaled units, with entries
\begin{equation}\label{nonhomeomorphic:linear}
 A_0''+\frac{3Q''}{a x},\qquad
 A_0''+\frac{3 A_0'}{x}.
\end{equation}
Indeed the base curvature is $-A_{ww}/A$, the radial Hessian of a radius is its second derivative and the unit axial Hessian is $A_w P_w/A$ for data independent of $z$. Both entries in \eqref{nonhomeomorphic:linear} are at least $c_d(\lambda+\lambda')$ on this strip by $A_0''=\lambda'/x^2-2\lambda/x^3$. The change from the model linearization to the actual change, in norm, is bounded by
$$
 C_d (K+K^2)\beta^2p(\lambda+\lambda').
$$
To see the vanishing factor even at the start of the correction, the values and first two derivatives of $A_0,Q$ there are bounded by $C_d(\lambda+\lambda')$ pointwise, by monotonicity and integration from $d$. The Ricci expressions in these units are smooth functions of the two-jets on a compact neighborhood of the model, whose orbit radii are bounded below on $[d,3]$. Taylor's formula for their difference gives the stated error, including any off-diagonal base entry. The orbit eigenvalues of \eqref{nonhomeomorphic:prod} are strictly positive on this strip. Thus first fixing $K$ large, then $\beta$ small, gives nonnegative Ricci throughout it. Of particular importance, the coefficient $p$ multiplies the possible error on the part where the correction is switched off.

\smallskip
\noindent\textit{The long part.}
For $x\ge3$ and $p=1$ the corrected radii are independent of $z$. The same holds for each frozen $p$ in the constant-$B$ band. Both corrected radii satisfy
$$
 \widetilde P/w=a+O_K(\beta),\qquad
 \widetilde P_w=a+O_K(\beta),\qquad
 \widetilde P_{ww}\le-4K\beta p/(\ell x^2).
$$
Indeed the uncorrected part remaining with coefficient $1-p$ is on the trigonometric tail with nonpositive second derivative, and \eqref{nonhomeomorphic:profile4} applies there. Write $S=2\widetilde f_w/\widetilde f+\widetilde h_w/\widetilde h$. The axial and radial base eigenvalues are
$$
 -A_{ww}/A-(A_w/A)S,\qquad
 -A_{ww}/A-2\widetilde f_{ww}/\widetilde f-\widetilde h_{ww}/\widetilde h .
$$
Here $A_w=-K\beta p/(\ell x^2)$, $A_{ww}=2K\beta p/(\ell^2 x^3)$ and $wS=3+O_K(\beta)$. More explicitly, writing $E=K\beta p/(\ell^2x^3)$, the axial eigenvalue is $E(wS-2)/A$ and the radial eigenvalue is at least
$$
 E\left[-\frac{2}{A}+4\left(\frac{2w}{\widetilde f}+\frac{w}{\widetilde h}\right)\right].
$$
Both are nonnegative uniformly for $x\ge3$. In the radial estimate the extra power of $x^{-1}$ comes from division by the orbit radius. The choice $Q''=4x^{-2}$ on the tail both supplies this estimate and keeps $Q'$ bounded. The orbit terms remain positive by comparison with \eqref{nonhomeomorphic:prod} in units $w$. In fact $w|\widetilde P_{ww}|+w|A_w|+w^2|A_{ww}|\le C_K\beta$ and the other normalized coefficients above differ by $O_K(\beta)$. This step uses the three orbit directions. Boundedness of $\int_d^\infty A_0'$ and of $Q'$ is why these estimates have no dependence on the row length in units $\ell$.

\subsection{Turning off the correction and closing the ends of the row}

We work for $U=(z^2+w^2)^{1/2}\le 3$ for the moment. Substitute $p=p_0(z)$. On the support of its derivatives, $B=b_\ell$. For $w\ge d\ell$ the changes of $A$ and of $\widetilde P/w$ with the parameter, through order two, are bounded by $C_K\beta$, and the first $w$ derivatives of those changes by $C_K\beta/w$. For the latter estimate use $xA_0'=O_d(1)$, $Q/x+|Q'|\le C_d$ and the tail formulas. For $w<d\ell$ the parameter has no effect. For a base $\myd w^2+A(w,z)^2 \myd z^2$ the curvature is still $-A_{ww}/A$ and the extra entries of the orbit-radius Hessian in the orthonormal frame are
$$
 A^{-2}(P_{zz}-A_zP_z/A),\qquad A^{-1}(P_{zw}-A_wP_z/A).
$$
Together with the new gradient products in \eqref{nonhomeomorphic:rf}--\eqref{nonhomeomorphic:rh} this gives a lower error bounded by $C_K\beta/w$ for $w\ge d\ell$ in this band.

Now extend $B$ from $b_\ell$ at $|z|\le1/3$ in the end region to $|z|$ at $|z|\ge2/3$ by a convex combination using a fixed cutoff on $[1/3,2/3]$, reflected across zero. The function is at least $c\ell$ and has first and second derivatives bounded uniformly in that transition. There $p=0$. By \eqref{nonhomeomorphic:bend} and its orbit counterpart the lower error is bounded by $C\beta/(w+\beta c\ell)$. Both bounds are valid without any smallness condition on $\ell$ relative to $\beta$.

\notationanchor{conformal}For precision we describe the conformal corrections. In dimension five,
\begin{equation}\label{nonhomeomorphic:conformal}
 \Ric_{e^{-2v}g}=\Ric_g+\mathcal C_g v+
             3(dv\otimes dv-|dv|^2g),\qquad
 \mathcal C_g v=3\hess_g v+(\Delta_g v)g .
\end{equation}
Take smooth even cutoffs $\xi_1,\xi_2$ between zero and one with disjoint supports in $1/10<|z|<3/10$ and $3/10<|z|<3/4$, equal to one near the respective transition sets of $p_0$ and $B$ in the end regions. For $s>0$ put $J_s(w)=\sqrt{s^2+w^2}-s$. Use
$$
 v=K_1\beta\left(\xi_1 J_{\ell}(w)+\xi_2 J_{\beta c\ell}(w)\right).
$$
On either band $J_s''\ge0$, $0\le J_s'\le1$, $J_s'/w\asymp1/(w+s)$. The radial Hessian entry is $J_s''$, the axial entry $(A_w/A)J_s'$ has absolute value at most $C_K\beta/(w+s)$ and the two kinds of orbit entries are $J_s'P_w/P$. The latter are at least $-C_K\beta/(w+s)$ individually and their sum with multiplicities is at least $c'/(w+s)$ by \eqref{nonhomeomorphic:minor}, the bound for $h_w/h$ and the strip estimates. Thus
$$
 \mathcal C_{\widetilde g}(\xi_j J_s)\ge
 \left(\frac{c'\xi_j}{w+s}-C_K\right)\widetilde g,\qquad
 |d(\xi_j J_s)|\le C_K .
$$
Indeed the derivatives hitting $\xi_j$ are bounded since $J_s\le w$, $|A_z|\le C_K$, $|A_w|\le C_K/w$ and $|P_z|/P\le C_K/w$ on these bands. The constants may decrease or increase between occurrences. Choosing $K_1$ sufficiently large and then $\beta$ sufficiently small leaves at worst a lower bound $-C\beta$ in these two bands by \eqref{nonhomeomorphic:conformal}. Elsewhere Ricci is still nonnegative.

\subsection{Restoring an exterior cone}

Use the same angular map $\varphi$ as for the little disks but centered at $(0,0)$. On $1\le U\le2$ interpolate to the exact cone over $Y_\beta$ by a smooth radial cutoff, using the base and the two orbit radii. Near both ends of the axis in this annulus the metrics already coincide since $B=|z|$, $p_0=0$ and the end corrections vanish. Elsewhere $w$ is bounded below by a fixed positive number where interpolation is needed. Both metrics are $O(\beta)$ from \eqref{nonhomeomorphic:prod} in $C^2$ there, by the estimates above and the tail formulas. The metric $g$ so obtained has $\Ric_g\ge-C\beta g$ for $U\le2$ and is exactly conical beyond.

We shall also need \eqref{nonhomeomorphic:Lw} for this metric on $U\le2$ and in the outer cone. On the two end bands use the preceding Hessian estimates with $w^2$ in place of $J_s$. The radial entry is two, and the negative entries are bounded by $C\beta$. The conformal change contributes $O(\beta)$ since $|dv|\le C\beta$ there. On the diagonal planar part use the same calculation with $|wA_w|\le C\beta$. In the little cone disks and their intermediate strips use \eqref{nonhomeomorphic:Lw} and the scale invariant $C^2$ estimates. On the outer cone use the same angular calculation as on the little cones. Thus \eqref{nonhomeomorphic:Lw} holds with a fixed smaller $c>0$.

\smallskip
\noindent\textit{The final conformal factor.}
Following \cite[Section 3]{HuHuangLiu}, take a small fixed $d_*$ and put $P_*=0$ for $U_j\le d_*\ell$. Up to $2d_*\ell$ prescribe $P_*'=2U_j\zeta(U_j/(d_*\ell))$ where $\zeta$ increases smoothly from zero to one with constant ends. This gives $P_*=U_j^2-c_\ell$ at the far end, $0\le c_\ell\le4d_*^2\ell^2$ common to all disks. Interpolate to $w^2-c_\ell$ between $2d_*\ell$ and $d\ell/2$ by a smooth cutoff of $\log U_j$. Both functions satisfy $\mathcal C_g P\ge cg$ on this exact cone. Their difference is $O(U_j^2)$ with gradient $O(U_j)$, while $|\hess\log U_j|\le C/U_j^2$. Taking $d_*$ sufficiently small makes the two derivatives of the cutoff in logarithmic units so small that half the lower bound survives. Elsewhere use $w^2-c_\ell$ out to $U=2$. On $2\le U\le R_b$ make the same logarithmic interpolation to $U^2-c_\ell$ for fixed sufficiently large $R_b$. The gradients are bounded by $C_{R_b}$ throughout.

Apply \eqref{nonhomeomorphic:conformal} with exponent $C_2\beta P_*$, choosing $C_2$ large and then $\beta$ small. The linear contribution dominates both the old lower error and the quadratic term. In the initial radial cutoff the old tensor is nonnegative, the Hessian is nonnegative, $\Delta P_*\ge4P_*'/U_j$ and $0\le P_*'\le2U_j$. This proves the assertion there as well. The inner collars are unchanged.

Beyond $R_b$ continue the exponent $\omega$ by making $U\omega'$ nondecreasing and constant $\gamma=C_*\beta$ from $2R_b$ onwards. It suffices to multiply the derivative $4C_2\beta U$ of $U\omega'$ by a fixed cutoff decreasing to zero. With $ds=e^{-\omega}dU$ and $W=Ue^{-\omega}$ one has
$$
 W'=1-U\omega',\qquad W''=-e^\omega(U\omega')'\le0
$$
with left derivatives taken in $s$ and right derivatives in $U$. The warped product has nonnegative Ricci curvature since the link has Ricci curvature at least three and $0<W'\le1$. On the outer collar take $s=W/(1-\gamma)$, whose starting value is uniformly bounded. We can therefore fix $R_0$ larger than all these starting values. Although the additive constant in $\omega$ depends on $\ell$, the metric for $s\ge R_0$ in this coordinate is always $ds^2+(1-\gamma)^2s^2g_{Y_\beta}$.

All axis neighborhoods are smooth away from the omitted vertices. Near the axis the angular change is the identity in the angle from the nearer end, the profiles have the required parity, the base changes vanish or are even, and the conformal factors are even. The region is the punctured half-plane times $S^3$ with Hopf circles collapsed on the boundary. In the central region all conformal factors are $1+O(\beta)$ and the orbit bounds follow from $B\le C\ell$, the cap formulas and \eqref{nonhomeomorphic:adjust}, or the angular formula in the disks. Up to exterior radius $2R_0$ the base is uniformly comparable to a bounded flat half-disk, with the stated comparison in the central region. The orbits have bounded diameter. Lift planar paths with constant orbit coordinate and move in one orbit to connect points. Omitted base points can be bypassed at arbitrarily small extra length. This proves the diameter assertion.

For the filling omit the little disks, take $p_0=0$ and use constant $B=b_\ell$ on $|z|\le1/3$ with $\ell=1/32$. The end bend, second conformal correction and exterior interpolation work unchanged, taking $c_\ell=0$ with no inner cutoffs. An additive constant in the exponent does not affect the final slope. This completes Proposition~\ref{nonhomeomorphic:row}.

\section{The two radial transitions}

		\begin{lem}\label{nonhomeomorphic:neck}
Let $g_u$, $0\le u\le1$, be a smooth path on a closed connected four-manifold with common total volume and $\Ric_{g_u}\ge 3(\alpha^2+\delta)g_u$ for $\delta>0$. If $0<\alpha'<\alpha$, there is a smooth nonnegative Ricci annulus joining the cone of link $\alpha^2g_0$ inside to the cone of link $(\alpha')^2g_1$ outside, up to link isometries. Both ends have exact cone collars. The ratio of radii is finite and one end radius can be prescribed.
		\end{lem}

		\begin{proof}
Pull back by diffeomorphisms to make the Riemannian volume densities agree pointwise as in \cite{ColdingNaberCones}. Solve $\Delta_{g_u}\phi_u=-\partial_u\log dV_{g_u}$ with mean zero, taking the logarithmic derivative relative to a fixed density. The right side has mean zero. The flow of $\nabla\phi_u$ gives the pullback.

Use $dr^2+A(r)^2g_{\chi_{\mathrm{path}}(\log r/T)}$ on $1\le r\le e^T$. Take $\chi_{\mathrm{path}}$ to go smoothly from zero to one on $[1/3,2/3]$. Set $A(1)=\alpha$ and $A'=\alpha-(\alpha-\alpha')\Lambda(\log r/T)$ with $\Lambda$ increasing from zero to one, constant near the ends and $\Lambda'\ge c>0$ on $[1/3,2/3]$. Thus $\alpha'\le A/r\le\alpha$. For $V=\tfrac12g^{-1}\partial_{\log r}g$ we have $\operatorname{tr}V=0$, $|V|+|\nabla^{g}V|\le C/T$, $|\partial_{\log r}V|\le C/T^2$. The shape operator is $L=(A'/A)I+V/r$. Consequently
$$
 \Ric_{rr}=-4A''/A-\operatorname{tr}(V^2)/r^2,\qquad
 |\Ric_{r\cdot}|_{\rm tan}\le C/(Tr^2)
$$
for the mixed part by Codazzi. The tangential endomorphism $A^{-2}\Ric_g^\sharp-\partial_r L-(\operatorname{tr}L)L$ has least eigenvalue at least $3\delta/A^2-A''/A-C/(Tr^2)$. On the path transition the radial entry is at least $(c'/T-C/T^2)/r^2$. Completing the square proves nonnegativity for large $T$. Elsewhere use concavity of $A$ and the warped product formula. On constant slope regions the cone radius is $A/A'$. Scaling gives the last assertion.
		\end{proof}

\subsection{Choosing the links}

\notationanchor{limitlink}Fix $a_*$ in the interior of $I$ and $V_*=\vol(S^4)a_*^3$. For $v$ close to $V_*$, $0<\beta\le\beta_0$ and $1-q_0\le q\le1$ there is a smooth choice $a=a(\beta,q,v)\in I$ giving volume $v$, after reducing the fixed ranges. Indeed the volume derivative is bounded below by a positive constant by Lemma~\ref{nonhomeomorphic:linkslemma}. Identify the doubles smoothly by using a fixed normalized meridian interval and fixed Hopf coordinates. Choose fixed $\bar\beta>0$, $\bar q<1$ in these ranges and put
$$
 Y=Y(\bar\beta,a(\bar\beta,\bar q,V_*),\bar q).
$$
At common volume $v$ there is a path from $Y(\beta,a(\beta,1-\beta,v),1-\beta)$ to the metric $(v/V_*)^{1/2} g_Y$ with a strict Ricci margin above three. First move $(\beta,q)$ to $(\bar\beta,\bar q)$ keeping $v$ fixed by $a$. Keep $q<1$ all along, so the margin is positive by compactness of this individual path. Then at the fixed $(\bar\beta,\bar q)$ move $a$ to $a(\bar\beta,\bar q,V_*)$ while rescaling to keep volume $v$. This last short path has a uniform strict margin by smooth dependence for $v$ close enough to $V_*$. Smooth reparametrization gives constant ends.

\notationanchor{collars}Take $b_i=1-\sigma_* 2^{-i}$ for $i\ge0$, with $\sigma_*>0$ small. Our fixed collars at generation $i$ have link metric $b_i^2g_Y$. For generation $i\ge1$ choose $\mathcal V_i<V_* b_i^4$ just below that number and $\beta_i\downarrow0$ so that
\begin{equation}\label{nonhomeomorphic:choose}
 b_{i-1}< (1-C_*\beta_i)(\mathcal V_i/V_*)^{1/4}< (\mathcal V_i/V_*)^{1/4}< b_i .
\end{equation}
We also require the path of volume $\mathcal V_i$ just described to have Ricci eigenvalues strictly greater than $3(b_i(V_*/\mathcal V_i)^{1/4})^2$. First choose $\beta_i$ small so the first strict inequality holds at $\mathcal V_i=V_* b_i^4$. For this fixed positive $\beta_i$ the path at that volume has a strict margin above three. By continuity take $\mathcal V_i$ sufficiently close from below. Then $a_i=a(\beta_i,1-\beta_i,\mathcal V_i)\to a_*$. No row size has been chosen.

Apply Proposition~\ref{nonhomeomorphic:row} at $(\beta_i,a_i)$. At each small hole use Lemma~\ref{nonhomeomorphic:neck} from $b_i^2g_Y$ to the unscaled row link, in the direction of increasing radii. In the common volume $\mathcal V_i$ normalization the slopes are $b_i(V_*/\mathcal V_i)^{1/4}$ and $1$. On the exterior apply the reversed path with slopes $1-C_*\beta_i$ and $b_{i-1}(V_*/\mathcal V_i)^{1/4}$. Both applications are legitimate by \eqref{nonhomeomorphic:choose}. The resulting exterior is the fixed cone of link $b_{i-1}^2g_Y$. The outer neck starts at a fixed radius larger than $R_0$ in the exterior cone coordinate. Scale the whole block by a length factor $s_i$ making its outer cutting radius one, with an open cone collar across that cut. Thus $s_i$ depends only on $i$, and can be decreased in advance by extending the outer cone. Take $s_i\le1$.

For the terminal fillings choose once and for all $v>V_*$ sufficiently close to $V_*$, then $\beta$ so small that $(1-C_*\beta)(v/V_*)^{1/4}>1$. Use the no-hole filling of Proposition~\ref{nonhomeomorphic:row} and the exterior neck to the link $g_Y$, then decrease the slope to $b_i$ along the fixed link by a concave warping. This gives smooth terminal caps for all generations with uniformly bounded diameter at cutting radius one. Indeed the original filling is fixed, and the added annulus can have bounded radial length before rescaling since $b_i\ge b_0>0$.

\section{Iteration and the two blow-ups}

\subsection{The order of the scales}

In units of the outer cutting radius let
$$
 c_i=s_i/16,\qquad d_i=c_i/m_i .
$$
This is the spacing in the rescaled row. Choose numbers $0<\eta_i<d_*/10$ decreasing to zero. Match the outside of each inner neck to the row at cone radius $\eta_i d_i$. As the neck ratio is fixed, a full annulus with link $b_i^2g_Y$ is available inside that neck up to radius $\lambda_i d_i$ with $0<\lambda_i<\eta_i$, independent of $m_i$. By this we mean that we extend the inner cone freely inwards from the inner boundary of the neck. Choose $0<\delta_i<\lambda_i/10$ with $\delta_i/\lambda_i\to0$. \notationanchor{children}Excise at radius $t_i=\delta_i d_i$ to insert the next block or a terminal cap. Put
$$
 T_0=1,\quad T_i=\prod_{j=1}^i t_j,\qquad N_i=\prod_{j=1}^i m_j,\qquad
 D_i=T_{i-1}d_i .
$$
The physical child radius is $T_i$ and sibling spacing is $D_i$. The sequences $c_i,\eta_i,\lambda_i,\delta_i$ can all be fixed before choosing a single $m_i$. In particular $N_i T_i=\prod_{j\le i}c_j\delta_j\le 2^{-i}$. Choose $m_i\ge2$ tending to infinity so large that for $i\ge2$
\begin{equation}\label{nonhomeomorphic:dimension}
 N_i (T_i c_{i+1})^{1-1/i}\ge1.
\end{equation}
At the time of this choice the left side is a positive fixed multiple of $m_i^{1/i}$.

\subsection{Finite stages and convergence}

Start with the exterior of the radius one ball in the cone of link $b_0^2g_Y$. Insert the first block. At stage $k$ use the first $k$ generations and cap off all the $N_k$ remaining holes by terminal fillings. All seams agree on open collars, up to isometries and shifts of cone origins. The resulting manifolds are complete, smooth and have nonnegative Ricci curvature. A fixed base point in the common exterior at radius ten has a unit ball with a common positive volume lower bound.

We give uniform distance estimates that also apply when all later generations have been inserted. A region enclosed by a cut of radius $T_i$ has intrinsic diameter at most $C T_i$, uniformly in the final stage. To verify this, a point in a block can reach its outer boundary at cost at most a fixed constant in block units, before paying for any descent into subblocks. Along a neck one can travel radially at fixed link coordinate. Its radial length is at most a constant times its outer cone radius since the slopes are bounded above and away from zero. In the row, passing around the excised base half-disks of radii $\eta_i d_i$ adds at most $C m_i\eta_i d_i$ to a bounded length polygonal path. Such paths lift at fixed orbit parameter. The outer boundary has bounded diameter. Thus the cost of ascent from any descendant is bounded by a fixed constant times $T_i+T_{i+1}+\cdots\le2T_i$, including the terminal bound. In particular the pieces inside the cuts at row radii $\eta_i D_i$ have diameter at most $C\eta_iD_i$ by the same argument.

For two stages at least $i$, identify their common outside through the cuts of radius $T_i$. The change in distance between outside points is at most $C N_iT_i$. To see this, replace the part between first entry and last exit of any visited cut region by a path on its boundary of length at most $C T_i$. Process the regions in order of first entry of the remaining path. No region is charged twice, since the substituting arcs stay on disjoint boundary components. Take infima in both directions. The interior points are within $C T_i$ of this common part. This gives pointed Gromov--Hausdorff convergence to a complete space $X$ by the Cauchy criterion, or by precompactness and uniqueness of the subsequential limit. The outside identifications define a limiting pseudometric on the union of the retained pieces. Taking its metric quotient and completing gives the same limit by the diameter bound. In what follows, statements about distances can equivalently be made at arbitrary later finite stages with the same constants and passed to this completion.

\subsection{Sibling distances and dimension}

Each infinite address determines a point in the completion by the nested diameter estimates. If two addresses first differ at step $i$ by $j$ positions in their row, the points are at distance between $c jD_i$ and $C jD_i$ for constants independent of $i,j$. For the lower bound work in the central rectangle of Proposition~\ref{nonhomeomorphic:row}. A path leaving it must cross a fixed positive base distance in the unscaled row, even after the little disks are removed. More explicitly the coordinates $w$ and $|z|$ outside the strip $|z|\le1/24$ around the row give barriers at $w=1/12$ and $|z|=1/12$ respectively, with $w$ measured from a height greater than all the removed radii. All holes lie in $|z|<1/24$, $w<\ell/16$ after decreasing the upper bound for $\eta_i$. For paths staying in the rectangle use the function of $z$ obtained by integrating the indicator of the complement of the intervals of radius $\eta_i\ell$ about the centers. This function is constant on each removed half-disk and extends constantly across the replacements. Its variation is at most $C$ times path length and its values on the two disks differ by at least $(1-2\eta_i)j\ell$. Multiplication by $s_iT_{i-1}$ gives the lower bound. For the upper bound bypass the intervening half-disks along the axis using semicircles and lift at a common orbit parameter, using the diameter estimates at the ends.

It follows that the address map is continuous and injective, with compact image $E$ homeomorphic to a Cantor set. Its level $i$ cover gives $\HH^1(E)=0$. Give each level $i$ cylinder mass $1/N_i$. Fix $0<s<1$. By \eqref{nonhomeomorphic:dimension},
$$
 N_{i-1}^{-1}\le C_s(T_{i-1}c_i)^s .
$$
For small $r$ choose $i$ with $cD_i/3\le r<cD_{i-1}/3$, reducing the sibling constant $c$ if needed. A ball of radius $r$ meets at most one parent, and inside that parent at most $C r/D_i$ children by the separation just proved. Hence its mass is at most
$$
 \frac{C}{N_{i-1}}\min\left(1,\frac r{T_{i-1}c_i}\right)\le C_s' r^s .
$$
This proves $\dim_{\HH}E=1$. The product of this measure with Lebesgue measure on a unit cube gives the dimension lower bound used in the introduction.

\subsection{The two rescalings}

		\begin{proof}[Conclusion of the proof of Theorem~\ref{nonhomeomorphic:main}]
\notationanchor{blowups}Fix any address and let $x$ be its point. First rescale by the reciprocal of
$$
 r_i^{\mathrm{cone}}=D_i\sqrt{\delta_i\lambda_i}.
$$
The exact cone annulus about the selected hole runs from $T_i$ to $\lambda_iD_i$ with link $b_i^2g_Y$. In the new units its inner radius tends to zero, the whole inner replacement has vanishing diameter, and the outer radius tends to infinity. On any fixed ball paths through the inner region can be compared by replacing the portion from first entrance to last exit by an arc on the inner boundary. Its length is $O(T_i/r_i^{\mathrm{cone}})$. Paths reaching the outer end cannot shorten distances on such a ball by the radial lower bound. As $b_i\to1$, these pointed balls tend to those of $C(Y)$.

For the second rescaling use $D_i^{-1}$. Center planar coordinates at the selected row position, using $\ell^{-1}$ as the planar multiplier before the block scaling. For fixed $R>2$, paths of length at most $10R$ from the selected replacement cannot leave the central rectangle for large $i$, since $\ell^{-1}\to\infty$. They stay in a bounded planar box in the new units. Normalize the longitudinal primitive to vanish at the selected center. Between two longitudes at separation $L$ it loses at most $2\eta_i(L+2)$, since at most $L+2$ deleted intervals meet that segment in the rescaled units. Height above $\eta_i$ is controlled by the base length. This works also at the extreme ends of a row. The number of holes in a bounded box is bounded in terms of $R$.

Outside the disks of radius $\eta_i$ the rescaled base tends uniformly in relative norm to $\myd z^2+\myd w^2$ and both orbit radii differ from $a_i w$ by at most $C_R\beta_i$. The inserted pieces have diameter at most $C\eta_i$. For completeness set $\tau_i=\sqrt{\eta_i+\beta_i}$. On $w\ge\tau_i$ inside the bounded box, the metric tensors in the orbit coordinates are within a factor $1+o_R(1)$ of
$$
 \myd z^2+\myd w^2+(a_*w)^2g_{S^3}.
$$
At height $\tau_i$ the orbit diameters are $O_R(\tau_i)$. Every lower point can be moved to height $\tau_i$ at cost $O_R(\tau_i)$, moving the base longitude by at most $O_R(\tau_i)$. One may follow a vertical lift with a detour around a removed half-disk, using the diameter estimate first for a point in a replacement. The same assertion holds on the model.

For two points at or above height $\tau_i$ compare short paths as follows. If a path goes below that height, keep its parts up to first entrance and after last exit. Replace the intervening part by a horizontal segment at height $\tau_i$ and an orbit arc there. The cost is at most the old intervening length times $1+o_R(1)$ plus $O_R(\tau_i)$. Indeed the horizontal displacement is bounded by the old length times $1+O(\beta_i)$ plus $C_R\eta_i$ by the longitudinal test function, including excursions into the replacements. In the model the horizontal displacement is bounded directly by length. Thus the comparison works in both directions and gives vanishing additive errors on fixed balls. The lift of the selected point tends to the model origin. Enlarging the box by a fixed factor for the paths and restricting the resulting correspondences to balls, with a vanishing radial adjustment at the boundary, proves pointed convergence to $\R\times C(S^3_{a_*})$.

The estimates hold at every stage after the selected replacement is present and hence for $X$. This completes both tangent identifications.
		\end{proof}

\section{A compact family of links}

\notationanchor{tangents}Let $X$ be an $n$-dimensional noncollapsed Ricci limit with $n\ge5$. Call a tangent cone split in this section if it contains a Euclidean product factor $\R^{n-4}$. The word always refers to this fixed number of factors. Equip the compact family $\mathcal T_x$ with a metric inducing pointed Gromov--Hausdorff convergence. Let $\mathcal P_x\subset\mathcal T_x$ denote the split subfamily.

		\begin{maintheorem}
At any fixed $x$, $\mathcal P_x$ is the union of finitely many disjoint compact subsets classified by the homeomorphism type of the three-dimensional residual link. If two different classes occur, there is a number $\delta_x>0$ such that for every $0\le a\le\delta_x$ some tangent cone at $x$ has distance exactly $a$ from $\mathcal P_x$.
		\end{maintheorem}

		\begin{proof}
The residual links $Z$ of cones $\R^{n-4}\times C(Z)$ in $\mathcal P_x$ form a compact family. In fact convergence of the product cones gives precompactness of the transverse unit spheres with their chord distances, and the intrinsic link distances are recovered by $d_Z=2\arcsin(d_{\rm chord}/2)$. The cone formula then identifies any subsequential product limit with the product for the limiting link. The link is determined by the pointed product. To see cancellation, use the maximal Euclidean splitting of the cone. The residual factor has no lines by the splitting theorem, so the union of all lines through the vertex is the maximal Euclidean plane. Its nearest-point projection fibers recover the residual factor. Restoring any excess Euclidean dimensions recovers $C(Z)$.

By \cite[Theorem 1.4(i)]{BruePigatiSemola} each $Z$ is a closed topological three-manifold with universal cover $S^3$. These noncollapsed $\mathrm{RCD}(2,3)$ spaces have the same positive volume by the product cone volume formula and the fixed density at $x$. The local uniform contractibility and stability results of \cite[Theorems 1.10 and 12.10]{BruePigatiSemola}, as applied in their proof of Theorem 1.4, make the homeomorphism class locally constant on this compact family. Only finitely many classes occur. Their images under the continuous product construction are disjoint compact sets by cancellation.

The full tangent family is connected. It is the intersection of nested compact connected closures of the rescaling paths $0<r\le1/j$, using pointed precompactness. If two classes occur and $d_*>0$ is the minimum separation between distinct classes, their open $d_*/3$ neighborhoods are disjoint. A connected family meeting two of them must exit their union. The continuous distance to $\mathcal P_x$ thus takes all values from zero to $d_*/3$.
		\end{proof}

The statement concerns residual links. For abstract product cones, distinct residual links can yield homeomorphic products \cite[Remark 12.15]{BruePigatiSemola}. Nonhomeomorphic split cones do force distinct link classes.

\section{What the strata control}

For $j<n$ we have $\sing^j=\{x\mid \maxrank(x)\le j\}$. If $\minrank(x)\ge n-4$, all residual links are homeomorphic by \cite[Theorem 1.4(ii)]{BruePigatiSemola}, and so are all cones. Consequently
$$
 N_{\rm top}(X)\subset\sing^{n-5}\ \cup\
 \bigcup_{j=n-4}^{n-2}\{x\mid \minrank(x)<n-4,\ \maxrank(x)=j\}.
$$
Here we used the absence of rank $n-1$ at singular points and Euclidean rigidity of a point with a Euclidean tangent \cite{CheegerColdingI}. The first set has dimension at most $n-5$. Each set in the union has $\mathcal H^j$ measure zero, since at almost every point of $\sing^j$ every tangent has rank at least $j$ by \cite[Theorem 1.12]{CJN}. In dimension four the all-split argument applies at every point.

Thus any violation of \cite[Conjecture 2.9]{NaberQuestions} beyond the classical stratum must occur in the mixed-rank part of the displayed union. A set of zero $\HH^j$ measure can still have dimension $j$. In the noncollapsed three-dimensional example of Hu, Huang and Liu \cite{HuHuangLiu}, the splitting rank varies between zero and one on a set of Hausdorff dimension one. The two tangents exhibited there are homeomorphic to $\R^3$. In the construction earlier in this chapter the local homology calculation detects the additional change of topology.

\smallskip
\noindent\textit{The exceptional set in Conjecture~2.16.}
Let $n\ge5$ and $j=n-5$. For the space $X$ in Theorem~\ref{nonhomeomorphic:main}, each point of $E\times\R^j\subset X\times\R^j$ admits the tangents
$$
 \R^j\times C(Y),\qquad \R^{j+1}\times C(S^3_a).
$$
The first has splitting rank exactly $j$. Indeed, $\diam Y<\pi$ by Bonnet--Myers, so any line through the product vertex projects to a point in $C(Y)$. The second tangent splits $\R^{j+1}$. Thus every point of $E\times\R^j$ lies outside $\sing^j$ but must belong to the exceptional set in \cite[Conjecture~2.16]{NaberQuestions}. The product set has dimension at least $j+1$ by the estimate above. In fact $\HH^{j+1}(E\times\R^j)=0$. On each bounded product, a ball of radius $r<1$ covering part of $E$ requires at most $C r^{-j}$ balls of radius $2r$ to cover its product with the bounded Euclidean factor. Now use $\HH^1(E)=0$.

\chapter{Nested singular strata and Euclidean splitting}\label{ch:nested-strata}

\notationanchor{cover}We read the target $M$ in \cite[Conjecture~2.15]{NaberQuestions} as the limit $X$. Naber asks for countably many bi-H\"older maps $\varphi_i:B_1(0^j)\to X$ satisfying
$$
 \sing^j\subset\widehat{\sing}^{\,j}
      :=\bigcup_i\varphi_i(B_1(0^j)),\qquad
 \minrank(x)\ge j\quad \text{for all }x\in\widehat{\sing}^{\,j}.
$$
The second condition constrains every tangent at every point of the covering set.

\begin{prop}
There is a noncollapsed four-dimensional Ricci limit for which no set containing $\sing^1$ satisfies the second condition with $j=1$.
\end{prop}

\begin{proof}
The blow-down of Eguchi--Hanson space is $X=\R^4/\{\pm1\}$, a noncollapsed Ricci limit \cite[Remark~1.2]{BruePigatiSemola}. Its unique tangent at the vertex $o$ is $X$. A line through $o$ would require directions at distance $\pi$ in its link $\mathbb{RP}^3$, of diameter $\pi/2$.

Hence $o\in\sing^0\subset\sing^1$ violates the splitting condition.
\end{proof}

Li and Naber \cite[Theorem~1.7]{LiNaber} construct a quantitative one-stratum bi-Lipschitz to a Cantor set of positive length in an Alexandrov space. For polarized K\"ahler limits with bounded diameter, a positive volume lower bound and $\Ric(\omega)>-\omega$, Liu and Sz\'ekelyhidi \cite[Theorem~1.3]{LSK} describe the singular set as a countable union of analytic subvarieties. This description alone does not give the splitting condition on nested strata.

\section{An elementary product example}
The same obstruction occurs under a nonnegative sectional curvature bound. Choose smooth nonincreasing functions $\chi_i$ equal to one near zero and to $1/2$ on $[1/i,\infty)$. On $\R^2$ take the polar metric
$$
 g_i=\myd r^2+f_i(r)^2\myd\theta^2,\qquad
 f_i(r)=\int_0^r \chi_i(s)\,\myd s .
$$
The surfaces are smooth at the pole and complete. Their curvature $-f_i''/f_i$ is nonnegative. Since $r/2\le f_i(r)\le r$ the unit balls at the pole have a uniform area lower bound. Also $0\le f_i(r)-r/2\le1/(2i)$. Replacing angular travel by a shortest arc of total angle at most $\pi$ bounds the distance error by $\pi/(2i)$. The limit is the flat cone of total angle $\pi$.

The product sequence has a noncollapsed limit, the product of two such cones. A line through its vertex would project to a line in at least one factor, which is impossible. Elsewhere at least one factor is smooth. Hence $\sing^1=\sing^0$ consists of the vertex alone.

Even so, a single bi-Lipschitz image of $(-1,1)$ covers $\sing^1$. Starting at the vertex, take a unit ray in the first factor for positive parameters and one in the second for negative parameters. For $s<0<t$ the distance is $\sqrt{s^2+t^2}\ge |s-t|/\sqrt2$.

Even $\sing^1\setminus\sing^0$ need not satisfy the splitting requirement. In \cite[Theorem~1.1]{HuHuangLiu} a point has tangents of ranks zero and one. It is singular, hence in $\sing^1$ in dimension three \cite[Theorem~6.1]{CheegerColdingI}. Rank one excludes $\sing^0$, while rank zero precludes the required splitting.

\chapter{Measure codimension of the singular set}\label{ch:measure-codimension}

\section{Codimension with respect to the reference measure}

Let $(X,d,\mm)$ be an $\RCD(K,N)$ space with $K\in\R$, $1\leq N<\infty$ and $\supp\mm=X$. Write $x\in\reg_k$ if every pointed Gromov--Hausdorff limit of $(X,r_j^{-1}d,x)$ as $r_j\downarrow0$ is isometric to $\R^k$. The singular set is $\sing=X\setminus\bigcup_{k=0}^{\lfloor N\rfloor}\reg_k$. We include $\R^0$ to allow a one-point space.

\notationanchor{content}Cheeger and Colding asked whether the singular set of a Ricci limit space has codimension at least one with respect to each renormalized limit measure \cite[p.~412]{CheegerColdingI}, \cite[p.~16]{CheegerColdingII}. For the subset of points admitting no Euclidean tangent this follows from \cite[Theorem 2.3]{CheegerColdingII}. The general case also includes points with both Euclidean and non-Euclidean tangents. Following \cite[(2.1)--(2.2)]{CheegerColdingII}, set
$$
 \mm_{-\beta}(E)=\lim_{\delta\downarrow0}\inf
 \left\{\sum_j r_j^{-\beta}\mm(B_{r_j}(x_j))\ \middle|\
 E\subset\bigcup_j B_{r_j}(x_j),\quad 0<r_j<\delta\right\}.
$$
\notationanchor{codim}We write $\codim_{\mm} E\geq1$ if $\mm_{-\beta}(E)=0$ for every $\beta<1$. It suffices to consider $0\leq\beta<1$. The reference measure matters under collapse. Taking the parameter in Pan and Wei's Theorem~A \cite{PanWei} equal to one gives a Ricci limit space with $\dim_{\mathcal H}\sing=\dim_{\mathcal H}X=2$.

		\begin{maintheorem}\label{codimension:thm:main}
\notationanchor{exceptional}Let $(X,d,\mm)$ be as above. Then $\codim_{\mm}\sing\geq1$. More precisely, fix $0\leq\beta<1$ and put $\alpha=(1-\beta)/(16(2N+1))$. There is a set $E_\beta$ with $\mm_{-\beta}(E_\beta)=0$ such that for each $x\notin E_\beta$ there exist an integer $0\leq k=k(x)\leq N$ and $C_x,r_x>0$ satisfying
\begin{equation}\label{codimension:eq:rate}
 \dgh\big((\cb_s(x),x),(\cb_s(0^k),0^k)\big)
 \leq C_x s^{1+\alpha}\qquad (0<s<r_x).
\end{equation}
Here $0^k$ denotes the origin in $\R^k$ and the distance is pointed. One map $F:X\to\R^k$ with components in the span of $d(p,\cdot)-d(p,x)$ satisfies
\begin{equation}\label{codimension:eq:distortion}
 \big|d(y,z)-|F(y)-F(z)|\big|\leq C_x s^{1+\alpha}
 \qquad (y,z\in\cb_s(x),\ 0<s<r_x).
\end{equation}
		\end{maintheorem}

For $x\in\reg_k$, any measured tangent at $x$, with measures normalized by $\mm(B_{r_j}(x))$, is an $\RCD(0,N)$ space with Euclidean metric. Repeated application of the splitting theorem \cite[Theorem 7.1]{G} gives Lebesgue measure normalized to have unit mass on the unit ball.

		\begin{cor}\label{codimension:cor:ricci}
Suppose complete connected Riemannian $n$-manifolds without boundary satisfy $\Ric_{g_i}\geq-(n-1)g_i$ and
$$
 \left(M_i,d_{g_i},p_i,\frac{\vol_{g_i}}{\vol_{g_i}(B_1(p_i))}\right)
 \pmGH (X,d,p,\nu).
$$
Then $\codim_\nu\sing\geq1$, and \eqref{codimension:eq:rate} and \eqref{codimension:eq:distortion} hold with $N=n$ and $\mm=\nu$.
		\end{cor}

		\begin{proof}
The limit is $\RCD(-(n-1),n)$ by stability under pointed measured Gromov--Hausdorff convergence \cite[Section 7.1]{G}. Apply Theorem~\ref{codimension:thm:main}.
		\end{proof}

Cheeger and Colding proved the codimension bound for points with no Euclidean tangent cone \cite[Theorem 2.3]{CheegerColdingII} and a power rate at $\nu$-almost every point \cite[Theorem 3.23]{CheegerColdingIII}. See also \cite[Remark 2.40]{CheegerColdingI}. For noncollapsed limits with $n\geq2$ they proved $\dim_{\mathcal H}\sing\leq n-2$ \cite[Theorem 6.1]{CheegerColdingI}. For a related codimension-one result, Bru\`e, Pasqualetto and Semola \cite[Theorem~3.1]{BPSBV} show that perimeter measures concentrate on the regular stratum of the essential dimension. This controls sets seen by perimeter measures and leaves the size of the full exceptional set to be estimated.

For a nontrivial space with $N>1$, one $\reg_j$ has full measure \cite[Theorem 3.8]{BS}. For $N=1$ use \cite[Corollary 1.2]{KL}. The construction selects $k(x)$ pointwise. By \chapref{regular-dimension}, the resulting regular dimension equals the essential dimension on every nontrivial space.

The stronger conclusion $\nu_{-1}(\sing)=0$ fails for the limit of a collapsing sequence of flat Klein bottles. Divide the flat torus $(\R/2\Z)\times(\R/2\eps\Z)$ by $(s,t)\mapsto(-s,t+\eps)$. Projection to the first circle modulo reflection distorts distances by at most $\eps$ and sends normalized area to Lebesgue measure on $[0,1]$. For $\eps<1/2$ any unit ball centered over the midpoint contains the whole surface. Both endpoints are singular, and \mbox{$0<\nu_{-1}(\sing)<\infty$}.

Section~\ref{codimension:sec:metric} reduces the theorem to two estimates. Section~\ref{codimension:sec:distance} constructs $F$ and proves the first estimate for each fixed pole. Section~\ref{codimension:sec:flow} uses a regular Lagrangian flow to prove the second uniformly in both endpoints.

\section{From midpoints to Euclidean balls}\label{codimension:sec:metric}

\notationanchor{defect}In a metric product $\R^k\times Z$ with projection $F$ to $\R^k$, the difference
$$
 \mathcal D_F(q,z)=d(q,z)^2-|F(q)-F(z)|^2
$$
is the squared distance in $Z$. It is invariant under translation of $q$ in $\R^k$. We will use an approximate version of this invariance.

		\begin{prop}\label{codimension:prop:move}
Suppose $1<N<\infty$ and $X$ is not a point. For $\beta,\alpha$ as in Theorem~\ref{codimension:thm:main}, there is a set $E_\beta$ with $\mm_{-\beta}(E_\beta)=0$ such that each $x\notin E_\beta$ admits a Lipschitz map $F:X\to\R^k$, $1\leq k\leq N$, with $F(x)=0$. Its components are linear combinations of centered distances and it satisfies the following estimates.

For every $p'$ in a dense subset of $X\setminus\{x\}$ there is a unit vector $e_{p'}\in\R^k$ such that
\begin{equation}\label{codimension:eq:first}
 d(p',y)-d(p',x)=e_{p'}\cdot F(y)+o_{p'}(d(x,y))
 \qquad (y\to x).
\end{equation}
There are $c,C>0$ such that for all sufficiently small $r$, given $q,z_1,z_2\in\cb_r(x)$ and $|v|\leq cr$ in $\R^k$, some $q'\in\cb_{2r}(x)$ satisfies
\begin{equation}\label{codimension:eq:move}
 \begin{aligned}
 |F(q')-F(q)-v|&\leq Cr^{1+2\alpha},\\
 |\mathcal D_F(q',z_l)-\mathcal D_F(q,z_l)|&\leq Cr^{2+2\alpha}\qquad(l=1,2).
 \end{aligned}
\end{equation}
		\end{prop}

The scale in \eqref{codimension:eq:first} may depend on $p'$. In \eqref{codimension:eq:move} the same $q'$ works for both endpoints. This yields a midpoint estimate uniform in the pole.

		\begin{proof}[Proof of Theorem~\ref{codimension:thm:main} given Proposition~\ref{codimension:prop:move}]
For a one-point space take $k=0$ and $E_\beta=\varnothing$. If $N=1$ and $X$ is nontrivial, it is a line, circle, ray or compact interval \cite[Corollary 1.2]{KL}. Away from the endpoints one centered distance is a local isometry onto an interval. For an endpoint $x$ take $z\ne x$ and put $D=d(x,z)$. By Bishop--Gromov comparison, applied with dimension bound $2$,
$$
 \mm(B_s(x))\leq\mm(B_{D+s}(z))-\mm(B_{D-s}(z))\leq C_zs
$$
for small $s$. Hence the endpoints have zero $\mm_{-\beta}$-measure.

Now take $N>1$ and $x\notin E_\beta$. Constants below may depend on $x$.

\smallskip
\noindent\textit{Midpoints.}
Let $d(x,y)=r$ and let $m$ be a midpoint of $x,y$. The function
$D(q)=d(q,x)^2+d(q,y)^2$ takes its minimum $r^2/2$ at $m$. Apply \eqref{codimension:eq:move} to $q=m$ with endpoints $x,y$. Expanding the two Euclidean squares gives
$$
 0\leq D(q')-D(m)
 =2v\cdot(2F(m)-F(y))+2|v|^2+O(r^{2+2\alpha}).
$$
Since $F$ is Lipschitz, $v=-t(2F(m)-F(y))$ is allowed for a fixed sufficiently small $0<t<1$. Thus
\begin{equation}\label{codimension:eq:mid}
 |2F(m)-F(y)|\leq Cr^{1+\alpha}.
\end{equation}

\smallskip
\noindent\textit{Distances from $x$.}
Let $p'$ be a pole from \eqref{codimension:eq:first} with $r=d(x,p')$ small. Along a unit-speed minimizing segment $\gamma_{xp'}$ from $x$ to $p'$, put $r_j=2^{-j}r$ and $a_j=F(\gamma_{xp'}(r_j))/r_j$. By \eqref{codimension:eq:mid},
$$
 |a_{j+1}-a_j|\leq Cr_j^\alpha,\qquad
 e_{p'}\cdot a_j\longrightarrow -1.
$$
Indeed, $d(p',\gamma_{xp'}(r_j))-d(p',x)=-r_j$, so the limit follows from \eqref{codimension:eq:first} with the pole fixed. Thus $|e_{p'}\cdot a_0+1|\le\sum_{j\ge0}|a_{j+1}-a_j|\le Cr^\alpha/(1-2^{-\alpha})$. Since $|e_{p'}|=1$, this gives $|F(p')|\geq r-Cr^{1+\alpha}$ with $C$ independent of $p'$. By density, for every $y$ close to $x$,
\begin{equation}\label{codimension:eq:radial}
 |F(y)|\geq d(x,y)-C d(x,y)^{1+\alpha}\geq\tfrac12 d(x,y).
\end{equation}

\smallskip
\noindent\textit{All pairs.}
Choose $0<b<1$ with $b(1+\operatorname{Lip} F)<c$. For $q,z\in\cb_{br}(x)$ use \eqref{codimension:eq:move} with $v=-F(q)$ and $z_1=z_2=z$. By \eqref{codimension:eq:radial},
$d(q',x)\leq2|F(q')|\leq Cr^{1+2\alpha}$. Since $\mathcal D_F(\cdot,z)$ is $Cr$-Lipschitz on $\cb_{2r}(x)$,
$$
 \mathcal D_F(q,z)=\mathcal D_F(x,z)+O(r^{2+2\alpha}).
$$
Since $\mathcal D_F(z,z)=0$, setting $q=z$ bounds $|\mathcal D_F(x,z)|$ by $Cr^{2+2\alpha}$. The same bound follows for every pair. Taking square roots proves \eqref{codimension:eq:distortion} with $s=br$.

\smallskip
\noindent\textit{The image of the ball.}
For $|v|\leq s$ use \eqref{codimension:eq:move} with $q=z_1=z_2=x$. Then $|F(q')-v|\leq Cr^{1+2\alpha}$ and $d(x,q')\leq |v|+Cr^{1+\alpha}$. Shortening a minimizing segment from $x$ to $q'$ if necessary gives a point of $\cb_s(x)$ whose image is within $Cs^{1+\alpha}$ of $v$. By \eqref{codimension:eq:distortion}, projecting $F(\cb_s(x))$ radially onto $\cb_s(0^k)$ moves each image point by at most $Cs^{1+\alpha}$. This gives a pointed approximation and proves \eqref{codimension:eq:rate}.

For each fixed $R>0$, take $s=Rt$ and divide distances by $t$. The error on the ball of radius $R$ tends to zero as $t\downarrow0$. Thus $x\in\reg_k$ and $\sing\subset E_\beta$.
		\end{proof}

\section{Choosing the distance coordinates}\label{codimension:sec:distance}

We begin the proof of Proposition~\ref{codimension:prop:move}. Fix
$$
 \gamma=(1+\beta)/2,\qquad a=(1-\gamma)/4,\qquad
 2\alpha=a/(2N+1).
$$
We use the Sobolev calculus on RCD spaces as in \cite[Sections 2.1--2.6]{D}. Write $\Lt f$ for the measure-valued Laplacian, with
$\int\psi\,\myd\Lt f=-\int\ip{\nabla\psi}{\nabla f}\,\myd\mm$
for compactly supported Lipschitz tests. When $\Lt f$ has a density we denote it by $\Delta f$. Norms of matrices and Hessians are Hilbert--Schmidt norms.

\subsection{The exceptional set}
\notationanchor{poles}Choose a countable dense set $\{p_j\}$ in $X$ and write $d_{p_j}=d(p_j,\cdot)$. Laplacian comparison \cite[Theorem 2.29 and Remark 2.30]{D} implies that $\lambda_j=|\Lt d_{p_j}|$ is locally finite on $X\setminus\{p_j\}$. Indeed, on each relatively compact annulus the comparison bounds the positive part by $C\mm$, and the distributional identity then bounds the negative part on compact subsets.

Fix a compact set $Q\subset X\setminus\{p_j\}$. Consider the $x\in Q$ with
$\lambda_j(B_t(x))>t^{-\gamma}\mm(B_t(x))$ for arbitrarily small $t$. The $5r$ covering lemma covers them by the fivefold enlargements of disjoint such balls $B_l=B_{t_l}(x_l)$ with $t_l<\delta$. For small $\delta$ the balls lie in a fixed compact neighborhood $Q'$ disjoint from $p_j$. By doubling,
$$
 \sum_l (5t_l)^{-\beta}\mm(5B_l)
 \leq C\sum_l t_l^{\gamma-\beta}\lambda_j(B_l)
 \leq C\delta^{\gamma-\beta}\lambda_j(Q')\longrightarrow0.
$$
Take a countable exhaustion and the union over $j$ to obtain $E_\beta$ of zero $\mm_{-\beta}$-measure. Fix $x\notin E_\beta$. Omit the pole $x$ if it occurs. The remaining poles are dense since $X$ is a nontrivial geodesic space. For each one,
\begin{equation}\label{codimension:eq:lap}
 \lambda_j(B_t(x))\leq t^{-\gamma}\mm(B_t(x))
 \qquad\text{for all sufficiently small }t.
\end{equation}
The range of scales in what follows may depend on $x$ and the finite set of poles in use.

\subsection{Harmonic replacements}
\notationanchor{rescaled}Work on $(X,d_r,\mm)$ with $d_r=r^{-1}d$. Write $U_R=B_R^{d_r}(x)$ and $\langle w\rangle_R=\avint_{U_R}w\,\myd\mm$. All differential operators now refer to $d_r$. The curvature lower bound is $Kr^2$, which we take to be at least $-1$ by restricting $r$. The function $u_j=(d_{p_j}-d_{p_j}(x))/r$ has $|\nabla u_j|=1$ almost everywhere. Since the measure is unchanged, its Laplacian is $r$ times the original Laplacian of $d_{p_j}$. Thus \eqref{codimension:eq:lap} gives
$$
 |\Lt u_j|(U_{80})=r\lambda_j(B_{80r}(x))
 \leq Cr^{4a}\mm(U_{80}).
$$

Let $h_0$ minimize the Dirichlet energy in $u_j+W^{1,2}_0(U_{64})$, where the zero boundary space is the closure of compactly supported Lipschitz functions. For small $r$, $U_{80}\setminus\cb_{64}^{d_r}(x)$ contains a ball. The Poincar\'e inequality on $U_{80}$ applied to zero extensions gives coercivity on the zero boundary space, hence existence and uniqueness. Truncation gives $|h_0|\leq64$. Put $h_j=h_0-h_0(x)$. The local gradient estimate for the positive harmonic function $65+h_0$ gives a locally Lipschitz representative with $|\nabla h_j|\leq C(N)$ on $U_{32}$ \cite[Theorem 1.2]{HKX}. Multiplying $h_j$ by a cutoff equal to one on $U_8$ and supported in $U_{16}$ gives a function with bounded weak gradient. The Sobolev-to-Lipschitz property therefore gives a $C(N)$-Lipschitz bound for $h_j$ on $U_8$.

For $w=h_0-u_j$, harmonicity and the Laplacian bound yield
$$
 \int_{U_{64}}|\nabla w|^2\,\myd\mm
 =-\int_{U_{64}}\ip{\nabla u_j}{\nabla w}\,\myd\mm
 \leq128|\Lt u_j|(U_{64}).
$$
To obtain the inequality, approximate $w$ in $W^{1,2}_0$ by Lipschitz functions of compact support truncated to $[-128,128]$. Test the Laplacian of $u_j$ against these functions and pass to the limit in the gradient pairing.

We claim that
\begin{equation}\label{codimension:eq:energy}
 \langle|\nabla h_j-\nabla u_j|^2\rangle_{32}\leq Cr^{4a},
 \qquad \langle|\hess h_j|^2\rangle_{16}\leq Cr^{2a}.
\end{equation}
The first estimate follows by doubling. For the second, $h_j$ is locally a test function since it is locally Lipschitz and harmonic. Take a test cutoff $0\leq\phi\leq1$ supported in $U_{32}$, equal to one on $U_{16}$, with $|\Delta\phi|\leq C(N)$. The local improved Bochner inequality \cite[Propositions 2.13--2.14]{GV} gives
$$
 \int\phi|\hess h_j|^2\,\myd\mm
 \leq\tfrac12\int(\Delta\phi)(|\nabla h_j|^2-1)\,\myd\mm
 +|K|r^2\int\phi|\nabla h_j|^2\,\myd\mm .
$$
Here $\int\Delta\phi\,\myd\mm=0$. Since $|\nabla u_j|=1$ almost everywhere, the first estimate in \eqref{codimension:eq:energy} bounds the mean of $\big||\nabla h_j|^2-1\big|$ on $U_{32}$ by $Cr^{2a}$. This proves the claim.

For $R=1,4,8$ and $w\in W^{1,2}(U_{3R})$, the segment inequality \cite[Theorem 3.22]{D} and Lipschitz approximation give
\begin{equation}\label{codimension:eq:poincare}
 \langle |w-\langle w\rangle_R|\rangle_R
 \leq C(N)\langle|\nabla w|\rangle_{3R}.
\end{equation}
If $w$ is $L$-Lipschitz on $U_R$ and $w(x)=0$, then
\begin{equation}\label{codimension:eq:uniform}
 \sup_{U_{R/2}}|w|\leq C(N,L)\langle|\nabla w|\rangle_{3R}^{1/(N+1)} .
\end{equation}
Indeed, average $|w-\langle w\rangle_R|$ on a $\rho$-ball about $y\in U_{R/2}$, $0<\rho<1/2$. By Bishop--Gromov comparison,
$|w(y)-\langle w\rangle_R|\leq C(\rho+\rho^{-N}\langle|\nabla w|\rangle_{3R})$.
Apply the same bound at $x$ and optimize in $\rho$.

\subsection{One matrix for all scales}
\notationanchor{gram}Write $\Gr(H)_{jl}=\ip{\nabla H_j}{\nabla H_l}$ for the Gram matrix of a tuple $H$. The entries $G^{jl}=\ip{\nabla u_j}{\nabla u_l}$ are independent of $r$ since the two rescalings cancel. By \eqref{codimension:eq:energy}, replacing $u_j,u_l$ by $h_j,h_l$ costs $O(r^{2a})$ in mean on $U_4$. The gradient of $\ip{\nabla h_j}{\nabla h_l}$ is bounded by $C(|\hess h_j|+|\hess h_l|)$ on $U_{12}$ by polarization of \cite[(2.13)]{GV}. Thus \eqref{codimension:eq:poincare} gives
$$
 \langle|G^{jl}-\langle G^{jl}\rangle_4|\rangle_4\leq Cr^a .
$$
By doubling, the means at $r$ and at any scale in $[r/2,r]$ differ by at most $Cr^a$. Summing over successive dyadic scales and comparing with intermediate radii yields a matrix $G_x$ with
\begin{equation}\label{codimension:eq:gram}
 \langle|G^{jl}-(G_x)_{jl}|\rangle_4\leq Cr^a .
\end{equation}

Every finite principal submatrix of $G_x$ is positive semidefinite with unit diagonal and rank at most $\lfloor N\rfloor$. The corresponding pointwise matrices have these properties almost everywhere by the dimension bound on the tangent module \cite[Corollary 3.10]{BS}. For a fixed finite family, \eqref{codimension:eq:gram} bounds the distance of the limit matrix to this closed set by $Cr^a$ for arbitrarily small $r$.

\notationanchor{coordinates}Choose a positive definite principal submatrix $B=(G_x)_{JJ}$ of maximal size $k$. Write $d_J=(d_{p_j})_{j\in J}$ and set
$$
 A=B^{-1/2},\qquad F=A(d_J-d_J(x)),\qquad e_j=A(G_x)_{Jj}.
$$
Maximality gives $1-(G_x)_{jJ}B^{-1}(G_x)_{Jj}=0$, so $|e_j|=1$. Expanding the square using \eqref{codimension:eq:gram} gives
$$
 \langle|\nabla(u_j-e_j\cdot Au_J)|^2\rangle_4\leq C_jr^a .
$$
Apply \eqref{codimension:eq:uniform} with $R=1$ and use doubling on $U_3\subset U_4$. Restoring the original scale we get
$$
 \sup_{B_{r/2}(x)}|d_{p_j}-d_{p_j}(x)-e_j\cdot F|
 \leq C_j r^{1+a/(2(N+1))}.
$$
Taking $r=3d(x,y)$ proves \eqref{codimension:eq:first} for each fixed pole. From now on only the poles in $J$ are used.

\section{Moving a point while controlling two distances}\label{codimension:sec:flow}

We first prove the estimate for one endpoint that will be used along a flow. In the next lemma $d$ denotes the metric at the scale under consideration. We write $d_w=d(w,\cdot)$ and use a Borel choice of constant speed minimizing geodesics $\gamma_{wu}:[0,1]\to X$ from $w$ to $u$. These are unique for almost every pair \cite[Theorem 2.25 and Remark 2.26]{D}.

		\begin{lem}\label{codimension:lem:radial}
Let $h$ be harmonic on $B_8(o)$ in a nontrivial $\RCD(K,N)$ space, $1<N<\infty$. For $\mm\otimes\mm$-almost every $(w,u)\in B_2(o)^2$, writing $\ell=d(w,u)$ and $\gamma=\gamma_{wu}$, we have
\begin{equation}\label{codimension:eq:taylor}
 \left|\ip{\nabla h}{\nabla(d_w^2/2)}(u)-h(u)+h(w)\right|
 \leq \ell^2\int_0^1 s\,|\hess h|(\gamma_s)\,\myd s .
\end{equation}
		\end{lem}

		\begin{proof}
Every such segment lies in $B_4(o)$. By \cite[Proposition 2.13 and (2.19)]{GV} we may multiply $h$ by a test cutoff equal to one on a neighborhood of $\cb_4(o)$ and supported in $B_8(o)$. Thus we may use a global test function, still denoted by $h$.

Fix $w$ and put $b_w=\ip{\nabla h}{\nabla d_w}$. For fixed $0<t<1$, Deng's radial form of the second order differentiation formula of Gigli and Tamanini \cite{GT}, applied to $V=\nabla h\in H_C^{1,2}(TX)$, gives
\begin{equation}\label{codimension:eq:radialder}
 |b_w(u)-b_w(\gamma_t)|
 \leq \ell\int_t^1|\hess h|(\gamma_s)\,\myd s
\end{equation}
for almost every $u$. In fact, \cite[Lemma 3.21 and Remark 3.26]{D} gives the integrated identity on $[t,1]$ with integrand
$\ell\,\hess h(\nabla d_w,\nabla d_w)(\gamma_s)$ for every bounded, compactly supported density of $u$. Testing on arbitrary measurable subsets of $B_2(o)$ gives \eqref{codimension:eq:radialder}. The bound $|\nabla d_w|\leq1$ applies along these segments away from time zero by the compression estimate in \cite[Theorem 2.25]{D}.

Distribute $u$ according to normalized measure on $B_2(o)$. For $0<\delta<1$ the curves restricted to $[\delta,1]$ form a test plan after affine reparametrization. We use the original time variable below. Their speeds are bounded and their time marginals have density bounded by $C\delta^{-N}/\mm(B_2(o))$ by the same compression estimate. Along almost every curve,
$$
 \left|\ell+\tau(h\circ\gamma)'(t)\right|^2
 \leq\ell^2|\nabla(d_w+\tau h)|^2(\gamma_t)
$$
for almost every $t\geq\delta$ and every rational $\tau$, by the weak upper gradient inequality and $d_w(\gamma_t)=t\ell$. Expanding for both signs of $\tau$ at zero and using $|\nabla d_w|=1$ almost everywhere gives $(h\circ\gamma)'(t)=\ell b_w(\gamma_t)$. Letting $\delta\downarrow0$ and using continuity at $w$ gives
$$
 h(u)-h(w)=\ell\int_0^1 b_w(\gamma_t)\,\myd t .
$$

One can take $b_w(u)$ jointly Borel by polarizing the squared local slopes of $h\pm d_w$, which agree with the squared weak gradients almost everywhere for each $w$. Choose a Borel representative of $|\hess h|$. The segment inequality \cite[Theorem 3.22]{D} gives integrability of $\ell\int_0^1|\hess h|(\gamma_s)\,\myd s$ over the pairs. Thus by Fubini we may integrate \eqref{codimension:eq:radialder} in $t$ for almost every pair. Multiplying by $\ell$ and using the last identity proves \eqref{codimension:eq:taylor}.
		\end{proof}

\subsection{A flow with bounded compression}
\notationanchor{harmonic}We finish the proof of Proposition~\ref{codimension:prop:move}. Return to $(X,d_r,\mm)$ and the notation of Section~\ref{codimension:sec:distance}. Put
$$
 H=A h_J,\qquad F_r=A u_J=F/r,\qquad \rho=r^{2\alpha}.
$$
We have $|DH|\leq L$ on $U_{32}$, where $|DH|^2$ is the sum of the squared gradient norms of the components. Applying \eqref{codimension:eq:uniform} to $H-F_r$ componentwise with $R=8$ and using \eqref{codimension:eq:energy} gives $\sup_{U_4}|H-F_r|\leq Cr^{2a/(N+1)}\leq C\rho$. Since $ABA^T=I_k$, \eqref{codimension:eq:energy} and \eqref{codimension:eq:gram} give
\begin{equation}\label{codimension:eq:small}
 \langle|\Gr(H)-I_k|\rangle_4+\langle|\hess H|\rangle_{16}\leq Cr^a .
\end{equation}
The constants $C,L$ may depend on $A$.

Fix $q,z_1,z_2\in\cb_r(x)$ in the original metric and $|v|\leq r/(4(1+L))$. Set $\xi=v/r$, $h=\xi\cdot H$. Choose a test cutoff $\chi$ supported in $U_8$, equal to one on $U_4$, with $0\leq\chi\leq1$ and $|\nabla\chi|\leq C(N)$. The field $V_\chi=\chi\nabla h$, extended by zero, is a test vector field by localizing $h$ on a neighborhood of $\supp\chi$. In particular, $V_\chi$ has square integrable covariant derivative and
$$
 |V_\chi|\leq1/4,\qquad \Div V_\chi=\ip{\nabla\chi}{\nabla h}\in L^2\cap L^\infty .
$$
\notationanchor{flow}By the regular Lagrangian flow theorem of Ambrosio and Trevisan \cite{AT}, in the form \cite[Theorem 3.4, Proposition 3.19]{D}, the flow $\regflow_t$ of $V_\chi$ satisfies
$$
 (\regflow_t)_\#\mm\leq \exp(t\|(\Div V_\chi)^-\|_\infty)\mm\leq C\mm
 \qquad (0\leq t\leq1).
$$
Almost every trajectory has speed at most $1/4$. For $\rho<1/8$ almost every trajectory starting in $B_\rho^{d_r}(q)$ stays in $U_2$. We use the gradient flow as in the product lemma of Kapovitch and Wilking \cite[Lemma 2.1]{KW}. The displayed compression bound suffices after localization.

\subsection{One trajectory for both endpoints}
\notationanchor{rescaleddefect}Write $\mathcal D_H(u,w)=d_r(u,w)^2-|H(u)-H(w)|^2$ and define $\mathcal D_{F_r}$ analogously. Along $u=\regflow_t(y)$ with $y\in B_\rho^{d_r}(q)$ and $w\in U_2$, the chain rule \cite[Remark 3.3 and Proposition 3.6]{D} gives, for almost every pair $(y,w)$ and almost every $t$,
$$
 \frac{\myd}{\myd t}H(u)=\Gr(H)(u)\xi,\qquad
 \frac12\frac{\myd}{\myd t}d_r(u,w)^2
 =\ip{\nabla h}{\nabla(d_r(\cdot,w)^2/2)}(u).
$$
By bounded compression, Lemma~\ref{codimension:lem:radial} applies to $(w,u)$ for almost every such pair and time. The first identity gives
$$
 \tfrac12\tfrac{\myd}{\myd t}|H(u)-H(w)|^2
 = h(u)-h(w)+(H(u)-H(w))\cdot(\Gr(H)(u)-I_k)\xi .
$$
Subtracting this expression from the second identity cancels the term $h(u)-h(w)$ in \eqref{codimension:eq:taylor}. Since $d_r(u,w)\leq4$ and $|\xi|\leq1$, we obtain
\begin{equation}\label{codimension:eq:variation}
 \left|\tfrac{\myd}{\myd t}H(u)-\xi\right|
 +\left|\tfrac{\myd}{\myd t}\mathcal D_H(u,w)\right|
 \leq C\left(|\Gr(H)(u)-I_k|+\int_{\gamma_{wu}}|\hess H|\right),
\end{equation}
where the last integral uses arc length in $d_r$.

Choose $y,w_1,w_2$ independently according to normalized restrictions of $\mm$ to the $d_r$-balls of radius $\rho$ about $q,z_1,z_2$. Each ball has measure at least $c(N)\rho^N\mm(U_2)$ by volume comparison. For each $t$ and $l=1,2$, the law of $(\regflow_t(y),w_l)$ therefore has density at most $C\rho^{-2N}$ relative to normalized product measure on $U_2^2$.

The segment inequality \cite[Theorem 3.22]{D} bounds the mean of $\int_{\gamma_{wu}}|\hess H|$ over $U_2^2$ by $C\langle|\hess H|\rangle_6$. By \eqref{codimension:eq:small} and doubling, the expected time integral of the right side of \eqref{codimension:eq:variation}, summed over both endpoints, is bounded by
$$
 C\rho^{-2N}r^a=C\rho .
$$
The two expectations use the pair laws separately, so there is no further volume factor for the third point. Choose one triple satisfying this bound up to a factor of two for which both inequalities hold almost everywhere in time. The functions $H(\regflow_t(y))$ and $\mathcal D_H(\regflow_t(y),w_l)$ are absolutely continuous since the trajectories have bounded speed and $H$ is Lipschitz on $U_8$. Integrate \eqref{codimension:eq:variation} and put $q'=\regflow_1(y)$. Replacing $y,w_l$ by $q,z_l$ in the resulting estimates costs $O(\rho)$ by Lipschitz continuity. Since $H$ and $F_r$ vanish at $x$ and have uniformly bounded oscillation on $U_4$, replacing $H$ by $F_r$ costs another $O(\rho)$. Thus for $l=1,2$,
$$
 |F_r(q')-F_r(q)-\xi|+
 |\mathcal D_{F_r}(q',z_l)-\mathcal D_{F_r}(q,z_l)|\leq C\rho .
$$
Since $F_r=F/r$ and $\mathcal D_{F_r}=\mathcal D_F/r^2$, this proves \eqref{codimension:eq:move} for the same $q'\in\cb_{2r}(x)$ and both endpoints. This completes the proof of Proposition~\ref{codimension:prop:move}.\hfill$\square$

\chapter{Pointwise constancy of the regular dimension}\label{ch:regular-dimension}

\section{Logarithmic volumes on approximating manifolds}

Let $(M_i^n,g_i,p_i)$ be complete connected Riemannian manifolds without boundary, with $\Ric_{g_i}\geq -(n-1)g_i$. Suppose that $(M_i,d_{g_i},p_i)\pGH (X,d,p)$ in the pointed Gromov--Hausdorff sense and that $X$ has more than one point. We say that $x$ is $j$-regular if
$$
 (X,s^{-1}d,x)\pGH(\R^j,|\cdot|,0)\qquad\text{as }s\downarrow0.
$$
Equivalently, every tangent cone at $x$ is $\R^j$. Write $\reg_j$ for this set and $\reg=\bigcup_{j=1}^n\reg_j$.

Cheeger and Colding \cite[p.~408]{CheegerColdingI} asked whether $m=\dim_{\HH}X$ is integral and, if so, whether $\reg=\reg_m$. As explained in \chapref{published-results}, it can fail. For the essential dimension $k$ the almost everywhere statement follows from \cite{CheegerColdingI,ColdingNaberHolder}. Kapovitch and Li \cite[Theorem~1.9]{KapLi} showed that $k$ is the largest $j$ with $\reg_j\ne\varnothing$. Ren \cite[Theorems~1.1 and~1.2]{Ren} proved that every regular point has dimension $k$ on Ricci limits and, more generally, on finite-dimensional $\RCD$ spaces. We give alternative proofs of these two pointwise assertions. By fixing the radius of the balls and varying the scale over which we average their logarithmic volumes, we avoid the use of corrected heat entropy and Green-volume regularization.

		\begin{maintheorem}\label{ricci:thm:main}
There is a unique $k\in\{1,\ldots,n\}$ such that $\varnothing\ne\reg=\reg_k$.
		\end{maintheorem}

The proof for Ricci limits uses volume comparison, the segment inequality and harmonic splitting maps. We include the estimates on smooth manifolds, so the only limiting argument in the comparison of two points involves finitely many balls at a time. In particular, we need no calculus on $X$.

\subsection{Why two radii occur}
Consider the flat cylinder $\R\times(\R/\ell\mathbb Z)$. Balls of radius much smaller than $\ell$ have area $\pi r^2$. For $r\gg\ell$ the area is asymptotic to $2\ell r$. Thus the ratio of the areas at $r$ and $r/2$ can change from $4$ to $2$ on a smooth surface. When the cylinders collapse to a line, the order in which one chooses the radius and the surface matters.

\notationanchor{averages}On a manifold $M$ let $m$ be a positive constant times its Riemannian volume. Fix a smooth nonincreasing function $\psi$ on $[0,\infty)$, equal to one on $[0,1/2]$ and zero on $[3/4,\infty)$. Put
\begin{equation}\label{ricci:eq:averages}
 \begin{aligned}
 V_r(x)&=\int_M\psi(d(x,y)/r)\,\myd m(y),\qquad L_r(x)=\log V_r(x),\\
 A_s^x f&=\frac{1}{V_s(x)}\int_M\psi(d(x,y)/s)f(y)\,\myd m(y).
 \end{aligned}
\end{equation}
Here $r$ is the radius of the balls whose volumes we measure. The radius $s$ specifies the set of centers over which we average. In particular, $A_s^xL_r$ involves many balls of the \emph{same} radius $r$.

In $\R^j$, $V_s/V_{s/2}=2^j$ and $A_s^xL_r=A_{s/2}^xL_r$. We will prove approximate versions of both equalities on a ball close to Euclidean space, with an error independent of $0<r\leq s$. The second estimate requires some care since the geometry at radius $r$ may be quite different from the geometry at radius $s$.

To see why these estimates suffice, take $r=2^{-q}R$. At a $j$-regular point the first estimate predicts that $L_R(x)-L_r(x)$ grows like $qj\log 2$. The second lets us replace $L_r(x)$ by $A_R^x L_r$ at a cost small compared with $q$. At radius $R$ we can compare averages at different centers by a chain of overlapping balls, with a bounded error on each overlap. The number of balls depends on $R$ and the distance between the centers, but is independent of $q$. Thus the coefficient of $q$ must be the same at both ends of the chain.

Section~\ref{ricci:sec:osc} bounds the oscillation of $L_r$ by estimating its derivatives in gradient directions. Section~\ref{ricci:sec:radial} uses a radial vector field to compare two successive averages. In Section~\ref{ricci:sec:end} we sum the comparisons on a single approximating manifold and then let the number of scales tend to infinity.

\section{The oscillation of the logarithm of volume}\label{ricci:sec:osc}

In this section $\Ric_M\geq-(n-1)g$. Constants denoted by $C$ depend only on $n$ and our fixed cutoff and may change from line to line. For $0<r\leq1$, Bishop--Gromov comparison gives
\begin{equation}\label{ricci:eq:doubling}
 C^{-1}m(B_r(x))\leq V_r(x)\leq m(B_r(x)),\qquad
 |L_r(y)-L_r(x)|\leq C\quad(d(x,y)\leq r).
\end{equation}
For the last estimate use $B_r(y)\subset B_{2r}(x)$ and interchange $x,y$. Although $L_r$ is locally Lipschitz, the direct bound on its gradient is of order $1/r$. The following estimate has no such factor.

		\begin{lem}\label{ricci:lem:dir}
Let $B_t=B_t(o)$. For $0<r\leq1$ and $f$ smooth on $B_{t+1}$,
\begin{equation}\label{ricci:eq:direction}
 \int_{B_t}|\ip{\nabla L_r}{\nabla f}|\,\myd m
 \leq C\int_{B_{t+1}}|\hess f|\,\myd m.
\end{equation}
		\end{lem}

		\begin{proof}
Write $\ell=d(x,y)$, $d_x=d(x,\cdot)$ and let $\gamma$ be the unit-speed minimizing geodesic from $x$ to $y$. The cut locus has zero volume, so the following identities hold for almost every pair. The two derivatives of $d$ give the two end values of $(f\circ\gamma)'$ with opposite signs. Thus
$$
 \ip{\nabla d_y}{\nabla f}(x)+\ip{\nabla d_x}{\nabla f}(y)
 =\int_0^\ell \hess f(\dot\gamma,\dot\gamma)\,\myd u.
$$
Differentiate $V_r$ in $x$ and substitute this identity. Integrating the term at $y$ by parts, with $\Delta=\Div\nabla$, gives
\begin{equation}\label{ricci:eq:twoends}
 \begin{aligned}
 V_r(x)\ip{\nabla L_r}{\nabla f}(x)
 &=\int_M\psi(\ell/r)\Delta f(y)\,\myd m(y)\\
 &\quad+\int_M\frac{\psi'(\ell/r)}{r}
       \int_0^\ell\hess f(\dot\gamma,\dot\gamma)\,\myd u\,\myd m(y).
 \end{aligned}
\end{equation}
The kernel is Lipschitz and supported inside the domain of $f$. Both differentiation under the integral and weak integration by parts are valid for this kernel.

Divide by $V_r(x)$ and integrate over $B_t$. For the first term use $|\Delta f|\leq\sqrt n|\hess f|$, Fubini's theorem and \eqref{ricci:eq:doubling}. For the second, put $H=|\hess f|$ and parametrize the segment by $\gamma_{xy}(\tau)=\gamma(\tau\ell)$ for $0\leq\tau\leq1$. The factor $\ell/r$ is at most one. We need to bound
$$
 \int_{B_t}\frac{1}{m(B_r(x))}
 \int_{B_r(x)}\int_0^1 H(\gamma_{xy}(\tau))\,\myd\tau\,\myd m(y)\,\myd m(x).
$$
For $\tau\geq1/2$, radial volume comparison at $x$ bounds the integral in $y$ by $C\int_{B_r(x)}H\,\myd m$. In polar coordinates this follows by changing the radial variable from $v$ to $\tau v$ and comparing the Jacobians at $v$ and $\tau v$ for $v\leq1$. Integration in $x$ now gives the required bound, since for $d(x,z)<r$ the volumes of $B_r(x)$ and $B_r(z)$ are comparable.

For $\tau\leq1/2$, exchange $x$ and $y$ and replace $\tau$ by $1-\tau$. The old denominator is comparable to $m(B_r(y))$. The segment stays in $B_{t+1}$, so we may extend $H$ by zero outside that ball before enlarging the domain of integration. The same estimate applies. This division into halves is the key step in the segment inequality \cite[Theorem~2.11]{CheegerColdingWarped}.
		\end{proof}

		\begin{prop}\label{ricci:prop:osc}
If $0<r\leq s\leq1$ and $30s<\diam M$, then
\begin{equation}\label{ricci:eq:osc}
 \frac{1}{m(B_s(o))}\int_{B_s(o)}|L_r-A_s^oL_r|^2\,\myd m\leq C.
\end{equation}
		\end{prop}

		\begin{proof}
Rescale the metric to $s^{-2}g$ and the measure to $m/m(B_s(o))$. The new $L_{r/s}$ is $L_r-\log m(B_s(o))$, and the constant cancels in \eqref{ricci:eq:osc}. Hence we can take $s=1$, $m(B_1)=1$ and $\diam M>30$.

Choose a median $c$ of $L_r$ on $B_1$. Each of the two functions $w=(L_r-c)_+$ and $w=(c-L_r)_+$ is nonnegative and vanishes on at least half of $B_1$ in measure. We estimate them separately. The reason for using the median will become clear when we estimate the harmonic part.

\smallskip
\noindent\textit{Testing against Laplacians.}
Lemma~\ref{ricci:lem:dir} lets us test $w$ against $\Delta f$ for smooth functions $f$ of compact support. Every such Laplacian has integral zero, so testing this way cannot even detect an additive constant. We first estimate the part of $w$ that can be approximated by these Laplacians.
For $f\in C_c^\infty(B_6)$, the chain rule for the positive part and Lemma~\ref{ricci:lem:dir} give
$$
 \left|\int_{B_6}w\Delta f\,\myd m\right|
 \leq\int_{B_6}|\ip{\nabla L_r}{\nabla f}|\,\myd m
 \leq C\norm{\hess f}_2.
$$
Here we used $m(B_6)\leq C$ and extended $f$ by zero. All norms in this proof use $m$. The integrated Bochner formula gives
$$
 \norm{\hess f}_2^2
 =\norm{\Delta f}_2^2-\int_M\Ric(\nabla f,\nabla f)\,\myd m
 \leq\norm{\Delta f}_2^2+(n-1)\norm{\nabla f}_2^2.
$$
Since $\diam M>30$, there is a point at distance $12$ from $o$. Thus the Dirichlet Poincar\'e inequality \cite[Theorem~5.9]{Li} gives $\norm{f}_2\leq C\norm{\nabla f}_2$ on $B_6$. Now $\norm{\nabla f}_2^2=-\int f\Delta f\,\myd m$ yields
\begin{equation}\label{ricci:eq:dual}
 \left|\int_{B_6}w\Delta f\,\myd m\right|\leq C\norm{\Delta f}_2 .
\end{equation}

\smallskip
\noindent\textit{Controlling the harmonic part.}
Project $w$ orthogonally in $L^2(B_6)$ onto the closure of
$\{\Delta f\mid f\in C_c^\infty(B_6)\}$. Denote the projection by $b$. In \eqref{ricci:eq:dual} take $\Delta f$ tending to $b$ in $L^2(B_6)$. Since $\int_{B_6}wb\,\myd m=\norm{b}_2^2$, we get $\norm{b}_2\leq C$. Orthogonality says exactly that $h=w-b$ satisfies $\int h\Delta f\,\myd m=0$ for every such $f$. Thus $h$ is harmonic on $B_6$ by interior elliptic regularity.

We need both signs of $h$. Since $w\geq0$, the nonnegative subharmonic function $h^-=\max\{-h,0\}$ satisfies $h^-\leq |b|$. The mean value inequality gives $\sup_{B_2}h^-\leq C$. In fact one can apply \cite[Theorem~7.2]{Li} at $z\in B_2$ on $B_3(z)\subset B_5$, since $m(B_3(z))\geq m(B_1)=1$. The median now enters the proof. On the subset of $B_1$ where $w=0$ we have $h=-b$. This subset has measure at least $1/2$, so $\inf_{B_1}h\leq C$. Apply Harnack's inequality to $h+C+1>0$ on $B_2$, or integrate the gradient estimate for its logarithm \cite[Theorem~6.1]{Li} along radial segments. We get $\sup_{B_1}h\leq C$.

It follows that $\int_{B_1}w^2\,\myd m\leq C$. Summing over the two choices of $w$ controls $\norm{L_r-c}_{L^2(B_1)}$. Since $V_1(o)\geq c(n)>0$, Cauchy--Schwarz gives $|A_1^oL_r-c|\leq C$ as well.
		\end{proof}

\section{Two successive scales}\label{ricci:sec:radial}

\notationanchor{radial}We first do the calculation in $\R^j$. For $v\in\R^j$, set
$$
 W_j(t)=-\int_1^2 b^{j-1}\psi(bt)\,\myd b,\qquad \mathcal Z_j(v)=W_j(|v|)v.
$$
This field is smooth since $W_j$ is constant near zero. Differentiating $b^j\psi(bt)$ in $b$ gives
\begin{equation}\label{ricci:eq:euclid}
 \Div \mathcal Z_j(v)=jW_j(t)+tW_j'(t)=\psi(t)-2^j\psi(2t),\qquad t=|v|.
\end{equation}
The right hand side has integral zero. Its two terms are precisely the weights for comparing the averages at radii $1$ and $1/2$, up to a common factor. This explains the choice of $\mathcal Z_j$.

		\begin{lem}\label{ricci:lem:jump}
Let $1\le j\le n$. Suppose $\Ric_{g_i}\geq-\delta_i g_i$, $\delta_i\to0$, and
$(M_i^n,d_{g_i},o_i)\pGH(\R^j,|\cdot|,0)$. On each $M_i$ use any positive multiple $m_i$ of volume in \eqref{ricci:eq:averages}. Then
\begin{equation}\label{ricci:eq:jump}
 \frac{V_1(o_i)}{V_{1/2}(o_i)}\longrightarrow 2^j,\qquad
 \sup_{0<a\leq1}|A_1^{o_i}L_a-A_{1/2}^{o_i}L_a|\longrightarrow0 .
\end{equation}
		\end{lem}

		\begin{proof}
Normalize $m_i(B_1(o_i))=1$. This leaves both expressions unchanged. Below $B_t=B_t(o_i)$ and $\rho_i=d_{g_i}(o_i,\cdot)$.

The harmonic approximation in the almost splitting theorem \cite[Section~6]{CheegerColdingWarped}, \cite[Definition~1.20 and Lemma~1.21]{ChN} gives harmonic functions $u_i^1,\ldots,u_i^j$ on $B_5$, vanishing at $o_i$. Writing $u_i=(u_i^1,\ldots,u_i^j)$ and $G_i^{\alpha\beta}=\ip{\nabla u_i^\alpha}{\nabla u_i^\beta}$, we may arrange that on $B_3$
\begin{equation}\label{ricci:eq:split}
 \begin{gathered}
 |\nabla u_i|\leq C,\qquad \sup_{B_3}\bigl||u_i|-\rho_i\bigr|\longrightarrow0,\\
 \int_{B_3}\left(\sum_\alpha|\hess u_i^\alpha|^2+
 \sum_{\alpha,\beta}|G_i^{\alpha\beta}-\delta_{\alpha\beta}|^2\right)\myd m_i
 \longrightarrow0.
 \end{gathered}
\end{equation}
Here is how to obtain all the estimates for the same functions. For a unit vector $v$ take points approximating $-Lv$ and $Lv$ in the limit. The distance to the first point minus its value at $o_i$ approaches $z\mapsto v\cdot z$ on bounded balls as $i\to\infty$ followed by $L\to\infty$. The two points have small excess at the center. The harmonic replacement estimates in \cite[Section~6]{CheegerColdingWarped} give, by a diagonal choice, harmonic functions $u_i^v$ converging uniformly on interior balls to this linear function, with small mean square Hessian and $|\nabla u_i^v|^2\to1$ in mean. Subtract the value at $o_i$.

Take $v=e_\alpha$ for the components of $u_i$. This gives the radial approximation. For $\alpha\ne\beta$ also take $v=(e_\alpha+e_\beta)/\sqrt2$. The harmonic difference $u_i^v-(u_i^\alpha+u_i^\beta)/\sqrt2$ tends uniformly to zero on $B_4$. Its gradient tends uniformly to zero on $B_3$ by the interior gradient estimate (shift by a constant to make the function positive). Polarization gives convergence of the off-diagonal entries in mean. The uniform gradient bounds give the square estimate in \eqref{ricci:eq:split}.

Use these functions in the Euclidean vector field above. On $B_2$ put
$$
 Z_i^{\mathrm{rad}}=W_j(|u_i|)\sum_{\alpha=1}^j u_i^\alpha\nabla u_i^\alpha.
$$
By \eqref{ricci:eq:split} this field vanishes near and outside $\partial B_1$ within $B_2$ for large $i$. Extend it by zero to $M_i$. Harmonicity gives
$$
 \Div Z_i^{\mathrm{rad}}=W_j(|u_i|)\sum_\alpha G_i^{\alpha\alpha}
 +\frac{W_j'(|u_i|)}{|u_i|}
       \sum_{\alpha,\beta}u_i^\alpha u_i^\beta G_i^{\alpha\beta}.
$$
The quotient is zero near $u_i=0$. Replacing the Gram matrix by the identity and $|u_i|$ by $\rho_i$ costs $o(1)$ in $L^2(B_1)$. Thus \eqref{ricci:eq:euclid} gives
\begin{equation}\label{ricci:eq:rad}
 \Div Z_i^{\mathrm{rad}}=\psi(\rho_i)-2^j\psi(2\rho_i)+e_i,\qquad
 \norm{e_i}_2\longrightarrow0.
\end{equation}
Integration proves $V_1(o_i)-2^jV_{1/2}(o_i)=o(1)$. Since $V_{1/2}(o_i)\geq c(n)$, this proves the first assertion of \eqref{ricci:eq:jump}.

For the second assertion fix any $0<a\leq1$ and set $H=L_a-A_1^{o_i}L_a$. Proposition~\ref{ricci:prop:osc} gives $\norm{H}_{L^2(B_1)}\leq C$. The subtraction is important here. The norm of $L_a$ itself may tend to infinity as $a\downarrow0$. Lemma~\ref{ricci:lem:dir} applied to each $u_i^\alpha$ yields
$$
 \left|\int H\Div Z_i^{\mathrm{rad}}\,\myd m_i\right|
 =\left|\int\ip{\nabla L_a}{Z_i^{\mathrm{rad}}}\,\myd m_i\right|
 \leq C\sum_\alpha\int_{B_2}|\hess u_i^\alpha|\,\myd m_i=o(1).
$$
Also $|\int He_i\,\myd m_i|\leq C\norm{e_i}_2$. As $\int H\psi(\rho_i)\,\myd m_i=0$, equation \eqref{ricci:eq:rad} now gives
$$
 2^j V_{1/2}(o_i)|A_{1/2}^{o_i}L_a-A_1^{o_i}L_a|=o(1).
$$
The error bounds are uniform in $0<a\leq1$.
		\end{proof}

\section{Comparing two prescribed points}\label{ricci:sec:end}

		\begin{proof}[Proof of Theorem~\ref{ricci:thm:main}]
Let $x\in\reg_j$, $y\in\reg_k$ and choose $x_i\to x$, $y_i\to y$ along the given convergence. Take $m_i=\vol_{g_i}$. Fix $\eps>0$.

We first explain the choice of scales. There is $R_*>0$ such that for each fixed $0<s\leq R_*$ and all sufficiently large $i$ (depending on $s$),
\begin{equation}\label{ricci:eq:good}
 \left|\log\frac{V_s(x_i)}{V_{s/2}(x_i)}-j\log2\right|<\eps,\qquad
 \sup_{0<a\leq s}|A_s^{x_i}L_a-A_{s/2}^{x_i}L_a|<\eps .
\end{equation}
The same holds at $y_i$ with $k$ in place of $j$. If this failed at $x$, there would be $s_l\downarrow0$ with arbitrarily large failing indices for each $s_l$. Choose such an index $i_l$ so large that the pointed balls of radius $l$ in $(M_{i_l},s_l^{-1}d_{g_{i_l}},x_{i_l})$ and $(X,s_l^{-1}d,x)$ are within $1/l$ in pointed Gromov--Hausdorff distance. These rescaled manifolds converge to $\R^j$ and have Ricci curvature bounded below by $-(n-1)s_l^2$. Lemma~\ref{ricci:lem:jump} gives a contradiction. The change of scale replaces $a$ by $a/s_l$ in that lemma.

Fix $0<R\leq\min\{R_*,1\}$ with $40R<\diam X$. Given an integer $q\geq1$, let
$$
 s_l=2^{-l}R\quad(0\leq l\leq q),\qquad r=s_q.
$$
Choose one index $i$ large enough for \eqref{ricci:eq:good} at both centers for $s_0,\ldots,s_{q-1}$, with $\diam M_i>30R$ and $d_{g_i}(x_i,y_i)\leq d(x,y)+1$. We work on this one manifold until the last inequality.

The first estimate in \eqref{ricci:eq:good} adds up to
$$
 \big|L_R(x_i)-L_r(x_i)-qj\log2\big|\leq q\eps.
$$
For the second estimate use the \emph{same} $a=r$ at all $q$ scales. It gives
$$
 |A_R^{x_i}L_r-A_r^{x_i}L_r|\leq q\eps.
$$
Since $|A_r^{x_i}L_r-L_r(x_i)|\leq C$ by \eqref{ricci:eq:doubling}, we conclude that
\begin{equation}\label{ricci:eq:end}
 |L_R(x_i)-A_R^{x_i}L_r-qj\log2|\leq 2q\eps+C .
\end{equation}
An analogous inequality holds at $y_i$.

For completeness, we compare the terms at the fixed radius $R$. Divide a minimizing segment from $x_i$ to $y_i$ into at most $1+2(d(x,y)+1)/R$ pieces of length at most $R/2$. For consecutive vertices $b,c$, the ball $B_{R/2}(b)$ lies in both $B_R(b)$ and $B_R(c)$ and has volume comparable to each. Averaging the inequality
$$
 |A_R^bL_r-A_R^cL_r|\leq |A_R^bL_r-L_r(z)|+|L_r(z)-A_R^cL_r|
$$
over this common ball and using \eqref{ricci:eq:osc} bounds the left side by $C$. The same bound for $|L_R(b)-L_R(c)|$ follows from \eqref{ricci:eq:doubling}. Subtracting the two inequalities of the form \eqref{ricci:eq:end} gives
$$
 q|j-k|\log2\leq 4q\eps+C(n,R,d(x,y)).
$$
The last constant is independent of $q$ and of the manifold chosen for $q$. Divide by $q$ and let $q\to\infty$ with $R$ fixed. Then let $\eps\downarrow0$. This proves $j=k$. Existence of a regular point follows from \cite[Theorem~2.1]{CheegerColdingI}.
		\end{proof}

\section{A second proof on the limit space}

Let $(X,d,\mm)$ be a complete connected $\RCD(K,N)$ space with $K\in\R$, $1\leq N<\infty$, and $\supp\mm=X$. Assume that $X$ has at least two points. Let $\reg_j$ be the set of $x$ such that every pointed metric tangent at $x$ is isometric to $(\R^j,0)$, and put $\reg=\bigcup_{1\leq j\leq N}\reg_j$.

The pointwise conclusion suggested by \cite[p.~408]{CheegerColdingI} also makes sense for this larger class of spaces. Enlarging the finite dimension bound to a number greater than one if necessary, we can apply the following results. Mondino and Naber \cite{MN} proved that $\reg$ has full measure. Bru\`e and Semola \cite{BS} proved that one of the sets $\reg_j$ has full measure. The following statement concerns every regular point.

		\begin{maintheorem}\label{rcd:thm:main}
There is a unique integer $k$ such that $\varnothing\ne\reg=\reg_k$.
		\end{maintheorem}

We compare ball volumes at two scales. In Section~\ref{rcd:sec:osc} we use Deng's interpolation formula and local duality to bound the oscillation of the logarithm of the volume of a ball as its center varies. In Section~\ref{rcd:sec:scales} we hold the radius of these balls fixed and vary the radius over which their centers are averaged. This gives a direct comparison between any two regular points.

Write $N_0$ for the given dimension bound. Increase it to $N>N_0+2$ and rescale so that $K\geq-1$. Thus $N-j>1$ for each possible regular dimension $j$. Write $B_t=B_t(o)$ when the center is understood. Fix $\psi\in C^\infty([0,\infty))$ with $0\leq\psi\leq1$, equal to one on $[0,1/2]$ and zero on $[3/4,\infty)$. Define
\begin{equation}\label{rcd:eq:def}
 \begin{aligned}
 V_a(x)&=\int_X\psi(d(x,y)/a)\,\myd\mm(y),\qquad L_a(x)=\log V_a(x),\\
 A_s^x f&=\frac1{V_s(x)}\int_X\psi(d(x,y)/s) f(y)\,\myd\mm(y).
 \end{aligned}
\end{equation}
We take $0<a\leq s\leq1$. Constants $C$ may change from line to line and depend only on $N$ and $\psi$ unless indicated otherwise. By local doubling, $V_a(x)$ is comparable to $\mm(B_a(x))$ and $|L_a(x)-L_a(y)|\leq C$ when $d(x,y)\leq a$.

\section{Oscillation of logarithmic volumes}\label{rcd:sec:osc}

\notationanchor{covariant}We use the sign $\Delta=\Div\nabla$ and write $D(\Delta)$ for the domain of the $L^2$ Laplacian. We use the differential calculus of \cite{Gdg}. In particular, if $f\in D(\Delta)$ then $\nabla f\in H_C^{1,2}(TX)$, the closure of test vector fields in the covariant Sobolev norm, and its covariant derivative corresponds to $\hess f$ \cite[Proposition~3.3.18, Theorem~3.4.2 and the proof of Proposition~3.4.7]{Gdg}. All $L^p$ norms are taken with respect to $\mm$.

		\begin{lem}\label{rcd:lem:dir}
For $f\in D(\Delta)$, $t>0$ and $0<a\leq1$,
\begin{equation}\label{rcd:eq:dir}
 \int_{B_t}|\ip{\nabla L_a}{\nabla f}|\,\myd\mm
 \leq C\int_{B_{t+1}}\bigl(|\Delta f|+|\hess f|\bigr)\,\myd\mm .
\end{equation}
The estimate also holds for $f$ harmonic on a neighborhood of $\overline B_{t+1}$.
		\end{lem}

		\begin{proof}
\notationanchor{endpoints}Write $d_x=d(x,\cdot)$ and $\ell=d(x,y)$. For $\mm\otimes\mm$-almost every pair let $\gamma_{xy}$ denote the constant speed minimizing geodesic on $[0,1]$. Put
$$
 E_f(x,y)=\ip{\nabla d_y}{\nabla f}(x)+\ip{\nabla d_x}{\nabla f}(y).
$$
Apply \cite[Proposition~3.23, (29)]{D} to $\nabla f$. Since that identity holds against every bounded nonnegative density with compact support on $X\times X$, it gives
$$
 |E_f(x,y)|\leq\ell\int_0^1|\hess f|(\gamma_{xy}(\tau))\,\myd\tau
 \quad\text{for almost every pair}.
$$
Differentiation in $x$ and integration by parts in $y$ give
\begin{equation}\label{rcd:eq:ibp}
 V_a(x)\ip{\nabla L_a}{\nabla f}(x)
 =\int_X\left(\psi(\ell/a)\Delta f(y)+
                 \frac{\psi'(\ell/a)}{a}E_f(x,y)\right)\myd\mm(y).
\end{equation}
For the differentiation, localize the kernel in $x$ by a Lipschitz cutoff equal to one near $\overline B_t$. The relevant $y$ lie in a bounded set. For fixed $a$ the localized kernels depend continuously on $y$ in $L^2$ and are bounded in $W^{1,2}$. They are weakly continuous, hence strongly measurable in this separable Hilbert space. The differential commutes with their Bochner integral. The chain rule applies since $V_a$ is locally bounded away from zero.

Divide \eqref{rcd:eq:ibp} by $V_a(x)$ and integrate in $x$. The first term is bounded by doubling and Fubini's theorem. For the second, $\ell/a\leq1$ on the support. For $1/2\leq\tau\leq1$, contraction towards $x$ gives
$$
 \int_{B_a(x)} H(\gamma_{xy}(\tau))\,\myd\mm(y)
 \leq C\int_{B_a(x)} H\,\myd\mm,\qquad H\geq0 .
$$
Use $H=|\hess f|\mathbf1_{B_{t+1}}$. For $0\leq\tau\leq1/2$ interchange the endpoints, using $V_a(x)\asymp V_a(y)$ on $\ell<a$. Another application of Fubini proves \eqref{rcd:eq:dir}. This is the segment inequality argument of \cite[Theorems~2.25 and 3.22]{D}. For local harmonic functions use a cutoff and locality as in \cite[Remark~3.5]{BruePasqualettoSemola}. In particular the Laplacian term vanishes on $B_{t+1}$ in this case.
		\end{proof}

		\begin{prop}\label{rcd:prop:osc}
For $0<a\leq s\leq1$ and $30s<\diam X$,
\begin{equation}\label{rcd:eq:osc}
 \frac{1}{\mm(B_s(o))}\int_{B_s(o)}|L_a-A_s^oL_a|^2\,\myd\mm\leq C .
\end{equation}
		\end{prop}

		\begin{proof}
On $(X,s^{-1}d,\mm/\mm(B_s(o)))$ the logarithm at radius $a/s$ differs from $L_a$ by a constant. Thus we can take $s=1$, $\mm(B_1)=1$ and $\diam X>30$.

\notationanchor{test}Let $c$ be a median of $L_a$ on $B_1$, and let $w$ be either $(L_a-c)_+$ or $(c-L_a)_+$. For $f\in\Test_c^\infty(B_6)$ in the notation of \cite[(1.1)]{PZZ}, Lemma~\ref{rcd:lem:dir} and the chain rule give
\begin{equation}\label{rcd:eq:test}
 \left|\int w\Delta f\,\myd\mm\right|
 \leq C\bigl(\norm{\hess f}_2+\norm{\Delta f}_2\bigr)
 \leq C\norm{\Delta f}_2 .
\end{equation}
For the last inequality, the integrated Bochner inequality \cite[Theorem~3.3.8]{Gdg} bounds $\norm{\hess f}_2^2$ by $\norm{\Delta f}_2^2+\norm{\nabla f}_2^2$. The local Poincar\'e inequality on $B_{10}$ gives $\norm{f}_2\leq C\norm{\nabla f}_2$, since $f$ vanishes on a unit ball centered at distance $8$ from $o$ and that ball has mass bounded below by doubling. Integrate by parts to bound $\norm{\nabla f}_2$ by $C\norm{\Delta f}_2$.

Let $b$ be the orthogonal projection of $w$ onto the closure of $\Delta\Test_c^\infty(B_6)$ in $L^2(B_6)$. Then $\norm{b}_2\leq C$ by \eqref{rcd:eq:test}. The remainder $h=w-b$ is very weakly harmonic and hence harmonic on $B_6$ by the Weyl lemma \cite[Definition~1.2 and Theorem~1.3]{PZZ}. Since $h^-\leq |b|$, the mean value inequality for $h^-$ gives $h\geq-C$ on $B_2$. On a subset of $B_1$ of measure at least $1/2$ we have $h=-b$, so $\inf_{B_1}h\leq C$. Harnack's inequality applied to $h+C+1$ yields $\sup_{B_1}h\leq C$. We used \cite[Proposition~B.6]{GV} with radii $2$ and $1$, respectively.

Thus $\norm{w}_{L^2(B_1)}\leq C$ for either choice of sign. Summing the squares and using $V_1(o)\geq c(N)>0$ to replace the median by $A_1^o L_a$ proves \eqref{rcd:eq:osc}.
		\end{proof}

\section{Changing the averaging radius}\label{rcd:sec:scales}

For any locally bounded Borel function $f$ independent of $s$, put $\rho=d(x,\cdot)/s$. Differentiating \eqref{rcd:eq:def} gives
\begin{equation}\label{rcd:eq:differ}
 \begin{aligned}
 s\partial_s\log V_s(x)&=-\frac1{V_s(x)}\int \rho\psi'(\rho)\,\myd\mm,\\
 s\partial_s A_s^x f&=-\frac1{V_s(x)}\int (f-A_s^xf)\rho\psi'(\rho)\,\myd\mm.
 \end{aligned}
\end{equation}
For $f=L_a$ we always differentiate with $a$ fixed. By \eqref{rcd:eq:osc} the second expression is bounded by $C$ for $a\leq s$ and $30s<\diam X$.

		\begin{prop}\label{rcd:prop:der}
If $x\in\reg_j$, then
\begin{equation}\label{rcd:eq:der}
 \lim_{s\downarrow0}s\partial_s\log V_s(x)=j,\qquad
 \lim_{s\downarrow0}\sup_{0<a\leq s}|s\partial_s A_s^x L_a|=0 .
\end{equation}
		\end{prop}

		\begin{proof}
Along any sequence $s\downarrow0$, rescale by $d_s=s^{-1}d$ and $\mm_s=\mm/\mm(B_s(x))$. The pointed measured Gromov--Hausdorff limit is $(\R^j,|\cdot|,\omega_j^{-1}\mathcal L^j,0)$. Indeed, every measured tangent has Euclidean underlying space, so repeated application of the measured splitting theorem \cite{GS} determines its measure. The normalizing factor $\int_{B_s(x)}(1-d(x,y)/s)\,\myd\mm(y)$ in \cite[Remark~1.17]{BruePasqualettoSemola}, divided by $\mm(B_s(x))$, tends to $1/(j+1)$. The two measures differ at each scale by a constant factor, which preserves harmonicity.

In the rest of the proof all balls, averages, volumes and differential operators refer to the rescaled space with center $x$. Write $\rho=d_s(x,\cdot)$. By the harmonic approximation in the proof of \cite[Proposition~3.9]{BruePasqualettoSemola}, after passing to a subsequence we have harmonic maps $u=(u^1,\ldots,u^j)$ on $B_5$ with $u(x)=0$ such that
\begin{equation}\label{rcd:eq:harmonic}
 \begin{gathered}
 |\nabla u|\leq C\ \text{on }B_4,\qquad
 \norm{|u|-\rho}_{L^\infty(B_2)}=o(1),\\
 \sum_\alpha\norm{\hess u^\alpha}_{L^2(B_4)}
 +\sum_{\alpha,\beta}\norm{\ip{\nabla u^\alpha}{\nabla u^\beta}
                    -\delta_{\alpha\beta}}_{L^2(B_4)}=o(1).
 \end{gathered}
\end{equation}
In fact the construction there approximates the coordinate functions of the Euclidean factor strongly in $W^{1,2}$ on interior balls. The uniform Lipschitz bounds give locally uniform convergence and turn the $L^1$ estimate for the inner products into the $L^2$ estimate. The Hessian estimate follows from the localized Bochner inequality in the same proof.

For $b=a/s\in(0,1]$ let $G=L_b-A_1^xL_b$. This is exactly the centered function $L_a-A_s^x L_a$ in the original variables. By \eqref{rcd:eq:dir}, \eqref{rcd:eq:osc} and \eqref{rcd:eq:harmonic},
\begin{equation}\label{rcd:eq:pair}
 \norm{G}_{L^2(B_1)}\leq C,\qquad
 \int_{B_1}|\ip{\nabla G}{\nabla u^\alpha}|\,\myd\mm_s
 \leq C\int_{B_2}|\hess u^\alpha|\,\myd\mm_s=o(1).
\end{equation}
These bounds are uniform for all $b\in(0,1]$.

Consider $Z=\psi(|u|)\sum_\alpha u^\alpha\nabla u^\alpha$ on $B_2$, extended by zero. Its support lies inside $B_1$ for small $s$ by the choice of $\psi$. The product rule and $\Delta u^\alpha=0$ give
$$
 \begin{aligned}
 \Div Z
 &=\psi(|u|)\sum_\alpha |\nabla u^\alpha|^2+
 \frac{\psi'(|u|)}{|u|}\sum_{\alpha,\beta}u^\alpha u^\beta
               \ip{\nabla u^\alpha}{\nabla u^\beta}\\
 &=j\psi(\rho)+\rho\psi'(\rho)+o_{L^2(B_1)}(1).
 \end{aligned}
$$
The coefficient of the second sum vanishes near $u=0$. Integrating this identity against $1$ and then against $G$ yields
$$
 jV_1(x)+\int \rho\psi'(\rho)\,\myd\mm_s=o(1),\qquad
 \int G\rho\psi'(\rho)\,\myd\mm_s=o(1).
$$
For the second equality, $\int G\psi(\rho)\,\myd\mm_s=0$ and
$\int G\Div Z\,\myd\mm_s=-\int\ip{\nabla G}{Z}\,\myd\mm_s=o(1)$ by \eqref{rcd:eq:pair}. The $L^2$ error paired with $G$ is also $o(1)$ uniformly in $b$. Since $V_1(x)$ in the rescaled space is bounded below, \eqref{rcd:eq:differ} proves both assertions along the subsequence. The initial sequence was arbitrary.
		\end{proof}

		\begin{proof}[Proof of Theorem~\ref{rcd:thm:main}]
Fix $0<R\leq1$ with $30R<\diam X$. For $x\in\reg_j$, integration of the first limit in \eqref{rcd:eq:der} gives $L_r(x)=j\log r+o(|\log r|)$. For the second, fix $r<R$ and take $a=r$ throughout the integration. Then
$$
 |A_R^xL_r-A_r^xL_r|
 \leq\int_r^R\sup_{0<a\leq s}|s\partial_s A_s^x L_a|
                   \,\frac{\myd s}{s}=o(|\log r|).
$$
Indeed, below any sufficiently small fixed scale the supremum is arbitrarily small, and above it the integral is uniformly bounded. Since $A_r^xL_r=L_r(x)+O(1)$ by doubling, we have proved
$$
 \lim_{r\downarrow0}\frac{A_R^xL_r}{\log r}=j.
$$
If $d(x,y)\leq R/2$, the intersection $B_R(x)\cap B_R(y)$ contains $B_{R/2}(x)$, of measure comparable to both balls. Averaging over this common ball and using \eqref{rcd:eq:osc} gives $|A_R^xL_r-A_R^yL_r|\leq C$. A finite chain along a minimizing geodesic gives a bound independent of $r$ for any two points. The displayed limit is therefore the same at every regular point. Existence follows from \cite{MN}.
		\end{proof}

\chapter{Variation of small ball volumes along a geodesic}\label{ch:volume-variation}

Let $\gamma:(-2,2)\to X$ be a unit-speed minimizing geodesic. Set
$$
 Q_r(s,t)=\frac{\nu(B_r(\gamma(s)))}{\nu(B_r(\gamma(t)))},
 \qquad -1<s,t<1.
$$
Naber \cite[Conjecture 3.3(1)]{NaberQuestions} asks for a Lipschitz rate as the center moves. The printed inequality $Q_r(s,t)\le C|s-t|$ fails at $s=t$. The corresponding estimate for the variation is $|Q_r(s,t)-1|\le C|s-t|$, uniformly for small $r$. Interchanging $s,t$ and using $|s-t|\le2$ gives the equivalent estimate $|\log Q_r(s,t)|\le C'|s-t|$. We show that even a uniform H\"older bound of any exponent greater than $1/2$ fails.

\section{Failure of uniform Lipschitz control}

The heat flow estimates of \cite{ColdingNaberHolder} motivate the time scale of the construction.

		\begin{maintheorem}\label{volume-variation:main}
There exist a noncollapsed pointed limit $(X,d,\mu)$ of complete smooth three-manifolds with a common Ricci lower bound and a unit-speed line $\gamma$ such that for every $\alpha>1/2$,
$$
 \limsup_{r\downarrow0}\ \sup_{-1<s<t<1}
 \frac{|\log\mu(B_r(\gamma(t)))-\log\mu(B_r(\gamma(s)))|}{|t-s|^\alpha}
 =\infty .
$$
The metric on $X=\R^3$ comes from a continuous Riemannian tensor, and $\mu=\mathcal H^3$. In particular all its Euclidean volume densities equal one.
		\end{maintheorem}

We change radial distances in a transverse surface while keeping its area element fixed. A small background of positive Gaussian curvature absorbs the mixed Ricci component. An independent scalar factor supplies the necessary curvature in the direction of the line.

\section{The transverse surfaces}

\notationanchor{pulses}Write $(x,\rho,\phi)$ for the product of the real line with polar coordinates on the plane. Fix $0\le b\le1$, smooth, nonzero and supported in $(1/4,1/2)$. Let $\beta\ge0$ be smooth, supported in $(1/8,3/4)$ and at least one on $[1/4,1/2]$. Choose
$$
 r_j=2^{-j^2-10j},\qquad \alpha_j=c_0 j^{-2},\qquad \delta_j=\alpha_j\sqrt{r_j}.
$$
Take $c_0>0$ so small that $\sum \alpha_j\int\beta<1/4$. We use $j_0\le j\le k$, increasing $j_0$ below, with every bound independent of $k$. Define $f=f_k$ by
$$
 f(0)=0,\quad f'(0)=1,\qquad f''(\rho)=-\sum_j(\alpha_j/r_j)\beta(\rho/r_j).
$$
\notationanchor{transverse}Then $3/4\le f'\le1$ and $f=\rho$ near zero. Fix a smooth $0\le\zeta\le1$ supported in $(6,14)$ and equal to one on $[8,12]$. Put
$$
 \theta_j(x)=\delta_j\zeta(x/r_j),\qquad
 B(x,\rho)=\sum_j\theta_j(x)b(\rho/r_j).
$$
\notationanchor{slices}At any $x$ at most one pulse is active. Consider
$$
 k_x=e^{2B}\myd \rho^2+e^{-2B}f^2\myd \phi^2 .
$$
\notationanchor{sliceK}Its area element is $f\,\myd \rho\,\myd \phi$. Its Gaussian curvature is
$$
 K_x=-f^{-1}\partial_\rho\big[e^{-B}\partial_\rho(e^{-B}f)\big].
$$
It is nonnegative everywhere and at least $c \alpha_j/r_j^2$ on $r_j/4\le\rho\le r_j/2$. Indeed on this annulus the unperturbed curvature is at least $2\alpha_j/r_j^2$, and the difference is bounded by $C\delta_j/r_j^2$ by the displayed formula and $f\asymp r_j$. Elsewhere the perturbation vanishes. All constants in this comparison are independent of the number of annuli.

\section{The Ricci lower bound}

Choose a smooth nonnegative cutoff $\xi$ supported in $(5,15)$ and equal to one on $[6,14]$. With a large fixed $M$, set
$$
 w(x)=M\sum_j(\alpha_j/r_j)\xi(x/r_j),\qquad
 h(x)=-\chi(x)\int_{-\infty}^x (x-y)w(y)\,\myd y,
$$
\notationanchor{scaled}where $\chi$ is a smooth cutoff equal to one on $[-1,1]$ and zero outside $[-2,2]$. Choose $j_0$ large after $M$, so that $|h|+|h'|\le1$ by summability. We have $h''=-w$ on $[-1,1]$ and $|h''|\le C$ outside. Set
$$
 g_k=\myd x^2+g_x,\qquad g_x=e^{2h(x)} k_x .
$$
These smooth metrics are uniformly comparable to the Euclidean metric and complete.

		\begin{lem}
For suitable $M,j_0$ one has $\Ric_{g_k}\ge-Cg_k$ with $C$ independent of $k$.
		\end{lem}

		\begin{proof}
In the radial and circular directions the endomorphism $L=\tfrac12g_x^{-1}\partial_xg_x$ is diagonal with entries $h'+B_x,h'-B_x$, where $B_x=\partial_x B$. The Gauss and Codazzi identities give
\begin{align*}
 \Ric_{xx}&=-2h''-2(h')^2-2B_x^2,\\
 \Ric_{\rm tan}^{\sharp}&=e^{-2h} K_x\,{\rm Id}-\partial_x L-2h'L,\\
 \Ric_{x\,\cdot}&=\Div_{g_x}L-d_{\rm tan}(\operatorname{tr}L).
\end{align*}
The last expression, up to the sign convention for the normal, has only a radial component, of absolute coordinate size
$|\partial_\rho B_x+2(f'/f-\partial_\rho B)B_x|$.

The only region requiring a mixed estimate is
$6r_j\le x\le14r_j$, $r_j/4\le\rho\le r_j/2$. There
$$
 |B_x|\le C \alpha_j/\sqrt{r_j},\qquad
 |\partial_x^2 B|+|\Ric_{x\,\cdot}|_{g_x}\le C \alpha_j/r_j^{3/2}.
$$
The constants here require only $|h|+|h'|\le1$. In the tangential block the errors from $B_{xx}$ and $h'B_x$ are at most $C\sqrt{r_j}\,\alpha_j/r_j^2$. With $j_0$ sufficiently large the tangential block is bounded below by $c_1 \alpha_j/r_j^2$ times the identity, since $-h''\ge0$. The axial entry is at least
$2M \alpha_j/r_j-2-C \alpha_j^2/r_j$. The squared mixed norm divided by the tangential lower bound is at most $C_1 \alpha_j/r_j$. Fix $M>C_1+C+1$ and then increase $j_0$. Completing the square bounds the full tensor below by $-2g_k$ there. Off these regions all derivatives of $B$ vanish, and the uniform lower bound follows from $K_x\ge0$ and the upper bound for $h''$.
		\end{proof}

\section{The volume change}

		\begin{proof}[Proof of Theorem~\ref{volume-variation:main}]
The tensors converge uniformly relative to the Euclidean metric. Indeed the tails of $f_k/\rho$ and of $h$ are bounded by $C\sum_{j>k}\alpha_j$ and that of $B$ by $\sup_{j>k}\delta_j$. Each finite metric is smooth even on the axis, so the limit is continuous and uniformly positive. Lengths and distances converge with multiplicative error tending to zero. The measures converge to the volume form of this tensor, which equals normalized Hausdorff measure by local comparison with constant metrics, also in agreement with \cite{CheegerColdingI}. Every tangent is Euclidean. The axis $\gamma(x)=(x,0)$ minimizes by projection to $x$.

Use the limiting $f,h,B$. For $r=r_j$ take $s=3r$ and $t=10r$. On $|x-s|\le r$ every pulse is zero, and on $|x-t|\le r$ we have $B=\delta_j b(\rho/r)$. For a radius $r$ ball centered on the axis, curves of length less than $r$ stay in the corresponding slab. Also $|h(x)|\le 11r$ on both slabs since $h(0)=0$. Thus the two volumes differ by relative errors $O(r)$ from the product ball volumes for $h=0$ and transverse profiles $0$ and $\delta_j b(\rho/r)$, respectively.

\notationanchor{frozen}Here are details of this comparison. For a constant profile parameter $\tau\in[0,\delta_j]$ on the whole product put
$$
 D_\tau(\rho)=\int_0^\rho e^{\tau b(z/r)}\,\myd z,\qquad
 W_\tau(R)=4\pi\int_0^\infty (R^2-D_\tau(\rho)^2)_+^{1/2}f(\rho)\,\myd \rho .
$$
The radial path has least length from the pole by projection onto $D_\tau$. The formula follows by slicing the product ball. The actual volume lies between $e^{-22r}W_\tau(re^{-11r})$ and $e^{22r}W_\tau(re^{11r})$, using product paths for the inner inclusion. Since $D_\tau'\ge1$ and $f(\rho)\le D_\tau(\rho)$, substitution of $D_\tau$ bounds the increase between the two radii by the Euclidean shell volume $O(r^4)$. Also $W_\tau(r)\asymp r^3$ uniformly.

For $5r/8\le\rho\le3r/4$,
$$
 D_{\delta_j}(\rho)-\rho\ge\delta_j r\int b,\qquad
 D_{\delta_j}(\rho)<7r/8
$$
for large $j$. On this interval the integrand loses at least $c\delta_j r$ in its square root, and it never increases elsewhere. Since $f\ge3\rho/4$,
$$
 W_0(r)-W_{\delta_j}(r)\ge c\delta_j r^3.
$$
Now $r=o(\delta_j)$. The absolute logarithmic change is at least $c'\delta_j$ for large $j$. Division by $(7r_j)^\alpha$ gives divergence for every $\alpha>1/2$.
		\end{proof}

A constant rescaling fixes any prescribed strictly negative lower bound, with the same conclusion after arclength reparametrization. Even replacing the logarithmic difference by the absolute difference of the volume ratio from one leaves the counterexample unchanged.

\section{An approximating sequence with collapse}
To impose strict collapse on the original approximating sequence, replace $(\R^3,g_k)$ by $(\R^3,g_k)\times S^1_{\sigma_k}$, where $\sigma_k\downarrow0$. The Ricci lower bound is unchanged. Projection has distortion at most $\pi\sigma_k$. For each fixed $r>0$ the volume of a product ball divided by $2\pi\sigma_k$ lies between the base volumes at radii $r-\pi\sigma_k$ and $r$ for large $k$. Volume convergence and nullity of the limiting sphere give the same limit for these bounds. Dividing again by the corresponding expression at the base point and radius one gives the measure $\mu/\mu(B_1(p))$. The multiplicative constant cancels from every ratio $Q_r(s,t)$.

\chapter{Constancy of volume density along a minimizing geodesic}\label{ch:volume-density}

For a noncollapsed limit, the ratio $Q_r(s,t)$ of \chapref{volume-variation} converges to the ratio of the two volume densities. Naber \cite[Conjecture 3.3(2)]{NaberQuestions} asks whether this limit is one. In dimension one the interior of a minimizing segment has an interval neighborhood and density one. We consider $n\ge2$.

With a common lower sectional curvature bound, Petrunin's parallel transport theorem \cite[Theorem~1.1(A)]{PetParallel} identifies the normal cones along the interior of the segment. The tangent cones are then isometric, so the densities agree by volume convergence. Under a Ricci lower bound, Kapovitch and Li \cite[Theorem~1.5]{KapLi} obtain constancy of the rectifiable dimension of tangents taken along the same scales on a limit geodesic. This alone does not determine the density.

\section{Density and normalized volumes}

\begin{maintheorem}\label{volume-density:dens}
Let $(X,d)$ be a noncollapsed pointed Gromov--Hausdorff limit of complete $n$-manifolds with $\Ric\ge-\lambda g$, $n\ge2$. Then
$$
 \Theta(x)=\lim_{r\downarrow0}\frac{\mathcal H^n(B_r(x))}{\omega_n r^n}
$$
is constant along the interior of every minimizing geodesic. Here $\omega_n$ is the volume of the Euclidean unit ball.
		\end{maintheorem}

The density exists and is positive by Bishop--Gromov comparison and volume convergence \cite{CheegerColdingI}. Renormalizing the measure by a fixed constant does not change the resulting limit of ratios in \cite[Conjecture 3.3(2)]{NaberQuestions}. We use the heat regularization strategy of \cite{ColdingNaberHolder}. The Sobolev estimate below gives a uniform modulus of continuity. To prove constancy in the limit we additionally use cancellation on an annulus.

\section{Distance functions at comparable scales}

Work first on a complete smooth manifold with $\Ric\ge-\lambda g$,
\notationanchor{heated}$\lambda\ge0$. Let $\gamma$ be a unit-speed minimizing segment with endpoints $p,q$ and length at most $5$. Fix an interval $I$ of parameters at distance at least $1/4$ from the ends. Put $u=\gamma(t)$, $d_p=d(p,\cdot)$ and
$$
 P_z=\exp(z\Delta),\qquad f_s=s^{-2}\int_{s^2}^{2s^2}P_zd_p\,\myd z,
 \qquad \Ricshift=\Ric+\lambda g .
$$
\notationanchor{derivatives}Here $\Delta=\operatorname{div}\nabla$ and $s$ is small. Constants may depend on $n,\lambda$.

		\begin{lem}\label{volume-density:heat}
For each fixed $L\ge1$ one has
\begin{align}
 \int_I \avint_{B_{Ls}(u)} (|\hess f_s|^2+\Ricshift(\nabla f_s,\nabla f_s))\,\myd\vol\,\myd t&\le C_L,\label{volume-density:h}\\
 \int_I \avint_{B_{Ls}(u)}|\nabla f_s-\nabla f_{s/2}|^2\,\myd\vol\,\myd t&\le C_Ls^2.\label{volume-density:v}
\end{align}
In particular the constant for $L=2$ is independent of $s$.
		\end{lem}

		\begin{proof}
We use the parabolic Harnack inequality and Gaussian upper bound of Li and Yau \cite[Theorem~2.2 and Corollary~3.1]{LY}, and the Bochner semigroup inequality \cite{BGL}. We give the scale dependence, since losing a power of $s$ in \eqref{volume-density:h} would change the result.

Let $D_0=d(p,q)$. Choose a smooth nondecreasing function $\chi_0$ on $[0,\infty)$ that dominates the identity, is constant near zero and equals the identity from $1/8$ onwards. Put $u_p=\chi_0(d_p)$. By Laplacian comparison $\Delta u_p\le C$ distributionally, hence $P_z u_p\le u_p+Cz$. Indeed one may first compose with smooth increasing concave truncations of slope at most one, apply heat comparison and pass to the limit by the Gaussian bound. Use the same modification at $q$ and put $e_*=u_p+u_q-D_0\ge0$. On the central segment $u=\gamma(t)$ the modified distances equal the true ones and $e_*(u)=0$. Since $D_0-u_q\le d_p\le u_p$,
$$
 |P_z d_p(u)-d_p(u)|\le Cz,\qquad P_z e_*(u)\le Cz .
$$
Parabolic Harnack applied to $P_z e_*$ from $(y,z)$ to $(u,4s^2)$ yields
$P_z e_*(y)\le C_Ls^2$ for $y\in B_{Ls}(u)$ and $s^2/4\le z\le2s^2$. We claim
$$
 |f_s-f_{s/2}|\le C_Ls^2\quad\text{on }B_{Ls}(u).
$$
In fact for $z\le z'$ in this time range, the semigroup property gives
$$
 P_z u_p-P_{z'} u_p\ge-C(z'-z),\qquad
 P_z u_q-P_{z'} u_q\ge-C(z'-z).
$$
The sum is $P_z e_*-P_{z'} e_*\le C_Ls^2$, so each difference has absolute value at most $C'_Ls^2$. Finally $0\le u_p-d_p\le e_*$, and the same bound holds for the differences of $P_zd_p$. Averaging proves the claim.

Write $h_z=P_zd_p$ for $0<z\le4s^2\le1$. The bound $|\nabla h_z|\le e^{\lambda z}$ and the endpoint estimates on $I$ give
\begin{equation}\label{volume-density:deficit}
 0\le\int_I(e^{2\lambda z}-|\nabla h_z|^2)(u)\,\myd t\le Cz .
\end{equation}
For the second inequality use $|\nabla h_z|^2\ge2\partial_t h_z(\gamma(t))-1$ and integrate. For $Z=4s^2$, Bochner gives
$$
 2\int_{s^2}^{2s^2}e^{2\lambda(Z-z)}
 P_{Z-z}\big(|\hess h_z|^2+\Ricshift(\nabla h_z,\nabla h_z)\big)(u)\,\myd z
 \le e^{2\lambda Z}-|\nabla h_Z(u)|^2 .
$$
This follows by differentiating $e^{2\lambda(Z-z)}P_{Z-z}|\nabla h_z|^2$ in $z$. Equivalently one can integrate the nonnegative source in the heat equation for $e^{2\lambda z}-|\nabla h_z|^2$ on exhausting domains with zero boundary data for the source solution. This uses only comparison and positivity. The heat estimates for distances follow by truncation and the Gaussian tails, since distances grow linearly. 

We record why the lower bound needed here is uniform even for small ball volumes. The heat kernel has mass one by stochastic completeness under the Ricci lower bound. At time $s^2$ the Gaussian upper bound and Bishop--Gromov comparison bound its mass in $B_{(j+1)s}(u)\setminus B_{js}(u)$ by $C(1+j)^{2n}e^{-cj^2+Cj}$ for $j\ge1$. Indeed the volume in the denominator centered at the second variable is compared with $\vol B_s(u)$ by enlarging that ball by a factor $j+2$. Hence for a fixed $A=A(n,\lambda)\ge1$ at least half the mass lies in $B_{As}(u)$. For $x$ in this ball, $y\in B_{Ls}(u)$ and $2s^2\le Z-z\le3s^2$, Harnack gives
$$
 p_{s^2}(u,x)\le C_{A,L}p_{Z-z}(u,y).
$$
Integration in $x$ and volume comparison give
$$
 p_{Z-z}(u,y)\ge\frac{1}{2C_{A,L}\vol B_{As}(u)}
 \ge\frac{c_L}{\vol B_{Ls}(u)} .
$$
Insert this estimate in the Bochner inequality above, integrate in $t$, use \eqref{volume-density:deficit}, divide by $s^2$ and apply Jensen's inequality to obtain \eqref{volume-density:h}.

Finally set $w=f_s-f_{s/2}$. With a cutoff $\chi$ equal to one on $B_{Ls}$, supported in $B_{2Ls}$ and with $|\nabla\chi|\le C/s$, integration by parts gives
$$
 \int\chi^2|\nabla w|^2\le 2\int\chi^2|w\Delta w|+
 4\int w^2|\nabla\chi|^2 .
$$
Use the sup bound just proved, \eqref{volume-density:h} for both scales, $|\Delta f|\le\sqrt n\,|\hess f|$ and volume doubling. This proves \eqref{volume-density:v}.
		\end{proof}

\section{Radial transport to the center}

\notationanchor{cutoff}Assume also $\vol B_1(u)\ge v>0$ on $I$. Let $\psi$ be smooth on $[0,\infty)$, constant near zero and supported in $[0,1)$. Set
$$
 G_r(t)=r^{-n}\int\psi(d(u,w)/r)\,\myd\vol(w).
$$
\notationanchor{pairing}Use $\rho=d(u,\cdot)/r$, $dm=r^{-n}d\vol$, and denote by $w_a$ the point at fraction $a$ on the minimizing segment from $u$ to $w$. Write $E$ for its outward unit tangent in the original metric, using the initial direction of the ray to $w$ at $a=0$. Cut loci are negligible. For a smooth field $V$ define
$$
 J_a(V)=r^{-1}\int\psi'(\rho(w))\ip{V(w_a)}{E(w_a)}\,\myd m(w).
$$
At $a=0$ use the same definition with $V(u)=\dot\gamma(t)$ to obtain $J_0$. First variation gives $G_r'=-J_0$. All these expressions depend on $t$.

		\begin{lem}\label{volume-density:tel}
For dyadic $0<\eta\le1$,
$$
 \|J_0-J_\eta(\nabla f_{\eta r})\|_{L^2(I)}\le C_\psi\eta .
$$
This bound is independent of $v$. We will use $v$ for logarithmic volumes and in the argument on rescaled balls.
		\end{lem}

		\begin{proof}
For $0<a\le1$, polar Jacobian comparison gives
\begin{equation}\label{volume-density:contract}
 (w\mapsto w_a)_\#(m|_{B_r(u)})
 \le (1+Cr^2)a^{-n}m|_{B_{ar}(u)} .
\end{equation}
The sharper factor is $a^{-1}(\sinh(\kappa r)/\sinh(\kappa ar))^{n-1}$ with $\kappa^2=\lambda/(n-1)$ and the continuous convention at zero. For $b\in[a/2,a]$ this bounds the integral of a nonnegative function at $w_b$ by $C$ times its average on $B_{ar}(u)$, by the volume upper bound.

First change the evaluation point from $w_a$ to $w_{a/2}$ with $\nabla f_{ar}$ fixed. The change of $J$ is bounded by
$$
 \int|\psi'(\rho)|\rho\int_{a/2}^a|\hess f_{ar}(w_b)|\,\myd b\,\myd m(w).
$$
Its $L^2(I)$ norm is at most $Ca$ by \eqref{volume-density:contract} and \eqref{volume-density:h}. Changing the field at $w_{a/2}$ to $\nabla f_{ar/2}$ costs at most $Ca$ in the same norm by \eqref{volume-density:v}, including the factor $r^{-1}$. Sum over $a=\eta,\eta/2,\ldots$. On each fixed smooth manifold $d_p$ is smooth near the compact interior segment, so $\nabla f_{ar}(w_a)\to\dot\gamma(t)$ as $a\downarrow0$. This follows from local heat convergence in $C^1$ and Gaussian decay off the neighborhood. Fatou's lemma finishes the proof. No uniform injectivity radius enters the sum.
		\end{proof}

\subsection{A bound for ordinary balls}

The following variant keeps the constant independent of the thickness of a smoothing layer. It concerns the same normalization as density.

		\begin{prop}\label{volume-density:half}
\notationanchor{ball}Let $X$ satisfy the hypotheses of Theorem~\ref{volume-density:dens} and let $\gamma:(-2,2)\to X$ be unit-speed and minimizing. For $I=[-1,1]$ and all sufficiently small $r$,
$$
 g_r(t)=r^{-n}\mathcal H^n(B_r(\gamma(t)))\in W^{1,2}(I),
 \qquad \|g'_r\|_{L^2(I)}\le C(n,\lambda).
$$
If unit volumes along $\gamma|_I$ are bounded below by $v$, then
$$
 |\log g_r(t)-\log g_r(t')|\le C(n,\lambda,v)|t-t'|^{1/2}
 \qquad (t,t'\in I).
$$
		\end{prop}

		\begin{proof}
The derivative estimate uses no lower volume bound. For the smooth problem take $0\le\psi\le1$ nonincreasing, one on $[0,1/2]$ and zero near $1$. For $0<a\le1$ and $P\ge0$, \eqref{volume-density:contract} implies
\begin{equation}\label{volume-density:layer}
 \int_{a/4}^a\int|\psi'(\rho(w))|P(w_b)\,\myd m(w)\,\myd b
 \le Ca\avint_{B_{ar}(u)}P\,\myd\vol .
\end{equation}
Indeed after contraction the weight at $y=w_b$ is $|\psi'(\rho(y)/b)|$. Its integral in $b$ is at most $2a\|\psi'\|_{L^1}=2a$ by $z=\rho(y)/b$ on $1/2\le z\le1$. The density contributes at most $Ca^{-n}$ and $m(B_{ar})\le Ca^n$. In particular only the volume upper bound is used.

\notationanchor{dyadic}Set $M_a=(2/a)\int_{a/2}^a J_b(\nabla f_{ar})\,\myd b$. With a fixed field $\nabla f_{ar}$ the oscillation of $J_b$ on $[a/4,a]$ is at most the left side of \eqref{volume-density:layer} with $P=|\hess f_{ar}|$, by differentiation along the rays and $\rho(w)\le1$. This has $L^2(I)$ norm at most $Ca$ by \eqref{volume-density:h}. Replacing $\nabla f_{ar}$ by $\nabla f_{ar/2}$ on $[a/4,a/2]$ in the average defining $M_{a/2}$ costs at most
$$
 \frac{C}{r}\avint_{B_{ar}(u)}|\nabla f_{ar}-\nabla f_{ar/2}|\,\myd\vol
$$
by \eqref{volume-density:layer}, again of norm at most $Ca$. Thus $\|M_a-M_{a/2}\|_2\le Ca$ and $\|M_1-J_1(\nabla f_r)\|_2\le C$. The endpoint expression equals $-\int\psi(\rho)\Delta f_r\,\myd m$ by integration by parts. Its norm is bounded by \eqref{volume-density:h} and the volume upper bound. Summing as in Lemma~\ref{volume-density:tel} gives $\|G_r'\|_2\le C$ independently of the choice of profile.

Let the profiles increase to the indicator of $[0,1)$ and use weak compactness in $W^{1,2}$. For fixed $r$ pass from smooth geodesics to the limit by the approximation described at the start of the proof of Theorem~\ref{volume-density:dens} below. Volume convergence and sphere nullity identify the continuous limit. The same weak bound holds there. Bishop--Gromov gives $g_r\ge c(n,\lambda)v$, so the last assertion follows by integration and Cauchy--Schwarz.
		\end{proof}

\section{Radial tests in balls with small volume defect}

We record the part of volume cone rigidity needed below. In this section use a sequence of scaled smooth metrics $g'=r^{-2}g$ with $r\to0$, measure $m=\vol_{g'}$, $\rho=d_{g'}(u,\cdot)$ and $\scaledRic=\Ric_{g'}+\lambda r^2g'$. All derivatives here are for $g'$. Suppose that for every $R>0$
\begin{equation}\label{volume-density:cone}
 m(B_R(u))\longrightarrow c R^n,\qquad 0<c<\infty .
\end{equation}

		\begin{lem}\label{volume-density:rad}
There are smooth functions $b$ such that on each fixed ball, with $b_0=\rho^2/2$,
$$
 \|b-b_0\|_\infty+\|\nabla b-\nabla b_0\|_2+
 \|\hess b-g'\|_2+\|\scaledRic(\nabla b,\nabla b)\|_1\longrightarrow0 .
$$
On these balls $|\nabla b|$ and $|\Delta b|$ are uniformly bounded. For each fixed $A$, $\{b\le A\}$ is contained in a uniformly bounded ball.
		\end{lem}

		\begin{proof}
Take $b=\int_1^2P_z b_0\,\myd z-3n/2$, with heat operators for $g'$. \notationanchor{radialmeasure}Laplacian comparison gives the positive measure
$$
 \sigma_{\mathrm{rad}}=(n+C r^2\rho^2)m-\Lt b_0.
$$
Its mass on each fixed ball tends to zero. Indeed for a smooth compactly supported radial cutoff $\xi$ equal to one there, $0\le\xi\le1$, its integral against $\sigma_{\mathrm{rad}}$ equals
$$
 \int ((n+C r^2\rho^2)\xi(\rho)+\rho\xi'(\rho))\,\myd m\longrightarrow0
$$
by \eqref{volume-density:cone}. Cutoffs on $[0,2R]$ with derivative bounded by $C/R$ give $\sigma_{\mathrm{rad}}(B_R)\le C(1+R^2)m(B_{2R})$. These bounds grow at most exponentially.

For each fixed $0<\delta<1$, Gaussian upper bounds imply $P_z\sigma_{\mathrm{rad}}\to0$ locally uniformly for $\delta\le z\le2$. Indeed the volume of a unit ball at a bounded distance from $u$ has a positive lower bound by comparison, and the tail is bounded by a sum of $C_\delta \exp(-c_1 j^2+C_1 j)$ over integral annuli. Thus $P_z b_0-b_0\to nz$ locally uniformly for $1\le z\le2$, by integrating $\partial_zP_z b_0=P_z\Lt b_0$ from $\delta$ to $z$ and using $|P_\delta b_0-b_0|\le C(\rho\sqrt\delta+\delta)$. The heat identities follow by testing the distributional Laplacian with the kernel using cutoffs at infinity. For the kernel gradient in the boundary terms one can apply the reverse Poincar\'e estimate $|\nabla P_t f|^2\le C t^{-1}P_t(f^2)$ for bounded times to the kernel at half time. This estimate follows by integrating the semigroup gradient bound in the variance identity. Together with the Gaussian upper bound at fixed positive times it gives Gaussian decay in the other variable, using comparison of unit volumes. The moment estimate follows from $\int d(x,y)^2p_z(x,y)\,\myd m(y)\le Cz$ for $z\le2$, by comparison or Gaussian bounds and doubling at bounded scales. In particular $|b-b_0|\le C(1+\rho)$ globally.

It follows that $b-b_0\to0$ and $\Delta b=P_2 b_0-P_1 b_0\to n$ uniformly on bounded balls. The gradient estimate for the heat semigroup applied to $|\nabla b_0|=\rho$ bounds $|\nabla b|$ there. Testing $\Delta(b-b_0)$ with a cutoff times $b-b_0$ gives strong $L^2$ convergence of the gradients, since the total variations of both Laplacians are locally uniformly bounded.

Take $0\le\chi\in C^\infty_c(\R)$, equal to one on the range of $b$ on the desired ball. The integrated Bochner identity gives
\begin{align*}
 \int \chi(b)(|\hess b|^2+\scaledRic(\nabla b,\nabla b))\,\myd m
 &=\tfrac12\int|\nabla b|^2\Delta\chi(b)\,\myd m\\
 &\quad+\int(\Delta b-n)\Div(\chi(b)\nabla b)\,\myd m+o(1).
\end{align*}
The second integral tends to zero. In the first, replace $|\nabla b|^2/2$ by $b$ at cost $o(1)$, since $\Delta\chi(b)$ is bounded. Integration by parts gives $n\int\chi(b)\,\myd m+o(1)$. Subtract $2\Delta b-n$ inside the weighted integral on the left to conclude.
		\end{proof}

		\begin{cor}\label{volume-density:mixed}
For smooth functions $F$ with uniformly bounded local integrals of
$|\hess F|^2+\scaledRic(\nabla F,\nabla F)$, set $D=\Delta F$ and $A=\hess F(\nabla\rho,\nabla\rho)$. Then for $\varphi\in C_c^\infty(0,\infty)$,
\begin{equation}\label{volume-density:weak}
 \int\big[(1-n)\varphi(\rho)D+\rho\varphi'(\rho)(A-D)\big]\,\myd m=o(1).
\end{equation}
		\end{cor}

		\begin{proof}
Test $\Div(\hess F-Dg')=\Ric_{g'}(\nabla F,\cdot)$ against $\varphi(\sqrt{2b})\nabla b$, with coefficient extended by zero for $b\le0$. The $\scaledRic$ term tends to zero by Cauchy--Schwarz and Lemma~\ref{volume-density:rad}. For the subtracted $\lambda r^2g'$ term, put $\theta(s)=\varphi(\sqrt{2s})$ for $s>0$ and zero otherwise. Then $\Phi(s)=-\int_s^\infty\theta(v)\,\myd v$ gives $\nabla\Phi(b)=\theta(b)\nabla b$. Integrate by parts against $\nabla F$ on a fixed ball containing the support of $\Phi(b)$. The result is bounded by $Cr^2\|D\|_{L^1(B_R)}$ for fixed $R$. The covariant derivative of the test field differs in $L^2$ by $o(1)$ from
$\varphi(\rho)g'+\rho\varphi'(\rho)d\rho\otimes d\rho$.
This proves \eqref{volume-density:weak}. In particular the error is bounded by a quantity tending to zero times the square root of the indicated energy on a fixed ball, even when the gradient of $F$ itself is large.
		\end{proof}

\section{Cancellation on an annulus}

		\begin{proof}[Proof of Theorem~\ref{volume-density:dens}]
By restriction and rescaling it suffices to treat the following interval.
Let $\gamma$ be a unit-speed minimizing geodesic on $(-2,2)$ in the limit. Choose approximate endpoints at parameters $\pm 3/2$ in the approximating manifolds and join them by minimizing geodesics, parameterized by arclength from their midpoints. They converge locally uniformly to the indicated subsegment. Indeed any other limiting minimizer could be concatenated with the original outer pieces to produce a branching pair, contrary to nonbranching of finite-dimensional Ricci limits \cite[Theorem 1.3]{D}. On $I=[-1,1]$ both end margins exceed $1/4$ eventually. Noncollapse at a base point implies a uniform unit ball lower bound along these segments by volume comparison.

Choose a nonnegative nonzero $\psi$ as above with $\supp\psi'\subset(1/2,1)$. Fix $t_0<t_1$ in $I$. For radii $r\downarrow0$ pass to smooth approximants sufficiently far along the sequence that at the moving centers
$$
 r^{-n}\vol B_{rR}(u)\longrightarrow
 \omega_n\Theta(\gamma(t))R^n
$$
for every $t\in I$ and $R>0$. To see this, at each fixed $r$ volume convergence is uniform over $t\in I$ and $R\in[1/j,j]$ by compactness and zero measure of spheres. Choose the error after division by $r^n$ less than $1/j$ at the $j$th radius. Accordingly $G_r(t)\to c_\psi\Theta(\gamma(t))$, where $c_\psi=n\omega_n\int_0^1\psi(s)s^{n-1}\,\myd s>0$.

Fix a dyadic $0<\eta<1/8$. Use $g',m,\rho$ as in the preceding section and $F=r^{-2}f_{\eta r}$. The scaled quantities $D,A$ are the original trace and radial component of $\hess f_{\eta r}$. Also $\scaledRic(\nabla' F,\nabla' F)=\Ricshift(\nabla f_{\eta r},\nabla f_{\eta r})$. Lemma~\ref{volume-density:heat} bounds the integral in time of the energy on each fixed scaled ball by $C_{\eta,R}$. Thus \eqref{volume-density:weak} holds after time integration, even in $L^1(I)$ for the scalar error. Indeed the coefficients of the error in Corollary~\ref{volume-density:mixed} tend to zero pointwise in $t$ and are uniformly bounded by the estimates in Lemma~\ref{volume-density:rad}. More explicitly, let $a_j(t)$ be the sum of the $L^2$ error in the derivative of the test field, the square root of its $\scaledRic$ integral and $r_j^2$. If $E_j(t)$ denotes the integral of $|\hess F|^2+\scaledRic(\nabla F,\nabla F)$ on the fixed ball, the integrated error is at most $C\|a_j\|_{L^2(I)}(\int_I E_j)^{1/2}$. Only $a_j^2$ requires dominated convergence. On the smaller ball we have the stronger bound
\begin{equation}\label{volume-density:small}
 \int_I\int_{\rho\le 2\eta}(|D|+|A|)\,\myd m\,\myd t\le C\eta^n
\end{equation}
with $C$ independent of $\eta$, by \eqref{volume-density:h} with $L=2$.

For $V=\nabla f_{\eta r}$, integration by parts at $a=1$ and differentiation along each ray give
\begin{equation}\label{volume-density:j}
 -J_\eta(V)=\int\psi(\rho)D\,\myd m+
 \int_\eta^1\int\psi'(\rho(w))\rho(w) A(w_a)\,\myd m(w)\,\myd a .
\end{equation}
For fixed $a\ge\eta$ the two measures in \eqref{volume-density:contract}, omitting $1+Cr^2$, differ by $o(1)$ in total variation at each $t$. Indeed their masses have the same limit by \eqref{volume-density:cone}, and the displayed domination controls the positive part of the difference. Their densities relative to $m$ are bounded by $C_\eta$, so the spatial integral of the squared density difference is bounded by $C_\eta$ times the total variation. Apply dominated convergence to these integrals on $I\times[\eta,1]$. This permits testing against $A$, whose norm is bounded for fixed $\eta$. Substituting $\rho(w)=\rho(w_a)/a$ in the weight and changing variables $z=s/a$ gives
$$
 -J_\eta(V)=\int [\psi(\rho)D+\mathcal K_\eta(\rho)A]\,\myd m+o_{L^1(I)}(1),
 \qquad \mathcal K_\eta(s)=s^{1-n}\int_s^{s/\eta}\psi'(z)z^{n-1}\,\myd z .
$$

\notationanchor{kernels}Put $\mathcal K(s)=s^{1-n}\int_s^\infty\psi'(z)z^{n-1}\,\myd z$ and
$\varphi(s)=-(\psi(s)+\mathcal K(s))/(n-1)$. Direct differentiation yields
$$
 s\varphi'=\mathcal K,\qquad (1-n)\varphi-s\varphi'=\psi.
$$
Apply \eqref{volume-density:weak} with $\varphi$ multiplied by a smooth cutoff equal to zero for $s\le\eta$ and one for $s\ge2\eta$, of derivative at most $C/\eta$. Above $2\eta$ the integrand agrees exactly with $\psi D+\mathcal K_\eta A$. Below $2\eta$ the discrepancy is bounded by $C\eta^{1-n}(|A|+|D|)$ since $\mathcal K_\eta=0$ for $s<\eta/2$. By \eqref{volume-density:small},
$$
 \limsup_{r\downarrow0}\|J_\eta(\nabla f_{\eta r})\|_{L^1(I)}\le C\eta .
$$
Combining with Lemma~\ref{volume-density:tel} and integrating $G'_r$ from $t_0$ to $t_1$ gives
$c_\psi|\Theta(\gamma(t_1))-\Theta(\gamma(t_0))|\le C\eta$.
Only now let $\eta\downarrow0$.
		\end{proof}

The argument uses saturation of radial volume comparison at $\gamma(t)$ for each fixed $t$ along the diagonal sequence. The $L^2$ estimate in Proposition~\ref{volume-density:half} gives a half-H\"older modulus for normalized volumes on compact interior intervals under noncollapse. It does not bound their derivatives in $L^\infty$ uniformly in the radius. The example in \chapref{volume-variation} shows that the exponent is sharp.

\chapter{Almost isometric coordinates and smooth metrics}\label{ch:smooth-metrics}

\section{Smooth metrics and local coordinates}

A map is $L$-bi-Lipschitz if both it and its inverse on the image have Lipschitz constant at most $L$. Measures on noncollapsed spaces are $\HH^n$ with the normalization $\HH^n(B_1(0^n))=\omega_n$. We use a Riemannian distance on the target, with no completeness requirement on the open region.

		\begin{maintheorem}\label{almost:global}
Let $X$ be a noncollapsed limit of complete $n$-manifolds with a common lower Ricci bound, $n\ge2$. For each $\tau>0$ there is an open $U$ containing all regular points, with $\dim_{\mathcal H}(X\setminus U)\le n-2$, admitting a smooth structure and a smooth Riemannian metric $g$ with
$$
 (1+\tau)^{-1}d(x,y)\le d_g(x,y)\le(1+\tau)d(x,y)
 \qquad (x,y\in U).
$$
One can take $U$ to be the interior of the $\eps$-regular region in \cite[Theorem~5.14]{CheegerColdingI} for sufficiently small $\eps$.
		\end{maintheorem}

Cheeger and Colding \cite[Remark 5.15]{CheegerColdingI} asked for a bi-Lipschitz improvement of the bi-H\"older description of this region. Here the smooth structure and the metric are constructed together. The region may shrink with $\tau$. The following local assertion is the analytic input.

		\begin{maintheorem}\label{almost:flat}
Let $n\ge2$ and let $(X_j,d_j,\mathcal H^n,p_j)$ be noncollapsed $\RCD(-\kappa_j,n)$ spaces, $\kappa_j\to0$, converging in pointed Gromov--Hausdorff distance to $(\R^n,0)$. On every fixed open ball about $p_j$ there are, for all sufficiently large $j$, charts onto open subsets of $\R^n$ with bi-Lipschitz constants tending to one for the restricted distances.
		\end{maintheorem}

The regular-point chart theorem in \cite{OpenAICharts} gives a dimensional constant. We use the analytic estimates of that preprint through its Proposition 4.10 and its inverse-derivative estimate. The change in the construction is to recover the coefficient of the inverse Gram increment, including its direction. We integrate the Bochner measure with the heat kernel over the actual time interval of the increment, and average these matrices over small patches with a partition of unity. No summation of a uniform error over infinitely many scales is used. A separate smoothing argument passes from the resulting small-distortion charts to a smooth atlas.

\section{Analytic inputs and notation}

Replacing $\kappa_j$ by $\sup_{\ell\ge j}|\kappa_\ell|+j^{-1}$, we may assume that $\kappa_j\downarrow0$. We work first on expanding domains as in \cite[Lemma 2.2]{OpenAICharts}. To clarify the use of this result for a varying sequence, at any fixed large radius volume convergence \cite{DPG} gives convergence of the volume ratios at bounded centers to Euclidean ones. Bishop--Gromov and almost volume rigidity on larger balls give the estimates of \cite[(2.6)]{OpenAICharts} at every smaller scale. Harmonic approximation of the limiting coordinates, followed by the interior gradient estimate, gives \cite[(2.7)]{OpenAICharts} on each fixed domain, exactly as in the proof of that lemma. Choosing the domain radii $T_j\to\infty$ slowly gives $\kappa_j T_j^2\to0$ and all those estimates on the prescribed multiples of $T_j$. The estimates below use only these data. Passing to subsequences here is harmless, since one can start with any sequence of failures.

Suppress the sequence index and write $o(1)$ for errors tending to zero uniformly in all scale indices and testing centers, for fixed auxiliary parameters. Let $u$ be the harmonic coordinate map. Set \notationanchor{bochner}$G_{ab}=\ip{\nabla u_a}{\nabla u_b}$ and
$$
 \mathsf M=\tfrac12\Lt G+\kappa G\,\mathcal H^n .
$$
\notationanchor{quadratic}Here $\Lt G$ is the entrywise measure-valued Laplacian. The matrix measure $\mathsf M$ is positive semidefinite. Write $D[\xi]=\xi^TD\xi$, $|\xi|_D^2=D[\xi]$. With $r_i=2^{-i}$, $i\ge0$, let
$$
 \bar G_i(y)=\avint_{B_{r_i}(y)}G,\quad
 Q_i(x)=P_{r_i^2}(\chi G)(x)+\lambda r_i^2 I,\qquad H_i=Q_i^{-1},
$$
\notationanchor{heatkernel}where a time subscript denotes the heat operator $P_t$ with kernel $p_t(x,y)$. For $T=T_j$ choose $0\le\chi\le1$ equal to one on $B_T(p)$ and supported in $B_{2T}(p)$, with $|\nabla\chi|\le C/T$ and $|\Delta\chi|\le C/T^2$. Extend $\chi G$ by zero. As in the proof of \cite[Lemma~3.2, (3.6) and (3.13)]{OpenAICharts}, choose $\lambda>0$ tending to zero so that on each fixed testing ball
\begin{equation}\label{almost:heatflux}
 0\le \partial_t\big(P_t(\chi G)+\lambda t I\big)-2P_t(\chi\mathsf M)
 \le o(1)I\qquad (0<t\le1).
\end{equation}
Indeed the two error terms before adding $\lambda I$ are $-2\kappa P_t(\chi G)$ and the heat evolution of $G\Delta\chi+2\ip{\nabla\chi}{\nabla G}$. The first tends uniformly to zero by the gradient bound. The second has source supported outside $B_T(p)$ with $L^1$ norm at most $CT^{n-2}$ by Bochner's inequality and Cauchy--Schwarz. Its heat evolution is bounded by $CT^{n-2}t^{-n/2}\exp(-cT^2/t)$ on the testing ball. Take $\lambda$ just above the sum of these uniform bounds. Integrals without an indicated measure on $X$ use $\mathcal H^n$.

Here are the precise estimates we use. All assertions hold on fixed testing balls in the expanding sequence.

\smallskip
\noindent\textit{Coordinates.}
By \cite[Lemmas 2.3--2.5 and 3.2]{OpenAICharts}, $u$ is an open homeomorphism on $B_1(p)$ onto its image $\Omega$. We have $Q_0=I+o(1)$,
$$
 H_i\le H_{i+1}\le(1+o(1))H_i,\qquad
 H_i\le C r_i^{-1/8}I,\qquad \bar G_i(y)^{-1}=(1+o(1))H_i(x)
$$
for $d(x,y)\le C_0r_i$, in relative quadratic form notation for each fixed $C_0$. The normalized columns approximate Euclidean coordinates. In particular for $d(x,z)\le C_0 r_i$,
\begin{equation}\label{almost:sep}
 \big||u(z)-u(x)|_{H_i(x)}-d(x,z)\big|\le o(1)r_i .
\end{equation}
The central ellipsoid $|P-u(x)|_{H_i(x)}<c r_i$ lies in $u(B_{r_i}(x))$ whenever $B_{r_i}(x)\subset B_1(p)$. We also use the separation argument of \cite[Section 5.2]{OpenAICharts} on the larger harmonic domain to exclude distant preimages.

\smallskip
\noindent\textit{Quadratic sums.}
\notationanchor{sums}Set
$$
 \mathsf M_i=r_i^{2-n}\mathsf M(B_{r_i}(x)),\qquad
 \mathsf F_i=2^{-i/2}I+\sum_{l=0}^i 2^{-(i-l)/2}\mathsf M_l,\qquad \xi_i=H_i(x)\xi.
$$
\notationanchor{decrement}We use \cite[(3.26), (3.31) and (3.25)]{OpenAICharts}, respectively, with $R_i=\bar G_i$, $N_i=\mathsf M_i$, $\gamma=1/2$ and $a=1/16$ in that paper. Thus $4a<\gamma$ and
\begin{align}
 \sum_{i<k}\mathsf F_i[\xi_i]&\le C H_k[\xi],\label{almost:conv}\\
 |\bar G_i(y)^{-1}\xi-\xi_i|_{Q_i(x)}^2&\le C \mathsf F_i[\xi_i]\qquad(d(x,y)\le 4r_i),\label{almost:normerr}\\
 H_i(\Delta_i^Q)H_i&\le H_{i+1}-H_i
 \le (1+o(1))H_i(\Delta_i^Q)H_i,\qquad \Delta_i^Q=Q_i-Q_{i+1}.\label{almost:dec}
\end{align}
All matrices without an indicated center are at $x$. For each fixed $L>1$, $r_i^{2-n} \mathsf M(B_{Lr_i}(y))\le o(1)Q_i(x)$ when $d(x,y)\le4r_i$ by \cite[Lemma 2.4]{OpenAICharts} and nearby normalization. These balls lie where $\chi=1$ for sufficiently late spaces.

\smallskip
\noindent\textit{Directional control.}
\notationanchor{directional}For each fixed $L>1$, \cite[Proposition~4.10, (4.46)]{OpenAICharts} supplies positive functions $\mathsf E_i$ with $\sup_x\sum_i \mathsf E_i(x)=o(1)$ and a positive lower bound for each fixed space and scale, such that for $x,z,y\in B_1(p)$ with $d(x,y),d(z,y)\le4r_i$,
\begin{equation}\label{almost:direction}
 r_i^{2-n}\mathsf M(B_{Lr_i}(y))[\bar G_i(y)^{-1}(u(x)-u(z))]
 \le C_L r_i^2(\mathsf E_i(x)+\mathsf E_i(z)).
\end{equation}
The summability argument uses the volume estimate in \cite[Lemma~4.2]{OpenAICharts}. We record the curvature term explicitly. Fix $S$ as in \cite[(4.2)]{OpenAICharts} with $C_{\rm sep}=4$. For $a\in B_4(p)$ and $r=r_i$, put $V_a(t)=\HH^n(B_t(a))$, $A_a(t)=t^{-n}V_a(t)$ and
$$
 \mu_i^a=(n+C_0\kappa r^2)\HH^n-\Lt\bigl(d(a,\cdot)^2/2\bigr).
$$
Laplacian comparison gives $\mu_i^a\ge0$ on $B_{16Sr}(a)$ for $C_0=C_0(n,S)$ sufficiently large. Testing the Laplacian against radial cutoffs gives $\Lt(d(a,\cdot)^2/2)(B_t(a))=tV_a'(t)$ for almost every $t$. Hence
$$
 \begin{aligned}
 c(n,S)r^{-n}\mu_i^a(B_{8Sr}(a))
 &\le\int_{8Sr}^{16Sr}\frac{\mu_i^a(B_t(a))}{t^{n+1}}\,\myd t
 \\
 &=A_a(8Sr)-A_a(16Sr)+C_0\kappa r^2\int_{8Sr}^{16Sr} A_a(t)\,\frac{\myd t}{t}.
 \end{aligned}
$$
By \cite[(2.6)]{OpenAICharts} the last term is at most $C(n,S)\kappa r^2$. Thus we use $C(n,S)\kappa r_i^2$ in place of $\kappa r_i^2$ inside the braces in \cite[(4.15)]{OpenAICharts}. The volume differences sum to $A_a(8Sr_N)-A_a(16S)=o(1)$ uniformly in $a$ and $N$, and $\sum_{i\ge0}r_i^2=4/3$. This proves the bound in \cite[(4.10)]{OpenAICharts}.

\section{Matching the inverse increments}

\notationanchor{integrated}Fix $L>8$ and $0<\rho<1/16$. Write $r=r_i$ and define
\begin{align*}
 \mathsf K_i(y,z)&=\int_{r^2/4}^{r^2}p_t(y,z)\,\myd t,\\
 C_{i,y}&=\int_{B_{Lr}(y)}\mathsf K_i(y,z)\,\myd \mathsf M(z),\qquad
 D_{i,y}=\bar G_i(y)^{-1}C_{i,y}\bar G_i(y)^{-1}.
\end{align*}
The time integral carries no factor two. The factor two appears in differentiating the Gram field and once again when changing a squared length. Since $\mathsf K_i\le Cr_i^{2-n}$ and $\mathsf M$ is positive semidefinite, $D_{i,y}$ is bounded above as a quadratic form by $Cr_i^{2-n}\bar G_i(y)^{-1}\mathsf M(B_{Lr_i}(y))\bar G_i(y)^{-1}$. Thus \eqref{almost:direction} applies to this weighted integral.

		\begin{lem}\label{almost:match}
\notationanchor{combinations}At each $x$ and $i$ take any finite convex combination
$S_i=\sum_y\theta_{i,y}D_{i,y}$ with $d(x,y)\le4\rho r_i$. Then uniformly in $k$ and the choices,
\begin{equation}\label{almost:exact}
 \left|\left(I+2\sum_{i<k}S_i-H_k\right)[\xi]\right|
 \le \big(C\rho+Ce^{-cL^2}+o(1)\big)H_k[\xi].
\end{equation}
Here $C,c$ are independent of $\rho,L$. With at most $J$ summands per scale and $Z_i$ the unweighted sum over these centers, $Z_i\le o(1)H_i$ and $\sum_{i<k}Z_i\le C_J H_k$.
		\end{lem}

		\begin{proof}
First, for every fixed $c'>0$ the positive semidefinite matrix
$$
 r^{2-n}\int e^{-c'd(x,z)^2/r^2}\chi(z)\,\myd \mathsf M(z)
 \le C_{c'} \mathsf F_i .
$$
Indeed use $B_r(x)$ and shells with outer radii $2^h r\le1$ for $1\le h\le i$. The shell coefficient of $\mathsf M_{i-h}$ is at most $2^{h(n-2)}e^{-c'4^{h-1}}\le C_{c'}2^{-h/2}$. Outside the unit ball use $(\chi \mathsf M)(B_R(x))\le C R^{n-2} I$ for $R\ge1$ from \cite[(3.12)]{OpenAICharts}. The remaining term is bounded by $C_{c'}r^{1/2}I$. Choices of open or closed boundaries in this partition can be made by assigning each boundary to the next shell.

The heat kernel estimates of \cite[(3.1) and Lemma 3.1]{OpenAICharts} yield
$$
 |\mathsf K_i(y,z)-\mathsf K_i(x,z)|\le C\rho\,r^{2-n}e^{-c d(x,z)^2/r^2}.
$$
For this pointwise estimate apply the local Sobolev-to-Lipschitz bound in the first variable on a ball about $x$ at scale $r$ and use continuity in the source pole, as in that lemma. The part omitted by the truncation has $d(x,z)\ge(L-1)r$, so it gains $Ce^{-cL^2}$ by retaining half the Gaussian. Integrating \eqref{almost:heatflux} from $r^2/4$ to $r^2$ gives
$$
 \left\|\Delta_i^Q-2\int \mathsf K_i(x,z)\chi(z)\,\myd \mathsf M(z)\right\|_{\rm op}
 \le o(1)r^2 .
$$
Thus for every $v$
\begin{equation}\label{almost:kernel}
 |(2C_{i,y}-\Delta_i^Q)[v]|\le (C\rho+Ce^{-cL^2}+o(1))\mathsf F_i[v].
\end{equation}
Also $0\le C_{i,y}\le C \mathsf F_i$ by the Gaussian bound, and $C_{i,y}\le o(1)Q_i(x)$ by the fixed-radius mass estimate.

Set $e_{i,y}=\bar G_i(y)^{-1}\xi-\xi_i$. Equation \eqref{almost:normerr} gives $C_{i,y}[e_{i,y}]\le o(1)\mathsf F_i[\xi_i]$. Cauchy--Schwarz for $C_{i,y}$ therefore gives
$$
 |D_{i,y}[\xi]-C_{i,y}[\xi_i]|\le o(1)\mathsf F_i[\xi_i].
$$
Averaging with weights of sum one preserves all three error bounds. Apply \eqref{almost:kernel} at $\xi_i$ and sum using \eqref{almost:conv}. By \eqref{almost:dec} the sum of $(\Delta_i^Q)[\xi_i]$ differs from $(H_k-H_0)[\xi]$ by at most $o(1)H_k[\xi]$. Since $H_0=I+o(1)$ this proves \eqref{almost:exact}. Summing the individual upper estimates gives the claim for $Z_i$, and relative smallness follows directly by conjugation. In particular no factor depending on the number of patches multiplies $\rho$ in \eqref{almost:exact}.
		\end{proof}

\section{The coordinate correction}

\notationanchor{partition}Choose a maximal $\rho r_i$-separated family in $B_1(p)$. Use a smooth cutoff $\psi$ on $\R^n$, one on the radius two ball, zero outside the radius three ball, with derivatives bounded by $C^{m+1}(m!)^2$. As in \cite[Section 5.2]{OpenAICharts}, put
$$
 \phi_y(P)=\psi\big((\rho r_i)^{-1}\bar G_i(y)^{-1/2}(P-u(y))\big),
 \qquad \theta_y=\phi_y\prod_{z<y}(1-\phi_z)
$$
in an arbitrary finite ordering, using $0\le\psi\le1$. At least one $\phi_y(u(x))$ equals one by \eqref{almost:sep}, so $\sum_y\theta_y=1$ on $\Omega$. On the support at $u(x)$ one has $d(x,y)\le4\rho r_i$. Indeed the inverse growth and dyadic separation in \cite[Section 5.2]{OpenAICharts} first give $d(x,y)\le C_0r_i$, and then \eqref{almost:sep} gives this sharper assertion for fixed $\rho$. Hence there are at most $J(n)$ active supports by doubling. In $H_i(x)$ units the derivatives of the weights have bounds $C_\rho^{m+1}(m!)^2r_i^{-m}$ by the product rule, since only the active factors contribute.

\notationanchor{correction}For each center $y$ at scale $i$ choose $z_y\in u^{-1}(\Omega\cap\supp\phi_y)$ with $\mathsf E_i(z_y)$ at most twice the infimum on this preimage. This is possible by the positive lower bound at the given scale. Define
$$
 v_i(P)=\sum_y\theta_y(P)D_{i,y}(P-u(z_y)),\qquad
 h_0(P)=P,\quad h_{i+1}=h_i+J_i^{-T}v_i,\qquad J_i=Dh_i .
$$
In $Z_i$ include all active $\phi_y$ supports, including zero weights. We detail why the derivative iteration of \cite[Section 5]{OpenAICharts} is applicable with its leading coefficient unchanged.

		\begin{lem}\label{almost:iteration}
Choose $L$ large and $\rho$ small so that $C\rho+Ce^{-cL^2}<1/8$ in Lemma~\ref{almost:match}. For sufficiently late spaces the maps $h_i$ are smooth on $\Omega$ and for all $i,x$
\begin{align}
 \left|\left(J_i(u(x))^TJ_i(u(x))-H_i(x)\right)[\xi]\right|
 &\le (C\rho+Ce^{-cL^2}+o(1))H_i(x)[\xi],\label{almost:diff}\\
 \|D^2 h_i(u(x))\|_{H_i(x)\to\R^n}&\le C_{\rho,L}r_i^{-1},\qquad
 \|h_{i+1}-h_i\|_\infty\le o(1)r_i .\label{almost:tail}
\end{align}
		\end{lem}

		\begin{proof}
The coefficients $C,c$ of $\rho$ and the exponential error in \eqref{almost:diff} come from Lemma~\ref{almost:match} and are independent of $\rho,L$. The constants in the terms tending to zero may depend on both parameters. Increase a number $\epsilon=o(1)$ so that $Z_i\le\epsilon H_i$ and $\sum_i \mathsf E_i\le\epsilon$. At $u(x)$ abbreviate $q_i=|\xi|_{H_i}$, $\mathsf E_i=\mathsf E_i(x)$, $z_i=Z_i[\xi]$. For each active center, \eqref{almost:direction} and $\mathsf K_i\le C r_i^{2-n}$ imply
$$
 D_{i,y}[u(x)-u(z_y)]\le C r_i^2 \mathsf E_i .
$$
For $D=D_{i,y}$ one has $|Dw|_{Q_i}^2\le\epsilon D[w]$. Applying the product rule to the field gives
\begin{align*}
 |v_i|_{Q_i}&\le C r_i\sqrt{\epsilon \mathsf E_i},\qquad
 Dv_i\xi=S_i\xi+e_i,\qquad |\xi^T e_i|\le C q_i\sqrt{z_i \mathsf E_i},\\
 |Dv_i\xi|_{Q_i}&\le C\sqrt\epsilon(\sqrt{z_i}+q_i\sqrt{\mathsf E_i}),\\
 r_i|D^2 v_i(\xi,\xi)|_{Q_i}&\le C q_i(\sqrt{z_i}+q_i\sqrt{\mathsf E_i}).
\end{align*}
For the error pairing use $|\xi^TDw|\le\sqrt{D[\xi]D[w]}$ on every differentiated weight. In all orders,
$r_i^{m-1}\|D^m v_i\|_{H_i\to Q_i}\le\epsilon C^{m+1}(m!)^2$.
These are precisely the field bounds of \cite[Lemma 5.1]{OpenAICharts}.

Use the provisional metric bounds $\tfrac14 H_i\le J_i^T J_i\le4H_i$. The all-orders estimate \cite[Lemmas 5.2 and 5.3]{OpenAICharts} propagates
$$
 r_i^{m-1}\|D^m h_i\|_{H_i\to\R^n}\le B^{m-1}(m!)^3,\qquad m\ge2 .
$$
Here $B$ is fixed before choosing $\epsilon$. The hypotheses for the one-step estimate are the old metric and jet bounds, the field bounds above, $r_{i+1}=r_i/2$ and $H_{i+1}\ge H_i$. In particular it requires no estimate on the inverse at the next level.

Here is the propagation argument to check that the smaller patch size causes no loss at high orders. At $u(x)$ change variables by $P=u(x)+r_i H_i^{-1/2}X$ and replace $h_i,v_i$ by
$$
 h(X)=r_i^{-1}(h_i(P)-h_i(u(x))),\qquad
 v(X)=r_i^{-1} H_i^{-1/2}v_i(P).
$$
The normalized increment is $(Dh)^{-T}v$. Set $L_m=(m+1)((m+1)!)^2$ for $m\ge0$. The bounds at $X=0$ give
$$
 \frac{\|D^m(Dh)\|}{m!}\le B^m L_m\quad(m\ge1),\qquad
 \frac{\|D^m v\|}{m!}\le C\epsilon B^m L_m\quad(m\ge0).
$$
For the second estimate take $B$ above the fixed field constant. Since $L_{m+1}/L_m=(m+2)^3/(m+1)$ is increasing, the sum $\sum_{j=1}^{m-1} L_jL_{m-j}/L_m$ is bounded by $(m-1)L_1L_{m-1}/L_m=O(m^{-1})$ as $m\to\infty$. For $K=(Dh)^{-T}$, differentiate $(Dh)^TK=I$. Dividing by $m!B^m L_m$, the normalized norm of $D^m K$ is bounded by twice the sum, over $1\le j\le m$, of $L_j L_{m-j}/L_m$ times the normalized norm of $D^{m-j}K$, since $\|K\|\le2$. The $j=m$ term is bounded, and for large $m$ the other coefficients sum to less than one half. This gives a uniform bound in every order by induction over the finitely many initial orders and then all larger orders. The product rule now gives $\|D^m(Kv)\|\le C\epsilon m!B^m L_m$.

For $m\ge2$ the old derivative uses at most $2^{1-m}$ of the next bound. The increment uses at most $C\epsilon B\,2^{1-m}(m+1)^3$ of it. These factors follow from $r_{i+1}=r_i/2$ and the nondecreasing source norms. They sum to at most one in every order once $\epsilon$ is small. Thus the only price of a fixed small patch is a fixed larger $B$ before choosing the flatness threshold.

For clarity let $W_i=J_i^{-T}v_i$ and $\mathfrak b_i=r_i|D^2h_i(\xi,\xi)|/q_i$ for $\xi\ne0$. Differentiating the inverse in the fixed $H_i$ norm, the first and second derivatives of $J_i^{-T}$ are bounded by $C/r_i$ and $C/r_i^2$, respectively. The product rule and the field estimates imply, with $f_i=\sqrt{z_i}+q_i\sqrt{\mathsf E_i}$,
$$
 \mathfrak b_{i+1}\le\tfrac12 \mathfrak b_i+Cf_i,\qquad |DW_i\xi|\le C\sqrt\epsilon f_i.
$$
Indeed in $D^2 W_i(\xi,\xi)$ the three terms are bounded by $C q_i f_i/r_i$, using $q_{i+1}\ge q_i$ for the recurrence. Thus $\sum_{i<k} \mathfrak b_i^2\le C\sum_{i<k} f_i^2\le C H_k[\xi]$ by convolution and Lemma~\ref{almost:match}. The identity
$$
 |J_{i+1}\xi|^2-|J_i\xi|^2
 =2\xi^T Dv_i\xi-2\ip{D^2h_i(\xi,\xi)}{W_i}+|DW_i\xi|^2
$$
follows by differentiating $J_i^TW_i=v_i$. The sums of the absolute errors in the first and second terms are bounded by
$$
 C\sum_{i<k}(\sqrt{z_i}+\mathfrak b_i)q_i\sqrt{\mathsf E_i}\le C\sqrt{\epsilon}\, H_k[\xi].
$$
The final square sum costs at most $C\epsilon H_k[\xi]$. Applying Lemma~\ref{almost:match} proves \eqref{almost:diff} at level $k$ using only the preceding provisional bounds. It closes the simultaneous induction with room to spare, starting from the identity. The value bound follows from the estimate for $v_i$ and the inverse bound.
		\end{proof}

		\begin{proof}[Proof of Theorem~\ref{almost:flat}]
Given a desired error $0<\delta<1$, choose $L,\rho$ to make the two fixed errors in \eqref{almost:diff} smaller than $\delta/100$. Fix the resulting jet constant. The maps $h_i\circ u$ converge uniformly on $B_1(p)$ to a map $f$, with tail $o(1)r_i$. Choose a fixed $D$ so large that $2/D<c$ for the central ellipsoid and the Taylor error coefficient $C'_{\rho,L}/D$ below is less than $\delta/100$. With $D$ fixed take $j$ so large that the errors $D\,o(1)$ are also below $\delta/100$.

For $x,z\in B_{1/(16D)}(p)$, $x\ne z$, take $i$ with $r_i/(2D)<d(x,z)\le r_i/D$. Then $r_i\le1/4$ and $|u(z)-u(x)|_{H_i(x)}=(1+o(1))d(x,z)$ by \eqref{almost:sep}. The segment joining the two coordinate values lies in the central ellipsoid. Each of its points has a preimage in $B_{r_i}(x)$, so nearby-center comparison and \eqref{almost:tail} bound the Taylor remainder by $C'_{\rho,L}d(x,z)/D$. The two tails cost $o(1)D d(x,z)$. By \eqref{almost:diff} the restriction of $f$ is $(1+\delta)$-bi-Lipschitz for sufficiently late spaces. It has open image by invariance of domain in the $u$ coordinates.

For any prescribed radius $R$ apply this construction to the original sequence with distances divided by a fixed factor larger than $16DR$ and measures divided by its $n$th power. This is still an expanding Euclidean sequence. Rescale the chart back. Taking $\delta$ to zero by a diagonal choice proves Theorem~\ref{almost:flat}.
		\end{proof}

\section{Smoothing a chart on an overlap}

We give the topological step separately. All small errors in this section tend to zero as the input distortions tend to one, with dimension fixed.

		\begin{lem}\label{almost:rigid}
\notationanchor{rigid}If $F:B_s(0^n)\to\R^n$ is $(1+\delta)$-bi-Lipschitz, some Euclidean rigid motion approximates $F$ on that ball to within $\eta_n(\delta)s$, where $\eta_n(\delta)\to0$. The conclusion also holds for distance errors bounded additively by $\delta s$.
		\end{lem}

		\begin{proof}
Rescale to $s=1$, translate the central value to zero and use the images of $e_j/2$. Their doubled column matrix has Gram matrix $I+O_n(\delta)$. Its polar factor differs from it by $O_n(\delta)$. Distances to the center and these $n$ points determine each scalar product up to $O_n(\delta)$ by polarization.
		\end{proof}

		\begin{lem}\label{almost:smooth}
Let $0<\delta<\delta_0(n)$, where $\delta_0(n)$ is sufficiently small. Suppose $V$ is an open region of a metric space with an open chart $f:V\to\R^n$ of distortion at most $1+\delta$ in the bi-Lipschitz sense. An open subset $W\subset V$ has a smooth metric $g$ for which each point has a neighborhood on which $d_g$ and the original distance $d$ are $(1+\delta)$-bi-Lipschitz equivalent. Then $f$ can be replaced by a chart $\widetilde f$ agreeing with it on $V\setminus W$, smooth with nonsingular derivative on $W$, and $(1+\omega(\delta))$-bi-Lipschitz on $V$, where $\omega(\delta)\to0$ depends only on dimension. Here the smooth manifold topology is the given one.
		\end{lem}

		\begin{proof}
Assume $0<\delta$ sufficiently small. Choose a smooth positive radius $s$ on $W$ with $|\nabla s|\le1/100$. Require at each $x\in W$ that $B^d_{20s(x)}(x)\subset W$ lie in a neighborhood of metric comparison and in a $g$-normal coordinate ball of radius $50s(x)$ on which the same comparison holds. The metric in the latter coordinates, scaled by $s(x)$, is within $\delta$ of Euclidean in $C^3$. We may impose these requirements by taking radii sufficiently small locally. Both types of balls are contained in the comparison neighborhood, and the first is then contained in the normal ball by local comparison. For existence of $s$ take a locally finite smooth partition on relatively compact patches with positive local admissible lower thresholds. Multiply the $j$th partition function by a positive constant below its patch threshold and so small that the gradient of that term is at most $2^{-j}/100$, $j\ge1$. The requirements hold for every smaller radius, so the weighted average is admissible.

Choose a nonnegative smooth radial Euclidean probability density $\beta$ supported inside the unit ball. Put
$$
 \widetilde f(x)=\int_{T_xW} f(\exp_x(s(x)v))\,\beta(v)\,\myd v_g
 \quad (x\in W)
$$
in orthonormal coordinates, leaving $f$ unchanged elsewhere. This is smooth on $W$ by changing variables into a smooth kernel at positive radius. On the scale $s(x)$ the original map is within $o(1)s(x)$ of a rigid motion in normal coordinates by Lemma~\ref{almost:rigid}. This uses the fact that within radius $10s(x)$ the metric comparison in normal coordinates controls distances in both directions, since a shorter curve cannot leave the larger ball. The zero first moment gives
\begin{equation}\label{almost:close}
 |\widetilde f(x)-f(x)|\le o(1)s(x).
\end{equation}

We spell out derivative control on the ball of coordinate radius $2s(x)$. Rescale once by $s(x)$ and divide the values by the same number. At centers $z$ in that ball the new radii $a=s(z)/s(x)$ lie in $[1/2,2]$ and have bounded first derivatives. For each $a$ in that interval the averaging kernel in the fixed coordinates, including its Jacobian against coordinate Lebesgue measure, differs in $C^1$ in $(z,a,y)$ by $o(1)$ from
$$
 a^{-n}\beta((y-z)/a).
$$
Indeed a smooth frame is obtained from the positive inverse square root of the metric matrix. The geodesic equation for this frame has coefficients converging in $C^2$ to the Euclidean coefficients. Its solutions and derivatives through order two on the indicated compact range converge by differentiating the ODE, and the velocity-to-endpoint Jacobians are uniformly invertible. The change of variables and the compact support of $\beta$ give the kernel assertion, including at the edge of support. Using the chain rule for $a(z)$ needs only the first derivative bound. Subtract the constant value at the origin before applying the estimate. For an affine function the Euclidean kernel returns exactly that function for all $a$. The $o(1)$ sup error from Lemma~\ref{almost:rigid} costs $o(1)$ after one kernel differentiation. Thus throughout the smaller ball $D\widetilde f$ is within $o(1)$ of a single orthogonal matrix in the scaled coordinates.

For a pair in $V$ extend $s$ by zero off $W$ and let $s(x)$ be the larger radius. When $d(x,y)\ge s(x)$ use \eqref{almost:close} at both ends. Otherwise $y$ is in the same normal chart within coordinate radius $2s(x)$. Integration along the coordinate segment gives both bounds by the single matrix estimate. Hence $\widetilde f$ is bi-Lipschitz, has nonsingular derivative on $W$, and is an open chart by invariance of domain applied using $f$.
		\end{proof}

\section{A smooth metric on the open region}

		\begin{lem}\label{almost:color}
On a locally compact open subset $U$ of a proper metric space, suppose that arbitrarily small balls about every point admit open $(1+\delta)$-bi-Lipschitz charts into $\R^n$, $0<\delta<1$. There is a cover by such charts in at most $m(n)$ families of pairwise disjoint domains. For $\delta$ sufficiently small, $U$ has a smooth atlas of charts with ambient bi-Lipschitz constants bounded by $1+\omega_*(\delta)$, where $\omega_*(\delta)\to0$.
		\end{lem}

		\begin{proof}
\notationanchor{charts}Let $q(x)$ be the supremum of radii at most one on which such an ambient open ball about $x$ lies in $U$ and has a chart. This positive function is $1$-Lipschitz by restriction. Put $r(x)=q(x)/100$. Choose a maximal disjoint collection of balls $B_{r(x)/5}(x)$. It is countable by separability. The balls $B_{r(x)}(x)$ of selected centers cover, because radii at intersecting small balls differ by a factor less than two. For intersecting enlarged balls the same factor bound holds by the Lipschitz bound on $r$. Thus each selected ball meets at most a dimensional number of others, by packing the separated centers in the Euclidean chart on $B_{10r(x)}(x)$. Greedy coloring gives the stated families.

Start with the disjoint first family. On an already treated open region average the Euclidean pullback metrics of its compatible charts with a subordinate smooth partition of unity to obtain $g$. If the chart constants are bounded by $L$, then locally
$$
 L^{-1}d(x,y)\le d_g(x,y)\le Ld(x,y)
$$
in a geodesic ambient space. The upper bound follows by taking sufficiently short ambient minimizing segments contained in the region. Along any locally rectifiable curve all active chart speeds lie between $L^{-1}$ and $L$ times the metric speed almost everywhere, by difference quotients. Averaging squares gives the same speed bounds for $g$, and the lower bound follows by infimizing. For an arbitrary ambient metric in the lemma, one can instead use a coordinate straight segment, which gives the upper bound $L^3d$ and suffices just as well.

For each domain of the next color apply Lemma~\ref{almost:smooth} on its overlap with the old region, using the old smooth structure there and the restricted metric. Restriction does not change local Riemannian distances on sufficiently small neighborhoods. The resulting chart is compatible with all old charts by the inverse function theorem. Domains of that color do not meet each other. The new distortion bound tends to one with the old bound and the input distortion. The number of steps is bounded by $m(n)$, proving the lemma.
		\end{proof}

		\begin{proof}[Proof of Theorem~\ref{almost:global}]
For any prescribed $\delta>0$ all sufficiently Euclidean small-scale points have a neighborhood with a $(1+\delta)$-bi-Lipschitz chart. More precisely there exists $\eps(n,\delta)>0$ such that this holds whenever some tangent has a pointed closed unit ball within $\eps$ of the Euclidean one. Otherwise take a sequence of failures with errors tending to zero. In each original space choose an arbitrarily small scale realizing this approximation up to a vanishing extra error, making the rescaled Ricci lower bound tend to zero. By compactness and a diagonal choice the unit balls approach the Euclidean unit ball. Rescale further by factors tending to infinity slowly enough that the pointed errors on each fixed ball tend to zero. This is possible by restricting the unit-ball correspondences and moving points radially inward along geodesics by the error at the boundary. Now Theorem~\ref{almost:flat} contradicts failure.

In particular take the interior of the $\eps$-regular region in \cite[Theorem 5.14]{CheegerColdingI}, reducing $\eps$ if necessary. The unpointed convention in \cite[Definition 0.6]{CheegerColdingI} gives the same small-error conclusion because a point corresponding to the center has eccentricity at most $1+O(\eps)$ in the Euclidean unit ball, hence has norm $O(\eps)$. The interior contains all regular points by the inclusion preceding that theorem. Its complement $E$ has $\dim_{\mathcal H} E\le n-2$ by \cite[Theorem 6.1]{CheegerColdingI}. Apply Lemma~\ref{almost:color} with $\delta$ small enough for final chart constants at most $1+\tau$. Form the smooth metric by the same partition of unity.

Since $\HH^{n-1}(E)=0$, Theorem~\ref{smooth-metrics:first} below identifies the intrinsic distance on the region with the ambient restricted distance. Its proof uses only the local segment inequality and volume comparison. The speed comparison in Lemma~\ref{almost:color} now proves both global inequalities.
		\end{proof}

\section{Avoidance by short curves}

The distance equality below also follows from \cite[Theorem~3.7]{CheegerColdingII}. The local volume upper bound gives $\nu_{-1}(E)=0$. From any $x\notin E$ one can thus reach almost every endpoint by a minimizing segment avoiding $E$. Approximate $y\notin E$ by such endpoints and join back to $y$ in a ball disjoint from $E$. We give a direct proof.

Let $(X,d,\mu)$ be a noncollapsed $n$-dimensional Ricci limit, $n\ge2$, with Hausdorff measure. We use the local segment inequality of \cite{CheegerColdingIII}. On bounded balls it gives, for pairs in a bounded Borel set $A$ and a nonnegative Borel function $h$,
$$
 \int_{A\times A}\inf_{\gamma_{xy}}\int_{\gamma_{xy}}h\,\myd s\,\myd\mu^2
 \le C_A\int h\,\myd\mu ,
$$
where the infimum runs over minimizing segments. Enlarging to a compact ball suffices here. Only this estimate, full support and the local upper bound $\mu(B_s(x))\le Cs^n$ are needed below.

		\begin{maintheorem}\label{smooth-metrics:first}
If $E$ is closed and $\mathcal H^{n-1}(E)=0$, the intrinsic distance of $U=X\setminus E$ equals $d|_{U\times U}$.
		\end{maintheorem}

		\begin{proof}
Fix distinct $x,y\in U$. Choose small balls $A_x,A_y$ about the two points, of radius $\delta$ much smaller than their distances from $E$. All minimizing segments between the balls lie in a fixed compact ball $K$. Cover $E\cap K$ by finitely many open balls $B_{r_j}(p_j)$ centered there, with $\sum r_j^{n-1}$ arbitrarily small and the doubled balls disjoint from both endpoint balls. Put
$$
 h=\sum_j r_j^{-1}\mathbf 1_{B_{2r_j}(p_j)}.
$$
Then $\int h\,\myd\mu\le C\sum r_j^{n-1}$. Since both endpoints lie outside the doubled balls, any such segment meeting $E$ must traverse length at least $r_j$ inside some doubled ball, hence has integral at least one. The segment inequality with right side smaller than $\mu(A_x)\mu(A_y)$ produces a pair joined by a minimizing segment avoiding $E$. Join its endpoints to $x,y$ by short segments within the respective balls. This gives a curve in $U$ of length at most $d(x,y)+4\delta$. Let $\delta$ decrease to zero.
		\end{proof}

\section{A smooth metric if the charts are compatible}

		\begin{prop}
Let $U=X\setminus E$ be as in Theorem~\ref{smooth-metrics:first}. Suppose $U$ has a smooth atlas whose charts are locally $L$-bi-Lipschitz from the restricted metric to Euclidean space, with a common $L$. Then there is a smooth Riemannian metric $g$ on $U$ such that
$$
 L^{-1}d(x,y)\le d_g(x,y)\le Ld(x,y),\qquad x,y\in U .
$$
		\end{prop}

		\begin{proof}
Average the Euclidean pullback metrics with a smooth subordinate partition of unity. On any rectifiable curve parametrized by arclength, each active chart distorts the metric speed by a factor in $[L^{-1},L]$ almost everywhere. Averaging the squared speeds preserves these bounds after taking square roots. Smooth curves are locally rectifiable for $d$ by the same charts. Take infima of lengths and use Theorem~\ref{smooth-metrics:first}.
		\end{proof}

\chapter{A manifold structure outside a set of codimension two}\label{ch:manifold-region}

Naber \cite[Open Problem 2.2]{NaberQuestions} asks whether a noncollapsed Ricci limit is bi-Lipschitz equivalent to a manifold after deleting a set of Hausdorff codimension at least two. We use the restricted distance on the remaining set and the intrinsic distance of a smooth Riemannian manifold on the target. With these conventions the claim is a consequence of \chapref{smooth-metrics}.

\begin{cor}
Let $(X,d)$ be a noncollapsed limit of complete $n$-manifolds with a common Ricci lower bound, $n\ge2$. Given $L>1$, there is a closed set $E_{\mathrm{exc}}\subset X\setminus\reg$ of Hausdorff dimension at most $n-2$ and an $L$-bi-Lipschitz bijection from $(X\setminus E_{\mathrm{exc}},d)$ onto a smooth Riemannian manifold with its length distance.
\end{cor}

\begin{proof}
\notationanchor{removed}Take $\tau=L-1$ in Theorem~\ref{almost:global} and put $E_{\mathrm{exc}}=X\setminus U$. Then $E_{\mathrm{exc}}$ is closed and $\dim_{\HH}E_{\mathrm{exc}}\le n-2$. Since $\reg\subset U$, no regular point is removed. The distance inequalities give the assertion for the identity map. Both $U$ and the metric may depend on $L$.
\end{proof}

The local charts in \cite[Theorem 1.1 and Corollary 1.2]{OpenAICharts} already address the local bi-Lipschitz manifold interpretation. A smooth target with its intrinsic distance requires compatibility of the atlas and the global distance argument above. An embedding into a Euclidean space of larger dimension addresses a different issue, as illustrated by \cite{CNB}.

\chapter{Bi-Lipschitz stability of the round sphere}\label{ch:sphere-stability}

\section{The sphere problem}

Write $S^n$ for the unit round sphere, $n\ge2$. A diffeomorphism of compact Riemannian manifolds is bi-Lipschitz. The quantitative question is whether the two Lipschitz constants can be chosen to tend uniformly to one as the volume deficit vanishes.

		\begin{maintheorem}\label{bilipschitz:main}
For every $\tau>0$ there is $\delta(n,\tau)>0$ with the following property. Every closed connected Riemannian $n$-manifold $M$ satisfying
$$
 \Ric_M\ge(n-1)g_M,\qquad
 \vol M\ge (1-\delta)\vol S^n
$$
admits a diffeomorphism $F:M\to S^n$ with
$$
 (1+\tau)^{-1}d_M(x,y)\le d_{S^n}(F(x),F(y))
 \le (1+\tau)d_M(x,y)
$$
for all $x,y\in M$.
		\end{maintheorem}

Cheeger and Colding discussed a bi-Lipschitz strengthening of the sphere theorem in \cite[p.~412]{CheegerColdingI}. We use Colding's volume theorem \cite{Co} and the small-distortion coordinate assertion in Theorem~\ref{almost:flat}. The latter uses the analytic estimates of \cite{OpenAICharts}. Here we pass to a prescribed global target. A direct partition of unity on map values could average very different rotations at a point.

\section{An extension on a Euclidean ball}

In this section all balls are Euclidean. A map has distortion at most $1+\eps$ if both Lipschitz constants have that bound. We use $o(1)$ for a uniform error tending to zero with the input errors at fixed dimension and fixed buffer width.

		\begin{lem}\label{bilipschitz:extension}
Let $A\subset B_4(0)$ be closed in $\R^n$, and fix $0<b<1/4$. Let $0<\eps<\eps_0(n,b)$ be sufficiently small. On $N_b(A)=\{x\mid d(x,A)<b\}$ suppose $f:N_b(A)\to\R^n$ has distortion at most $1+\eps$ and $|f(x)-x|\le\eps$. Then there is $G:\R^n\to\R^n$ agreeing with $f$ on $A$, equal to the identity off $N_b(A)$, with $\|G-\mathrm{Id}\|_\infty\le\eps$ and distortion at most $1+\eta_{n,b}(\eps)$, where $\eta_{n,b}(\eps)\to0$. The modulus is independent of $A$.
		\end{lem}

		\begin{proof}
If $A$ is empty take the identity. Otherwise put $d_A(x)=d(x,A)$ and $s(x)=\min(d_A(x),b/4)/20$. For $0<d_A(x)<3b/4$ write
$$
 T(x)=\int f(x+s(x)z)\,\beta(z)\,\myd z ,
$$
where $\beta$ is a smooth radial probability density supported inside $B_1$. Set $T=f$ on $A$. Choose a Lipschitz cutoff $h$ of $d_A$ equal to one up to $b/4$, zero from $b/2$ onwards, and linear between. Use $G(x)=x+h(x)(T(x)-x)$ where defined and the identity elsewhere. The sup bound follows by symmetry of $\beta$.

We give a uniform two-point estimate. On any ball $B_\ell(x)$ in the domain the map $f$ is within $C_n\eps\ell$ of some rigid motion. Indeed rescale and use the images of the center and the $n$ points at half radius along coordinate axes. The Gram matrix of the rescaled differences is within $C_n\eps$ of the identity by the cosine formula. Its polar correction gives an orthogonal frame, and distances to the chosen points then recover each component with error $C_n\eps$. This argument also permits additive distance errors $\eps\ell$.

Consider $x,y$ with $t=|x-y|>0$. For $t\ge b/1000$ the sup bound suffices. If $t<b/1000$ and one distance to $A$ is at least $b/5$, the whole segment has distance greater than $b/6$. In this region $T-\mathrm{Id}$ is an average of $f-\mathrm{Id}$ at radii bounded below by $b/120$ wherever the cutoff can be nonzero. Its Lipschitz bound along the segment there is $C\eps/b$ since differentiating the averaging kernel in its center and radius costs at most $C/s$ in $L^1$, and $s$ is Lipschitz. The same bound holds after multiplication by $h$ and extension by zero. This proves the estimate for these pairs.

Otherwise both endpoints are in $d_A<b/5$ and $G=T$ there. Let $s(x)$ be the larger radius. If $t\ge s(x)$, the rigid approximation on each averaging ball and the vanishing first moment give $|T-f|\le C_n\eps s$ at both endpoints. If $t<s(x)$, use one rigid motion $Q$ on $B_{4s(x)}(x)\subset N_b(A)$. All averages along the segment use radii comparable with $s(x)$ and are supported in this ball. Convolution of $Q$ returns $Q$ for every radius. Applying the kernel derivative bound to $f-Q$ shows that $T-Q$ has Lipschitz constant at most $C_n\eps$ along the segment. These alternatives prove the lemma.
		\end{proof}

\section{A gluing theorem}

		\begin{prop}\label{bilipschitz:glue}
Let $X_j$ be nonempty compact metric spaces, $Y$ a fixed closed connected smooth Riemannian $n$-manifold and $s_j>0$ with $s_j\to0$. \notationanchor{approxmaps}Suppose there are maps $\iota_j:X_j\to Y$ whose additive distance errors are uniformly $o(s_j)$. Suppose each $B_{12s_j}(p)$ in $X_j$ admits a chart onto an open subset of $\R^n$ of distortion $1+o(1)$, uniformly over $p$. Then there are bi-Lipschitz homeomorphisms $F_j:X_j\to Y$ of distortion $1+o(1)$ for all sufficiently large $j$, with $\sup_x d(F_j(x),\iota_j(x))=o(s_j)$.
		\end{prop}

		\begin{proof}
Use $s_j$ as unit of length on both sides, write $X=X_j$, $\iota=\iota_j$, and omit $j$. Every fixed radius normal chart of $Y$ in these units has distortion $1+o(1)$ uniformly, by compactness of the original smooth metric. A centered source chart $\phi$ on $B_{12}(p)$ contains $B_{10}(0)$ in its image. Indeed every finite boundary point of the image is a limit of images of a Cauchy sequence approaching the domain boundary by completeness and openness. Its norm is therefore at least $12/(1+o(1))$.

In normal coordinates $\zeta$ at $\iota(p)$, on $B_9(0)$ the map $\zeta\iota\phi^{-1}$ has vanishing additive distance error and fixes zero. By the finite frame argument in Lemma~\ref{bilipschitz:extension} we may rotate the source chart, including a reflection if necessary, so that
\begin{equation}\label{bilipschitz:aligned}
 |\zeta\iota(x)-\phi(x)|=o(1)\qquad (x\in B_6(p)).
\end{equation}
No continuity of $\iota$ is needed.

Choose a maximal one-separated set of centers, and color it so that centers of one color are more than $12$ apart. The number $m$ of colors is bounded in terms of $n$. Indeed the images under $\iota$ of neighbors within distance $12$ form a $(1-o(1))$-separated set in a radius $13$ normal chart. Fix this upper bound for $m$, allowing empty colors. At step $l$ let $U_l$ be the union of open balls of radius $R_l=3-l/m$ around all centers of colors up through $l$. We construct on $U_l$ a map of distortion $1+o(1)$ uniformly $o(1)$-close to $\iota$.

At each step keep the old map $F$ on the old balls shrunk to radius $R_l$, whose union we denote by $W$. The closure of $W$ has a $1/(2m)$ neighborhood inside $U_{l-1}$. In the first step $W$ is empty. At a new center $p$ put
$$
 A=\phi(\overline W\cap\cb_{7/2}(p)).
$$
This is a compact subset of $B_4(0)$. Take $b=1/(20m)$. On $N_b(A)$, $\phi^{-1}$ is defined and takes values in $U_{l-1}\cap B_5(p)$. In the nonempty case $f=\zeta F\phi^{-1}$ has distortion $1+o(1)$ and is uniformly $o(1)$ from the identity by \eqref{bilipschitz:aligned} and the induction hypothesis. Apply Lemma~\ref{bilipschitz:extension}, using the identity if $A$ is empty. First define on $B_{7/2}(p)$
$$
 F_{\rm new}=\zeta^{-1} G\phi .
$$
It agrees with $F$ on $W\cap B_{7/2}(p)$ and has distortion $1+o(1)$ on $B_{7/2}(p)$. Adjoin its restriction to $B_{R_l}(p)$, where it is uniformly $o(1)$ from $\iota$. The new balls of a given color are disjoint.

For pairs at distance at least $1/4$, closeness to $\iota$ gives the relative estimate. For closer pairs either both are old, or one lies in a new ball and the other belongs to $B_{7/2}(p)$ and is covered by that same formula, including points in $W$. This proves the induction. Only a bounded number of moduli are composed. At step $m$ the domain is all of $X$. The resulting injective continuous map has open image by invariance of domain in source charts. Its image is closed by compactness and is nonempty, hence all of $Y$.
		\end{proof}

\section{Application to volume pinching}

		\begin{lem}\label{bilipschitz:smooth}
Suppose $M_j$ are closed smooth $n$-manifolds admitting $(1+o(1))$-bi-Lipschitz homeomorphisms $F_j$ onto $S^n$. For all sufficiently large $j$ there are diffeomorphisms $M_j\to S^n$ with bi-Lipschitz constants $1+o(1)$.
		\end{lem}

		\begin{proof}
Embed the unit sphere in $\R^{n+1}$. Choose $h_j\downarrow0$ so small for each individual manifold that every normal chart of radius $4h_j$ is defined and, after scaling by $h_j$, its metric is within $1/j$ of Euclidean in $C^3$. Compactness of each smooth manifold suffices. With the radial density of Lemma~\ref{bilipschitz:extension}, set
$$
 A_j(x)=\int_{T_xM_j}F_j(\exp_x(h_j v))\beta(v)\,\myd v,\qquad
 \widehat F_j(x)=A_j(x)/|A_j(x)|.
$$
The measure uses orthonormal coordinates. These are smooth by kernel differentiation and $|A_j-F_j|\le 2h_j$ for large $j$.

In the coordinates of scale $h_j$ at $x$ subtract $F_j(x)$ and divide the map values by $h_j$. On the radius two ball the rescaled map differs by $o(1)$ uniformly from a linear isometry into $T_{F_j(x)}S^n$. To see this, first use target normal coordinates and the rigid approximation by the finite frame argument. The embedding differs from its tangent map by $O(h_j)$ in the rescaled units. For centers near zero the averaging kernel in the fixed rescaled source coordinates is $o(1)$-close in $C^1$ to the translates of $\beta$. Indeed the geodesic equation with the chosen $C^3$ metric control gives $C^2$ convergence of the exponential map in base point and velocity. Inverting the velocity map and including its Jacobian proves the kernel claim. Thus the derivative of $A_j$ at $x$ differs by $o(1)$ from that linear isometry, uniformly in $x$. Radial projection preserves this estimate because $A_j(x)$ is close to $F_j(x)$. It follows that $\widehat F_j$ is a local diffeomorphism with all singular values tending uniformly to one. It is a covering by compactness and a diffeomorphism by simple connectedness of $S^n$ for $n\ge2$. Integrating lengths in both directions gives the stated bounds.
		\end{proof}

		\begin{proof}[Proof of Theorem~\ref{bilipschitz:main}]
If the conclusion fails, take a sequence of failures with relative volume deficit tending to zero. Colding's theorem \cite{Co} gives Gromov--Hausdorff convergence to $S^n$. Choose approximations $\iota_j$ with $e_j$-dense images and additive error at most $e_j\downarrow0$ and let $s_j=\sqrt{e_j}+1/j$. For any centers $p_j$, the pointed rescalings $(M_j,s_j^{-1}d_j,p_j)$ converge to $\R^n$, since the target tends to its Euclidean tangent uniformly and $e_j/s_j\to0$. These are noncollapsed $\mathrm{RCD}(0,n)$ spaces using Hausdorff measure in the rescaled units. In fact Bishop--Gromov comparison with the sphere and the diameter bound give a uniform lower volume ratio at all small radii.

By Theorem~\ref{almost:flat} every ball of rescaled radius $12$ has an open chart of distortion tending to one uniformly. Otherwise a sequence of offending centers would contradict that theorem on the resulting pointed sequence. The gluing proposition gives homeomorphisms to the round sphere with distortion tending to one. Lemma~\ref{bilipschitz:smooth} gives diffeomorphisms with the same asymptotic property, a contradiction.
		\end{proof}

\notationanchor{modulus}Equivalently the infimum of the bi-Lipschitz constants of diffeomorphisms onto the round sphere admits an upper bound $1+\Psi(\delta\mid n)$ with $\Psi\to0$. This compactness argument supplies no explicit rate. A round sphere of radius $(1-\delta)^{1/n}$ shows by diameters that an error $o(\delta)$ is impossible.

\section{Pinching of the meridian}

The almost maximal volume sphere theorem in \cite{CheegerColdingI} motivates control of the distortion of a diffeomorphism in terms of the volume deficit. We treat the rotational case.

		\begin{maintheorem}
Let $n\ge2$ and let $M$ be a smooth rotational sphere with metric
$$
 g=\myd t^2+f(t)^2 g_{S^{n-1}},\qquad 0\le t\le L,
$$
where $f>0$ in the interior, $f(0)=f(L)=0$, $f'(0)=1$, $f'(L)=-1$. If $\Ric\ge(n-1)g$ and $\vol M\ge(1-\delta)\vol S^n$, then for $\delta$ sufficiently small depending only on $n$, the diffeomorphism
$$
 F(t,\theta)=(\pi t/L,\theta)
$$
satisfies $\max\{\operatorname{Lip}F,\operatorname{Lip}F^{-1}\}\le1+C_n\delta$.
		\end{maintheorem}

		\begin{proof}
Radial Ricci comparison is $f''+f\le0$. Hence
$(f'\sin t-f\cos t)'\le0$ for $0<t<\min(L,\pi)$. Thus $f/\sin t$ is nonincreasing from one, and $L\le\pi$. Applying the same argument from the other end gives
$$
 f(t)\le\min(\sin t,\sin(L-t)).
$$
Set $m=n-1$, $I=\int_0^\pi\sin^m t\,\myd t$ and $a=L/2$. The volume assumption yields
$$
 2\int_a^{\pi/2}\sin^m t\,\myd t\le\delta I.
$$
In particular $a\ge\pi/3$ for sufficiently small deficit and $0\le\pi-L\le C_n\delta$.

\medskip
\noindent\textit{The central ratio.}
Let $b=f(a)/\sin a\le1$. By the same monotonicity $f(t)\le b\sin t$ on $[a,L]$. Since $f\le\sin t$ everywhere, for $\delta$ small enough that $L\ge 3\pi/4$ we have
$$
 \delta I\ge I-\int_0^L f^m\,\myd t
 \ge (1-b^m)\int_{\pi/2}^{3\pi/4}\sin^m t\,\myd t .
$$
Thus $b\ge1-C_n\delta$. On $[0,a]$ the ratio is at least $b$ and on $[a,L]$ the reflected ratio has the same lower bound.

\medskip
\newpage
\noindent\textit{Comparison of metrics.}
For $0<t\le a$ concavity and monotonicity on the first quadrant give
$$
 (1-C_n\delta)(L/\pi)\sin(\pi t/L)\le b\sin t
 \le f(t)\le\sin(\pi t/L).
$$
Reflection gives the identical outer bounds on the other half. The meridional length ratio of $F$ is $\pi/L$ and the angular ratio is $\sin(\pi t/L)/f(t)$. Both lie in $[1,1+C'_n\delta]$. The map is smooth at the poles since it is radial linear scaling in geodesic normal coordinates. Integrating along curves proves the two bounds.
		\end{proof}

\section{The order of the estimate}

The power of $\delta$ cannot be increased even within this family. A round sphere of radius $a_0=(1-\delta)^{1/n}$ satisfies the curvature inequality and has the prescribed deficit. Surjectivity forces every map onto the unit sphere to have Lipschitz constant at least $a_0^{-1}$ by diameter comparison. This is $1+\delta/n+O(\delta^2)$.

Besides the pole conditions and volume bound we used only the radial Ricci inequality. In the absence of symmetry a Jacobian controls the product of angular stretches, and the comparison of a single warping function above does not control their individual sizes. The compactness argument above gives no linear rate in the absence of symmetry.

\chapter{A linear distance blow-up at a conjugate cut point}\label{ch:terminal-point}

Cheeger and Colding \cite[Definition~2.10 and Remark~2.12]{CheegerColdingI} discuss simultaneous approximation by a product and its first coordinate. In applying \cite[(2.11)]{CheegerColdingI}, we center the distance at the point of approximation $q$. Indeed, the pointed coordinate is zero at the origin, so the uncentered inequality at $q$ would force $d(p,q)=0$ as $r\downarrow0$. A classical source of examples for the centered question is a cut point reached by a unique minimizer. The distance is differentiable there \cite[Theorem~2.2(c)]{Adelstein}, though the segment cannot minimize farther. We give an explicit complete surface and check the approximation at all small scales.

\begin{maintheorem}
On the complete surface
$$
 M=\R^2,\qquad g=\myd x^2+\operatorname{sech}^2 x\,\myd y^2 ,
$$
\notationanchor{velocity}let $p=(0,0)$ and $q=(0,\pi)$. The segment $(0,t)$, $0\le t\le\pi$, is the unique unit-speed minimizing segment from $p$ to $q$ and cannot minimize past $q$. Yet in normal coordinates based at $q$, with first axis the terminal velocity, for each fixed $R$,
$$
 \lim_{r\downarrow0}\sup_{|z|\le R}
 \left|\frac{d(p,\exp_q(rz))-\pi}{r}-z_1\right|=0 .
$$
The same coordinates approximate the rescaled balls by Euclidean balls.
		\end{maintheorem}

		\begin{proof}
Bounded travel length bounds the $x$ coordinate, and on a bounded $x$ strip the metric is uniformly comparable to the flat metric. This gives completeness. With $f=\operatorname{sech}x$ one has
$$
 K=-f''/f=2\operatorname{sech}^2x-1,\qquad f'(0)=0.
$$
Thus the indicated path is geodesic. Parametrize rectifiable competitors by arclength. A competitor of length at most $\pi$ stays in $|x|\le\pi/2$ by the total variation of $x$. Reaching the boundary forces equality in the length bound by variation of $x$, hence $y'=0$ almost everywhere, which is impossible.

On the open strip one has $\operatorname{sech}x\ge\cos x$ with equality only at zero, by integrating $\tan x>\tanh x$ for positive $x$. Mapping $(x,y)$ to latitude and longitude on the unit sphere does not increase length. The images of $p,q$ are antipodes. Hence the length is at least $\pi$. Equality requires $y'=0$ almost everywhere off $x=0$. The part on $x=0$ must therefore already have length at least $\pi$, leaving no length for an excursion. This proves uniqueness.

\newpage
\noindent\textit{Conjugacy.} Along the central geodesic the curvature is one. A parallel unit normal multiplied by $\sin t$ is a nonzero Jacobi field vanishing at both endpoints. The conjugate point theorem excludes minimization beyond $\pi$.

\noindent\textit{Differentiability at the cut point.} Write $v$ for the terminal velocity. Fix a small $a>0$ inside a strongly convex neighborhood scale at $q$. With $y_*=(0,\pi-a)$, the smooth upper support $\pi-a+d(y_*,\cdot)$ gives the upper linear expansion with gradient $v$. For $q_i\to q$ choose any minimizing segments from $p$ and let $y_i$ be the points at distance $a$ before $q_i$. Compactness of initial directions and uniqueness give $y_i\to y_*$. The triangle inequality implies
$$
 d(p,q_i)-d(p,q)\ge d(y_i,q_i)-d(y_i,q).
$$
Smoothness near $(y_*,q)$ gives the uniform expansion $\ip{\nabla_2d(y_i,q)}{\exp_q^{-1}q_i}+O(d(q,q_i)^2)$ for the right side. Here $\nabla_2d(y_i,q)\to v$. This proves the matching lower expansion uniformly in direction. The metric assertion follows from convergence of the rescaled normal-coordinate tensors to the Euclidean tensor on each bounded set.
		\end{proof}

Taking the product with $\R^{n-2}$ preserves uniqueness, the Jacobi field and the expansion. Consequently even uniqueness of every metric tangent and of the minimizing segment does not supply the missing extension.

\chapter{Singular continuous limits of scalar curvature measures}\label{ch:curvature-measures}

\section{The curvature measure identity}
\notationanchor{curvature}Consider a noncollapsed sequence with a common Ricci lower bound and a weak limit of the scalar curvature measures. With the curvature notation and coefficient in Naber \cite[Conjecture~2.20]{NaberQuestions}, the proposed identity has the form
$$
 R_i\,\myd\vol_{g_i}\rightharpoonup
 R_X\,\HH^n+2\theta_x\,\HH^{n-1}\!\llcorner\Sigma
 +2\pi(1-\alpha_x)\,\HH^{n-2}\!\llcorner\sing .
$$
\notationanchor{decomposition}Here $R_X$ is locally integrable and bounded below, $\Sigma$ is countably $(n-1)$-rectifiable, $\theta_x\le1$, and $\alpha_x$ is the transverse circle radius at almost every top-dimensional singular point. With $\Scal_g=\operatorname{tr}_g\Ric_g$, scalar curvature on a surface is $2K$, so the scalar mass of a smoothed cone is twice the angle deficit. Our example tests the support of the three terms. Neither changing the coefficient nor multiplying the curvature measure by a positive constant affects this test.

For noncollapsing sequences with a common lower sectional curvature bound, Lebedeva and Petrunin \cite[Corollary~1.2]{LebPet} prove weak convergence of the scalar curvature measures to an intrinsic signed measure. The issue here is the decomposition of that measure.

\begin{maintheorem}
There is a noncollapsed sequence of complete surfaces of nonnegative Gaussian curvature whose limit has only Euclidean tangents and whose scalar curvature measures converge to a nonzero measure singular with respect to area and vanishing on every countably one-rectifiable set.
\end{maintheorem}

\section{A noncollapsed sequence}
Place the middle-thirds Cantor probability measure $\mu$ on a closed interval inside $(1,2)$ by an affine change of variables, and put $A=\supp\mu$. Let $\rho_i\,\myd r$ be its convolutions with nonnegative smooth approximate identities chosen so that every $\rho_i$ is supported in $(1,2)$. Define
$$
 f_i(r)=r-\tfrac12\int(r-s)_+\rho_i(s)\,\myd s,\qquad
 f(r)=r-\tfrac12\int(r-s)_+\,\myd\mu(s).
$$
Use $g_i=\myd r^2+f_i(r)^2\myd\theta^2$ on $\R^2$, with angle of period $2\pi$. We have $f_i=r$ on $[0,1]$, $1/2\le f_i'\le1$ and $r/2\le f_i\le r$. The metrics are smooth, complete and uniformly bi-Lipschitz to the Euclidean plane. The unit ball at the pole has area $\pi$. For $r>0$ we have $K_i=-f_i''/f_i=\rho_i/(2f_i)\ge0$.

The measure $\mu$ has no atoms. Uniform convergence of its smoothed distribution functions gives $f_i\to f$ in $C^1_{\mathrm{loc}}$. On each compact disk the metrics converge uniformly in relative norm to $g=\myd r^2+f(r)^2\myd\theta^2$. For endpoints of radius at most $L$, traveling through the pole costs at most $2L$, whereas leaving the disk of radius $3L$ costs at least $4L$. Thus the distances converge locally uniformly. At any point the rescaled continuous positive definite tensor tends in coordinates to its constant value there. Hence $\sing=\varnothing$.

\newpage
\section{The weak limit}
For every continuous compactly supported $\phi$,
$$
 \int\phi \Scal_{g_i}\,\myd\vol_{g_i}
 =\int\phi(r,\theta)\rho_i(r)\,\myd r\,\myd\theta
 \longrightarrow \int\phi(r,\theta)\,\myd\mu(r)\,\myd\theta .
$$
\notationanchor{cantormeasure}The resulting measure $\sigma_{\mathrm{curv}}=\mu\otimes\myd\theta$ is carried by $A\times S^1$, a set of area zero. Put $\alpha=\log 2/\log 3$. A basic interval of generation $j$ has length $c3^{-j}$ and mass $2^{-j}$. Comparison with the adjacent generations gives $\mu(I)\le C|I|^\alpha$ for every interval. Since coordinates on the supporting annulus are locally bi-Lipschitz, $\sigma_{\mathrm{curv}}(B_s)\le Cs^{1+\alpha}$.

This growth estimate implies that the curvature measure is diffuse even relative to length measure. To see this, recall that a countably one-rectifiable set is covered, up to a set of zero $\HH^1$ measure, by countably many Lipschitz images of bounded subsets of the line. Each such image has finite $\HH^1$ measure. It therefore suffices to check the assertion on a set of finite length.

If $\HH^1(F)<\infty$, take covers by balls of radii below $\delta$ with sum of radii at most $C(\HH^1(F)+1)$. Then
$$
 \sigma_{\mathrm{curv}}^*(F)\le C\delta^\alpha(\HH^1(F)+1)\longrightarrow0.
$$
Here the star denotes outer measure. By countable subadditivity every countably one-rectifiable set, including its $\HH^1$-null remainder, has zero outer measure. Choose a Borel set $N\supset\Sigma$ with $\sigma_{\mathrm{curv}}(N)=0$. On $(A\times S^1)\setminus N$ both the area and the curve term vanish. The cone term vanishes everywhere. Yet this set carries all the mass of $\sigma_{\mathrm{curv}}$, which is $2\pi$. This contradicts the proposed identity.

\smallskip
\noindent\textit{Higher dimensions.}
Taking products with $\R^{n-2}$ gives the same obstruction for every $n>2$. All tangents are Euclidean and the scalar curvature measure converges to $\sigma_{\mathrm{curv}}\otimes\mathcal L^{n-2}$ by Fubini. On bounded sets its mass on a ball of radius $s<1$ is at most $Cs^{n-1+\alpha}$. It is singular with respect to volume and vanishes on every countably $(n-1)$-rectifiable set by the same covering argument.

\smallskip
\noindent\textit{Convergence and uniqueness.}
The example has a unique limit measure. For general noncollapsed sequences, the proposed estimate in Theorem~\ref{ya:main} would give subsequential compactness as follows. Assume $\Ric_{g_i}\ge-\lambda g_i$ and $\vol_{g_i}B_1(p_i)\ge v>0$. For fixed $R\ge1$, the unit ball at $p_i$ in $R^{-2}g_i$ has volume at least $R^{-n}v$ and the Ricci lower bound parameter is $R^2\lambda$. Applying that estimate and Bishop--Gromov comparison, then scaling back, gives
$$
 \int_{B_R(p_i)}|\Scal_{g_i}|\,\myd\vol_{g_i}
 \le \int_{B_R(p_i)}(\Scal_{g_i}+2n\lambda)\,\myd\vol_{g_i}
 \le C(n,\lambda,v,R).
$$
In a common proper metric space realizing the pointed convergence, weak compactness on compact sets and a diagonal argument give a subsequential limit supported on $X$. Whether all such limits agree for different sequences converging to the same $X$ under these hypotheses is a separate question.

\chapter{The scalar curvature integral under noncollapse}\label{ch:curvature-integral}
\hypersetup{bookmarksdepth=1}

We use the boundedness formulation of the scalar curvature case of Yau's question \cite[Problem~9, p.~278]{YauProblems}, as in \cite[(1.1)]{HaoZhu}. On a complete noncompact manifold with $\Ric_g\ge0$, does one have
$$
 \limsup_{R\to\infty} R^{2-n}\int_{B_R(p)}\Scal_g\,\myd\vol_g<\infty \,?
$$
Naber \cite[Conjecture~2.18]{NaberQuestions} uses $p$ for the center of the volume bound and $x$ for the center of the average. We take $x=p$ as in the preceding estimate in his survey.

		\begin{maintheorem}[Noncollapsing Yau conjecture]\label{ya:main}
Let $(M^n,g,p)$ be a complete smooth Riemannian manifold without boundary. Suppose $\Ric_g\geq-\lambda g$, $\lambda\geq0$, and $\vol_g B_1(p)\geq v>0$. Then
$$
 \frac{1}{\vol_g B_1(p)}\int_{B_1(p)}\Scal_g\,\myd\vol_g\leq C(n,\lambda,v).
$$
		\end{maintheorem}

The inequality $|\Ric|\leq\Scal+2n\lambda$ follows by adding $\lambda$ to each eigenvalue. Thus the same conclusion holds for the mean of $|\Ric|$, up to a change in the constant. For $0<q<1$ the Jiang--Naber estimate for the mean of $|\Ric|^q$ has a constant depending on $q$. See \cite[Theorem~2.17]{NaberQuestions} for the statement and \cite[Theorem~5.15]{CucinottaMondino} for a proof sketch.

\smallskip
\noindent\textit{The choice of center.}
If $d(p,x)\le D$, the inclusion $B_1(p)\subset B_{D+1}(x)$ and Bishop--Gromov comparison give $\vol B_1(x)\ge c(n,\lambda,D)v$, so Theorem~\ref{ya:main} applies with additional dependence on $D$. This dependence cannot be dropped. For $n\ge3$ take the complete metric
$$
 g=\myd t^2+e^{-2t}g_{S^{n-1}}\qquad\text{on }\R\times S^{n-1}.
$$
The radial and tangential sectional curvatures are $-1$ and $e^{2t}-1$, respectively. Thus $\Ric_g\ge-(n-1)g$ and $\Scal_g=(n-1)(n-2)e^{2t}-n(n-1)$. Fix $p=(0,u)$ and $0<v<\vol B_1(p)$. On $B_1((j,u))$ we have $t>j-1$, so even the infimum of the scalar curvature tends to infinity.

Petrunin \cite{PetIntegral} bounded the scalar curvature integral on a unit ball under $\operatorname{sec}\ge-1$ without a volume lower bound. With $\Ric>-g$ and a positive lower bound on unit ball volume, Liu and Sz\'ekelyhidi \cite[Proposition~1.1]{LSK} proved the estimate for polarized K\"ahler manifolds. Jiang and Liu \cite[Theorem~1.1]{JiangLiuKahler} treat the noncollapsed K\"ahler case without polarization. In independent and concurrent work, Xu \cite[Theorem~1.1]{XuNoncollapse} proved the estimate for $n\ge3$ under noncollapse and the local assumption $\Ric\ge0$ on $B_2(p)$.

Without noncollapse, Naber \cite[Conjecture~3.5]{NaberQuestions} asks for a bound on the integral itself. Xu \cite[Theorem~4.2 and Proposition~4.3]{XuCollapse} gives collapsing three-spheres of diameter less than $1/2$ with divergent total scalar curvature. The three-dimensional noncompact example of Hao and Zhu \cite{HaoZhu} and those of Cheng \cite{Cheng} in dimensions at least four give sequences $R_i\to\infty$ along which the unit ball integrals for $R_i^{-2}g$ tend to infinity. Indeed, for $R^{-2}g$ the unit ball integral equals $R^{2-n}\int_{B_R(p)}\Scal_g\,\myd\vol_g$.

Our proposed proof uses the neck decomposition of Cheeger, Jiang and Naber \cite{CJN}. Throughout this chapter we use the theorem numbering of their first arXiv version. For the summation over a neck we follow the method of Jiang and Naber \cite{JN}, as adapted by Jiang and Liu \cite[Section~4]{JiangLiuKahler} in the K\"ahler case. We derive the local estimates needed for general Riemannian manifolds below.

\section{The local estimate and the structure of the proof}
Unless otherwise specified we work on complete smooth manifolds without boundary with $\Ric_g\ge-\lambda g$ and $\lambda\ge0$. \notationanchor{trace}Write $T=\Ricshift=\Ric+\lambda g$ and $S=\Scalshift=\tr T=\Scal+n\lambda$. Both are nonnegative. We identify covectors with vectors using the metric and write $\myd V=\myd\vol_g$. Until the low-dimensional argument take $n\geq3$ and $k=n-2$. \notationanchor{ya-energy}For a tuple $f=(f^a)$ of harmonic functions put
$$
 \Gr(f)_{ab}=\langle\myd f^a,\myd f^b\rangle,\qquad
 \myd\nu_f=\sum_a\big(|\hess f^a|^2+T(\nabla f^a,\nabla f^a)\big)\,\myd V .
$$
Matrix norms are Hilbert--Schmidt norms unless otherwise indicated. For $f$ on $B_{10}(p)$ set
$$
 E(f)=\nu_f(B_{10}(p))+\lambda+
      \int_{B_{10}(p)}|\Gr(f)-I|^2\,\myd V .
$$
The energy $E_{x,r}(f)$ is computed at $x$ for $(r^{-2}g,r^{-1}f,r^2\lambda)$. The Gram matrix is unchanged. The measures $\nu_f$ and $S\,\myd V$ acquire the factor $r^{-k}$, while the volume in the last term acquires $r^{-n}$. We use pointed Gromov--Hausdorff distance for balls with their indicated centers.

		\begin{maintheorem}[Local linear estimate]\label{ya:linear}
For $n\geq3$ there are $\eps=\eps(n)>0$ and $C=C(n)$ with the following property. Let $(M^n,g,p)$ be complete, smooth and without boundary, with $\Ric_g\geq-\lambda g$, $0\leq\lambda<\eps^2$. Suppose
$$
 \dgh\big((\cb_{\eps^{-1}}(p),p),(\cb_{\eps^{-1}}(0^n),0^n)\big)<\eps .
$$
If $F:B_{10}(p)\to\R^n$ is harmonic and $E(F)<\eps$, then
$$
 \int_{B_1(p)}S\,\myd V\leq C E(F).
$$
		\end{maintheorem}

\notationanchor{ya-weight}Write $\sigma_1\geq\cdots\geq\sigma_n$ for the singular values of $\myd F$. Slicing by $k$ of the coordinates first bounds the integral with weight $w_k=\sigma_1\cdots\sigma_k$. To remove this weight we choose, in a putative counterexample, a ball on which the ratio of rescaled curvature mass inside the original unit ball to the infimum of the coordinate energy (Section~\ref{ya:selection}) is nearly maximal. The resulting measure $\mu$ obeys an energy inequality on every smaller ball. We show that $\sum_{a=1}^k\sigma_a^2$ is close to $k$ in mean for $\mu$. Thus the weight is bounded below on most of its mass.

The main issue is that a gradient can lose length over a long sequence of scales. We compare the projections of the gradients onto $k$ directions at selected radii. Centers of small entropy drop supply these directions unless much of the mass lies near a $(k-1)$-plane. A summation over nested partitions treats those exceptional balls. On the other balls an extra independent direction would give a full harmonic map of small energy. This controls the error when the projection changes. Finally we apply the linear estimate on balls away from neck centers. Linearity lets us sum the entropy drops even when the number of balls of radius $r$ is of order $r^{-k}$.

In the local arguments constants may depend on $n$ and on fixed ratios of radii. Other dependencies are indicated. We use the local volume comparison, Poincar\'e and mean value inequalities under a lower Ricci bound and the harmonic splitting and cutoff results of \cite[Section~4]{CJN}. Averages $\avg_B$ use Riemannian volume unless another measure is specified.

\section{Harmonic coordinates on nearly Euclidean balls}

We first study rescalings of a given harmonic map with $n$ components.
Following \cite[Proposition~7.7 and the proof of Theorem~7.10]{CJN},
we apply a linear transformation at each scale. For a Euclidean limit
we can take the inverse square root of the mean Gram matrix.
Write $B_t=B_t(p)$ and use the operator norm for the differential of a map
when estimating its Lipschitz constant.

\begin{lem}\label{ya:coordinates}
Suppose that along a sequence of pointed complete $n$-manifolds,
$\Ric\ge-\lambda g$, $\lambda\to0$, and the pointed closed balls of radius
$10$ converge to the Euclidean closed ball of radius $10$.
Let $F:B_{10}\to\R^n$ be harmonic with
$\int_{B_{10}}|\Gr(F)-I|^2\,\myd V\to0$.
Then $\Gr(F)\le(1+o(1))I$ on $B_5$.
For all sufficiently large indices $F$ maps $B_2$ diffeomorphically onto
its image, which contains the Euclidean $1/2$-neighborhood of $F(B_1)$.
\notationanchor{ya-gram}For $x\in B_3$ and $0<s\le1$ let
$$
H_{x,s}=\avint_{B_s(x)}\Gr(F)\,\myd V .
$$
After discarding finitely many indices all these matrices are positive definite. Put
$$
 F_{x,s}=s^{-1}H_{x,s}^{-1/2}(F-F(x)).
$$
With the metric $s^{-2}g$,
the maps $F_{x,s}$ have uniformly bounded differentials on the unit ball
about $x$, their distance distortions there tend to zero, and
$$
\sup_{x,s}\avint_{B_s(x)}
  |H_{x,s}^{-1/2}\Gr(F) H_{x,s}^{-1/2}-I|\,\myd V\longrightarrow0 .
$$
\end{lem}

\begin{proof}
We suppress the sequence index. By \cite[Theorem~A.1.5(ii)]{CheegerColdingI} the volumes of unit balls about points of $B_6$ tend uniformly to $\omega_n$. Indeed their pointed unit balls converge uniformly to the Euclidean one by restriction to interior balls, and for each tolerance one can shrink all distances by a fixed factor to meet the radius requirement, since $\lambda\to0$. The upper bound follows from comparison. Bishop--Gromov
comparison gives uniform lower bounds $c(n)t^n$ for volumes of balls
$B_t(x)$ with $x\in B_6$ and $0<t\le2$. Moreover, if $x\in B_3$ varies
and $s\to0$, the pointed manifolds rescaled by $s^{-1}$ about $x$
converge to $\R^n$. In fact the volume ratios at radius $1$ about $x$
tend to the Euclidean value, so the ratios at radii $Rs$ have the same
limit for every fixed $R$. We use here the almost rigidity of Euclidean
volume \cite[Theorem~A.1.5(i)]{CheegerColdingI}.

For $|a|=1$ set $v=a\cdot F$. By Bochner's formula,
$\Delta|\myd v|^2\ge-2\lambda|\myd v|^2$, where $\Delta=\Div\nabla$.
The interior mean value inequality gives a uniform bound for $|\myd v|$
on $B_7$ from its integral square on $B_{10}$. Thus
$\Delta(|\myd v|^2-1)_+\ge-C\lambda$ weakly on $B_7$.
Applying the mean value inequality again on unit balls gives
$$
\sup_{B_5}(|\myd v|^2-1)_+
\le C(n)\bigl(\norm{\Gr(F)-I}_{L^2(B_{10})}+\lambda\bigr).
$$
This is uniform in $a$. After subtracting $F(p)$ we may take a locally
uniform limit on $B_5$, passing first to a subsequence along which the entire manifolds, with volumes normalized on $B_1$, converge in the pointed measured Gromov--Hausdorff sense. Only the interior of the limiting radius ten ball is identified with a Euclidean ball. Volume convergence \cite[Theorem~5.9]{CheegerColdingI} allows passage back to unnormalized volumes.

We give the interior convergence argument used throughout this chapter. Let complete manifolds of fixed dimension with a common Ricci lower bound converge in this sense. Write $m_i$ for the normalized volumes. On balls with convergent centers let smooth functions $u_i$ converge locally uniformly to $u$. Assume uniform local bounds on $|\nabla u_i|$ and local $L^2$ bounds on $\Delta u_i$. Fix an interior ball. Take smooth cutoffs $\chi_i$ equal to one near this ball and supported in a slightly larger interior ball, with uniformly bounded gradients and Laplacians. By volume comparison we can cover the inner ball by a uniformly bounded number of small balls whose doubles lie in the larger ball. Rescale the doubled balls to apply \cite[Theorem~4.12]{CJN} and combine the cutoffs as $1-\prod_j(1-\chi_{i,j})$. Pass to a subsequence on which the cutoffs converge locally uniformly. The products $w_i=\chi_i u_i$, extended by zero, converge strongly in $L^2$ to $w$ and have uniformly bounded $L^2$ Laplacians.

Any weak $L^2$ limit $h$ of $\Delta w_i$ equals $\Delta w$. For each $v$ of finite Cheeger energy take a recovery sequence $v_i$ for the Mosco convergence of the energies $\mathrm{Ch}_i$ to $\mathrm{Ch}$ \cite[Theorem~6.8]{GMS}. Passing to the limit in
$$
 \mathrm{Ch}_i(w_i)-\int(\Delta w_i)(v_i-w_i)\,\myd m_i\le\mathrm{Ch}_i(v_i)
$$
by lower semicontinuity and \cite[(6.7)]{GMS} gives $-h\in\partial\mathrm{Ch}(w)$. The same argument applies to $w_i^2$ since $w_i$ and $|\nabla w_i|$ are uniformly bounded. The identity $|\nabla w_i|^2=\tfrac12\Delta(w_i^2)-w_i\Delta w_i$ gives weak $L^2$ convergence to $|\nabla w|^2$. The integrated Bochner formula bounds $\norm{\hess w_i}_2$ uniformly. Thus $|\nabla w_i|^2$ is bounded in $W^{1,2}$ and supported in a ball of fixed radius, so the convergence is strong in $L^2$ by \cite[Theorem~6.3(ii)]{GMS}. Polarization gives the same conclusion for gradient pairings on the inner ball. We may restrict to these balls since volume comparison gives zero measure to the limiting spheres.

Here the limit of $F$ is harmonic with Gram matrix $I$. The Euclidean
Bochner formula then gives zero Hessian for each component, so the limit
is an isometry. In particular the distance distortion on $\cb_3$ tends
to zero.

Fix $x\in B_3$ and a unit vector $a$, and put
$q(t)=\avint_{B_t(x)}|\myd v|^2\,\myd V$.
We claim that eventually, for all such $x,a$,
\begin{equation}\label{ya:gradient-doubling}
q(2t)\le 2q(t),\qquad 0<t\le1 .
\end{equation}
The convergence $q(t)\to1$ is uniform on compact subintervals of $(0,2]$.
If the claim fails along a subsequence, choose $x,a$ for which it fails
and take the largest $s\le1$ with $q(2s)=2q(s)$. This is possible by continuity
and the strict inequality at $1$, and $s\to0$. At larger radii up to $1$
the strict inequality holds, so $q(2s)>0$ by iteration from radii in
$[1,2]$. In the metric $s^{-2}g$ put
$$
w=\frac{v-v(x)}{s\sqrt{q(2s)}} .
$$
The average of $|\myd w|^2$ is $1/2$ on the unit ball, $1$ on the ball
of radius $2$ and at most $2^{j-1}$ on the ball of radius $2^j$ for
each fixed $j\ge1$ and all sufficiently large indices.
The interior gradient bound and harmonic convergence as above give an
entire harmonic limit $w_\infty$ on $\R^n$ with the same averages and
bounds. In particular
$\avint_{B_R(0)}|\myd w_\infty|^2\,\myd y\le C(n)R$ for $R\ge2$.
For $y\in B_{R/2}(0)$ the Euclidean interior derivative estimate gives
$$
|\nabla^2 w_\infty(y)|^2
\le C(n)R^{-2}\avint_{B_R(0)}|\myd w_\infty|^2\,\myd y
\le C(n)R^{-1}.
$$
Hence $w_\infty$ is affine, contradicting the two different averages.

Iteration of \eqref{ya:gradient-doubling} gives $q(t)\ge c(n)t$ for
$0<t\le1$. If $\myd v(x)=0$, smoothness gives $q(t)=O(t^2)$ as $t\downarrow0$
on that manifold. Thus $\myd F$ has full rank on $B_3$, and the averaged
matrices are positive definite.

In the rescaled metric every unit linear combination of $F_{x,s}$ has
mean gradient square $1$ on the unit ball. By homogeneity,
\eqref{ya:gradient-doubling} applies to its coefficients before
normalization, so the mean on the ball of radius $2$ is at most $2$.
This gives the uniform interior gradient bound. If $s\to0$, the same
iteration bounds the mean gradient square on balls of radius $2^j$ by
$2^j$ for each fixed $j\ge1$. The preceding limit argument gives an
affine map. Its mean Gram matrix on the unit ball is $I$, so it is
orthogonal. If $s$ stays bounded away from zero, $H_{x,s}\to I$ and
the conclusion follows from the original isometric limit on $B_5$.
These alternatives give the asserted uniform convergences, also for
distance distortion on the closed unit balls.

If distinct points of $B_2$ have the same image along a subsequence,
their distance tends to zero by the distortion bound on $\cb_3$.
Taking one point as $x$ and that distance as $s$ contradicts the
distortion bound for $F_{x,s}$. Thus $F$ is injective on $B_2$.
The boundary of $F(B_2)$ is contained in $F(\partial B_2)$ by compactness
and local invertibility. Its distance to $F(B_1)$ is at least $1-o(1)$.
\end{proof}

\begin{lem}\label{ya:inverse}
Under the assumptions of Lemma~\ref{ya:coordinates}, put
$j=|\det\myd F|$. For every fixed $P>0$ and all sufficiently large indices,
$$
\int_{B_{1/4}} j^{-P}\,\myd V\le C(n,P).
$$
\end{lem}

\begin{proof}
For a ball $B$ write $m_B=\avint_B j\,\myd V$. Given $\delta>0$, for
every $B=B_s(x)$ with $x\in B_3$, $0<s\le1$, we have eventually
\begin{equation}\label{ya:osc-jac}
\avint_B |j-m_B|\,\myd V\le\delta m_B .
\end{equation}
Indeed, $j/\sqrt{\det H_{x,s}}$ is the square root of the determinant
of the normalized Gram matrix. The uniform bound and convergence of
Lemma~\ref{ya:coordinates} give mean absolute deviation from $1$
tending to zero for this quotient. Its mean tends to $1$ uniformly,
giving \eqref{ya:osc-jac}. Also $m_{B_{1/4}}\to1$.

Start with $B_{1/4}$ and consider a ball $B=B_R(z)$ occurring in the
construction. For concentric balls with radii in a fixed ratio at most
$100$, their means differ by at most $C(n)\delta$ times the larger
ball's mean, by \eqref{ya:osc-jac} and volume comparison. For any
$x\in B$ with $j(x)<m_B/2$, the mean on $B_{R/100}(x)$ exceeds
$3m_B/4$ if $\delta$ is small. This follows by comparing both means
with $m_{2B}$, since both balls occupy a fixed fraction of $2B$.
Halve the radius about $x$ until the first ball $D_x$ with
$m_{D_x}<m_B/2$. Continuity of $j$ guarantees termination.
The comparisons with $2D_x$ and $5D_x$ give
$$
m_B/3\le m_{5D_x}\le 2m_B/3 .
$$
By the covering lemma choose disjoint $D_x$ whose fivefold dilates
cover $\{x\in B\mid j(x)<m_B/2\}$,
and take those dilates as the next generation from $B$. Children need not be disjoint or contained in $B$, and the sums count multiplicities. Since the
selected balls are disjoint in $2B$,
$$
\frac{m_B}{2}\sum_x\vol D_x
\le\sum_x\int_{D_x}|j-m_B|\,\myd V
\le\int_{2B}|j-m_B|\,\myd V
\le C(n)\delta m_B\vol B .
$$
Thus the children have total volume at most $C(n)\delta\vol B$.
Their radii are at most $R/20$ and their centers lie in $B$.
The resulting geometric series of displacements keeps all centers in
$B_1$ and all required doubled balls in $B_2$.

At generation $\ell$, counting the initial ball as generation zero,
the total volume is at most $(C(n)\delta)^\ell\vol B_{1/4}$ and each
mean is at least $3^{-\ell}m_{B_{1/4}}$. Outside the children of a
given ball, $j$ is at least half its mean in that ball. The set covered
at every generation has volume zero when $C(n)\delta<1$. Summing over
these remainders with $3^P C(n)\delta<1$ proves the estimate.
\end{proof}

\begin{lem}\label{ya:primitive}
There are $c,\delta\in(0,1)$ and $C<\infty$ depending only on $n$
with the following property. Suppose $(M^n,g,p)$ is complete,
$\Ric\ge-\lambda g$,
$\lambda r^2<\delta$, and $\cb_r(p)$ is within $\delta r$ in pointed
Gromov--Hausdorff distance of the Euclidean closed $r$-ball.
Then $B_{cr}(p)$ admits harmonic coordinates. For every smooth one-form
$\xi$ on $B_r(p)$ there is a smooth function $f$ on $B_{cr}(p)$ with
$$
\norm{\myd f-\xi}_{L^2(B_{cr}(p))}
\le Cr\norm{\myd\xi}_{L^2(B_r(p))}.
$$
\end{lem}

\begin{proof}
First take $r/4$ as length unit. The error on the radius four ball is at most $4\delta$ and the curvature parameter is less than $\delta/16$. By
\cite[Theorem~4.11(2)]{CJN} there are harmonic splitting maps on the radius two ball. Now take $r/20$ as length unit, scaling the maps by the same factor as the distances. This gives maps $z$ on
$B_{10}$ with error tending to zero as $\delta\to0$. The bounded gradients turn the
mean Gram error into an $L^2$ error tending to zero. Thus
Lemmas~\ref{ya:coordinates} and~\ref{ya:inverse} apply to $z$, translated
so that $z(p)=0$. Take $P=6n-1$, and put $j=|\det\myd z|$.
The distortion and image estimates give a fixed Euclidean ball
$U=B_{1/8}(0)$ with
$B_{1/16}(p)\subset z^{-1}(U)\subset B_{1/4}(p)$, where we use the
inverse in $B_2$. These assertions hold for all sufficiently small
$\delta(n)$, since a sequence violating them would give the convergences
just proved.

Put $\eta=(z^{-1})^*\xi$ on $U$, and set
$q=4n/(2n+1)$, $q'=4n/(2n-1)$. The cofactor formula and the gradient
bound give $|(\myd z)^{-1}|\le C/j$. By change of variables and
H\"older's inequality,
$$
\begin{aligned}
\int_U|\myd\eta|^q\,\myd y
&\le C\int_{z^{-1}(U)} j^{1-2q}|\myd\xi|^q\,\myd V\\
&\le C\norm{\myd\xi}_{L^2(B_{1/4})}^q
\left(\int_{B_{1/4}}j^{-2(2q-1)/(2-q)}\,\myd V\right)^{(2-q)/2}.
\end{aligned}
$$
The inverse power is $6n-1$.

Choose a nonnegative $\psi\in C^\infty_c(U)$ of integral one. For
$x\in U$ average the line integrals
$$
b(x)=\int_U\psi(a)\int_0^1\eta_{a+t(x-a)}(x-a)\,\myd t\,\myd a .
$$
Differentiating in $x$ and integrating in $t$ gives
$$
(\eta-\myd b)_x(v)=
\int_U\psi(a)\int_0^1 t\,(\myd\eta)_{a+t(x-a)}(x-a,v)\,\myd t\,\myd a .
$$
For $y=a+t(x-a)$ the change of variables contributes $(1-t)^{-n}$,
and $|x-a|=|x-y|/(1-t)\le\diam U$. Thus the kernel is bounded by
$$
C|x-y|\int_{|x-y|/\diam U}^1 \tau^{-n-1}\,\myd\tau
\le C|x-y|^{1-n}.
$$
Truncated at $\diam U$, this bound belongs to $L^{2n/(2n-1)}(\R^n)$.
Since $1/q-1/q'=1/(2n)$, Young's inequality gives
$\norm{\eta-\myd b}_{L^{q'}(U)}\le C\norm{\myd\eta}_{L^q(U)}$.

Pulling back by $z$ and taking $f=b\circ z$, we obtain
$$
\begin{aligned}
\int_{z^{-1}(U)}|\xi-\myd f|^2\,\myd V
&\le C\int_U|\eta-\myd b|^2(j^{-1}\circ z^{-1})\,\myd y\\
&\le C\norm{\eta-\myd b}_{L^{q'}(U)}^2
\left(\int_{z^{-1}(U)} j^{-2/(q'-2)}\,\myd V\right)^{(q'-2)/q'} .
\end{aligned}
$$
Here $2/(q'-2)=2n-1$. Lemma~\ref{ya:inverse} bounds both inverse
moments. Scaling back gives the assertion with $c=1/320$.
\end{proof}

\section{Scalar curvature on two-dimensional slices}

Let $\sigma_1\ge\cdots\ge\sigma_n$ be the singular values of $\myd F$,
and let $w_k=\sigma_1\cdots\sigma_k$, where $k=n-2$. We use the curvature
convention $\Rm(X,Y,Z,W)=\ip{R(X,Y)Z}{W}$ for which
$K(X,Y)=\Rm(X,Y,Y,X)$ is positive on orthonormal pairs in the round sphere.

\begin{lem}\label{ya:weighted}
Suppose $\Ric\ge-\lambda g$ along a sequence of pointed complete
$n$-manifolds converging on every fixed ball to $\R^n$, and
$F:B_{10}\to\R^n$ is harmonic with $E(F)\to0$. Then
$$
\Gr(F)\le(1+o(1))I\quad\text{on }B_5,\qquad
\int_{B_1}w_k S\,\myd V\le C(n)E(F)
$$
for all sufficiently large indices.
\end{lem}

\begin{proof}
Lemma~\ref{ya:coordinates} gives the first assertion and the coordinate
chart on $B_2$. In this chart $F(B_1)$ can be covered by a bounded number
of translates of $(-r,r)^n$, $r=1/(16\sqrt n)$, centered in $F(B_1)$,
with the concentric closed cubes of twice the side length contained in
$F(B_2)$. This follows by taking a maximal $r$-separated set in the bounded
image $F(B_1)$. Translate each center to zero, use $r$ as length unit
and divide the translated map by $r$. We work in these units until the
end of the proof. Write $D_t=F^{-1}((-t,t)^n)$ in the chart, so that
$\overline{D_2}$ is compact in it, and put
$$
\mathcal E=\nu_F(D_2)+\int_{D_2}(|\Gr(F)-I|^2+\lambda)\,\myd V .
$$
We have $|\myd F|\le C(n)$ in $D_2$. \notationanchor{ya-slice}For any $k$ coordinates $u$ of
$F$, denote the remaining two by $a,b$ and put
$J=|\myd u^1\wedge\cdots\wedge\myd u^k|$.
We will prove $\int_{D_1}J S\,\myd V\le C(n)\mathcal E$.

Choose a smooth function $h$ of $\Gr(F)$ with $0\le h\le1$, equal to zero
for $|\Gr(F)-I|\le1/4$ and to one for $|\Gr(F)-I|\ge1/2$.
Where $1-h>0$ we have $(\myd F)^*\myd F\ge I/2$ on tangent vectors,
so $S\le2\sum_i T(\nabla F^i,\nabla F^i)$ by positivity of $T$.
For the remaining integral take
$\phi=h\chi_0(u)\chi_1(a)\chi_2(b)$, with smooth nonnegative cutoffs
bounded by one, supported in the corresponding open cubes of radius
$2$ and equal to one on the closed cubes of radius $1$. Put
$\mathcal B=\{x\in D_2\mid |\Gr(F)-I|\ge1/4\}$. Then $\vol\mathcal B\le16\mathcal E$
and $|\myd h|\le C|\nabla^2 F|$, whence
\begin{equation}\label{ya:slice-cut}
\int_{D_2}|\myd\phi|^2\,\myd V+
\int_{\mathcal B}(1+|\nabla^2 F|)\,\myd V\le C\mathcal E .
\end{equation}

\smallskip
\noindent\textit{The normal Ricci curvature and the second fundamental form.}
Let $\Sigma=\{u=c\}$, $H=\operatorname{span}\{\nabla u^i\}$ and
$V=H^\perp=T\Sigma$. Since $F$ is a chart, $J>0$.
At the point under consideration make a constant orthogonal change
of $u$ and take an orthonormal frame with $\nabla u^i=s_i e_i$ for
$1\le i\le k$, $s_i>0$. Write $e_\alpha$ for the two tangent vectors,
let $j$ range from $1$ to $n$, and set $U^i_{jl}=\nabla^2 u^i(e_j,e_l)$.
Then
\begin{equation}\label{ya:lap-jac}
\frac{\Delta J}{J}
=\tr_H\Ric+\sum_{i,j,\alpha}\frac{|U^i_{j\alpha}|^2}{s_i^2}
+\sum_{j,\,i\ne l}
\frac{U^i_{ji}U^l_{jl}-U^i_{jl}U^l_{ji}}{s_i s_l},
\end{equation}
where $i,l$ range over the normal indices. In fact, for
$\omega=\myd u^1\wedge\cdots\wedge\myd u^k$,
$$
J\Delta J=\ip{\tr\nabla^2\omega}{\omega}
+|\nabla\omega|^2-|\myd J|^2 .
$$
Differentiation twice in one factor gives the Ricci term since
$\tr\nabla^2\myd u^i=\Ric(\nabla u^i,\cdot)$.
Differentiating two different factors and projecting onto $\omega$
gives the two-by-two determinants in \eqref{ya:lap-jac}. The derivatives
orthogonal to $\omega$ replace one normal covector by a tangent
covector. These terms are mutually orthogonal and yield the sum of
squares.

The last sum in \eqref{ya:lap-jac}, multiplied by $J$, is bounded in
absolute value by $C|\nabla^2u|^2$, since $J/(s_i s_l)\le C$ for
$i\ne l$. Also $|\myd J|\le C|\nabla^2u|$. The second fundamental
form of $\Sigma$ satisfies
$\ip{\mathrm{II}(e_\alpha,e_\beta)}{e_i}=-U^i_{\alpha\beta}/s_i$,
as follows by differentiating $\myd u^i(e_\beta)=0$ along $\Sigma$.
Thus the nonnegative sum controls $|\mathrm{II}|^2$.
Multiplying by $\phi J$, integrating by parts on $D_2$ and using
\eqref{ya:slice-cut} together with $\tr_H T=\tr_H\Ric+k\lambda$ gives
\begin{equation}\label{ya:normal-Ric}
\int_{D_2}\phi J(\tr_H T+|\mathrm{II}|^2)\,\myd V\le C\mathcal E .
\end{equation}

\smallskip
\noindent\textit{Sectional curvatures of normal planes.}
Put $R_H=2\sum_{i<l}K(e_i,e_l)$, which vanishes if $k=1$.
For $k\ge2$ let $A=\myd u$ and define
$$
P:\Lambda^2 H\longrightarrow\R^k\otimes H,\qquad
P(v\wedge w)=Av\otimes w-Aw\otimes v .
$$
With $Q=P(P^*P)^{-1}$, set
$$
C_A=2J\sum_d \zeta_d\otimes Q\zeta_d
$$
for any orthonormal basis $\{\zeta_d\}$ of $\Lambda^2H$.
Use the linear functional on $\Lambda^2 H\otimes(\R^k\otimes H)$ defined by
$$
 (v_1\wedge v_2)\otimes(f\otimes w)
 \longmapsto \Rm(v_1,v_2,w,\nabla(f\cdot u))
$$
for constant $f\in\R^k$.
In the above singular frame, $P^*P$ on $e_i\wedge e_l$ has eigenvalue
$s_i^2+s_l^2$ since the images of the basis bivectors under $P$
are orthogonal. The two terms of $P(e_i\wedge e_l)$ contribute
$(s_i^2+s_l^2)K(e_i,e_l)$ before division. Thus the contraction with
$C_A$ is precisely $JR_H$.

We need $|C_A|\le C$ and $|\nabla C_A|\le C|\nabla^2u|$ uniformly.
Let $D$ denote differentiation along a unit variation of $A$ in
parallel frames and denote the two smallest singular values by
$s\le t$. Then $J\le Cst$ and
$|D J|\le Ct$ by the exterior product formula. Differentiating
$A|_{H^\perp}=0$ and using $\norm{(A|_H)^{-1}}\le C/s$ bounds the
derivative of the orthogonal projection onto $H$ by $C/s$.
Use first the projected connection on $H$ and its induced bundles.
In a frame parallel for this connection the derivatives of the frame
vectors lie in $H^\perp=\ker A$. Hence $|DP|\le C$.
Moreover $\norm{Q}\le C/t$ and
$$
DQ=(I-QP^*)(DP)(P^*P)^{-1}-Q(DP)^*Q .
$$
Since $QP^*$ is an orthogonal projection, $|DQ|\le C/t^2$.
Consequently $|C_A|\le Cs$ and its derivative in the projected
connection is bounded by $C(1+s/t)$. Passing to the ambient
connection adds at most $C|C_A|/s$. This proves the two bounds,
including at repeated singular values, because $P,Q$ and the
basis-independent tensor $C_A$ are smooth on the full rank locus.

For a smooth function $v$ the commutation formula is
\begin{equation}\label{ya:commute}
(\nabla_X\nabla^2v)(Y,Z)-(\nabla_Y\nabla^2v)(X,Z)
=-\Rm(X,Y,Z,\nabla v).
\end{equation}
Apply it componentwise and integrate the outer derivative against
$\phi C_A$. The bounds just proved and \eqref{ya:slice-cut} give
\begin{equation}\label{ya:normal-sec}
\left|\int_{D_2}\phi J R_H\,\myd V\right|
\le C\int_{D_2}(|\myd\phi|\,|\nabla^2u|+\phi|\nabla^2u|^2)\,\myd V
\le C\mathcal E .
\end{equation}

\smallskip
\noindent\textit{The Gauss curvature of the slices.}
Write $K_\Sigma$ for the intrinsic Gauss curvature and orient each
slice by $(a,b)$. For $v=a,b$ take the oriented orthonormal frame
with first vector $E_v=\nabla_\Sigma v/|\nabla_\Sigma v|$ and let
$\alpha_v$ be its connection form, the component of
$\nabla^\Sigma E_v$ along the second vector. Then
$$
\myd\alpha_v=-K_\Sigma\,\myd A,\qquad
|\myd_\Sigma v|\,|\alpha_v|\le|\nabla_\Sigma^2v|,\qquad
\alpha_b-\alpha_a=\myd\theta .
$$
Here $\theta\in(0,\pi)$ is the smooth oriented angle from $E_a$ to
$E_b$. The coordinate orientation gives this range since the
gradients are independent and positively oriented.

Restrict all differentials to $\Sigma$ and abbreviate the composed
cutoffs by $\chi_i$. By Stokes' theorem,
$\int_\Sigma\phi K_\Sigma\,\myd A=\int_\Sigma\myd\phi\wedge\alpha_a$.
In the term with $\myd\chi_2$ replace $\alpha_a$ by $\alpha_b-\myd\theta$.
Since $\chi_0$ is constant on the slice, integration by parts gives
$$
\begin{aligned}
\int_\Sigma\phi K_\Sigma\,\myd A
={}&\chi_0\int_\Sigma
  (\chi_1\chi_2\,\myd h+h\chi_2\,\myd\chi_1)\wedge\alpha_a\\
&+\chi_0\int_\Sigma h\chi_1\,\myd\chi_2\wedge\alpha_b
-\chi_0\int_\Sigma\theta\,\myd(h\chi_1)\wedge\myd\chi_2 .
\end{aligned}
$$
All cutoffs in this identity have compact joint support on the
slice. For the last integral we use $|\theta|\le\pi$.
On $\supp\myd h$ the full Gram matrix is uniformly positive definite,
so that $|\myd_\Sigma a|$ is bounded below by the distance estimate
for $\myd a$ from the span of the $\myd u^i$. In particular,
$|\alpha_a|\le C|\nabla^2F|$ there, by the formula for $\mathrm{II}$
and the restriction formula for Hessians. Everywhere on the slice
the same restriction formula gives, for $v=a,b$,
$$
J|\nabla^2_\Sigma v|
\le J|\nabla^2v|+J|\myd v|\,|\mathrm{II}|
\le C|\nabla^2F|,
$$
since $J/s_i\le C$. In the terms with $\myd\chi_1$ and $\myd\chi_2$,
the corresponding factors $|\myd_\Sigma a|$ and $|\myd_\Sigma b|$
therefore cancel the denominators in the estimates for the connection
forms. Integrating in $c$ by coarea gives
\begin{equation}\label{ya:slice-Gauss}
\left|\int_{D_2}\phi J K_\Sigma\,\myd V\right|
\le C\int_{\mathcal B} (|\nabla^2F|^2+|\nabla^2F|+1)\,\myd V
\le C\mathcal E .
\end{equation}

Summing sectional curvatures and using the Gauss equation gives
$$
S=2\tr_H T-R_H+2K_\Sigma-|\tr\mathrm{II}|^2
+|\mathrm{II}|^2+(n-2k)\lambda .
$$
Equations \eqref{ya:normal-Ric}, \eqref{ya:normal-sec} and
\eqref{ya:slice-Gauss} bound $\int_{D_2}\phi J S\,\myd V$ from above
by $C\mathcal E$. Adding the estimate where $1-h>0$ proves the assertion
for $J$ on $D_1$. Summing over the choices of $u$ gives the same bound
for $w_k$, since the sum of the $J^2$ is the squared Hilbert--Schmidt
norm of $\bigwedge^k\myd F$ and dominates $w_k^2$.
Returning to the original units multiplies the weighted integral by
$r^k$ and gives $r^k\mathcal E\le C(n)E(F)$ by volume comparison and
the fixed choice of $r$. The finite covering completes the proof.
\end{proof}

\section{A Poisson equation controlled by the entropy drop}
\notationanchor{ya-entropy}We record the precise heat kernel estimate we need. Let $\lambda\leq(n-1)\delta^2$, $0<\delta<1$, and assume
$\vol B_t(o)\geq v_0 t^n$ for $0<t\leq\delta^{-1}$.
Fix a smooth function $0\leq\phi\leq1$, equal to one on $B_{\delta^{-1}}(o)$, supported in $B_{2\delta^{-1}}(o)$ and satisfying
$|\nabla\phi|^2+|\Delta\phi|\leq C(n)\delta^2$. To obtain this cutoff, cover $\cb_{\delta^{-1}}(o)$ by at most $C(n)$ balls of radius $1/(4\delta)$ centered there, using volume comparison. Apply the unit radius case of \cite[Theorem~4.12]{CJN} after scaling the doubled balls to radius one, then scale back to get cutoffs $\phi_i$ equal to one on the smaller balls. The curvature bound at the outer radius follows from $\lambda/(4\delta^2)\leq(n-1)/4$. Take $\phi=1-\prod_i(1-\phi_i)$ and use the product rule. For $z\in B_{1/(2\delta)}(o)$ write the heat kernel relative to $\myd V$ as
$$
 p_t(z,x)=(4\pi t)^{-n/2}\exp(-f_t(x)),\qquad
 H_t=2t\Delta f_t-t|\nabla f_t|^2+f_t-n .
$$
We use the calculation of \cite[Section~4.6]{CJN} with a linear correction. Define
$$
 \mathcal W_t(z)=\int\phi H_t p_t(z,\cdot)\,\myd V-C_{\rm ent}\delta^2t
 \qquad(0<t\leq\delta^{-2}).
$$
Here $C_{\rm ent}=C_{\rm ent}(n,v_0)$ will be fixed once. With $p=p_t(z,\cdot)$, the identities
$\partial_t f_t=\Delta f_t-|\nabla f_t|^2-n/(2t)$ and $\nabla p=-p\nabla f_t$ give by Bochner's formula
$$
 (\partial_t-\Delta)(pH_t)
 =-2tp\left(\left|\hess f_t-\frac{g}{2t}\right|^2+
                 \Ric(\nabla f_t,\nabla f_t)\right).
$$
Indeed $\partial_t-\Delta+2\nabla f_t\cdot\nabla$ acts on both $\Delta f_t$ and $|\nabla f_t|^2$ by giving $-2|\hess f_t|^2-2\Ric(\nabla f_t,\nabla f_t)$.
The Gaussian bounds \cite[Theorem~4.13(1)]{CJN} and volume comparison on annuli give $\int_{\supp\phi}|f_t|p\,\myd V\le C(n,v_0)$. By the same covering argument as for $\phi$, choose a smooth compactly supported cutoff $0\le\chi\le1$ equal to one on $\supp\phi$, with $|\Delta\chi|\le C(n)\delta^2$. Since $t\delta^2\le1$, the Li--Yau inequality \cite[Theorem~1.3(ii)]{LY} with $\alpha=3/2$ gives
$$
 \partial_t p\ge\tfrac23 p|\nabla f_t|^2-C(n)p/t .
$$
Thus $t\int\chi(\partial_t p)_-\,\myd V\le C(n)$. The heat equation gives
$$
 \left|t\int\chi\partial_t p\,\myd V\right|
 =\left|t\int p\Delta\chi\,\myd V\right|\le C(n),
$$
so the positive part satisfies the same bound. Integrating the differential inequality and using $p\Delta f_t=p|\nabla f_t|^2-\partial_t p$ now gives
$$
 \int_{\supp\phi}\big(|f_t|+t|\nabla f_t|^2+t|\Delta f_t|\big)p\,\myd V
 \leq C(n,v_0).
$$
Thus $\int(\Delta\phi)H_t p\,\myd V$ and $2\lambda t\int\phi|\nabla f_t|^2p\,\myd V$ are bounded in absolute value by $C\delta^2$. Taking $C_{\rm ent}$ at least the sum of the two constants gives
\begin{equation}\label{ya:dissipation}
 -\partial_t\mathcal W_t(z)\geq
 2t\int\phi p\left(\left|\hess f_t-\frac g{2t}\right|^2+
                   T(\nabla f_t,\nabla f_t)\right)\myd V .
\end{equation}
At a smooth center $\mathcal W_{0+}(z)=0$ by the small-time heat kernel expansion, or by rescaling to the Euclidean tangent and using the convergence below. Hence
\begin{equation}\label{ya:Wbound}
 -C(n,v_0)\leq\mathcal W_t(z)\leq0 .
\end{equation}
On replacing $g$ by $r^{-2}g$ the same quantity is obtained at time $t/r^2$ with parameter $r\delta$, the same cutoff and the same $C_{\rm ent}$.

Suppose now $\delta\to0$ and the pointed spaces at the chosen centers converge to $\R^n$. Then $\mathcal W_1(z)\to0$. To see this, integrate the Laplacian term by parts to replace the integrand $H_1$ by $|\nabla f_1|^2+f_1-n$, with an additional term $-2\int p_1\langle\nabla\phi,\nabla f_1\rangle\,\myd V=o(1)$. The bounds in \cite[Theorem~4.13(1)--(2)]{CJN} control the tails uniformly and bound the gradients of the kernels on fixed balls. By \cite[Proposition~4.14]{CJN} the kernels converge locally uniformly. The kernels there are relative to $\myd V/\vol B_1(z)$, so we divide them by $\vol B_1(z)$ to recover $p_t$. Spectral calculus for the heat semigroup gives
$$
 \norm{\Delta p_1(z,\cdot)}_2
 \le \tfrac{2}{e}\norm{p_{1/2}(z,\cdot)}_2
 =\tfrac{2}{e}\sqrt{p_1(z,z)}\le C(n,v_0).
$$
The interior argument in the proof of Lemma~\ref{ya:coordinates} gives strong $W^{1,2}$ convergence on fixed balls. There the kernels are bounded away from zero, so the same holds for their logarithms. With Lebesgue measure the limiting $f_1$ is $|x|^2/4$ and the limiting integral is zero.

		\begin{lem}\label{ya:cone}
Under the assumptions of this section fix $z\in B_{1/(2\delta)}(o)$, $A\geq2$ and $r>0$. Suppose $2r^2\leq\delta^{-2}$, $\phi=1$ on $B_{6Ar}(z)$, and a point at distance $6Ar$ from $z$ exists. Work in the metric $r^{-2}g$, using $r^2\lambda$ in $T$. There is a smooth function $h_z$ on $B_A(z)$ satisfying
\begin{equation}\label{ya:heat-h}
 \begin{aligned}
 \Delta h_z&=2n,\\
 \int_{B_A(z)}\big(|\hess h_z-2g|^2+T(\nabla h_z,\nabla h_z)\big)\,\myd V
 &\leq C_A\big(\mathcal W_{r^2}(z)-\mathcal W_{2r^2}(z)\big),
 \end{aligned}
\end{equation}
where $g$ in the integral denotes the rescaled metric and $C_A$ depends on $n,v_0,A$. If the drop tends to zero and the rescaled pointed spaces converge to a noncollapsed metric cone with vertex $z_\infty$, then, up to additive constants, $h_z$ converges locally uniformly to $d(z_\infty,\cdot)^2$. In the Euclidean case the constants can be taken to be zero.
		\end{lem}

		\begin{proof}
After scaling take $r=1$ and denote the drop by $P$. For $1\leq t\leq2$ the kernel is bounded below on $B_{4A}(z)$ by a positive constant depending on $n,v_0,A$. Integrating \eqref{ya:dissipation} selects a time for which $h_0=4tf_t$ satisfies the integral bound in \eqref{ya:heat-h} on $B_{4A}(z)$. In particular $\|2n-\Delta h_0\|_2^2\leq C_A P$. Solve
$$
 \Delta b=2n-\Delta h_0,\qquad b\in W^{1,2}_0(B_{4A}(z)).
$$
The zero boundary Poincar\'e inequality gives $\|b\|_{W^{1,2}}^2\leq C_A P$. It follows by extending by zero to $B_{6A}(z)$ and using the interior Poincar\'e inequality and the positive volume fraction of the outer annulus. For the latter use a ball of radius $A/2$ centered at distance $5A$. Testing the integrated Weitzenb\"ock formula on $\chi\,\myd b$, where $\chi=1$ on $B_{2A}$ and vanishes outside $B_{3A}$, yields
$$
 \int_{B_{2A}}\big(|\hess b|^2+T(\nabla b,\nabla b)\big)\,\myd V
 \leq C_A\int_{B_{4A}}\big(|\Delta b|^2+|\nabla b|^2\big)\,\myd V .
$$
This proves the bound for $h_z=h_0+b$.

Along any subsequence we may take the selected times converging in $[1,2]$. By heat kernel convergence and the vertex formula \cite[Proposition~4.14 and Remark~4.16]{CJN}, the limit of $h_0$ is squared distance plus a constant determined by the time and the cone volume density. The density is one in the Euclidean case. Since $b\to0$ in $L^2$, the limit is unchanged for $h_z$. The function $h_z(x)-n\tau^2$ on the product with a line of coordinate $\tau$ is harmonic. Interior mean value and gradient estimates give local uniform convergence and uniform interior gradient bounds. Equivalently one may subtract $h_z(z)$ to remove the constant on every subsequence.
		\end{proof}

\section{The Ricci curvature in the angular direction}

We first record how to choose additive constants in the functions
used below. We identify vectors and one-forms by the metric.

\begin{lem}\label{ya:normalization}
Fix $0<\rho\le R$. Suppose that $\lambda R^2\le 1$,
$\vol B_R(x)\ge v>0$, and $f=(f^1,\ldots,f^m)$, $m\le n$, and $h$
are smooth on $B_{2R}(x)$ with
$$
 \Delta f=0,\qquad \Delta h=2n,\qquad \avg_{B_\rho(x)}\Gr(f)=I_m.
$$
Suppose that $|f|+|h|+|\myd f|+|\myd h|\le M$ there and
$$
 \int_{B_{2R}(x)}
 \big(|\nabla^2 f|^2+|\nabla^2 h-2g|^2\big)\,\myd V\le e.
$$
Translate $h$ and each $f^i$ by constants so that
$$
 U_0=|\myd h|^2-4h,\qquad
 V^0_i=\ip{\myd f^i}{\myd h}-2f^i
$$
have mean zero on $B_R(x)$. Then
\begin{equation}\label{ya:normalized-errors}
 \int_{B_R(x)}
 \big(|\Gr(f)-I_m|^2+|V^0|^2+U_0^2\big)\,\myd V\le Ce,
\end{equation}
where $C=C(n,R,\rho,v,M)$. For $u$ consisting of any of the
components of the translated $f$ and $s=h-|u|^2$, we also have
$$
 \int_{B_R(x)}\left(\sum_a\ip{\myd u^a}{\myd s}^2+
 (|\myd s|^2-4s)^2\right)\,\myd V\le Ce.
$$
\end{lem}

\begin{proof}
Add the initial means of $U_0/4$ and $V^0_i/2$ to $h$ and $f^i$,
respectively. These constants are bounded in terms of $M$.
Write $X_i=\nabla f^i$ and $A^0=\Gr(f)-I_m$. We have
$$
 \begin{aligned}
 \myd U_0&=2(\nabla^2 h-2g)(\nabla h,\cdot),\\
 \myd V^0_i&=\nabla^2 f^i(\nabla h,\cdot)+(\nabla^2 h-2g)(X_i,\cdot),\\
 \myd A^0_{ij}&=\nabla^2 f^i(X_j,\cdot)+\nabla^2 f^j(X_i,\cdot).
 \end{aligned}
$$
Thus the $L^2$ Poincar\'e inequality bounds the squared deviations
from the means on $B_R$ by $Ce$. For $A^0$ the mean satisfies
$$
 |\avg_{B_R} A^0|
 \le (\vol B_\rho)^{-1/2}\norm{A^0-\avg_{B_R} A^0}_{L^2(B_R)}
 \le C\sqrt e
$$
by volume comparison. This proves \eqref{ya:normalized-errors}.
With indices $a,b$ restricted to the chosen components, we have
$$
 \ip{\myd u^a}{\myd s}=V^0_a-2A^0_{ab}u^b,\qquad
 |\myd s|^2-4s=U_0-4u^a V^0_a+4u^a u^b A^0_{ab}.
$$
Here and below we sum over repeated indices unless explicitly fixed. The last assertion follows.
\end{proof}

\notationanchor{ya-axis}Let $n=k+2$ and let $u=(u^1,\ldots,u^k)$ and $h$ be smooth on an
open set $\Omega$. Put
$$
 \begin{aligned}
 s&=h-|u|^2,\qquad X_a=\nabla u^a,\qquad Y=\nabla s,\\
 A_{ab}&=\ip{X_a}{X_b}-\delta_{ab},\qquad A=A_{aa},\qquad
 V_a=\ip{X_a}{Y},\qquad U=|Y|^2-4s.
 \end{aligned}
$$
On $\{s>0\}$ put
$$
 Z=\frac{Y}{2\sqrt s},\qquad
 W=*(X_1\wedge\cdots\wedge X_k\wedge Z).
$$
The sign of $W$ depends on a local orientation. Its quadratic
contraction with $T$ is globally defined.

\begin{lem}\label{ya:angular}
Suppose $\vol\Omega\le M$, $0\le\lambda\le e\le 1$, and
$$
 \Delta u=0,\qquad \Delta h=2n,\qquad
 |u|+|h|+|\myd u|+|\myd h|\le M.
$$
Assume that
\begin{equation}\label{ya:angular-input}
 \begin{aligned}
 \nu_u(\Omega)+\int_\Omega\bigg(&\sum_{a,b}|A_{ab}|^2+|V|^2+U^2\\
 &+|\nabla^2 h-2g|^2+T(\nabla h,\nabla h)\bigg)\,\myd V\le Me.
 \end{aligned}
\end{equation}
Let $Q=D_0\times(-b,S_*)$ with $D_0\subset\R^k$ an open box and
$b,S_*>0$. Suppose that $\Pi=(u,s)$ has compact preimages in
$\Omega$ of compact subsets of $Q$, and that $s>-b+\delta$ on
$\Omega$ for some $\delta>0$. For every compact
$Q'\subset D_0\times(0,S_*)$,
\begin{equation}\label{ya:angular-output}
 \int_{\Pi^{-1}(Q')}T(W,W)\,\myd V\le Ce,
\end{equation}
where $C=C(n,M,Q,Q',\delta)$.
\end{lem}

\begin{proof}
Write $H_a=\nabla^2 u^a$, $S_0=\nabla^2s$ and
$P=g-\sum_a\myd u^a\otimes\myd u^a$. We use $O_2(\sqrt e)$ for a
tensor with $L^2(\Omega)$ norm bounded by $C\sqrt e$ and $O_1(e)$
for an $L^1$ error bounded by $Ce$. Since
$S_0=\nabla^2 h-2\sum_a u^a H_a-2(g-P)$,
$$
 \begin{aligned}
 \Delta s&=4-2A, & S_0&=2P+O_2(\sqrt e),\\
 S_0(X_a)&=O_2(\sqrt e), & S_0(Y)&=2Y+O_2(\sqrt e).
 \end{aligned}
$$
In particular $A_{ab},V_a,U$ have $W^{1,2}$ norm at most
$C\sqrt e$. For the last two assertions about derivatives, use
$\myd V_a=H_a(Y)+S_0(X_a)$ and $\myd U=2S_0(Y)-4Y$.
Since $Y=\nabla h-2u^a X_a$, positivity of $T$ and
\eqref{ya:angular-input} imply that $\Ric$ and $T$ evaluated on
any pair from $X_1,\ldots,X_k,Y$ are $O_1(e)$.

\smallskip
\noindent\textit{Distributions in the variables $(u,s)$.}
For $q\in L^1_{\rm loc}(\Omega)$ we also denote by $q$ the distribution
$\Pi_*(q\,\myd V)$ on $Q$, acting on a test function $\psi$ by $\int_\Omega q(\psi\circ\Pi)\,\myd V$. Here we extend $\psi$ by zero and use compactness of the preimage of its support. Put $\mm=\Pi_*(\myd V)$.
\notationanchor{ya-operators}Write $\partial_a$ for differentiation in $u^a$ and a prime for
differentiation in $s$. Set
$$
 \Delta_u=\partial_a\partial_a,\qquad D=4s\partial_s,\qquad
 \mathcal L=\Delta_u+\partial_s D .
$$
\notationanchor{ya-weak}The relation $F\simeq G$ means that on every fixed compact subset
of $Q$ there are constants $C,j$ such that
$$
 |\ip{F-G}{\psi}|\le Ce\norm{\psi}_{C^j}
$$
for smooth test functions supported there. The constants depend
on the data and the compact set, including the bounds implicit in the error terms and the required derivatives of fixed smooth multipliers. Differentiation preserves
this relation, with a possible increase of $j$, as does
multiplication by a fixed smooth function.

For smooth $q=O_2(\sqrt e)$ we have
\begin{equation}\label{ya:push-derivatives}
 X_a q\simeq\partial_a q,\qquad
 Y q\simeq Dq,\qquad \Delta q\simeq\mathcal Lq .
\end{equation}
On the left the indicated derivatives are taken before pushing
forward. In fact, with the derivatives of $\psi$ evaluated at $\Pi$,
$$
 \begin{aligned}
 X_a(\psi\circ\Pi)&=\partial_a\psi+A_{ab}\partial_b\psi+V_a\psi',\\
 Y(\psi\circ\Pi)&=D\psi+V_a\partial_a\psi+U\psi',\\
 \Delta(\psi\circ\Pi)&=\mathcal L\psi+A_{ab}\partial_a\partial_b\psi
 +2V_a\partial_a\psi'+U\psi''-2A\psi'.
 \end{aligned}
$$
The error terms paired with $q$ cost at most $Ce\norm{\psi}_{C^2}$.
Integration by parts now gives \eqref{ya:push-derivatives}, since
$\Div X_a=0$, $\Div Y=4-2A$, $D^*=-D-4$ and
$\mathcal L^*=\mathcal L$.

Integrating the divergences of $(\psi\circ\Pi)X_a$ and
$(\psi\circ\Pi)Y$ gives the exact identities
$$
 \partial_a\mm=-\partial_b A_{ab}-V_a',\qquad
 D\mm=-2A-B-U',\qquad B=\partial_a V_a .
$$
Writing $C_0=\partial_a\partial_b A_{ab}$, we have
$\Delta_u\mm=-C_0-B'$. Commuting $D$ with $\Delta_u$ gives
\begin{equation}\label{ya:compatibility}
 D(C_0+B')=\Delta_u(2A+B+U').
\end{equation}

\smallskip
\noindent\textit{The equations for $A$ and $B$.}
The polarized Bochner formula gives
$$
 \begin{aligned}
 \Delta A_{ab}
 &=2\ip{H_a}{H_b}+2\Ric(X_a,X_b)=O_1(e),\\
 \Delta V_a
 &=2\ip{H_a}{S_0}-2X_a A+2\Ric(X_a,Y)\\
 &=-4H_a(X_b,X_b)-2X_a A+O_1(e).
 \end{aligned}
$$
Here $\tr H_a=0$. Differentiating the Gram matrix gives
$$
 H_a(X_b,X_b)=X_b A_{ab}-\tfrac12 X_a A.
$$
Thus $\mathcal L V_a\simeq-4\partial_b A_{ab}$ by
\eqref{ya:push-derivatives}. We obtain
\begin{equation}\label{ya:AB}
 \mathcal L A\simeq 0,\qquad \mathcal L B\simeq-4C_0.
\end{equation}

\smallskip
\noindent\notationanchor{ya-contract}\textit{Curvature contractions.}
Set
$$
 K=\sum_{a,b}\Rm(X_a,X_b,X_b,X_a),\qquad
 T_0=\sum_a\Rm(X_a,Y,Y,X_a).
$$
Commuting derivatives of $\myd u^a$ gives
$$
 \Rm(X_a,L,L,X_a)
 =(\nabla_L H_a)(X_a,L)-(\nabla_{X_a}H_a)(L,L)
$$
for each $a$. For $L=X_b$ differentiation of a vector argument
introduces a product of Hessians, of $L^1$ norm at most $Ce$.
Since $\sum_a H_a(X_a,X_b)=X_b A/2$, we obtain
$$
 \begin{aligned}
 K&=\tfrac12 X_b(X_b A)-X_a(X_b A_{ab}-\tfrac12 X_a A)+O_1(e)\\
 &\simeq\Delta_u A-C_0 .
 \end{aligned}
$$
We applied \eqref{ya:push-derivatives} first to the first derivatives
of the Gram entries and then to the entries of $\Gr(u)-I_k$.
For $L=Y$ the terms from differentiating arguments are
$$
 \begin{aligned}
 &-H_a(\nabla_Y X_a,Y)-H_a(X_a,S_0(Y))+2H_a(S_0(X_a),Y)\\
 &\qquad=-2H_a(X_a,Y)+O_1(e).
 \end{aligned}
$$
Using $\sum_a H_a(X_a,Y)=YA/2$ and
$$
 H_a(Y,Y)=YV_a-S_0(X_a,Y)=(Y-2)V_a-\tfrac12 X_a U,
$$
we find
$$
 \begin{aligned}
 T_0&=\tfrac12(Y-2)YA-X_a\big((Y-2)V_a-\tfrac12 X_a U\big)+O_1(e),\\
 2T_0&\simeq(D-2)DA-2(D-2)B+\Delta_u U .
 \end{aligned}
$$
Differentiate the last relation, using $\partial_sD=(D+4)\partial_s$.
Equations \eqref{ya:compatibility} and \eqref{ya:AB} yield
$$
 \begin{aligned}
 2T_0'&\simeq (D+2)(DA)'-2(D+2)B'+\Delta_u U'\\
 &\simeq -(D+2)\Delta_u A-2(D+2)B'\\
 &\hspace{20mm}{}+D(C_0+B')-2\Delta_u A-\Delta_u B\\
 &\simeq -(D+4)(\Delta_u A-C_0)\simeq -4(sK)' .
 \end{aligned}
$$
In the last line $\Delta_u B\simeq-4C_0-(D+4)B'$ cancels all
terms in $B'$.

To recover $sK+T_0/2$ from its derivative, take
$\psi\in C^\infty_c(Q)$ and put
$$
 \varphi(u,s)=-\chi(s)\int_s^{S_*}\psi(u,t)\,\myd t ,
$$
where $\chi$ vanishes near $-b$ and equals one for
$s\ge -b+\delta/2$. Then $\varphi$ is compactly supported in $Q$,
with $C^j$ norm bounded by $C\norm{\psi}_{C^j}$, and
$\varphi'=\psi$ on the image of $\Pi$ in $Q$. Testing
$(sK+T_0/2)'\simeq0$ with $\varphi$ gives $sK+T_0/2\simeq0$
throughout $Q$. In particular
\begin{equation}\label{ya:curvature-cancel}
 K+\frac{T_0}{2s}\simeq 0\qquad\text{on }D_0\times(0,S_*).
\end{equation}

\smallskip
\noindent\textit{The contraction with $W$.}
Write $L=(X_1,\ldots,X_k,Z)$, $\Gamma_{ij}=\ip{L_i}{L_j}$ and
$d_0=\det\Gamma$. At points where $\Gamma$ is invertible put
$(\gamma^{ij})=\Gamma^{-1}$. Tracing first over the span of the
$L_i$ and then over its orthogonal complement gives
$$
 \begin{aligned}
 \Ric(W,W)
 &=d_0\gamma^{ij}\Ric(L_i,L_j)\\
 &\quad-\tfrac12d_0(\gamma^{ip}\gamma^{jq}-\gamma^{iq}\gamma^{jp})
                  \Rm(L_i,L_j,L_q,L_p).
 \end{aligned}
$$
Indeed, $|W|^2=d_0$, and the trace of $\Ric$ on the span counts
the sectional curvatures within the span twice and those involving
the unit normal once. By Jacobi's complementary minor identity,
$d_0\gamma^{ij}$ and $d_0(\gamma^{ip}\gamma^{jq}-\gamma^{iq}\gamma^{jp})$
are polynomial in $\Gamma$, so the formula extends to singular $\Gamma$
by continuity.

Fix a smooth test function $\psi$ compactly supported in $D_0\times(0,S_*)$.
On the preimage of its support the Ricci term on the right has
$L^1$ norm at most $Ce$. The entries of $\Gamma-I_{k+1}$ are
$A_{ab}$, $V_a/(2\sqrt s)$ and $U/(4s)$. Their $W^{1,2}$ norms
are bounded by $C\sqrt e$ and their absolute values by $C$.
The difference $c$ of any curvature coefficient from its value
at $I_{k+1}$ satisfies the same estimates. Also
$|\nabla L_i|\le C+|E_i|$ with $E_i=O_2(\sqrt e)$.
In every nonzero curvature term at least one argument is some
$X_a$. Move it to the last slot by curvature symmetries. Commuting
the derivatives of $\myd u^a$ as above and integrating by parts,
the contribution of $c$ to the tested integral is bounded by
$$
 C\norm{\psi}_{C^1}\int_{\Pi^{-1}(\supp\psi)}
 |H_a|\left(|\myd c|+|c|+|c|\sum_i|\nabla L_i|\right)\,\myd V
 \le Ce\norm{\psi}_{C^1}.
$$
Here the derivative of the test function costs at most
$C\norm{\psi}_{C^1}$ and the undifferentiated $c$ multiplying
$E_i$ is bounded. At the identity the curvature contraction
subtracted from the Ricci term equals
$$
 K+2\sum_a\Rm(X_a,Z,Z,X_a)=K+T_0/(2s).
$$
Use \eqref{ya:curvature-cancel} and add $\lambda|W|^2$, with
integral at most $Ce$ on the indicated preimage. A nonnegative
test function equal to one on $Q'$ gives
\eqref{ya:angular-output} by positivity of $T$.
\end{proof}

\section{Harmonic functions on a ball away from the axis}

Fix $c_*=1/320$ as in the proof of
Lemma~\ref{ya:primitive}. We use the following consequence of that
lemma. If a fixed ball $B_r(y)$ satisfies its geometric assumptions
and $\xi$ is a smooth one-form with
$$
 |\xi|\le M,\qquad
 \int_{B_r(y)}\big(|\nabla\xi|^2+T(\xi,\xi)\big)\,\myd V\le Me,
 \qquad 0\le e\le 1,
$$
then for $t=c_*r/4$ there is a harmonic function $v$ on $B_t(y)$
with
\begin{equation}\label{ya:replacement}
 |\myd v|\le C,\qquad
 \nu_v(B_t(y))+\int_{B_t(y)}|\myd v-\xi|^2\,\myd V\le Ce.
\end{equation}
Here $C$ may depend on $n,M,r$ and a positive lower bound for
$r^{-n}\vol B_r(y)$. The latter can be fixed dimensionally by
volume convergence when the geometric errors are sufficiently small.

Indeed, take $\varphi$ on $B_{4t}$ with
$\norm{\myd\varphi-\xi}_2\le C\sqrt e$ by Lemma~\ref{ya:primitive}.
For sufficiently small approximation error, $B_r(y)$ contains a point at distance $r/2$ from $y$. The $r/8$-ball there lies in $B_r(y)\setminus B_{3t}(y)$ and occupies a fixed positive fraction of $B_r(y)$ by comparison. Hence the zero extension of a function in $W^{1,2}_0(B_{3t})$ satisfies the Dirichlet Poincar\'e inequality by the mean-subtracted inequality on $B_r(y)$. Let $v$ minimize the Dirichlet integral on $B_{3t}$ with
$w=\varphi-v\in W^{1,2}_0(B_{3t})$. Testing harmonicity with $w$
and using the Dirichlet Poincar\'e inequality gives
$$
 \begin{aligned}
 \norm{\myd w}_2^2
 &=\int_{B_{3t}}\big(\ip{\myd\varphi-\xi}{\myd w}
                   +w\,\myd^*\xi\big)\,\myd V\\
 &\le C\sqrt e\,\norm{\myd w}_2.
 \end{aligned}
$$
Thus $\alpha=\myd v-\xi$ has $L^2$ norm at most $C\sqrt e$,
as do $\myd\alpha=-\myd\xi$ and $\myd^*\alpha=-\myd^*\xi$.
For a cutoff $\zeta$ supported in $B_{3t}$, equal to one on
$B_{2t}$ with $|\myd\zeta|\le C/t$, the integrated
Weitzenb\"ock formula gives
$$
 \begin{aligned}
 &\int\big(|\nabla(\zeta\alpha)|^2+T(\zeta\alpha,\zeta\alpha)\big)\,\myd V\\
 &\qquad=\int\big(|\myd(\zeta\alpha)|^2+|\myd^*(\zeta\alpha)|^2
                 +\lambda|\zeta\alpha|^2\big)\,\myd V\le Ce .
 \end{aligned}
$$
Since $\myd v=\alpha+\xi$, positivity of $T$ bounds $\nu_v(B_{2t})$
by $Ce$. The interior gradient estimate applied to $v$ with
$\int_{B_{2t}}|\myd v|^2\,\myd V\le C$ proves \eqref{ya:replacement}.

\begin{lem}\label{ya:rotate}
Under the assumptions of Lemma~\ref{ya:angular}, suppose that
$B_r(y)\subset\Pi^{-1}(Q')$ and $\lambda r^2$ and the pointed
Gromov--Hausdorff distance of $r^{-1}\cb_r(y)$ to the closed
Euclidean unit ball are sufficiently small in terms of $n$.
On $B_{c_1r}(y)$, $c_1=c_*^3/4$, there is a harmonic map
$F=(u,v_1,v_2)$ with
$$
 |\myd F|\le C,\qquad
 \nu_F(B_{c_1r}(y))+
 \int_{B_{c_1r}(y)}|\Gr(F)-I_n|^2\,\myd V\le Ce.
$$
The constant $C$ may also depend on $r$ and the data of
Lemma~\ref{ya:angular}.
\end{lem}

\begin{proof}
Choose the geometric errors small enough for Lemma~\ref{ya:primitive}
on the concentric balls of radii $r,c_*r,c_*^2r$. This is possible
since each is a fixed fraction of the original radius. Use the
harmonic chart on $B_{c_*r}$ to choose an orientation and set
$\rho=\sqrt s$. Thus $Z=\myd\rho$ and $\rho$ is bounded away from zero.
On this ball we claim
\begin{equation}\label{ya:frame}
 \nabla Z=\rho^{-1}W\otimes W+O_2(\sqrt e),\qquad
 \nabla W=-\rho^{-1}W\otimes Z+O_2(\sqrt e).
\end{equation}
The first tensor slot denotes the differentiating direction.
For $L=(X_1,\ldots,X_k,Z)$ we have
$$
 \left|g-\sum_i L_i\otimes L_i-W\otimes W\right|
 \le C|\Gamma-I_{k+1}|.
$$
In fact, for $|\Gamma-I_{k+1}|<1/2$ the projection onto the span
of the $L_i$ is $\gamma^{ij}L_i\otimes L_j$ and
$|W|^2=\det\Gamma$. Elsewhere the bound follows from boundedness
of $L$. The first formula in \eqref{ya:frame} follows from
$\nabla^2s=2Z\otimes Z+2\rho\nabla Z$ and
$\nabla^2s=2P+O_2(\sqrt e)$. For the second, differentiate the
exterior product defining $W$. The terms from the $X_a$ are
$O_2(\sqrt e)$. In the term from $Z$ use
$$
 *(X_1\wedge\cdots\wedge X_k\wedge W)=-Z+O_2(\sqrt e).
$$
For an orthonormal frame this is the square of a quarter turn
in the orthogonal two-plane. On $|\Gamma-I_{k+1}|<1/2$,
orthonormalizing by $\Gamma^{-1/2}$ changes the vectors by at most
$C|\Gamma-I_{k+1}|$. The remaining set has volume at most $Ce$.
This proves \eqref{ya:frame}.

Alternation gives $\myd W=\rho^{-1}Z\wedge W+O_2(\sqrt e)$,
so $\myd(W/\rho)=O_2(\sqrt e)$. Lemma~\ref{ya:primitive} yields a
smooth function $\vartheta$ on $B_{c_*^2r}$ with
$\myd\vartheta=W/\rho+O_2(\sqrt e)$. Define
$$
 \xi_1=\cos\vartheta\,Z-\sin\vartheta\,W,\qquad
 \xi_2=\sin\vartheta\,Z+\cos\vartheta\,W .
$$
By \eqref{ya:frame} the derivatives are
$(W/\rho-\myd\vartheta)\otimes\xi_2+O_2(\sqrt e)$ and
$(\myd\vartheta-W/\rho)\otimes\xi_1+O_2(\sqrt e)$, respectively.
Both forms are bounded, and
$$
 \sum_i T(\xi_i,\xi_i)=T(Z,Z)+T(W,W)
$$
has integral at most $Ce$ by \eqref{ya:angular-input} and
\eqref{ya:angular-output}. Apply \eqref{ya:replacement} to each
$\xi_i$ on $B_{c_*^2r}$. The Gram matrix of $(X_1,\ldots,X_k,Z,W)$
is $\operatorname{diag}(\Gamma,\det\Gamma)$. Its $L^2$ distance
from $I_n$ is at most $C\sqrt e$ and is unchanged by the rotation.
Since the forms and the gradients of the replacements are bounded,
replacing $\xi_i$ by $\myd v_i$ changes the matrix by at most
$C\sqrt e$ in $L^2$. This proves the lemma.
\end{proof}

\section{Completing a harmonic map with one more function}

When $n-1$ harmonic functions are given, write $\ell$ for the last one. The harmonic corrections $\mp2\ell+1$ to $h$ shift the limiting center in the $\ell$-direction. This
allows us to retain all the functions. Their exterior product determines
the one-form to which we apply \eqref{ya:replacement}.

\begin{lem}\label{ya:complete}
There is $L=L(n)>40$ with the following property. Let $d(y,z)\le4$
and $d_z=d(z,\cdot)$. Suppose $f=(f^1,\ldots,f^{n-1})$ is harmonic
on $B_L(y)$,
$$
 \avg_{B_1(y)}\Gr(f)=I_{n-1},\qquad e_0=\nu_f(B_L(y)),
$$
and $h$ is smooth on $B_{10L}(y)$ with $\Delta h=2n$ and
$$
 \int_{B_{10L}(y)}
 \big(|\nabla^2h-2g|^2+T(\nabla h,\nabla h)\big)\,\myd V
 \le C_L p_z,\qquad p_z\ge0.
$$
Assume that $e_0+p_z+\lambda$, $\sup_{B_{10L}(y)}|h-d_z^2|$
and the pointed Gromov--Hausdorff distance of $\cb_{10L}(y)$ from
the closed Euclidean ball of the same radius are sufficiently
small in terms of $n,L,C_L$. Then on $B_{40}(y)$ there is a harmonic
function $v$ such that $F'=(f,v)$ satisfies
\begin{equation}\label{ya:complete-output}
 \nu_{F'}(B_{40}(y))+
 \int_{B_{40}(y)}|\Gr(F')-I_n|^2\,\myd V
 \le C(n,L,C_L)(e_0+p_z+\lambda).
\end{equation}
\end{lem}

\begin{proof}
Take $a\ge 100\sqrt k$ and $L=100a$. We will choose $a$ using
only dimensional bounds. For fixed $a$ let all three small
quantities in the statement tend to zero. Use $a^{-2}g$ as the
metric, replace $f$ by $(f-f(y))/a$ and $h$ by $h/a^2$, retaining
their symbols. The lower Ricci bound in these units is $-\kappa g$
with $\kappa=a^2\lambda$, and $T$ denotes the corresponding shifted
tensor. Set
$$
 e=a^{2-n}e_0+a^2\lambda+p_z .
$$
On $B_{40}(y)$ in these units, $h=d_z^2+o(1)$ uniformly,
$\Delta h=2n$, and
$$
 \nu_f(B_{40})+\int_{B_{40}}
 \big(|\nabla^2h-2g|^2+T(\nabla h,\nabla h)\big)\,\myd V
 \le C(n,a,C_L)e .
$$
Moreover $\avg_{B_{1/a}}\Gr(f)=I_{n-1}$.

We first obtain bounds independent of the eventual choice of $a$.
For $q_j=|\myd f^j|$ the Poincar\'e inequality and
$|\myd q_j|\le|\nabla^2 f^j|$ give
$\norm{q_j-\avg_{B_{20}}q_j}_{L^2(B_{20})}=o(1)$.
On $B_{1/a}$ the mean square of $q_j$ is one and the volume
has a positive lower bound for fixed $a$. Thus $\avg_{B_{20}}q_j$
tends to one. The interior gradient estimate gives
$|\myd f|\le C(n)$ on $B_{16}$. Apply the same interior estimate
on the product with a line to the harmonic function
$h(q)-nt^2$ of $(q,t)$. Since $d(y,z)\le4/a$, the uniform
approximation gives $|\myd h|\le C(n)$ on $B_{16}$ as well.
Both functions are bounded there by dimensional constants.

Apply Lemma~\ref{ya:normalization} with $R=8$ and $\rho=1/a$.
After the indicated translations the functions remain bounded by
dimensional constants and
$$
 \int_{B_8}(|A^0|^2+|V^0|^2+U_0^2)\,\myd V\le C(n,a,C_L)e.
$$
To locate the translated functions, pass to a Euclidean limit
with $y$ at the origin and $z\to z_\infty$, $|z_\infty|\le4/a$.
Before translation $h$ converges uniformly to $|q-z_\infty|^2$.
The interior gradient bounds and local uniform bounds give a subsequence on which the harmonic functions $f^j$
and $h(q)-nt^2$ on the product with a line converge locally uniformly.
The cutoff argument in the proof of Lemma~\ref{ya:coordinates} gives strong interior $W^{1,2}$ convergence.
Apply this also to their sums and polarize. Testing on a cylinder
with a product cutoff and subtracting the line contribution
$4n^2t^2$ from $|\myd(h-nt^2)|^2$ gives convergence of the gradient
pairings of $f^j$ and $h$ on the base. The limiting
Gram matrix of $f$ is $I_{n-1}$ by the last integral estimate,
so the Euclidean Bochner formula makes each component affine.
The vanishing of $U_0$ in the limit forces the translation of $h$
to tend to zero. The equations $V^0_j=0$ in the limit determine
the translations of $f^j$. Thus after translation the limits are
$$
 h_\infty(q)=|q-z_\infty|^2,\qquad
 f^j_\infty(q)=\ip{v_j}{q-z_\infty},
$$
where $v_1,\ldots,v_{n-1}$ are orthonormal. Uniform convergence
holds on the closed ball of radius eight by the bounds on $B_{16}$.

\notationanchor{ya-shift}Write $f=(u,\ell)$, with $\ell=f^{n-1}$, and put
$$
 h_\pm=h\mp 2\ell+1,\qquad s_\pm=h_\pm-|u|^2.
$$
We have $\Delta h_\pm=2n$ and
$$
 \begin{aligned}
 |\myd h_\pm|^2-4h_\pm&=U_0\mp4V^0_{n-1}+4A^0_{n-1,n-1},\\
 \ip{\myd u^i}{\myd h_\pm}-2u^i&=V^0_i\mp 2A^0_{i,n-1}.
 \end{aligned}
$$
The final identities in the proof of Lemma~\ref{ya:normalization}
now give the bounds for $V,U$ in \eqref{ya:angular-input} for
each $(u,h_\pm)$. The remaining bounds follow by linearity of
the Hessian and positivity of $T$, with constants depending on
$n,a,C_L$.

In the limit $h_\pm(q)=|q-z_\infty\mp v_{n-1}|^2$. At the origin
$|u_\infty(0)|\le 4/a$ and both limiting values of $s_\pm$
lie in $[(1-4/a)^2,(1+4/a)^2]$. On $\partial B_8$ we have
$h_\pm>36$ for sufficiently small errors. Take
$$
 \begin{aligned}
 \Omega&=B_8(y),\qquad Q=(-1/\sqrt k,1/\sqrt k)^k\times(-b,4),\\
 Q'&=[-1/(2\sqrt k),1/(2\sqrt k)]^k\times[1/2,2].
 \end{aligned}
$$
Choose $b=b(n)$ so that $s_\pm>-b+1$ on $\Omega$.
If $\Pi_\pm=(u,s_\pm)$ takes values in $Q$, then
$h_\pm=|u|^2+s_\pm<5$. Thus compact subsets of $Q$ have compact
preimages in $\Omega$. The bounds at the center and the
dimensional Lipschitz bounds give $r_0=r_0(n)\in(0,1)$ with
$B_{r_0}(y)\subset\Pi_+^{-1}(Q')\cap\Pi_-^{-1}(Q')$.
These conclusions hold uniformly for small errors since every
sequence with errors tending to zero admits the preceding limit.

\notationanchor{ya-angularfields}Choose an orientation on $B_{c_*r_0}(y)$ by Lemma~\ref{ya:primitive}.
Put
$$
 \begin{aligned}
 \omega&=*(\myd u^1\wedge\cdots\wedge\myd u^k\wedge\myd\ell),\\
 W_\pm&=\frac{*(\myd u^1\wedge\cdots\wedge\myd u^k\wedge\myd s_\pm)}
                {2\sqrt{s_\pm}} .
 \end{aligned}
$$
Lemma~\ref{ya:angular} bounds the integral of each $T(W_\pm,W_\pm)$
on this ball by $Ce$. Since $\myd s_- -\myd s_+=4\myd\ell$,
$$
 2\omega=\sqrt{s_-}\,W_- -\sqrt{s_+}\,W_+ .
$$
Positivity of $T$ and the bounds for $s_\pm$ give
$\int T(\omega,\omega)\,\myd V\le Ce$. Also $|\omega|\le C(n)$
and $\int|\nabla\omega|^2\,\myd V\le Ce$ by the product rule.
Apply \eqref{ya:replacement} on $B_{c_*r_0}$ to obtain $v$ on
$B_{c_2}$ with $c_2=c_*^2r_0/4$. Here $\myd^*\omega=0$ since
the exterior product defining $\omega$ is closed, so in the
Dirichlet argument $\myd v-\omega$ is orthogonal to
$\myd(\varphi-v)$. The identities
$$
 \ip{\omega}{\myd f^j}=0,\qquad |\omega|^2=\det \Gr(f)
$$
and the uniform gradient bounds give
$$
 |\Gr((f,v))-I_n|\le C\big(|\Gr(f)-I_{n-1}|+|\myd v-\omega|\big).
$$
Thus $\nu_{(f,v)}(B_{c_2})$ and the integral of the squared Gram
error there are bounded by $C(n,a,C_L)e$.

Fix $a=\max\{100\sqrt k,80/c_2\}$ and hence $L=100a$.
Returning to the original units multiplies the functions by $a$,
the Bochner mass of the completed tuple by $a^{n-2}$ and the squared Gram error integral by
$a^n$. Undoing the translations of $f$ preserves all these
estimates. Since $ac_2\ge80$, restriction to $B_{40}(y)$ gives
\eqref{ya:complete-output}.
\end{proof}

\section{Choosing the ball and the measure}\label{ya:selection}

We begin the proof of Theorem~\ref{ya:linear}. Suppose that it fails. We can find a sequence with $\eps_i\downarrow0$, $E(F_i)\to0$ and
$\int_{B_1}S\,\myd V/E(F_i)\to\infty$. A map of zero energy would give $T=0$ since its gradients form an orthonormal basis. By increasing each lower bound parameter by a sufficiently small amount we may suppose $\lambda_i>0$. We suppress the index of the sequence. In particular $o(1)$ below refers to this sequence.

For every $B_s(q)$ meeting the original $B_1(p)$ with $0<s\leq1$ define
\notationanchor{ya-ratio}$$
 e(q,s)=\inf_f E_{q,s}(f),\qquad
 D_*=\sup_{q,s}\frac{\int_{B_s(q)\cap B_1(p)} S\,\myd V}{s^k e(q,s)} .
$$
Here $f$ ranges over harmonic maps $B_{10s}(q)\to\R^n$. We have
$\lambda s^2\leq e(q,s)$ and $\sup_{q,s}e(q,s)=o(1)$. For the second assertion take any sequence of such balls. In units of $s$ all fixed balls about $q$ converge to Euclidean balls. For $s$ bounded below this follows by restriction, and for $s\to0$ by volume convergence on the original balls, Bishop--Gromov comparison and almost rigidity of Euclidean volume. Harmonic splitting maps on the rescaled $B_{20}$ then have uniformly bounded gradients and Gram error tending to zero in $L^2$ by \cite[Theorem~4.11]{CJN}. For each component $u$,
\begin{equation}\label{ya:bochner}
 \tfrac12\Delta|\myd u|^2\,\myd V
 =\myd\nu_u-\lambda|\myd u|^2\,\myd V
\end{equation}
in the current units. Testing with a nonnegative cutoff equal to one on $B_{10}$, supported in $B_{20}$ and of bounded Laplacian gives $\nu_u(B_{10})=o(1)$, since we can subtract one from $|\myd u|^2$ when integrating against the Laplacian of the cutoff. This proves the uniform assertion.

For each manifold $D_*<\infty$ by boundedness of $S$ on the original closed unit ball, volume comparison, and $s^ke(q,s)\geq\lambda s^n$. But $D_*\to\infty$ by the choice of the counterexamples. Choose $q,s$ realizing at least half the supremum and $F$ of energy at most $2e(q,s)$. Take $s$ as length unit and $q$ as the new $p$, rescaling the functions and the lower bound as above. Divide the original measure $\mathbf 1_{B_s(q)\cap B_1(p_{\rm old})}S_{\rm old}\,\myd V_{\rm old}$ by $D_*s^k$ and call the resulting measure $\mu$. Write $E=E(F)$ and $m=\mu(M)$. We have
\begin{equation}\label{ya:mass}
 \frac E4\leq m\leq E=o(1),\qquad
 \mu\leq D_*^{-1}S\,\myd V,\qquad \mu(M\setminus B_1)=0 .
\end{equation}
\notationanchor{ya-density}Moreover, for every harmonic $n$-tuple $f$ on $B_{10t}(x)$ with $0<t\leq1$,
\begin{equation}\label{ya:variation}
 \mu(B_t(x))\leq t^k E_{x,t}(f),\qquad
 \Theta_\mu:=\sup_{x\in M,\,t>0}t^{-k}\mu(B_t(x))=o(1).
\end{equation}
Indeed, any ball of positive mass meets the original unit ball and has original radius $st\leq1$ when $t\leq1$. Apply the definition of $D_*$ and the uniform estimate for the infima. For $t>1$ use $m$.

Write $G=\Gr(F)$ and $\nu_0=\nu_F|_{B_3}$. By Lemmas~\ref{ya:coordinates} and~\ref{ya:weighted},
\begin{equation}\label{ya:weighted-start}
 G\leq(1+o(1))I\ \text{on }B_5,\qquad
 \int w_k\,\myd\mu\leq C E/D_*=o(m).
\end{equation}
The rest of the local argument will contradict the second inequality.

\section{Potentials and oscillation of the Gram matrix}

\notationanchor{ya-cells}Fix $L>40$ from Lemma~\ref{ya:complete}, and choose $0<r_*<1/(100L)$. Put $r_j=2^{-j}r_*$, $j\geq0$. At each level choose a maximal $r_j$-separated subset of $\cb_1$ (pairwise distances at least $r_j$) and partition $\cb_1$ into Borel cells $Q$ by assigning each point to a nearest center, resolving ties in a fixed order. Write $Q_j(x)$ for the cell of $x$. With $y_Q$ its center and $r=r_j$, set
$$
 B_Q=B_r(y_Q),\qquad D_Q=4B_Q,\qquad V_Q=LB_Q,\qquad
 \theta_Q=r^{-k}\mu(D_Q).
$$
Dilation of a ball retains its center. Fixed multiples of the balls at any one level have bounded overlap. We allow constants to depend on the fixed $L,r_*$. We have $Q\subset B_Q$ and $\theta_Q\leq4^k\Theta_\mu$. If $Q$ at level $i$ intersects $Q'$ at level $j>i$, then $V_{Q'}\subset V_Q$ since $r_i+(1+L)r_j\leq Lr_i$. We will sum over all levels and cells unless indicated otherwise.

\notationanchor{ya-meanosc}For a scalar or matrix field $Y$ let $\Omega_Q(Y)$ denote the sum, for $B=B_Q,4B_Q$, of $\avg_B|Y-\avg_B Y|$.

		\begin{lem}\label{ya:potential}
The following estimates hold with constants independent of the sequence index.
\begin{equation}\label{ya:potential-sum}
 \sup_{x\in B_4}\int d(x,z)^{-k}\,\myd\nu_0(z)\leq C,\qquad
 \sum_Q \theta_Q\nu_0(V_Q)\leq Cm .
\end{equation}
For $x\in Q$ at level $j$,
\begin{equation}\label{ya:gram-est}
 \begin{aligned}
 \avg_{B_Q}|G-I|&\leq C\sqrt E+
 C\int(d(x,z)+r_j)^{-k}\,\myd\nu_0(z),\\
 \sum_Q\mu(Q)\Omega_Q(G)&\leq Cm .
 \end{aligned}
\end{equation}
The first line also holds with $r_j=0$ and the point value at $x$. Finally, if $Y$ is smooth on $8B_Q$ and $|\Delta Y|\myd V\leq\sigma$ there, then, for $Q$ at level $i$, $x\in Q$ and $Q'=Q_j(x)$ with $j>i$,
\begin{equation}\label{ya:compare}
 |\avg_{B_Q}Y-\avg_{B_{Q'}}Y|
 \leq C\Omega_Q(Y)+C\int_{4B_Q}(d(x,z)+r_j)^{-k}\,\myd\sigma(z).
\end{equation}
At level $\infty$ take $r_\infty=0$ and use $Y(x)$ for the second average.
		\end{lem}

		\begin{proof}
Let $\mathcal K(x,z)=\int_0^1p_t(x,z)\,\myd t$. For $x,z\in B_R(p)$ with constants depending on fixed $R$, writing $d=d(x,z)>0$, we have
$$
 c d^{-k}\leq\mathcal K(x,z)\leq C d^{-k},\quad
 |\nabla_x\mathcal K(x,z)|\leq C d^{-k-1},\quad
 \Delta_x\mathcal K=p_1(\cdot,z)-\delta_z .
$$
The Laplacian identity holds in distributions, including across the diagonal. These estimates and the identity follow by integration of the heat kernel bounds in \cite[Theorem~4.13(1)--(2)]{CJN} and the heat equation. The same estimates hold in units of any radius $r_j$ on fixed balls around the centers, by the uniform volume bounds at all these scales.

For a unit vector $a$ put $q=a^t(G-I)a$ and $u=a\cdot F$. We have $|q|\leq C$ on $B_5$, $\|q\|_2+\|\myd q\|_2\leq C\sqrt E$ there and $\Delta q\,\myd V=2\myd\nu_u-2\lambda(q+1)\myd V$. For $x\in B_4$ use a cutoff $\chi$ equal to one on $B_{1/4}(x)$ and supported in $B_{1/2}(x)$ with bounded gradient. Integration by parts in $z$ gives
$$
 \begin{aligned}
 \int\chi\mathcal K\Delta q\,\myd V
 &=-q(x)+\int\chi p_1 q\,\myd V\\
 &\quad+\int\big(q\ip{\myd\chi}{\myd\mathcal K}
              -\mathcal K\ip{\myd\chi}{\myd q}\big)\,\myd V .
 \end{aligned}
$$
The right side is uniformly bounded. Both the kernel and its first derivative are locally integrable. Positivity controls the potential of $\nu_u$ on $B_{1/4}(x)$, and its total mass controls the rest. Sum over the coordinate vectors to obtain the first bound in \eqref{ya:potential-sum}. For the second, integrate in $x\in D_Q$, $z\in V_Q$. Each pair occurs a bounded number of times per level and only when $d(x,z)\leq(L+4)r_j$. The sum of $r_j^{-k}$ on those levels is bounded by $Cd(x,z)^{-k}$.

Now take $\chi=1$ on $B_{5/2}$ supported in $B_3$ and write
$$
 q(x)=-2\int\mathcal K(x,z)\chi(z)\,\myd\nu_u(z)+H(x).
$$
Local integrability gives $\|H\|_{L^1(B_{5/2})}\leq C\sqrt E$. In $B_{5/2}$,
$\Delta H=2\int p_1(\cdot,z)\chi(z)\,\myd\nu_u(z)-2\lambda(q+1)$,
initially in distributions. Interior elliptic regularity gives smoothness of $H$, and $|\Delta H|\leq CE$. Consequently $\sup_{B_2}(|H|+|\myd H|)\leq C\sqrt E$. For the interior bound one can add the potential $\mathcal K*(\chi_1\Delta H)$ with an interior cutoff $\chi_1$ equal to one near $B_2$. This term and its gradient are bounded by $CE$. The new Laplacian is a time-one heat smoothing with value and gradient bounded by $CE$. The mean value inequality bounds the new function. Caccioppoli's inequality then bounds the integral of its gradient squared by $CE$, and Bochner's formula and the mean value inequality bound the gradient on $B_2$.

Average the representation over $B_Q$ and $4B_Q$. For $d(x,z)\leq 16r_j$, the mean of the kernel is at most $Cr_j^{-k}$ by volume comparison and $\int_{B_t(z)} d(\cdot,z)^{-k}\myd V\leq Ct^2$. For larger distances its mean is at most $Cd(x,z)^{-k}$ and its oscillation is at most $Cr_j d(x,z)^{-k-1}$. Summing the near and far oscillations at a fixed pair $x,z$ costs at most $Cd(x,z)^{-k}$. The contribution from $H$ is at most $C\sum_jr_j\sqrt E$. Integration in $x$ against $\mu$ and polarization give \eqref{ya:gram-est}.

For \eqref{ya:compare} take the parent radius as unit and subtract $\avg_{4B_Q}Y$. Represent the new function as minus the potential of its Laplacian cut off in $4B_Q$ and equal to the full source on $3B_Q$, plus a remainder. The remainder has $L^1$ norm on $4B_Q$ bounded by $C(\Omega_Q(Y)+\sigma(4B_Q))$ in these units, and its Laplacian on $3B_Q$ is bounded by $C\sigma(4B_Q)$. The mean value inequality bounds it on $2B_Q$, which contains both averaging balls. The kernel bound for either average is $C(d(x,z)+r_j)^{-k}$ in the original units, since the scaled Laplacian measure carries the factor $r_i^{-k}$ for parent radius $r_i$. This also absorbs the mass term from the remainder. Taking the point value gives the last assertion.
		\end{proof}

\section{Choosing the directions of projection}

Choose $\delta\downarrow0$ sufficiently slowly along our sequence so that $\lambda\leq(n-1)\delta^2$ and $\vol B_t(p)\geq c(n)t^n$ for $0<t\leq\delta^{-1}$. This is possible by volume convergence on fixed balls and comparison at smaller radii. Use one cutoff and one entropy with base point $p$ throughout. Put
\notationanchor{ya-drop}$$
 D_r(z)=\mathcal W_{r^2}(z)-\mathcal W_{2r^2}(z),\qquad
 P_Q=\frac{1}{\mu(D_Q)}\int_{D_Q}D_{r_j}(z)\,\myd\mu(z)
$$
when $\mu(D_Q)>0$. Cells of zero $D_Q$-mass can be discarded in integrals with respect to $\mu$. By disjointness of the time intervals and \eqref{ya:dissipation},
\begin{equation}\label{ya:small-drops}
 D_{r_j}(z)\geq0,\qquad \sup_{z\in B_2}\sum_{j\geq0}D_{r_j}(z)
 \leq\sup_{z\in B_2}(-\mathcal W_1(z))=o(1).
\end{equation}
The convergence is uniform since any sequence of centers in $B_2$ still gives a pointed Euclidean limit.

For $z\in D_Q$ use Lemma~\ref{ya:cone} at scale $r_j$ with $A=20L$. Its geometric hypotheses hold uniformly for large sequence indices. In units of $r_j$ we get on $B_{10L}(y_Q)$ a solution $h_z$ of $\Delta h_z=2n$ with integral error at most $C_LD_{r_j}(z)$ and $h_z=d_z^2+o(1)$ uniformly there. All statements about Euclidean limits at these scales are uniform by the rescaling argument of Section~\ref{ya:selection}.

Fix $0<\xi<1/10$. Choose Borel Euclidean approximations from the scaled balls $B_{10L}(y_Q)$ into $B_{10L}(0^n)$ taking center to center, with distortion and density errors tending uniformly to zero. They can be obtained from finite nets by nearest point assignment. Call a cell \emph{concentrated} if at least half of $\mu(D_Q)$ is carried by points of $D_Q$ mapped at distance strictly less than $\xi$ from a single affine $(k-1)$-plane in these units. Among cells with $\mu(D_Q)>0$, denote the concentrated ones by $\mathcal B_\xi$ and the rest by $\mathcal D_\xi$.

		\begin{lem}\label{ya:projection}
For each $Q\in\mathcal D_\xi$ there is a harmonic map $\psi_Q$ with $k$ components on $V_Q$ such that, in the original units,
\begin{equation}\label{ya:psi}
 \avg_{B_Q}\Gr(\psi_Q)=I_k,\qquad
 |\myd\psi_Q|\leq C(n)\ \text{on }V_Q,\qquad
 \nu_{\psi_Q}(V_Q)\leq C_\xi r_j^k P_Q .
\end{equation}
In the Hilbert space of one-forms with squared norm
$\|\alpha\|_Q^2=\avg_{B_Q}|\alpha|^2$, let $\Pi_Q$ project orthogonally onto the span of $\myd\psi_Q^1,\ldots,\myd\psi_Q^k$. Put
\notationanchor{ya-bq}$$
 b_Q=\nu_{\psi_Q}(V_Q)+r_j^kP_Q+\lambda r_j^n,\qquad
 N_Q=\nu_0(V_Q)+\lambda r_j^n ,
$$
where $N_Q$ is defined on all cells. If $v$ is harmonic on $V_Q$ and $\|\myd v\|_Q\leq C_0$, then
\begin{equation}\label{ya:transverse}
 \mu(D_Q)\|(I-\Pi_Q)\myd v\|_Q^2\leq C\big(\nu_v(V_Q)+b_Q\big).
\end{equation}
Here $C$ depends on $n,L,C_0$ and is independent of $\xi$ for all sufficiently large sequence indices at fixed $\xi$.
		\end{lem}

		\begin{proof}
In units of $r_j$, the points in $D_Q$ with $D_{r_j}(z)\leq2P_Q$ carry at least half the mass, also when $P_Q=0$. Select $z_0,\ldots,z_k$ successively among them, requiring after the first step distance at least $\xi$ from the affine span of the preceding images. If selection stopped, a $(k-1)$-plane extending that span would contradict the definition of $\mathcal D_\xi$.

For fixed $\xi$ let the cell, level and selected points vary along any sequence. Pass to a subsequence on which their finitely many Euclidean coordinates converge. A failure of uniformity would persist along such a subsequence. The differences $h_{z_a}-h_{z_0}$ are harmonic and have affine limits with independent gradients $2(z_0^\infty-z_a^\infty)$ in Euclidean coordinates given by the approximations. Their average Gram matrix on $B_1(y_Q)$ has inverse bounded in terms of $\xi,n$. This follows from interior convergence of gradient pairings as in the proof of Lemma~\ref{ya:coordinates}, since the separation and the upper bound on the lengths give a positive lower bound on the least singular value by Gram--Schmidt. Multiply the tuple by the inverse square root of this matrix. Its limit has orthonormal rows. Thus on $B_{2L}$ its mean squared gradient is bounded independently of $\xi$ for all sufficiently large indices, and the interior gradient bound gives the middle assertion of \eqref{ya:psi}. Differences cancel $2g$ in the Hessians. Positivity of $T$ and \eqref{ya:heat-h} give the asserted bound for $\nu_{\psi_Q}$ after restoring the scale, including multiplication of the functions by $r_j$.

For the last assertion return to the original units. Write
$\myd\ell=(I-\Pi_Q)\myd v$ and $a_Q=\|\myd\ell\|_Q$. The projection has constant coefficients with norm at most $C_0$, so $\ell$ is harmonic and $\nu_\ell\leq C(\nu_v+\nu_{\psi_Q})$. If $a_Q=0$ or $D:=\nu_v(V_Q)+b_Q\geq\mu(D_Q)a_Q^2$, the conclusion follows. Otherwise
$$
 r_j^{-k}(\nu_{\psi_Q}+a_Q^{-2}\nu_\ell)(V_Q)
 \leq C(1+a_Q^{-2})r_j^{-k}D
 \leq C(1+C_0^2)4^k\Theta_\mu=o(1).
$$
The $n-1$ functions $(\psi_Q,\ell/a_Q)$ have mean Gram matrix $I_{n-1}$ on $B_Q$. Use the scale $r_j$ and any of the chosen $z$ in Lemma~\ref{ya:complete}, taking $h=h_z$ and $p_z=D_{r_j}(z)$. The resulting $n$ functions on $B_{40}(y_Q)$ in these units are admissible for \eqref{ya:variation} at radius $4r_j$. Scaling by the additional factor four changes the constants only by fixed factors. We get
$$
 \mu(D_Q)\leq C\big(\nu_{\psi_Q}(V_Q)+a_Q^{-2}\nu_\ell(V_Q)
                       +r_j^k P_Q+\lambda r_j^n\big).
$$
Multiplication by $a_Q^2$ proves \eqref{ya:transverse}. The factor $C_\xi$ of \eqref{ya:psi} was not used in this application of the completion lemma.
		\end{proof}

Use $o_\xi(m)$ to mean a quantity whose ratio to $m$ tends to zero at fixed $\xi$. Bounded overlap at each level gives
\begin{equation}\label{ya:costs}
 \sum_{Q\in\mathcal D_\xi}\theta_Q b_Q=o_\xi(m),\qquad
 \sum_Q \theta_Q N_Q\leq Cm .
\end{equation}
Indeed $\theta_Q r_j^k P_Q=\int_{D_Q}D_{r_j}\,\myd\mu$. Sum using \eqref{ya:small-drops}, \eqref{ya:psi} and \eqref{ya:potential-sum}. The shift contributes at most $C\lambda m\sum_jr_j^2=o(m)$ to either sum.

\section{Summation on balls concentrated near a plane}
We next estimate the part of the second sum in \eqref{ya:costs} on $\mathcal B_\xi$. The two measures can give very different masses to the same ball. We compare their distributions within that ball by refining a finite partition.

		\begin{lem}\label{ya:tree}
For fixed $\xi$ and sufficiently large sequence indices,
\begin{equation}\label{ya:treebound}
 \sum_{Q\in\mathcal B_\xi}\theta_Q\nu_0(V_Q)
 \leq C_Lm\left(\sqrt{\xi}+(1+|\log\xi|)\sqrt{\Theta_\mu E/m}\right).
\end{equation}
In particular, writing $B_\xi=\sum_{Q\in\mathcal B_\xi} \theta_Q N_Q$, we have
$\lim_{\xi\downarrow0}\limsup_{i\to\infty}B_\xi/m=0$, where $i$ is the index of the sequence of manifolds.
		\end{lem}

		\begin{proof}
First sum over $j\leq J$ only. Separate the levels according to $j$ modulo four. At each level color the centers with at most $C_L$ colors so that centers of the same color are at least $\rho_j=16Lr_j$ apart. This is possible by bounded packing of $r_j$-separated points. Fix a residue class and a color. Extend the centers of that color at each of its levels to a maximal $\rho_j$-separated net of $B_3$. Let $\ell$ be the smallest positive integer with $\rho_{j+4\ell}\leq\xi r_j$, independent of $j$. Add $\ell$ finer levels of nets beyond the last level in the residue class.

Partition $B_3$ at the finest level by nearest points. Assign each net point to a nearest point of the preceding coarser net. Use fixed tie breaking. These assignments give nested Borel partitions with blocks $R_y$ indexed by net points at each level. We have
$$
 B_{\rho_j/4}(y)\cap B_3\subset R_y\subset B_{2\rho_j}(y).
$$
The right inclusion follows by summing the distances to successive representatives. The representative at the next finer level is at distance at most $\sum_{l\geq1}16^{-l}\rho_j=\rho_j/15$ from the point being assigned. For points in the smaller ball its unique nearest parent is therefore $y$. At the finest level the inclusions hold directly.

For a selected $Q$ put $R=R_{y_Q}$. Both $D_Q$ and $V_Q$ lie in $R$. Let $A$ run through its descendants $\ell$ generations later. A subset $Z_Q\subset D_Q$ of mass at least $\mu(D_Q)/2$ maps into the $\xi$-neighborhood of a $(k-1)$-plane in units of $r_j$. Take the sequence index large enough that all approximation errors in these units are less than $\xi$. The relevant portion of the plane is in a bounded ball. Cover it by $C\xi^{1-k}$ balls of radius $\xi$ and pull back the enlarged balls. Thus $Z_Q$ is covered by $C\xi^{1-k}$ balls of radius $C\xi r_j$. Each meets only a bounded number of descendants since their net spacing lies in $(\xi r_j/16,\xi r_j]$ and each lies within twice the spacing of its representative. At most $N=C\xi^{1-k}$ descendants meet $Z_Q$.

For $\mu(R)\nu_0(R)>0$ put
\notationanchor{ya-affinity}$$
 p_A=\frac{\mu(A)}{\mu(R)},\quad q_A=\frac{\nu_0(A)}{\nu_0(R)},\quad
 h_R=1-\sum_A\sqrt{p_Aq_A}
     =\tfrac12\sum_A(\sqrt{p_A}-\sqrt{q_A})^2.
$$
For a zero product set $h_R=0$ and omit that block from the divisions, since the contribution and all descendant products then vanish. Summing $p_A\leq(\sqrt{p_A}-\sqrt{q_A})^2+2\sqrt{p_Aq_A}$ on the descendants meeting $Z_Q$ gives
$$
 \frac{\mu(D_Q)}{\mu(R)}
 \leq 4h_R+4\left(N\sum_A p_A q_A\right)^{1/2}.
$$
Set
$$
 U_R=\frac{\mu(R)\nu_0(R)}{r_j^k},\qquad
 W_R=\sum_A\frac{\mu(A)\nu_0(A)}{(\xi r_j)^k}.
$$
Multiplying by $U_R$ and using $N\xi^k\leq C\xi$ gives
\begin{equation}\label{ya:tree-one}
 \theta_Q\nu_0(V_Q)\leq 4U_Rh_R+C\sqrt{\xi U_RW_R}.
\end{equation}

Each selected block occurs at most once at its level. By \eqref{ya:potential-sum} and the diameter bounds,
$\sum_R U_R+\sum_R W_R\leq C_Lm$. Indeed, for a pair of points $x,z$ only levels with $d(x,z)\leq C_Lr_j$ occur in the first sum. The sum of $r_j^{-k}$ on these levels is bounded by $C_Ld(x,z)^{-k}$. The second uses the same estimate at radii $\xi r_j$, since the descendants at a given level are disjoint. This treats the second term of \eqref{ya:tree-one} by Cauchy--Schwarz.

By \eqref{ya:variation} and \eqref{ya:potential-sum}, $\mu(R)\leq C_L\Theta_\mu r_j^k$ and $\nu_0(R)\leq C_Lr_j^k$. Thus
$$
 U_R\leq C_L\sqrt{\Theta_\mu}\sqrt{\mu(R)\nu_0(R)},\qquad
 \sqrt{\mu(R)\nu_0(R)}\,h_R
 =\sqrt{\mu(R)\nu_0(R)}-\sum_A\sqrt{\mu(A)\nu_0(A)} .
$$
The difference is nonnegative. Include all blocks at the levels up to $J$ and sum the differences. Intermediate levels cancel, leaving at most the first $\ell$ levels, each bounded by $\sqrt{mE}$ by Cauchy--Schwarz. Since $\ell\leq C_L(1+|\log\xi|)$ we obtain \eqref{ya:treebound} after summing over the finitely many colors and residue classes and letting $J\to\infty$. The final assertion follows from \eqref{ya:mass}, \eqref{ya:variation} and the estimate for the shift after \eqref{ya:costs}.
		\end{proof}

\section{Choosing radii by the mass of the smaller balls}
\notationanchor{ya-marks}Fix $0<\eta<1$. Take the sequence index large enough that $4^k\Theta_\mu\leq\eta/2$ and $m r_*^{-k}\leq\eta$. For $x\in\cb_1$ put $\theta_j(x)=\theta_{Q_j(x)}$. Mark level $j$ at $x$ with probability $\theta_j(x)/\eta$, independently in $j$. For instance use independent uniform variables on $[0,1]$, one at each level, and compare the same variable to the thresholds at all points of that level. Only independence at a fixed $x$ is needed. Mark also the root $Q_{-1}=\cb_1$ with probability one, and put $V_{Q_{-1}}=B_3$.

For a cell $Q$ of level $i$, including the root, and $x\in Q$, write $\mathsf J$ for the first marked level strictly after $i$, with $\mathsf J=\infty$ if there is none. Use $\mathbb P_i^x,\mathbb E_i^x$ for the probability and expectation over these later levels. For $j>i$,
\begin{equation}\label{ya:survival}
 \mathbb P_i^x(\mathsf J\geq j)=\prod_{i<l<j}(1-\theta_l(x)/\eta),\qquad
 \mathbb P_i^x(\mathsf J=j)=\frac{\theta_j(x)}{\eta}\mathbb P_i^x(\mathsf J\geq j).
\end{equation}

		\begin{lem}\label{ya:stop}
With $r_\infty=0$ one has
\begin{equation}\label{ya:stop-potential}
 \sup_{z\in V_Q}\int_Q\mathbb E_i^x\big[(d(x,z)+r_{\mathsf J})^{-k}\big]\,\myd\mu(x)
 \leq C\eta .
\end{equation}
Consequently every finite positive measure $\sigma$ satisfies
\begin{equation}\label{ya:stop-measure}
 \int_Q\mathbb E_i^x\left[
 \mathbf 1_{\{\mathsf J<\infty\}}\frac{\sigma(V_{Q_{\mathsf J}(x)})}{\mu(D_{Q_{\mathsf J}(x)})}
 \right]\myd\mu(x)\leq C_L\sigma(V_Q).
\end{equation}
Terms with zero denominator or $\mathsf J=\infty$ in \eqref{ya:stop-measure} are taken to be zero.
		\end{lem}

		\begin{proof}
Fix $z\in V_Q$. For $j>i$ put $b_j=r_j^{-k}\mu(B_{2r_j}(z))$ and $P_j=\exp(-\sum_{i<l<j}b_l/\eta)$. When $d(x,z)<r_j$, for each $i<l<j$ one has $B_{2r_l}(z)\subset D_{Q_l(x)}$. Thus $\mathbb P_i^x(\mathsf J\geq j)\leq P_j$. As $b_j/\eta\leq1$,
$$
 \sum_{j>i} b_jP_j\leq 2\eta\sum_{j>i}(P_j-P_{j+1})\leq2\eta .
$$
For $d=d(x,z)$ use the geometric series bound
$$
 (d+r_{\mathsf J})^{-k}\leq C r_{i+1}^{-k}
       +C\sum_{i<j\leq \mathsf J}r_j^{-k}\mathbf 1_{\{d<r_j\}} .
$$
The first term integrates to at most $C\eta$ by the bound for $\theta_Q$, or by $m r_*^{-k}\leq\eta$ at the root. Taking expectations and integrating the sum gives at most $C\sum b_jP_j$. This proves \eqref{ya:stop-potential}.

For \eqref{ya:stop-measure}, expand $\sigma(V_{Q_j(x)})$ as an integral in $z$ and use \eqref{ya:survival}. The factor $\mu(D_{Q_j(x)})$ cancels. When $z\in V_{Q_j(x)}$, we have $z\in V_Q$ and $d(x,z)\leq(L+1)r_j$. For every value of $\mathsf J$,
$$
 \sum_{i<j\leq \mathsf J}r_j^{-k}\mathbf 1_{\{d(x,z)\leq(L+1)r_j\}}
 \leq C_L(d(x,z)+r_{\mathsf J})^{-k}.
$$
Hence by Tonelli's theorem the left side of \eqref{ya:stop-measure} is bounded by
$$
 \frac{C_L}{\eta}\int_{V_Q}\int_Q
 \mathbb E_i^x\big[(d(x,z)+r_{\mathsf J})^{-k}\big]\,\myd\mu(x)\,\myd\sigma(z).
$$
Apply \eqref{ya:stop-potential}. Both series bounds for $\mathsf J=\infty$ hold in the extended nonnegative reals.
		\end{proof}

\section{Variation of the projected gradients}
\notationanchor{ya-X}For $Q\in\mathcal D_\xi$ extend the projection $\Pi_Q$ componentwise and use the sum of squared norms for tuples. Define
$$
 \begin{aligned}
 X_Q&=\|\Pi_Q\myd F\|_Q^2,\qquad
 (A_Q)_{la}=\avg_{B_Q}\ip{\myd F^l}{\myd\psi_Q^a},\\
 R_Q&=F-A_Q\psi_Q,\qquad
 d_Q=\|\myd R_Q\|_Q^2,\qquad Y_Q=\tr G-|\myd R_Q|^2 .
 \end{aligned}
$$
Then $|A_Q|\leq C$ and $\avg_{B_Q}Y_Q=X_Q$. For $Q\in\mathcal B_\xi$ choose an orthogonal projection $P$ in $\R^n$ onto $k$ leading eigendirections of $\avg_{B_Q}G$ and put $Y_Q=\tr(PG)$ and $X_Q=\avg_{B_Q}Y_Q$. Define the terminal value
$$
 X_\infty(x)=\sum_{a=1}^k \sigma_a(\myd F(x))^2 .
$$
All the $X$'s lie in $[0,k+o(1)]$ by \eqref{ya:weighted-start}. Indeed, for any $n$ vectors in a Hilbert space the sum of their squared projections onto a subspace of dimension at most $k$ is bounded by the sum of the top $k$ eigenvalues of their Gram matrix. Apply the singular value decomposition to the map taking the coordinate vectors to the given vectors. For the projection $P$ the squares of the projected norms sum to $\sum_j\sigma_j^2\|Pu_j\|^2$, with $\sigma_j$ the nonzero singular values and $u_j$ the corresponding left singular vectors. The weights lie in $[0,1]$ and sum to at most $k$.

\subsection{Estimates on a single cell}

On $\mathcal D_\xi$, \eqref{ya:transverse} yields
\begin{equation}\label{ya:residual}
 \mu(D_Q)d_Q\leq C(N_Q+b_Q).
\end{equation}
For a measure $\sigma_Q$ dominating $|\Delta Y_Q|\myd V$ on $8B_Q$ we can arrange
\begin{equation}\label{ya:sigma}
 \sigma_Q(V_Q)\leq
 \begin{cases}
 C\big(\sqrt{N_Q b_Q}+b_Q\big),& Q\in\mathcal D_\xi,\\
 C N_Q,& Q\in\mathcal B_\xi .
 \end{cases}
\end{equation}
In the first case expand
$Y_Q=2\ip{\myd F}{A_Q\myd\psi_Q}-|A_Q\myd\psi_Q|^2$.
The polarized Bochner formula for harmonic $u,v$ gives
$$
 \Delta\ip{\myd u}{\myd v}
 =2\ip{\hess u}{\hess v}+2T(\nabla u,\nabla v)
       -2\lambda\ip{\myd u}{\myd v}.
$$
The first two terms together are bounded by twice the geometric mean of the two Bochner densities. Use the gradient bounds for the last term. Thus if $f_0,g_Q$ are the densities of $\nu_0,\nu_{\psi_Q}$ we may take $C(\sqrt{f_0 g_Q}+g_Q+\lambda)\,\myd V$ on $V_Q$. In the second case use $C(\nu_0+\lambda\,\myd V)|_{V_Q}$. In particular \eqref{ya:costs} gives
\begin{equation}\label{ya:sigma-sum}
 \sum_{\mathcal D_\xi} \theta_Q\sigma_Q(V_Q)=o_\xi(m),\qquad
 \sum_{\mathcal B_\xi} \theta_Q\sigma_Q(V_Q)\leq CB_\xi .
\end{equation}

We also claim
\begin{equation}\label{ya:osc-sum}
 \sum_Q \theta_Q\mu(Q)\Omega_Q(Y_Q)=o_\xi(m).
\end{equation}
All terms linear in $G$ have bounded coefficients and contribute at most $C\Theta_\mu m$ by \eqref{ya:gram-est}. For the remaining term on $\mathcal D_\xi$ put $e_Q=(N_Q+b_Q)/r_j^k$. The normalized $L^2$ deviation of $|\myd R_Q|$ from its mean on $4B_Q$ is bounded by $C\sqrt{e_Q}$ by Poincar\'e, since $|\myd|\myd R_Q||\leq|\hess R_Q|$ almost everywhere. The same estimate holds on $B_Q$. Comparison of volumes shows that the root mean square on $4B_Q$ is at most $C(\sqrt{d_Q}+\sqrt{e_Q})$. Applying Cauchy--Schwarz to the difference of two squares yields
$$
 \Omega_Q(|\myd R_Q|^2)\leq C\big(\sqrt{d_Q e_Q}+e_Q\big).
$$
By \eqref{ya:residual}, \eqref{ya:costs} and $\mu(Q)\leq C\Theta_\mu r_j^k$ we have
$$
 \sum_{\mathcal D_\xi}\theta_Q\mu(Q)d_Q\leq Cm,\qquad
 \sum_{\mathcal D_\xi}\theta_Q\mu(Q)e_Q\leq C\Theta_\mu m .
$$
Another application of Cauchy--Schwarz proves \eqref{ya:osc-sum}.

\subsection{Passing to the next marked level}
For a marked cell $Q$ of level $i\geq0$ on the path of $x$ write $Q'=Q_{\mathsf J}(x)$, with the point convention at $\infty$. We call a finite $Q^\prime$ the child along this path. The common point $x$ gives $V_{Q^\prime}\subset V_Q$ without requiring inclusion of the cells. We estimate the positive part of
\begin{equation}\label{ya:change}
 X_Q-X_{Q'}=
 (\avg_{B_Q}Y_Q-\avg_{B_{Q'}}Y_Q)
 +(\avg_{B_{Q'}}Y_Q-X_{Q'}).
\end{equation}
By \eqref{ya:compare} and \eqref{ya:stop-potential}, the integral over $Q$ of the expected absolute value of the first difference is at most
$$
 C\mu(Q)\Omega_Q(Y_Q)+C\eta\,\sigma_Q(V_Q).
$$
Multiply by the probability $\theta_Q/\eta$ of marking $Q$ and sum. By \eqref{ya:sigma-sum} and \eqref{ya:osc-sum} this gives $CB_\xi+o_{\xi,\eta}(m)$.

The second difference is nonpositive when $Q'$ is concentrated or terminal. For a concentrated parent this follows by the maximality of the sum of the leading eigenvalues. For a parent in $\mathcal D_\xi$, the components of $A_Q\myd\psi_Q$ restricted to the child lie in a common subspace of dimension at most $k$. Best approximation in that subspace can only decrease the residual sum of squares. The same argument works in the cotangent space at a terminal point.

Suppose now $Q'\in\mathcal D_\xi$. When $Q$ also belongs to $\mathcal D_\xi$, put $\Pi=\Pi_{Q'}$, $Z=\myd F$, $U=A_Q\myd\psi_Q$, with the inner product on the child. By orthogonal decomposition,
$$
 \begin{aligned}
 \avg_{B_{Q'}}Y_Q-X_{Q'}
 &=-\|\Pi(Z-U)\|_{Q'}^2-\|(I-\Pi)U\|_{Q'}^2\\
 &\quad+2\ip{(I-\Pi)Z}{(I-\Pi)U}_{Q'}\\
 &\leq 2\|(I-\Pi)Z\|_{Q'}\|(I-\Pi)U\|_{Q'} .
 \end{aligned}
$$
Since $V_{Q'}\subset V_Q$, the components of both tuples are differentials of harmonic functions on $V_{Q'}$. Their norms are bounded independently of $\xi$ by \eqref{ya:weighted-start} and \eqref{ya:psi}. Applying \eqref{ya:transverse} to both gives the upper bound
\begin{equation}\label{ya:switch}
 C\frac{\sqrt{(N_{Q'}+b_{Q'})(\nu_{\psi_Q}(V_{Q'})+b_{Q'})}}
                {\mu(D_{Q'})}.
\end{equation}
If $Q\in\mathcal B_\xi$, use $Y_Q\leq\tr G$ and \eqref{ya:residual} on the child. The upper bound becomes
\begin{equation}\label{ya:switch-bad}
 C\frac{N_{Q'}+b_{Q'}}{\mu(D_{Q'})}.
\end{equation}

\subsection{Summing the changes}
For a nonnegative function $H(Q,Q')$ on pairs of finite cells let
$$
 \mathcal T(H)=\sum_{i\geq0}\sum_{Q\text{ at }i}
 \frac{\theta_Q}{\eta}\int_Q
 \mathbb E_i^x\big[\mathbf 1_{\{\mathsf J<\infty\}}H(Q,Q_{\mathsf J}(x))\big]\,\myd\mu(x).
$$
The integrand is defined to be zero when $\mathsf J=\infty$, and ratios with vanishing mass in the denominator are taken to be zero. We sum only over children in $\mathcal D_\xi$ when a summand uses $b_{Q'}$, assigning zero to other children. Each marked child on a fixed path has at most one immediately preceding marked cell. Thus
$$
 \mathcal T\left(\frac{b_{Q'}}{\mu(D_{Q'})}\right)
 \leq\sum_{Q'\in\mathcal D_\xi}\frac{\theta_{Q'}}{\eta}
                 \frac{\mu(Q')}{\mu(D_{Q'})}b_{Q'}
 =o_{\xi,\eta}(m).
$$
Write $\mathcal T_{\mathcal B}$ and $\mathcal T_{\mathcal D}$ for restrictions on the parent. With $\sigma=(\nu_0+\lambda\,\myd V)|_{B_3}$ the quantity $\sigma(V_{Q'})$ is comparable to $N_{Q'}$ by volume comparison. Hence \eqref{ya:stop-measure} gives
$$
 \mathcal T\left(\frac{N_{Q'}}{\mu(D_{Q'})}\right)\leq Cm/\eta,\qquad
 \mathcal T_{\mathcal B}\left(\frac{N_{Q'}}{\mu(D_{Q'})}\right)
 \leq CB_\xi/\eta .
$$
For each $Q\in\mathcal D_\xi$ apply the same estimate with $\sigma=\nu_{\psi_Q}|_{V_Q}$. Then
$$
 \mathcal T_{\mathcal D}\left(\frac{\nu_{\psi_Q}(V_{Q'})}{\mu(D_{Q'})}\right)
 \leq C\sum_{\mathcal D_\xi}(\theta_Q/\eta)b_Q=o_{\xi,\eta}(m).
$$
Cauchy--Schwarz for $\mathcal T_{\mathcal D}$ now sums \eqref{ya:switch}. Together with \eqref{ya:switch-bad} and the first difference in \eqref{ya:change}, this bounds the expected integral of the sum of all positive losses after the first marked level by
\begin{equation}\label{ya:loss}
 CB_\xi/\eta+o_{\xi,\eta}(m).
\end{equation}

\section{Proof of the local linear estimate}
Let $\mathsf J_0$ be the first mark after the root. If $\mathsf J_0=j<\infty$ and $Q=Q_j(x)\in\mathcal D_\xi$, then
$$
 \begin{aligned}
 X_Q
 &=\sum_{l,a}\left(\avg_{B_Q}\ip{\myd F^l}{\myd\psi_Q^a}\right)^2\\
 &\geq\avg_{B_Q}\sum_{l,a}\ip{\myd F^l}{\myd\psi_Q^a}^2
                  -C r_j^{-k}(N_Q+b_Q)\\
 &\geq k-C\avg_{B_Q}|G-I|-C r_j^{-k}(N_Q+b_Q).
 \end{aligned}
$$
For the first inequality use Poincar\'e on each pairing and the uniform gradient bounds to estimate its variance by the integral of the squared Hessians times $Cr_j^{2-n}$. For the second, the operators $\myd F^*\myd F$ and $G$ have the same eigenvalues, so $\sum_a|\myd F(\nabla\psi_Q^a)|^2\ge|\myd\psi_Q|^2-C|G-I|$ by the uniform gradient bound, and $\avg_{B_Q}\Gr(\psi_Q)=I_k$. If $Q\in\mathcal B_\xi$, the variational definition of $X_Q$ gives the last inequality without the energy term. The pointwise version holds when $\mathsf J_0=\infty$.

Apply \eqref{ya:gram-est} and \eqref{ya:stop-potential} at the root. After integration and expectation the Gram error costs at most
$C\sqrt E\,m+C\eta\nu_0(B_3)\leq o(m)+C'\eta m$. A first mark at $Q$ has probability at most $\theta_Q/\eta$ on $Q$. Thus the expected integral of the last term is bounded by
$$
 \frac C\eta\sum_{\mathcal D_\xi}
        \theta_Q\frac{\mu(Q)}{r_j^k}(N_Q+b_Q)
 \leq C\Theta_\mu m/\eta=o_{\xi,\eta}(m).
$$

On each fixed smooth manifold $\mu$ has bounded density, with a bound allowed to depend on the manifold. Therefore $\theta_j(x)\leq C(M)r_j^2$ and $\sum_j\theta_j(x)/\eta<\infty$. For each $x$ the first Borel--Cantelli lemma gives finitely many marks almost surely. Joint measurability then gives finiteness for almost every pair of point and sample. By Tonelli's theorem we may integrate the telescoping inequality from the first mark to $X_\infty$, using \eqref{ya:loss} for the positive losses. We obtain
$$
 \frac1m\int(k-X_\infty)\,\myd\mu
 \leq C\eta+\frac{C B_\xi}{\eta m}+o_{\xi,\eta}(1).
$$
The two displayed constants are independent of $\xi,\eta$. Take first the upper limit along the manifold sequence, then $\xi\downarrow0$ using Lemma~\ref{ya:tree}, and finally $\eta\downarrow0$. Since $X_\infty\leq k+o(1)$ uniformly, this proves $\int|k-X_\infty|\,\myd\mu=o(m)$. On the set $\sigma_k<1/2$ one has $X_\infty\leq(k-1)(1+o(1))+1/4$, so that set has mass $o(m)$. Elsewhere $w_k\geq2^{-k}$. Hence
$$
 2^{-k}(m-o(m))\leq\int w_k\,\myd\mu=o(m)
$$
by \eqref{ya:weighted-start}. This contradiction proves Theorem~\ref{ya:linear}.\hfill$\square$

\section{The integral over a neck}\label{ya:global}

We prove Theorem~\ref{ya:main} first for $n\ge3$, with $k=n-2$. The powers of the radii in the neck decomposition are precisely those in the scaling of the curvature integral. Inside a single neck the same packing bound is available at each scale. To sum over the scales we will use the linear dependence on the energy in Theorem~\ref{ya:linear}.

\subsection{A bound on almost Euclidean balls}

Write $T_g=\Ric_g+\kappa g$ and $S_g=\Scal_g+n\kappa$ when the lower bound is $-\kappa g$. Fix $v_*>0$. There are $H>20$, $\eps_{\rm flat}>0$ and $C<\infty$, depending only on $n,v_*$, with the following property. Assume $\kappa\ge0$, $\Ric_g\ge-\kappa g$, $\vol_g B_t(y)\ge v_*t^n$ and $\kappa t^2<\eps_{\rm flat}^2$. If in $t^{-2}g$ the pointed closed ball of radius $H$ about $y$ has Gromov--Hausdorff distance less than $\eps_{\rm flat}$ from the Euclidean ball of the same radius, then
\begin{equation}\label{ya:rough}
 \int_{B_t(y)} S_g\,\myd V_g\le Ct^k .
\end{equation}

If this fails, take $H\to\infty$, $\eps_{\rm flat}\to0$ and examples with $t^{-k}\int_{B_t(y)}S_g\,\myd V_g\to\infty$. After rescaling to $t=1$ the pointed limit is $\R^n$. By \cite[Theorem~4.11]{CJN} we have harmonic splitting maps $F$ on $B_{20}(y)$ with uniformly bounded gradients and $\Gr(F)\to I$ in $L^2$. Take $0\le\chi\le1$ supported in $B_{20}(y)$, equal to one on $B_{10}(y)$, with bounded Laplacian as in \cite[Theorem~4.12]{CJN}. Bochner's formula gives
$$
 \nu_F(B_{10}(y))
 \le \frac12\int (\tr \Gr(F)-n)\Delta\chi\,\myd V_g
      +\kappa\int\chi\,\tr \Gr(F)\,\myd V_g=o(1).
$$
Thus $E(F)\to0$ and Theorem~\ref{ya:linear} applies. This proves \eqref{ya:rough} since the integral in the rescaled metric is $t^{-k}$ times the original integral, with shift $\kappa t^2$.

\subsection{Choice of scale and decomposition}

Let $g_0$ be the original metric, with $\Ric_{g_0}\ge-\lambda g_0$. Write $V_K(t)$ for the volume of the radius $t$ ball in the simply connected space form of curvature $K=-\lambda/(n-1)$. For $x\in B_3^{g_0}(p)$ and $0<t\le1$, Bishop--Gromov comparison with $B_4^{g_0}(x)\supset B_1^{g_0}(p)$ gives
$$
 \vol_{g_0}B_t(x)\ge v\,\frac{V_K(t)}{V_K(4)}
 \ge 2v_*t^n,\qquad v_*=\frac{v\omega_n}{2V_K(4)} .
$$
Use this $v_*$ in \eqref{ya:rough}. We first fix a small symmetry parameter $\eta_{\rm sym}>0$ and then choose the neck parameter $\delta>0$ sufficiently small. Both will depend only on $n,v_*$. Set
$$
 \delta_0=\delta/100,\qquad \ell=\delta_0(1+\lambda)^{-1/2},\qquad
 g=\ell^{-2}g_0,\qquad \kappa=(n-1)\delta_0^2 .
$$
Then $\kappa\ge\ell^2\lambda$. A maximal $\ell$-separated set in $B_1^{g_0}(p)$ gives a cover by at most $C(n,\lambda,v)\ell^{-n}$ balls of radius $\ell$, by disjointness at half the radius. Work on one such ball, now denoted by $B_1(p')$ in $g$. We have
\begin{equation}\label{ya:volneck}
 \Ric_g\ge-\kappa g,\qquad
 \vol_g B_t(x)\ge v_*t^n\quad
 (x\in B_4(p'),\ 0<t\le \delta_0^{-1}),
\end{equation}
since $4\ell<1$ and $\ell \delta_0^{-1}\le1$.

Apply \cite[Theorem~2.12]{CJN} to the constant sequence of the rescaled smooth manifold, with volume lower bound $v_*/2$ and $\delta$ sufficiently small for $n,v_*,\eta_{\rm sym}$. The residual stratum is empty by \cite[Remark~2.13]{CJN}, giving a cover
\begin{equation}\label{ya:decomp}
 \begin{gathered}
 B_1(p')\subset
 \bigcup_\alpha\bigl(\mathcal N_\alpha\cap B_{R_\alpha}(q_\alpha)\bigr)
 \ \cup\ \bigcup_b B_{t_b}(y_b),\\
 \sum_\alpha R_\alpha^k+\sum_b t_b^k\le C(n,v_*,\delta,\eta_{\rm sym}).
 \end{gathered}
\end{equation}
Here $\mathcal N_\alpha$ is a $(k,\delta,\eta_{\rm sym})$-neck in $B_{2R_\alpha}(q_\alpha)$ and $B_{2t_b}(y_b)$ is $(n-1,2\eta_{\rm sym})$-symmetric. All radii in the sum can be taken at most one. Indeed, let $C_0\ge1$ be the content bound in the cited theorem for lower volume bound $v_*/2$ and put $\tau=(2+2C_0^{1/k})^{-1}$. Cover $B_1(p')$ by $C(n,v_*)\tau^{-n}$ balls of radius $\tau$ centered in it. Apply the theorem to each after dilation to unit size, using \eqref{ya:volneck}. On scaling back every radius is at most $\tau C_0^{1/k}<1$, and the total content is at most $C(n,v_*)C_0\tau^{k-n}$. Discarding pieces disjoint from $B_1(p')$ puts all centers in $B_2(p')$.

\subsection{The models and the symmetric balls}

We recall the geometric consequence of \cite[Theorem~1.15]{CJN} used here. Suppose a ball about a point in a noncollapsed Ricci limit is isometric to a vertex ball in $\R^k\times C(Z)$. A disk in the axis has positive $\HH^k$ measure, so it contains a point outside the exceptional set of that theorem. At this point the tangent is the entire product cone, by translation and dilation. Consequently the model is
\begin{equation}\label{ya:model}
 \R^k\times C(S^1_\beta),\qquad 0<\beta\le1,
\end{equation}
where the circumference is $2\pi\beta$. Its volume ratio at the vertex is $\beta$, so in the limits below $\beta\ge v_*/\omega_n$ by volume convergence. If the cone splits $\R^{n-1}$, it is Euclidean. Indeed, translation of a singular point by $\R^{n-1}$ would give an $(n-1)$-dimensional subset of the singular set. For $\beta<1$ the singular set is precisely the $k$-axis.

In \cite[Definition~1.3 and Remark~1.4]{CJN} we can control the centers even for unpointed approximations. Suppose a correspondence between closed balls of radius $A$ in the manifold and the model has distortion at most $\eps$. Let $w$ correspond to the manifold center and $o$ denote the model vertex. For opposite endpoints $p_\pm$ of a diameter along a Euclidean factor the product metric gives
$$
 d(w,o)^2+A^2=\tfrac12\big(d(w,p_+)^2+d(w,p_-)^2\big)
 \le (A+\eps)^2 .
$$
For open balls one passes to the closures. The same estimate applies to the correspondence induced by an approximation, increasing its error by a fixed factor.

Along a converging sequence of such balls at fixed radius with vanishing errors, the model balls have uniform packing bounds. Equip each transverse link with its angular distance truncated at $\pi$. A slice at fixed radius $u\in(0,A)$ has chord distances $2u\sin(d_Z/2)$, so the links inherit packing bounds. Passing to a subsequence and using the cone distance formula gives a product cone model in the limit, with its vertex at the limiting center.

It follows that $B_{2t_b}(y_b)$, in units of $t_b$, is as close as desired to the Euclidean ball of radius two if $\eta_{\rm sym}$ and then $\delta$ are sufficiently small. Otherwise a sequence with both parameters tending to zero would have a noncollapsed limit with an $(n-1)$-symmetric model on this ball, hence a Euclidean ball by the preceding argument. Fix $0<\gamma<1/(10H)$. For centers in $B_{t_b}(y_b)$ the balls of radius $H\gamma t_b$ are then sufficiently Euclidean for \eqref{ya:rough} at $t=\gamma t_b$. Here one restricts the approximations to interior subballs, using minimizing segments to adjust radii. We also require $\kappa<\eps_{\rm flat}^2$. A bounded number of balls of radius $\gamma t_b$ cover $B_{t_b}(y_b)$ by \eqref{ya:volneck} and comparison. Hence
\begin{equation}\label{ya:symmetric}
 \int_{B_{t_b}(y_b)} S_g\,\myd V_g\le Ct_b^k .
\end{equation}
Fix $\eta_{\rm sym}$ accordingly. All subsequent smallness requirements on $\delta$ are imposed with this $\eta_{\rm sym}$ fixed.

\subsection{Distance from the axis}

\notationanchor{ya-neck}Fix one neck meeting $B_R(q)$, suppressing the index in \eqref{ya:decomp}. Write
$$
 \mathcal N=B_{2R}(q)\setminus\bigcup_{x\in\mathcal C}B_{r_x}(x),
 \qquad \mu_{\mathcal C}=\sum_{x\in\mathcal C} r_x^k\delta_x .
$$
By \cite[Definition~2.4 and Remark~2.6]{CJN}, $\mathcal C$ is relatively closed in $B_{2R}(q)$, $q\in\mathcal C$, $r_x>0$ by smoothness, and $x\mapsto r_x$ is $\delta$-Lipschitz. We have $r_q<R$. The packing estimate \cite[Lemma~9.11]{CJN} reads
\begin{equation}\label{ya:packing}
 A^{-1}t^k\le\mu_{\mathcal C}(B_t(x))\le At^k
 \quad(x\in\mathcal C,\ t\ge r_x,\ B_{2t}(x)\subset B_{2R}(q))
\end{equation}
with $A=A(n)$. In particular,
\begin{equation}\label{ya:neckmass}
 \mu_{\mathcal C}(B_{3R/2}(q))\le CR^k .
\end{equation}
For centers with $r_x\le R/8$ use a bounded number of $R/8$-balls centered at such points and \eqref{ya:packing}. The remaining centers in this region have $r_x\le r_q+2\delta R\le2R$ and bounded cardinality, since $B_{\tau_n^2r_x}(x)$ are disjoint by condition (n1) of the definition. Here $\tau_n=10^{-10n}\omega_n$.

For $y\in\mathcal N\cap B_R(q)$ put $r=\dist(y,\mathcal C)$. A nearest center $z$ exists since $r\le d_g(y,q)<R$ and $\mathcal C$ is relatively closed. Thus
\begin{equation}\label{ya:nearest}
 0<r_z\le r<R .
\end{equation}
We claim that for some fixed $b_0=b_0(n,v_*)>0$ the ball $B_{b_0r}(y)$ in units of $r$ is arbitrarily close to a Euclidean ball as $\delta\to0$, uniformly in the neck and in $y$.

Indeed, for $x\in\mathcal C$ and $r_x\le t\le R$, condition (n3) gives $(k,\delta^2)$-symmetry and failure of $(k+1,\eta_{\rm sym})$-symmetry at all radii between $t$ and $\delta^{-1}R$. In a sequence with $\delta\to0$, the pointed limit at $x$ in units of $t$ is a nonflat cone \eqref{ya:model}. Indeed, in these units use radius $A=\delta^{-1/2}$. The distortion is $O(\delta^2 A)$, so the squared center error above is $O(\delta^2 A^2)=O(\delta)$. The correspondences therefore restrict to each fixed closed ball with vanishing error, moving points radially inward in the model and along minimizing segments in the manifold when needed. The link compactness just proved then gives a product cone on every bounded ball. The symmetry gap on the unit ball excludes $\beta=1$. At each fixed admissible radius the limiting model axis agrees in the interior with the singular set, so the axes from different approximations agree there.

For $r\le R/10$ we have $B_{4r}(z)\subset B_{2R}(q)$. Apply condition (n4) at $z$ with radius $2r$. Every point of the approximate axis at this scale lies within $2\tau_n r$ of $\mathcal C$. In the limit in units of $r$, projection of $y$ to the axis therefore gives distance at least $1-2\tau_n$ from the axis. For $r>R/10$ pass to the limit in units of $R$ at $q$. Use (n4) there at radius $R$ and the conical description on $B_{3R}(q)$. Writing $\alpha=\lim r/R\in[1/10,1]$ along a subsequence, the distance from the limiting $y$ to the axis is at least $\alpha-\tau_n$. If its projection is on the boundary of the unit disk, approximate this projection by points of the open disk. In either case the distance in units of $r$ is at least $1/2$. A point of the cone \eqref{ya:model} at distance $\rho>0$ from the axis has a Euclidean ball of radius $c(n,v_*)\rho$, by unrolling the sector of half-angle $\min\{\pi/4,\pi v_*/(2\omega_n)\}$ centered on its transverse ray. Indeed the distance to the boundary is at least $\rho$ times the sine of this angle. A ball of less than one quarter this distance is Euclidean even for ambient distances, since a path leaving the sector cannot shorten a chord. Taking $b_0$ smaller than half this constant proves the claim by compactness.

\subsection{Choosing the poles of the heat kernels}

Use the entropy $\mathcal W_t$ of \eqref{ya:dissipation} with parameter $\delta_0$ and base point $q$, keeping a single cutoff for the whole neck. By \eqref{ya:volneck} and \eqref{ya:Wbound} the functions $t\mapsto\mathcal W_t(x)$ are nonincreasing with values in $[-C,0]$ for $x\in B_{2R}(q)$ and $0<t\le \delta_0^{-2}$. Fix
$$
 \sigma=(100\sqrt n)^{-1},\qquad \Lambda=10/\sigma,\qquad
 \theta=(10^4\Lambda)^{-1}.
$$
If $r\le\theta R$, put $s=\Lambda r$. Define
\begin{equation}\label{ya:neckdrop}
 D_s(x)=\mathcal W_{s^2}(x)-\mathcal W_{2s^2}(x),\qquad
 P=s^{-k}\int_{B_s(z)}D_s(x)\,\myd\mu_{\mathcal C}(x) .
\end{equation}
We construct the axial coordinates and a function approximating squared distance when $P+\delta$ is small. For the construction use length unit $s$, with metric $\widehat g=s^{-2}g$ and shift $\widehat\kappa=s^2\kappa$.

In the model for $B_s(z)$ take the axial points $0,e_1/2,\ldots,e_k/2$ in these units, where the $e_j$ are the standard basis of $\R^k$. Condition (n4) gives centers $\widehat x_0,\ldots,\widehat x_k$ within $\tau_n s$ of their approximate images in the original units. Here $B_{2s}(z)\subset B_{2R}(q)$ by the choice of $\theta$, and $\tau_n<\sigma$. The center estimate gives $d(z,\widehat x_j)\le(1/2+\tau_n+o(1))s$, so $B_{\sigma s}(\widehat x_j)\subset B_s(z)$. For every $x\in\mathcal C\cap B_s(z)$,
$$
 r_x\le r_z+\delta s\le (\Lambda^{-1}+\delta)s<\sigma s .
$$
In particular $r_{\widehat x_j}<\sigma s$, and $B_{\sigma s}(\widehat x_j)$ has $\mu_{\mathcal C}$-mass at least $A^{-1}\sigma^ks^k$ by \eqref{ya:packing}. Choose
$$
 x_j\in\mathcal C\cap B_{\sigma s}(\widehat x_j),\qquad
 D_s(x_j)\le 2A\sigma^{-k}P \qquad(0\le j\le k)
$$
by averaging, also valid for $P=0$.

In any sequence with $P+\delta\to0$, pass to a pointed limit of $(M,\widehat g,z)$ and of these finitely many points. The limit is \eqref{ya:model} with $z$ at the origin, by \eqref{ya:nearest} and (n3). Each $x_j$ limits to a point on the axis since (n3) also gives a nonflat vertex limit based there. Use coordinates $\zeta$ along the axis induced by the unit ball model, and write $\zeta_j$ for the limiting coordinates of $x_j$. Then $|\zeta_0|\le2\sigma$ and $|\zeta_j-e_j/2|\le2\sigma$ for $j\ge1$. The matrix of rows $\zeta_j-\zeta_0$ for $1\le j\le k$ differs from $I_k/2$ in Hilbert--Schmidt norm by at most $4\sqrt{k}\sigma$, so its least singular value is at least $1/2-4\sqrt{k}\sigma>1/3$. In the same limit the transverse distance $\rho$ satisfies
\begin{equation}\label{ya:away}
 \rho(y)\ge(1-2\tau_n)/\Lambda,\qquad \dist(y,z)=1/\Lambda .
\end{equation}
Indeed, the description at radius $2r$ above uses the same limiting singular axis.

\subsection{Axial functions and a harmonic map near the point}

Write $\widehat B_t$ for balls in $\widehat g$ and $\widehat T=\Ric_{\widehat g}+\widehat\kappa\widehat g$. Apply Lemma~\ref{ya:cone} at the $x_j$ with scale $s$ and radius parameter $16$. The cutoff equals one on $B_{96s}(x_j)\subset B_{\delta_0^{-1}}(q)$, and there are points at distance $96s$ from $x_j$ for sufficiently small $\delta$, by the pointed cone limit on every fixed ball. The volume lower bound follows from \eqref{ya:volneck}. On $\widehat B_8(z)$ this gives functions $h_j$ with uniformly bounded values and gradients such that
$$
 \Delta_{\widehat g}h_j=2n,\qquad
 \int_{\widehat B_8(z)}
 \bigl(|\nabla^2 h_j-2\widehat g|^2+
       \widehat T(\nabla h_j,\nabla h_j)\bigr)\,\myd V_{\widehat g}
 \le CP .
$$
Their limits are $|\zeta-\zeta_j|^2+\rho^2$ up to additive constants. The convergence on interior balls is uniform and strong in $W^{1,2}$, by the cutoff argument in the proof of Lemma~\ref{ya:coordinates}.

Let $f=(h_j-h_0)_{j=1}^k$ and $H_f=\avg_{\widehat B_1(z)}\Gr(f)$. The limit of $H_f$ is the Gram matrix of the vectors $-2(\zeta_j-\zeta_0)$, so $H_f^{-1/2}$ is uniformly bounded. Take $u=H_f^{-1/2}f$ and $h=h_0$. The map $u$ is harmonic. Positivity of $\widehat T$ and the bound on the coefficients give $\nu_u(\widehat B_4(z))\le CP$. Translate $u,h$ by Lemma~\ref{ya:normalization} with radii $2,1$. It follows that \eqref{ya:angular-input} holds on $\widehat B_2(z)$ with $e=P+\widehat\kappa$. The limiting functions are
$$
 h_\infty=|\zeta-\zeta_0|^2+\rho^2,\qquad
 u_\infty=O(\zeta-\zeta_0),\qquad O\in O(k).
$$
Indeed, in the limit the means of $|\myd h|^2-4h$ and $\ip{\myd u^a}{\myd h}-2u^a$ vanish, and for the limiting quadratic and affine functions these expressions are constant.

For the tests across the axis make one more translation,
$$
 c=u(z),\qquad u'=u-c,\qquad h'=h-2c\cdot u+|c|^2,\qquad
 s_{\perp}=h'-|u'|^2=h-|u|^2.
$$
This preserves both Laplace equations and the bounds in \eqref{ya:angular-input} up to a constant, since $c$ is bounded and the gradients of $u,s_{\perp}$ are unchanged. For the terms involving $h'$ directly, use
$$
 \begin{aligned}
 \nabla^2 h'-2\widehat g
 &=\nabla^2 h-2\widehat g-2c\cdot\nabla^2u,\\
 \widehat T(\nabla h',\nabla h')
 &\le 2\widehat T(\nabla h,\nabla h)
   +8|c|^2\sum_a\widehat T(\nabla u^a,\nabla u^a).
 \end{aligned}
$$
Now $u',h',s_{\perp}$ converge on interior balls to $O\zeta,|\zeta|^2+\rho^2,\rho^2$, respectively. Use
$$
 \Omega=\widehat B_{3/2}(z),\qquad
 D_0=\bigl(-1/(2\sqrt k),1/(2\sqrt k)\bigr)^k,\qquad
 Q=D_0\times(-1,1/2).
$$
For $\Pi=(u',s_{\perp})$ the preimage of $Q$ lies in $\{h'<3/4\}$, which stays away from $\partial\Omega$ by uniform convergence. Thus compact subsets of $Q$ have compact preimages in $\Omega$, and $s_{\perp}>-1/2$ there. By \eqref{ya:away} the image of $\widehat B_{1/(8\Lambda)}(y)$ lies in the fixed compact box
$$
 Q'=[-2/\Lambda,2/\Lambda]^k\times[1/(4\Lambda^2),4/\Lambda^2]\subset D_0\times(0,1/2).
$$
All these conclusions hold for sufficiently small $P+\delta$, since otherwise a sequence tending to zero would contradict the stated limits.

Fix $0<b_1<\min\{b_0,1/8\}$. The ball $\widehat B_{b_1/\Lambda}(y)$ is sufficiently Euclidean for Lemma~\ref{ya:rotate} when $\delta$ is small, by the estimate away from the axis. That lemma gives a harmonic map $F$ with $n$ components on $\widehat B_{c_1b_1/\Lambda}(y)$, with Bochner energy and integral of $|\Gr(F)-I|^2$ bounded by $Ce$. Choose $a>0$ so small that
$$
 10a<c_1b_1,\qquad \max\{H,\eps^{-1}\}a<b_1 ,
$$
where $\eps$ is the constant of Theorem~\ref{ya:linear}. In the metric $(ar)^{-2}g$ the map $(\Lambda/a)F$ on the ball of radius ten has energy
\begin{equation}\label{ya:neckenergy}
 E\bigl((\Lambda/a)F\bigr)\le C(P+\kappa s^2) .
\end{equation}
Indeed the Bochner energy and the Gram integral are multiplied by $(\Lambda/a)^k$ and $(\Lambda/a)^n$, respectively, and the shift becomes $\kappa(ar)^2$.

Fix $p_0>0$ small and then $\delta>0$ small so that for $P\le p_0$ the preceding construction applies and the right side of \eqref{ya:neckenergy} is less than $\eps$. Here $s\le1$ and $\kappa=(n-1)(\delta/100)^2$. Require also $\kappa<\min\{\eps_{\rm flat}^2,\eps^2\}$ and the Euclidean approximations at the fixed ratios $Ha$ and $\eps^{-1}a$ for \eqref{ya:rough} and Theorem~\ref{ya:linear}, respectively. This last choice depends only on the geometry away from the axis and applies to every $r<R$. For $r\le\theta R$ and $P\le p_0$, Theorem~\ref{ya:linear} and scaling give
$$
 \int_{B_{ar}(y)}S_g\,\myd V_g\le Cr^k(P+\kappa r^2) ,
$$
since $s=\Lambda r$ with $\Lambda$ fixed. For $P>p_0$ the same inequality follows from \eqref{ya:rough} since $1\le P/p_0$. Consequently \eqref{ya:neckdrop} gives, whenever $r\le\theta R$,
\begin{equation}\label{ya:localneck}
 \int_{B_{ar}(y)} S_g\,\myd V_g
 \le C\int_{B_s(z)}D_s(x)\,\myd\mu_{\mathcal C}(x)+C\kappa r^n .
\end{equation}

\subsection{Summation and return to the original metric}

Cover all points of $\mathcal N\cap B_R(q)$ with $r\le\theta R$ by balls $B_{ar_i}(y_i)$ as in \eqref{ya:localneck}, chosen so their concentric balls of one fifth the radius are disjoint. Such a cover follows by the fivefold covering lemma. By \eqref{ya:volneck} and comparison,
$\sum_i r_i^n\le CR^n$. Put $s_i=\Lambda r_i$ and take nearest centers $z_i$. Then $B_{s_i}(z_i)\subset B_{3R/2}(q)$. For $j\ge0$ put
$$
 \rho_j=2^{-j}\theta R,\qquad t_j=(\Lambda\rho_j)^2 .
$$
Within each class $\rho_j/2<r_i\le\rho_j$ the balls $B_{s_i}(z_i)$ have uniformly bounded overlap. Indeed, all $y_i$ contributing at a point are within $(\Lambda+1)\rho_j$ of it and the disjoint smaller balls have radii at least $a\rho_j/10$. Monotonicity gives in this class
$$
 0\le D_{s_i}(x)\le\mathcal W_{t_j/4}(x)-\mathcal W_{2t_j}(x) .
$$
The intervals $[t_j/4,2t_j]$ are pairwise disjoint within each parity class of $j$. Their total entropy drop for a fixed $x$ is therefore at most twice the oscillation of $\mathcal W_t(x)$. Summing \eqref{ya:localneck} and using Tonelli's theorem, \eqref{ya:Wbound} and \eqref{ya:neckmass}, we obtain
$$
 \sum_i\int_{B_{ar_i}(y_i)} S_g\,\myd V_g
 \le C\mu_{\mathcal C}(B_{3R/2}(q))+C\kappa R^n\le CR^k .
$$
For $r>\theta R$ use a bounded number of balls of radius $a\theta R$ centered at such points. Each lies in a ball $B_{ar}(y)$ estimated by \eqref{ya:rough}. Thus
$$
 \int_{\mathcal N\cap B_R(q)}S_g\,\myd V_g\le CR^k .
$$
In these coverings the integrals are taken on ambient balls. Positivity of $S_g$ allows overlap between the different parts of the decomposition.

Combining this bound with \eqref{ya:symmetric} and \eqref{ya:decomp} gives
$\int_{B_1(p')}S_g\,\myd V_g\le C(n,v_*)$. Since
$$
 0\le\Scal_{g_0}+n\lambda\le\ell^{-2}S_g,\qquad
 \myd V_{g_0}=\ell^n\myd V_g ,
$$
each original ball of radius $\ell$ contributes at most $C\ell^k$ to the integral of $\Scal_{g_0}+n\lambda$. Summing over the cover and dividing by the volume gives
$$
 \frac{1}{\vol_{g_0} B_1(p)}
 \int_{B_1^{g_0}(p)}\Scal_{g_0}\,\myd V_{g_0}
 \le \frac{C(n,\lambda,v)}{v}\ell^{k-n}\le C'(n,\lambda,v).
$$

\section{Dimensions one and two}

For $n=2$ let $\widetilde g=(g+\myd t^2)/4$ on $M\times\R$. This complete metric satisfies $\Ric_{\widetilde g}\ge-4\lambda\widetilde g$. Its unit ball about $(p,0)$ contains $B_1^g(p)\times[-1,1]$ and has volume at least $v/4$. Since $\Scal_{\widetilde g}=4\Scal_g$ and $\myd V_{\widetilde g}=\myd V_g\,\myd t/8$, integration over the cylinder and $\Scal_{\widetilde g}+8\lambda=4(\Scal_g+2\lambda)\ge0$ give
$$
 \int_{B_1^g(p)}(\Scal_g+2\lambda)\,\myd V_g
 \le\int_{B_1^{\widetilde g}(p,0)}
       (\Scal_{\widetilde g}+8\lambda)\,\myd V_{\widetilde g}
 \le C(\lambda,v).
$$
The last inequality uses the three-dimensional estimate and the volume upper bound from Bishop--Gromov comparison. Division by $\vol_g B_1(p)\ge v$ proves the assertion. Scalar curvature vanishes in dimension one. This proves Theorem~\ref{ya:main}.\nobreak\hfill$\square$

\section{Two-sided minimizing directions}

We give a separate estimate by the index form, valid even when the unit ball has small volume. Return to the original metric and the notation $\Ricshift,\Scalshift$ with $n\geq2$. \notationanchor{directions}Use probability measure on each unit tangent sphere. For $0<s\le1$ put
$$
 \mathcal A_s(x)=\{v\in S_xM\mid d(\exp_x(-sv),\exp_x(sv))=2s\}.
$$
\notationanchor{sparse}The entire segment is required to minimize. Fix $0<\alpha<1$, put $s_j=2^{-j}$ and define
$$
 \mathcal B_j=\{x\in B_1(p)\mid |\mathcal A_{s_j}(x)|<\alpha\}.
$$
The endpoint distance is continuous on the unit tangent bundle. Integration over the fibers in local orthonormal frames shows that $\mathcal B_j$ is Borel. \notationanchor{tube}For a set $E$ write $N_s(E)=\{x\mid d(x,E)<s\}$.

		\begin{prop}\label{curvature-integral:first}
With a constant depending only on $n,\lambda,\alpha$,
$$
 \int_{B_1(p)}\Scalshift\,\myd\vol
 \le C\left(\vol B_2(p)+\sum_{j\ge0}s_j^{-2}\vol(N_{s_j}(\mathcal B_j))\right).
$$
Consequently a uniform estimate $\vol(N_{s_j}(\mathcal B_j))\le C_0 s_j^2 b_j$ with $\alpha=\alpha(n,\lambda,v)>0$ and $C_0\sum_j b_j\le C(n,\lambda,v)$ gives the endpoint estimate in \cite[Conjecture 2.18]{NaberQuestions} under the additional lower bound $\vol B_1(p)\ge v>0$.
		\end{prop}

\section{Proof by geodesic flow}

		\begin{lem}
Let $E\subset B_1(p)$ be Borel and suppose $|\mathcal A_s(x)|\ge\alpha$ on $E$. Then
$$
 \int_E \Scalshift\,\myd\vol\le C(n,\alpha)(s^{-2}+\lambda)\vol(N_s(E)).
$$
		\end{lem}

		\begin{proof}
For a positive semidefinite form $(\Ricshift)_x$ and any subset $A$ of the unit sphere of measure at least $\alpha$,
$$
 \int_A (\Ricshift)_x(v,v)\,\myd v\ge c(n,\alpha)\operatorname{tr}(\Ricshift)_x .
$$
Indeed take an eigenvector for the largest eigenvalue. A strip where the absolute inner product with it is below $c_n\alpha$ has measure at most $\alpha/2$, for $c_n$ sufficiently small.

\notationanchor{incidence}Let $\geoflow_t$ be geodesic flow and let $\mathcal P$ consist of the vectors over $E$ in $\mathcal A_s$. For $|t|\le s/4$, $\geoflow_t(\mathcal P)$ lies over $N_s(E)$ and its vectors generate minimizing segments on $[-3s/4,3s/4]$. Denote that latter incidence set over $N_s(E)$ by $\mathcal Q$. \notationanchor{liou}Invariance of Liouville measure $\myd\mu_{\mathrm L}=\myd\vol\,\myd v$ and nonnegativity give
$$
 \tfrac{s}{2}\int_{\mathcal P} \Ricshift(v,v)\,\myd\mu_{\mathrm L}(v)
 \le\int_{\mathcal Q}\int_{-s/4}^{s/4}\Ricshift(\geoflow_{-t}w,\geoflow_{-t}w)\,\myd t\,\myd\mu_{\mathrm L}(w).
$$
Along each such geodesic take a piecewise linear cutoff equal to one on the inner interval and zero at the ends of the larger one. Summing the index form over a parallel normal frame bounds the integral of the squared cutoff times Ricci by $4(n-1)/s$. Adding the shift costs at most $3\lambda s/2$. Since $\Ricshift$ is nonnegative, this bounds the inner integral. Now $\mu_{\mathrm L}(\mathcal Q)\le\vol(N_s(E))$, proving the lemma.
		\end{proof}

		\begin{proof}[Proof of Proposition~\ref{curvature-integral:first}]
Each point eventually has all directions minimizing by the existence of strongly convex neighborhoods. The $\mathcal B_j$ decrease to the empty set. Use the lemma first at scale one on $B_1(p)\setminus \mathcal B_0$, then at scale $s_{j+1}$ on $\mathcal B_j\setminus \mathcal B_{j+1}$. Use $N_{s_{j+1}}(\mathcal B_j\setminus\mathcal B_{j+1})\subset N_{s_j}(\mathcal B_j)$ and $s_{j+1}^{-2}=4s_j^{-2}$. Summation gives the integral bound. For the stated consequence, bound $\vol B_2(p)$ by comparison and divide by $\vol B_1(p)\ge v$.
		\end{proof}

\section{Examples and the threshold}

If $|\mathcal A_{s_*}(x)|\ge\alpha$ throughout $B_1(p)$ for $0<s_*\le1$, the lemma and volume comparison bound the mean of $\Scalshift$ by $C(n,\lambda,\alpha)(s_*^{-2}+\lambda)$. For example a lower injectivity radius $2s_*$ on $B_2(p)$ suffices for $s_*\le1$, by applying it at the backward endpoint. The criterion also permits degeneration near a set $Z$. If $\mathcal B_j\subset N_{L s_j}(Z)$ and $\vol(N_t(Z))\le C_0 t^{2+\beta}$ for $0<t\le1$, $\beta>0$, the integral bound has a summable tail since $N_{s_j}(\mathcal B_j)\subset N_{(L+1)s_j}(Z)$. The finitely many larger scales are bounded by comparison inside $B_2(p)$.

The quadratic threshold is a real limitation of the estimate. Consider the product of $\R^{n-2}$ with a smoothing of a flat two-cone of angle strictly less than $2\pi$. One can take a surface metric $\myd \rho^2+f^2\myd \phi^2$ with $f(0)=0$, $f'=1$ near zero, $f'$ smooth and nonincreasing and equal to a fixed $a\in(0,1)$ for $\rho\ge\delta$. It is flat near the pole and has $K=-f''/f\ge0$, uniform noncollapse and total Gaussian curvature $2\pi(1-a)$. Thus the scalar integral on unit balls is uniformly bounded by direct integration.

In contrast, for fixed $0<\alpha<1$ the portion of the axis in $B_1(p)$ belongs to $\mathcal B_j$ whenever $s_j/\delta$ is sufficiently large. Indeed a product geodesic minimizing on $[-s,s]$ projects to a minimizing segment of the surface. From the pole the opposite rays reach radius $s|v_\perp|$ with azimuthal separation $\pi$. After scaling by that radius, as $s|v_\perp|/\delta\to\infty$ their distance tends to $2\sin(\pi a/2)<2$ by convergence to the cone (the warping differs from $a\rho$ by at most $\delta$). Hence $|v_\perp|\le C(a)\delta/s$ for a minimizing direction. The measure of these directions tends to zero. For a unit ball centered on the axis the tube in Proposition~\ref{curvature-integral:first} then has volume at least $c s^2$ at every such small dyadic scale. The sum therefore grows at least as fast as $c\log(1/\delta)$. The summation by entropy drops in the proof of Theorem~\ref{ya:main} avoids this logarithmic loss.

\hypersetup{bookmarksdepth=0}
\chapter{Failure of spherical Hausdorff content convergence under Ricci collapse}\label{ch:spherical-content}
\hypersetup{bookmarksdepth=1}

\section{The convergence question}

Cheeger and Colding \cite[pp.~15, 23--24]{CheegerColdingII} discuss extending their smooth-target theorem to singular limits. We ask about convergence of the contents themselves. Let $(X_j,p_j)\pGH(X,o)$ be a sequence of Ricci limits with fixed ambient dimension and a common lower Ricci bound. If $\dim_{\HH}X=k>0$, must $\sphcost_k(B_R(p_j))$ converge to $\sphcost_k(B_R(o))$?

\notationanchor{spherical}For a subset $E$ of a metric space $Y$, we use the normalization of \cite[(1.39)]{CheegerColdingII},
$$
 \sphcost_k(E)=\inf\left\{\sum_i\omega_k t_i^k \ \middle|\
 E\subset\bigcup_i B_{t_i}(z_i),\quad z_i\in Y,\quad t_i>0\right\}.
$$
For nonintegral $k$ set $\omega_k=\pi^{k/2}/\Gamma(1+k/2)$. The covers are countable and the open balls have unrestricted radii. The right side of \cite[(1.41)]{CheegerColdingII} is the \emph{volume} of a smooth target ball. This can exceed its content, as the hyperbolic example below shows. Our counterexample has nonnegative Ricci curvature and the contents on the two subsequences lie in disjoint closed intervals.

\begin{maintheorem}\label{spherical-content:failure}
There exist complete connected smooth $68$-manifolds without boundary with $\Ric_{g_j}\ge0$ and
$$
 (M_j,g_j,p_j)\pGH(X,d,o),\qquad
 \dim_{\HH}X=\dimess X=4.
$$
The renormalized volumes $\vol_{g_j}/\vol_{g_j}(B_1(p_j))$ converge along the whole sequence. The measure $\HH^4$ is locally finite on $X$, and $\HH^4(\{x\mid d(o,x)=R\})=0$ for every $R>0$. The unit balls satisfy
\begin{align*}
 \sphcost_4(\cb_1(p_j))&\le 2^{-23}\omega_4 &&\text{for even }j,\\
 \sphcost_4(B_1(p_j))&\ge 2^{-20}\omega_4 &&\text{for odd }j,\\
 \sphcost_4(B_1(o))&\ge \omega_4/8.
\end{align*}
Thus the contents of the open unit balls and those of the closed unit balls both fail to converge.
\end{maintheorem}

Our construction draws on the warped products of Pan and Wei \cite{PanWei} and the dilations studied by Dai, Honda, Pan and Wei \cite[Section~3]{DHPW}. The $S^{64}$ fibers disappear in the limit at either rate. For even indices a cover at one intermediate scale absorbs each entire fiber. For odd indices the product of a $v$-interval with a great $S^3$ in the collapsing fibers gives a lower bound on the cost of every cover. A second sphere $S^2$ survives off the axis and brings the regular dimension up to four.

The common renormalized limit measure vanishes on the singular axis, which has positive $\HH^4$ measure. Theorem~\ref{spherical-content:main} gives a convergence criterion in terms of tangents and density at $\HH^k$-almost every point.

\section{Two rates of collapse and the Ricci bound}\label{spherical-content:warps}

\notationanchor{warps}Take $M_j=M=\R^{65}\times\R\times S^2$ for every $j$. Write $(r,\theta)$ for polar coordinates on $\R^{65}$ and $(v,\sigma)$ for the remaining coordinates. Fix $\sigma_0\in S^2$ and $p_j=(0,0,\sigma_0)$. Put $\eta=2^{-20}$, $b=2^{-j-12}$ for $j\ge1$, and take $a=b^{10}$ for even $j$ and $a=b$ for odd $j$. For $0<a\le b$ set
$$
 A=a^2+r^2,\qquad B=b^2+r^2.
$$
The three warping functions are
$$
 f_a=r(1+r^2/a^2)^{-1/4},\quad h_b=B^{-3/2},\quad u_b=\frac{\eta B}{1+B}.
$$
Write $f=f_a$, $h=h_b$, $u=u_b$. With unit round sphere metrics define
$$
 g_j=g_{a,b}=\myd r^2+f^2g_{S^{64}}+h^2\myd v^2+u^2g_{S^2}.
$$
The function $f$ extends oddly with $f'(0)=1$, while $h,u$ are positive and even. In fact $f^2/r^2$ is smooth in $r^2$ with value one at zero, so the polar part extends smoothly across the pole. On paths from $p_j$ of length at most $R+1$, we have $r\le R+1$ and $|v|\le(R+1)(b^2+(R+1)^2)^{3/2}$. Closed bounded balls are compact, so $g_j$ is complete.

For $r>0$ differentiation gives
\begin{align*}
 F=\frac{f'}f&=\frac1r-\frac r{2A},&
 -\frac{f''}f&=\frac{6a^2+r^2}{4A^2}\ge\frac1{4B},\\
 H=\frac{h'}h&=-\frac{3r}B,&
 \frac{h''}h&=\frac{12r^2-3b^2}{B^2}\le\frac{12}B,\\
 U=\frac{u'}u&=\frac{2r}{B(1+B)},&
 \frac{u''}u&=\frac{2}{B(1+B)}-\frac{8r^2}{B(1+B)^2}\le\frac2B.
\end{align*}
Since $1/(2r)\le F\le1/r$ and $A\le B$,
$$
 \frac{1-(f')^2}{f^2}\ge\frac1{f^2}-\frac1{r^2}
 =\frac1{a(\sqrt A+a)}\ge\frac1{2B},\qquad
 \frac1{u^2}\ge\frac4{\eta^2 B}.
$$
The sectional curvatures for a radial plane, a plane across two fibers and a plane in one round fiber are respectively $-w''/w$, $-(w'/w)(\widetilde w'/\widetilde w)$ and $(1-(w')^2)/w^2$ for the corresponding warpings. By symmetry the Ricci tensor is diagonal in an adapted frame. Using $H+2U\le r/B$, $U^2\le4/B$ and $UF\le2/B$, its eigenvalues satisfy
\begin{align*}
 \Ric_r&=-64f''/f-h''/h-2u''/u \ge (16-12-4)/B=0,\\
 \Ric_\theta&=63(1-(f')^2)/f^2-f''/f-F(H+2U)\ge(63/2-1)/B,\\
 \Ric_v&=-h''/h-H(64F+2U)\ge(96-12)/B,\\
 \Ric_\sigma&=u^{-2}-U^2-u''/u-U(64F+H)\ge(4/\eta^2-134)/B .
\end{align*}
Continuity gives the bound also at $r=0$. In particular both choices of $a$ have the same lower Ricci bound.

The two choices differ at the radius $r=b$. When $a=b$, the fiber radius is $f_b(b)=2^{-1/4}b$. When $a=b^{10}$, we have $f_a(r)\le\sqrt{ar}\le b^5$ throughout $0\le r\le1$. This difference will enter the covering estimates in Section~\ref{spherical-content:costs}.

\section{The common pointed limit}

\notationanchor{distwarp}Let $\Pi$ forget $\theta$, and let $d^P_b$ be the length distance on $P=[0,\infty)\times\R\times S^2$ after deleting the $S^{64}$ term. If $r(x),r(y)\le R$, then
\begin{equation}\label{spherical-content:projection}
 0\le d_{g_{a,b}}(x,y)-d^P_b(\Pi x,\Pi y)\le\pi\sqrt{aR}.
\end{equation}
Indeed projection decreases length. Lift a path at fixed $\theta$ and adjust $\theta$ at the endpoint at cost at most $\pi f(r(y))\le\pi\sqrt{aR}$.

For $0<b'\le b\le1$ we claim, uniformly on $P\times P$,
$$
 d^P_b\le d^P_{b'}+\pi\eta b^2,\qquad
 d^P_{b'}\le d^P_b+2b+2\pi\eta b .
$$
In either comparison we may assume that the $S^2$ component of a path has length at most $\pi$. Replace it by a shortest arc traversed in proportion to the accumulated angular length, leaving a constant component fixed. This only decreases angular speed. The first inequality follows from $h_b\le h_{b'}$ and $0\le u_b-u_{b'}\le\eta b^2$. For the second, translate a path by $r\mapsto r+b$ and join the endpoints radially. We have $h_{b'}(r+b)\le h_b(r)$ and $u_{b'}(r+b)\le u_b(r)+2\eta b$ since $|u_{b'}'|\le2\eta$. By the triangle inequality for the speed integrand, the increase along the translated path is at most $2\eta b\,|\dot\sigma|$. Hence $d^P_b$ converges uniformly to a continuous pseudometric $d^P_0$.

\notationanchor{grushin}Deleting the $S^2$ term as well gives a distance $D_b$ on $Q=[0,\infty)\times\R$. Projection to $Q$ is $1$-Lipschitz and lifts at fixed $\sigma$ preserve length. Thus $D_b$ is the restriction of $d^P_b$ to a constant-$\sigma$ slice. In particular $D_b$ converges uniformly to a metric $D$, since $D_b\ge D_1$ for $b\le1$. Continuity and this inequality give the usual topology on $Q$. Closed $D$-balls are compact by the coordinate bounds for $D_1$. Write $\bar x=(r(x),v(x))$. Changing $\sigma$ at the endpoint of smaller radius and passing to the limit gives, for $m=\min\{r(x),r(y)\}$,
\begin{equation}\label{spherical-content:lift}
 D(\bar x,\bar y)\le d^P_0(x,y)\le D(\bar x,\bar y)+\pi\eta\,\frac{m^2}{1+m^2}.
\end{equation}

Let $(X,d)$ be the metric quotient of $(P,d^P_0)$, based at the image $o$ of $(0,0,\sigma_0)$. At $r=0$ precisely the $S^2$ fibers collapse. Near each point with $r>0$, short paths stay in a compact radial interval away from zero, where the tensors converge smoothly to the positive definite metric
$$
 \myd r^2+r^{-6}\myd v^2+\left(\frac{\eta r^2}{1+r^2}\right)^2g_{S^2}.
$$
In a sufficiently small coordinate ball, paths leaving a larger chart have length bounded below uniformly in $b$. The smooth convergence therefore identifies the local distance, and no further points are identified in the quotient.

By \eqref{spherical-content:lift} the preimage of a closed ball about $o$ is a compact $D$-ball times $S^2$. In particular $X$ is proper. For the composite projection $\Phi_j\colon M\to P\to X$, \eqref{spherical-content:projection} gives, on $r\le R$,
$$
 \big|d_{g_j}(x,y)-d(\Phi_j x,\Phi_j y)\big|
 \le \pi\sqrt{aR}+\sup_{P\times P}|d^P_b-d^P_0|\longrightarrow0 .
$$
The map $\Phi_j$ is onto and preserves base points. Every point of $\cb_R(o)$ has $r\le R$, so its lifts have distance at most $R+o(1)$ from $p_j$. This proves pointed convergence for the entire sequence.

\section{The singular axis and the two measures}

\notationanchor{grushinaxis}Write $Z=\{r=0\}\subset X$ and $\bar o=(0,0)\in Q$. For $\Delta_\lambda(r,v)=(\lambda r,\lambda^4 v)$ a change of variables gives
$$
 D_b(\Delta_\lambda x,\Delta_\lambda y)=\lambda D_{b/\lambda}(x,y).
$$
Consequently $\Delta_\lambda$ is a dilation for $D$. By translation and reflection in $v$ and \eqref{spherical-content:lift}, the induced distance on $Z$ is
$$
 d((0,v),(0,w))=L|v-w|^{1/4},\qquad L=D(\bar o,(0,1))>0 .
$$
The fourth power of the diameter of any subset of $Z$ is $L^4$ times its $v$-span. Intersect arbitrary Hausdorff covers with $Z$ for the lower bound and use intervals of arbitrarily small span for the upper bound. With the Euclidean normalization this gives
$$
 \HH^4|_Z=\frac{\omega_4 L^4}{16}\,\myd v,\qquad
 \HH^4(Z\cap B_R(o))=\frac{\omega_4 R^4}{8}.
$$
Off $Z$ the volume element is $\eta^2r(1+r^2)^{-2}\,\myd r\,\myd v\,\myd\sigma$, where $\myd\sigma$ is unit sphere area. On $B_R(o)$ we have $r\le R$ and $|v|\le CR^4$ by dilation and compactness. It follows that
$$
 \HH^4(B_R(o)\setminus Z)\le 8\pi C\eta^2 R^4\int_0^R r\,\myd r=O(R^6).
$$
Thus $\HH^4$ is locally finite and $\dim_{\HH}X=4$. Translation along $Z$ shows that the four-dimensional density at every axis point is $1/8$.

For $r>0$ put $z=v/r^4$. Then $d(o,(r,v,\sigma))=rD(\bar o,(1,z))$. The change of variables $v=r^4z$ has Jacobian $r^4$. For fixed $(z,\sigma)$ each positive distance determines one $r$. Fubini's theorem in these coordinates gives null distance spheres off $Z$. Each positive-radius sphere centered at $o$ meets $Z$ in two points.

\notationanchor{rescale}To compute $\nu$, divide Riemannian volume by $\vol(S^{64})a^{32}$ and project to $P$. Its density relative to $\myd r\,\myd v\,\myd\sigma$ is
$$
 \left(\frac r{A^{1/4}}\right)^{64}\frac{\eta^2\sqrt B}{(1+B)^2}
 \longrightarrow \frac{\eta^2r^{33}}{(1+r^2)^2}.
$$
It is bounded by $\eta^2r^{32}$. Balls of fixed radius lie in common bounded coordinate boxes. Distances from $p_j$ are independent of $\theta$, by lifting at fixed $\theta$ from the pole. They converge uniformly on these boxes to distance from $o$. By sphere nullity the unit ball indicators converge almost everywhere. Let $\mu_\infty$ be the pushforward to $X$ of the limiting density times $\myd r\,\myd v\,\myd\sigma$. Dominated convergence on the unit ball and against compactly supported continuous functions gives
$$
 \frac{\vol_{g_j}(B_1(p_j))}{\vol(S^{64})a^{32}}\to\mu_\infty(B_1(o))\in(0,\infty),\qquad
 \frac{(\Phi_j)_*\vol_{g_j}}{\vol_{g_j}(B_1(p_j))}
 \rightharpoonup \nu=\frac{\mu_\infty}{\mu_\infty(B_1(o))}.
$$
Thus the original volumes collapse, $\nu(Z)=0$ and $\dimess X=4$.

Finally, a ball of radius $t$ with any center meets $Z$ in a set of $v$-span at most $(2t/L)^4$. The interval $Z\cap B_1(o)$ has span $2/L^4$. Summing over a cover gives $\sphcost_4(B_1(o))\ge\omega_4/8$.

\section{Separation of the covering costs}\label{spherical-content:costs}

\noindent\textit{Even indices.}
Suppose $a=b^{10}$ and put $\delta=b^4$. The closed unit ball lies in $0\le r\le1$, $|v|\le3$, since $h\ge2^{-3/2}$ on minimizing paths from $p_j$ of length at most one. Partition $[0,1]$ into at most $2/\delta$ intervals of length at most $\delta$, choosing one endpoint $s$ of each. At every such level $h(s),u(s)\ge\delta$ since $h(s)\ge2^{-3/2}$, $u(s)\ge\eta b^2/2$ and $b\le2^{-12}$.

At level $s$ take a $\delta/h(s)$-net of $[-3,3]$ with at most $8h(s)/\delta$ points and a $\rho$-net of $S^2$, $\rho=\delta/u(s)\le1$, with at most $32/\rho^2$ points. For the latter, caps of radius $\rho/2$ about a maximal $\rho$-separated set have disjoint interiors and area $2\pi(1-\cos(\rho/2))\ge\pi\rho^2/8$. Take the product of the nets with a single common $\theta$. Moving radially to $s$, then in $v$ and then in $\sigma$, costs at most $\delta$ per move. Adjusting $\theta$ costs at most $\pi\sqrt a=\pi b^5<\delta$. Thus open balls of radius $4\delta$ cover the closed ball. Since $hu^2=\eta^2\sqrt B/(1+B)^2\le\eta^2$,
$$
 \frac{\sphcost_4(\cb_1(p_j))}{\omega_4}
 \le\frac2\delta\max_s\left(\frac{8h(s)}\delta\frac{32u(s)^2}{\delta^2}\right)
 (4\delta)^4\le 2^{17}\eta^2=2^{-23}.
$$

\noindent\textit{Odd indices.}
\notationanchor{testslice}Suppose $a=b$. Fix a great $S^3\subset S^{64}$ and give
$$
 T_b=\{r=b,\ |v|\le1/256,\ \sigma=\sigma_0,\ \theta\in S^3\}
$$
the product probability $\tau_b$ of uniform $v$ and normalized $S^3$ area. Starting in the desired direction $\theta$, go to $r=1/4$, change $v$ and return to $r=b$. This costs at most $1/2+64/256<1$, so $T_b\subset B_1(p_j)$.

Let $q\in M$ and $t>0$. If $T_b\cap B_t(q)$ is nonempty, join any two of its points by a unit speed path of length less than $2t$. Along the path, $r\le b+2t$ and $|\dot v|\le 1/h$. Therefore
$$
 |\Delta v|\le 2t[b^2+(b+2t)^2]^{3/2}.
$$
For $t\ge b/4$ we have $b\le4t$, so the right side is at most $2\cdot52^{3/2}t^4<2^{10}t^4$. The $v$-density is $128$, giving $\tau_b(B_t(q))\le2^{17}t^4$. This bound on the span uses only distances between points of the intersection.

If $t<b/4$, then $b/2<r<3b/2$ along the path. The $v$-span is at most $16b^3t$ and $f\ge f(b/2)\ge b/3$. Hence $|\dot\theta|\le3/b$. Since the great sphere preserves distances, the $\theta$ coordinates lie in a cap of radius $6t/b$ about any one of them. A cap of radius $\alpha\le\pi$ has normalized area
$$
 \frac2\pi\int_0^\alpha \sin^2 s\,\myd s\le\alpha^3 .
$$
The intersection lies in the product of this cap with an interval of the indicated span. It follows that
$$
 \tau_b(B_t(q))\le128\cdot16 b^3t(6t/b)^3\le2^{20}t^4.
$$
For any countable cover of $B_1(p_j)$ we obtain $1\le2^{20}\sum_i t_i^4$. This proves the lower bound and completes the proof of Theorem~\ref{spherical-content:failure}.\hfill$\square$

\section{A criterion for convergence}

At every point of $Z$ the unique metric tangent is $(Q,D,\bar o)$. By translation take this point to be $o$. Project $(X,t^{-1}d)$ to $Q$ and apply $\Delta_{1/t}$. By \eqref{spherical-content:lift} this maps the ball of radius $R$ onto the corresponding $D$-ball with distortion at most $\pi\eta t R^2$. The tangent is topologically a half-plane. Thus both the Euclidean tangent and the unit density hypotheses below fail on a set of positive $\HH^4$ measure, even though $\nu(Z)=0$.

		\begin{maintheorem}\label{spherical-content:main}
Let $k\in\{1,\ldots,n\}$. Suppose $(X_i,p_i)\to(X,p)$ in pointed Gromov--Hausdorff distance, where each $X_i$ is a pointed limit of complete $n$-manifolds with $\Ric\ge-(n-1)$. Suppose $\mu=\mathcal H^k$ on $X$ is locally finite, and at $\mu$-almost every $x$ all metric tangents are $\R^k$ and $\mu(B_s(x))/(\omega_k s^k)\to1$. If $R_i\to R>0$ and $\mu(\{x\mid d(p,x)=R\})=0$, then
$$
 \sphcost_k(B_{R_i}(p_i))\longrightarrow \sphcost_k(B_R(p)).
$$
One may use closed balls on either side. The target hypotheses hold in particular for a $k$-dimensional noncollapsed Ricci limit.
		\end{maintheorem}

For a noncollapsed target, volume convergence and regularity follow from \cite{CheegerColdingI}, and Bishop--Gromov comparison gives sphere nullity. With unrestricted covering radii, content and volume can differ even on a smooth target. A ball of radius $R$ in hyperbolic $k$-space, $k\ge2$, has content at most $\omega_k R^k$ and strictly larger volume. Taking products with shrinking flat tori gives the same upper bound for the contents under collapse. Thus the identification with volume in \cite[Theorem~1.40]{CheegerColdingII} requires care for negative lower bounds. We derive the local Euclidean content bound directly from the harmonic maps of \cite[Theorem~1.2]{CheegerColdingII}.

\section{Two covering lemmas}

		\begin{lem}\label{spherical-content:local}
At every point $x$ with all tangents $\R^k$, for $x_i\to x$,
$$
 \liminf_{s\downarrow0}\liminf_i
 \frac{\sphcost_k(B_s(x_i))}{\omega_k s^k}\ge1.
$$
		\end{lem}

		\begin{proof}
Otherwise choose $s_j\downarrow0$ and indices $i_j$ sufficiently large for the rescaled pointed spaces at $x_{i_j}$ to converge to $\R^k$, with unit ball cost at most $(1-\delta)\omega_k$. This diagonal choice uses pointed precompactness and the uniqueness of the target tangent. For small fixed $\tau>0$ cover the closed ball of radius $1-\tau$ by a finite subfamily of a cover of the open unit ball of cost less than $(1-\delta/2)\omega_k$. Each finite cover transfers to sufficiently close smooth approximants with arbitrarily small enlargement, by compactness. Choose one smooth approximant at each stage so the resulting sequence still converges to $\R^k$ and the costs stay below $(1-\delta/3)\omega_k$. Its Ricci lower bounds tend to zero. Rescale once more by the fixed factor $(1-\tau)^{-1}$. For sufficiently small $\tau$ this gives a sequence of smooth pointed manifolds converging to $\R^k$ with Ricci bounds $-\lambda_j\to0$ and unit ball costs uniformly below $\omega_k$.

Write $B_t$ for the concentric balls in this sequence. Apply \cite[Theorem~1.2, (1.5), (1.8) and (1.23)]{CheegerColdingII} with radius one, choosing the comparison radii tending to infinity sufficiently slowly. The resulting harmonic maps $\Phi_j:B_3\to\R^k$ have uniformly bounded Lipschitz constants on $B_1$ and satisfy
$$
 \vol_{\R^k}(\Phi_j(B_1))\ge\omega_k-o(1),\qquad
 \avg_{B_1}|\Gr(\Phi_j)-I_k|\longrightarrow0 .
$$
Here \cite[(1.23)]{CheegerColdingII} gives the mean Gram estimate using the gradient bound. To control arbitrarily small covering radii we need a relative error. For each unit $a\in\R^k$ put $u=a\cdot\Phi_j$. Bochner's formula gives
$\Delta(|\nabla u|^2-1)_+\ge-C\lambda_j$ weakly on $B_1$. For fixed $0<\eta<1/4$, the local mean value inequality and Bishop--Gromov comparison give
$$
 \sup_{B_{1-\eta/2}}(|\nabla u|^2-1)_+
 \le C(n,\eta)\left(\avg_{B_1}|\Gr(\Phi_j)-I_k|+\lambda_j\right)=o_\eta(1).
$$
Indeed the balls of radius $\eta/4$ used here have volume at least $c(n,\eta)\vol B_1$. The estimate is uniform in $a$.

For $x,y\in B_{1-\eta}$ at distance less than $\eta/2$, integrate along a minimizing segment to bound the image distance by $(1+o_\eta(1))d(x,y)$. For larger distances take the straight segment between the corresponding points in the Euclidean limit ball, subdivide into at most $C(\eta)$ pieces of length at most $\eta/8$ and pull the division points back by a Gromov--Hausdorff correspondence. They lie in $B_{1-\eta+o(1)}$ by convexity. Joining consecutive points by minimizing segments gives a path in $B_{1-\eta/2}$ of length at most $d(x,y)+o_\eta(1)$, uniformly in the pair. Since $d(x,y)\ge\eta/2$, the same relative bound holds. Thus every covering ball of radius $r$ meets $B_{1-\eta}$ in a set whose image has diameter at most $2(1+o_\eta(1))r$. The Euclidean isodiametric inequality, followed by the infimum over covers, gives
$$
 \vol_{\R^k}(\Phi_j(B_{1-\eta}))\le (1+o_\eta(1))^k\sphcost_k(B_1).
$$
Finally the shell $B_1\setminus B_{1-\eta}$ is covered by $C(k)\eta^{1-k}$ balls of radius $4\eta$ for large $j$, by transferring a net of the Euclidean shell. Its image has volume at most $C(n)\eta$ by the original Lipschitz bound. Taking $j\to\infty$ and then $\eta\downarrow0$ gives the contradiction.
		\end{proof}

		\begin{lem}\label{spherical-content:cover}
For Borel $E\subset X$ one has $\sphcost_k(E)\le\mu(E)$.
		\end{lem}

		\begin{proof}
A Hausdorff null set has zero content by enclosing small sets in balls of radius slightly greater than their diameter. On the set of unit density use arbitrarily small balls contained in an open set $O\supset E$ and satisfying $\omega_k s^k\le(1+\delta)\mu(B_s)$. The Vitali covering theorem gives a disjoint selection covering almost all of $E$, since $\mu$ is asymptotically doubling at almost every point. Thus the cost is bounded by $(1+\delta)\mu(O)$. Use outer regularity and let $\delta$ decrease to zero.
		\end{proof}

\section{The limiting cost measure}

		\begin{proof}[Proof of Theorem~\ref{spherical-content:main}]
Embed the bounded regions under consideration into a common compact metric space realizing convergence. The closed target ball is the closure of the open ball by the length property. Its content equals the open ball content by the null sphere assumption. Finite open covers of the closed ball transfer to the approximants, giving the upper bound even for closed source balls.

\notationanchor{cost}Pass to a subsequence realizing the lower limit for open balls. Choose covers $B_{r_{ij}}(z_{ij})$ of cost within $1/i$ of the infimum, discarding balls missing the set. Costs are bounded. Sort radii in decreasing order, padding by zero if necessary. The centers stay in a fixed bounded region. After passage to a subsequence each pair tends to $(r_j,z_j)$ in radius and center, and
$$
 \sigma_{\mathrm{cov},i}=\sum_j\omega_k r_{ij}^k\delta_{z_{ij}}\ \rightharpoonup\ \sigma_{\mathrm{cov}} .
$$
Finite partial sums show $\sigma_{\mathrm{cov}}\ge\sum_{r_j>0}\omega_k r_j^k\delta_{z_j}$. Put
$$
 E=B_R(p)\setminus\bigcup_{r_j>0}\cb_{r_j}(z_j).
$$
We claim $\sigma_{\mathrm{cov}}|_E\ge\mu|_E$.

Fix $\zeta>0$. For $\mu$-almost every $x\in E$ only finitely many positive-radius indices satisfy $d(x,z_j)\le(1+1/\zeta)r_j$. Indeed restrict to the countable exhaustion of density points where $\mu(B_s(x))\le 2\omega_k s^k$ for $s<1/m$, for integers $m$. Each enlarged ball meeting such a set lies in a ball of three times its enlarged radius centered on that set, so the measures of these intersections are summable, ignoring finitely many large radii. Apply Borel--Cantelli.

Choose such an $x$ and $x_i\to x$. Fix $s>0$ smaller than $R-d(p,x)$ and all the gaps $d(x,z_j)-r_j$ on this finite list. Then eventually every covering ball meeting $B_s(x_i)$ has radius at most $\zeta s$. Otherwise along a subsequence its index is bounded by the cost bound, and some fixed index has $r_j\ge\zeta s$, $d(x,z_j)\le r_j+s$. This index belongs to the finite list just obtained. But its gap is at most $s$, a contradiction.

Since $B_s(x_i)\subset B_{R_i}(p_i)$ for large $i$, these balls cover $B_s(x_i)$. Their centers lie within $(1+\zeta)s$ of $x_i$. Closed-set semicontinuity in the common space implies
$$
 \sigma_{\mathrm{cov}}(\cb_{(1+2\zeta)s}(x))\ge\liminf_i \sphcost_k(B_s(x_i)).
$$
Enlarge the closed ball on the left to $B_{(1+3\zeta)s}(x)$. At the unit density points the ball covering relation is Vitali for $\mu$ by asymptotic doubling. The differentiation theorem for measures therefore gives $\sigma_{\mathrm{cov}}(B_t(x))/\mu(B_t(x))\to \myd(\sigma_{\mathrm{cov}})_{\rm ac}/\myd\mu(x)$ for $\mu$-almost every $x$, including zero density for the part singular to $\mu$. By Lemma~\ref{spherical-content:local} the limit on $E$ is at least $(1+3\zeta)^{-k}$. Taking a countable sequence $\zeta\downarrow0$ proves the claim.

All persistent centers lie outside $E$. Enlarging the persistent balls by arbitrarily small total cost and applying Lemma~\ref{spherical-content:cover} gives
$$
 \sphcost_k(B_R(p))\le\sum_{r_j>0}\omega_k r_j^k+\mu(E)
 \le\sigma_{\mathrm{cov}}(X)=\lim_i \sphcost_k(B_{R_i}(p_i)).
$$
This proves both versions.
		\end{proof}

If $\mu(B_s(x))\le\omega_k s^k$ for all balls, every cover costs at least $\mu(E)$. In that case the target content is precisely volume. This applies in particular to noncollapsed targets with nonnegative Ricci lower bound.

\hypersetup{bookmarksdepth=0}

\chapter{Nonmanifold points and the topology of metric balls}\label{ch:small-fibers}
\hypersetup{bookmarksdepth=1}

\notationanchor{topset}Let $\Stop$ denote the points of a noncollapsed $n$-dimensional Ricci limit $X$ having no open neighborhood homeomorphic to $\R^n$. Cheeger and Colding \cite[Conjecture~0.7]{CheegerColdingI} ask whether the interior of $X\setminus\sing^{n-4}$ is a manifold. Naber \cite[Conjecture~2.4]{NaberQuestions} asks whether one can obtain a manifold by deleting a set of Hausdorff codimension at least three.

For noncollapsed limits of three-manifolds, Simon and Topping \cite{SimonTop} proved local manifold regularity. McLeod and Topping \cite{McTop} give a global homeomorphism to a smooth three-manifold that is bi-H\"older on compact sets. Under collapse, even essential dimension three admits examples without any open manifold region \cite{ZhouHoles}.

A different distinction arises even with fixed topology. For $n\ge4$, Zhou \cite[Theorem~1.1 and the following remark]{ZhouTori} constructs metrics on $T^n$ whose noncollapsed limit is a topological orbifold. At each singular point the tangent cone is $C(S^3/Q_8)\times\R^{n-4}$, where $Q_8$ is the quaternion group. These points belong to $\sing^{n-4}$ and hence give no obstruction to either assertion.

Nifa gave negative answers to both questions. In \cite[Corollary~1.2 and Theorem~1.3]{NifaHomology} he constructed a nonmanifold set of positive $\HH^{n-2}$ measure and, in a separate four-dimensional example, an isolated nonmanifold point with a unique tangent splitting $\R^2$. For isolated examples in dimensions $n\ge5$ see \cite[Corollary~B]{NifaTopological}. We adapt Nifa's method of inserting disk bundles near a singular axis to obtain the splitting of every tangent at every point together with a compact nonmanifold set of positive $\HH^{n-2}$ measure on which the same transverse cone occurs. Section~\ref{ball:topology} studies the topology of metric balls when $\Stop$ is empty.

\begin{maintheorem}\label{topology:main}
For every $n\ge4$ there is a pointed limit $(X,p)$ of complete connected smooth $n$-manifolds without boundary with $\Ric\ge-(n-1)g$ and uniformly positive unit ball volumes at the base points, with the following properties.
\begin{enumerate}
\item Every tangent cone at every point splits off $\R^{n-2}$. In particular $\sing^{n-4}=\varnothing$.
\item There is a compact $Z_{\rm top}\subset B_{1/2}(p)$ with $0<\HH^{n-2}(Z_{\rm top})<\infty$. At each $z\in Z_{\rm top}$ the unique tangent is $\R^{n-2}\times C(S^1_q)$, where $S^1_q$ has circumference $2\pi q$ for a fixed $0<q<1$. For every neighborhood $V$ of $z$, the image of $H_2(V;\Z)\to H_2(X;\Z)$ has infinite rank.
\item If $\HH^{n-2}(E)=0$, then $X\setminus E$ is not a topological manifold. For all sufficiently small $r>0$,
$$
 cr^2\le\HH^n(N_r(\Stop)\cap B_1(p))\le Cr^2.
$$
\end{enumerate}
\end{maintheorem}

The cones at the points of $Z_{\rm top}$ are homeomorphic to $\R^n$. Every ball about one of these points nevertheless contains infinitely many two-spheres representing independent classes in $X$. This shows why a map with small fibers, as in Theorem~\ref{small-fibers:first} below, can exist at every sufficiently small scale without giving a homeomorphism at any scale.

\section{The four-dimensional construction}

We first work on the product of the flat square torus $(\mathbb T^2,\gamma)$ of side four with the plane. Use polar coordinates $(t,\theta)$ on the plane and write $D(x,R)$ for a torus disk. All homology groups have integer coefficients.

\begin{proof}[Proof of Theorem~\ref{topology:main}]
\notationanchor{topbackground}Choose a compact set $F_{\rm top}$ of positive area and empty interior in a small coordinate square, for instance the product of two positive-length Cantor sets. Identify $F_{\rm top}$ with its copy at $t=0$. Take $x_i\notin F_{\rm top}$ with accumulation set exactly $F_{\rm top}$ and strictly decreasing radii $R_i<10^{-3}$ such that the closed disks of radii $10R_i$ are disjoint and
\begin{equation}\label{topology:radii}
 d_i=d_\gamma(x_i,F_{\rm top})>10R_i,\qquad R_i\le 2^{-i}d_i^2 .
\end{equation}
Indeed, at stage $m$ choose centers within $1/m$ of the points of a finite $1/m$-net in $F_{\rm top}$. Each of the finitely many previous disks has positive distance from $F_{\rm top}$, so the centers and then the radii can be chosen successively.

At step $j$ use the first $j$ disks. Let $\chi_i,\psi_i$ be smooth cutoffs in $d_\gamma(x,x_i)/R_i$, obtained from fixed functions with values in $[0,1]$. Take $\chi_i=1$ on $[0,6]$ and zero on $[8,\infty)$, and $\psi_i=1$ on $[6,8]$ with support in $(5,9)$. \notationanchor{topexp}Put
$$
 \delta_i=R_i^6,\qquad \underline\delta_j=\delta_j/2,\qquad
 \delta=\underline\delta_j+\sum_{i\le j}(\delta_i-\underline\delta_j)\chi_i^2,
 \qquad A_{\rm top}=\sum_{i\le j} R_i^4\psi_i .
$$
Throughout the construction $C$ is independent of $i,j$, while $C_i$ may depend on the fixed $i$th disk. Disjointness and the derivative bounds on the cutoffs give
\begin{equation}\label{topology:cutoffs}
 \underline\delta_j\le\delta\le\delta_1,\qquad
 \|A_{\rm top}\|_{C^2}+\|\delta\|_{C^2}\le C,\qquad
 |\nabla^2\delta|+\frac{|\nabla\delta|^2}{\delta}\le CA_{\rm top} .
\end{equation}
For the quotient use $\delta\ge(\delta_i-\underline\delta_j)\chi_i^2$ on each disk.

\notationanchor{topmetric}Fix $q=e^{-c}<e^{-1}$ sufficiently small as specified below. Set $\xi_{\rm sm}=q^{1/\delta}$ and $\eta_{\rm sm}=q^{1/\underline\delta_j}\le\xi_{\rm sm}$. For $t\le1/8$ take
\begin{align*}
 G_j&=\myd t^2+h+w^2\myd\theta^2,\qquad h=e^{-2U}\gamma,\\
 U&=A_{\rm top}\big((t^2+\eta_{\rm sm}^2)^{3/4}-\eta_{\rm sm}^{3/2}\big),\qquad
 w=qt(t^2+\xi_{\rm sm}^2)^{-\delta/2}.
\end{align*}
Extend by multiplying $U$ and $\log(w/(qt))$ by a common smooth radial cutoff equal to one up to $1/8$ and zero from $1/4$ onwards. Since $q\xi_{\rm sm}^{-\delta}=1$, $w$ extends oddly with $w_t(x,0)=1$, and $U$ extends evenly. The metric is smooth and uniformly bi-Lipschitz to the flat product. Over $D(x_i,5R_i)$ we have $A_{\rm top}=0$ and $\delta=\delta_i$, so the metric there is independent of $j\ge i$.

\section{A uniform lower Ricci bound}

For $t\ge1/8$ the estimate follows from uniform $C^2$ bounds in the transition region and local flatness beyond it. Here $q^{1/\delta}$ extends smoothly by zero at $\delta=0$. For $0<t\le1/8$ put
\notationanchor{topric}
$$
 P=\log(w/t),\quad Y=\frac{t^2}{t^2+\xi_{\rm sm}^2},\quad
 L_0=\log\frac{e}{t+\xi_{\rm sm}},\quad X_0=\frac{\delta}{t^2+\xi_{\rm sm}^2},\quad
 Q=\frac{A_{\rm top}}{\sqrt{t+\eta_{\rm sm}}} .
$$
Viewing $P$ as a function of $(t,\delta)$, we obtain
\begin{align*}
 \frac{w_t}{w}&=\frac{1-\delta Y}{t},&
 -\frac{w_{tt}}{w}&=X_0[3-(2+\delta)Y]\ge X_0/2,\\
 P_\delta&=-\tfrac12\log(t^2+\xi_{\rm sm}^2)-\frac c\delta(1-Y),&
 P_{\delta\delta}&=-2c^2\delta^{-3}Y(1-Y)\le0,\\
 tP_{\delta t}&=-Y+2(c/\delta)Y(1-Y),&
 |P_\delta|+t|P_{\delta t}|&\le CYL_0 .
\end{align*}
For the last bound, when $t\le\xi_{\rm sm}$ use $P_\delta=(c/\delta)Y-\tfrac12\log(1+t^2/\xi_{\rm sm}^2)$. When $t>\xi_{\rm sm}$ use $(1-Y)\log(1/\xi_{\rm sm})\le L_0+C$.

Both $U_{tt}$ and $U_t/t$ lie between $c_0 Q$ and $CQ$ for some $c_0>0$. Also $|U_t|+|\myd_x U_t|\le C$ and $|\myd_x U|\le Ct^{3/2}$, where $\myd_x$ differentiates in the torus variables. For every $\eps>0$ we have the quadratic form bound
\begin{equation}\label{topology:hessian}
 \frac{\hess_h w}{w}\le (CA_{\rm top}L_0^2+C)h\le(\eps Q+C_\eps)h .
\end{equation}
Indeed the corresponding expression for $\gamma$ is
$P_\delta\nabla^2\delta+(P_{\delta\delta}+P_\delta^2)\myd_x\delta\otimes\myd_x\delta$.
Use \eqref{topology:cutoffs} and the sign of $P_{\delta\delta}$. Changing the connection to that of $h$ costs at most $Ct^{3/2}L_0$. Finally
$\sqrt{t+\eta_{\rm sm}}\,L_0^2\le\sqrt{t+\eta_{\rm sm}}\log^2(e/(t+\eta_{\rm sm}))$ tends to zero as $t+\eta_{\rm sm}\downarrow0$.

The shape operator of the torus slices in $\myd t^2+h$ is $-U_t\Id$. Warping by the circle gives
\begin{align*}
 \Ric_{tt}&=2(U_{tt}-U_t^2)-w_{tt}/w,\\
 \Ric|_{T\mathbb T^2}&=\Ric_h+(U_{tt}-2U_t^2+U_tw_t/w)h-w^{-1}\hess_h w,\\
 \Ric_{\theta\theta}/w^2&=-w_{tt}/w+2U_tw_t/w-w^{-1}\Delta_h w,\\
 \Ric_{t,\cdot}|_{T\mathbb T^2}&=\myd_x U_t-w^{-1}(\myd_x w_t+U_t\myd_x w).
\end{align*}
The circle has no mixed terms. Since $\Ric_h=(\Delta_\gamma U)\gamma$ is bounded, \eqref{topology:hessian} gives lower bounds on unit vectors of $c_1(X_0+Q)-C$, $c_1Q-C$ and $c_1(X_0+Q)-C$ in the first three lines, for some $c_1>0$. The last line has norm at most
$$
 C+C Y L_0|\myd_x\delta|/t
 \le C+C\sqrt{X_0 A_{\rm top} L_0^2}\le C_\eps+\eps\sqrt{X_0 Q}.
$$
For the last step use the same smallness of $\sqrt{t+\eta_{\rm sm}}\,L_0^2$ near zero. Away from zero $X_0$ is bounded. Taking $\eps<c_1$ and using $2ab\le a^2+b^2$ gives $\Ric_{G_j}\ge-CG_j$, including the axis by continuity.

\section{The disk bundle and the boundary metrics}

\notationanchor{topcore}Let $W$ be the closed disk bundle of the complex line bundle associated to the Hopf fibration $S^3\to S^2$. Choose an orthonormal left-invariant coframe $\sigma_1,\sigma_2,\sigma_3$ of the unit round $S^3$ with $\sigma_3$ in the Hopf direction. Put $S=\pi/4$ and on $0\le s\le S$ take
$$
 \myd s^2+a^2(\sigma_1^2+\sigma_2^2)+b^2\sigma_3^2,\qquad
 b=\sin s,\quad a=\sin S+\eps(s^2-S^2).
$$
At $s=0$ the Hopf circle collapses smoothly since $b$ is odd with $b'(0)=1$ and $a$ is positive and even for small $\eps$. When $\eps=0$, the orbit sectional curvatures are $4/a^2-3b^2/a^4$ horizontally and $b^2/a^4$ in the two planes containing the Hopf direction, by the submersion formulas with Hopf connection curvature twice the horizontal area form. The principal curvatures are $0,0,b'/b$. Thus the radial, horizontal and Hopf Ricci eigenvalues are
$$
 1,\qquad (4a^2-2b^2)/a^4,\qquad 1+2b^2/a^4 .
$$
Horizontal rotations and complex conjugation at the standard base point eliminate the mixed terms. By compactness, for a fixed sufficiently small $\eps>0$ Ricci curvature stays positive and $a'(S),b'(S)>0$. Rescale to unit round boundary and let $\beta>0$ be a lower bound for the outward principal curvatures. Fix $q$ so that $(3q)^{1/3}<\beta/2$. The maps
\begin{equation}\label{topology:homology}
 H_2(S^2)\longrightarrow H_2(W)\longrightarrow H_2(W/\partial W)
\end{equation}
are isomorphisms by retraction to the zero section and the exact sequence of the pair with $\partial W=S^3$.

\notationanchor{topfamily}Fix $i\le j$ and abbreviate $R=R_i$, $\xi_i=q^{1/\delta_i}$. Near $(x_i,0)$ use $|x-x_i|=r\cos u$, $t=r\sin u$ and the polar angle $\varphi$ of $x-x_i$. Excise $r<R$. The induced boundary metric is $R^2 k_{\delta_i}$, where for $0\le p\le\delta_i$ we set
$$
 k_p=\myd u^2+\cos^2u\,\myd\varphi^2+
 \sin^2u\,(1+R^2\sin^2u/\xi_i^2)^{-p}\,\myd\theta^2.
$$
The retained side has outward normal $-\partial_r$ and principal curvatures at least $-1/R$ by the formula for $w_t/w$. Each $k_p$ closes smoothly to $S^3$ at the two ends of $[0,\pi/2]$. The last circle has radius $b_p$ with
$b_p'/b_p=(1-pY)\cot u$, now with $Y=R^2\sin^2u/(\xi_i^2+R^2\sin^2u)$ nondecreasing. The three coordinate planes diagonalize the curvature operator with eigenvalues
$$
 1,\qquad 1-pY,\qquad
 -b_p''/b_p=1-pY+pY'\cot u+pY(1-pY)\cot^2u.
$$
Thus $\Ric_{k_p}\ge2(1-\delta_i)k_p$. \notationanchor{topvolume}The volume decreases with $p$ and
$$
 \rho_{\rm vol}^3=\frac{\vol(k_{\delta_i})}{\vol(S^3)}
 \le 2q R^{-\delta_i}\int_0^{\pi/2}\cos u\,\sin^{1-\delta_i}u\,\myd u
 =\frac{2q R^{-\delta_i}}{2-\delta_i}\le 3q .
$$
Here $\delta_i=R^6$ and $R<10^{-3}$. Scale each $k_p$ down to the final volume, preserving the Ricci lower bound. To fix the volume form $\Omega_p$ pointwise along the path, solve $\myd\alpha_p=\partial_p\Omega_p$ smoothly by Hodge theory in a fixed background metric. The flow of $\iota_{V_p}\Omega_p=-\alpha_p$ pulls $\Omega_p$ back to the initial form. Reparametrizing smoothly gives a path $k(z)$, $0\le z\le1$, constant near the ends, from $\rho_{\rm vol}^2g_{S^3}$ to a pullback of $k_{\delta_i}$. Use the terminal diffeomorphism in the outer gluing.

\section{The connecting annulus and the two seams}

\notationanchor{topann}For a large $L$ depending on $i$, put
\begin{align*}
 r_0&=Re^{-L},\qquad m=R^2/(4L),\qquad z=1+L^{-1}\log(s/R),\\
 f(s)&=s(1-R^2+s^2-m\log(s/R)),\\
 g_{\mathrm{ann}}&=\myd s^2+f(s)^2 k(z),\qquad r_0\le s\le R.
\end{align*}
At the outer end $f(R)=R$ and $f'(R)=1+2R^2-m>1$. At the inner end the round radius is $\rho=\rho_{\rm vol} f(r_0)$ and $\rho_{\rm vol} f'(r_0)<\beta$. Attach $W$ with its metric multiplied by $\rho^2$. At each seam the boundary metrics agree and the two outward second fundamental forms have positive definite sum, with the sign convention that Euclidean balls are convex.

Write the shape operator of the slices as $\lambda\Id+D$ with $\lambda=f'/f$, $D=\tfrac12 k^{-1}\partial_s k$. Then $\tr D=0$ by the fixed volume form. The Gauss and Codazzi formulas give, writing the tangential part as an endomorphism,
\begin{align*}
 \Ric_{ss}&=-3f''/f-\tr(D^2),\\
 \Ric_{\mathrm{tan}}^\sharp&=f^{-2}\Ric_k^\sharp-(f''/f+2\lambda^2)\Id-\partial_s D-3\lambda D,\\
 |\Ric_{s,\mathrm{tan}}|&=|\Div D|\le C_i/(Ls^2).
\end{align*}
Indeed $s/2\le f\le2s$ and $z'=1/(Ls)$ give $|D|\le C_i/(Ls)$ and $|\partial_s D|\le C_i/(Ls^2)$. The divergence uses one tangential unit vector, contributing a factor $f^{-1}$. Since
$$
 f''=6s-m/s,\quad 0<f'\le1-3R^2/4+3s^2,\qquad
 1-\delta_i-(f')^2\ge R^2-Cs^2,
$$
the radial and tangential lower bounds are respectively
$$
 \frac{c_2R^2/L-C_i/L^2}{s^2}-C,\qquad
 \frac{c_2R^2-C_i/L}{s^2}-C
$$
with $c_2>0$ independent of $i$. Increase $L$ so that both numerators retain half their leading terms and $(C_i/L)^2<c_2^2R^4/(4L)$. This absorbs the mixed term and gives $\Ric_{g_{\mathrm{ann}}}\ge-Cg_{\mathrm{ann}}$. Joining points radially through the inner round sphere shows that the filling has intrinsic diameter at most $CR$, independently of the derivatives of the path.

In signed normal coordinates at each seam the metric is $\myd y^2+H(y)$, where $H$ is continuous, smooth on each side and $[H']=H'(0+)-H'(0-)<0$. Convolve $H$ only in $y$ with $\kappa_a=a^{-1}\kappa(y/a)$, using a smooth kernel of integral one, positive on $(-1,1)$ and zero outside. Cut back to the original metric in the outer half of a fixed collar. The singular part $[H']\kappa_a$ of the convolved second derivative contributes $-[H']\kappa_a/2$ to tangential Ricci curvature and its trace in the smoothed slice metric to radial Ricci curvature. It contributes nothing to the mixed terms.

For a fixed seam, the remaining terms are bounded since they involve at most one normal derivative or the convolution of the piecewise ordinary second derivative. Along points approaching the seam pass to a limit of $y/a$ in the extended real line. For a limit in $(-1,1)$ the positive terms diverge uniformly on unit vectors. At the endpoints or outside this interval the remaining terms tend to their respective one-sided values, and the singular contribution is nonnegative. By compactness and smooth convergence off the seam we can therefore smooth with loss at most one in the Ricci lower bound and with lengths changed by factors in $[1/2,2]$. Choose disjoint collars avoiding the zero section and keeping the outer modification inside $r<2R$. For each $i$ this choice is made once, independently of $j\ge i$.

\section{Independent homology classes in the limit}

\notationanchor{topmaps}Let $M_j$ be the resulting manifold and $K_i^{\rm ins}$ the region replacing $r\le2R_i$, including the collar. Its intrinsic diameter and the intrinsic diameter of its boundary are at most $CR_i$, by the filling estimate and the uniform comparison on the remaining shell. Each $M_j$ is complete, since only a compact part of the complete background was changed, and $\Ric_{M_j}\ge-C$. Take a density point $p$ of $F_{\rm top}$. Follow a fixed radial ray over $p$ to $t=1/2$. A small ball there of uniformly positive volume lies inside $B_1(p)$, giving noncollapse. Pass to a pointed limit $(X_4,p)$.

Project $M_j$ to the torus by sending each $K_i^{\rm ins}$ to $x_i$. On the exterior use the torus coordinate, modified on $D(x_i,3R_i)$ by sending radii up to $2R_i$ to zero and $[2R_i,3R_i]$ linearly to $[0,3R_i]$. The projection is uniformly Lipschitz and fixes $F_{\rm top}$. Conversely join two points of $F_{\rm top}$ along the axis by a shortest torus segment, replacing chords through the disks of radii $2R_i$ by shorter boundary arcs. This increases length by a factor at most $\pi/2$. Thus $F_{\rm top}$ embeds with uniform bi-Lipschitz constants in $M_j$ and, after passage to a subsequence, in $X_4$. The same detours up to the boundary of $K_i^{\rm ins}$ give
\begin{equation}\label{topology:reach}
 \sup_{y\in K_i^{\rm ins}}d_{M_j}(z,y)\le C(d_\gamma(z,x_i)+R_i)
 \qquad (z\in F_{\rm top},\ j\ge i).
\end{equation}

For fixed $i$ let $\iota_{i,j}\colon S^2\to M_j$ parametrize the zero section and let $\pi_{i,j}\colon M_j\to W_i/\partial W_i$ collapse the complement of the interior of the $i$th copy $W_i$ of $W$. Use the quotient of its fixed intrinsic metric on the target. These maps have Lipschitz bounds depending only on $i$. Indeed a path leaving the core and returning maps through the collapsed boundary point, and length inside the core controls image length. By \eqref{topology:reach} the spheres lie in a common bounded ball. Arzel\`a--Ascoli on bounded balls, using finite nets and a diagonal subsequence over radii and indices, gives limit maps $\iota_i,\pi_i$. The composition $\pi_i\iota_i$ is the fixed map inducing \eqref{topology:homology}, whereas $\pi_i \iota_\ell$ is constant for $\ell\ne i$. Applying $(\pi_i)_*$ to any finite relation proves independence of the classes $(\iota_i)_*[S^2]$ in $H_2(X_4)$. By \eqref{topology:reach} every neighborhood of each $z\in F_{\rm top}$ contains infinitely many of these spheres.

\section{All tangent cones}

Fix $z\in F_{\rm top}$ and a small scale $s$. Every $K_i^{\rm ins}$ meeting a ball of radius $C_0s$ about $z$ has $d_\gamma(x_i,z)\le C's$ by the projection. The same holds for the corresponding background regions since $10R_i<d_i$. By \eqref{topology:radii},
$$
 \sum_{d_\gamma(x_i,z)\le C's}R_i\le\sum_i 2^{-i}(C's)^2=O(s^2).
$$
For two exterior points within $O(s)$ of $z$, replace the part of a shortest path from first entry to last exit of each region by a boundary path of length at most $CR_i$. Proceed in path order. Each region is treated at most once and boundary paths meet no other region. In either metric the total added length is $O(s^2)$, and interior points are within $O(s^2)$ of a common boundary point. Take $C_0$ large enough to contain the paths in both comparisons, using first paths through $z$ and then shorter competitors. Thus the common exterior identifies the two balls up to distortion and covering errors $O(s^2)$, allowing this much increase of radius.

In the background region under consideration $t+d_\gamma(x,z)\le Cs$. On the support of $\chi_i$ this implies $d_i\le Cs+8R_i$, so $R_i=O(s^2)$ by \eqref{topology:radii}. Hence
$$
 \delta\le\underline\delta_j+Cs^{12},\qquad U\le Cs^{3/2}.
$$
Compare with $G_*=\gamma+\myd t^2+q^2t^2\myd\theta^2$. Since $w\ge qt$ we have $G_j\ge(1-Cs^{3/2})G_*$. For $t\ge s^2$ also
$$
 1\le w/(qt)\le\exp\big(2(\underline\delta_j+Cs^{12})|\log s|\big).
$$
For the reverse distance comparison, choose a shortest model path with total angular variation at most $\pi$. One can traverse a shortest angular arc in proportion to accumulated angular length, or make the angular change at the axis if the path meets it. Replace $t$ by $\max(t,s^2)$ and restore the endpoints radially. The extra model length is at most $(2+\pi q)s^2$. First letting $j\to\infty$ at each fixed $s$, then $s\downarrow0$, gives distance errors $o(s)$ on every fixed multiple of the $s$-ball. Radial errors in ball size can be removed by truncating minimizing paths from the center. Thus the unique tangent at $z$ is
$$
 \R^2\times C(S^1_q).
$$

By \eqref{topology:reach} and the accumulation set of the centers, the maximum distance from $K_i^{\rm ins}$ to $F_{\rm top}$ tends to zero uniformly in $j\ge i$. Away from $F_{\rm top}$ only finitely many fixed fillings occur locally. In a filling or its collar the limit is locally smooth. For exterior points, the torus and angular coordinates are compact and $t$ stays bounded on bounded balls. If $t\to0$ and $x\to z\in F_{\rm top}$, the background comparison and boundary detours give convergence to $z$. In all other cases one can work in a coordinate neighborhood away from the varying fillings. Leaving a slightly larger chart costs a fixed positive length by uniform metric comparison.

For $t>0$ the tensors converge locally uniformly to a continuous positive definite tensor, since $A_{\rm top},\delta$ converge uniformly and $q^{1/\delta}$ extends continuously at zero. All tangents there are Euclidean. On the remaining axis, $x\notin F_{\rm top}$, the limiting parameter $\delta_\infty$ is locally smooth. Where it is positive, $w/t\to1$ and $U\to0$ at the axis in the limiting metric, giving a continuous positive definite tensor in Cartesian coordinates. At a zero of $\delta_\infty$, nonnegativity and Taylor's theorem give $\delta\le\underline\delta_j+Cs^2$ on $D(x,C_0s)$ for all large $j$, since only finitely many cutoffs occur locally. The preceding model comparison applies since $s^2|\log s|\to0$. This exhausts the points of $X_4$.

\section{Exceptional sets and tubular volume}

For $n>4$ take products throughout with a fixed flat $\mathbb T^{n-4}$, adding $\R^{n-4}$ to every tangent. Use $\mathbb T^0$ for a point. The spheres on a fixed torus slice are detected by projection to $X_4$. In particular every tangent splits $\R^{n-2}$ and $\sing^{n-4}=\varnothing$. Rescale by a fixed factor to achieve the bound $-(n-1)$, retaining a positive lower unit volume by comparison. Write $X$ for the rescaled limit. Take the base point over $p$ and set
$$
 Z_{\rm top}=(F_{\rm top}\times\mathbb T^{n-4})\cap\cb_{1/4}(p).
$$
The density point property and the bi-Lipschitz embedding give $0<\HH^{n-2}(Z_{\rm top})<\infty$. For each $z\in Z_{\rm top}$, every set containing a neighborhood of $z$ carries infinitely many independent classes in $H_2(X)$. This rules out Euclidean neighborhoods and both open and closed Euclidean balls about $z$ at every radius.

If $\HH^{n-2}(E)=0$, then $Y=X\setminus E$ is dense since every open ball has positive $\HH^n$ measure. If $Y$ were a manifold it would be locally compact and hence open in $X$. Indeed, for $y\in Y$ take $O$ open in $X$ with $y\in O$ and $K=\overline{O\cap Y}^{\,Y}$ compact. By density $O\subset\overline{O\cap Y}^{\,X}\subset K\subset Y$. Thus any point of $Z_{\rm top}\setminus E$ would have a Euclidean neighborhood in $X$.

For small $r$ a maximal $r$-separated subset of $Z_{\rm top}$ has at least $cr^{2-n}$ points, since the $2r$-balls cover $Z_{\rm top}$ and $\HH^{n-2}(Z_{\rm top})>0$. The disjoint $r/2$-balls have volume at least $c'r^n$ each by Bishop--Gromov comparison and lie in $N_r(\Stop)\cap B_1(p)$. This gives the lower bound $cr^2$. For the upper bound fix $v>0$ below the volumes of all unit balls centered in $B_2(p)$, using volume comparison. The proof of \cite[Theorem~1.14]{CJN} gives ambient manifold charts outside $\sing^{n-2}_\eps$ for sufficiently small fixed $\eps=\eps(n,v)$ in this region. Only a chart on an open neighborhood is needed here. Hence $\Stop\subset\sing^{n-2}_\eps\subset\sing^{n-2}_{\eps,r}$ there, and \cite[Theorem~1.7]{CJN} gives the upper bound $Cr^2$. One can cover $B_2(p)$ by boundedly many unit balls with uniform noncollapse to include points just outside $B_1(p)$. The lower bound also applies to the tubular volume of points admitting no homeomorphism to a Euclidean ball at any radius in $[r,1]$, since that set contains $Z_{\rm top}$.
\end{proof}

\section{A scale-dependent neighborhood condition}

\notationanchor{good}Fix $n\ge4$, $v>0$ and $0<\tau<1/4$. A radius $s$ is good at $x$ if there is a continuous map $F_s:\cb_s(x)\to\cb_1(0^n)$ with $F_s(x)=0$, $\tau$-dense image and
$$
 F_s(y)=F_s(z)\quad\Longrightarrow\quad d(y,z)<\tau s.
$$
As in \chapref{curvature-integral}, $N_r(E)=\{y\mid d(y,E)<r\}$ denotes the open $r$-neighborhood of $E$.

		\begin{maintheorem}\label{small-fibers:first}
\notationanchor{bad}Let $(X,p)$ be a noncollapsed Ricci limit of dimension $n$ with lower bound $-(n-1)$ and $\mathcal H^n(B_1(p))\ge v>0$. For $0<r<1$ let $E_r^{\mathrm{fib}}\subset B_1(p)$ consist of points with no good radius in $[r,1]$. Then
$$
 \mathcal H^n\big(N_r(E_r^{\mathrm{fib}})\cap B_1(p)\big)\le C(n,v,\tau)r^4 .
$$
In particular, the set of points in $B_1(p)$ with no arbitrarily small good radii has Hausdorff dimension at most $n-4$.
		\end{maintheorem}

\section{A compactness argument}

		\begin{lem}
There exist $s_0,\eps>0$ depending on $n,v,\tau$ such that if $x\in B_1(p)$ and $0<s\le s_0$, then $s$ is good whenever the scaled pointed unit ball is $\eps$-close to the unit ball in an $(n-3)$-symmetric cone at its vertex.
		\end{lem}

		\begin{proof}
Otherwise take failed radii $s_i\downarrow0$ with pointed unit ball errors tending to zero. Blow up by $s_i^{-1}$. The resulting sequence is uniformly noncollapsed on bounded regions by volume comparison and subconverges to a noncollapsed Ricci limit $Y$ with nonnegative Ricci lower bound. This follows also by a diagonal choice of smooth approximants. The comparison cones subconverge on all bounded balls by homothety and precompactness of their unit balls. Their limit is $\R^{n-3}\times C(Z)$, using precompactness of the residual unit balls as closed subsets and convergence of the radial distance formulas. The closed unit ball of $Y$ agrees with that cone ball. Blowing up $Y$ at the center once more shows the entire cone is a noncollapsed Ricci limit. The transverse link is homeomorphic to $S^2$ by \cite[Theorem 1.6]{BruePigatiSemola}. Consequently its product cone has a closed unit ball homeomorphic to a Euclidean closed ball by a radius-preserving homeomorphism $H$ carrying the center to zero.

For clarity we transfer $H$ without requiring continuous Gromov--Hausdorff approximations. Let $q_i$ be pointed maps of distortion and density error $\delta_i\downarrow0$ from the rescaled closed balls to the model. Choose a finite $\delta_i$-net including the center, and a continuous partition of unity on the balls subordinate to the $2\delta_i$-balls of this net. Average the vectors $H(q_i(z))$ of net points with these weights. The average remains in the convex target and differs from $Hq_i$ uniformly by at most the modulus of continuity of $H$ at $3\delta_i$. Subtract its central value and project onto the closed ball, changing the error by $o(1)$. The image becomes dense with error tending to zero. Uniform continuity of $H^{-1}$ and the distortion bound show that every fiber has diameter tending uniformly to zero. This contradicts failure.
		\end{proof}

		\begin{proof}[Proof of Theorem~\ref{small-fibers:first}]
The same lemma permits a smaller upper cutoff $s_0$ than one. Cover $B_1(p)$ by a bounded number of balls of radius $s_0/4$, using doubling. Rescale about each center by $s_0^{-1}$. For $r<s_0/4$, points of $E_r^{\mathrm{fib}}$ in the patch fail $(n-3)$-symmetry at tolerance $\eps$ on every scale from $r/s_0$ to one in the new units. This implication holds also for the unpointed convention after reducing the tolerance. In a correspondence of distortion $\delta$ between the closed unit balls, a point $w$ of the model corresponding to the center is at distance at most $1+\delta$ from the two unit points in opposite directions from the vertex along a Euclidean factor. The average of the squared distances is $1+d(w,o)^2$, with $o$ the vertex. Hence $d(w,o)\le\sqrt{2\delta+\delta^2}$, and adjoining the pair of centers increases the distortion by at most this amount. Here $n-3\ge1$. The quantitative stratum bound \cite[Theorem~1.7]{CJN} with $k=n-4$ gives an upper bound $C(r/s_0)^4$ for the rescaled tubular volume in the unit patch. Unit noncollapse there is uniform by comparison. Sum, undo the scaling and enlarge the constant for $r\ge s_0/4$.

For points with no good radius in $(0,1/m]$, repeat the estimate with $s_0$ decreased to $\min(s_0,1/m)$. A maximal $r$-separated set of these points has at most $C_m r^{4-n}$ elements by the disjoint half-ball volume lower bounds. Take a countable union over $m$.
		\end{proof}

For $z\in Z_{\rm top}$ in Theorem~\ref{topology:main} and each fixed $0<\tau<1/4$, all sufficiently small radii are good. Indeed the entire family of rescaled closed balls converges to the unit ball in $\R^{n-2}\times C(S^1_q)$, by precompactness and uniqueness of the tangent. Dividing the arclength parameter on $S^1_q$ by $q$ gives a radius-preserving homeomorphism of the model ball to $\cb_1(0^n)$. The partition of unity construction above now works at every sufficiently small scale. The diameters of the fibers tend to zero in the rescaled metrics, while the homology obstruction holds at every radius.

In Theorem~\ref{small-fibers:first} we use maps with small fibers to formulate a quantitative version of the neighborhood question suggested by \cite[p.~414]{CheegerColdingI}. Requiring a homeomorphism would give a bad set containing $Z_{\rm top}$ at every scale, whose tubular volume is at least $cr^2$. The dimension bound on the exceptional set in \chapref{manifold-region} is consequently sharp even for the topological manifold conclusion.

\section{The topology of metric balls}\label{ball:topology}

In the collapsed examples of Hupp, Naber and Wang \cite{HuppNaberWang} and Zhou \cite{ZhouHoles,ZhouBubbles}, every nonempty open set has infinitely generated homology in a positive degree. This degree is two for Hupp, Naber and Wang and is respectively $k-1$ and three in the two constructions of Zhou described on p.~\pageref{open-manifold-history}. Here the ambient space is a manifold. Theorem~\ref{ball:every} gives infinite rank for the map from an open ball to the corresponding closed ball whenever the latter is a proper subset of the manifold. It makes no assertion of infinite rank for the map into the whole space.

\notationanchor{ballset}For $0<r\le1$ let
$$
 E_r^{\rm ball}=\{x\in B_1(p)\mid \cb_s(x)\text{ is homeomorphic to }\cb_1(0^n)
                  \text{ for no }s\in[r,1]\}.
$$
Even when $\Stop$ is empty, $E_r^{\rm ball}$ can occupy almost the entire unit ball in every dimension $n\ge4$, as Theorem~\ref{ball:smooth} shows. Homology has integer coefficients. Theorem~\ref{ball:every} will treat every center on a prescribed manifold by a Baire category argument.

		\begin{maintheorem}\label{ball:smooth}
For $n\ge4$ and $0<\xi<r<1/10$ there is a complete smooth metric $g$ on $\R^n$ with $p=0$,
$$
 \Ric_g\ge-\xi g,\qquad (1-\xi)^2g_E\le g\le(1+\xi)^2g_E,\qquad
 \vol_g B_1(p)>(1-\xi)\omega_n .
$$
\notationanchor{ballopen}There is an open set $U_{\rm ball}\subset E_r^{\rm ball}$ with
$$
 \vol_g U_{\rm ball}>(1-\xi)\vol_g B_1(p),\qquad B_1(p)\subset N_r(U_{\rm ball}).
$$
For every $x\in U_{\rm ball}$ and every $r\le s\le1$,
$$
 H_{n-1}(B_s(x))\ne0,\qquad H_{n-1}(\cb_s(x))\ne0.
$$
		\end{maintheorem}

On a fixed smooth Riemannian manifold the injectivity radius is bounded below on compact sets. The next two results concern a single limit and the same centers at all small radii.

		\begin{maintheorem}\label{ball:limit}
Let $n\ge4$ and $0<\xi<1/10$. On $\R^n$ there are complete smooth metrics $g_j$ converging uniformly in standard coordinates to a continuous Riemannian metric $g$ such that
$$
 \Ric_{g_j}\ge-\xi g_j,\qquad (1-\xi)^2g_E\le g_j,g\le(1+\xi)^2g_E.
$$
With its length distance $d$, $(\R^n,g,0)$ is a noncollapsed Ricci limit with all tangent cones isometric to $\R^n$. There is a compact $K_\infty\subset B_1(0)$ such that
$$
 \HH^n(B_1(0))>(1-\xi)\omega_n,\qquad
 \HH^n(K_\infty)>(1-\xi)\HH^n(B_1(0)).
$$
For every $x\in K_\infty$ and $0<s\le1$,
\begin{equation}\label{ball:toprank}
 \rank H_{n-1}(B_s(x))=\rank H_{n-1}(\cb_s(x))=\infty .
\end{equation}
There is also a choice of metrics and centers with the same conclusions in degree $3$ in place of $n-1$.
		\end{maintheorem}

\notationanchor{ballround}Write $S^l_{10}$ for the round $l$-sphere of radius ten, $g_{\rm rd}$ for the product metric on $S^{n-2}_{10}\times S^2_{10}$ and $\kappa_{\rm rd}=1/100$ for the sectional curvature of each factor.

		\begin{maintheorem}\label{ball:compact}
For $n\ge4$ and $0<\xi<1/10$ there are smooth metrics $g_j$ on $M=S^{n-2}_{10}\times S^2_{10}$ converging uniformly to a continuous Riemannian metric $g$ with
$$
 \Ric_{g_j}\ge(\kappa_{\rm rd}/10)g_j,\qquad
 (1-\xi)^2g_{\rm rd}\le g_j,g\le(1+\xi)^2g_{\rm rd}.
$$
Every tangent cone of the noncollapsed limit $(M,d_g)$ is Euclidean. A compact set $K_\infty\subset M$ with $\HH^n(K_\infty)>(1-\xi)\HH^n(M)$ satisfies \eqref{ball:toprank} for every $x\in K_\infty$ and $0<s\le1$. The complement in $M$ of either ball has infinitely many connected components.

For every positive integer $N$ and every $0<r\le1$, the corresponding two ranks for $g_j$ are at least $N$ for all sufficiently large $j$, uniformly for $x\in K_\infty$ and $s\in[r,1]$.
		\end{maintheorem}

For the degree $n-1$ assertions we carry out the construction with a transverse factor of dimension $n-2$ and a surface factor, treating both flat and round metrics. Taking the product of the four-dimensional flat construction with $\R^{n-4}$ gives the degree three assertion.

A sphere $\Sigma_o$ enclosing $o$ detects a hole in both balls if
$$
 \sup_{q\in\Sigma_o}d(x,q)<s<d(x,o).
$$
We first produce two minimizing segments from $o$ to $x$ with separated initial directions. An angular deformation then makes a whole sphere around $o$ closer to $x$ than $o$ is. The width of the resulting interval of radii determines how many points $o$ we need. Finally we repeat the construction in disjoint tubes with successively smaller changes of the metric tensor.

\section{Metrics supported in disjoint tubes}\label{ball:planes}

\notationanchor{ballaxes}Put $m=n-2$. Take $M={\mathcal Y}^m\times {\mathcal Z}^2$, where the factors are both Euclidean or both round of radius ten. Write $g_0=g_{\mathcal Y}+g_{\mathcal Z}$, denote the distances by $d_0,d_{\mathcal Y},d_{\mathcal Z}$, and write $\kappa=0$ or $\kappa_{\rm rd}$ for the common sectional curvature of the factors. Fix $0<r<1/10$ and $h=r/100$. Take a finite $h$-separated set $\mathcal A\subset {\mathcal Y}$, in the closed unit ball about zero in the flat case. For $a\in\mathcal A$ let $P_a=\{a\}\times {\mathcal Z}$.

Let $K_0$ be a nonempty compact set of points $x=(y,z)$ satisfying
$$
 b_0\le\min_{a\in\mathcal A}d_{\mathcal Y}(y,a)\le h_0,\qquad 0<b_0\le h_0<h .
$$
In the flat case also require $|x|\le1$. Fix $0<D<\min\{b_0/10,(h-h_0)/10\}$. We refer to the following simultaneous modification of the metric in these tubes as one layer.

		\begin{prop}\label{ball:layer}
\notationanchor{balllayer}For any $0<\sigma,\xi<1/10$ there is a complete smooth metric $g_*$ equal to $g_0$ outside the $D/2$-tubes about the $P_a$ and satisfying
$$
 (1-\sigma)^2g_0\le g_*\le(1+\sigma)^2g_0,\qquad
 \Ric_{g_*}\ge
 \begin{cases}
 -\xi g_* &\text{in the flat case},\\
 (\kappa/10)g_* &\text{in the round case}.
 \end{cases}
$$
There exists $\mu>0$ such that for each $x=(y,z)\in K_0$ and $r\le s\le1$ there are a point $o=(a,z_o)$ on an axis $P_a$ minimizing $d_{\mathcal Y}(y,a)$ and a smooth embedded sphere $\Sigma_o$ bounding a coordinate disk about $o$, with
\begin{equation}\label{ball:margin}
 d_*(x,o)>s+\mu,\qquad
 \sup_{q\in\Sigma_o} d_*(x,q)<s-\mu .
\end{equation}
Here $d_*$ is the distance of $g_*$, $d_{\mathcal Z}(z,z_o)\le3$, and the disk lies in the $d_0$-ball of radius $D/10$ about $o$.
		\end{prop}

\notationanchor{ballscales}To prove the proposition, use a small parameter $S$ and put
$$
 T=S^{11/20},\qquad B_*=(S/T)^{8/5}=S^{18/25}.
$$
The curvature estimates use $B_*|\log S|=o(T)$, and the selection of points uses $S/T^2=S^{-1/10}\to\infty$. For $o=(a,z_o)$ put
$$
 t=d_{\mathcal Y}(y,a),\quad \ell_z=d_{\mathcal Z}(z,z_o),\quad
 \lambda=(t^2+\ell_z^2)^{1/2},\quad
 C_o=\{\lambda\le S\},\quad D_o=\{\lambda\le 2T\}.
$$
We first work with one axis $P_a$ and one point $o$. We may reduce $\sigma$ in advance as a function of the fixed geometric data. Constants below may depend on these data and the successive fixed parameters, but are independent of $S$ and the number of points placed on the axes.

\subsection*{The transverse metric}

\notationanchor{balltube}In the tube about $P_a$ put $s_0(t)=t$ and $s_\kappa(t)=\sin(\sqrt\kappa\,t)/\sqrt\kappa$ for $\kappa>0$. Choose a smooth cutoff $0\le\zeta\le1$ equal to one on $[0,1/4]$ and zero on $[1/2,\infty)$. For $0<\eps<1/100$ set
$$
 \begin{aligned}
 \varpi_0(t)&=t-\eps\int_0^t\big[1-(1+v^2/S^2)^{-1/10}\big]\,\myd v,\\
 \varpi(t)&=t+\zeta(t/D)(\varpi_0(t)-t),\qquad
 \widehat \varpi(t)=\varpi(t)s_\kappa(t)/t,\\
 h_y&=\myd t^2+\widehat \varpi(t)^2g_{S^{m-1}} .
 \end{aligned}
$$
Here the angular metric is unit round. The odd extension of $\widehat \varpi$ is smooth with $\widehat \varpi'(0)=1$, so $h_y$ is smooth at $a$. We have $1-\eps\le \varpi/t\le1$. The constants below may depend on $m$ and the fixed cutoffs and are uniform in $S$ for $2T<D/4$.

For $t\le D/4$, concavity gives $1-\eps\le t\varpi'/\varpi\le1$. Direct differentiation yields
$$
 K_y=-\frac{\varpi''}\varpi=\frac{\eps t}{5\varpi}M_S(t),
 \qquad M_S(t)=\frac{S^{1/5}}{(S^2+t^2)^{11/10}} .
$$
With $b_\kappa=s_\kappa/t$ we have $|b_\kappa'/b_\kappa|\le C\kappa t$. Hence the sectional curvature of a radial plane is
$$
 -\frac{\widehat \varpi''}{\widehat \varpi}
 =K_y+\kappa+2\left(\frac1t-\frac{\varpi'}\varpi\right)\frac{b_\kappa'}{b_\kappa}
 \ge K_y+(1-C\eps)\kappa .
$$
Since $\varpi/t$ is nonincreasing here, $0<\widehat \varpi'\le s_\kappa'$. Every plane tangent to a distance sphere has curvature $(1-(\widehat \varpi')^2)/\widehat \varpi^2\ge\kappa$ when $m\ge3$. Thus for $m\ge2$ and small $\eps$,
\begin{equation}\label{ball:transverse}
 \Ric_{h_y}\ge\big(\eps M_S(t)/5+3\kappa/4\big)h_y
 \qquad (t\le D/4).
\end{equation}
For $D/4\le t\le D/2$ we have $|\varpi-t|+D|\varpi'-1|+D^2|\varpi''|\le C\eps D$, so the Ricci eigenvalues differ from $(m-1)\kappa$ by at most $C\eps/D^2$. Choose $\eps$ so that this error is less than $\xi/4$ in the flat case and $\kappa/4$ in the round case, and $\eps<\sigma/10$.

\subsection*{The longitudinal metric}

\notationanchor{ballwarp}Let $0\le\chi\le1$ be smooth, equal to one on $[0,1]$ and zero on $[2,\infty)$. For positive constants $A_0,c$ to be chosen, set
\begin{equation}\label{ball:longitudinal}
 \begin{aligned}
 \mathcal K_o&=\chi(\lambda/T)(1+\lambda^2/S^2)^{-4/5},\\
 U_{\rm ax}(t)&=\zeta(t/D) A_0 c B_*\int_t^D
       \frac{v^2}{\widehat \varpi(v)(T^2+v^2)}\,\myd v,\\
 H&=1+U_{\rm ax}(t)\big[1-\chi(\lambda/(2S))\big]+c\mathcal K_o,\qquad
 \bar g=h_y+Hg_{\mathcal Z} .
 \end{aligned}
\end{equation}
The integrand is smooth and odd near zero, so $U_{\rm ax}$ extends smoothly and evenly there. All cutoffs depending on $\ell_z$ are supported within the injectivity radius at $z_o$. The metric is smooth, $H\ge1$, and $\bar g=g_0$ for $t\ge D/2$. For several points on the same axis with mutual distances greater than $4T$, replace $\mathcal K_o$ and $\chi(\lambda/(2S))$ by their respective sums. The regions $D_o$ are disjoint. Outside their union $H=1+U_{\rm ax}(t)$, independent of both the number and the positions of the points.

We give the Ricci formulas with $\Delta=\Div\nabla$. Subscripts $y,z$ refer to $h_y,g_{\mathcal Z}$ respectively. Write $f=\tfrac12\log H$, using indices $a,b$ on the first factor and $i,j$ on the second. Then
\begin{equation}\label{ball:twistedric}
 \begin{aligned}
 \Ric_{ab}&=(\Ric_{h_y})_{ab}-2\big((\hess_y f)_{ab}+f_a f_b\big),\\
 \Ric_{ai}&=-\partial_a\partial_i f,\\
 \Ric_{ij}&=\left(\kappa-\frac12\Delta_y H
 -\frac{\Delta_z H}{2H}+\frac{|\nabla_z H|^2}{2H^2}\right)(g_{\mathcal Z})_{ij}.
 \end{aligned}
\end{equation}
Indeed the additional Christoffel symbols relative to the product $h_y+g_{\mathcal Z}$ are, up to symmetry,
$$
 \delta\Gamma^a_{ij}=-H f^a(g_{\mathcal Z})_{ij},\quad
 \delta\Gamma^i_{aj}=f_a\delta^i_j,\quad
 \delta\Gamma^i_{jk}=\delta^i_j f_k+\delta^i_k f_j-(g_{\mathcal Z})_{jk} f^i
$$
with indices raised by the corresponding product factors. Contracting gives the first two lines. In the last line the two-dimensional conformal term is $(\kappa-\Delta_z f)g_{\mathcal Z}$ and the transverse contribution is $-H(\Delta_y f+2|\nabla_y f|^2)g_{\mathcal Z}$.

\subsection*{The Ricci bound across the cutoffs}

\notationanchor{ballkernel}Put $P_S(\lambda)=S^{8/5}(S^2+\lambda^2)^{-9/5}$. On $\lambda\le T$,
$$
 -(\Delta_y+\Delta_z)\mathcal K_o
 =\frac85 P_S(\lambda)\left(
 2+(m-1)\frac{t\widehat \varpi'}{\widehat \varpi}
   +\frac{\ell_z s_\kappa'(\ell_z)}{s_\kappa(\ell_z)}
   -\frac{18\lambda^2}{5(S^2+\lambda^2)}\right).
$$
The bracket is at least $1/3$ for small $S$, since $m\ge2$, $t\widehat \varpi'/\widehat \varpi\ge1-\eps-C\kappa t^2$ and $\ell_z s_\kappa'(\ell_z)/s_\kappa(\ell_z)\ge1-C\kappa\ell_z^2$. In the product metric $h_y+g_{\mathcal Z}$ we have
$$
 |\nabla^2 \mathcal K_o|+|\nabla \mathcal K_o|^2\le C P_S(\lambda)
 \quad(\lambda\le2T),\qquad P_S(\lambda)\le M_S(t).
$$
In fact $\nabla^2(\lambda^2)$ is bounded by the same radial formulas and $\lambda^2P_S(\lambda)\le1$. On $T\le\lambda\le2T$ the derivatives of the cutoff add at most $CB_*/T^2$ to the Hessian, with $P_S(\lambda)$ comparable to $B_*/T^2$ there.

To compensate for this loss we use the Laplacian of $U_{\rm ax}$. By \eqref{ball:longitudinal}, $0\le U_{\rm ax}\le C A_0cB_*\log(2D/T)=o(T)$ for fixed $A_0,c$. For $t\le D/4$,
\begin{equation}\label{ball:compensation}
 \begin{aligned}
 -\Delta_y U_{\rm ax}&=\frac{2 A_0 c B_* t T^2}{\widehat \varpi(t)(T^2+t^2)^2}
             -(m-2)\frac{\widehat \varpi'}{\widehat \varpi}U_{\rm ax}',\\
 |\hess_y U_{\rm ax}|+|\nabla_y U_{\rm ax}|^2&\le\frac{C A_0 c B_*}{T^2+t^2}.
 \end{aligned}
\end{equation}
The first term comes from $-(\widehat \varpi U_{\rm ax}')'/\widehat \varpi$ and the second is nonnegative. The Hessian estimate follows from $U_{\rm ax}''$ and $\widehat \varpi'U_{\rm ax}'/\widehat \varpi$, taking $S$ small enough that $A_0cB_*\le1$. For $t\le2T$ the first term alone is at least $2A_0cB_*/(25T^2)$. The transverse error is small compared with \eqref{ball:transverse} since
$$
 \frac{B_*}{(T^2+t^2)M_S(t)}
 \le B_* S^{-1/5}(S^2+t^2)^{1/10}\le C S^{13/25}.
$$
On $2S\le\lambda\le4S$ the derivatives of the cutoff removing $U_{\rm ax}$ contribute at most
$$
 C A_0cB_*(1+\log(2D/T))/S^2=o(cP_S(\lambda))
$$
to the Hessian in all directions, by $|U_{\rm ax}'|\le C A_0 c B_*/T$. On $\lambda\le2S$ the term involving $U_{\rm ax}$ vanishes.

Choose $A_0$ large enough that \eqref{ball:compensation} on $T\le\lambda\le2T$ dominates the entire loss from $c\mathcal K_o$, leaving $-(\Delta_y+\Delta_z)H\ge cP_S(\lambda)/4$ there. The same bound on $\lambda\le T$ follows from the lower bound for $-(\Delta_y+\Delta_z)\mathcal K_o$ and the inner cutoff estimate. In \eqref{ball:twistedric}, replacing $H^{-1}\Delta_zH$ by $\Delta_zH$ costs at most $C(c+o(1))cP_S(\lambda)$. The mixed derivatives of $\log H$ are bounded by $CcP_S(\lambda)$. Indeed, away from the inner cutoff the additional product is bounded by $C|\nabla U_{\rm ax}|c|\nabla \mathcal K_o|$, and $|\nabla U_{\rm ax}|=o(1)$ while $P_S(\lambda)\ge P_S(2T)\to\infty$ on this region.

Thus, writing $\mathcal T=\Ric_{\bar g}-(\kappa/4)\bar g$, for small $c$ and then small $S$ we have in $\bar g$-orthonormal frames on $\lambda\le2T$
$$
 \mathcal T_{zz}\ge c_2 c P_S(\lambda)\Id,\qquad
 |\mathcal T_{yz}|\le Cc P_S(\lambda),\qquad
 \mathcal T_{yy}\ge \frac{\eps}{10}M_S(t)\Id .
$$
Here $c_2>0$ is independent of $c,S$. For the transverse estimate use $c/\eps$ small in \eqref{ball:transverse}. Choose $c$ also to satisfy $C^2c<c_2\eps/40$. Since $P_S\le M_S$, half of the two diagonal bounds absorb the mixed term.

Outside the $D_o$ with $t\le D/4$, the mixed tensor is zero and \eqref{ball:transverse} and \eqref{ball:compensation} give $\mathcal T\ge0$. On $D/4\le t\le D/2$ the Hessian and squared gradient of $U_{\rm ax}$ are bounded by $CA_0cB_*/D^2$, which tends to zero. This proves $\Ric_{\bar g}\ge-\xi\bar g$ in the flat case and $\Ric_{\bar g}\ge(\kappa/4)\bar g$ in the round case. Since $1-\eps\le \varpi/t\le1$ and $1\le H\le 1+c+o(T)$, we can also make the relative change of lengths less than $\sigma/3$ by our choice of $c$ and $S$.

\subsection*{The rescaled metric about a target}

\notationanchor{ballmodel}Use product normal coordinates $(S V_y,S V_z)$ for $g_0$ about $o$, with $V_y\in\R^m$, $V_z\in\R^2$ and $v=|V_y|$. Write $\widetilde \varpi$ for $\varpi_0$ with $S=1$. On $|V_y|^2+|V_z|^2<4$ the metrics $S^{-2}\bar g$ converge smoothly as $S\downarrow0$ to
\begin{equation}\label{ball:scaledcore}
 \myd v^2+\widetilde \varpi(v)^2g_{S^{m-1}}
 +\big[1+c(1+|V_y|^2+|V_z|^2)^{-4/5}\big]|\myd V_z|^2 .
\end{equation}
In the flat case equality holds for every sufficiently small $S$. In the round case the transverse radius in scaled units is $\widetilde \varpi(v)s_\kappa(Sv)/(Sv)$, and the scaled longitudinal metric in normal coordinates converges smoothly to the Euclidean metric. These formulas extend smoothly to $S=0$ also at the coordinate origins. On the closed unit coordinate ball $C_o$, both $S^2P_S(\lambda)$ and $S^2M_S(t)$ are bounded below by positive constants. The preceding block estimates therefore give a common strictly positive Ricci lower bound for the rescaled metrics there. Including $S=0$ and allowing orthogonal changes of frames in the two factors gives a compact smooth family.

\section{Two minimizing segments with separated directions}

For the moment retain only one tube and one point $o=(a,z_o)$ on its axis. Fix $x=(y,z)\in K_0$ for which $a$ is nearest and $r/4\le d_{\mathcal Z}(z,z_o)\le2$. We use lengths in units of $S$ within $C_o$. In ${\mathcal Y}$ reflect across a totally geodesic hypersurface containing $a$ and $y$. In ${\mathcal Z}$ reflect across the geodesic through $z_o$ and $z$. In the round case use great spheres. Both reflections preserve $\bar g$ and fix $x,o$. Their common fixed set $\mathcal F$ is totally geodesic of dimension $m$.

\notationanchor{ballfermi}Choose local coordinates $\mathbf s$ on $\mathcal F$ centered at $o$ by restricting the scaled product coordinates. The two normal lines on which the reflections change sign have a parallel orthonormal frame along $\mathcal F$ locally. Indeed the normal connection preserves the two eigenspaces, and a unit section of a line bundle is parallel for a metric connection. Use this frame in Fermi coordinates $(\mathbf s,\zeta')$, with $\zeta'\in\R^2$, $\varrho=|\zeta'|$ and polar angle $\varphi$ in the normal plane. Writing $h_{\mathcal F}$ for the induced metric, we have
\begin{equation}\label{ball:fermi}
 g_{\rm mod}=g_{\rm prod}+E,\qquad
 g_{\rm prod}=h_{\mathcal F}+\myd\varrho^2+\varrho^2\myd\varphi^2,\qquad
 |\partial^i E|\le C\varrho^{2-i}\quad(0\le i\le2).
\end{equation}
Here $g_{\rm mod}=S^{-2}\bar g$ in the scaled chart. The estimates use Cartesian normal coordinates. The first normal derivatives of the metric vanish on $\mathcal F$ by total geodesicity, parallelism of the frame and the normal exponential construction. Taylor's formula gives \eqref{ball:fermi}, uniformly on a common neighborhood by compactness. In these coordinates each reflection reverses one normal coordinate.

\subsection*{Increasing the cost of paths in the fixed set}

Choose $0<a_0<1/20$ so small that $|\mathbf s|\le4a_0$, $\varrho\le2a_0$ lie in this neighborhood and inside the product coordinate ball of radius $1/2$. Take $\psi(\mathbf s)$ to be the square of a smooth radial cutoff supported in $a_0<|\mathbf s|<4a_0$ and equal to one for $2a_0\le|\mathbf s|\le3a_0$. Choose $c_1>0$ small and then $\eta>0$ small. \notationanchor{ballbend}Set
$$
 b=\eta^{5/4},\qquad J=b^2+\varrho^2,\qquad
 L_b=\log(1+b^{-2}),\qquad u_b=\log(1+\varrho^2/b^2).
$$
For $0\le\varrho\le a_0$ put
$$
 \begin{aligned}
 B&=1+c_1\eta\psi(1-u_b/L_b-u_b^2/L_b^2),\\
 \varrho A&=\int_0^\varrho
 \big(1-\eta\psi\log(1+v^2/b^2)/L_b\big)\,\myd v .
 \end{aligned}
$$
Extend these formulas to $2a_0$ and multiply $A-1,B-1$ by a fixed smooth cutoff equal to one up to $a_0$ and zero from $2a_0$ onwards. Replace $g_{\rm mod}$ by
\begin{equation}\label{ball:first}
 B^2 h_{\mathcal F}+\myd\varrho^2+\varrho^2 A^2\myd\varphi^2+E .
\end{equation}
The functions are smooth and even in $\varrho$ with $A(\mathbf s,0)=1$. Thus \eqref{ball:first} is smooth across $\mathcal F$, preserves both reflections and changes lengths by a relative $O(\eta)$. It agrees with the initial metric near $o$ and near $\partial C_o$.

A minimizing segment from $o$ cannot stay in $\mathcal F$ up to $|\mathbf s|=4a_0$. Otherwise translate this part of the segment to $\zeta'=b e$ for a fixed unit vector $e$ and join its endpoints back by normal segments of total length $O(b)$. The length of this initial portion is uniformly bounded by comparison with the straight coordinate segment. Along the translate the factor $B$ decreases by at least $c_1\eta\psi\log 2/L_b$, whereas $E$ changes the length by $O(b^2)$. Crossing $2a_0\le|\mathbf s|\le3a_0$ requires a fixed positive $h_{\mathcal F}$-length. Since $b=o(\eta/L_b)$, the new path is shorter.

\subsection*{The Ricci estimate in two normal dimensions}

First omit $E$. Write $\beta=B_\varrho/B$ and $\alpha=A_\varrho/A$. On the base $\myd\varrho^2+B^2h_{\mathcal F}$ the shape operator of the slices is $\beta\Id$. Warping the circle by $\varrho A$ subtracts $(\varrho A)^{-1}\hess(\varrho A)$ on the base and gives $-(\varrho A)^{-1}\Delta(\varrho A)$ in the unit circle direction. Thus in corresponding orthonormal frames the changes from $g_{\rm prod}$ in the radial, tangential and circle blocks are, up to $O(\eta)$,
$$
 \begin{aligned}
 R_\varrho&=-m B_{\varrho\varrho}/B-(\varrho A)_{\varrho\varrho}/(\varrho A),\\
 R_{\mathbf s}&=-B_{\varrho\varrho}/B-(m-1)\beta^2-\beta(1/\varrho+\alpha),\\
 R_\varphi&=-(\varrho A)_{\varrho\varrho}/(\varrho A)-m\beta(1/\varrho+\alpha).
 \end{aligned}
$$
The middle expression multiplies the identity. The omitted terms arise from the intrinsic curvature of $B^2h_{\mathcal F}$ and tangential derivatives of $A$, whose differences from the original terms are $O(\eta)$. The only mixed term is
$$
 -(m-1)\myd_{\mathbf s}\beta-
 \frac{\myd_{\mathbf s}(A+\varrho A_\varrho)-\beta\varrho\myd_{\mathbf s}A}{\varrho A}.
$$
For $0<\varrho\le a_0$ direct differentiation gives
$$
 \begin{aligned}
 -\frac{(\varrho A)_{\varrho\varrho}}{\varrho A}
 &=\frac{2\eta\psi}{L_b J A},\\
 -B_{\varrho\varrho}-B_\varrho/\varrho
 &=c_1\eta\psi\left[
 \left(\frac1{L_b}+\frac{2u_b}{L_b^2}\right)\frac{4b^2}{J^2}
 +\frac{8\varrho^2}{L_b^2J^2}\right]
 \ge\frac{4c_1\eta\psi}{L_b^2J}.
 \end{aligned}
$$
Also $|B_{\varrho\varrho}|\le Cc_1\eta\psi/(L_bJ)$ and
$|\beta|+|\alpha|\le C\eta\psi\varrho/(L_bJ)$. For the latter estimate on $A$, integrate by parts in its definition and use $\int_0^\varrho v^2/(b^2+v^2)\,\myd v\le\varrho^3/J$. Since $\beta\le0$ and $(\varrho A)_\varrho>0$, the last term in $R_\varphi$ is nonnegative. In $R_{\mathbf s}$ the terms $(m-1)\beta^2$ and $|\alpha\beta|$ together are at most $C_m c_1\eta^2\psi^2/(L_b^2J)$. Taking $c_1$ small in terms of $m$, then $\eta$ small, gives a common lower bound $c_2\eta\psi/(L_b^2J)$ for all three blocks, with $c_2>0$ fixed.

Since $|\myd_{\mathbf s}\psi|\le C\sqrt\psi$ and $u_b/L_b\le C\varrho/\sqrt J$, the mixed norm is bounded by $C\eta\sqrt\psi/\sqrt J$. In particular
$$
 \frac{\eta\sqrt\psi/\sqrt J}{1+\eta\psi/(L_b^2J)}
 \le\tfrac12\sqrt\eta\,L_b=o(1).
$$
\notationanchor{ballperturb}To restore $E$, let $\mathcal P$ be the difference of \eqref{ball:first} and $g_{\rm mod}$. In Cartesian coordinates $|\partial^i\mathcal P|\le C\eta\varrho^{-i}$ for $0\le i\le2$ and $\varrho>0$, by the formulas above and the derivatives of the angular projections. We claim that
$$
 \begin{aligned}
 &\Ric(g_{\rm prod}+E+\mathcal P)-\Ric(g_{\rm prod}+E)\\
 &\qquad-\Ric(g_{\rm prod}+\mathcal P)+\Ric(g_{\rm prod})=O(\eta).
 \end{aligned}
$$
Indeed the terms linear in second derivatives have coefficients smooth in the metric. Those containing $\partial^2\mathcal P$ gain a factor $O(|E|)$, and those containing $\partial^2 E$ gain $O(|\mathcal P|)$. For products of first derivatives the possibly large terms are controlled by
$|\partial E||\partial\mathcal P|+|E|(|\partial\mathcal P|+|\partial\mathcal P|^2)=O(\eta)$.
All remaining coefficients are controlled by smoothness and \eqref{ball:fermi}. The change of unit frames in comparing the bounded initial Ricci tensors also costs $O(\eta)$. The original uniform positive Ricci bound and the positive diagonal increments absorb the errors, including at $\varrho=0$ by continuity. In the fixed cutoff annulus the entire change is $O(\eta)$ in $C^2$. This proves a uniform strictly positive lower bound throughout $C_o$.

\subsection*{Separation at the center}

The normal component of the initial velocity of every unit minimizing segment from $o$ to $x$ now has a uniform positive lower bound. Stop each segment at first exit from the product coordinate ball of radius $1/2$. Its length in scaled units is bounded above by comparison with a straight segment. If the normal components approached zero, compactness of the smooth family and continuous dependence of geodesics would give a limiting segment in the totally geodesic fixed set reaching that boundary. It minimizes against all competitors inside the core, contradicting the preceding shortening argument. The composition of the reflections reverses the normal component and fixes both endpoints. We thus obtain two minimizers with initial directions separated by some angle $\gamma>0$, uniformly for all the choices made above.

\section{An angular deformation and a strict distance inequality}\label{ball:angular}

We continue in units of $S$ and use the volume-preserving deformation of the angular metric in \cite[Section~3, in particular Proposition~3.1]{CNB}. We shall make the two directions at $o$ nearly antipodal. A small decrease in the lengths of circular arcs will then give a shorter path from $x$ to every point of a sphere surrounding $o$ than to $o$ itself.

\notationanchor{ballnormal}In the common normal chart about $o$ write the metric as $\myd u^2+u^2 {\mathfrak h}_u$, where ${\mathfrak h}_0$ is the unit round metric on $S^{n-1}$. Take $\rho>0$ small enough that $u\le3\rho$ lies in the region unchanged by the first modification. The normal coordinate expansion gives
$$
 {\mathfrak h}_u-{\mathfrak h}_0=O(u^2),\qquad \partial_u {\mathfrak h}_u=O(u),\qquad \partial_u^2 {\mathfrak h}_u=O(1)
$$
in angular $C^2$ norm, uniformly over the compact family of models.

Fix a small $0<\delta<1/20$. For each ordered pair of directions separated by at least $\gamma$ there is a smooth isotopy $\Psi_v$, $0\le v\le1$, preserving round volume, starting at the identity and carrying the pair to two prescribed antipodal points. Indeed we can move the two points successively to distinct temporary positions disjoint from both pairs and then to their destinations, avoiding the other point at each move. In a chart we can make the volume form Euclidean by integrating its density in one coordinate. After rotating these coordinates, a short translation is realized by the flow of the divergence-free field $(\partial_2 h,-\partial_1 h,0,\ldots,0)$, where $h$ is compactly supported and agrees with a multiple of the second coordinate near the translation segment. Subdivide the paths and reparametrize the flows to be stationary near their endpoints.

Allowing angular error less than $\delta/10$ at each destination, one isotopy works on a neighborhood of the pair. Compactness gives a finite list. For a suitable member the final directions $e_1,e_2$ of our two segments satisfy
$$
 \min_{i=1,2}\angle(e,e_i)\le\pi/2+\delta/10\qquad(e\in S^{n-1}).
$$

\notationanchor{ballpolar}For large $L$ put
$$
 u_*=\rho e^{-L},\qquad \tau=\log(\rho/u),\qquad
 a_1=\delta/(4L),\qquad F(u)=u(1-\delta+a_1\tau).
$$
On $u_*\le u\le\rho$ use $\myd u^2+F^2 {\mathfrak h}(u)$ in polar labels $(u,\theta)$. Keep ${\mathfrak h}={\mathfrak h}_u$ up to $\tau=L/4$, then multiply ${\mathfrak h}_u-{\mathfrak h}_0$ by a smooth cutoff in $\tau/L$ vanishing from $\tau=L/3$ onwards. For $\tau\ge L/3$ put ${\mathfrak h}=\Psi_{v(u)}^*{\mathfrak h}_0$, where $v(u)$ is a fixed smooth function of $\tau/L$ equal to zero up to $1/2$ and to one from $3/4$ onwards. On $\rho\le u\le2\rho$ retain ${\mathfrak h}_u$ and cut the displayed expression for $F-u$ smoothly to zero. This last change is $O_\rho(\delta)$ in $C^2$ and preserves strictly positive Ricci curvature for small $\delta$.

\subsection*{Curvature of the annulus}

\notationanchor{ballshape}Put $P_{\rm ang}=\tfrac12 {\mathfrak h}^{-1}\partial_u {\mathfrak h}$ and $W_{\rm pol}=(F'/F)\Id+P_{\rm ang}$, the shape operator of the slices. With tangential Ricci tensors viewed as endomorphisms, the Gauss and Codazzi equations give
$$
 \begin{aligned}
 \Ric_{uu}&=-(n-1)F''/F-\tr P_{\rm ang}'-2(F'/F)\tr P_{\rm ang}-\tr(P_{\rm ang}^2),\\
 \Ric_{\rm tan}&=F^{-2}\Ric_{\mathfrak h}-W_{\rm pol}'-(\tr W_{\rm pol})W_{\rm pol},\\
 \Ric_{u\,\cdot}&=\Div W_{\rm pol}-\myd\tr W_{\rm pol} .
 \end{aligned}
$$
Here divergence and the last differential are taken along a slice. On $u_*\le u\le\rho$,
$$
 F'=1-\delta+a_1\tau-a_1,\qquad F''=-a_1/u,\qquad 1-(F')^2\ge c\delta .
$$
Where ${\mathfrak h}={\mathfrak h}_u$, the tensor $P_{\rm ang}=O(u)$ is unchanged, $\Ric_{{\mathfrak h}_u}=(n-2)\Id+O(u^2)$ and $F'/F-1/u=-a_1/F$. The radial and tangential increments over the original metric are therefore
$$
 \frac{(n-1)a_1}{uF}+O(\delta),\qquad
 \left(\frac{(n-2)(1-(F')^2)}{F^2}+\frac{a_1}{uF}\right)\Id+O(\delta).
$$
The mixed entries in corresponding unit frames are multiplied by $u/F=1+O(\delta)$. They were uniformly bounded, so the original positive lower bound absorbs all errors for small $\delta$.

During the cutoff to ${\mathfrak h}_0$ we have $|P_{\rm ang}|+|\nabla^{\mathfrak h} P_{\rm ang}|=O(u)$, $|P_{\rm ang}'|=O(1)$ and $\Ric_{\mathfrak h}=(n-2)\Id+O(u^2)$. The errors relative to round slices are $O(1)$ in unit frames. Since $u\le\rho e^{-L/4}$, the lower bound $ca_1/u^2$ for the round case absorbs these errors for large $L$.

On the region with ${\mathfrak h}=\Psi_{v(u)}^*{\mathfrak h}_0$ we have $\Ric_{\mathfrak h}=(n-2)\Id$ and $\tr P_{\rm ang}=0$ by preservation of the volume form. Differentiation gives $|P_{\rm ang}|+|\nabla^{\mathfrak h} P_{\rm ang}|\le C/(Lu)$ and $|P_{\rm ang}'|\le C/(Lu^2)$, uniformly over the finite list. In unit frames the radial and tangential lower bounds and the mixed norm bound are respectively
$$
 \frac{c\delta/L-C/L^2}{u^2},\qquad
 \frac{c\delta-C/L}{u^2},\qquad
 \frac{C}{Lu^2}.
$$
For sufficiently large $L$ the first two are positive and their product exceeds the square of the third.

\subsection*{A smooth center with positive curvature}

\notationanchor{ballcap}On the punctured annulus use the actual normal coordinate angle $\vartheta=\Psi_{v(u)}(\theta)$, taking $v=0$ on the outer part. On $0\le u\le u_*$ define the metric directly in this angle as $\myd u^2+F^2 {\mathfrak h}_0$. We require $F(0)=0$, $F'(0)=1$ and $-F''=H_{\rm cap}$, where
$$
 \int_0^{u_*} H_{\rm cap}\,\myd u=3\delta/4+a_1,\qquad
 \int_0^{u_*} uH_{\rm cap}\,\myd u=a_1u_* .
$$
Begin with $H_{\rm seed}(u)=a_1u/(10u_*^2)$. It contributes $a_1/20$ and $a_1u_*/30$ to these integrals. Add a nonnegative cutoff of $a_1/u-H_{\rm seed}$ in a sufficiently thin collar of $u_*$ to obtain $a_1/u$ near the seam. Its contributions can be made arbitrarily small. The remaining mass is positive, and the ratio of remaining first moment to mass lies strictly between zero and the inner edge of the collar. Add two nonnegative smooth bumps supported in the interior on opposite sides of this ratio, weighted to give the remaining moments.

The moments give $F(u_*)=u_*(1-3\delta/4)$ and $F'(u_*)=1-3\delta/4-a_1$, so the formulas match smoothly. Near zero $F=u-a_1u^3/(60u_*^2)$, giving smoothness at the center. As $0<F'\le1$, $F\le u$ and $1-F'\ge a_1u^2/(20u_*^2)$, both sectional curvatures $-F''/F$ and $(1-(F')^2)/F^2$ have a strictly positive lower bound. The whole modified core now has a uniform positive Ricci lower bound in the scaled metric. In the original metric this bound is multiplied by $S^{-2}$, so for small $S$ it suffices also for the required lower bound $\kappa/10$ in the round case.

For control of lengths in the fixed coordinates, put $X_v=(\partial_v\Psi_v)\circ\Psi_v^{-1}$. On the region of the isotopy the metric takes the form
$$
 \myd u^2+F^2\left|\myd\vartheta-X_{v(u)}v'(u)\,\myd u\right|_{{\mathfrak h}_0}^2 .
$$
Since $|uv'(u)|\le C/L$ and $F/u=1+O(\delta)$, the relative change of lengths is bounded by $C(\rho^2+\delta+C_\Psi/L)$, where $C_\Psi$ is fixed by the finite list. The other regions satisfy the same bound by the normal coordinate expansion and $F'(u_*)\le F'\le1$ on the cap. Choosing $\rho$ small, then $\delta$ small, then the finite list and finally $L$ large makes this change as small a fraction of $\sigma$ as required.

\subsection*{The distance to the surrounding sphere}

From $u=2\rho$ the distance to $o$ remains $2\rho$ in scaled units. The length of the final portion inside this sphere is at least the radial change, and equality holds along every ray of constant label $\theta$. Hence the distance from $x$ to $o$ is unchanged. The two minimizing segments keep their exterior portions and continue radially in the labels, with actual directions $e_1,e_2$ where $v=1$.

\notationanchor{ballgap}Put $U_0=u_*$, $U_1=10u_*/\delta$ and $\Sigma_o=\{u=U_0\}$. Increase $L$ if necessary so that $[U_0,U_1]$ lies in $\tau\ge3L/4$. Here $v=1$ and $F/u\le1-\delta/2$. Given a point of $\Sigma_o$ of direction $e$, choose the nearer $e_i$. Along the shorter great circle arc from $e_i$ to $e$, lengths are bounded above by those for the cone with angular factor $1-\delta/2$. In its planar sector the angle $\beta_{\rm sec}$ satisfies
$$
 \beta_{\rm sec}\le(1-\delta/2)(\pi/2+\delta/10),\qquad
 \cos\beta_{\rm sec}\ge\delta/3>U_0/U_1 .
$$
The last inequality makes the radial coordinate monotone along the chord from radius $U_1$ to radius $U_0$, so it stays in the comparison annulus. Its length is at most
$$
 \sqrt{U_1^2+U_0^2-2U_1U_0\cos\beta_{\rm sec}}
 \le U_1\sqrt{1-17\delta^2/300}\le U_1(1-\delta^2/50).
$$
\notationanchor{ballgapestimate}Follow the chosen minimizing segment from $x$ to radius $U_1$ and then this chord. Returning to the original units, the distance $d^{(o)}$ for this single axis and target satisfies
\begin{equation}\label{ball:gap}
 \sup_{q\in\Sigma_o}d^{(o)}(x,q)\le d^{(o)}(x,o)-c_*S,
 \qquad c_*=\delta^2 U_1/50>0 .
\end{equation}

\section{Selecting targets for all centers and radii}

\subsection*{Distances in one tube}

\notationanchor{ballproj}Fix $x=(y,z)\in K_0$ and a nearest $P_a$. Write $t_x=d_{\mathcal Y}(y,a)$, so $b_0\le t_x\le h_0$. At first use only this tube. The map
$$
 \Pi_a(y',z')=(d_{\mathcal Y}(y',a),z')\in\R\times {\mathcal Z}
$$
does not increase the length of curves outside the modified cores $C_o$. Indeed the transverse metric retains the radial term $\myd t^2$, and $H\ge1$. Outside the tube this follows from the Lipschitz property of $d_{\mathcal Y}(\cdot,a)$, including at the antipode in the round case.

For $o=(a,z_o)$ with $\ell=d_{\mathcal Z}(z,z_o)\in[r/4,2]$ and any $q\in C_o$, the distance with this target alone satisfies
\begin{equation}\label{ball:oneplane}
 \left|d^{(o)}(x,q)-L_x(\ell)\right|\le CT,\qquad
 L_x(\ell)=\sqrt{t_x^2+\ell^2}.
\end{equation}
For the lower bound project up to the first entry into $D_o$. Its image lies within $2T$ of $(0,z_o)$. For the upper bound follow the two minimizing factor segments to $o$ at constant speeds on the same time interval. The transverse segment is radial, and before entry into $D_o$ the extra cost is at most $C\sup U_{\rm ax}=o(T)$. From first entry one can reach $q$ at cost at most $(1+\sigma)(2T+S)$ by way of $o$. The constants are uniform in the target, center and choice of core.

Take the reflections adapted to $x,o$ and an angular change giving \eqref{ball:gap}. Write $G_x(\ell)=d^{(o)}(x,o)$ for this choice. The angular change preserves the distance to $o$. The first change is transported by isometries of the two factors. In particular choices of a transverse reflecting hyperplane containing the same radial direction are related by rotations fixing that direction. Thus $G_x$ depends only on $\ell$ for fixed $x,a$. To compare two values, keep the target and first change fixed and place the starting points at the prescribed longitudinal distances on the same ray or great circle from $z_o$. Joining them outside the tube gives
$$
 |G_x(\ell)-G_x(\ell')|\le|\ell-\ell'|,\qquad
 |G_x(\ell)-L_x(\ell)|\le CT .
$$
Since $h_0<r/100$, for small $S$ we have $G_x(r/4)<r/2$ and $G_x(2)>3/2$. For each $s\in[r,1]$ choose $\ell_0$ with $G_x(\ell_0)=s+c_*S/2$. The endpoint bounds and the Lipschitz estimate show that $|\ell-\ell_0|\le c_*S/6$ implies
$$
 r/4\le\ell\le2,\qquad
 s+c_*S/3\le G_x(\ell)\le s+2c_*S/3 .
$$
The corresponding annulus about $z$ has area at least $c_r S$ for some $c_r>0$, since the polar length factor on this interval is either $\ell$ or $10\sin(\ell/10)$. In the flat case the annulus lies in $[-3,3]^2$.

\subsection*{A finite choice of metrics}

\notationanchor{ballnet}In the scaled coordinates the choices of orthogonal frames form a compact parameter space and there are only finitely many angular isotopies. All choices agree near $\partial C_o$. By uniform continuity on the compact family, including the limiting model at $S=0$, for any $\zeta_0>0$ we can choose a list of $J_*$ parameter values approximating every such metric within a factor $1+\zeta_0$ in lengths in both directions. Use the parameters on the model at the current $S$. The list is independent of $S$.

For either metric a minimizer from $x$ to a point of $C_o$ has length at most $3S$ after first entry into $C_o$, by comparison with a path through $o$. Before entry the metrics agree. Comparing these minimizers in both directions gives a distance error at most $3\zeta_0 S$. Fix $3\zeta_0<c_*/20$. By \eqref{ball:gap}, at each position in the annulus at least one choice in the list satisfies
\begin{equation}\label{ball:trial}
 \begin{aligned}
 r/4\le d_{\mathcal Z}(z,z_o)&\le2,\qquad d^{(o)}(x,o)>s+c_*S/4,\\
 \max_{q\in\Sigma_o}d^{(o)}(x,q)&<s-c_*S/4 .
 \end{aligned}
\end{equation}
The first modification leaves a common neighborhood of $o$ unchanged, so the set $\{u=U_0\}$ is independent of the chosen frames. Fix reference frames at the finitely many transverse centers. On the longitudinal sphere take smooth orthonormal frames on a finite open cover and use the first available chart at each point. This partitions the sphere into Borel sets by subtracting all earlier charts from each chart. For a fixed list entry, on each such set the metric and the parametrized sphere vary continuously with the target by local rotations. In the flat case use translations. Thus the conditions in \eqref{ball:trial} are Borel in the target position.

\subsection*{Separation of targets in one tube}

\notationanchor{ballsep}Use longitudinal positions in ${\mathcal Z}'= [-4,4]^2$ in the flat case and ${\mathcal Z}'={\mathcal Z}$ in the round case. Let $o_i=(a,z_i)$ be finitely many targets with $d_{\mathcal Z}(z_i,z_j)\ge\Lambda T$ for $i\ne j$. Mark all the regions $D_{o_i}$ even if only one target is installed. The metrics with one or all targets agree outside these regions. We claim that for $\Lambda$ sufficiently large, whenever $\ell_i=d_{\mathcal Z}(z,z_i)\in[r/4,2]$, installing the other targets preserves the distance from $x$ to every $q\in C_{o_i}$.

Indeed $\ell_j=d_{\mathcal Z}(z,z_j)$ is bounded by a fixed $R_{\mathcal Z}$ for every $j$. With $\vartheta_0=R_{\mathcal Z}/\sqrt{b_0^2+R_{\mathcal Z}^2}<1$ we have
$$
 L_x(\ell_j)\ge L_x(\ell_i)-\vartheta_0 d_{\mathcal Z}(z_i,z_j).
$$
On a minimizer to $q$, record the regions visited up to first entry into $D_{o_i}$, combining consecutive visits to the same region. Write the resulting list as $j_1,\ldots,j_{k+1}=i$. Each switch costs at least $(\Lambda-4)T$ by projection, so the list is finite. If $k\ge1$, project the initial exterior portion and the exterior portions between successive distinct regions. Their total length is at least
$$
 \begin{aligned}
 &L_x(\ell_{j_1})+\sum_{v=1}^{k}d_{\mathcal Z}(z_{j_v},z_{j_{v+1}})-4(k+1)T\\
 &\qquad\ge L_x(\ell_i)+(1-\vartheta_0)k\Lambda T-4(k+1)T .
 \end{aligned}
$$
Choose $\Lambda$ large enough that this exceeds the upper bound in \eqref{ball:oneplane} for every $k\ge1$, and $\Lambda>10$. First apply this argument with only target $i$ installed. After entry into $D_{o_i}$ the remaining length is at most $5T$ by comparison through $o_i$, so no further region can be reached. This minimizer gives the same upper bound with all targets installed. The same argument then excludes visits to the other regions for a minimizer in the latter metric, proving the claim.

\subsection*{Simultaneous selection}

\notationanchor{ballsample}With $\Lambda$ fixed, take a maximal $\Lambda T$-separated set in ${\mathcal Z}'$ and partition ${\mathcal Z}'$ into its Voronoi cells, breaking ties in a fixed order. Each cell lies within $\Lambda T$ of its site and has positive area at most $C(\Lambda T)^2$. In each cell choose a position uniformly with respect to area, one of the $J_*$ choices uniformly, and a priority uniformly in $[0,1]$, all independently. Repeat independently on each axis. Retain a cell if its priority exceeds those of all other cells on the same axis with sites at distance at most $3\Lambda T$ from its site. Retained positions are at least $\Lambda T$ apart.

The numbers of sites within $3\Lambda T$ and $6\Lambda T$ of any site are uniformly bounded by packing disjoint balls of radius $\Lambda T/2$ in ${\mathcal Z}$. Hence each retention probability is bounded below by a positive constant. Color the sites greedily with a bounded number of colors so sites at distance at most $6\Lambda T$ have different colors. For fixed $x,s,a$ the events that a cell is retained and satisfies \eqref{ball:trial} are independent within each color, since they involve disjoint sets of random variables. Their probabilities summed over all cells on $P_a$ are at least
$$
 \frac{c\,c_r S}{J_*(\Lambda T)^2}
$$
by the annulus area bound and independence of the priorities. Use a color with maximal sum and $1-u\le e^{-u}$. The probability of no success on $P_a$ is at most $\exp(-cS/T^2)=\exp(-cS^{-1/10})$ with a new constant $c>0$.

For the packing counts below we choose each $\delta$-net to be a maximal subset with pairwise distances at least $\delta$. Thus every point of the parameter set is at distance strictly less than $\delta$ from the net.

For each axis take a $c_*S/100$-net in the product of $[r,1]$ with the closed subset of $K_0$ on which that axis is nearest, allowing ties. Use the product of $d_0$ and ordinary distance and take the net points in this product set. Their total number is at most $CS^{-n-1}$ by packing. The union bound therefore gives a choice successful at every net point for all sufficiently small $S$. The separation argument preserves the resulting inequalities on installing all retained targets in each individual tube.

\subsection*{Restoring the other tubes}

For a successful net point and $q\in C_o$ put $\ell'=d_{\mathcal Z}(z,z_q)\le3$. A path from $x$ to $q$ through another tube has total transverse displacement on the two parts before and after a visit at least $2h-h_0-2D-S$, by separation of the transverse centers. The triangle inequality for pairs of factor distances gives the length lower bound
$$
 (1-\sigma)\sqrt{(\ell')^2+(2h-h_0-2D-S)^2}.
$$
Since $2h-h_0-2D>h$, we can decrease $\sigma$ before beginning the metric construction so this bound exceeds $\sqrt{(\ell')^2+h_0^2}+CT$ for all $\ell'\le3$ once $S$ is small. The latter expression bounds the distance in the chosen tube alone by \eqref{ball:oneplane}, increasing $C$ to allow $|d_{\mathcal Z}(z,z_o)-\ell'|\le S$. As before, first exclude these visits for the minimizer with one tube, then use it as a competitor with all tubes present and exclude visits there. Thus all the required distances agree.

Finally move from a net point to an arbitrary center and radius in the same product set. The sum of the distance and radius errors is at most $(2+\sigma)c_*S/100$. For the resulting distance $d_*$ and $\mu=c_*S/5$ we obtain
$$
 d_*(x,o)>s+\mu,\qquad
 \max_{q\in\Sigma_o}d_*(x,q)<s-\mu .
$$
The target is on a nearest axis and $d_{\mathcal Z}(z,z_o)\le3$. Moving the starting point changes the longitudinal separation by at most $c_*S/100$, so after increasing $C$ we also have
\begin{equation}\label{ball:layerupper}
 d_*(x,q)\le\sqrt{h^2+d_{\mathcal Z}(z,z_q)^2}+CT
 \qquad(q\in\{o\}\cup\Sigma_o).
\end{equation}
The enclosed disk lies in $C_o$ and $S<D/10$ for small $S$. After the initial length error of at most $\sigma/3$, each local change can be made with relative error below $\sigma/5$. The total error is below $\sigma$. The metrics agree smoothly at each boundary, so the Ricci bounds hold everywhere and comparison with $g_0$ gives completeness. This proves Proposition~\ref{ball:layer}.\qed

\section{A continuous metric and infinitely many independent classes}

We now prove Theorems~\ref{ball:smooth}--\ref{ball:compact}. Fix $0<r_1<1/10$, choose $0<\tau_0<\min\{\xi,r_1\}/100$ sufficiently small in terms of $n,\xi$ and take $0<\sigma_0<\tau_0/10$. All length errors relative to $g_0$ will be at most $\sigma_0$. We first arrange that the centers common to all the layers occupy the required fraction of the volume.

\subsection*{Choosing disjoint tubes}

\notationanchor{ballstage}Take ${\mathcal Y}_0$ to be the closed Euclidean unit ball of ${\mathcal Y}$ in the flat case and all of ${\mathcal Y}$ in the round case. Given $r_j,{\mathcal Y}_{j-1}$ put $h_j=r_j/100$, take a maximal $h_j$-separated subset $\mathcal A_j$ of ${\mathcal Y}_{j-1}$ and set
$$
 h_{0,j}=\max_{y\in {\mathcal Y}_{j-1}}\min_{a\in\mathcal A_j}d_{\mathcal Y}(y,a)<h_j .
$$
The strict inequality follows from maximality and compactness. Take $0<b_j<\min\{\tau_0,h_j\}/100$ so small that the union of the open $b_j$-balls in ${\mathcal Y}$ about $\mathcal A_j$ has volume less than $2^{-j}\tau_0$ in the flat case and less than $2^{-j}\tau_0\vol_{\mathcal Y}({\mathcal Y})$ in the round case. Delete these balls from ${\mathcal Y}_{j-1}$ to obtain ${\mathcal Y}_j$. Choose
$$
 0<D_j<\min\{b_j/10,(h_j-h_{0,j})/10\},\qquad
 0<r_{j+1}<\min\{r_j/2,D_j/100\}.
$$
In particular $b_j,D_j$ strictly decrease. Axes of later stages have transverse distance at least $b_j$ from every axis of stage $j$, so all the $D_j$-tubes are pairwise disjoint. Put
$$
 K_j=
 \begin{cases}
 \{(y,z)\mid |(y,z)|\le1-\tau_0,\ y\in {\mathcal Y}_j\} & \text{in the flat case},\\
 {\mathcal Y}_j\times {\mathcal Z} & \text{in the round case},
 \end{cases}
 \qquad K_\infty=\bigcap_{j\ge1}K_j .
$$
These sets are compact. In the flat case the removed transverse volume is less than $\tau_0$, so Fubini gives
$$
 \vol_0(K_\infty)\ge\omega_n(1-\tau_0)^n-\omega_2\tau_0 .
$$
In the round case $\vol_0(K_\infty)\ge(1-\tau_0)\vol_0(M)$. In particular all sets of centers are nonempty. At stage $j$, $K_j$ satisfies the hypotheses of Proposition~\ref{ball:layer} with the axes indexed by $\mathcal A_j$.

\notationanchor{ballerrors}Let $g^{[j]}$ be the metric given by that proposition at stage $j$ alone, $g_j$ the metric with the first $j$ layers present, and $d^{[j]},d_j$ their distances. Before constructing the $j$th layer choose its relative length tolerance $\sigma_j$ with
\begin{equation}\label{ball:tolerance}
 0<\sigma_j<\min\big(\{\sigma_0,2^{-j},b_j^2/1000\}
                 \cup\{\mu_i/100\mid i<j\}\big),
\end{equation}
where $\mu_i$ is the margin in \eqref{ball:margin} at stage $i$. Reduce the scale $S_j$ before the final selection of targets as specified below, and record the resulting $\mu_j$. Disjointness gives the asserted curvature bound on each $g_j$, since the tensor near each point agrees with one of the smooth metrics or with $g_0$. Each $g_j$ is complete by uniform comparison with $g_0$.

\subsection*{Preserving the two inequalities at each stage}

Fix $x=(y,z)\in K_j$, $r_j\le s\le1$ and an associated target $o=(a,z_o)$ and sphere from stage $j$. For $q=o$ or $q\in\Sigma_o$ write $\ell'=d_{\mathcal Z}(z,z_q)\le4$. By \eqref{ball:layerupper},
$$
 d^{[j]}(x,q)\le\sqrt{(\ell')^2+h_j^2}+C_jT_j,\qquad T_j=S_j^{11/20}.
$$
The constant is fixed before choosing $S_j$. For $j>1$ require $C_j T_j<\min_{i<j} b_i^2/10$.

Suppose a path from $x$ to $q$ meets a tube of an earlier stage. Let $i<j$ be the least index of a tube it meets and $w$ a point of the path in that tube. Both $y$ and $a$ belong to ${\mathcal Y}_{j-1}$, hence are at least $b_i$ from the old transverse center. The transverse displacements from $x$ to $w$ and from $w$ to $q$ add up to at least $2b_i-2D_i-S_j>1.7b_i$. The longitudinal displacements add up to at least $\ell'$. By the product distance formula, the triangle inequality in $\R^2$ and \eqref{ball:tolerance}, the path has length at least
$$
 (1-b_i^2/1000)\sqrt{(\ell')^2+(1.7b_i)^2}
$$
in either $g_j$ or $g^{[j]}$. Since $h_j<b_i/100$ and $\ell'\le4$, rationalizing the difference of square roots shows that this exceeds $\sqrt{(\ell')^2+h_j^2}+b_i^2/4$. A minimizer in $g^{[j]}$ therefore avoids the old tubes and gives the same upper bound in $g_j$. This excludes visits to old tubes for a $g_j$-minimizer as well. Thus
$$
 d_j(x,q)=d^{[j]}(x,q)\qquad(q\in\{o\}\cup\Sigma_o).
$$

As each point is modified at most once and $\sigma_j\to0$, the metrics converge uniformly in the $g_0$ tensor norm to a continuous positive definite metric $g$. Write $d=d_g$. On all later tubes $g_j=g_0$. By \eqref{ball:tolerance}, for every $k\ge j$ we have
$$
 (1-\mu_j/100)d_j\le d_k,d\le(1+\mu_j/100)d_j .
$$
Since $d_j(x,q)<6$, the two inequalities in \eqref{ball:margin} hold with margin $\mu_j/2$ for $d$ and every $d_k$, $k\ge j$.

\subsection*{Convergence, tangents and volume}

Uniform convergence of the tensors and their common positive lower bound relative to $g_0$ imply that $d_j/d$ tends uniformly to one off the diagonal, by comparing the lengths of each curve. All these distances are uniformly bi-Lipschitz to $d_0$. Consequently the spaces are proper, converge in pointed Gromov--Hausdorff distance with any fixed base point, and have a uniform lower bound on the volumes of unit balls. At a point $x$ use smooth coordinates for the underlying manifold. The length ratios for $g$ and the constant tensor $g(x)$ tend uniformly to one on shrinking coordinate balls by continuity. For endpoints in a smaller concentric ball, curves leaving the larger ball cost more than a straight segment, by local uniform ellipticity and a fixed sufficiently large ratio of radii. The same comparison therefore holds for distances. Rescaling on each bounded set gives the unique Euclidean tangent at $x$.

In the flat case $K_\infty\subset B_1(0)$ for $d$ and all $d_j$ since $(1+\sigma_0)(1-\tau_0)<1$. For each such distance the corresponding Hausdorff measures satisfy
$$
 \begin{aligned}
 \HH^n(K_\infty)&\ge(1-\sigma_0)^n\big(\omega_n(1-\tau_0)^n-\omega_2\tau_0\big),\\
 \HH^n(B_1(0))&\le (1+\sigma_0)^n(1-\sigma_0)^{-n}\omega_n .
 \end{aligned}
$$
In the round case the ratio $\HH^n(K_\infty)/\HH^n(M)$ is at least $(1-\tau_0)((1-\sigma_0)/(1+\sigma_0))^n$. All the volume assertions follow by taking $\tau_0$ small at the outset.

\subsection*{Homology of the balls}

Fix $x\in K_\infty$ and $0<s\le1$. Every $j$ with $r_j\le s$ gives an embedded sphere in $B_s(x)$ whose enclosed disk contains a point $o_j$ outside $\cb_s(x)$. These disks are disjoint. All the balls and disks used for this $x,s$ lie in the same background ball $B_3^{g_0}(x)$. Indeed both distance balls lie in $B_2^{g_0}(x)$, and each disk has background diameter at most $2S_j$. The larger background ball is diffeomorphic to an open Euclidean ball in both cases.

Write $\Omega=B_3^{g_0}(x)$ and let $A_s$ denote either distance ball. For every such $j$ the inclusion induces
$$
 H_{n-1}(A_s)\longrightarrow H_{n-1}(\Omega\setminus\{o_j\})\simeq\mathbb Z .
$$
Indeed, since $\Omega$ is contractible, the boundary map from $H_n(\Omega,\Omega\setminus\{o_j\})$ to the second group is an isomorphism. By excision the disk about $o_j$ represents a local orientation class. Its boundary therefore maps to a generator. Every other sphere bounds its disk in $\Omega\setminus\{o_j\}$ and maps to zero. Applying these maps to any finite relation gives zero for each coefficient. This proves \eqref{ball:toprank}.

The component of $M\setminus A_s$ containing $o_j$ lies in the interior of its disk, since the boundary belongs to $B_s(x)$. Distinct disks thus give distinct components. For fixed $N,r$ choose $N$ stages with $r_j\le r$. The margins established above hold for all later smooth metrics, simultaneously for every $x\in K_\infty$ and $r\le s\le1$. This proves Theorem~\ref{ball:compact} and the degree $n-1$ assertion of Theorem~\ref{ball:limit}.

		\begin{proof}[The degree three assertion of Theorem~\ref{ball:limit}]
Take the product of the four-dimensional flat example with $\R^{n-4}$, choosing $\tau_0$ for the final dimension $n$. This preserves the Ricci bound, uniform convergence and length estimates. Take as centers
$$
 \{(y,z,w)\in\R^2\times\R^2\times\R^{n-4}\mid
    |(y,z,w)|\le1-\tau_0,\ y\in\bigcap_{j\ge1}\mathcal Y_j\}.
$$
The preceding volume argument applies with $\omega_{n-2}\tau_0$ in place of $\omega_2\tau_0$. For center $(x,w)$ move $(x',w')$ to $(x',w+(1-t)(w'-w))$, $0\le t\le1$. By the product distance formula this is a deformation retraction of either ball to the corresponding four-dimensional ball in the slice through the center. It preserves all the independent three-dimensional classes.
		\end{proof}

		\begin{proof}[Proof of Theorem~\ref{ball:smooth}]
Take $r_1=r$ in the direct flat construction and use $g_1$. The first layer gives \eqref{ball:margin} on $K_1$ for every $s\in[r,1]$. Changing the center by less than $\mu_1/2$ preserves the strict separation. The sphere in \eqref{ball:margin} still lies in the open ball, while $o$ lies outside the closed ball. Its class generates $H_{n-1}(\R^n\setminus\{o\};\Z)$ and hence remains nonzero in both balls. Thus $U_{\rm ball}=B_1^{g_1}(0)\cap N_{\mu_1/2}(K_1)$ has the required homology property and contains $K_\infty$, giving the volume estimate.

Every point of $B_1^{g_1}(0)$ has Euclidean norm at most $(1-\sigma_0)^{-1}$. Move it radially into the closed Euclidean ball of radius $1-2\tau_0$ by at most $3\tau_0$. If its transverse coordinate lies in a deleted $b_1$-ball, move that coordinate to the boundary by at most $2b_1$. These balls are disjoint and the resulting point lies in $K_1$. The total cost in $g_1$ is less than $(1+\sigma_0)(3\tau_0+2b_1)<r$. This gives $B_1^{g_1}(0)\subset N_r(U_{\rm ball})$.
		\end{proof}

\subsection*{Consequences for the set of centers}

For each $n\ge4$ and $0<\xi<1/10$, Theorem~\ref{ball:limit} gives a single space in which
$$
 K_\infty\subset\bigcap_{0<r\le1} E_r^{\rm ball},\qquad
 \frac{\HH^n(K_\infty)}{\HH^n(B_1(0))}>1-\xi .
$$
The same inclusion holds if the definition uses open balls. In particular no upper bound tending to zero with $r$ can hold for the volume of $N_r(E_r^{\rm ball})\cap B_1(0)$, even under noncollapse and with Euclidean tangents everywhere. The points of $K_\infty$ still have arbitrarily small neighborhoods homeomorphic to Euclidean balls, since the metric induces the standard topology on $\R^n$. The construction leaves dimensions two and three undecided.

\section{Every center and every radius below the eccentricity}\label{ball:genericsection}

In Theorems~\ref{ball:limit} and~\ref{ball:compact} we kept the centers away from all the tubes used in the construction. We now obtain a conclusion at every center on a prescribed smooth manifold. The local modifications will depend on a compact family of centers and radii at each step.

\notationanchor{everyspace}Let $M^n$ be a connected smooth manifold without boundary, $n\ge4$. Let $g_0$ be complete and smooth with $\Ric_{g_0}>\kappa_{\rm Ric} g_0$ for a constant $\kappa_{\rm Ric}\in\R$. No uniform positive gap at infinity is required. On continuous Riemannian metrics uniformly comparable to $g_0$ put
$$
 d_\infty(g,h)=\sup_{v\in TM,\ v\ne0}
              \left|\log\frac{|v|_g}{|v|_h}\right|,\qquad
 e_g(x)=\sup_{y\in M}d_g(x,y).
$$
The eccentricity $e_g(x)$ may be infinite. Let $\mathscr X_{\kappa_{\rm Ric}}$ be the closure in $d_\infty$ of the smooth metrics in this class with $\Ric_g>\kappa_{\rm Ric} g$.

\begin{maintheorem}\label{ball:every}
A dense $G_\delta$ subset of $\mathscr X_{\kappa_{\rm Ric}}$ consists of metrics $g$ with the following properties simultaneously for all $x\in M$ and $0<s<e_g(x)$. Write $B=B_s^g(x)$ and $\bar B=\{y\mid d_g(x,y)\le s\}$.
\begin{enumerate}
\item Both $M\setminus B$ and $M\setminus\bar B$ have infinitely many connected components.
\item Inclusion induces a homomorphism $H_{n-1}(B;\Z)\to H_{n-1}(\bar B;\Z)$ of infinite rank.
\item The sphere $\{y\mid d_g(x,y)=s\}$ has continuum many singleton connected components.
\end{enumerate}
For every $\xi>0$ one can choose such a $g$ and smooth complete metrics $g_j$ with
$$
 e^{-2\xi}g_0\le g_j,g\le e^{2\xi}g_0,\qquad
 \Ric_{g_j}>\kappa_{\rm Ric} g_j,\qquad d_\infty(g_j,g)\to0 .
$$
The limit is noncollapsed and every tangent cone at every point is isometric to $\R^n$.
\end{maintheorem}

On $\R^n$ take the Euclidean background and any $\kappa_{\rm Ric}<0$. Every finite positive radius is covered and $E_r^{\rm ball}=B_1(p)$ for every $0<r\le1$. The volumes of all unit balls lie between $e^{-2n\xi}\omega_n$ and $e^{2n\xi}\omega_n$. On the unit round sphere we can take any $0<\kappa_{\rm Ric}<n-1$. At the excluded radius $s=e_g(x)$ on a compact manifold the closed ball already equals $M$.

\subsection*{A countable family of open conditions}

The space of continuous metrics under consideration is complete. A Cauchy sequence eventually lies between two fixed positive multiples of $g_0$, where $d_\infty$ is equivalent to the uniform tensor norm relative to $g_0$. Thus $\mathscr X_{\kappa_{\rm Ric}}$ is complete as well. Each length metric is proper and geodesic by completeness and local compactness. If $d_\infty(g,h)\le\alpha$, the distances compare by the same factors $e^{\pm\alpha}$ as tangent lengths.

\notationanchor{everyopen}Choose a countable basis of relatively compact coordinate balls $O$, a countable dense subset of each and a compact exhaustion of $M$. Fix $p,q$ from the subset in $O$, a positive integer $j$ and a member $K$ of the exhaustion. Let $\mathscr U(O,p,q,j,K)$ consist of metrics in $\mathscr X_{\kappa_{\rm Ric}}$ for which every pair
\begin{equation}\label{every:parameters}
 x\in K,\quad 1/j\le s\le j,\quad d_g(x,p)\le s-1/j,\quad d_g(x,q)\ge s+1/j
\end{equation}
admits two disjoint smoothly embedded closed $n$-disks $D_i\subset O$ with interior points $o_i$ such that
\begin{equation}\label{every:disks}
 \max_{y\in\partial D_i}d_g(x,y)<s<d_g(x,o_i)\qquad(i=1,2).
\end{equation}
These disks need not be distance balls. Each $\mathscr U$ is open. Otherwise take metrics $g_i\notin\mathscr U$ converging to $g\in\mathscr U$, choose failing parameters for each $g_i$, pass to a convergent subsequence of these parameters and apply \eqref{every:disks} at the limit, which still satisfies \eqref{every:parameters}. The strict inequalities on the fixed compact sets persist, a contradiction.

\begin{prop}\label{every:density}
Each $\mathscr U(O,p,q,j,K)$ is dense in $\mathscr X_{\kappa_{\rm Ric}}$.
\end{prop}

We first deduce Theorem~\ref{ball:every} and then prove the proposition. Baire's theorem gives a dense countable intersection. In this intersection, whenever a basis ball $O$ contains points on both strict sides of a level $s>0$ of $d_g(x,\cdot)$, select $p,q$ on the respective sides, $j$ large enough and $K$ containing $x$. This gives \eqref{every:disks} inside $O$.

\subsection*{Components and the image in homology}

Fix $0<s<e_g(x)$. A minimizing segment from $x$ to a point beyond the level gives a point at distance $s$ with both strict sides in every neighborhood. Use \eqref{every:disks} there. Inside each resulting disk both sides occur again, by the strict boundary inequality and the interior point. Take a relative boundary point of $\{d_g(x,\cdot)>s\}$ in the connected disk interior. Its distance is $s$, and a minimizing segment back to $x$ supplies arbitrarily close points of smaller distance. Thus we can repeat the construction in arbitrarily small basis balls inside each disk.

Choose the $g_0$-diameters at generation $l$ less than $2^{-l}$. Each infinite binary sequence determines one limit point on the distance sphere. The intersection of any disk interior with the sphere is relatively open and closed since the disk boundary misses the sphere. The nested intersections therefore force the connected component of the limit point to be a singleton. Different sequences give distinct points and $M$ has cardinality continuum. The same separation at any fixed generation applies to $\{d_g(x,\cdot)\ge s\}$ and $\{d_g(x,\cdot)>s\}$, both of which meet every disk interior.

Choose $N$ disks at one generation and set $P=\{o_1,\ldots,o_N\}$. Excision and the exact sequence give
$$
 H_n(M;\Z)\longrightarrow H_n(M,M\setminus P;\Z)
 \simeq\Z^N\xrightarrow{\ \partial\ }H_{n-1}(M\setminus P;\Z).
$$
The disks with local orientations give the standard generators of the middle group. The first group has rank at most one, also when $M$ is nonorientable or noncompact. Hence the boundaries generate a subgroup of rank at least $N-1$ in the punctured manifold. The map from these cycles factors through $B\subset\bar B\subset M\setminus P$. Since $N$ is arbitrary, the image from the open to the closed ball has infinite rank.

Choose $d_\infty(g,g_0)<\xi/2$ and take smooth approximants in the defining class, discarding finitely many terms. Distance convergence on bounded sets gives pointed Gromov--Hausdorff convergence. At each fixed base point the unit balls contain a fixed smaller background ball, giving noncollapse. The comparison with a constant tensor in shrinking coordinate balls used above for Theorem~\ref{ball:limit} gives Euclidean tangents everywhere. The same comparison, applied to Hausdorff measures on arbitrarily small neighborhoods, identifies normalized $\HH^n$ with the continuous Riemannian volume density. This proves the theorem subject to Proposition~\ref{every:density}.

\section{Disjoint coordinate balls for a compact set of parameters}

\notationanchor{everyparam}Start with a smooth $g_b$ in the defining class and write $d_b=d_{g_b}$. Let $\mathscr P_0$ be the compact parameter set in \eqref{every:parameters} for $g_b$ with the last two margins reduced to $1/(2j)$. It contains all parameters to be treated for any sufficiently close metric. We may assume it is nonempty.

For each $(x,s)\in\mathscr P_0$ join $p$ to $q$ by a path in $O$. Choose a point on the path at distance $s+\alpha$ from $x$, with $\alpha>0$ smaller than the distance of the path from $M\setminus O$ and smaller than $1/(2j)$. A minimizing segment to this point passes through some $y\in O$ at distance $s$. Since the segment minimizes beyond $y$, the distance is smooth near $(x,y)$.

\notationanchor{everyframe}Put $m=n-2$ and use normal coordinates $(Y,z)\in\R^m\times\R^2$ at $y$ in a smoothly varying orthonormal frame. Rotate the frame so the last two components of $\mathbf v=\nabla_y d_b(x,y)$ are initially $(2/3,0)$. On smaller neighborhoods retain
\begin{equation}\label{every:tilt}
 (\mathbf v_z)_1>0.55,\qquad |\mathbf v_z|<0.75 .
\end{equation}
There are finitely many such choices covering $\mathscr P_0$, each with a smaller parameter neighborhood whose closure lies in a larger one and a compact sampling region for $y$ in $O$. On the larger neighborhoods the distance is smooth with uniformly bounded second derivatives on the corresponding regions. For each parameter in the smaller neighborhood and small $w>0$ the region contains a set of volume at least $cw$ on which $|d_b(x,y)-s|<w$. Indeed use $d_b(x,y)$ as one coordinate of $y$ and choose a box in these coordinates. Shrinking the parameter neighborhood keeps $s$ in the middle half of the distance interval and the inverse Jacobian bounded below.

\subsection*{Inserting a round product}

\notationanchor{everyglue}In a normal ball of radius $h$ at such a $y$, let $g_P$ be the product of round metrics of dimensions $m,2$ and sectional curvature $K_1>|\kappa_{\rm Ric}|+2$, written in product normal coordinates. Both metrics equal $\Id+O(r^2)$, with derivatives of orders one and two bounded by $Cr$ and $C$, where $r=|(Y,z)|$. Interpolate by $g'=(1-\chi_L)g_b+\chi_Lg_P$ with a smooth cutoff in $\log(h/r)/L$ equal to one near and below $a=he^{-L}$ and zero near and above $h$. Thus $r|\chi_L'|+r^2|\chi_L''|\le C/L$. We have
$$
 \Ric_{g'}=(1-\chi_L)\Ric_{g_b}+\chi_L\Ric_{g_P}+O(L^{-1}+h^2).
$$
Indeed second derivatives enter linearly with inverse metric coefficients differing by $O(h^2)$, products of first derivatives cost $O(h^2)$ and differentiating the cutoff against the difference of the metrics costs $O(L^{-1})$. Both lower bounds have a uniform strict margin on the compact regions. Fix $L$ large and then $h$ small to retain $\Ric_{g'}>\kappa_{\rm Ric} g'$. In disjoint balls these changes together cost at most $Ch^2$ in $d_\infty$.

\notationanchor{everywindow}Fix
$$
 D=a/4,\qquad R=D/100,\qquad \ell_Q=10^{-5}R,\qquad
 Q_*=[-\ell_Q,\ell_Q]^2,\qquad o(z)=(0,z).
$$
A parameter in $\mathscr P_0$ will be treated in this ball if it belongs to the indicated larger parameter neighborhood, taken closed within the smooth range, and
\begin{equation}\label{every:window}
 |d_b(x,y)-s|\le \ell_Q/20 .
\end{equation}
All later changes in the ball together will cost at most $h^2$ in $d_\infty$. In particular the distance error relative to $d_b$ on the compact regions is $O(h^2)=o(\ell_Q)$.

\subsection*{Choosing at least two balls per parameter}

Take a maximal $h$-separated set in a fixed compact neighborhood of the sampling regions inside $O$. Partition this compact neighborhood into nearest-site cells with ties decided in order. Each cell has volume at most $Ch^n$. Ignore null cells. Independently in each cell choose a point uniformly with respect to volume, a frame index uniformly from the finite list and a uniform priority in $[0,1]$. Retain the point only if its priority is largest among cells with sites within $5h$ of its site and it lies in the sampling region for the chosen index. Retained points are more than $3h$ apart.

Fix a parameter and an index whose smaller neighborhood contains it. Require this index and $|d_b(x,y)-s|<\ell_Q/40$. The sum of the probabilities of success and retention over the cells is at least $c\ell_Q/h^n\ge c'h^{1-n}$ by the volume estimate. Indeed the number of competing priorities is uniformly bounded by packing disjoint $h/2$-balls. Color the sites with a bounded number of colors so that sites within $10h$ have distinct colors. Within one color the events are independent. For the color with largest sum, the number $N$ of successes satisfies
$$
 \Pr(N<2)\le e\,\mathbb E e^{-N}
       \le e\exp\big(-(1-e^{-1})\mathbb E N\big)
       \le e\exp(-c''h^{1-n}).
$$
An $\ell_Q/200$-net in $\mathscr P_0$ for the sum of center distance and radius difference has at most $Ch^{-n-1}$ points. The union bound gives two successes at every net point for small $h$. Moving to a nearby parameter preserves the larger neighborhood and gives \eqref{every:window}. Fix this finite disjoint collection and perform all the product interpolations.

\section{A family of local metrics with a strict Ricci lower bound}

Fix one of the selected balls. The following changes can be made arbitrarily small in $d_\infty$. The parameters of the construction are chosen afresh in each ball.

\notationanchor{everyproduct}Put $t=|Y|$, $b=m-1$, $s_{K_1}(t)=\sin(\sqrt{K_1}t)/\sqrt{K_1}$ and let $g_z$ be the round metric in the last two coordinates. Take smooth cutoffs in $[0,1]$. Let $\zeta(t/D)$ be one for $t\le D/4$ and zero for $t\ge D/2$. Take $\psi,\phi$ equal to one on $|z|\le D/4$, supported in $|z|<D/2$, with $\phi=1$ near $\supp\psi$. For $0<S\ll1$ put
$$
\begin{aligned}
 T&=S^{11/20},\quad p_S(t)=1-(1+t^2/S^2)^{-4/5},\quad
 r_S(t)=\sqrt{S^2+t^2}-S,\\
 W&=s_{K_1}(t)-\eps\zeta(t/D)\int_0^t
    (\psi(z)p_S(v)+A\phi(z)r_S(v))\,\myd v,\\
 H_0&=1-A\eps\phi(z)\zeta(t/D)r_S(t).
\end{aligned}
$$
\notationanchor{everykernel}Take points $z_i\in Q_*$ more than $4T$ apart in $g_z$. Let $\ell_i=d_{g_z}(z,z_i)$, $\lambda_i^2=t^2+\ell_i^2$, and take $\chi$ equal to one up to one and zero from two onwards. Define
$$
 k_i=\chi(\lambda_i/T)(1+\lambda_i^2/S^2)^{-4/5},\quad H=H_0+c\sum_i k_i,
 \qquad \bar g=\myd t^2+W^2g_{S^b}+Hg_z.
$$
With the sum empty we call this the common background. The supports of the $k_i$ are disjoint. Smoothness across $t=0$ follows from oddness of $W$, $W_t(0,z)=1$ and evenness of $H$. The metric agrees with $g_P$ outside $r<a$. Choose $A$ large, then $\eps$ and $c/\eps$ small, then $S$ small. The cost in $d_\infty$ is bounded by $C_D(1+A)\eps+Cc$. A change near $o(z_i)$ will yield a distance difference of order $S$, whereas the required separation of the $z_i$ is of order $T$. We will use $T^2=o(S)$.

\subsection*{The mixed terms in the transition region}

Let $f=\tfrac12\log H$, $h_z=Hg_z$ and use subscripts $z$ for derivatives in $g_z$. The slices of the base $\myd t^2+h_z$ have shape operator $f_t\Id$ and Ricci tensor $(K_1-\Delta_z f)g_z$. The longitudinal block of the base Hessian of $W$ is $\hess_{h_z}W+\tfrac12 H_tW_tg_z$. Warping the unit $b$-sphere over this base gives
\begin{equation}\label{every:ric}
\begin{aligned}
 \Ric_{tt}&=-2(f_{tt}+f_t^2)-bW_{tt}/W,\\
 \Ric_{ti}&=-f_{ti}-b(W_{ti}-f_tW_i)/W,\\
 \Ric|_z&=\left(K_1-\Delta_z f-\tfrac12 H_{tt}
          -\tfrac b2 H_tW_t/W\right)g_z-b\,\hess_{h_z}W/W,\\
 \Ric_{\ang}&=(b-1)\frac{1-W_t^2-H^{-1}|\nabla_zW|^2}{W^2}
              -\frac{W_{tt}+2f_tW_t+H^{-1}\Delta_zW}{W}.
\end{aligned}
\end{equation}
Here $i$ is a longitudinal index. The last line is evaluated on a unit angular vector, with no mixed terms involving that vector.

\notationanchor{everyreserve}First take $H=H_0$. For $t\le D/4$ we may assume $0.99\le W_t,W/t,H_0\le1$. Write $P_S(t)=S^{8/5}(S^2+t^2)^{-9/5}$. Since $p_S'=\tfrac85 tP_S$,
$$
 -W_{tt}/W\ge K_1+\tfrac85\eps\psi P_S(t)+\frac{A\eps\phi}{S+t},
 \qquad (1-W_t^2)/W^2\ge K_1 .
$$
On $0<t\le D/4$ both $H_{0,t}$ and $H_{0,tt}$ are nonpositive. The longitudinal coefficient gains at least $A\eps\phi/(3(S+t))$ from $-bH_{0,t}W_t/(2W)$, and $-2(f_{tt}+f_t^2)\ge0$. The diagonal errors from $z$-derivatives are $O_D((1+A)\eps)$ since this also bounds the first and second longitudinal derivatives of $W$ divided by $W$. By $p_S(t)\le Ct/(S+t)$ and $r_S(t)\le t$, the mixed block has norm at most
$$
 C_D(1+A)\eps+C_D\eps\,{\bf1}_{\supp\psi}/(S+t).
$$
The second term occurs only where $\phi=1$. Choose $A$ sufficiently large to absorb it into the two diagonal bounds. The fixed strict margin absorbs the remaining errors, including the $O_D((1+A)\eps)$ change in $C^2$ on $t\ge D/4$.

\subsection*{The estimate near a target}

In $\lambda=\lambda_i\le2T$ we have $\psi=\phi=\zeta=1$ and $W$ is independent of $z$. Suppress the index $i$ and write $\Delta_Y=\partial_t^2+b(W_t/W)\partial_t$ on radial functions. For $\lambda\le T$,
$$
 -(\Delta_Y+\Delta_z)k=\tfrac85 P_S(\lambda)
 \left(2+b\frac{tW_t}{W}+\frac{\ell s_{K_1}'(\ell)}{s_{K_1}(\ell)}
             -\tfrac{18}5\frac{\lambda^2}{S^2+\lambda^2}\right)
 \ge\tfrac12 P_S(\lambda)
$$
since $b\ge1$, $tW_t/W\ge0.99$ and $\ell s_{K_1}'/s_{K_1}\to1$ uniformly. Throughout $\lambda\le2T$, $|\hess k|+|\nabla k|^2\le CP_S(\lambda)$ in the metric with $H=1$. This follows by differentiation, using the bounded ratios in the preceding formula. On the cutoff annulus each derivative of the cutoff costs at most $C/T$ per order and the same estimate holds.

For $\lambda\le T$ the contribution $-\Delta_z f$ equals
$$
 -(c/2H)\Delta_z k+c^2|\nabla_z k|^2/(2H^2).
$$
Replacing $1/H$ by one in the first term costs at most $C(c+A\eps D)cP_S(\lambda)$. The other two longitudinal terms in \eqref{every:ric} supply $-(c/2)\Delta_Y k$ in addition to the background estimate. In the transverse blocks retain the favorable terms from $H_{0,t},H_{0,tt}$ and the radial square $H_t^2/(2H^2)$. The remaining losses and the mixed term are bounded by $CcP_S(\lambda)$, using $|H_{0,t}|\le A\eps$. After subtracting $\kappa_{\rm Ric}\bar g$, the two diagonal blocks thus retain at least $\eps P_S(t)$ and $cP_S(\lambda)/10$ in the transverse and longitudinal directions, respectively. Since $P_S(\lambda)\le P_S(t)$, taking $c/\eps$ small absorbs the mixed term. On $T\le\lambda\le2T$ use
$$
 (S+t)P_S(\lambda)\le C(S/T)^{8/5}/T=CS^{17/100}\to0.
$$
The terms of order $A\eps/(S+t)$ in both blocks absorb all losses there.

In product normal coordinates about $o(z_i)$ divide lengths by $S$. On the unit coordinate ball the resulting metrics converge smoothly to
$$
 \myd v^2+\left(v-\eps\int_0^v[1-(1+w^2)^{-4/5}]\,\myd w\right)^2g_{S^b}
 +[1+c(1+v^2+|Z|^2)^{-4/5}]|\myd Z|^2 ,
$$
where $v=t/S$ and $Z$ denotes longitudinal normal coordinates divided by $S$. Indeed $r_S(Sv)=Sr_1(v)$. The inner estimates give a uniform strictly positive Ricci lower bound in these units. The local models, including their limit, form a compact smooth family.

\section{Separating minimizing directions without exterior symmetry}

Work in the rescaled units about one target $o$. Our first objective is to find two minimizing directions from $o$ to the exterior point $x$ separated by a uniform angle. In the preceding construction we used reflections. Here we move a perturbation through a disk of directions and use the fixed point theorem.

\notationanchor{everyfermi}Choose a common normal radius $R_0$ with the closed normal balls inside the unit coordinate balls. Write $u_o$ for this original normal radius function. For a unit direction $w$ at $o$, take Fermi coordinates $(\sigma,\nu)$ along its radial geodesic using a parallel normal frame. With $l=|\nu|$ and $k=n-2$ the model metric is
$$
 g_{\rm flat}+E=\myd\sigma^2+\myd l^2+l^2g_{S^k}+E,\qquad
 |\partial^i E|\le C l^{2-i}\quad(0\le i\le2)
$$
in Cartesian Fermi coordinates. The first derivatives vanish on the geodesic by parallel transport and the normal exponential construction. Constant rotations of the normal frame do not affect what follows.

Fix $\omega=1/20$ and $0<a_0<R_0/100$. Take $\psi_1(\sigma)$ to be the square of a smooth cutoff supported in $(a_0,4a_0)$, equal to one on $[2a_0,3a_0]$. Choose $l_0\ll a_0$ so that the tube over this support with $l\le2l_0$ lies in $a_0/2<u_o<R_0/10$ and meets only original rays at angles less than $\omega/4$ from $w$.

\notationanchor{everyaxial}For small $c_1>0$ and $\eta>0$ set
$$
\begin{aligned}
 b_1&=\eta^{5/4},\qquad J=b_1^2+l^2,\quad L_0=\log(1+b_1^{-2}),
          \quad U(l)=\log(1+l^2/b_1^2),\\
 B_{\rm ax}&=1+c_1\eta\psi_1(3-U/L_0-U^2/L_0^2),\\
 Q_1&=lA_1=\int_0^l(1-\eta\psi_1 U(v)/L_0)\,\myd v .
\end{aligned}
$$
Multiply $B_{\rm ax}-1,A_1-1$ by the same radial cutoff $\zeta_1$, one up to $l_0$ and zero from $2l_0$ on, and keep the notation $Q_1=lA_1$. Define
$$
 g_w=B_{\rm ax}^2\myd\sigma^2+\myd l^2+Q_1^2g_{S^k}+E .
$$
Write $P_1=g_w-g_{\rm flat}-E$. The coefficients $B_{\rm ax},A_1$ extend smoothly and evenly with $A_1(\sigma,0)=1$, so this is smooth.

\subsection*{The Ricci estimate}

Omit $E$ for the moment. Put $\beta=(B_{\rm ax})_l/B_{\rm ax}$, $\alpha=(A_1)_l/A_1$. Warping the sphere over $\myd l^2+B_{\rm ax}^2\myd\sigma^2$ gives, up to $O(\eta)$, the Ricci values on the radial, axial and angular unit vectors
$$
\begin{aligned}
 R_l&=-(B_{\rm ax})_{ll}/B_{\rm ax}-k(Q_1)_{ll}/Q_1,\\
 R_\sigma&=-(B_{\rm ax})_{ll}/B_{\rm ax}-k\beta(1/l+\alpha),\\
 R_{\ang}&=-(Q_1)_{ll}/Q_1-\beta(1/l+\alpha)
              +(k-1)(1-(Q_1)_l^2)/Q_1^2 .
\end{aligned}
$$
The errors involve $(Q_1)_{\sigma\sigma}/Q_1$, $(B_{\rm ax})_\sigma(Q_1)_\sigma/Q_1$ and $((Q_1)_\sigma/Q_1)^2$. The only mixed component is $-k((Q_1)_{l\sigma}-\beta(Q_1)_\sigma)/(B_{\rm ax}Q_1)$. For $l\le l_0$,
$$
\begin{aligned}
 -\frac{(Q_1)_{ll}}{Q_1}&=\frac{2\eta\psi_1}{L_0 J A_1},\\
 -(B_{\rm ax})_{ll}-(B_{\rm ax})_l/l&=c_1\eta\psi_1
 \left[\left(\frac1{L_0}+\frac{2U}{L_0^2}\right)\frac{4b_1^2}{J^2}
                   +\frac{8l^2}{L_0^2J^2}\right].
\end{aligned}
$$
Also $|(B_{\rm ax})_{ll}|\le Cc_1\eta\psi_1/(L_0J)$ and
$|\beta|+|\alpha|\le C\eta\psi_1 l/(L_0J)$, by integration by parts for $A_1$. Taking $c_1$ small and then $\eta$ small gives a lower bound $c_2\eta\psi_1/(L_0^2J)$ for each displayed diagonal term. For $R_\sigma$ use $-(k-1)\beta/l\ge0$. Since $|\psi_1'|\le C\sqrt{\psi_1}$, the mixed term is bounded by $C\eta\sqrt{\psi_1/J}$. Dividing by $1+\eta\psi_1/(L_0^2J)$ gives $O(\sqrt\eta L_0)=o(1)$.

For this perturbation one has $|\partial^i P_1|\le C\eta l^{-i}$ for $0\le i\le2$. Thus
$$
 \Ric(g_w)-\Ric(g_{\rm flat}+E)-\Ric(g_{\rm flat}+P_1)=O(\eta).
$$
Indeed the terms $E\partial^2P_1$, $\partial E\partial P_1$, $P_1\partial^2 E$ and the corresponding products from the inverse metric have this bound in Cartesian coordinates. The cutoff annulus contributes $O_{l_0}(\eta)$ in $C^2$. The model's strict positive lower bound and the displayed estimates preserve uniform positive Ricci curvature.

\subsection*{Excluding a cap of directions}

In the punctured normal ball $g_w\ge\myd u_o^2$. To see this, decompose a vector $X=d\nabla u_o+Y'$ orthogonally in the original metric with $Y'\perp\nabla u_o$. On the axis $\nabla u_o=\partial_\sigma$ and nearby its normal components are $O_{a_0}(l)$. Since $B_{\rm ax}-1\ge c_1\eta\psi_1\zeta_1$ and $|A_1-1|\le\eta\psi_1\zeta_1$, for $l_0$ sufficiently small
$$
 P_1(X,X)\ge\eta\psi_1\zeta_1(c'd^2-C|Y'|^2).
$$
Choose $c_1$ first, then $l_0$ small and finally $\eta$ small. Since $g_w\ge du_o^2$, the length of a minimizer from $o$ to $x$ up to its first crossing of $u_o=R_0$ is at least $R_0$. It cannot return to $u_o<R_0/10$, where every point is reachable from $o$ at cost less than $R_0/2$. The rest of the curve thus misses the support. Replacing the initial part by the original radial segment to the same exit point shows that the distance from $o$ to $x$ cannot decrease.

The ray in direction $w$ still follows the axis. Along it the axial coefficient has zero normal derivatives and the mixed coefficients vanish identically, so the normal geodesic equations are satisfied. Translate the axis segment $[a_0,4a_0]$ to $l=b_1$ along one fixed normal coordinate and connect the ends. The connections cost $O(b_1)$, the error due to $E$ is $O(b_1^2)$, and the decrease in $B_{\rm ax}$ saves at least $a_0c_1\eta\log 2/L_0$. This strictly shortens the segment. For fixed sufficiently small $\eta$ an entire cap of uniform angular radius $\gamma_0>0$ about $w$ contains no minimizing initial direction to $x$. Otherwise pass to a convergent subsequence of local models, axes and initial directions approaching the axes. Continuous dependence for the geodesic equation up to the length corresponding to $\sigma=5a_0$ gives a limiting segment minimizing against all competitors inside the coordinate ball, contrary to the shortening.

\subsection*{A disk of parameters}

Let $v$ be an original minimizing direction to $x$. Vary $w$ in the closed angular disk of radius $\omega$ about $v$. On its boundary the original segment is unchanged and still minimizes. Any minimizer making initial angle at least $2\omega$ with $v$ follows its original ray up to $R_0$ and never returns to the smaller ball. It misses all the supports, so its length is independent of $w$.

Suppose some $w_1$ admits a minimizer of length $C_0$ with initial angle greater than $3\omega$ from $v$. Follow a path from the boundary to $w_1$ until the distance first reaches $C_0$. The segment chosen at $w_1$ now minimizes. If equality holds at the start, $v$ is a second minimizing direction. Otherwise each earlier minimizing direction lies within $2\omega$ of $v$, since any other would give a path of length less than $C_0$ at $w_1$. Passing to the limit gives a second direction separated from the first by at least $\omega$. The graph of minimizing directions is closed by continuous dependence, since the exterior is fixed and all segments stay in a common compact set.

\notationanchor{everydisk}Otherwise use $\exp_v^{-1}$ on the direction sphere to identify the parameter disk with $D_\omega$ and each set of minimizing directions with a nonempty compact subset $\Gamma(w)\subset D_{3\omega}$. The coordinate maps in either direction are $2$-Lipschitz. Fix $\epsilon_0<\min(\omega,\gamma_0)/20$. If all diameters were less than $\epsilon_0$, upper semicontinuity would give a finite open cover with points $v_i\in\Gamma(w_i)$ such that $\Gamma(w)$ lies within $2\epsilon_0$ of $v_i$ on the corresponding set. The average $F(w)$ of the $v_i$ with respect to a subordinate partition of unity satisfies
$$
 |F(w)-v'|\le2\epsilon_0\qquad(v'\in\Gamma(w)).
$$
On the boundary $0\in\Gamma(w)$. The projection of $F$ onto $D_\omega$ has a fixed point by Brouwer's theorem. The boundary estimate makes it interior, hence $F(w)=w$, contradicting the excluded cap. In either case some $w$ has two minimizing directions separated by at least $\gamma=\min(\omega,\epsilon_0/2)>0$, uniformly in the exterior data.

\subsection*{Restoring the distance to the center}

\notationanchor{everycorrect}The distance increment $\Delta$ satisfies $0\le\Delta\le C\eta$ by comparison along the old segment. In the unchanged region $u_o<a_0/2$ replace the radial term by
$$
 (1+\beta_0\chi_0(u_o))^2\myd u_o^2,\qquad \beta_0=-\Delta ,
$$
where $\chi_0$ is nonnegative, smooth, supported in $(a_0/5,a_0/3)$ and has integral one. From first arrival at $u_o=a_0/2$ on a path from $x$, the least remaining length to $o$ is attained radially and changes by exactly $\beta_0$. Excursions back outside this sphere cannot help, by considering the last crossing. Thus the original distance is restored and both directions persist. For every $|\beta_0|\le C\eta$ this change is $O_{a_0}(\eta)$ in $C^2$ and retains positive Ricci curvature.

Apply Section~\ref{ball:angular} with $3\rho<a_0/5$. The normal metric there is still the original member of the compact smooth family. Its uniform polar estimates and the separation $\gamma$ are precisely the inputs to that construction. Use its finite list of volume-preserving isotopies, its smooth cap and its chord estimate. In the original units the distance to $o$ is unchanged, and \eqref{ball:gap} holds with the same $c_*>0$ for all the models under consideration. The sphere $\Sigma_o$ bounds a smooth disk and its point set is independent of the direction, correction and isotopy chosen. The curvature bound on the rescaled core is uniformly positive, hence exceeds $\kappa_{\rm Ric}$ in original units for small $S$. The total change in lengths can be made as small as prescribed by the choices above and those in Section~\ref{ball:angular}.

\section{Realizing the open conditions}

\notationanchor{everydist}Return to the original units. Fix a parameter $(x,s)$ assigned to this ball by \eqref{every:window}, including the neighborhood condition. Since $s\ge1/j$, $x$ is outside the coordinate ball for small $h$. Let $\mathscr L_x(z)$ be the distance to $o(z)$ in the common background, and $\mathscr G_x(z)$ the distance with just the kernel at $z$ inserted, before the changes in the rescaled unit ball. Call this smaller ball the core.

\subsection*{A finite choice of metrics}

The choices are $w$, $\beta_0$ and a member of the finite list of angular isotopies. We can allow all combinations. Together with the rescaled models they form a compact smooth family, using finitely many local choices of normal frames. Take a finite net of $J_*$ choices with length ratios within $e^{\pm\zeta_0}$, where $4(e^{\zeta_0}-1)<c_*/20$. This number can be fixed independently of $S$. From first entry into the core the remaining length of a minimizing curve to any point there is at most $4S$, by comparison with an internal segment. Comparing both ways, the error due to this finite choice is less than $c_*S/20$. Thus if
\begin{equation}\label{every:selection}
 s+c_*S/3\le\mathscr G_x(z)\le s+2c_*S/3 ,
\end{equation}
at least one choice gives a distance $d^{(z)}$ satisfying
\begin{equation}\label{every:strict}
 d^{(z)}(x,o(z))>s+c_*S/4,\qquad
 \max_{\Sigma_o}d^{(z)}(x,\cdot)<s-c_*S/4 .
\end{equation}

The function $\mathscr G_x$ has a Lipschitz constant $C_h$ on $Q_*$ independent of $S$. Move $z$ to $z'$ by a small rotation of the round surface. Multiply its Killing field by a cutoff equal to one on $r<R/2$ and zero on $r\ge R$. For small $S$ the entire moving kernel stays in $r<R/2$. The time-one flow fixes $x$ and transports the kernel exactly. In the transition region $W,H_0$ are independent of $z$, so only derivatives of the cutoff contribute to the Lie derivative, with norm at most $C_h|z-z'|$. Integrating and using boundedness of the distances proves the assertion. The choices in \eqref{every:strict} are measurable in $z$ since frames can be taken smoothly on $Q_*$ and both the metric and the compact sphere vary continuously for each fixed choice.

\subsection*{A strict Lipschitz estimate on the common background}

We need
\begin{equation}\label{every:slow}
 |\mathscr L_x(z)-\mathscr L_x(z')|\le0.9|z-z'|\qquad(z,z'\in Q_*).
\end{equation}
For every current metric its distance function $f$ from $x$ satisfies
\begin{equation}\label{every:expansion}
 f(Y,z)=d_b(x,y)+\mathbf v\cdot(Y,z)+O(h^2)\qquad(r\le R).
\end{equation}
Only the smooth background distance is Taylor expanded here. The estimate for the change in distances follows from $d_\infty=O(h^2)$ relative to $g_b$.

Let $q=(Y_q,z_q)$ be the last crossing of $r=R$ along a common background minimizer to $o(z)$, with remaining length $l$. Straight segment comparison and \eqref{every:expansion} give
$$
 l=(1+O(h^2))|q-o(z)|=\mathbf v\cdot(o(z)-q)+O(h^2).
$$
Since $R$ is a fixed multiple of $h$, the unit vector along $o(z)-q$ differs from $\mathbf v$ by $o(1)$. Thus $|z-z_q|\le0.78l$ by \eqref{every:tilt}, and $l\le2R$.

\notationanchor{everymoment}On the last portion of the unit speed geodesic, $W,H_0$ are independent of $z$. Longitudinal variation gives $\nabla^{g_z}_{\dot z}(H_0\dot z)=0$, also across the transverse axis. Let $p_0$ be the norm of this parallel vector. The projection is constant or a reparametrized round geodesic of length at most $3R$, below the injectivity radius. Hence
$$
 p_0\int_0^l H_0(t(v))^{-1}\,\myd v
   =d_{g_z}(z_q,z)\le(1+O(h^2))|z_q-z|,\qquad p_0<0.82.
$$
First variation at the endpoint bounds the upper directional derivatives in Euclidean longitudinal unit directions by $0.83$. Any minimizer gives the required comparison even at a cut point. The restriction to every segment in $Q_*$ is Lipschitz. Integrating the two directional bounds proves \eqref{every:slow}.

\subsection*{Preservation of distances under simultaneous insertion}

\notationanchor{everyseparate}Take finitely many $z_i$ separated in Euclidean distance by at least $\Lambda T$, where $\Lambda=1000$. For sufficiently small $h$ the round normal coordinates give $d_{g_z}(z_i,z_j)\ge\frac12|z_i-z_j|>4T$, so the supports are disjoint. Write $o_i=o(z_i)$ and $C_i=\{\lambda_i\le2T\}$. Choose a modification at each target. Outside $\bigcup_i C_i$ all metrics under comparison coincide. In every metric two points of $C_i$ can be joined inside it at cost at most $6T$, using product radial paths through $o_i$. By comparing from first entry into $C_i$, for any $a'$ in its core we have
$$
 |d^{(z_i)}(x,a')-\mathscr L_x(z_i)|\le6T.
$$
This also holds for $\mathscr G_x(z_i)$ in place of $d^{(z_i)}(x,a')$.

For either the single target or the simultaneous metric a path to $a'$ that first hits $C_j$, $j\ne i$, has length at least
$$
\begin{aligned}
 &\mathscr L_x(z_j)-6T+0.98|z_i-z_j|-12T\\
 &\hspace{18mm}\ge\mathscr L_x(z_i)+0.08|z_i-z_j|-18T
 >\mathscr L_x(z_i)+6T .
\end{aligned}
$$
Indeed use the common background up to the first hit and the global bound $d(o_i,o_j)\ge e^{-Ch^2}d_b(o_i,o_j)\ge0.98|z_i-z_j|$ thereafter. The background minimizing segment stays in the normal chart by length comparison. By \eqref{every:slow} and $|z_i-z_j|\ge1000T$, the excess is at least $(0.08\cdot1000-18)T=62T$. A minimizer for a single target hits $C_i$ first and its remaining length is at most $6T$, too short to visit another $C_j$. It gives the same upper bound in the simultaneous metric. Applying the exclusion again in that metric gives the reverse comparison. Thus the distances to the entire core agree exactly, and \eqref{every:strict} persists.

\subsection*{Simultaneous selection and completion of the density proof}

For $|z_2|\le\ell_Q/10$, equations \eqref{every:tilt}, \eqref{every:window} and \eqref{every:expansion} imply
$$
 \mathscr G_x(-\ell_Q/2,z_2)<s-\ell_Q/10,\qquad
 \mathscr G_x(\ell_Q/2,z_2)>s+\ell_Q/10 .
$$
Indeed $0.55/2-0.075-0.05>0.1$ and $h^2=o(\ell_Q)$. On each such horizontal segment take a point where $\mathscr G_x=s+c_*S/2$. The interval of radius $c_*S/(6C_h)$ about this point satisfies \eqref{every:selection}. This gives an area of at least $c_h S$ in the interior of $Q_*$ at a fixed positive distance from its boundary.

Use all squares of a grid of side $\Lambda T$ contained in $Q_*$. In each independently sample a uniform point, one of the $J_*$ choices uniformly and a uniform priority. Keep only squares of highest priority among themselves and their neighbors, including those sharing a vertex. The retained points are sufficiently separated. For a fixed parameter the sum of the probabilities of retention and success in \eqref{every:strict} is at least
$$
 \frac{c_h S}{9J_*\Lambda^2 T^2}.
$$
Full squares cover the interior region. Each suitable point has a successful choice and retention has probability at least $1/9$. Color the squares by their indices modulo three. Events within one color are independent. The color with largest sum bounds the failure probability by
$$
 \exp(-c'_h S/T^2)=\exp(-c'_h S^{-1/10}).
$$
Take a $c_*S/100$-net in the assigned parameter set for $d_b$ on centers plus radius difference. It has at most $C'_h S^{-(n+1)}$ points. The union bound gives simultaneous success for small $S$, preserved by the preceding comparison. Since the length ratio to the background is below two, passing from the net to all parameters leaves a margin of at least $c_*S/5$ on each side for the disk bounded by $\Sigma_o$.

\begin{proof}[Proof of Proposition~\ref{every:density}]
Work successively in the disjoint balls, keeping the exterior fixed. All assignments use $g_b$. The cost bound $h^2$ in each ball and disjointness give \eqref{every:expansion}. Prescribe the length tolerance so that each earlier distance margin drops by at most half. This is possible by compactness and boundedness of the distances. With the ball and tolerance fixed choose $A,\eps,c$, then the local deformations using the rescaled curvature bound, then the finite net and finally $S$. No common $S$ is needed. After $k$ further steps a margin $m_i$ is at least $2^{-k}m_i$.

Each parameter in $\mathscr P_0$ now has two disks in disjoint balls inside $O$. The smooth metric satisfies the strict lower bound and is within $Ch^2$ of $g_b$ in $d_\infty$. Taking $h$ arbitrarily small covers all parameters in \eqref{every:parameters} and proves density.
\end{proof}

\hypersetup{bookmarksdepth=0}

\chapter{Uniqueness of strong exterior derivatives on Ricci limits}\label{ch:exterior-derivative}
\hypersetup{bookmarksdepth=1}

\section{The exponent for simultaneous uniqueness}

Cheeger and Colding \cite[Remark~6.5]{CheegerColdingIII} observe that their argument would extend to forms given a suitable a priori estimate. We study uniqueness of the exterior derivative after closing the relation generated by Lipschitz test pairs on Ricci limits. The square-integrable case uses the closed exterior derivative of \cite{GigliNotes}.

\notationanchor{formpairs}Let $(X,d,\nu)$ be a Ricci limit with a renormalized limit measure, allowing collapse. Write $\mathcal E_p^k=L^p(\Lambda^k T^*X,\nu)$ and let $\mathcal G_{p,k}$ be the closure in $\mathcal E_p^k\times\mathcal E_p^{k+1}$ of the pairs
$$
 \left(\sum_\alpha f_{0,\alpha}\,\myd f_{1,\alpha}\wedge\cdots\wedge\myd f_{k,\alpha},
 \ \sum_\alpha\myd f_{0,\alpha}\wedge\cdots\wedge\myd f_{k,\alpha}\right)
$$
with both components in the indicated spaces. The sums are finite and the factors are Lipschitz functions on $X$. We record both components to avoid assuming uniqueness in the definition. A strong exterior derivative of $\omega$ is a form $\theta$ with $(\omega,\theta)\in\mathcal G_{p,k}$.

\begin{maintheorem}\label{forms:threshold}
For $1\le p<\infty$, strong $L^p$ exterior derivatives are unique on every Ricci limit in every positive degree if and only if $p\ge2$.

For $1\le p<2$ a single collapsed limit of complete smooth seven-manifolds with nonnegative Ricci curvature gives failure in degree two. The limit has essential dimension three and global coordinates on $\R^3$ in which, for $\Omega=(0,1)^3$,
\begin{equation}\label{forms:vertical}
 \{\theta\mid(0,\theta)\in\mathcal G_{p,2}\}
 =\{\theta\in\mathcal E_p^3\mid \theta=0\ \nu\text{-a.e. on }\R^3\setminus\Omega\}.
\end{equation}
For each fixed $k\ge2$ there is a counterexample in degree $k$ for all $1\le p<2$.
\end{maintheorem}

Theorem~\ref{forms:dual} gives a criterion in each fixed degree. Theorems~\ref{forms:spectrum}--\ref{forms:mixed} treat individual intervals, prescribed regions and different exponents for the two components. Theorems~\ref{forms:joint} and~\ref{forms:components} classify the simultaneous intervals in degrees $2,\ldots,\dimess X-1$ and prescribe the sets on which individual coefficients can occur. The optimal universal range for degree one remains undetermined by these arguments.

\section{Uniqueness for input exponents at least two}

Every smooth approximant with a Ricci lower bound $K$ satisfies $\RCD(K,\infty)$, also after multiplying its volume by a positive constant. Stability under pointed measured convergence \cite[Theorem~7.2]{GMS} gives the same property for $X$. In the resulting $L^2$ calculus the exterior derivative is closed and agrees with the formula for test pairs when all factors are Lipschitz with bounded support \cite[Theorem~2.24(ii) and Proposition~2.25(i)]{GigliNotes}.

To compare the norms, recall that the pointwise norm of a Lipschitz differential in the rectifiable calculus equals its pointwise Lipschitz constant almost everywhere \cite[p.~67, before (6.23)]{CheegerColdingIII}. For Lipschitz functions of bounded support, local doubling and the local Poincar\'e inequality give the same equality for Cheeger's minimal generalized upper gradient \cite[Theorem~6.1]{CheegerDifferentiability}. At exponent two this gradient agrees with the minimal weak upper gradient defined by test plans \cite[Theorem~7.4 and \S\,8.2]{AGSGrad}. Cutoffs and locality extend the comparison to arbitrary Lipschitz functions on each ball. Polarizing for a finite collection of functions identifies their Gram matrices almost everywhere. The determinant formula for scalar products of wedges then identifies the norms of all finite sums above in the two calculi.

\notationanchor{formmixed}More generally, for $1\le p,q<\infty$ let $\mathcal G_{p,q,k}$ be the closure of the same finite test pairs in $\mathcal E_p^k\times\mathcal E_q^{k+1}$, requiring both components to belong to the indicated spaces before taking the closure. Thus $\mathcal G_{p,p,k}=\mathcal G_{p,k}$.

		\begin{lem}\label{forms:positive}
On every Ricci limit, $(0,\theta)\in\mathcal G_{p,q,k}$ implies $\theta=0$ whenever $p\ge2$, for every finite $q\ge1$ and every $k\ge1$.
		\end{lem}

		\begin{proof}
Let $(\omega_i,\theta_i)$ be test pairs tending to $(0,\theta)$ in $L^p\times L^q$. For any Lipschitz function $\chi$ of bounded support take the pairs
$$
 (\chi\omega_i,\chi\theta_i+\myd\chi\wedge\omega_i).
$$
We may cut off every factor outside a neighborhood of $\supp\chi$. Both components of each resulting pair are in $L^2$. The first tends to zero in $L^2$, and the second tends to $\chi\theta$ in $L^1$, since bounded sets have finite measure. The Gram matrix comparison identifies the $L^1$ limit in the metric calculus by completion. Two cutoffs equal to one on the same ball give identical limits there, since the second components already agree there almost everywhere. Exhaustion by balls thus defines $\theta$ locally in this calculus, preserving its pointwise norm.

Fix test vector fields $X_0,\ldots,X_k$ in the sense of \cite[Section~2.4.1]{GigliNotes}. The integration by parts formula \cite[Definition~2.23, (2.26)]{GigliNotes} gives
$$
 \left|\int_X(\chi\theta_i+\myd\chi\wedge\omega_i)(X_0,\ldots,X_k)\,\myd\nu\right|
 \le C(X_0,\ldots,X_k)\|\chi\omega_i\|_2 .
$$
Indeed each term pairs $\chi\omega_i$ with bounded fields and one divergence or Lie bracket in $L^2$. This follows from the covariant derivative formula in \cite[Theorem~2.16(iv)]{GigliNotes} and the product rule. Boundedness of the fields lets us pass to the $L^1$ limit on the left. Varying $\chi$ gives $\theta(X_0,\ldots,X_k)=0$ almost everywhere.

A countable family of test fields spans the tangent spaces almost everywhere by the density stated before \cite[Theorem~2.16]{GigliNotes}. To see this, restrict measurable orthonormal frames to countably many sets of finite measure and approximate each resulting field in $L^2$ by test fields. Pass to subsequences converging pointwise almost everywhere. The pointwise span is closed by finite dimensionality. Testing on all tuples from this family proves the lemma.
		\end{proof}

\section{A collapse with nonnegative Ricci curvature}

We construct a single counterexample in degree two for all $1\le p<2$. On a three-dimensional base, a conformal change by a factor $w$ in distance multiplies the pointwise norm of a $k$-form by $w^{-k}$. We choose the collapsing fibers so that the projected volume is proportional to $w^2\,\myd x$. Near a pole of $w$, the resulting weight in the norm of a three-form is small enough to allow concentration of its Euclidean coefficients.

\notationanchor{newton}For $n\ge1$ let $\mathcal Q_n$ be the dyadic cubes of side $\ell_n=2^{-n}$ in $\Omega=(0,1)^3$. Write $z_Q$ for the center of $Q$ and set $c_n=\ell_n^3/n^2$. On $\R^3$ put
$$
 V_j(x)=1+\sum_{n=1}^j c_n\sum_{Q\in\mathcal Q_n}
 \big(|x-z_Q|^2+j^{-2}\big)^{-1/2},\qquad
 V(x)=1+\sum_{n\ge1}c_n\sum_{Q\in\mathcal Q_n}|x-z_Q|^{-1}.
$$
Then $V_j\uparrow V$. On any bounded set the $L^s$ norms of $|x-z_Q|^{-1}$ are uniformly bounded for fixed $1\le s<3$. Since $c_n\#\mathcal Q_n=n^{-2}$, the triangle inequality gives $V\in L^s_{\rm loc}$. Let $u_j=\frac45\log V_j$, \notationanchor{newtonweights}$w_j=e^{u_j}$ and $w=V^{4/5}$. In particular
\begin{equation}\label{forms:potential}
 1\le w_j\uparrow w,\qquad w\in L^{7/2}_{\rm loc},\qquad
 w(x)\ge \left(\frac{c_n}{|x-z_Q|}\right)^{4/5}
 \quad (Q\in\mathcal Q_n).
\end{equation}

\notationanchor{newtonfiber}With $g_{\rm E}$ Euclidean and $g_{S^4}$ unit round, take on $\R^3\times S^4$ the metric
$$
 g_j=w_j^2g_{\rm E}+f_j^2g_{S^4},\qquad
 f_j=\eps_j e^{-u_j/4},\qquad
 \eps_j=(j+1+\|\Delta u_j\|_\infty)^{-1}.
$$
Here the derivatives are Euclidean and bounded for each fixed $j$. The metrics are smooth and complete, since projection to Euclidean space is $1$-Lipschitz and the inverse images of compact sets are compact.

For the curvature computation suppress $j$. Each regularized kernel in $V_j$ has Laplacian $-3j^{-2}(|x-z_Q|^2+j^{-2})^{-5/2}$. Thus
$$
 -\Delta u=-\frac45\frac{\Delta V_j}{V_j}+\frac54|\nabla u|^2
 \ge\frac54|\nabla u|^2.
$$
For $g_B+f^2g_{S^m}$ the horizontal Ricci tensor is $\Ric_B-mf^{-1}\hess_B f$. The mixed tensor vanishes and the Ricci curvature of a vertical vector of unit length in the total metric is $(m-1)(1-|\nabla_B f|^2)/f^2-\Delta_B f/f$. With $m=4$ and $g_B=e^{2u}g_{\rm E}$ the conformal change formulas give
\begin{align*}
 \Ric_B&=-D^2u+\myd u\otimes\myd u-(\Delta u+|\nabla u|^2)g_{\rm E},\\
 -4f^{-1}\hess_B f&=D^2u-\tfrac94\myd u\otimes\myd u+|\nabla u|^2g_{\rm E}.
\end{align*}
Their sum is the horizontal Ricci tensor of the warped product,
$-(\Delta u)g_{\rm E}-\tfrac54\myd u\otimes\myd u\ge0$. For a vertical unit vector $e$,
$$
 \Ric_{g_j}(e,e)=\frac3{f^2}-\frac{\Delta_B f}f
 -3\frac{|\nabla_B f|^2}{f^2}
 =3\eps_j^{-2}e^{u/2}+\tfrac14e^{-2u}\Delta u\ge0
$$
by the choice of $\eps_j$ and $u\ge0$. The mixed terms vanish. Finally $w_j^3 f_j^4=\eps_j^4 w_j^2$, which gives the required volume factor.

\section{The limit metric and norms of forms}

\notationanchor{formmetric}Write $d_j$ for the distance of $w_j^2g_{\rm E}$ on $\R^3$. Projection from $(\R^3\times S^4,g_j)$ onto this base has distortion at most $\pi\eps_j$. Indeed one can lift any path at fixed sphere coordinate and move along the final fiber. The distances $d_j$ increase. We prove local uniform convergence to a finite distance~$d$.

Set $q_0=7/2$. For $r=|x-y|>0$ and $0<\tau<1/2$, choose $z$ uniformly in the Euclidean ball of radius $\tau r$ about $(x+y)/2$. For every nonnegative Borel function $G$,
\begin{equation}\label{forms:segments}
 \mathbb E_z\left(\int_{[x,z]}G\,\myd s_{\rm E}+\int_{[z,y]}G\,\myd s_{\rm E}\right)
 \le C\tau^{-3/q_0}r
 \left(\avint_{B^{\rm E}_{2r}(x)}G(\xi)^{q_0}\,\myd\xi\right)^{1/q_0}.
\end{equation}
In fact $x+t(z-x)$ is uniform on a ball of radius $t\tau r$ in $B^{\rm E}_{2r}(x)$. By H\"older's inequality the expectation of $G$ there is at most $(2/(t\tau))^{3/q_0}$ times the last average raised to $1/q_0$. Integrate over $0<t<1$, using $|z-x|\le r$ and $3/q_0<1$. The segment from $y$ satisfies the same estimate.

Applying \eqref{forms:segments} with $G=w$ and fixed $\tau$ gives, on each compact set $K$,
$$
 |x-y|\le d_j(x,y)\le C_K |x-y|^{1-3/q_0}.
$$
Monotonicity and equicontinuity give the asserted convergence. The distance $d$ induces the Euclidean topology and has compact closed balls. The projection estimate therefore gives pointed convergence to $(\R^3,d,0)$ from any fixed base point $(0,\sigma_0)$. Indeed bounded metric balls project into bounded Euclidean balls, and points at $d$-distance at most $R$ from zero lift to points within $R+\pi\eps_j$ of the base point.

\notationanchor{formmeasure}After division by $\vol(S^4)\eps_j^4$, the projected volumes are $w_j^2\,\myd x$ and converge locally to $\mu=w^2\,\myd x$ by \eqref{forms:potential}. The rescaled masses of unit balls are bounded above by $\mu(B^{\rm E}_1(0))$ and bounded below for large $j$ by the Euclidean volume of a small fixed ball whose full preimage lies in the unit ball. Passing to a subsequence gives a renormalized limit measure $\nu$ proportional to $\mu$. We compute all norms with $\mu$, which leaves strong convergence unchanged.

At every $L^{q_0}$ Lebesgue point $x$ of $w$ we have, uniformly for $y,y'\in B_R^{\rm E}(x)$,
\begin{equation}\label{forms:infinitesimal}
 d(y,y')=w(x)|y-y'|+o(R)\qquad(R\downarrow0).
\end{equation}
For each fixed $j$, smoothness gives $d(y,y')\ge d_j(y,y')=w_j(x)|y-y'|+o_j(R)$ on such pairs. Letting $j$ increase after $R\downarrow0$ gives the lower bound. For the upper bound use the two segments in \eqref{forms:segments} with endpoints $y,y'$ and $w_j\le w(x)+|w-w(x)|$. Their total Euclidean length is at most $(1+2\tau)|y-y'|$. The expected integral of the error is bounded by
$$
 C_\tau R^{1-3/q_0}
 \left(\int_{B_{5R}^{\rm E}(x)}|w(\xi)-w(x)|^{q_0}\,\myd \xi\right)^{1/q_0}=o_\tau(R).
$$
This bound is independent of $j$. Pass to the limit in $j$, then let $R\downarrow0$ and $\tau\downarrow0$. Since $d$ dominates Euclidean distance, rescaling the coordinates about $x$ gives the unique tangent $(\R^3,w(x)|\cdot|_{\rm E},0)$. The measures $\mu$ and $\myd x$ have the same null sets, so the essential dimension is three.

By \eqref{forms:infinitesimal}, almost every $x$ belongs to one of the Borel sets where $d(x,y)\le m|x-y|$ whenever $|x-y|<1/m$, for some integer $m\ge1$. It suffices to test rational $y$ by continuity. Subdividing these sets into pieces of Euclidean diameter less than $1/m$ gives bi-Lipschitz charts. On the full measure set in \eqref{forms:infinitesimal}, each linear function $\xi\mapsto a\cdot\xi$ has pointwise Lipschitz constant $|a|/w(x)$ at $x$. Polarization gives the inverse metric $w^{-2}g_{\rm E}^{-1}$ and hence for a $k$-form $\alpha$ in these coordinates,
\begin{equation}\label{forms:weights}
 \|\alpha\|_{L^p(\mu)}^p=\int_{\R^3}|\alpha|_{\rm E}^p w^{2-kp}\,\myd x.
\end{equation}
Every smooth compactly supported Euclidean form gives a test pair with its ordinary exterior derivative. Indeed its coefficients and the coordinate functions cut off to agree with the coordinates near their supports are Lipschitz for $d\ge|\cdot|_{\rm E}$.

\section{Two-forms with prescribed limiting exterior derivative}

\notationanchor{formflux}Let $\Xi=\myd x^1\wedge\myd x^2\wedge\myd x^3$. Fix $F\in C_c^\infty(\Omega)$, extended by zero to $\R^3$. We construct smooth two-forms $\omega_n$, supported in a fixed compact set, such that
\begin{equation}\label{forms:fluxlimit}
 \omega_n\longrightarrow0\ \text{in }L^p(\mu)\quad(1\le p<2),\qquad
 \myd\omega_n\longrightarrow F\Xi\ \text{in }L^2(\mu).
\end{equation}
The same sequence works for all these exponents. The construction moves the signed mass in each cube to its center, where the weight for three-forms in \eqref{forms:weights} is small.

\notationanchor{formtransport}Fix $n$ and abbreviate $\ell=\ell_n$, $c=c_n$. For $Q\in\mathcal Q_n$ set $m_Q=\int_Q F\,\myd x$ and define a vector measure $T_Q$ by
$$
 T_Q(\psi)=\int_Q F(x)\int_0^1
 (z_Q-x)\cdot\psi((1-t)x+tz_Q)\,\myd t\,\myd x
$$
for smooth compactly supported vector fields $\psi$. Taking $\psi=\nabla\varphi$ gives
$$
 \Div T_Q=F\mathbf 1_Q\,\myd x-m_Q\delta_{z_Q}
$$
by the fundamental theorem of calculus. With $s=1-t$ the change of variables $y=z_Q+s(x-z_Q)$ gives a density supported on $\overline Q$. Writing $a=|y-z_Q|$, we have for $0<a\le\sqrt3\ell$
$$
 |T_Q(y)|\le\|F\|_\infty a\int_{a/(\sqrt3\ell)}^1 s^{-4}\,\myd s
 \le C_F\ell^3a^{-2}.
$$

\notationanchor{formmollify}Let $\kappa_\delta=\delta^{-3}\kappa(\cdot/\delta)$ for a smooth nonnegative function $\kappa$ supported in the Euclidean unit ball with integral one. Take $\delta=\ell^{40}$ and put
$$
 W_n=\sum_{Q\in\mathcal Q_n}T_Q*\kappa_\delta,\qquad
 \omega_n=\iota_{W_n}\Xi .
$$
Convolution and the divergence formula yield
$$
 \myd\omega_n=\left(F*\kappa_\delta-\sum_{Q\in\mathcal Q_n}
 m_Q\kappa_\delta(\cdot-z_Q)\right)\Xi .
$$
The term with $F*\kappa_\delta$ converges to $F\Xi$ in $L^2(\mu)$ since the weight in \eqref{forms:weights} is $w^{-4}\le1$. The bumps at the centers have disjoint supports, and on the bump at $z_Q$ we have $w^{-4}\le(\delta/c)^{16/5}$ by \eqref{forms:potential}. Hence
\begin{align*}
 \left\|\sum_Q m_Q\kappa_\delta(\cdot-z_Q)\Xi\right\|_{L^2(\mu)}^2
 &\le C\sum_Q |m_Q|^2\delta^{-3}(\delta/c)^{16/5}\\
 &\le C_F\ell^3 c^{-16/5}\delta^{1/5}
 =C_F\ell^{7/5}n^{32/5}\longrightarrow0 .
\end{align*}

For the two-forms, the estimate $|T_Q*\kappa_\delta(y)|\le C_F\ell^3a^{-2}$ follows by comparing distances when $a\ge2\delta$. When $a<2\delta$, use
$\delta^{-3}\int_{|z|<3\delta}|z|^{-2}\,\myd z\le C\delta^{-2}\le C'a^{-2}$.
The $\delta$-neighborhoods of the cubes have uniformly bounded overlap. For $3/2<p<2$, the weight is $w^{-2(p-1)}$. Integrating radially about each center and summing gives
\begin{align*}
 \|\omega_n\|_{L^p(\mu)}^p
 &\le C_{F,p}\ell^{3p-3}\int_0^{3\ell}a^{2-2p}
 \min\{1,(a/c)^{8(p-1)/5}\}\,\myd a\\
 &\le C_{F,p}\ell^{3p-3} c^{3-2p}
 = C_{F,p}\ell^{6-3p}n^{4p-6}\longrightarrow0 .
\end{align*}
Indeed below $c$ the power of $a$ is $-2(p-1)/5>-1$, while above $c$ it is $2-2p<-1$. Splitting the integral at $c$ thus gives the stated bound. All supports lie in a fixed set of finite $\mu$-measure. H\"older's inequality proves the remaining cases in \eqref{forms:fluxlimit} and gives convergence of the derivatives in $L^p(\mu)$ for every $1\le p<2$.

\section{All strong derivatives of the zero two-form}

For $1\le p<2$ the space of $\theta$ such that $(0,\theta)\in\mathcal G_{p,2}$ is a closed linear subspace. By \eqref{forms:fluxlimit} it contains every $F\Xi$ with $F\in C_c^\infty(\Omega)$. These coefficients are dense in $L^p(\Omega,w^{2-3p}\,\myd x)$ since the weight is positive almost everywhere and at most one. This proves one inclusion in \eqref{forms:vertical}.

Conversely, on every relatively compact open subset of $\R^3\setminus\overline\Omega$, the series for $V$ and all its derivatives converge uniformly, and $w$ is bounded. Locally the distance $d$ is bi-Lipschitz equivalent to Euclidean distance by the lower bound on $d$ and the upper bound along short straight segments for $d_j$. Thus each Lipschitz factor is locally Euclidean Lipschitz there. The formal exterior derivative of a test form agrees with its distributional derivative, as follows by mollifying the factors locally and using convergence of their uniformly bounded gradients almost everywhere. If test pairs converge to $(0,\theta)$ in $L^p(\mu)$, both components converge locally in Euclidean $L^1$ there by \eqref{forms:weights}. Passing to distributions gives $\theta=0$ off $\overline\Omega$. Since $\mu(\partial\Omega)=0$, this proves \eqref{forms:vertical}.

For $k>2$ take the product of the approximating manifolds and of the limit with the flat torus $\R^{k-2}/\mathbb Z^{k-2}$. This preserves the Ricci bound. The product projections still give pointed convergence, and the limit measure is proportional to the product of $\mu$ with torus volume. The torus volume form is closed and is a finite sum of Lipschitz test forms by a partition of unity in coordinate charts. Wedge the pullbacks of $\omega_n$ with this volume form. The latter has pointwise norm one and the product metric makes the factors orthogonal. Thus \eqref{forms:fluxlimit} holds in degrees $k$ and $k+1$ with limiting derivative the product of $F\Xi$ and torus volume. Taking $F\ne0$ completes the proof of Theorem~\ref{forms:threshold}.\hfill$\square$

\section{The dual fields}

\notationanchor{forms}Let $X$ be a separable metric space with a $\sigma$-finite Radon measure $\mu$, a measurable finite-dimensional Hilbert cotangent bundle and the Lipschitz differential calculus of a rectifiable atlas. Let $1\le p<\infty$, $1/p+1/p'=1$ and $\mathcal E_p^i=L^p(\Lambda^i T^*X,\mu)$. Use the linear space $\mathcal G_d\subset \mathcal E_p^k\times \mathcal E_p^{k+1}$ of test pairs $(\omega,\theta)$ given by Lipschitz forms and their formal exterior derivatives. For a term $f_0\,\myd f_1\wedge\cdots\wedge\myd f_k$ the second component is $\myd f_0\wedge\cdots\wedge\myd f_k$. The argument applies to any linear test relation stable under
$$
 (\omega,\theta)\mapsto(\chi\omega,\chi\theta+\myd\chi\wedge\omega)
$$
for Lipschitz functions $\chi$ of bounded support. We assume that the norm of a differential is bounded by a fixed multiple of the Lipschitz constant. For our finite sums, replace each coefficient $f_0$ by $\chi f_0$. This product is globally Lipschitz, since $f_0$ is bounded on $\supp\chi$ and $\chi$ vanishes outside it. The product rule gives the displayed pair, both of whose components belong to $L^p$. Thus the required stability holds even when the original factors are unbounded, and $\overline{\mathcal G_d}=\mathcal G_{p,k}$.

\notationanchor{dual}A test multivector $\mathcal V_{k+1}\in L^{p'}(\Lambda^{k+1}TX)$ is admissible if for some $\mathcal W_k\in L^{p'}(\Lambda^k TX)$,
\begin{equation}\label{exterior-derivative:test}
 \int\ip{\mathcal V_{k+1}}{\theta}\,\myd\mu=\int\ip{\mathcal W_k}{\omega}\,\myd\mu
 \qquad ((\omega,\theta)\in\mathcal G_d).
\end{equation}

		\begin{maintheorem}\label{forms:dual}
\notationanchor{closure}The closed relation $\overline{\mathcal G_d}$ is single-valued if and only if a countable family of admissible multivectors spans $\Lambda^{k+1}T_xX$ for $\mu$-almost every $x$. Here single-valued means that $(0,\eta)\in\overline{\mathcal G_d}$ implies $\eta=0$.
		\end{maintheorem}

		\begin{proof}
The annihilator of $\mathcal G_d$ consists of pairs $(-\mathcal W_k,\mathcal V_{k+1})$ in \eqref{exterior-derivative:test} by $L^p$ duality in measurable orthonormal frames. Hahn--Banach therefore identifies the vertical part of the closed relation with the common annihilator of all admissible $\mathcal V_{k+1}$. For Lipschitz $\chi$ of bounded support, multiplication by $\chi$ preserves admissibility, with boundary $\chi \mathcal W_k-\iota_{\myd\chi}\mathcal V_{k+1}$. Hence for each admissible $\mathcal V_{k+1}$ a vertical $\eta$ satisfies $\ip{\mathcal V_{k+1}}{\eta}=0$ almost everywhere, by testing against all such $\chi$. Indeed the pairing is integrable and indicators of bounded open sets are increasing limits of Lipschitz functions of bounded support. A countable spanning family implies uniqueness.

Conversely choose a probability measure equivalent to $\mu$ if $\mu\ne0$. Among countable families take the supremum of the integral of the function $m/(1+m)$ of their pointwise rank $m$. The union of families approaching the supremum attains it. Each further admissible field lies almost everywhere in this span, since otherwise adjoining it increases the integral. If the span is deficient on a set of positive measure, choose there a measurable unit covector in its orthogonal complement by projecting the first available frame vector and normalizing. Restrict it to a subset of positive finite measure and extend by zero. This is a nonzero common annihilator in $\mathcal E_p^{k+1}$, contradicting uniqueness. The argument also applies to $p'=\infty$.
		\end{proof}

On a Euclidean open set with measure $w\,\myd x$, $0<w<\infty$ a.e., it suffices that $w^{1-p'}$ be locally integrable for $p>1$. For $p=1$ it suffices that $1/w\in L^\infty_{\rm loc}$. Take smooth compactly supported coordinate multivectors divided by $w$. Their Euclidean boundaries divided by $w$ give \eqref{exterior-derivative:test}, by ordinary integration by parts and local smoothing of Lipschitz factors. A countable collection of cutoffs suffices.

\section{A scalar Poincar\'e inequality does not suffice}

For the carpets considered below, Hinz and Teplyaev \cite[Theorem~2.1 and Corollary~2.1 of the arXiv version]{HT} prove that the adjoint of curl has trivial domain when the domain of curl contains all smooth vector fields. In particular curl is not closable. We give a direct construction with uniform convergence and a pointwise identity on the carpet. Starting with the closed unit square, at step $j\ge1$ subdivide each retained square into $(2j^2+1)^2$ equal squares and remove the open central square. Write $S$ for the intersection, $a_j=(2j^2+1)^{-1}$ and $\ell_j=\prod_{i<j}a_i$. The area $\prod_j(1-a_j^2)$ is positive. With restricted Euclidean distance and area, $S$ is Ahlfors two-regular and supports a $(1,1)$-Poincar\'e inequality by \cite[Theorem 1.5 and Proposition 3.1]{MTW}, since $\sum a_j<\infty$. Since $\ell_j\le3^{1-j}$, we have $\ell_j/a_j\to0$, as required by \cite[Theorem~2.1, condition~(2)]{HT}.

		\begin{prop}
There are smooth one-forms $\omega_j$ on the plane whose restrictions tend uniformly to zero on $S$, whereas $d\omega_j=dx\wedge dy$ everywhere on $S$.
		\end{prop}

		\begin{proof}
Choose a smooth one-periodic nonnegative bump $b_j$ of integral one per period, supported modulo one strictly inside the interval of length $a_j$ centered at $1/2$, with $\|b_j\|_\infty\le C/a_j$. Let $B_j$ be the periodic primitive of $1-b_j$ with $B_j(0)=0$, so $|B_j|\le2$. Set $u=x/\ell_j$, $v=y/\ell_j$ and
$$
 \omega_j=\ell_j\big(B_j(u)\,\myd y-b_j(u)B_j(v)\,\myd x\big).
$$
Its norm is at most $C\ell_j/a_j\to0$, while
$$
 d\omega_j=(1-b_j(u)b_j(v))\,\myd x\wedge dy.
$$
Each retained parent square is aligned with the $\ell_j$ grid. Within that square the support of $b_j(u)b_j(v)$ lies strictly inside the central hole. Thus the product vanishes on $S$.
		\end{proof}

At almost every point of $S$ the identity chart has planar density one. Thus the displayed smooth pairs are also pairs in the rectifiable calculus. The same sequence violates uniqueness for every finite $p$ in degree one. On $S\times[0,1]^{k-1}$ wedging with the coordinate volume form of the cube gives the corresponding failure in degree $k$. On $S$, every admissible bivector vanishes almost everywhere. Indeed, testing \eqref{exterior-derivative:test} on the displayed sequence after multiplication by an arbitrary Lipschitz cutoff gives zero pairing with $\myd x\wedge\myd y$ almost everywhere, as in the proof of Theorem~\ref{forms:dual}.

\section{The possible sets of uniqueness exponents}\label{forms:exponents}

\notationanchor{formsets}For a fixed Ricci limit $(X,d,\nu)$ put
$$
 \mathcal N_{p,k}=\{\theta\mid (0,\theta)\in\mathcal G_{p,k}\},\quad
 \mathcal U_k(X)=\{1\le p<\infty\mid\mathcal N_{p,k}=\{0\}\},\quad
 \mathcal U(X)=\bigcap_{k\ge1}\mathcal U_k(X).
$$
If $\omega$ admits one strong derivative $\theta_0$, its full set of derivatives is $\theta_0+\mathcal N_{p,k}$. We ask how the exponents giving uniqueness depend on the space, the degree and the region where the forms are supported.

		\begin{maintheorem}\label{forms:spectrum}
As $X$ ranges over Ricci limits, the possible sets $\mathcal U(X)$ are exactly
\begin{equation}\label{forms:intervals}
 [a,\infty)\quad(1\le a\le2),\qquad
 (a,\infty)\quad(1\le a<2).
\end{equation}
The same list holds for $\mathcal U_k(X)$ for each fixed $k\ge2$. All exponents here are finite.

For $\mathcal U(X)$ one may take compact limits homeomorphic to $S^3$, obtained from metrics on $S^3\times S^3$ with a common strictly positive lower Ricci bound. For $\mathcal U_k(X)$ one may take compact limits of essential dimension $k+1$ of smooth $(k+4)$-manifolds with $\Ric\ge0$. In these latter realizations,
$$
 \mathcal G_{p,k}=\mathcal E_p^k\times\mathcal E_p^{k+1}
 \quad\text{for every }p\notin\mathcal U_k(X),\quad 1\le p<\infty.
$$
		\end{maintheorem}

For $1\le s<t<\infty$ and $\theta\in\mathcal N_{t,k}$, multiply approximating pairs by a boundedly supported Lipschitz cutoff $\chi$ as in Lemma~\ref{forms:positive}. The new pairs converge in $L^s\times L^s$ to $(0,\chi\theta)$. Exhaustion by balls shows that $s\in\mathcal U_k(X)$ implies $t\in\mathcal U_k(X)$, also for noncompact $X$. By Theorem~\ref{forms:threshold} all these sets contain $[2,\infty)$. This proves the restriction in \eqref{forms:intervals}.

\notationanchor{formregions}Let $g_0,d_0,\sigma$ denote the unit round metric, distance and unnormalized volume on $S^3$. Choose closed sets $K_p\subseteq S^3$ for $1\le p<2$ satisfying
$$
 K_t\subseteq K_s\quad\text{if }1\le s<t<2.
$$
Set $K_p=\varnothing$ for $p\ge2$. We impose no continuity condition on this family.

		\begin{maintheorem}\label{forms:regions}
There is one compact Ricci limit $(S^3,d,\nu)$, with the usual topology and with $\nu$ equivalent to $\sigma$, such that simultaneously for all $1\le p<\infty$,
\begin{equation}\label{forms:closedsets}
 \mathcal N_{p,2}=\{\theta\in\mathcal E_p^3\mid
                 \theta=0\ \text{a.e. on } S^3\setminus K_p\}.
\end{equation}
On this space $\mathcal U_1(X)=[1,\infty)$. The smooth approximants can be taken on $S^3\times S^3$ as in Theorem~\ref{forms:spectrum}.
		\end{maintheorem}

For example, let $A,B$ be disjoint closed sets of positive volume. Take $K_p=A\cup B$ for $p<4/3$, $K_p=B$ for $4/3\le p\le7/4$ and $K_p=\varnothing$ thereafter. At $p=4/3$ the derivative of zero can be any $L^p$ three-form on $B$ extended by zero almost everywhere on the complement, even if $B$ has empty interior. The smallest closed set supporting all of $\mathcal N_{p,2}$ is $\supp(\mathbf 1_{K_p}\sigma)$. Indeed $\mathbf 1_{K_p}$ times round volume is in $\mathcal E_p^3$ by \eqref{forms:roundweight} below, and $\nu$ and $\sigma$ have the same null sets.

For the relation $\mathcal G_{p,q,k}$ defined above, uniqueness means that $(0,\theta)\in\mathcal G_{p,q,k}$ implies $\theta=0$.

		\begin{maintheorem}\label{forms:mixed}
Fix $k\ge2$ and $1\le p,q<\infty$. Uniqueness for $\mathcal G_{p,q,k}$ holds on every Ricci limit if and only if $p\ge2$. The same equivalence holds for uniqueness simultaneously in all positive degrees.

\notationanchor{formcutoff}For each $2\le Q_*<\infty$ there is a single compact Ricci limit of essential dimension three on which the following hold simultaneously for all finite $p,q\ge1$.
$$
 \begin{aligned}
 \mathcal G_{p,q,2}&=\mathcal E_p^2\times\mathcal E_q^3
       &&(1\le p<2,\ 1\le q\le Q_*),\\
 (0,\theta)\in\mathcal G_{p,q,2}&\ \Longrightarrow\ \theta=0
       &&(p\ge2\ \text{or}\ q>Q_*).
 \end{aligned}
$$
		\end{maintheorem}

\section{Potentials with prescribed singularities}

\notationanchor{formcount}We construct the space in Theorem~\ref{forms:regions}. Only countably many exponents require separate constructions. Let $\mathcal P=\{t_i\mid i\ge1\}$ enumerate without repetition the rationals in $[1,2)$ together with the right discontinuities of $p\mapsto\sigma(K_p)$. This function is monotone. If $p\notin\mathcal P$ and $r_j\in\mathcal P$ decrease strictly to $p$, then
\begin{equation}\label{forms:continuity}
 \sigma\left(K_p\setminus\bigcup_j K_{r_j}\right)=0 .
\end{equation}

\notationanchor{formpoles}Choose finitely many smooth charts containing closed unit coordinate cubes whose interiors cover $S^3$. Subdivide the cubes into closed cubes $Q$ of side $\ell_n=2^{-n}$. For each cube meeting $K_{t_i}$ choose $z_{i,n,Q}\in Q\cap K_{t_i}$. Repetitions are allowed. With $r(x,z)=|x-z|$ the chordal distance in $\R^4$ and $c_n=\ell_n^3/n^2$, put
$$
 V_i^{S}(x)=1+\sum_{n\ge1}c_n\sum_Q r(x,z_{i,n,Q})^{-1},
$$
where only the chosen cubes occur. There are at most $C\ell_n^{-3}$ at each level. The kernels have uniformly bounded $L^s(\sigma)$ norms for $1\le s<3$, so $\sup_i\|V_i^{S}\|_s<\infty$ in this range.

\notationanchor{formpowers}For an integer $m\ge3$ set $\rho=m/(m+1)$. We use $m=3$ in Theorem~\ref{forms:regions} and allow larger $m$ in Theorem~\ref{forms:mixed}. Define $\alpha(t)=3(t-1)/(3t-2)$ for all $t\ge1$. For $\alpha(t)\le\rho$ put
$$
 H_t(v)=
 \begin{cases}
 1+\log v & t=1,\\
 v^{\alpha(t)/\rho} & t>1
 \end{cases}
 \quad (v\ge1).
$$
Each $H_t$ is increasing and concave, with $1\le H_t(v)\le v$ and $vH_t'(v)\le H_t(v)$. For $1<p<\infty$ write $p'=p/(p-1)$. The critical identity and its strict version are
\begin{equation}\label{forms:critical}
 \alpha(p)(2+p')=3,\qquad \alpha(t)(2+p')<3\quad(1\le t<p).
\end{equation}
Thus $H_t(V_i^S)\in L^{\rho(2+p')}(\sigma)$ for the indicated $t<p$. Powers of $V_i^S$ between zero and one are integrable since $V_i^S\ge1$ and $V_i^S\in L^1$. At $t=1$ use $(1+\log v)^b\le C_b v$ for every fixed $b>0$.

\notationanchor{formsum}We need coefficients $0<\lambda_i\le2^{-i}$ such that
$$
 A_S=1+\sum_i\lambda_i H_{t_i}(V_i^S)
$$
satisfies, simultaneously for all $1\le p<2$,
\begin{equation}\label{forms:away}
 A_S^\rho\in
 \begin{cases}
 L^{2+p'}_{\rm loc}(S^3\setminus K_p,\sigma) & p>1,\\
 L^\infty_{\rm loc}(S^3\setminus K_1,\sigma) & p=1 .
 \end{cases}
\end{equation}
Take a countable basis of round balls $D_h$ and set
$$
 s_h=\sup\big(\{1\}\cup\{p\in[1,2)\mid K_p\cap D_h\ne\varnothing\}\big),
 \qquad b_h=\rho(2+s_h')\quad(s_h>1).
$$
\notationanchor{formcoeffchoice}Choose
$$
 \lambda_i=\frac{2^{-i}}
 {1+\displaystyle\sum_{\substack{h\le i\\t_i<s_h}}
 \|H_{t_i}(V_i^S)\|_{L^{b_h}(\sigma)}} .
$$
Every denominator is finite by \eqref{forms:critical}. For fixed $h$ with $s_h>1$, the sum over $t_i<s_h$ belongs to $L^{b_h}$, since each term with $i\ge h$ has norm at most $2^{-i}$ after multiplication by $\lambda_i$.

If $x\notin K_p$, take $x\in D'\Subset D_h\subset S^3\setminus K_p$. Then $s_h\le p$. All terms with $K_{t_i}\cap D_h=\varnothing$ have their poles a common positive distance from $D'$, so their sum is bounded there. The remaining terms have $t_i\le s_h$ and $t_i<p$. For $t_i<s_h$ use $b_h\ge\rho(2+p')$ when $s_h>1$. At most one index has $t_i=s_h<p$, covered by \eqref{forms:critical} or the logarithmic bound. For $p=1$ every pole lies outside $D_h$. This proves \eqref{forms:away}. Also $A_S\in L^s(\sigma)$ for $1\le s<3$ by the uniform estimates on $V_i^S$.

\section{Collapse with a uniform positive lower Ricci bound}

\notationanchor{formgreen}Use $\Delta_0=\Div_{g_0}\nabla$ and $L_S=-\Delta_0+3/4$. In $V_i^S$ truncate to $n\le j$ and replace $r^{-1}$ by $(r^2+j^{-2})^{-1/2}$ to obtain $V_{i,j}^S$. Set
$$
 A_{S,j}=1+\sum_{i\le j}\lambda_i H_{t_i}(V_{i,j}^S).
$$
These smooth functions increase to $A_S$ and $L_S A_{S,j}\ge0$. Indeed $v=r(\cdot,z)^2$ satisfies $|\nabla v|^2=4v-v^2$ and $\Delta_0v=6-3v$. For $\zeta>0$ this gives
$$
 L_S(v+\zeta)^{-1/2}=(3\zeta+3\zeta^2/4)(v+\zeta)^{-5/2}.
$$
Consequently $\Delta_0 V_{i,j}^S\le3V_{i,j}^S/4$. Concavity and $vH'_t(v)\le H_t(v)$ give the same inequality after composition with $H_t$.

The Green kernel of $L_S$ with respect to $\sigma$ is $G_S(x,y)=1/(4\pi r(x,y))$. The preceding identity gives the equation off the pole, and the flux into a deleted ball tends to one since chordal distance is asymptotic to round distance. Integration by parts gives the unit point mass. Strict positivity of $L_S$ gives uniqueness. Define
$$
 B_{S,j}=A_{S,j}+L_S^{-1}(A_{S,j}^{1+2\rho}).
$$
These functions are smooth and increasing. We claim that for a constant $C$ independent of $j$,
\begin{equation}\label{forms:green}
 A_{S,j}\le B_{S,j}\le C A_{S,j},\qquad
 L_S B_{S,j}\ge C^{-1-2\rho}B_{S,j}^{1+2\rho}.
\end{equation}
Choose $3/2<s<3/(2\rho)$. Since $s'<3$, H\"older's inequality gives
$$
 H_*=\sup_{x,j}\int G_S(x,y)A_{S,j}(y)^{2\rho}\,\myd\sigma(y)<\infty.
$$
The chordal triangle inequality implies
$$
 G_S(x,y)G_S(y,z)\le G_S(x,z)\big(G_S(x,y)+G_S(y,z)\big).
$$
In the Green integral for $B_{S,j}-A_{S,j}$ write one factor $A_{S,j}(y)$ as the Green integral of $L_S A_{S,j}\ge0$. Integrating first in $y$ bounds the difference by $2H_* A_{S,j}(x)$. The second assertion now follows from $L_S B_{S,j}\ge A_{S,j}^{1+2\rho}$.

\notationanchor{formsphere}On $S^3\times S^m$ take
$$
 \begin{aligned}
 w_{S,j}&=B_{S,j}^{\rho}=e^{u_{S,j}},&
 \eps_{S,j}&=(j+1+\|\Delta_0u_{S,j}\|_\infty)^{-1},\\
 g_{S,j}&=w_{S,j}^2g_0+f_{S,j}^2g_{S^m},&
 f_{S,j}&=\eps_{S,j} e^{-u_{S,j}/m}.
 \end{aligned}
$$
For the calculation write $u=u_{S,j}$, $f=f_{S,j}$, $B=B_{S,j}$, $g_B=e^{2u}g_0$. The horizontal tensor is
$$
 \begin{aligned}
 \Ric_B-m f^{-1}\hess_B f
 &=(2-\Delta_0u)g_0-\rho^{-1}\myd u\otimes\myd u\\
 &\ge (2-\rho\Delta_0 B/B)g_0\ge \rho C^{-1-2\rho}g_B .
 \end{aligned}
$$
Indeed the second derivatives cancel as in the Euclidean construction, and $\rho^{-1}|\nabla u|^2+\Delta_0u=\rho\Delta_0 B/B$. The last inequality uses \eqref{forms:green} and $2-3\rho/4>0$. On a vertical unit vector $e$ we have
$$
 \Ric_{g_{S,j}}(e,e)
 =(m-1)f^{-2}-f^{-1}\Delta_B f-(m-1)f^{-2}|\nabla_B f|^2
 =(m-1)f^{-2}+e^{-2u}\Delta_0u/m\ge1.
$$
The mixed tensor vanishes. Thus $\Ric_{g_{S,j}}\ge\min\{1,\rho C^{-1-2\rho}\}g_{S,j}$.

\subsection*{The limiting distance and measure}

\notationanchor{formround}Let $d_{S,j}$ be the distance of $w_{S,j}^2g_0$. Projection to the base has distortion at most $\pi\eps_{S,j}$ by lifting paths with fixed fiber coordinate. By \eqref{forms:green},
$$
 A_S^\rho\le w_S=\lim_j w_{S,j}\le C^\rho A_S^\rho,\qquad
 w_S\in L^b(\sigma)\quad(3<b<3/\rho).
$$
Fix such a $b$. In each of finitely many relatively compact coordinate charts apply the two-segment estimate \eqref{forms:segments} with exponent $b$ and integrand $w_S$. Round and Euclidean lengths are uniformly comparable there. For sufficiently close points the two segments stay in a single chart, so
$$
 d_0(x,y)\le d_{S,j}(x,y)\le C_b d_0(x,y)^{1-3/b}.
$$
Subdividing a round minimizing arc into a uniformly bounded number of short arcs gives a common diameter bound. Equicontinuity and monotonicity now give uniform convergence to a distance $d$ inducing the usual topology. The projected volumes are $\vol(S^m)\eps_{S,j}^m w_{S,j}^2\,\myd\sigma$, hence a renormalized limit measure is proportional to $w_S^2\,\myd\sigma$ by dominated convergence. For normalization on a unit ball one can pass to a subsequence since a fixed small round ball lifts inside it for all large $j$. We suppress this constant in norm computations.

At an $L^b$ Lebesgue point $x$ of $w_S$ take round normal coordinates. The estimate $d\ge d_{S,j}$ for each fixed $j$ gives the lower bound in \eqref{forms:infinitesimal} with $w_S(x)$ in place of $w(x)$. For points within coordinate radius $R$ of $x$, the upper error from the two segments is at most
$$
 C_{\tau}R^{1-3/b}\|w_S-w_S(x)\|_{L^b(B_{5R}^{0}(x),\sigma)}=o_\tau(R)
$$
where $B_{5R}^{0}(x)$ is round. The round metric differs from its value at $x$ by $o(1)$ there. Letting $R\downarrow0$ and then $\tau\downarrow0$ gives the same uniform expansion as in \eqref{forms:infinitesimal}. In particular the essential dimension is three. The bi-Lipschitz decomposition and polarization used in \eqref{forms:weights} give, for a $j$-form $\beta$,
\begin{equation}\label{forms:roundweight}
 \|\beta\|_p^p=\int_{S^3}|\beta|_0^p w_S^{2-jp}\,\myd\sigma .
\end{equation}
Every smooth form and its usual derivative give a test pair by coordinate cutoffs and $d\ge d_0$.

\section{Distributional differentiation in the round coordinates}

We prove that every test pair $(\omega,\theta)$ satisfies
\begin{equation}\label{forms:dist}
 \myd_{\rm dist}\omega=\theta
\end{equation}
in ordinary coordinates, also across the poles. For a $d$-Lipschitz function $f$ and any coordinate segment $I=[x,y]$ the estimate at finite $j$ gives
$$
 |f(x)-f(y)|\le\operatorname{Lip}_d(f)\,d(x,y)
 \le\operatorname{Lip}_d(f)\int_I w_S\,\myd s_0 .
$$
By Fubini, $f$ is absolutely continuous along almost every coordinate line, with weak derivatives bounded locally by $C\operatorname{Lip}_d(f)w_S$. Thus $f\in W^{1,b}_{\rm loc}$. On each bi-Lipschitz piece extend the restriction as a Euclidean Lipschitz function. Locality of weak derivatives and of the chart differential identifies the two differentials almost everywhere on the piece. Local mollification of each factor gives locally uniform convergence and strong $L^b_{\rm loc}$ convergence of its derivatives. Since $b>3$, products of at most three derivatives converge in $L^1_{\rm loc}$. Passing to distributions proves \eqref{forms:dist}.

The same proof applies to products with a flat torus. Derivatives in torus directions are bounded, and each nonzero coordinate term has at most three sphere derivatives. For the latter use H\"older's inequality on their differences. For the torus factors use almost everywhere convergence of the mollified derivatives and dominated convergence. Formula \eqref{forms:roundweight} applies separately to each component with $j$ sphere differentials, with round volume replaced by the product with flat volume. Orthogonal projection decreases the pointwise norm, so convergence in $L^p$ is equivalent to convergence of all finitely many components by the triangle inequality.

For a coefficient $a$ of such a component on a compact coordinate region $D$, write $\lambda$ for ordinary volume there. For $p>1$,
\begin{equation}\label{forms:dualweight}
 \int_D |a|\,\myd\lambda\le
 \left(\int_D |a|^p w_S^{2-jp}\,\myd\lambda\right)^{1/p}
 \left(\int_D w_S^{2+(j-2)p'}\,\myd\lambda\right)^{1/p'}.
\end{equation}
For $j\le2$ the last integral is finite since $w_S\ge1$ and $w_S^2$ is integrable. At $p=1$ use $w_S^{2-j}\ge1$. Thus for one-forms both components pass to ordinary local $L^1$ limits, even for distinct finite input and output exponents. By \eqref{forms:dist} the zero one-form has only the zero derivative. This also holds for the earlier noncompact example and its torus products, since $w\in L^{7/2}_{\rm loc}$ and the same segment bound holds there.

For two-forms and $1\le p<2$, apply \eqref{forms:dualweight} with $j=3$ to the output away from $K_p$. The required local integrability of $w_S^{2+p'}$, or local boundedness of $w_S$ for $p=1$, follows from \eqref{forms:away} and \eqref{forms:green}. Thus \eqref{forms:dist} gives the inclusion from left to right in \eqref{forms:closedsets}.

\section{Approximating three-forms at the critical exponent}\label{forms:criticalproof}

Fix $t=t_i$ and one of the coordinate cubes. Let $F$ be bounded and measurable with compact support in its interior and zero almost everywhere off $K_t$. Extend it by zero. Identify each pole with its chart coordinates and use $\Xi=\myd x^1\wedge\myd x^2\wedge\myd x^3$. Divergence and convolution below use Lebesgue measure in the chart. Comparison with the round metric and volume affects only constants in the norm estimates. We shall approximate $(0,F\Xi)$ by smooth test pairs. The construction works without any interior assumption on $K_t$.

At level $n$ write $\ell=\ell_n$ and $c=c_n$. In each cube meeting $K_t$ use the vector measure $T_Q$ of the proof of \eqref{forms:fluxlimit}, now with endpoint $z=z_{i,n,Q}$ in place of the center. If $m_Q=\int_Q F\,\myd x$, then
$$
 \Div T_Q=F\mathbf 1_Q\,\myd x-m_Q\delta_z,\qquad
 |T_Q(y)|\le C_F\ell^3 |y-z|^{-2},\qquad |m_Q|\le C_F\ell^3 .
$$
Indeed the substitution $y=z+u(x-z)$ only uses $|x-z|\le\sqrt3\ell$, so the same calculation applies to a pole on the boundary. Write $a=|y-z|$. By the contribution of this pole to $V_i^S$, throughout the cube and its $\ell$-neighborhood we have for large $n$
\begin{equation}\label{forms:polebound}
 w_S(y)\ge C_i^{-1}
 \begin{cases}
 \max\{1,(c/a)^{\alpha(t)}\}&t>1,\\
 (1+\log(1+c/(C_i a)))^\rho&t=1 .
 \end{cases}
\end{equation}
Here and below constants may depend on the chart, the chosen index and the fixed exponents. They are independent of $n,Q$.

\notationanchor{formrings}Take $\varphi\ge0$ smooth of integral one supported in $1/2<|x|<1$, and write $\varphi_\delta=\delta^{-3}\varphi(\cdot/\delta)$. Set
$$
 N_n=
 \begin{cases}
 \lceil\ell^{-10}\rceil & t>1,\\
 1 & t=1,
 \end{cases}
 \qquad \delta_{n,h}=\ell^{10}4^{-h},\qquad
 P_n=\frac1{N_n}\sum_{h=1}^{N_n}\varphi_{\delta_{n,h}} .
$$
The annuli about each pole are disjoint. Define $W_n=\sum_Q T_Q*P_n$ and $\omega_n=\iota_{W_n}\Xi$. For large $n$ these extend smoothly by zero outside the chart. We obtain
\begin{equation}\label{forms:ringdiff}
 \myd\omega_n=\left(F*P_n-\sum_Q m_Q P_n(\cdot-z_{i,n,Q})\right)\Xi .
\end{equation}
For $a=|y-z|>0$ we have $|(T_Q*\varphi_{\delta_{n,h}})(y)|\le C_F\ell^3a^{-2}$ uniformly in $h$ by splitting into $a\ge2\delta_{n,h}$ and $a<2\delta_{n,h}$ as in the proof of \eqref{forms:fluxlimit}. Averaging gives the same bound for $T_Q*P_n$. The $\ell$-neighborhoods of the cubes have bounded overlap, including when several cubes choose the same pole.

For the input take $p=t<2$. We also give the estimate for $1\le p<2\le t$ under \eqref{forms:polebound}, for use in Theorem~\ref{forms:mixed}. From \eqref{forms:roundweight} and the bound on the number of cubes,
$$
 \|\omega_n\|_p^p
 \le C\ell^{3p-3}\int_0^{3\ell}
 a^{2-2p}\min\{1,(a/c)^{2\alpha(t)(p-1)}\}\,\myd a .
$$
Below $c$ the power of $a$ is $-2(p-1)(1-\alpha(t))$. For $p=t<2$ it equals $-2(t-1)/(3t-2)>-1$, and for $p<2\le t$ use $\alpha(t)\ge3/4$. Hence this part of the integral is at most $C c^{3-2p}$. Integrating directly above $c$ gives
$$
 \|\omega_n\|_p^p\le C
 \begin{cases}
 \ell^p & 1\le p<3/2,\\
 \ell^{3/2}(1+\log(3\ell/c)) & p=3/2,\\
 \ell^{6-3p} n^{4p-6} & 3/2<p<2 .
 \end{cases}
$$
Each bound tends to zero.

For the output, $(F*P_n)\Xi\to F\Xi$ in $L^t$ since $P_n$ is an approximate identity and $w_S^{2-3t}\le1$. If $t>1$, the identity $\alpha(t)(3t-2)=3(t-1)$ gives at each radius $\delta=\delta_{n,h}$
$$
 \int|\varphi_\delta(y-z)|^t w_S^{2-3t}\,\myd y
 \le C\delta^{3-3t}(\delta/c)^{3(t-1)}=C c^{-3(t-1)} .
$$
This bound is independent of the radius. Averaging over disjoint annuli at one pole gains the factor $N_n^{1-t}$ in the $t$th power. Using bounded overlap between cubes, we obtain
$$
 \left\|\sum_Qm_QP_n(\cdot-z_{i,n,Q})\Xi\right\|_t^t
 \le C\ell^{3t-3}c^{-3(t-1)}N_n^{1-t}
 \le C(\ell^4 n^6)^{t-1}\longrightarrow0 .
$$
If $t=1$, the supremum of $w_S^{-1}$ on these annuli is at most
$C_i(1+\log(1+c/(C_i\ell^{10})))^{-\rho}\to0$. Now use $\sum_Q|m_Q|\le\|F\|_1$ in \eqref{forms:ringdiff}.

		\begin{proof}[Completion of the proof of Theorem~\ref{forms:regions}]
For $p=t_i$, a partition of unity and truncation of the coordinate coefficients give every $L^p$ three-form supported on $K_p$ by closedness of $\mathcal N_{p,2}$. For $p\notin\mathcal P$, $p<2$, use the numbers $r_j$ in \eqref{forms:continuity}. Given such a three-form $\theta$, the truncations
$$
 \theta\mathbf 1_{K_{r_j}}\mathbf 1_{\{|\theta|\le j\}}
 \in\mathcal N_{r_j,2}\subset\mathcal N_{p,2}
$$
converge to $\theta$ in $L^p$ by dominated convergence. Here $|\theta|$ is the pointwise norm for the limit metric. Finiteness of the measure gives $L^{r_j}$ integrability of each truncation and the indicated inclusion. This proves the reverse inclusion in \eqref{forms:closedsets}, and Lemma~\ref{forms:positive} treats $p\ge2$.
		\end{proof}

\section{Products and the realization of all intervals}

\notationanchor{formproduct}For $k\ge2$ take the product $Y$ of the space in Theorem~\ref{forms:regions} with a fixed flat torus $\mathbb T^{k-2}$, a point when $k=2$. The approximating products have dimension $k+4$ and nonnegative Ricci curvature. Projection times the identity on the torus has distortion at most $\pi\eps_{S,j}$ and gives the product limit measure up to normalization. The essential dimension is $k+1$ by the local metric expansion. Decompose each output $\theta$ orthogonally by the number of sphere differentials, writing $\theta^{(j)}$ for the component with $j$ such factors.

		\begin{proof}[Proof of the realization assertion in Theorem~\ref{forms:spectrum}]
We claim that for $1\le l\le k$,
\begin{equation}\label{forms:product}
 \mathcal N_{p,l}(Y)=
 \{\theta\in\mathcal E_p^{l+1}(Y)\mid \theta=\theta^{(3)},\
 \theta=0\ \text{a.e. off }K_p\times\mathbb T^{k-2}\}.
\end{equation}
Absent components count as zero. For $p<2$ the component with $j$ sphere differentials in \eqref{forms:dist} only uses input components with $j$ or $j-1$ such factors. For $j\le2$, all these coefficients converge in ordinary local $L^1$ by \eqref{forms:dualweight}. For $j=3$ this holds off $K_p\times\mathbb T^{k-2}$. This proves necessity, and $p\ge2$ follows from Lemma~\ref{forms:positive}.

Conversely let $2\le l\le k$ and take a three-form $\beta$ supported on $K_p$ as in \eqref{forms:closedsets}. For approximating pairs $(\omega_n,\theta_n)\to(0,\beta)$ and a smooth torus $(l-2)$-form $\eta$, the pulled back pairs satisfy
$$
 (\omega_n\wedge\eta,\theta_n\wedge\eta+\omega_n\wedge\myd\eta)
 \longrightarrow(0,\beta\wedge\eta).
$$
Both torus factors are bounded. These are test pairs by the product rule. In the parallel torus frame, finite sums of such outputs are dense in the right hand side of \eqref{forms:product} by approximation by simple functions on measurable rectangles and smooth approximation on the torus. This proves the claim.

Hence $\mathcal U_1(Y)=[1,\infty)$ and for $2\le l\le k$,
$$
 \mathcal U_l(Y)=\mathcal U(Y)=\{1\le p<\infty\mid \sigma(K_p)=0\}.
$$
There are no higher outputs. To obtain $[a,\infty)$ take $K_p=S^3$ for $p<a$ and $K_p=\varnothing$ for $p\ge a$. To obtain $(a,\infty)$ with $a<2$ take $K_a=S^3$ as well. For simultaneous uniqueness take $k=2$. For these choices $K_p\in\{\varnothing,S^3\}$, failure of uniqueness in degree $k$ implies that every top form belongs to $\mathcal N_{p,k}$. Given a smooth input, we can add to its test pair any pair with zero input and arbitrary output in the closed relation. Smooth inputs are dense by \eqref{forms:roundweight} on each component, since $w_S^{2-jp}\le w_S^2$ is integrable. This gives the whole product relation.
		\end{proof}

\section{Different exponents for forms and their derivatives}

		\begin{proof}[Proof of Theorem~\ref{forms:mixed}]
Lemma~\ref{forms:positive} proves sufficiency. Fix $Q_*\ge2$ finite. Choose an integer $m\ge3(Q_*-1)$, so $\rho\ge\alpha(Q_*)$. \notationanchor{formstar}Use a single potential $V_*^S$ with one pole in every cube at each level on the whole sphere. Set
$$
 A_S=H_{Q_*}(V_*^S)=(V_*^S)^{\alpha(Q_*)/\rho},\qquad
 A_{S,j}=H_{Q_*}(V_{*,j}^S)
$$
using the smooth truncations of this potential. Concavity gives $L_S A_{S,j}\ge0$ as before. The construction from \eqref{forms:green} through \eqref{forms:dist} applies, now with $w_S$ comparable to $(V_*^S)^{\alpha(Q_*)}$.

Here every cube has a pole. Thus the estimates in Section~\ref{forms:criticalproof} with $t=Q_*$ apply to any bounded $F$ compactly supported in a chart cube. The restriction to $K_t$ in the previous construction is unnecessary. By a partition of unity every smooth three-form is an $L^{Q_*}$ limit of derivatives of two-forms tending to zero in every $L^p$ for $p<2$. By finite measure and density this gives all of $\mathcal E_q^3$ as outputs at zero for $1\le q\le Q_*$. Subtract the ordinary derivative of a smooth input and then use density of smooth inputs as above to get the full relation. For $q>Q_*$, \eqref{forms:critical} gives $\alpha(Q_*)(2+q')<3$, so $w_S^{2+q'}$ is integrable. Now \eqref{forms:dualweight} gives ordinary $L^1$ convergence for the three-form output and for a two-form input at any finite $p\ge1$. Equation~\eqref{forms:dist} gives uniqueness.

For a fixed $k>2$ take the product with $\mathbb T^{k-2}$ and wedge with arbitrary smooth multiples of its volume form. These forms are closed. The same convergence holds, and finite sums of these products are dense among top forms. This gives the full relation when $p<2$ and $q\le Q_*$. Taking $Q_*=\max\{2,q\}$ proves necessity for each prescribed finite output exponent.
		\end{proof}

\clearpage
\section{Uniqueness in different degrees on the same space}\label{forms:jointsection}

The products in \eqref{forms:product} give the same uniqueness interval in degrees two through one less than the essential dimension. We now determine how these sets can differ on one space. Throughout, the two exponents are equal and finite. Write $N=\dimess X$, so the cotangent spaces have dimension $N$ almost everywhere by rectifiability \cite{CheegerColdingIII} and constancy of dimension \cite[Theorem~1.18]{ColdingNaberHolder}. For $k\ge N$ the output space vanishes.

		\begin{maintheorem}\label{forms:joint}
\notationanchor{jointchain}Let $N\ge3$. As $X$ ranges over Ricci limits of essential dimension $N$, the possible tuples $(\mathcal U_k(X))_{k=2}^{N-1}$ are precisely the chains
\begin{equation}\label{forms:chains}
 I_2\supseteq I_3\supseteq\cdots\supseteq I_{N-1}\supseteq[2,\infty).
\end{equation}
Here $I_k=[a_k,\infty)$ with $1\le a_k\le2$ or $I_k=(a_k,\infty)$ with $1\le a_k<2$. In dimension three the chain consists of $I_2$ alone. Endpoint inclusion is subject only to these conditions.

For every $\eps>0$ each chain occurs on a compact limit $X=(\mathbb T^N,D,\nu)$ with the usual torus topology and $\mathcal U_1(X)=[1,\infty)$. There are smooth approximating metrics $g_j$ on $\mathbb T^N\times S^N$ such that
$$
 \Ric_{g_j}\ge-\eps g_j,\qquad
 D\ge D_{\rm fl},\qquad \|D-D_{\rm fl}\|_\infty<\eps ,
$$
where $D_{\rm fl}$ is the standard distance on $\mathbb T^N=(\R/\Z)^N$.
		\end{maintheorem}

\subsection*{Why the intervals are nested}

The argument following Theorem~\ref{forms:spectrum} proves the interval restriction. For $1\le k<N-1$ and a Lipschitz function $h$ of bounded support, wedging both entries of a test pair on the right with $\myd h$ again gives a test pair. Since $|\myd h|$ is bounded, passage to the closure gives
$$
 \theta\in\mathcal N_{p,k}\quad\Longrightarrow\quad
 \theta\wedge\myd h\in\mathcal N_{p,k+1}.
$$
There is a countable family of such $h$ whose differentials span the cotangent spaces almost everywhere. Take Lipschitz extensions of the coordinates of countably many rectifiable charts and multiply by cutoffs equal to one on increasing balls. In dimension $N$, a nonzero $(k+1)$-form with $k+1<N$ has nonzero wedge product with some member of any spanning set of covectors. Indeed, in a basis take a nonzero coefficient and wedge with a basis covector omitted from its index set. Countability therefore gives a single $h$ with $\theta\wedge\myd h$ nonzero on a set of positive measure whenever $\theta\ne0$.

Consequently $\mathcal U_1(X)\supseteq\cdots\supseteq\mathcal U_{N-1}(X)$ on every such space. For every nonempty $J\subseteq\{1,\ldots,N-1\}$,
\begin{equation}\label{forms:maxdegree}
 \bigcap_{k\in J}\mathcal U_k(X)=\mathcal U_{\max J}(X),
 \qquad \mathcal U(X)=\mathcal U_{N-1}(X).
\end{equation}
This proves necessity. The classification of $\mathcal U_1(X)$ alone on arbitrary Ricci limits remains undetermined by this argument.

For example, the following sets occur together in essential dimension six.
$$
 \begin{array}{c|ccccc}
 k&1&2&3&4&5\\ \hline
 \mathcal U_k(X)&[1,\infty)&[1,\infty)&[3/2,\infty)&(3/2,\infty)&[2,\infty)
 \end{array}
$$
Thus at $p=3/2$ uniqueness can hold in degree three and fail in degree four even when the two intervals have the same infimum. In every dimension $N\ge3$ one can also take all intervals through degree $N-2$ to be $[1,\infty)$ and the last to be $[2,\infty)$.

\subsection*{Prescribing the coefficients of derivatives of zero}

\notationanchor{jointblocks}Write $g_{\rm fl}$ for the flat metric and $\sigma_d$ for the corresponding volume on $\mathbb T^d$. For $3\le d\le N$ choose open arcs $J_d\subset\mathbb T^1$ with pairwise disjoint closures. Put
$$
 W_d=J_d\times\mathbb T^{N-1},\qquad
 x=(x_1,\ldots,x_d),\quad y=(x_{d+1},\ldots,x_N).
$$
Here $d$ counts the directions in which we change the metric. The splitting $(x,y)$ and the poles below depend on the strip $W_d$. Fix a closed cube $Q_d$ of positive volume in a single flat chart compactly contained in $J_d\times\mathbb T^{d-1}$. Independently for each $d$, prescribe closed sets
$$
 K_{d,t}\subseteq K_{d,s}\subseteq Q_d\quad(1\le s<t<2),
 \qquad K_{d,p}=\varnothing\quad(p\ge2).
$$
Empty sets are allowed. No continuity in $p$ is assumed.

\notationanchor{jointsupport}For an increasing multi-index $L$ write $\theta_L$ for the coefficient of $\theta$ in the flat coordinate coframe. We regard $L$ also as a set and put
$$
 S_{L,p}=\bigcup_{\substack{3\le d\le N\\ \{1,\ldots,d\}\subseteq L}}
       K_{d,p}\times\mathbb T^{N-d}.
$$
An empty union is empty and $\mathbb T^0$ is a point.

		\begin{maintheorem}\label{forms:components}
Given these closed sets and $\eps>0$, there is a compact Ricci limit on $\mathbb T^N$ with the metric and curvature bounds of Theorem~\ref{forms:joint} and with $\nu$ equivalent to $\sigma_N$, such that simultaneously for all $1\le k<N$ and $1\le p<\infty$,
\begin{equation}\label{forms:componentformula}
 \mathcal N_{p,k}
 =\{\theta\in\mathcal E_p^{k+1}\mid
   \theta_L=0\ \text{a.e. off }S_{L,p}\text{ for every } |L|=k+1\}.
\end{equation}
		\end{maintheorem}

For instance, when $N=5$ the coefficient with indices $(1,2,3,5)$ can be nonzero only on $K_{3,p}\times\mathbb T^2$ up to a null set. The coefficient with indices $(1,2,3,4)$ can also be nonzero on $K_{4,p}\times\mathbb T^1$.

		\begin{proof}[Realization in Theorem~\ref{forms:joint} assuming Theorem~\ref{forms:components}]
Given a chain \eqref{forms:chains}, take $K_{d,p}=Q_d$ if $p\notin I_{d-1}$ and $K_{d,p}=\varnothing$ otherwise. The sets decrease with $p$. In degree $k$ the indices can contain all of $\{1,\ldots,d\}$ precisely when $d\le k+1$. Each nonempty prescribed cube admits a nonzero bounded coefficient, since the coordinate covectors have bounded norm by $D\ge D_{\rm fl}$ in the construction below. Thus
$$
 \mathcal U_k(X)=\bigcap_{d=3}^{k+1} I_{d-1}=I_k\quad(2\le k<N).
$$
For $k=1$ every union in \eqref{forms:componentformula} is empty.
		\end{proof}

We prove Theorem~\ref{forms:components} in the remaining sections. In $W_d$ we enlarge lengths in the $x$ directions. An output involving all $d$ of these directions can then be approximated by concentrating an error near poles of a weight. To rule out the other components, we test against closed forms that vanish near the poles. Closedness will let us do this even at $p=1$.

\section{Weights on the coordinate tori}\label{forms:torusweights}

\notationanchor{jointpowers}Fix $d$, set $a=d-2$ and take $m=N$ for the dimension of the collapsing sphere. Put
$$
 \rho_d=(a+a^2/m)^{-1},\qquad
 \alpha_d(t)=\frac{d(t-1)}{dt-2},\qquad
 q_d(p)=2+ap',\quad p'=\frac p{p-1}
$$
\notationanchor{jointpowerrange}for $1\le t\le2$ and $1<p\le2$. The function $\alpha_d$ is increasing and
$$
 \alpha_d(2)=\frac{d}{2d-2}\le a\rho_d=\frac{m}{m+a}<1,
 \qquad \alpha_d(p)q_d(p)=d.
$$
The first inequality uses $m\ge d$. \notationanchor{jointconcave}The functions
$$
 H_{d,t}(v)=
 \begin{cases}
  1+\log v & t=1,\\
  v^{\alpha_d(t)/(a\rho_d)} & 1<t<2
 \end{cases}
 \qquad(v\ge1)
$$
are increasing and concave, with $H_{d,t}(1)=1$ and $0<H_{d,t}'\le1$.

\subsection*{Exponents and poles}

\notationanchor{jointlevels}Enumerate without repetition the rationals in $[1,2)$ and the right discontinuities of $p\mapsto\sigma_d(K_{d,p})$ for all $3\le d\le N$ as $\{\vartheta_i\}_{i\ge1}$. As in \eqref{forms:continuity}, if $p\in[1,2)$ is absent from the list and rationals $q_j>p$ decrease to $p$, then
\begin{equation}\label{forms:torusjump}
 \sigma_d\left(K_{d,p}\setminus\bigcup_jK_{d,q_j}\right)=0
 \quad\text{for every }d .
\end{equation}
Partition the positive integers into the infinite sets $\Lambda_i=\{2^{i-1}(2l-1)\mid l\ge1\}$. At level $n\in\Lambda_i$ let
$$
 s_n=4^{-n},\qquad \kappa_n=s_n^d/n^2,
$$
and take a maximal $s_n$-separated subset $\mathcal Z_n$ of $K_{d,\vartheta_i}$. It has at most $Cs_n^{-d}$ points. Assign each point of $K_{d,\vartheta_i}$ to a nearest $z\in\mathcal Z_n$, breaking ties by a fixed order. The resulting Borel cells $A_z$ lie in the closed balls of radius $s_n$ about their respective poles. If the prescribed set is empty we take no poles. The cells $A_z$ and the associated masses $m_z$ and fields $T_z$ below refer to the current level $n$.

\notationanchor{jointpot}Choose $0<2R<1/4$ so that the closed $2R$-neighborhood of $Q_d$ lies in the chosen chart. Take a smooth cutoff $0\le\zeta\le1$ equal to one on $[0,R]$ and zero on $[2R,\infty)$. With $r_z$ denoting flat distance to $z$ on $\mathbb T^d$, put
\begin{equation}\label{forms:toruspot}
 \begin{aligned}
 V_{d,i}&=1+\sum_{n\in\Lambda_i}\kappa_n
       \sum_{z\in\mathcal Z_n}\zeta(r_z)r_z^{-a},\\
 \mathcal B_d&=1+\sum_i b_{d,i}\big(H_{d,\vartheta_i}(V_{d,i})-1\big),
 &w_d&=\mathcal B_d^{\rho_d}.
 \end{aligned}
\end{equation}
We will choose $0<b_{d,i}\le\eta 2^{-i}$ with $0<\eta\le1$. The kernels have uniformly bounded $L^s(\sigma_d)$ norms for $1\le s<d/a$. Since $\sum_n\kappa_n\#\mathcal Z_n<\infty$ and $H_{d,t}(v)\le v$, we obtain
$$
 \sup_i\|V_{d,i}\|_s\le C_s,\qquad
 \|\mathcal B_d-1\|_s\le C_s\eta .
$$
\notationanchor{jointintegral}For each $d$ choose $\max\{d,1/\rho_d\}<b_d<d/(a\rho_d)$. Such a choice exists since $a<d$ and $a\rho_d<1$. The inequality $(1+v)^{\rho_d}-1\le v^{\rho_d}$ for $v\ge0$ gives
\begin{equation}\label{forms:torusLp}
 \|w_d-1\|_{L^{b_d}(\sigma_d)}\le C\eta^{\rho_d}.
\end{equation}

\subsection*{Integrability away from each prescribed set}

We choose the coefficients once so that
\begin{equation}\label{forms:torusaway}
 \begin{aligned}
  w_d&\in L^{q_d(p)}_{\rm loc}(\mathbb T^d\setminus K_{d,p})
                                    &&(1<p<2),\\
  w_d&\in L^\infty_{\rm loc}(\mathbb T^d\setminus K_{d,1}).
 \end{aligned}
\end{equation}
For $\vartheta_i<p\le2$ we have $H_{d,\vartheta_i}(V_{d,i})\in L^{\rho_d q_d(p)}$. Indeed the required power of $V_{d,i}$ for $\vartheta_i>1$ is $\alpha_d(\vartheta_i)q_d(p)/a<d/a$ by strict monotonicity, and every positive power below one is integrable as well. For $\vartheta_i=1$ use $(1+\log v)^s\le C_s v$ for $v\ge1$ and each finite $s>0$.

\notationanchor{jointbasis}For a countable basis of open balls $O_h$ in $\mathbb T^d$ put
$$
 \tau_h=\sup\big(\{1\}\cup\{p\in[1,2)\mid O_h\cap K_{d,p}\ne\varnothing\}\big),
 \qquad
 b_{d,i}=\frac{\eta 2^{-i}}{1+
 \displaystyle\sum_{\substack{h\le i\\ \vartheta_i<\tau_h}}
       \|H_{d,\vartheta_i}(V_{d,i})\|_{\rho_d q_d(\tau_h)}} .
$$
The denominator is finite. For each fixed $\tau_h>1$ the sum over $\vartheta_i<\tau_h$ of $b_{d,i}H_{d,\vartheta_i}(V_{d,i})$ converges in $L^{\rho_d q_d(\tau_h)}$, since $\rho_d q_d(\tau_h)\ge\rho_d q_d(2)\ge d/a>1$ and the tail norms are summable.

Given $x\notin K_{d,p}$ choose $x\in O'\Subset O_h\subseteq\mathbb T^d\setminus K_{d,p}$. Then $\tau_h\le p$. Terms with $O_h\cap K_{d,\vartheta_i}=\varnothing$ have all poles a fixed positive distance from $O'$ and contribute a bounded sum there. All other indices satisfy $\vartheta_i\le\tau_h$ and $\vartheta_i<p$. For $\vartheta_i<\tau_h$ use the preceding convergence and $q_d(\tau_h)\ge q_d(p)$. At most one index has $\vartheta_i=\tau_h<p$, and its integrability was proved separately. This also treats $\tau_h=1<p$, when only the logarithmic term can remain. For $p=1$ all poles lie outside $O_h$. This proves \eqref{forms:torusaway}.

\subsection*{Smooth increasing approximations}

\notationanchor{jointtrunc}Restrict \eqref{forms:toruspot} to $i,n\le j$ and replace $r^{-a}$ by $(r^2+j^{-2})^{-a/2}$. Denote the resulting functions by $V_{d,i,j},\mathcal B_{d,j},w_{d,j}$. They increase to the respective limits. For $h=1/j$ and $r<R$ the flat Laplacian satisfies
$$
 \Delta(r^2+h^2)^{-a/2}
       =-adh^2(r^2+h^2)^{-(a+4)/2}\le0.
$$
On the cutoff annulus the first two derivatives are uniformly bounded. The summability of the pole coefficients gives $\Delta V_{d,i,j}\le C$, so concavity and the derivative bound for $H_{d,\vartheta_i}$ give
\begin{equation}\label{forms:toruslap}
 \Delta\mathcal B_{d,j}\le C\eta .
\end{equation}

\section{Collapse to a torus of prescribed dimension}

\notationanchor{jointmetric}Extend $u_{d,j}=\log w_{d,j}$ independently of $y$ to $\mathbb T^N$. It vanishes off $W_d$ and in a fixed neighborhood of its boundary. Define $h_j$ to be $e^{2u_{d,j}}|\myd x|^2+|\myd y|^2$ on $W_d$ and $g_{\rm fl}$ elsewhere. The disjoint closures of the arcs and the support condition give a smooth metric. On $\mathbb T^N\times S^m$ put
$$
 g_j=h_j+f_{{\rm tor},j}^2g_{S^m},\qquad
 f_{{\rm tor},j}=\delta_j\exp\left(-\sum_{d=3}^N\frac{d-2}{m}u_{d,j}\right),
$$
where $g_{S^m}$ is unit round.

\subsection*{A common Ricci lower bound}

On $W_d$ write $u=u_{d,j}$, $f=f_{{\rm tor},j}$, $h_x=e^{2u}|\myd x|^2$ and $a=d-2$. The $y$ directions split off locally. The conformal and warped product formulas, with flat derivatives on the right, give
$$
 \begin{aligned}
 \Ric_{h_x}&=-a\nabla^2u+a\,\myd u\otimes\myd u
              -(\Delta u+a|\nabla u|^2)|\myd x|^2,\\
 -mf^{-1}\hess_{h_x}f
       &=a\nabla^2u-(2a+a^2/m)\myd u\otimes\myd u
                                      +a|\nabla u|^2|\myd x|^2 .
 \end{aligned}
$$
Thus the Hessians cancel. Since $u=\rho_d\log\mathcal B_{d,j}$ and $a+a^2/m=\rho_d^{-1}$, the horizontal tensor on the $x$ directions is
$$
 \begin{aligned}
 \Ric_{g_j}|_x
   &=-(\Delta u)|\myd x|^2-\rho_d^{-1}\myd u\otimes\myd u\\
   &\ge-\rho_d\frac{\Delta\mathcal B_{d,j}}{\mathcal B_{d,j}}|\myd x|^2
    \ge-C\eta h_x .
 \end{aligned}
$$
The first inequality uses $\myd u\otimes\myd u\le|\nabla u|^2|\myd x|^2$ and the second uses \eqref{forms:toruslap}. For a vertical unit vector $e$,
$$
 \begin{aligned}
 \Ric_{g_j}(e,e)
   &=(m-1)f^{-2}-f^{-1}\Delta_{h_x}f-(m-1)|\nabla_{h_x}\log f|^2\\
   &=(m-1)f^{-2}+\frac am e^{-2u}\Delta u .
 \end{aligned}
$$
Indeed $\log f=\log\delta_j-au/m$ and $\Delta_{h_x}u=e^{-2u}(\Delta u+a|\nabla u|^2)$. Take
$$
 \delta_j=\left(j+1+\sum_{d=3}^N\|\Delta u_{d,j}\|_\infty\right)^{-1}.
$$
As $f\le\delta_j$ and $a/m<1$, the vertical Ricci eigenvalue is nonnegative. The mixed Ricci components vanish. Hence $\Ric_{g_j}\ge-C\eta g_j$ globally, with $C$ independent of $j,\eta$.

\subsection*{Distances and the limiting measure}

\notationanchor{jointdistance}Write $D_j$ for the distance of $h_j$. Projection has distortion at most $\pi\delta_j$ by lifting a base curve with constant sphere coordinate and moving in the terminal fiber. The distances $D_j$ increase and dominate $D_{\rm fl}$.

Work in a flat product chart compactly contained in $W_d$. Fix $x,x'$ with $r=|x'-x|>0$ small enough that $B_{2r}(x)$ lies in the $x$ chart. Choose a point uniformly in the ball of radius $\tau r$ about their midpoint, $0<\tau<1/2$, and join both endpoints to it by line segments. The resulting path $\gamma$ has flat length at most $(1+2\tau)r$. For $b=b_d>d$ and measurable $H\ge0$,
\begin{equation}\label{forms:toruspaths}
 \mathbb E\int_\gamma H\,\myd s_{\rm fl}
 \le C_b\tau^{-d/b}r
       \left(\avint_{B_{2r}(x)}H^b\,\myd\sigma_d\right)^{1/b}.
\end{equation}
Indeed, at fraction $v$ along either segment from its fixed endpoint, the point is uniform in a ball of radius $v\tau r$ contained in $B_{2r}(x)$. The speed is at most $r$. Apply H\"older's inequality and integrate $v^{-d/b}$ from zero to one.

With $H=w_d-1$, choose an intermediate point for which the integral does not exceed its expectation. Since $w_{d,j}\le w_d$, this path works for every $j$. By \eqref{forms:toruspaths} and \eqref{forms:torusLp} its length in the $x$ directions is at most
$$
 (1+2\tau)r+C_b\tau^{-d/b}\eta^{\rho_d}r^{1-d/b}.
$$
For each $j$ parametrize the $x$ path at constant $h_x$ speed while moving linearly from $y$ to $y'$. The resulting length is the Euclidean norm of the two component lengths. For $r=0$ keep $x$ fixed. Taking $\tau=1/4$ gives local equicontinuity. Finitely many such charts and flat charts cover the torus, giving equicontinuity and a common diameter bound. Thus $D_j$ converge uniformly to a distance $D$ inducing the original topology.

Subdivide a flat minimizing segment into a uniformly bounded number of pieces small enough that each construction stays inside a chart of this cover. On each piece in $W_d$, the excess over the flat length is at most
$$
 2\tau r+C_b\tau^{-d/b}\eta^{\rho_d}r^{1-d/b}
$$
by the triangle inequality in $\R^2$. First choose $\tau$ small and then choose $\eta$ small for the finitely many $d$. We obtain $\|D-D_{\rm fl}\|_\infty<\eps$ and $C\eta<\eps$ in the Ricci bound.

\notationanchor{jointmeasure}Divide the projected volumes by $\vol(S^m)\delta_j^m$. On $W_d$ the resulting density relative to $\sigma_N$ is $w_{d,j}^{d-a}=w_{d,j}^2$, and elsewhere it is one. By \eqref{forms:torusLp} and dominated convergence the limit $\mu_{\rm tor}$ has density $w_d^2$ on $W_d$ and one off the union. It is finite and equivalent to $\sigma_N$. The usual unit ball normalization gives $\nu$ proportional to $\mu_{\rm tor}$ after passage to a subsequence. Indeed the rescaled total masses are bounded and the unit balls contain the inverse images of fixed smaller neighborhoods of the limiting base point for large $j$. In computing norms we use $\mu_{\rm tor}$, which gives exactly the same closed relations.

\section{Coordinate norms and distributional differentiation}

Let $(x,y)\in W_d$ with $x$ an $L^{b_d}$ Lebesgue point of $w_d$ on $\mathbb T^d$. We claim
\begin{equation}\label{forms:torusexp}
 D((x,y),(x',y'))=
 \sqrt{w_d(x)^2|x'-x|^2+|y'-y|^2}
   +o(|x'-x|+|y'-y|).
\end{equation}
For the upper bound use $H=|w_d-w_d(x)|$ in \eqref{forms:toruspaths}. At fixed $\tau$ the error in the $x$ length beyond $(1+2\tau)w_d(x)r$ is $o(r)$, uniformly in $j$. Combine the paths as above and let $\tau$ decrease to zero. For the lower bound use $D\ge D_j$ and the smooth expansion for $D_j$ at fixed $j$, then let $j$ tend to infinity.

Divide a set of full measure into countably many bi-Lipschitz pieces. Indeed group points $z$ by integers $l$ such that $D(z,z')\le lD_{\rm fl}(z,z')$ whenever $D_{\rm fl}(z,z')<1/l$, and then subdivide into sets of smaller diameter. By \eqref{forms:torusexp} the pointwise Lipschitz constants of linear coordinate functions give
$$
 |\xi\cdot\myd x+\zeta'\cdot\myd y|^2=w_d^{-2}|\xi|^2+|\zeta'|^2 .
$$
First use rational coefficients on one set of full measure and then continuity. On each piece the restriction of a $D$-Lipschitz function has a flat Lipschitz extension. Rademacher's theorem gives a first order remainder $o(D_{\rm fl})$, hence $o(D)$. By locality the coordinate differentials generate the cotangent spaces and the norm formula gives independence. This proves that the essential dimension is $N$.

\notationanchor{jointnorm}Write $z=(x,y)$ locally and $\myd z^L$ for the increasing wedge. Distinct coordinate terms are orthogonal. For a term in $W_d$ with $j_x$ differentials from the first $d$ coordinates we have
\begin{equation}\label{forms:torusnorm}
 \|A\,\myd z^L\|_{L^p(W_d,\mu_{\rm tor})}^p=\int_{W_d} |A|^p w_d^{2-j_xp}\,\myd x\,\myd y .
\end{equation}
All flat smooth functions are $D$-Lipschitz since $D\ge D_{\rm fl}$. A partition of unity and coordinate cutoffs express every smooth form together with its usual derivative as a test pair.

Conversely, every test pair satisfies \eqref{forms:dist} in ordinary coordinates. To see this, for a $D$-Lipschitz factor $f$ the oscillation between the ends of an $x$ coordinate segment is bounded by $\operatorname{Lip}_D(f)\int w_d\,\myd s_{\rm fl}$, by the segment bound for $D_j$ and passage to the limit. On $y$ segments use flat length. Thus $f$ is absolutely continuous on almost all coordinate lines, with weak $x$ derivatives locally in $L^{b_d}$ and bounded $y$ derivatives. The flat extensions on the bi-Lipschitz pieces identify these derivatives with the metric differential by locality of both on equality sets.

Local mollification gives uniform convergence on compact subsets, strong $L^{b_d}$ convergence of $x$ derivatives and bounded almost everywhere convergence of $y$ derivatives. Each nonvanishing minor involves at most $d$ derivatives in $x$. Since $b_d>d$, H\"older's inequality for these factors and dominated convergence for the others give ordinary local $L^1$ convergence of both entries. This proves the distributional identity for each test pair. Passing to its weighted closure requires further estimates.

\section{Which coefficients must vanish?}

Fix $W_d$ and a sequence of test pairs $(\omega_l,\theta_l)\to(0,\theta)$ in $L^p\times L^p$. We prove the inclusion from left to right in \eqref{forms:componentformula}. Lemma~\ref{forms:positive} treats $p\ge2$, so assume $1\le p<2$.

\subsection*{Outside the prescribed set}

For $p>1$, \eqref{forms:dualweight} applies to \eqref{forms:torusnorm} with $w_d$ in place of $w_S$ and $j_x$ in place of $j$. The required exponent satisfies
$$
 2+(j_x-2)p'\le 2+(d-2)p'=q_d(p).
$$
By \eqref{forms:torusaway}, every coefficient of either entry converges in ordinary local $L^1$ where $x\notin K_{d,p}$. For $p=1$ use local boundedness of $w_d$ there. Thus \eqref{forms:dist} gives $\theta=0$ on this region. The same conclusion holds on the flat neighborhoods outside the strips.

\subsection*{Components missing an $x$ direction}

Suppose $|L|=k+1$ and $j_x<d$. We must show $\theta_L=0$ even over $K_{d,p}$. We will modify the complementary coordinate form to vanish near all poles of sufficiently high levels while keeping it closed.

\notationanchor{jointballs}Set
$$
 r_n=s_n^{1+1/a},\qquad R_n=s_n^{1+1/(2a)},\qquad
 E_n=\bigcup_{z\in\mathcal Z_n} B_{r_n}(z),\quad
 F_n=\bigcup_{z\in\mathcal Z_n} B_{R_n}(z)
$$
in the flat $d$-torus. We have $\sum_n\sigma_d(F_n)\le C\sum_n s_n^{d/(2a)}<\infty$. For $x\notin E_n$,
\begin{equation}\label{forms:poletail}
 \kappa_n\sum_{z\in\mathcal Z_n}\zeta(r_z)r_z^{-a}
 \le C\kappa_n(r_n^{-a}+s_n^{-d})\le C/n^2 .
\end{equation}
Indeed only a bounded number of poles are within $s_n$ of $x$. In the shell from $2^h s_n$ to $2^{h+1}s_n$ there are at most $C2^{hd}$ poles. Summation up to a fixed radius gives the second contribution since $d-a=2$. Since $H_{d,t}(v)-1\le v-1$, the weight $w_d$ is bounded on the portion of any compact set outside $\bigcup_{n\ge M}E_n$, provided the compact set avoids the finitely many poles of levels $n<M$.

\notationanchor{jointmaps}Take $M$ large enough that $2r_n<R_n<s_n/3$ for $n\ge M$. In each $B_{R_n}(z)$ define a radial map $\pi_n$ taking radii up to $2r_n$ to zero and increasing linearly thereafter to $R_n$ at the boundary. Extend by the identity. The balls at this level are disjoint. The radial and angular stretch factors give
$$
 \operatorname{Lip}(\pi_n)\le(1-2r_n/R_n)^{-1},
 \qquad \sup_x D_{\rm fl}(\pi_n(x),x)\le2r_n .
$$
Here we use the flat distance on the first $d$ factors. Since $\sum_n r_n/R_n<\infty$, the finite compositions have uniformly bounded Lipschitz constants. Summability of $r_n$ gives the uniform limit
$$
 \Phi_M=\lim_{l\to\infty}\pi_M\circ\pi_{M+1}\circ\cdots\circ\pi_l .
$$
The order matters. Before $\pi_n$ acts, the triangle inequality along the successive images under any finite tail bounds the displacement by $2\sum_{i>n}r_i<r_n$, since $r_{i+1}/r_i=4^{-1-1/a}<1/4$. The bound passes to the limit. Thus $B_{r_n}(z)$ is carried inside $B_{2r_n}(z)$ and then to a point. The remaining maps preserve constancy on that ball. Consequently $\Phi_M$ is constant on each such ball, even if balls from different levels intersect. It is the identity off $\bigcup_{n\ge M}F_n$ and its differential there is the identity almost everywhere.

\notationanchor{jointclosed}In a relatively compact coordinate box let $\beta_{M,L}$ be the wedge of the coordinate differentials complementary to $L$, replacing each complementary $\myd x_i$ by $\myd(\Phi_M)_i$. Use local flat lifts, possible since $\Phi_M$ tends uniformly to the identity as $M\to\infty$. At least one differential is replaced. This bounded closed form vanishes almost everywhere over $\bigcup_{n\ge M}E_n$.

For a smooth cutoff $\chi$ supported in the box away from the finitely many slices $\{z\}\times\mathbb T^{N-d}$ of levels below $M$, we have
\begin{equation}\label{forms:closedtest}
 \int\chi\theta_l\wedge\beta_{M,L}
   =(-1)^{k+1}\int\omega_l\wedge\myd\chi\wedge\beta_{M,L}.
\end{equation}
Both integrals use ordinary coordinates. For fixed $l,M$, mollify the Lipschitz factors of $\beta_{M,L}$ and take the wedge of their smooth differentials. The resulting forms are closed with uniformly bounded coefficients converging almost everywhere. Apply \eqref{forms:dist} and then dominated convergence, using ordinary local integrability of the test pair. In particular no derivative of a cutoff around the small balls occurs.

Now hold $M$ fixed and let $l\to\infty$. Both integrals may be restricted to the points of $\supp\chi$ with $x\notin\bigcup_{n\ge M}E_n$, since $\beta_{M,L}$ vanishes almost everywhere on the omitted set. There $w_d$ is bounded by \eqref{forms:poletail} and avoidance of the finitely many earlier poles. Thus \eqref{forms:torusnorm} gives convergence in both integrals, including when $p=1$. We obtain $\int\chi\theta\wedge\beta_{M,L}=0$. Varying $\chi$ gives $\theta\wedge\beta_{M,L}=0$ almost everywhere, since the excluded finite union of slices is null. Outside the tail $\bigcup_{n\ge M}F_n$ the wedge extracts $\theta_L$ up to sign. The flat measure of the tail tends to zero as $M\to\infty$, and $\nu$ has the same null sets as flat volume. A countable cover by boxes proves the required vanishing.

\section{Realization of every allowed coefficient}

\subsection*{Approximation in the first $d$ variables}

\notationanchor{jointvolume}Fix $t=\vartheta_i$ and a bounded measurable function $F$ vanishing almost everywhere off $K_{d,t}$. In the flat chart extend $F$ by zero. Put $\Xi_d=\myd x_1\wedge\cdots\wedge\myd x_d$. We construct smooth $(d-1)$-forms supported in the chart for which
\begin{equation}\label{forms:jointapprox}
 \eta_n\longrightarrow0,\qquad
 \myd\eta_n\longrightarrow F\Xi_d
 \quad\text{strongly in } L^t .
\end{equation}
Here the norms are given by \eqref{forms:torusnorm} in the first $d$ variables. Take $n\to\infty$ in $\Lambda_i$ and write $s=s_n$, $\kappa_n=s^d/n^2$ and $\tau_n^*=\kappa_n^{1/a}$. For $z\in\mathcal Z_n$ and $0<r=|x-z|\le3s<R$, \eqref{forms:toruspot} and $b_{d,i}>0$ give
\begin{equation}\label{forms:toruspole}
 w_d(x)\ge C_i^{-1}
 \begin{cases}
  \max\{1,(\tau_n^*/r)^{\alpha_d(t)}\}&t>1,\\
  (1+\log(1+\kappa_n r^{-a}))^{\rho_d}&t=1 .
 \end{cases}
\end{equation}
Constants here may depend on the fixed $d,i,F$ and the chosen weight, but are independent of $n,z$.

\notationanchor{jointflux}For each cell $A_z$ let $m_z=\int_{A_z} F\,\myd x$ and define a vector measure $T_z$ by
$$
 \int\psi\cdot\myd T_z
   =\int_{A_z} F(x)\int_0^1
      (z-x)\cdot\psi((1-v)x+vz)\,\myd v\,\myd x .
$$
Integration along the segment gives $\Div T_z=F\mathbf1_{A_z}\,\myd x-m_z\delta_z$. With $u=1-v$ and $x'=z+u(x-z)$ we see that $T_z$ has a density supported in $\cb_s(z)$, with
$$
 |T_z(x')|\le\|F\|_\infty r\int_{r/s}^1 u^{-d-1}\,\myd u
     \le C_F s^d r^{1-d},\qquad |m_z|\le C_F s^d
$$
for $0<r=|x'-z|\le s$.

\notationanchor{jointannuli}Choose a nonnegative smooth $\varphi$ of integral one supported in $1/2<|x|<1$, and set $\varphi_\delta=\delta^{-d}\varphi(\cdot/\delta)$. As in Section~\ref{forms:criticalproof}, average over disjoint annuli. With the present scale $s$ put
$$
 M_n=\begin{cases}\lceil s^{-10}\rceil&t>1,\\1&t=1,\end{cases}
 \qquad \delta_h^*=s^{10}4^{-h},\qquad
 P_{d,n}=\frac1{M_n}\sum_{h=1}^{M_n}\varphi_{\delta_h^*}.
$$
Define $\eta_n=\iota_{\sum_z(T_z*P_{d,n})}\Xi_d$. For large $n$ these forms extend smoothly by zero and satisfy
\begin{equation}\label{forms:torusdiv}
 \myd\eta_n=\left(F*P_{d,n}-\sum_z m_zP_{d,n}(\cdot-z)\right)\Xi_d .
\end{equation}

\subsection*{The two strong limits}

For $r=|x-z|\ge2\delta$ the convolution with $\varphi_\delta$ uses distances at least $r/2$ from $z$. For $r<2\delta$ use $\delta^{-d}\int_{|v|\le3\delta}|v|^{1-d}\,\myd v\le C\delta^{1-d}$. Averaging gives $|T_z*P_{d,n}(x)|\le C_F s^d r^{1-d}$. The balls of radius $2s$ containing these supports have uniformly bounded overlap by separation. Since $(d-1)t-2\ge0$, \eqref{forms:torusnorm} and \eqref{forms:toruspole} imply
$$
 \|\eta_n\|_t^t\le C s^{d(t-1)}\int_0^{2s}
 r^{-(d-1)(t-1)}
 \min\{1,(r/\tau_n^*)^{\alpha_d(t)((d-1)t-2)}\}\,\myd r .
$$
This includes $t=1$ with $\alpha_d(1)=0$. Below $\tau_n^*$ the combined exponent of $r$ is
$$
 -(d-1)(t-1)+\alpha_d(t)((d-1)t-2)
    =-\frac{2(t-1)}{dt-2}>-1 .
$$
The integral up to $\tau_n^*$ is therefore bounded by $C(\tau_n^*)^{d-(d-1)t}$. Integrate the remaining power above $\tau_n^*$ and substitute $\tau_n^*=(s^d/n^2)^{1/a}$ to obtain
$$
 \|\eta_n\|_t^t\le C
 \begin{cases}
 s^t & 1\le t<d/(d-1),\\
 s^t(1+\log(2s/\tau_n^*)) & t=d/(d-1),\\
 s^{d(2-t)/a}n^{2((d-1)t-d)/a} & d/(d-1)<t<2 .
 \end{cases}
$$
All three bounds tend to zero because $s=4^{-n}$ and $t<2$.

The first term in \eqref{forms:torusdiv} converges to $F\Xi_d$ since $P_{d,n}$ is an approximate identity and $w_d^{2-dt}\le1$. If $t>1$, each annulus about $z$ satisfies
$$
 \int |\varphi_\delta(x-z)|^t w_d^{2-dt}\,\myd x
 \le C\delta^{d-dt}(\delta/\tau_n^*)^{d(t-1)}
 =C(\tau_n^*)^{-d(t-1)}
$$
by $\alpha_d(t)(dt-2)=d(t-1)$. The bound is independent of $\delta$. The ratio of successive radii gives disjoint annuli at each pole. At different poles disjointness follows from the separation $s$ and the outer diameter bound $s^{10}/2<s$. Averaging thus gives
$$
 \begin{aligned}
 \left\|\sum_z m_zP_{d,n}(\cdot-z)\Xi_d\right\|_t^t
 &\le C s^{-d}s^{dt} M_n^{1-t}(\tau_n^*)^{-d(t-1)}\\
 &\le C(s^{10-2d/a}n^{2d/a})^{t-1}\longrightarrow0,
 \end{aligned}
$$
since $2d/a\le6$. At $t=1$ the single annulus at each pole satisfies
$$
 w_d^{2-d}\le C(1+\log(1+\kappa_n s^{-10a}))^{-a\rho_d}\longrightarrow0 .
$$
Together with $\sum_z|m_z|\le\|F\|_1$ this proves \eqref{forms:jointapprox}.

\subsection*{All degrees and all finite exponents}

		\begin{proof}[Completion of the proof of Theorem~\ref{forms:components}]
For $L$ containing $\{1,\ldots,d\}$ write $\myd z^L=\Xi_d\wedge\gamma$, where $\gamma$ is the constant form in the remaining $y$ indices, or $1$ if there are none. For smooth $h$ on $\mathbb T^{N-d}$ the forms $\eta_n\wedge h\gamma$ extend by zero from $W_d$ to the whole torus. Their derivatives are
$$
 \myd\eta_n\wedge h\gamma+(-1)^{d-1}\eta_n\wedge\myd h\wedge\gamma .
$$
The input and the second term tend to zero in $L^t$ by \eqref{forms:torusnorm} and \eqref{forms:jointapprox}. The first term tends to $F(x)h(y)\,\myd z^L$. These are smooth test pairs, so the latter form lies in $\mathcal N_{t,k}$.

The coefficient measure $w_d(x)^{2-dt}\,\myd x\,\myd y$ is a finite product measure. Approximation by simple functions on measurable rectangles and smooth approximation in $y$ show that the span of these outputs is dense in the entire allowed component over $K_{d,t}$. Closedness gives every such output for $t=\vartheta_i$.

If $p\in[1,2)$ is not listed, take $q_j$ from \eqref{forms:torusjump}. For an $L^p$ form $\theta$ in this component over $K_{d,p}$ put
$$
 \theta_j=\mathbf1_{K_{d,q_j}\times\mathbb T^{N-d}}\,
           \mathbf1_{\{|\theta|\le j\}}\theta .
$$
The cutoff uses the pointwise norm of the limit metric. Finiteness of the measure gives $\theta_j\in\mathcal E_{q_j}^{k+1}$, hence $\theta_j\in\mathcal N_{q_j,k}\subseteq\mathcal N_{p,k}$. The last inclusion follows by applying the finite measure embedding to both entries of the approximating pairs. Equation~\eqref{forms:torusjump}, equivalence of the measures and dominated convergence give $\theta_j\to\theta$ in $L^p$. Closedness and summation over the finitely many indices and strips prove the reverse inclusion in \eqref{forms:componentformula}.
		\end{proof}
\hypersetup{bookmarksdepth=0}

\chapter{The segment inequality and base point Poincar\'e constants}\label{ch:oscillation}
\hypersetup{bookmarksdepth=1}

\section{The two constants}

Cheeger and Colding \cite[p.~46, following (2.5)]{CheegerColdingIII} raise the possibility of reducing the constant in the base point Poincar\'e inequality. We compare the constants in the $p$th power estimates, with the base point chosen in the set being averaged over. The sharp constant depends on the class of spaces. Theorem~\ref{oscillation:sharp} gives a metric graph on which the two optimal constants agree. On Ricci limits, Theorems~\ref{seg:strict} and~\ref{seg:optimal} below show how uniqueness of almost every minimizing segment changes the answer for $p>1$. For $p=1$, Theorems~\ref{seg:transition} and~\ref{seg:algorithm} locate the transition between strict improvement and equality when the same segment constant works at all scales.

\notationanchor{segments}Let $(Z,d,\mu)$ be a proper geodesic space with a Radon measure. For a compact symmetric $Q\subset Z\times Z$ equal to the closure of its interior, let $A$ be its projection to either factor and put $D=\sup_{(x,y)\in Q}d(x,y)>0$. Let $V$ be a measurable set containing every minimizing segment for the pairs in $Q$. Their union is compact by properness and compactness of $Q$, so it suffices to test this smallest choice of $V$. Write $\mathcal I_b(x,y)$ for the infimum of $\int_\gamma b\,\myd s$ over all such segments joining $x$ to $y$. The segment inequality with constant $T$ is
\begin{equation}\label{oscillation:segment}
 \int_Q\mathcal I_b\,\myd(\mu\otimes\mu)
 \le \frac{T}{2}D\mu(A)\int_V b\,\myd\mu
 \qquad (b\ge0\text{ Borel}).
\end{equation}
The infimum is measurable for the completed product measure. Indeed the segment integral in constant-speed parametrization is Borel on the space of minimizing paths. Its strict sublevel sets project to analytic sets of endpoints. In the graphs below only finitely many path types occur on any bounded region.

Fix $1\le p<\infty$ and an admissible $Q=U\times U$ with $0<\mu(U)<\infty$. Put $D_U=\diam U$ and $\mu_U=\mu|_U/\mu(U)$. For a measurable function $f\colon Z\to\R$ with nonnegative Borel upper gradient $g$, seek $z\in U$ with
\begin{equation}\label{oscillation:point}
 \int_U |f(x)-f(z)|^p\,\myd\mu_U(x)
 \le \frac{C D_U^p}{2\mu(U)}\int_Vg^p\,\myd\mu .
\end{equation}
Here $|f(x)-f(y)|\le\int_\gamma g\,\myd s$ along every rectifiable curve $\gamma$ joining the endpoints. Hence $|f(x)-f(y)|^p\le D_U^{p-1}\mathcal I_{g^p}(x,y)$ by H\"older's inequality on each segment. Integrating in the two endpoints gives \eqref{oscillation:point} with $C=T$ for some $z\in U$. We use completed measures for $f$. In integrals one may use a Borel representative whenever the relevant marginals are absolutely continuous with respect to $\mu$. All pointwise upper gradient inequalities refer to the original function.

\begin{maintheorem}\label{oscillation:sharp}
For every $1\le p<\infty$ the following hold.
\begin{enumerate}
\item Fix $T>0$. The smallest $C$ in \eqref{oscillation:point} valid uniformly over all such spaces and all admissible products $U\times U$ satisfying \eqref{oscillation:segment} with that $T$ is $T$. No segment inequality for other sets is assumed here.
\item For each sufficiently large $T$ there exists a single proper connected metric graph with a nonatomic Radon measure of full support on which the best global constant in \eqref{oscillation:segment} and the best global constants in \eqref{oscillation:point} for all $1\le p<\infty$ equal $T$. These equalities persist if one tests only $D=1$ and $D_U=1$, respectively.
\end{enumerate}
\end{maintheorem}

Here a global constant works for all admissible sets at all scales. The examples already belong to the class of proper geodesic spaces and use disconnected test sets $U$. Theorem~\ref{oscillation:first} gives a strict gain for $p>1$ when $f$ attains its mean in $U$.

\section{Sharpness for a single set}

On the interval $Z=V=[0,1]$ set $M=T/2$, choose $0<\eps<\min\{1/2,M\}$ and take
$$
 U=[0,\eps]\cup[1-\eps,1],\qquad
 \myd\mu=w\,\myd x,\qquad
 w=\begin{cases}M/\eps&\text{on }U,\\ 1&\text{elsewhere}.\end{cases}
$$
The mass of ordered pairs in $U\times U$ whose segment crosses $s$ is
$$
 2\mu(U\cap[0,s))\,\mu(U\cap(s,1])\le2M^2,
$$
with equality in the gap. Integration against $b(s)\,\myd s$ and $w\ge1$ give \eqref{oscillation:segment} with $T=2M$, sharp by taking $b$ supported in the gap. Let $f$ be zero and one on the respective components of $U$, and linear between them. With $g=|f'|$ almost everywhere, the left side of \eqref{oscillation:point} is $1/2$ for every $z\in U$ and $\int_Vg^p\,\myd\mu=(1-2\eps)^{1-p}$. Hence
$$
 C\ge T(1-2\eps)^{p-1}.
$$
Let $\eps\downarrow0$ with $T$ fixed. This proves the first assertion of Theorem~\ref{oscillation:sharp}. The mean $1/2$ is attained only outside $U$.

\section{A family of finite metric graphs}

For the second assertion of Theorem~\ref{oscillation:sharp}, we first construct finite graphs on which the lower bound for \eqref{oscillation:point} at diameter one approaches an upper bound for \eqref{oscillation:segment} at all scales. The two components of the test set carry equal mass. Between them there are many shortest paths of equal length. We use this freedom to distribute the integrals over the edges for each choice of $Q$.

\notationanchor{graphdata}Put
$$
 H=\binom{7}{3}^2=1225,\qquad B=4H,\qquad G=100H.
$$
Choose $0<h<1/10$ and set
$$
 L=1-3h,\qquad k=\lceil L/h^2\rceil,\qquad \delta=L/k\le h^2.
$$
We use the shortest path metric and a measure $\myd\mu=w\,\myd s$ on the open edges, with zero mass at vertices. The parameter $M$ will be sufficiently large, independently of $h$.

Take two disjoint copies of the complete graph on seven vertices, one on the left and one on the right. Label the vertices on each side by $1,\ldots,7$ and call them terminals. Each edge has length $h$ and density $M/(3h)$. Write $U$ for the union of the two complete graphs. Each side has mass $7M$. Assigning each half of an edge to the nearer terminal gives seven regions of mass $M$ on each side. Midpoints may be assigned either way.

For each pair $j=(I,J)$ of three-element subsets of $\{1,\ldots,7\}$, take a ladder with two rails, a main rail and an auxiliary rail, both parametrized by arclength $t\in[0,L]$ from left to right. Join the rails by rungs of length $\delta$ at $t=0,\delta,\ldots,k\delta$. Join the left end of the main rail to the terminals in $I$ on the left and the right end to those in $J$ on the right by edges of length $h$. Join each end of the auxiliary rail to all seven terminals on its side by edges of length $h+\delta/2$. These joining edges will be called connectors. All edge interiors are disjoint. Each main rail has density one. The auxiliary rails, rungs and connectors have density $B$.

The edge data for one ladder and its two end graphs are summarized below. The counts for the connectors include both ends.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrr@{}}
\hline
Edge type & Number & Length & Density\\
\hline
Complete graphs, shared by all ladders & $42$ & $h$ & $M/(3h)$\\
Main rail & $1$ & $L$ & $1$\\
Auxiliary rail & $1$ & $L$ & $B$\\
Rungs & $k+1$ & $\delta$ & $B$\\
Main rail connectors & $6$ & $h$ & $B$\\
Auxiliary rail connectors & $14$ & $h+\delta/2$ & $B$\\
\hline
\end{tabular}
\end{center}

We also allow an interval of length $2G$ and density one attached at its midpoint to the midpoint of one auxiliary rail. Its only contact with the graph is the attachment point. Denote the graph, with or without this interval, by $Z$.

\notationanchor{graphterm}Write $W=Z\setminus U$. The distance between distinct terminals on the same side is $h$, since an excursion outside their complete graph costs at least $2h$. Between opposite terminals the distance is $2h+L=1-h$. Equality requires a main rail with its two connectors, since an auxiliary connector costs more and a change of rails costs at least $\delta$. For $x,y$ on opposite sides of $U$, let $\rho_x,\rho_y$ be their distances to the nearest terminals. Any two opposite terminals occur together in some pair $(I,J)$, so
$$
 d(x,y)=\rho_x+1-h+\rho_y,\qquad \diam U=1.
$$
Indeed each $\rho$ is at most $h/2$, with equality at edge midpoints. Every shortest path between points on the same side stays in that complete graph. Thus the union $V$ of $U$, the main rails and their connectors contains every minimizing segment between points of $U$. Both $U$ and $V$ are closures of their interiors.

Set $f=0$ on the left complete graph and its connectors, $f=1$ on the right complete graph and its connectors, and $f=t/L$ on both rails and the intervening rungs. Extend it constantly on the attached interval. The absolute edge slopes give an upper gradient $g$, with arbitrary nonnegative values at vertices. Indeed $f$ is Lipschitz and its composition with an arclength parametrized curve has derivative zero almost everywhere on the preimage of the vertex set. We have
$$
 \mu(U)=14M,\quad \int_V g^p\,\myd\mu=HL^{1-p},\quad
 \int_U|f-f(z)|^p\,\myd\mu_U=\tfrac12\qquad(z\in U).
$$
Consequently every admissible constant in \eqref{oscillation:point} satisfies
\begin{equation}\label{oscillation:graphlower}
 C\ge \frac{14M}{H}L^{p-1}.
\end{equation}

\section{The segment estimate on the finite graphs}

We prove that, for $M$ sufficiently large, \eqref{oscillation:segment} holds on $Z$ with constant
\begin{equation}\label{oscillation:graphupper}
 T_h=\frac{14M}{H}+O_M(h).
\end{equation}
The error denotes a nonnegative upper bound uniform for $M$ in any compact interval above the threshold. In this proof $K$ denotes a constant depending only on the fixed combinatorial data and $B,G$. It may be increased finitely many times.

\notationanchor{graphload}Fix $Q$ and put $m=\mu(A)$. We may assume $m>0$. For each ordered pair in $Q$, choose a shortest path, possibly at random among several choices. For an edge point $z$ define
$$
 \ell(z)=\int_Q\Pr\{z\in\gamma_{xy}\}\,\myd(\mu\otimes\mu)(x,y).
$$
All choices below are measurable. On each pair of edges there are only finitely many simple path types, and ties in length can be resolved in a fixed order unless probabilities are specified. A shortest path traverses no edge portion twice. Since $\mathcal I_b$ is bounded above by the expected path integral and all these paths lie in the admissible set $V$ for $Q$, Fubini on the edges reduces \eqref{oscillation:graphupper} to
\begin{equation}\label{oscillation:load}
 \ell(z)\le \left(\frac{7M}{H}+O_M(h)\right)Dm\,w(z)
\end{equation}
at arclength almost every $z$. The same proof works for Borel restrictions of $Q$ with any upper bound $D$ on the distances and with $A$ any measurable set containing both projections.

Uniformly in $s>0$ and $z\in Z$,
$$
 \mu(W)\le K,\qquad \mu(B_s(z)\cap W)\le Ks,\qquad
 \mu(B_s(z)\cap U)\le Ks\,M/(3h).
$$
Indeed, extend the coordinate $t$ by $0,L$ on the respective complete graphs and their connectors, and constantly on rungs and the attached interval. The extension is $1$-Lipschitz. The ball meets at most $2s/\delta+2$ rungs per ladder and at most $2s$ of each rail in length. On any individual edge the intersection has length at most $4s$, by considering entry from either end and direct travel from $z$ when it lies on the edge. Each rung therefore contributes length at most $\min\{\delta,4s\}$. The combined length of the rungs in one ladder is $L+\delta$, and the number of connectors is fixed. These observations give all three bounds.

Pairs with an endpoint in $W$ contribute at most $2KDm$ to $\ell(z)$, since that endpoint is within distance $D$ of $z$. They also contribute at most $2Km$. If $D<1-h$, pairs in $U\times U$ can use only edges of the complete graphs and contribute at most $KDm\,M/(3h)$ there. This gives \eqref{oscillation:load} for large $M$. Now suppose $D\ge1-h$. The total contribution from $U\times U$ is at most $14Mm$. Off the main rails and the attached interval, $w\ge4H$ for large $M$, so $(14M+2K)m$ suffices for \eqref{oscillation:load}. On the attached interval only pairs with an endpoint in $W$ contribute away from its junction. It remains to bound $\ell$ on the main rails by $(7M/H+O_M(h))m$, since $1\le D/(1-h)$.

\section{Distributing paths between opposite sides}

Let $a_i,c_l$ be the masses in $A$ assigned to the respective left and right terminals $i,l$. Put $a=\sum_i a_i$, $c=\sum_l c_l$ and $e=\mu(A\cap W)$, so $m=a+c+e$. We distribute paths for all opposite pairs in $A\times A$ and then restrict to $Q$. This can only decrease each contribution. For the pair of regions $i,l$, every main rail with $i\in I$ and $l\in J$ is available.

\notationanchor{graphcap}For $1\le s\le7$ and $0\le u\le7M$ put
$$
 p_s=1-\binom{7-s}{3}/35,\qquad
 q(u)=\max_{1\le s\le7}\frac{\min\{u,sM\}}{p_s},
$$
with the binomial coefficient zero if $7-s<3$. We can distribute the left mass among the $35$ triples so that each terminal sends mass only to triples containing it and no triple receives more than $q(a)/35$. Indeed, in the max-flow min-cut theorem give the source edges capacities $a_i$, the edges from terminals to incident triples capacity $7M$, and the edges to the sink capacity $q(a)/35$. Any $s$ terminals have supply at most $\min\{a,sM\}$ and their $35p_s$ neighboring triples have at least this total capacity. These are all the required cut inequalities.

Use the corresponding distribution on the right. For two terminal regions of positive mass, choose the triples independently with probabilities given by the flow from each terminal divided by its assigned mass. If either mass is zero use the fixed ordering of shortest paths. Including both orders, the contribution to each main rail is at most
\begin{equation}\label{oscillation:opposite}
 \frac{2q(a)q(c)}H\le \frac{7M}{H}(a+c).
\end{equation}
In fact the values of $35p_s$ are $15,25,31,34,35,35,35$, so $p_s>\sqrt{s/7}$ for $s<7$ and $p_7=1$. By $\min\{u,sM\}\le\sqrt{usM}$ we have $q(u)\le\sqrt{7Mu}$, strictly for $0<u<7M$. This proves \eqref{oscillation:opposite} by the arithmetic-geometric mean inequality.

If either $a$ or $c$ is at most $(1-\eta)7M$ for fixed $\eta>0$, the right side of \eqref{oscillation:opposite} can be multiplied by $1-c_\eta$ for some $c_\eta>0$ independent of $M$. Indeed $q(u)/\sqrt{7Mu}$ depends only on $u/M$ and extends continuously by zero at zero. The unused amount
$$
 \frac{7M}{H}\big(c_\eta(a+c)+e\big)
$$
absorbs $2Km$ for sufficiently large $M$. This proves the desired estimate in this case.

When both sides are nearly full, we will prescribe the total contributions $x_j$ from all opposite pairs before restriction to $Q$. There exist $\eta,\xi>0$, independent of $h,M$, such that if $a,c>(1-\eta)7M$, every vector satisfying
\begin{equation}\label{oscillation:adjust}
 \sum_j x_j=2ac,\qquad \max_j|x_j-2ac/H|<\xi M^2
\end{equation}
can be realized. To see this, divide all masses of pairs by $M^2$ and first split $2a_i c_l/M^2$ equally among its $15^2$ available rails. Each entry is at least $1/450$ for $\eta<1/14$, since each terminal has mass at least $(1-7\eta)M$. At full mass the rail totals are equal by symmetry.

Consider the linear map from changes in these entries with zero sum for each pair $i,l$ to changes in rail totals. Its image contains the difference of the two coordinate vectors of any rails sharing an eligible pair $i,l$. In particular this holds when replacing one element of either triple. Such replacements connect all pairs of triples. Thus the image is the entire zero-sum hyperplane, and the map has a fixed bounded linear right inverse there. The initial rail totals differ from their mean by $O(\eta)$ in the normalized variables. Choosing $\xi$ and then $\eta$ sufficiently small, the right inverse realizes \eqref{oscillation:adjust} with every change smaller than $1/450$ in absolute value. The entries remain nonnegative and give the required path probabilities by division by the corresponding pair masses.

\section{Paths with endpoints outside the complete graphs}

Assume $a,c>(1-\eta)7M$. \notationanchor{graphbalance}Let $e_j$ be the mass of $A$ on the rails and rungs of ladder $j$, excluding its connectors and the attached interval. Thus $\sum_j e_j\le e\le K$. For pairs with at least one endpoint in $W$ we choose shortest paths so that their contribution almost everywhere on main rail $j$ is at most
$$
 \lambda_j+O_M(h)m,\qquad \lambda_j=6Me_j+e^2 .
$$

Pairs in $W\times W$ contribute at most $e^2$. The connectors have total mass $O(h)$. On each edge of $U$ exclude points within $2\delta$ of the midpoint. Their total mass is $O(M\delta/h)=O(Mh)$. Pairs with an endpoint on a connector or in these excluded intervals contribute at most $O_M(h)m$ under any choice of shortest paths.

For a remaining point $u$ on the left, reaching any other left terminal costs more than $\rho_u+2\delta$. To a point $y$ at coordinate $t$ in ladder $j$ there is a path of length at most
$$
 \rho_u+h+t+3\delta/2 .
$$
Enter the auxiliary rail from the nearest terminal and, if $y$ lies on the main rail, switch at the last rung at or before $t$. For $y$ on a rung use the auxiliary rail up to that rung. Compare paths at their last terminal before entering the ladder. Entry from another left terminal costs more than the displayed bound. Entry from the right costs at least
$$
 \rho_u+(1-h)+h+L-t,
$$
also strictly more, since $1-h-L=2h>3\delta/2$. Thus a shortest path enters from the nearest terminal. For a point on the attached interval we can reach the junction along the auxiliary rail without using a main rail, since the extra connector length $\delta/2$ is less than the cost of changing rails.

If a shortest path enters along the auxiliary rail and ends on the main rail, we can delay the switch to the last rung at or before $t$. This realizes the least possible longitudinal length $t$ with one change of rails. The portion of the main rail used has length at most $\delta$. If instead a shortest path enters along the auxiliary rail and ends on that rail or a rung, it can follow the auxiliary rail to the required coordinate and then part of the rung if needed. Make the reflected choices from the right. At a fixed main rail position $s$, the short terminal portions just described involve only endpoints on that rail with $|t-s|\le\delta$. Including both orders they contribute at most $4\delta m$.

All remaining paths that use the main rail enter at its left or right end. Choose paths monotone in the longitudinal coordinate, which is possible by the same comparison of longitudinal length and the cost of changing rails. For fixed $y$, a position $s<t$ can be traversed only from the left, and $s>t$ only from the right. Outside the finitely many rung coordinates the endpoints with $t=s$ have measure zero. On the relevant side the nearest terminal must belong to $I$ or $J$, respectively. The three corresponding regions have total mass at most $3M$. Counting both orders and integrating over $y$ gives $6Me_j$, as claimed.

\notationanchor{graphrail}Since $\sum_j\lambda_j\le6Me+He^2\le7Me$ for large $M$, prescribe
$$
 x_j=\frac{2ac}{H}+\frac{\sum_i\lambda_i}{H}-\lambda_j .
$$
The deviations from $2ac/H$ are $O_K(M)$ and their sum is zero. Hence \eqref{oscillation:adjust} applies for large $M$. Restricting to $Q$ and adding the contributions from $W$ gives
$$
 \ell(z)\le\frac{2ac+7Me}{H}+O_M(h)m
 \le \frac{7M}{H}m+O_M(h)m
$$
almost everywhere on every main rail. Here $a,c\le7M$. This proves \eqref{oscillation:load} and \eqref{oscillation:graphupper}. All thresholds for $M$ were fixed independently of $h$.

\section{Sharpness on a single graph}

Fix a sufficiently large $T$, put $M_0=HT/14$ and take $h_i\downarrow0$ with
$$
 M_i=\frac H{14}(T-\sqrt{h_i}),\qquad L_i=1-3h_i.
$$
We may take all $M_i$ above the preceding threshold. Since the errors in \eqref{oscillation:graphupper} are uniform near $M_0$, taking all $h_i$ small gives $T_{h_i}\le T$. Attach the finite graph with parameters $h_i,M_i$ to a real line of density one by identifying the midpoint of one auxiliary rail with $iG$, for each positive integer $i$. Each graph meets the line only at its attachment point. The resulting connected metric graph is proper since any bounded ball meets only finitely many finite graphs. Its measure is Radon, nonatomic and of full support.

For $D<G$, no pair in $Q$ can join distinct finite graphs. To estimate the contribution within graph $i$ we need only pairs in the union of that graph and $[iG-D,iG+D]$ on the line. Restricting to such pairs cannot increase the projection mass. The preceding proof with the attached interval applies using the same distance bound $D$. These choices are compatible since a shortest path cannot enter and leave a graph through its single junction. For pairs on the line use straight intervals. At any line point away from the junctions, a path through that point has an endpoint on the line within distance $D$. The contribution is therefore at most $4Dm\le TDm/2$.

For $D\ge G$ the projection collapsing each finite graph to its junction is $1$-Lipschitz, so
$$
 \mu(\cb_D(z))\le 2D+(2D/G+1)(14M_0+K)\le TD/2 .
$$
The last inequality follows from $14M_0=HT$, $G=100H$ and the choice of large $T$. For any shortest path through $z$ the first endpoint belongs to this ball and the other belongs to $A$. Thus $\ell(z)\le TDm/2$ for any measurable choice of shortest paths. Since $w\ge1$, the segment estimate follows at every scale.

Finally use the sets $U_i,V_i$ and test functions of the individual finite graphs. Extend each function from its attachment value linearly to zero over a unit interval on each side of the junction and by zero elsewhere. Taking absolute edge slopes still gives an upper gradient and leaves the integral over $V_i$ unchanged. Since $\diam U_i=1$, \eqref{oscillation:graphlower} gives for every fixed $1\le p<\infty$
$$
 C\ge\lim_{i\to\infty}\frac{14M_i}H L_i^{p-1}=T.
$$
The segment estimate implies the base point estimate with the same constant at each scale. Thus both optimal constants equal $T$ already at diameter one and also globally. This proves the second assertion of Theorem~\ref{oscillation:sharp}.\hfill$\square$

\section{Using the same segment constant}

Return to a general set $U$ and the hypotheses of \eqref{oscillation:segment} with $Q=U\times U$. The estimate in probability notation reads
$$
 \int \mathcal I_b\,\myd(\mu_U\otimes\mu_U)\le\frac{T D_U}{2\mu(U)}\int_V b\,\myd\mu
 \qquad (b\ge0).
$$

		\begin{maintheorem}\label{oscillation:first}
Let $1<p<\infty$. Let $f\colon Z\to\R$ be measurable with upper gradient $g$ and $f|_U\in L^p(\mu_U)$. Put $m=\int f\,\myd \mu_U$. Then
$$
 \int|f-m|^p\,\myd \mu_U\le
 2^{-\min\{p-1,1\}}\frac{T D_U^p}{2\mu(U)}\int_V g^p\,\myd\mu .
$$
If $U$ is connected and $f$ continuous one may write $m=f(z)$ for some $z\in U$. Thus the factor multiplying $T$ is strictly smaller than one in the base point estimate \cite[(2.5)]{CheegerColdingIII} under these hypotheses.
		\end{maintheorem}

		\begin{proof}
\notationanchor{averaging}On the probability square define
$$
 \mathsf A H(x)=\tfrac12\int(H(x,y)-H(y,x))\,\myd \mu_U(y).
$$
Its operator norms on $L^1$ and $L^\infty$ are at most one. On $L^2$ its adjoint is $\mathsf A^*u(x,y)=(u(x)-u(y))/2$, whence
$$
 \|\mathsf A^*u\|_2^2=\tfrac12\big(\|u\|_2^2-|\textstyle\int u\,\myd \mu_U|^2\big).
$$
Interpolation gives $\|\mathsf A\|_{p\to p}^p\le2^{-\min\{p-1,1\}}$. Apply this to $H=f(x)-f(y)$, for which $\mathsf A H=f-m$. By H\"older on each segment, $|H|^p\le D_U^{p-1}\mathcal I_{g^p}$. Integration gives the claim. The intermediate value property supplies the last assertion, including the case of an almost everywhere constant function.
		\end{proof}

The factor for passing from pairs to the mean is optimal among probability laws. For $1<p\le2$ take equal masses at zero and one. For $p\ge2$ take masses $1-a,a$ and let $a\downarrow0$. The ratios are $2^{1-p}$ and $\big(a^{p-1}+(1-a)^{p-1}\big)/2$, respectively. This sharpness concerns the averaging step only.

\section{Using distortion at each parameter}

\notationanchor{distortion}On a complete $n$-manifold $(M,g_M)$ with $\Ric_{g_M}\ge-(n-1)\kappa^2g_M$, let $\mu$ be volume. For $1/2\le t\le1$ set
$$
 c(t)=t^{-1}\left(\frac{\sinh(\kappa D_U)}{\sinh(\kappa tD_U)}\right)^{n-1},
 \qquad c(t)=t^{-n}\quad\text{if }\kappa=0.
$$
For each $x\in U$ and almost every $y\in U$, let $\gamma_{xy}(t)$ be the minimizing segment at fraction $t$. Polar Jacobian comparison at $x$ and the radial change of variables $s\mapsto ts$ give
$$
 \int_U g(\gamma_{xy}(t))^p\,\myd\mu(y)\le c(t)\int_Vg^p\,\myd\mu .
$$
Indeed the Jacobian quotient is bounded by the same expression with $s=d(x,y)$ in place of $D_U$, and this expression is nondecreasing in $s$. The cut locus has zero volume. Reverse the endpoints on the first half of each segment. Minkowski's integral inequality gives
$$
 \|f(x)-f(y)\|_{L^p(\mu_U\otimes\mu_U)}
 \le D_U\left(2\int_{1/2}^1 c(t)^{1/p}dt\right)
 \left(\frac{1}{\mu(U)}\int_Vg^p\,\myd\mu\right)^{1/p}.
$$
Consequently the usual maximum $c(1/2)$ in the $p$th power estimate can be replaced by $(2\int_{1/2}^1 c(t)^{1/p}dt)^p$. This is strictly smaller even for $p=1$, and for $p>1$ it is strictly smaller than $2\int_{1/2}^1 c(t)\,\myd t$ by strict convexity. Fubini gives a base point without connectedness. In the normalization of \eqref{oscillation:point} the resulting constant is $C=2(2\int_{1/2}^1 c(t)^{1/p}\,\myd t)^p$. The averaging factor of Theorem~\ref{oscillation:first} can be applied additionally for the mean. The graph construction establishes sharpness for the abstract implication. The next section compares the constants directly on Ricci limits.

\section{The gain on Ricci limits}\label{seg:gain}

For the rest of the chapter we use the same convention on $Q,A,D,V$ as in \eqref{oscillation:segment}. At a fixed scale $D>0$ the hypothesis is that the inequality holds for \emph{every} admissible $Q$ with supremum distance exactly $D$, for every $V$ and every nonnegative Borel integrand. Cheeger and Colding \cite[Theorem~2.15]{CheegerColdingIII} give such an estimate on Ricci limits. We take $T$ to be any admissible constant at that scale.

\begin{maintheorem}\label{seg:strict}
Let $1<p<\infty$. There exists $c_p\in(0,1)$ depending only on $p$ with the following property. On every nontrivial Ricci limit with renormalized limit measure, possibly collapsed, the segment inequality at scale $D$ with constant $T>0$ implies \eqref{oscillation:point} for every $U$ with $U\times U$ admissible, $0<\mu(U)<\infty$ and $\diam U=D$, with
\begin{equation}\label{seg:gainformula}
 C=T\left(1-\frac{c_p}{1+T}\right).
\end{equation}
The point $z$ belongs to $U$ even if $U$ is disconnected and $f$ omits its mean on $U$. The same assertion holds at all scales if $T$ is global.
\end{maintheorem}

\notationanchor{segconstants}Let $\mathsf C_p^{\rm fix}(T)$ be the infimum of all $C$ such that \eqref{oscillation:point} holds at scale one on every nontrivial Ricci limit satisfying \eqref{oscillation:segment} with $T$ at that scale. Define $\mathsf C_p^{\rm all}(T)$ by requiring both inequalities at all scales. Both definitions require a uniform conclusion for all such admissible products with $0<\mu(U)<\infty$. The dimension and Ricci lower bound may vary from space to space. The optimal coefficient with dimension, Ricci lower bound and scale all prescribed is a different extremal problem.

\begin{maintheorem}\label{seg:optimal}
At the endpoint $p=1$ we have
$$
 \mathsf C_1^{\rm fix}(T)=T\quad(T\ge1),\qquad
 \mathsf C_1^{\rm all}(T)=T\quad(T\ge4).
$$
For each fixed $1<p<\infty$, as $T\to\infty$,
$$
 \mathsf C_p^{\rm fix}(T)=T-1+o(1),\qquad
 \mathsf C_p^{\rm all}(T)=T-1+o(1).
$$
\end{maintheorem}

For $p>1$ the best uniform additive improvement tends to one. Its exact value at finite $T$ remains undetermined. Rescaling replaces scale one by any prescribed positive scale. The all-scale example for $p=1$ and $T\ge4$ will be sharpened in Theorem~\ref{seg:transition}. The improvement in the preceding section concerns the explicit maximum of a Jacobian bound.

The upper bounds use only properness, the geodesic property, a nonatomic Radon measure and uniqueness of the minimizing segment for almost every pair. Indeed a Ricci limit with its renormalized measure satisfies a finite-dimensional $\RCD$ condition \cite[p.~2]{KMlimit}. By \cite[Corollary~1.4]{GRS}, for every fixed endpoint almost every other point is joined to it by a unique minimizing segment. Fubini applies by the measurability argument below. Local doubling excludes an atom at $x$. Along a nonconstant segment issuing from $x$, the balls of radius $r_j/4$ centered at distance $r_j=2^{-j}r_0$ from $x$ are disjoint. Three doublings would give them a common positive lower bound on their masses inside a bounded set.

\section{Varying the endpoint set at fixed scale}

\notationanchor{segint}Divide distances by $D$ and the measure by $\mu(U)$, and multiply $g$ by $D$. Both constants are unchanged. Henceforth
$$
 D=1,\qquad \mu(U)=1,\qquad \kappa_T=T/2.
$$
The union $V_U$ of all minimizing segments with endpoints in $U$ is compact by properness and compactness of the family of constant-speed segments. It suffices to prove the estimate with $V_U\subset V$. Denote by $\mathcal J_b(x,y)$ the integral of $b$ along the unique minimizing segment $\gamma_{xy}$ and set it to zero for pairs with more than one minimizer. On compact endpoint sets the pairs admitting two segments at uniform distance at least $1/j$ on $[0,1]$ form a closed set. Thus the uniqueness set is Borel, and on it the path depends continuously on the endpoints in the relative topology. Integrating in the path parameter shows that $\mathcal J_b$ is Borel and agrees with $\mathcal I_b$ almost everywhere.

For every Borel $E\subset U$ and $b\ge0$ Borel,
\begin{equation}\label{seg:subsets}
 \int_{E\times E}\mathcal J_b\,\myd\mu^{\otimes2}
 \le \kappa_T\mu(E)\int_Z b\,\myd\mu.
\end{equation}
First take $E$ compact and adjoin two points realizing the diameter of $U$ to obtain $F$. This does not change the mass. The closures of $\Int U\cap\{d(\cdot,F)<1/j\}$ decrease to $F$, since $U=\overline{\Int U}$. Their squares have scale one. Apply \eqref{oscillation:segment} to these squares with $V=Z$ and use the upper bound for the integral over $E\times E$. Inner approximation proves the assertion for Borel sets.

Let $M'\subset V_U\setminus U$ be Borel. For a Borel set $\Gamma\subset M'\times U$ on which $d(z,x)\le a<1$, one also has
\begin{equation}\label{seg:added}
 \int_{U\times U} \mathcal J_b\,\myd\mu^{\otimes2}
 +2\int_\Gamma \mathcal J_b\,\myd\mu^{\otimes2}
 \le \kappa_T(1+\mu(M'))\int_Z b\,\myd\mu .
\end{equation}
For compact $F\subset\Gamma$, adjoin to $U\times U$ the closure of the open $r$-neighborhood of $F$ in the maximum product metric and its transpose. The union is compact and is the closure of its interior. Its scale is still one for $2r<1-a$. As $r\downarrow0$ the mass of the projection tends to $1+\mu(\pi_1 F)$. Apply \eqref{oscillation:segment}, using the disjointness of $U\times U$, $F$ and its transpose and the symmetry of $\mathcal J_b$. Approximation from within gives \eqref{seg:added}. The added segments may leave $V_U$.

\notationanchor{segmeasure}Define a finite measure $\Lambda_U$ on $V_U\times U\times U$ by
$$
 \int\Phi\,\myd\Lambda_U
 =\int_{U\times U}\int_{\gamma_{xy}}\Phi(z,x,y)\,\myd s\,\myd\mu^{\otimes2}(x,y)
 \qquad(\Phi\ge0),
$$
omitting the null set of nonunique pairs. By \eqref{seg:subsets} its first marginal is $\lambda_U\mu$, with $0\le\lambda_U\le\kappa_T$. Extend $\lambda_U$ by zero off $V_U$. The other two marginals are bounded by $\mu$ since each segment has length at most one and $\mu(U)=1$. Thus replacing $f$ on a $\mu$-null set by a Borel representative leaves the integrals unchanged, even for sets of triples defined using its values. For every Borel $\Gamma\subset V_U\times U$,
\begin{equation}\label{seg:both}
 \Lambda_U\{(z,x,y):(z,x),(z,y)\in\Gamma\}
 \le \kappa_T\mu^{\otimes2}(\Gamma).
\end{equation}
For a finite union of Borel rectangles, partition the first coordinate into finitely many sets $F$ on each of which the section of $\Gamma$ is a fixed set $E$. Sum \eqref{seg:subsets} with $b=\mathbf 1_F$. Open sets are increasing unions of finite unions of open rectangles. Outer regularity of $\mu^{\otimes2}$ gives the claim. Here uniqueness is essential to the argument. A single measure $\Lambda_U$ records the paths for all choices of $E$ and $b$.

\section{Sequences approaching equality}

We prove the following implication for fixed $p>1$. Suppose along a sequence that \eqref{oscillation:point} fails for every $z\in U$ with $C=(1-\eps)T$, where $\eps\to0^+$. Then
\begin{equation}\label{seg:liminf}
 \liminf T\eps\ge1 .
\end{equation}
The space, $U$, $f$, $g$ and $T$ may all vary. We pass to a subsequence realizing the lower limit, then to further subsequences as needed. We may assume that $\int_{V_U}g^p\,\myd\mu$ is finite and $f$ is not almost everywhere constant on $U$. The pairwise $p$th moment is positive and finite by \eqref{oscillation:segment}. Scale $f,g$ by the same positive factor so that
$$
 \int_{U\times U}|f(x)-f(y)|^p\,\myd\mu^{\otimes2}=\tfrac12 .
$$
\notationanchor{segenergy}Set $b=\mathbf 1_{V_U}g^p$, $\mathcal E_U=\kappa_T\int_Z b\,\myd\mu$ and $\psi_f(t)=\int_U|f(x)-t|^p\,\myd\mu(x)$. Failure at each base point and integration give
\begin{equation}\label{seg:energy}
 \begin{aligned}
 \psi_f(f(z))&>(1-\eps)\mathcal E_U\quad(z\in U),\\
 \tfrac12&\le\int_{U\times U}\mathcal J_b\,\myd\mu^{\otimes2}
 =\int_Z b\lambda_U\,\myd\mu\le\mathcal E_U\le\frac1{2(1-\eps)}.
 \end{aligned}
\end{equation}
In particular,
\begin{equation}\label{seg:gaps}
 \begin{aligned}
 \int_Z b(\kappa_T-\lambda_U)\,\myd\mu&=O(\eps),\\
 \int_{U\times U}\big(\mathcal J_b(x,y)-|f(x)-f(y)|^p\big)\,\myd\mu^{\otimes2}&=O(\eps).
 \end{aligned}
\end{equation}
Both integrands are nonnegative almost everywhere.

\subsection*{The endpoint values}
After translation the laws of $f$ on $U$ converge along a subsequence to $\tfrac12(\delta_0+\delta_1)$ with convergence of $p$th moments. To see this, first translate to have $\psi_f(0)\le1/2$, using the average of $\psi_f(f)$ on $U$. If $\xi$ has the law of $f$ on $U$, then
$$
 \mathbb E|\psi_f(\xi)-1/2|\le\eps,\qquad
 \psi_f(t)^{1/p}\ge |t|-(\mathbb E|\xi|^p)^{1/p}\ge |t|-1.
$$
For $|t|>4$, $|t|^p\le C_p(\psi_f(t)-1/2)$. Thus the laws are tight and the $p$th moments are uniformly integrable. Take a weak limit $\sigma$. Truncation of the tails and equicontinuity on bounded intervals give locally uniform convergence to
$\psi_\infty(t)=\int |s-t|^p\,\myd\sigma(s)$. Consequently $\psi_\infty=1/2$ on the support of $\sigma$. Strict convexity allows at most two points at this level. A single atom would give level zero. At the two atoms the two equations force equal weights and distance one. A fixed additional translation gives the asserted limit.

\subsection*{Values along a segment}
Choose $\alpha\downarrow0$ sufficiently slowly. By \eqref{seg:gaps} and convergence of the laws, outside a set of pairs of measure $o(1)$ the segment is unique, both endpoint values lie within $\alpha$ of $\{0,1\}$ and
$$
 0\le \mathcal J_b(x,y)-|f(x)-f(y)|^p\le\alpha.
$$
Call these pairs good. When both values are close to the same $i\in\{0,1\}$, the upper gradient bound gives $f=i+o(1)$ along the entire segment since $\int_\gamma g\,\myd s\le \mathcal J_b^{1/p}=o(1)$.

For the other good pairs parametrize the segment by arclength from the end near zero. We keep both orders of the endpoint pair in the measure. Its length $l\le1$ satisfies $l=1-o(1)$ by H\"older's inequality, since $\int_\gamma g^p\,\myd s=1+o(1)$ and $\int_\gamma g\,\myd s\ge1-o(1)$. Thus
$$
 \int_\gamma\big(g^p-1-p(g-1)\big)\,\myd s=o(1).
$$
Outside any fixed neighborhood of $1$ the nonnegative integrand controls $|g-1|+|g^p-1|$ up to a constant. Inside, these quantities tend uniformly to zero as the neighborhood shrinks. Hence their integrals are $o(1)$. Applying the upper gradient inequality from both ends yields, uniformly for these segments and all $0\le s\le t\le l$,
\begin{equation}\label{seg:linear}
 f(\gamma(s))=s+o(1),\qquad
 \int_{\gamma|_{[s,t]}} g^p\,\myd r=t-s+o(1).
\end{equation}
The measure of these ordered pairs tends to $1/2$.

\section{Integrating over the middle of each segment}

\notationanchor{segmid}Fix $0<\tau<1/4$ until the last limit. Put
$$
 M_\tau=\{z\in V_U\setminus U:\tau\le f(z)\le1-\tau,\ g(z)\ge1/2\}.
$$
For all sufficiently late terms no point of $U$ has value in $[\tau,1-\tau]$. Indeed $\psi_\infty(t)=(t^p+(1-t)^p)/2$ is strictly below $1/2$ there, contradicting the pointwise bound in the first line of \eqref{seg:energy} by uniform convergence if such a point exists.

\notationanchor{segmidmass}Let $q_\tau$ be the $\Lambda_U$-mass of triples with $z\in M_\tau$ and $(x,y)$ good. On a good segment with opposite endpoint values, \eqref{seg:linear} places $f$ in the middle interval except for length at most $\tau+o(1)$ at either end. The length on which $g<1/2$ is $o(1)$. The excluded pairs contribute $o(1)$ to the total mass. Since $b\ge2^{-p}$ on $M_\tau$, \eqref{seg:gaps} gives
\begin{equation}\label{seg:middle}
 \liminf q_\tau\ge\frac{1-2\tau}{2},\qquad
 \kappa_T\mu(M_\tau)=\int_{M_\tau}\lambda_U\,\myd\mu+O_p(\eps)=q_\tau+o(1).
\end{equation}

\notationanchor{segends}For $i=0,1$ put $E_i=\{x\in U:|f(x)-i|\le\alpha\}$. We have $\mu(E_i)=1/2+o(1)$. Choose $\beta\downarrow0$ slowly enough to absorb the uniform errors in \eqref{seg:linear} and in the length estimate. Set
\begin{align*}
 \Gamma_i&=\{(z,x)\in M_\tau\times E_i:
 d(z,x)\le1-\tau/2,\ \mathcal J_b(z,x)\ge |f(z)-i|-\beta\},\\
 \Gamma&=\Gamma_0\cup\Gamma_1 .
\end{align*}
With the original pointwise values of $f$, every good segment meeting $M_\tau$ has opposite endpoint values up to $\alpha$. Each subsegment is the unique minimizer between its ends, since a second minimizer would give a second minimizing path for the original pair. From $z$ to the endpoint near $i$, both distance and integral of $b$ equal $|f(z)-i|+o(1)$. Thus for the triples counted by $q_\tau$ both $(z,x)$ and $(z,y)$ belong to $\Gamma$. In the following integrals we may form $M_\tau$ and $\Gamma_i$ using a Borel representative of $f$, by the marginal bounds preceding \eqref{seg:both}. Applying \eqref{seg:both} and \eqref{seg:middle} yields
$$
 q_\tau\le\kappa_T\mu^{\otimes2}(\Gamma)\le\kappa_T\mu(M_\tau)=q_\tau+o(1).
$$
The complement of $\Gamma$ in $M_\tau\times U$ therefore has mass $o(1)$ for $\kappa_T\mu^{\otimes2}$. The two lower bounds on $\mathcal J_b$ can be integrated over the full sets $M_\tau\times E_i$ at this cost, since $|f(z)-i|\le1$ there. We obtain
\begin{align*}
 2\kappa_T\int_\Gamma \mathcal J_b\,\myd\mu^{\otimes2}
 &\ge 2\kappa_T\int_{M_\tau}
 \big[\mu(E_0)f(z)+\mu(E_1)(1-f(z))\big]\,\myd\mu(z)-o(1)\\
 &=q_\tau+o(1).
\end{align*}
The sum $f(z)+(1-f(z))=1$ is what determines the coefficient in the asymptotic formula.

Use \eqref{seg:added} with $M'=M_\tau$ and $a=1-\tau/2$, keeping the same integrand $b=\mathbf 1_{V_U}g^p$ on all of $Z$. Multiplying by $\kappa_T$ gives
$$
 \kappa_T/2+q_\tau+o(1)
 \le \kappa_T\mathcal E_U(1+\mu(M_\tau)).
$$
By \eqref{seg:energy} and \eqref{seg:middle},
$$
 \frac{T\eps}{4(1-\eps)}
 \ge\kappa_T(\mathcal E_U-1/2)
 \ge(1-\mathcal E_U)q_\tau+o(1)=q_\tau/2+o(1).
$$
Hence $\liminf T\eps\ge1-2\tau$. Letting $\tau\downarrow0$ proves \eqref{seg:liminf}.

\begin{proof}[Upper bounds in Theorems~\ref{seg:strict} and~\ref{seg:optimal}]
If \eqref{seg:gainformula} failed for every $c_p$, take a counterexample for $c_p=1/j$, $j\ge2$. Then $\eps=1/(j(1+T))$ gives $T\eps\to0$, contrary to \eqref{seg:liminf}. For each $0<\eta<1$ the choice $C=T-1+\eta$ works for all sufficiently large $T$. Otherwise $\eps=(1-\eta)/T$ would contradict the same bound along a sequence $T\to\infty$. The argument works separately at every scale. At $p=1$ use $C=T$.
\end{proof}

\section{Sharpness on collapsed intervals}\label{seg:collapsed}

Every smooth positive density $w$ on $[0,1]$ that is constant near both ends occurs up to a constant factor as a renormalized limit measure $w(s)\,\myd s$ on the interval. To see this, take a smooth nonincreasing $\chi$ on $[0,1]$ equal to one near zero and zero near one, and write $c_\chi=\int_0^1\chi$. On a two-sphere use the rotational metric
$$
 \myd s^2+r_\lambda(s)^2\myd\theta^2,\qquad 0\le s\le1,
$$
with $r_\lambda=\lambda w$ away from the caps. On the left cap of length $a_\lambda=\lambda w(0)/c_\chi$ take $r_\lambda(s)=\int_0^s\chi(t/a_\lambda)\,\myd t$. Use the reflected construction with $w(1)$ on the right. For small $\lambda$ the pieces agree on constant collars and are Euclidean near the poles. The curvature $-r_\lambda''/r_\lambda$ is nonnegative on the caps and equals $-w''/w$ elsewhere. For each fixed $w$ this is a uniform lower bound as $\lambda\downarrow0$. Projection to the interval has distortion at most $\pi\lambda\max w$, and the projected area divided by $2\pi\lambda$ tends weakly to $w(s)\,\myd s$. A unit ball centered above $1/2$ eventually contains the whole surface. Multiplication of the measure by a constant preserves both inequalities.

\begin{proof}[Lower bounds in Theorem~\ref{seg:optimal}]
\notationanchor{segcross}For an admissible $Q$ write $A=\pi_1 Q$ and let $L_Q(s)$ be the product measure of the ordered pairs in $Q$ whose interval contains $s$. Fubini reduces \eqref{oscillation:segment} to
\begin{equation}\label{seg:cross}
 L_Q(s)\le (T/2)D \mu(A) w(s)
\end{equation}
almost everywhere, since the intervals lie in $V$. If the projection has masses $a,b$ on the two sides of $s$, then $L_Q(s)\le2ab\le \mu(A)^2/2$.

\smallskip\noindent\emph{One scale.}
For $T\ge1$ and $0<\delta<1/8$ take $w\ge1$ smooth, symmetric, constant near the ends, nonincreasing on $[0,\delta]$ and equal to one on $[\delta,1-\delta]$, with total mass $T$. This is obtained by adding equal multiples of two reflected cutoffs to the constant one. For $D=1$ we have $\mu(A)\le T$, giving \eqref{seg:cross}.

For $p=1$ take $U=V=[0,1]$. Let $f$ increase linearly from zero to one on a centered interval of width $h<1-2\delta$, staying constant on both sides. The absolute slope $g$ with the larger slope at corners is an upper gradient and $\int g\,\myd\mu=1$. For every $z$, the two constant parts alone give $\int_U|f-f(z)|\,\myd\mu\ge(T-h)/2$. Thus $C\ge T-h$.

For $p>1$ take $U=[0,\delta]\cup[1-\delta,1]$, $V=[0,1]$. Give the end intervals the values zero and one and interpolate linearly on the gap of length $l=1-2\delta$. Then $\mu(U)=T-l$ and $\int_Vg^p\,\myd\mu=l^{1-p}$. The left side of \eqref{oscillation:point} equals $1/2$ for every $z\in U$, giving $C\ge(T-l)l^{p-1}$. Letting $h$ or $\delta$ tend to zero yields the lower bounds $T$ and $T-1$, respectively.

\smallskip\noindent\emph{All scales.}
For $T\ge4$ give the same kind of density total mass $Tl$. When $D\ge l$, $\mu(A)\le Tl$ proves \eqref{seg:cross}. When $D<l$, no pair joins the two end intervals. If $s$ lies in the middle, at least one endpoint of a crossing pair lies in the middle within distance $D$ of $s$. On either side the available middle mass is at most $D$, so $L_Q(s)\le2(Db+aD)=2D\mu(A)$. If $s$ lies in the left end interval, the right endpoint lies in $[s,s+D]$ and cannot be in the right end interval. Its density is at most $w(s)$, giving $L_Q(s)\le2D\mu(A)w(s)$. Reflection treats the other end. These bounds imply \eqref{seg:cross}. The same tests now give $C\ge Tl-h$ for $p=1$ and $C\ge(T-1)l^p$ for $p>1$. The limits prove both lower bounds.
\end{proof}

The examples use surfaces of fixed dimension two. Their curvature lower bounds may depend on the densities, so they leave open the optimal constants under a prescribed common curvature bound at a fixed scale.

\clearpage
\section{The endpoint at all scales}\label{seg:allendpoint}

\notationanchor{segcritical}We now require \eqref{oscillation:segment} for every admissible $Q$ at every scale, with the same $T$. Write
$$
 \mathcal C(T)=\mathsf C_1^{\rm all}(T),\qquad T_0=4-2\sqrt2 .
$$
Equality $\mathcal C(T)=T$ rules out a uniform improvement over the class. It does not require one space to attain the supremum. We call $T$ feasible if some nontrivial Ricci limit with its renormalized measure satisfies this hypothesis. We use the normalization of \cite[(2.3)--(2.5)]{CheegerColdingIII}.

\begin{maintheorem}\label{seg:transition}
The feasible constants are exactly $T\ge T_0$. There is a number $T_{\rm c}$ with
$$
 1.273<T_{\rm c}\le\tfrac32,\qquad
 \begin{cases}
 \mathcal C(T)<T & (T_0\le T<T_{\rm c}),\\
 \mathcal C(T)=T & (T\ge T_{\rm c}).
 \end{cases}
$$
The function $\mathcal C$ is continuous and strictly increasing, $\mathcal C(T_0)=1$, and $\mathcal C(T)/T$ is nondecreasing. Finite real algebraic problems give monotone bounds
$$
 b_n\uparrow T_{\rm c},\qquad
 L_n(T)\uparrow\mathcal C(T),\qquad U_n(T)\downarrow\mathcal C(T)
 \qquad (T_0\le T\le2).
$$
In particular, for algebraic $T$ in the feasible range one can compute $\mathcal C(T)$ to any prescribed positive accuracy.
\end{maintheorem}

Theorem~\ref{seg:algorithm} will give upper bounds converging to $T_{\rm c}$ as well. Theorem~\ref{seg:strict} already gives $\mathsf C_p^{\rm all}(T)<T$ for every feasible $T$ and $1<p<\infty$. In the endpoint problem we first reduce small values of $T$ to a question on weighted intervals. We then allow measurable densities, prove approximation with strict inequalities and obtain finite bounds by discretizing the intervals.

\subsection*{The restriction imposed by a Euclidean tangent}

As in Section~\ref{seg:gain}, a nontrivial Ricci limit satisfies an $\RCD^*(K,N)$ condition with $1<N<\infty$, increasing the dimension bound if necessary. At almost every point the measured tangent is Euclidean of some dimension $k\ge1$, with measure a constant multiple of Lebesgue measure \cite[Corollary~1.2 and Theorem~1.3]{MN}. Rescaling distance and measure preserves the global segment constant.

At such a point pass to the tangent in \eqref{oscillation:segment} with $Q$ the square of the closed ball of radius $R$ about the base point, $V$ the whole space, $D$ bounded above by $2R$ and $b$ a nonnegative continuous compactly supported function of distance to the base point. These balls are closures of their interiors by the geodesic property. The restricted measures and their squares converge since the Euclidean boundary sphere has measure zero. For any converging sequence of pairs of endpoints, minimizing segments parametrized at constant speed on $[0,1]$ converge to the Euclidean segment by compactness and uniqueness. Their lengths converge too. Hence the integrals and their infima converge, also for coalescing endpoints. Coupling the normalized restrictions in a common realization and using bounded convergence gives the Euclidean inequality with $D=2R$.

The constant multiple of Lebesgue measure cancels. Write $y=x+l v$ with $v\in S^{k-1}$. At the point $z=x+sv$ along this segment put $t=l-s$. Since $\myd y=l^{k-1}\myd l\,\myd v$, the left side has density against $b(z)\,\myd z$ given by
$$
 \int_{S^{k-1}}\int_{s,t\ge0}
   \mathbf1_{\{|z-sv|\le R,\ |z+tv|\le R\}}(s+t)^{k-1}\,\myd s\,\myd t\,\myd v .
$$
It is continuous at zero by dominated convergence. Testing with a radial approximate identity at zero gives
$$
 T\ge\frac{k\omega_k}{\omega_k R^{k+1}}
 \int_0^R\int_0^R(s+t)^{k-1}\,\myd s\,\myd t
 =\frac{2^{k+1}-2}{k+1}.
$$
The last quantity is at least two when $k\ge2$. Thus $T<2$ forces the existence of a one-dimensional regular point. By Kitabeppu and Lakzian \cite[Theorem~1.1]{KL} the space is a line, a ray, a compact interval or a circle. Its measure has the form $w(x)\,\myd x$ in arclength, with $w$ positive and continuous in the interior, everywhere on a circle. The density is the exponential of the negative of a $(K,N)$-convex potential, which is continuous on the interior. There are no endpoint atoms.

\section{The segment inequality in mass coordinates}

\notationanchor{segmass}On an interval let $s$ be cumulative mass, defined relative to an interior origin. Then $\myd\mu=\myd s$ and the arclength element is $\lambda(s)\,\myd s$, where $\lambda(s)=1/w(x(s))$. For an interior cut $c$ and positive masses $\ell,r$ with $[c-\ell,c+r]$ in the mass interval, put
$$
 \begin{aligned}
 F_c(u,v)&=\int_{c-u}^{c+v}\lambda(s)\,\myd s,\\
 A_c(\ell,r,D)&=\big|\{(u,v)\in[0,\ell]\times[0,r]\mid F_c(u,v)\le D\}\big| .
 \end{aligned}
$$
Here $|\cdot|$ denotes planar area. The global segment inequality is equivalent on an interval to
\begin{equation}\label{seg:area}
 4\lambda(c) A_c(\ell,r,D)\le T D(\ell+r)
 \qquad(D>0)
\end{equation}
for every such cut and rectangle.

Indeed, by \eqref{seg:cross} one needs to bound the mass of ordered pairs crossing a cut. If the two sides of the projection have masses $\ell,r$, the crossing mass is at most $2A_c(\ell,r,D)$. To see this, first move the available endpoints on one side into the interval of the same mass next to the cut, then do the same on the other side. Neither step decreases the integral of $\mathbf1_{\{F_c\le D\}}$, which is nonincreasing in each variable. This proves sufficiency, with zero crossing mass if one side is empty.

Conversely, take all pairs in the two indicated intervals on opposite sides of $c$ at distance at most $D$, together with their reverses. This is a compact symmetric set equal to the closure of its interior, since moving both endpoints toward the cut decreases any positive distance. The supremal distance is at most $D$ and the projection has mass at most $\ell+r$. The ordered crossing mass of this fixed set is continuous in the cut, since only pairs with an endpoint in the intervening interval can change their status. Evaluating \eqref{seg:cross} at $c$ by continuity gives \eqref{seg:area}. The same necessity holds on any closed arc of length at most half the circumference of a circle, since only a null set of endpoint pairs can be antipodal. Rectangles reaching an endpoint can also be obtained by monotone limits from the interior.

\subsection*{A criterion with both lower limits positive}

\notationanchor{segcorner}Fix $c,D$ and let $m=TD/(4\lambda(c))$. Then \eqref{seg:area} for every rectangle is equivalent to
\begin{equation}\label{seg:corner}
 \big|\{(u,v)\mid u,v\ge m,\ F_c(u,v)\le D\}\big|\le m^2 ,
\end{equation}
where the variables range over the available masses on their respective sides. If one side of a rectangle has length at most $m$, \eqref{seg:area} is automatic. Otherwise the two strips $u<m$ or $v<m$ have combined area $m(\ell+r)-m^2$, proving sufficiency. For necessity restrict first to finite closed ranges. If the set in \eqref{seg:corner} has positive area, take $\ell,r$ to be its largest first and second coordinates. By monotonicity the two strips in this rectangle lie in $\{F_c\le D\}$. Subtract their area in \eqref{seg:area} and exhaust the mass ranges. This argument uses only continuity and monotonicity of the primitives, so it also applies to nonnegative integrable densities with an assigned positive prefactor at the cut.

For $\lambda=1$ on the line, \eqref{seg:corner} becomes $(D-2m)_+^2/2\le m^2$, equivalent to $T\ge T_0$. The same lower bound is necessary on any interval with positive continuous interior density. Indeed, on the square $\ell=r=h$ take $D=\sqrt2 h\lambda(c)$. As $h\downarrow0$ the ratio $4\lambda(c)A_c/(D(\ell+r))$ tends to $T_0$ by rescaling to the unit square. This and the Euclidean tangent argument prove necessity on Ricci limits. The uniform line gives feasibility for every $T\ge T_0$.

\section{Choosing a base point on an interval or a circle}

\notationanchor{segmidratio}For $T\ge T_0$ let $M(T)$ be the supremum of
\begin{equation}\label{seg:midratio}
 P(\lambda)=\frac{2a\lambda(0)}{\int_{-a}^a\lambda(s)\,\myd s}
\end{equation}
over positive continuous densities on compact mass intervals $[-a,a]$ satisfying \eqref{seg:area}. The uniform interval and the full rectangle at zero give $1\le M(T)\le T$. In any arclength interval $[x,y]$ inheriting \eqref{seg:area}, truncate both sides of an interior cut $c$ to the smaller of their two masses. The definition then gives, in arclength coordinates,
\begin{equation}\label{seg:cutmedian}
 2\min\{\mu([x,c]),\mu([c,y])\}\le M(T)(y-x)w(c).
\end{equation}
Use interior approximations if a density degenerates at an endpoint.

On a line, ray or interval take $z\in U$ bisecting $\mu|_U$ in the order of position. Compactness and absence of atoms allow either endpoint of a median gap. Bound $|f(x)-f(z)|$ by the integral of $g$ on the joining segment and interchange the integrations. For arclength-almost every $c$ the coefficient is the smaller of the masses of $U$ on the two sides. The interval spanned by $U$ lies in $V$ and has length $D_U$, so \eqref{seg:cutmedian} proves \eqref{oscillation:point} with $p=1$ and $C=M(T)$.

If some point of a circle is missed by the union of all minimizing arcs joining pairs in $U$, cut the circle there. The span of $U$ in the cut circle has length less than half the circumference, since otherwise a minimizing arc between its extremes would pass through the cut. The interval proof applies. In the remaining case $V$ is the whole circle. We may assume $\int g\,\myd\mu<\infty$. Since $w$ has a positive minimum, $f$ is absolutely continuous with $|f'|\le g$ almost everywhere. Choose a median of the values of $f$ on $U$ in the compact set $f(U)$, say $f(z)$.

Consider a component arc of $\{f>t\}$ for $t>f(z)$ or of $\{f<t\}$ for $t<f(z)$. Write $c_1,c_2$ for its endpoints and $h$ for the mass of $U$ inside it. The complementary arc contains at least $h$ mass of $U$. Discard arcs with $h=0$. For $0<q<h$ start at $c_1$ in the two directions and stop on each side when the accumulated mass of $U$ first reaches $q$. Both stopping points lie in $U$ by compactness and absence of atoms. The arc between them through $c_1$ has length nondecreasing in $q$. While its length is at most $D_U$, \eqref{seg:cutmedian} gives $2q\le M(T)D_U w(c_1)$. Once its length exceeds $D_U$, the other arc has length at most $D_U$ and \eqref{seg:cutmedian} gives $2(h-q)\le M(T)D_U w(c_2)$. Let $q_*$ be the supremum of the first range, with $q_*=0$ if it is empty. Letting $q$ approach $q_*$ from below in the first inequality and from above in the second gives
$$
 2h\le M(T)D_U\big(w(c_1)+w(c_2)\big).
$$
When one range is empty its limiting left side is zero. This argument allows jumps of the stopping points across gaps in $U$. For almost every level no endpoint is counted twice, since the values at local extrema form a countable set by a countable basis of arcs. Sum over the component arcs and integrate in $t$. The layer cake formula on the left and the one-dimensional coarea formula on the right yield
$$
 2\int_U |f-f(z)|\,\myd\mu\le M(T)D_U\int |f'|\,\myd\mu
 \le M(T)D_U\int_Vg\,\myd\mu .
$$
Thus $\mathcal C(T)\le M(T)$ for $T_0\le T<2$.

\section{Measurable densities and the least feasible constant}

\notationanchor{segrelax}Rescale the mass interval to $[-1,1]$ and the total length to two. Both rescalings preserve \eqref{seg:area} and \eqref{seg:midratio}. Allow a nonnegative locally bounded measurable function $\lambda$ on $(-1,1)$ and an independently assigned midpoint value $z\ge0$. Define $Z(T)$ as the supremum of $z$ subject to
\begin{equation}\label{seg:relax}
 \begin{gathered}
 \int_{-1}^1\lambda(s)\,\myd s\le2,\qquad
 \text{\eqref{seg:area} for all tests at almost every cut},\\
 4zA_0(\ell,r,D)\le TD(\ell+r)\qquad(0<\ell,r\le1,\ D>0).
 \end{gathered}
\end{equation}
Only the prefactor in the midpoint test uses $z$. All lengths use $\lambda$. We can include the endpoints by monotone convergence. The full square with $D=2$ gives $z\le T$, and the normalization gives $M(T)\le Z(T)$.

\notationanchor{segenvelope}Let $H$ be the upper semicontinuous function
$$
 H(c)=\lim_{\delta\downarrow0}\mathop{\rm ess\,sup}_{|s-c|<\delta}\lambda(s),
$$
raising $H(0)$ to $\max\{H(0),z\}$. Then $\lambda\le H$ almost everywhere. At every cut \eqref{seg:area} holds with prefactor $H(c)$ and lengths computed using $\lambda$. Indeed, take good cuts tending to $c$ whose values tend to the essential upper limit. On an interior rectangle the primitives converge uniformly as the cut moves. Enlarge $D$ by any positive amount before passing to the limit, then decrease it to $D$. The extra test at zero gives the assertion there.

At a Lebesgue point of $\lambda$, $F_c(hu,hv)/h$ converges uniformly on the unit square to $\lambda(c)(u+v)$. When $\lambda(c)>0$, testing at $\ell=r=h$, $D=\sqrt2 h\lambda(c)$ gives $T_0H(c)\le T\lambda(c)$. When $\lambda(c)=0$, use any fixed $D/h>0$ and let this ratio tend to zero. In particular, for $T=T_0$ we have $H=\lambda$ almost everywhere.

\subsection*{Convexity at equality}

We show that $H$ is convex when $T=T_0$. Otherwise it exceeds some chord at an interior point. Add to the chord a small strictly concave quadratic vanishing at its ends, then translate the resulting polynomial upward until it majorizes $H$ with equality at some interior point. In coordinates centered there we have
$$
 H(s)\le A+Bs-Cs^2,\qquad H(0)=A>0,\qquad C>0
$$
locally. Within this neighborhood replacing $H$ by the polynomial in the length integrals can only decrease the area in \eqref{seg:corner}.

Take $m>0$ so small that $[-4m,4m]$ lies in this neighborhood and the polynomial is positive there. Put $D=4Am/T_0$. Set $u=m+x$, $v=m+y$ for $x,y\ge0$, and put $d=x+y$, $t=(y-x)/d$. For the affine part alone the length is
$$
 A(2m+d)+\tfrac12 Bt d(2m+d).
$$
For $|t|\le1$ this expression and the polynomial length are strictly increasing for $0\le d\le3m$, and each takes the value $D$ at a unique point in that interval. For the affine part the two roots at $t$ and $-t$ have sum at least $2\sqrt2 m$. Indeed the root for the positive perturbation is smaller, so the sum of the perturbations at the two roots is nonpositive. Adding the equations proves the bound. Including $-Cs^2$ strictly increases both roots. If $d(t)$ is the new root, the corner area is at least
$$
 \frac14\int_0^1\big(d(t)^2+d(-t)^2\big)\,\myd t>m^2
$$
by the Jacobian $d/2$ and the bound on their sum. This contradicts \eqref{seg:corner}. Thus $z\le H(0)\le\frac12\int_{-1}^1H\le1$ in the original coordinates. The uniform density gives $Z(T_0)=1$.

\section{Approximation with a strict segment inequality}

\begin{lem}\label{seg:margin}
Let $T>T_0$. Suppose a density on a compact mass interval satisfies \eqref{seg:area} at a specified family of cuts for all tests there. Assume that the density and every prescribed prefactor lie in $[b,B]$, with $0<b\le B<\infty$. They can be approximated uniformly by positive densities and prefactors satisfying all these tests with a constant strictly less than $T$.
\end{lem}

\begin{proof}
For positive integers $q$ set $\eps_q=e^{-q^2}$ and apply the map $a\mapsto a+\eps_q a^{-q}$ to both the density and the prefactors. Suppose that for infinitely many $q$ the supremal test quotient is at least $T$. Choose a test with quotient at least $T-\eps_q B^{-q-1}$. Let $a$ be its original prefactor, $\rho=\eps_q a^{-q-1}$, and use $D/(a(1+\rho))$ as the unit of mass. Denote the rescaled rectangle by $[0,\ell]\times[0,r]$ and write $h$ for the old density in these coordinates divided by $a$. Write $F,J$ for the integrals from $-u$ to $v$ of $h,h^{-q}$ respectively, with the cut at zero. The new length divided by $D$ is $G=(F+\rho J)/(1+\rho)$. With areas restricted to the rectangle,
$$
 \frac{4|\{G\le1\}|}{\ell+r}\ge T-\rho,\qquad
 \frac{4|\{F\le s\}|}{\ell+r}\le Ts\quad(s>0).
$$
The old and new normalized densities are uniformly bounded above and away from zero. The first area is bounded by both $\ell r$ and a fixed constant, so both side lengths are bounded above and away from zero.

Pass to a subsequence along which $\ell,r$ converge to $\ell_*,r_*$ and $F$ converges uniformly to $F_*$, extending each one-sided primitive linearly with the same slope bounds if needed. The limit is the sum of two increasing functions with positive lower and finite upper slope bounds. Since $G-F$ tends uniformly to zero and level sets have zero area, on the limit rectangle
$$
 |\{F_*\le1\}|=T(\ell_*+r_*)/4,\qquad
 |\{F_*\le s\}|\le Ts(\ell_*+r_*)/4 .
$$
At the upper right corner $F_*>1$. Otherwise decreasing the threshold to $1-\delta$ removes at most $O(\delta^2)$ area by the lower slope bound, contradicting the second inequality. Since the uniform model has best constant $T_0<T$, there is an interior point with $F_*<1$ and $u+v>1$. Moving toward the upper right corner gives an interior point with $F_*=1$ and $u+v>1$.

Choose a fixed small rectangle around this point where $u+v>1+2\kappa$ for some $\kappa>0$, with $F_*$ strictly below one on the bottom edge and strictly above one on the top. For $F\le1$ there, Jensen's inequality yields
$$
 J\ge (u+v)^{q+1}/F^q\ge(1+2\kappa)^{q+1}.
$$
Let $\eta_q=\rho(1+\kappa)^q\to0$. For large $q$ the strip $1-\eta_q<F\le1$ inside this rectangle has area at least a fixed positive multiple of $\eta_q$ by uniform convergence and the upper slope bound. Throughout this strip $G>1$. But $\{G\le1\}\subset\{F\le1+\rho\}$, whose area is bounded by $T(1+\rho)(\ell+r)/4$. The loss contradicts the lower bound for $|\{G\le1\}|$ since $\eta_q/\rho\to\infty$.
\end{proof}

\subsection*{Smoothing and the midpoint value}

Let $T>T_0$ and take a feasible pair in \eqref{seg:relax}. We produce smooth positive densities, constant near the ends, with segment constant strictly less than $T$ and midpoint ratios at least $z-o(1)$. Restrict first to $[-a,a]$ with $a<1$ close to one. Replace both $\lambda$ and $z$ by their maxima with a small positive constant. Lengths increase, and at any cut where the prefactor increases comparison with the constant density gives \eqref{seg:area} with $T_0$. The added integral can be made arbitrarily small. By Lemma~\ref{seg:margin} we may now assume that $b\le\lambda,z\le B$ and that the tests hold almost everywhere and at the assigned midpoint with some $T'<T$.

\notationanchor{segsmooth}Work on a fixed slightly smaller symmetric interval. Let $\nu_h$ be the dilation by $h$ of a fixed smooth probability density supported on $[-1,1]$. For $q>1$ put
$$
 g_h(c)=\left(\int\lambda(c+y)^q\,\myd\nu_h(y)\right)^{1/q}.
$$
In a given rectangle let $E$ consist of the points whose lengths for $g_h$ are at most $D$. For each $(u,v)\in E$, Minkowski's integral inequality gives $\|F_{c+y}(u,v)\|_{L^q(\nu_h)}\le D$. Under the probability law $\myd\mathbb P(y)=\lambda(c+y)^q g_h(c)^{-q}\,\myd\nu_h(y)$ this gives
$$
 \mathbb P\left(F_{c+y}(u,v)>(1+\delta)D\frac{\lambda(c+y)}{g_h(c)}\right)
 \le(1+\delta)^{-q}.
$$
Integrate over $E$ and use \eqref{seg:area} at the translated cut with the threshold in this probability. The factor $\lambda(c+y)$ cancels, giving
$$
 4g_h(c)|E|\le \frac{(1+\delta)T'}{1-(1+\delta)^{-q}}D(\ell+r).
$$
First choose $\delta>0$ small and then fix $q$ large so that the coefficient is strictly below $T$. As $h\downarrow0$ we have $g_h\to\lambda$ in $L^1$ by convergence at Lebesgue points and boundedness.

To retain the assigned midpoint value set
$$
 G_h(c)=\max\{g_h(c),z(1+|c|/h)^{-\beta}\}.
$$
For any fixed $\beta>0$ the integral added tends to zero. Where the first term dominates, lengths only increase. Where the second dominates, $|c|\le h(B/b)^{1/\beta}$. Hence for all sufficiently small $h$, translations both by $y$ and back to the midpoint stay inside the original interval for every test on the smaller one.

Suppose the second term attains the maximum at $c$ and fix $K>0$. If $D\le K(h+|c|)$, each segment of $G_h$-length at most $D$ crossing $c$ lies within mass distance $D/b$ of $c$. Along it $G_h$ is at least $G_h(c)(1+K/b)^{-\beta}$. The uniform model then gives the constant $T_0(1+K/b)^\beta$. For $D>K(h+|c|)$ and such a segment, the inequality $g_h\ge\int\lambda(\,\cdot+y)\,\myd\nu_h(y)$ implies
$$
 F_0(u,v)\le \int F_{c+y}(u,v)\,\myd\nu_h(y)+2B(h+|c|)
 \le (1+2B/K)D .
$$
Use the original midpoint test with this threshold and $G_h(c)\le z$ to obtain the constant $(1+2B/K)T'$. Taking $K$ sufficiently large and then $\beta>0$ sufficiently small makes both constants strictly less than $T$.

The positive continuous function $G_h$ admits uniform smooth approximations constant near both ends, by first flattening it on small end intervals and then mollifying its constant extension. A relative change bounded by $\delta<1$ increases the test constant by at most a factor $(1+\delta)/(1-\delta)$ by comparison of prefactors and lengths. Hence the approximations retain a strict margin. Let the errors and the losses in mass from the two restrictions tend to zero. Since the original integral is at most two and $G_h(0)\ge z$ for the modified value, the resulting ratios are at least the original $z-o(1)$, as claimed.

\subsection*{Realization and monotonicity}

For each smooth approximation use arclength $x$ and the density $w(x)=1/\lambda(s(x))$. This is smooth, positive and constant near both ends. Rescaling the interval to unit length, the construction in Section~\ref{seg:collapsed} realizes its measure up to a constant factor as a Ricci limit measure. Both inequalities are invariant under these rescalings. Test on the whole interval with a function rising linearly from zero to one on a shrinking interval about the mass midpoint and constant elsewhere. Use the absolute slope as upper gradient, with the larger slope at the corners. In the original coordinates each plateau has mass tending to $a$, the integral of the upper gradient tends to $1/\lambda(0)$ and the diameter is $\int_{-a}^a\lambda$. For every base point the two plateaus contribute at least their smaller mass to the unnormalized oscillation integral. Thus $C\ge P(\lambda)$.

It follows, using the uniform interval at $T_0$, that
$$
 Z(T)\le\mathcal C(T)\le T\quad(T\ge T_0),\qquad
 \mathcal C(T)=M(T)=Z(T)\quad(T_0\le T<2).
$$
For $T'\ge T$ multiply only the assigned value $z$ in \eqref{seg:relax} by $T'/T$. This proves that $Z(T)/T$ is nondecreasing. In particular equality $Z(T)=T$ propagates to every larger parameter.

\section{Finite bounds for the midpoint problem}\label{seg:grids}

For $T_0\le T\le2$ we give finite problems converging to $Z(T)$ from above and below. The same construction gives extremizers in \eqref{seg:relax} and locates the least parameter with equality. We use two estimates, proved in the next two sections,
\begin{equation}\label{seg:bounds}
 Z(T)<T\quad(T_0\le T\le1.273),\qquad Z(3/2)=3/2 .
\end{equation}
Only the second is needed for nonemptiness of the finite problems with the constraint $z=T$.

\subsection*{Upper bounds}

\notationanchor{seggrid}For $n\ge1$ take $h=2^{-n}$ and the grid $[-1,1]\cap h\mathbb Z$. Assign a length $v_I\ge0$ to each closed cell $I$ between consecutive grid points, with $\sum_Iv_I\le2$. Use a separate variable $0\le z\le T$. For an interval $J$ with grid endpoints write $v(J)$ for the sum of the lengths of its full cells. Use every cell $I=[a,b]$ as a test position with prefactor $w_I=v_I/h$, and include the additional position $[0,0]$ with $w_{[0,0]}=z$.

For positive multiples $\ell,r,D$ of $h$ with $a-\ell\ge-1$, $b+r\le1$ and $D\le3$, put
$$
 N_I(\ell,r,D)=
 \#\left\{(i,j)\in\mathbb Z_{>0}^2\ \middle|\
 \begin{gathered}
 ih\le\ell,\quad jh\le r,\\
 v([a-ih,b+jh])<D
 \end{gathered}\right\}.
$$
At each position impose the conditions
\begin{equation}\label{seg:gridtests}
 4w_I h^2 N_I(\ell,r,D)\le TD(\ell+r),\qquad
 w_I\min\{1+a,1-b\}\le T .
\end{equation}
Impose the second even when no positive rectangle is available. Strict inequality in the count makes the feasible set closed, since each pair counted at a limit is eventually counted along the sequence. In fact the set is a finite union of compact polyhedra. For each possible pair either count it or impose $v([a-ih,b+jh])\ge D$. Counting extra pairs can only tighten the first constraint.

Every pair in \eqref{seg:relax} gives a feasible assignment by $v_I=\int_I\lambda$. For every cut in $I$, a counted pair gives an entire $h$ by $h$ rectangle with upper right corner $(ih,jh)$ inside $\{F_c\le D\}$. Average \eqref{seg:area} over $I$, testing the midpoint separately. This gives the first constraint. For the second take equal masses $\min\{1+a,1-b\}$ on the two sides and $D=2$.

\notationanchor{segfinite}Let $u_n(T)$ be the maximum of $z$ for the finite problem, and let $a_n$ be the minimum of $T\in[T_0,2]$ when we impose $z=T$. Set
$$
 U_n(T)=\min_{1\le j\le n}u_j(T),\qquad b_n=\max_{1\le j\le n}a_j .
$$
These values require only finitely many linear programs. By the preceding comparison and closedness, $U_n(T)\ge Z(T)$, and $b_n\le T$ whenever $Z(T)=T$. In particular the second assertion of \eqref{seg:bounds} ensures the existence of $a_n$.

\subsection*{Limits of grid solutions}

Consider any sequence of feasible assignments with $n\to\infty$, $T_n\to T$ and $z_n\to z$. Take the step density $v_I/h$ on each cell interior and set it to zero at grid points. These densities are uniformly bounded on each compact subinterval of $(-1,1)$ by \eqref{seg:gridtests}. Their primitives vanishing at zero converge along a subsequence locally uniformly to a nondecreasing locally Lipschitz function. Its derivative $\lambda$ is nonnegative with integral at most two by exhaustion. Length can be lost at the ends.

Fix an interior cut $c$, a rectangle with $c-\ell>-1$, $c+r<1$ and $0<D<3$. Take $\delta>0$ with $D+\delta<3$. In \eqref{seg:gridtests} round $\ell,r,D+\delta$ upward to multiples of $h$. For all positions sufficiently close to $c$ and all large $n$, every small rectangle meeting $\{F_c\le D\}$ within the original rectangle is counted. Indeed its two outer endpoints differ from those of a qualifying segment by at most the distance of the position from $c$ plus $2h$. Uniform continuity of the limit primitive on a compact interior interval and uniform convergence there give an error less than $\delta$ in the outer length. Thus
$$
 4w_I A_c(\ell,r,D)
 \le T_n(D+\delta+h)(\ell+r+2h).
$$
Average over a fixed small neighborhood of $c$ and pass to the limit using convergence of primitives. Shrink the neighborhood at a Lebesgue point of $\lambda$ and let $\delta\downarrow0$. This proves \eqref{seg:area} for every test at each such point. At $c=0$ the singleton test gives the same conclusion with prefactor $z$. The extra range up to three permits this argument even if $\{F_c=2\}$ has positive area. Since the total length is at most two, the case $D=2$ implies all larger thresholds. Hence the limit is feasible in \eqref{seg:relax}.

Applying this result to maximizing assignments at fixed $T$ shows that every subsequential limit of $u_n(T)$ is at most $Z(T)$ and is attained by a feasible pair. The reverse bound holds at every level. Thus
\begin{equation}\label{seg:extreme}
 U_n(T)\downarrow Z(T),\qquad
 Z(T)=\max\{z\mid (\lambda,z)\text{ satisfies \eqref{seg:relax}}\}.
\end{equation}
If $z=T$, the total length must be two by the full midpoint square with threshold decreasing to the total length.

\subsection*{Lower bounds}

\notationanchor{seglower}Enumerate positive rational values at all nodes of each dyadic grid and interpolate linearly. Order the data by the grid level plus the largest numerator or denominator in reduced form, breaking ties lexicographically. For each candidate replace the length density on every cell by the smaller endpoint value and the prefactor for every cut in the cell by the larger one. Test both adjacent cells at a shared endpoint. If \eqref{seg:area} holds for these choices at all cuts and all rectangles, keep the original interpolant's ratio \eqref{seg:midratio}. Shortening lengths and increasing prefactors makes the tests stronger, so each retained ratio is at most $Z(T)$. Let $L_n(T)$ be the maximum of one and all ratios retained among the first $n$ candidates.

To decide the tests, take a continuous piecewise affine primitive of the lower step density. Divide each rectangle according to the cells containing $c-u$ and $c+v$. On a resulting block of side lengths $\alpha,\beta$ with coordinates $x,y$ from its lower left corner the length constraint is $Ax+By\le H_*$ for $A,B>0$. Its area is
$$
 \frac{(H_*)_+^2-(H_*-A\alpha)_+^2-(H_*-B\beta)_+^2
       +(H_*-A\alpha-B\beta)_+^2}{2AB}.
$$
This follows by subtracting two triangles from the first quadrant triangle and adding back their overlap. The block endpoints involve only finitely many maxima and minima of affine expressions, with empty blocks omitted. Summing areas and quantifying over $c,\ell,r,D$ gives a finite formula over the real closed field of real numbers. Quantifier elimination decides it for algebraic $T$.

For $T>T_0$ the smooth approximations with a strict margin can be rescaled to $[-1,1]$. Both conservative step choices and the linear interpolants approximate each fixed smooth positive density uniformly by taking a fine grid and nearby rational values. The relative error estimate in the smoothing argument therefore guarantees acceptance with ratios arbitrarily close to that of the smooth density. Thus $L_n(T)\uparrow Z(T)$. At $T_0$ this follows directly from $Z(T_0)=1$.

\subsection*{The transition and continuity}

Take a convergent subsequence of minimizers' parameters $a_n$ with limit $T_*$. The compactness argument gives $Z(T_*)=T_*$, since their midpoint assignments equal their parameters. We have $T_*\le\lim b_n$, while $b_n\le T_*$ for every $n$. Hence $T_{\rm c}=\lim b_n=T_*$ is the least parameter of equality. The monotonicity of $Z(T)/T$ gives equality for all larger parameters, and \eqref{seg:bounds} places $T_{\rm c}$ in $(1.273,3/2]$.

For $T_j\to T$ in $[T_0,2]$ compactness at each fixed grid level gives $\limsup_j Z(T_j)\le u_n(T)$. Taking the infimum over $n$ gives upper semicontinuity. Each smooth approximation for $T>T_0$ is feasible at a strictly smaller parameter, giving left continuity. Monotonicity supplies right continuity, including at $T_0$. Also $Z(T)/T$ is positive and nondecreasing, so $Z$ is strictly increasing.

For $T<2$ the interval and circle argument already gave $\mathcal C(T)=Z(T)$. For $T\ge3/2$ this follows from $Z(T)=T$ and $Z(T)\le\mathcal C(T)\le T$. Thus the two finite bounds converge to $\mathcal C(T)$ throughout $[T_0,2]$. At any feasible algebraic input below $3/2$ stop when their difference is less than the prescribed accuracy. For larger inputs the value is $T$. It remains to establish \eqref{seg:bounds}.

\section{The lower bound for the transition value}\label{seg:criticalLower}

We prove $Z(T)<T$ for $T_0\le T\le1.273$ by comparing a hypothetical extremizer with powers near both endpoints. At the midpoint equality would force many pairs of endpoints to be almost the full length of the interval apart. Tests with cuts near the endpoints rule this out.

\subsection*{Tests for power functions}

\notationanchor{segpower}Put $M_*=1000$. For $\lambda(s)=s^\gamma$ on the positive half-line set $t=1/(1+\gamma)$. Put $B_*=19/8$, $E_*=15/8$, $a=\log B_*$, $b=\log(B_*/E_*)$ and $c=\log2$. For the estimate when $t\ge0.01$ we use the function
$$
 H_{\rm pow}(t)=\int_0^a e^{-tx}\,\myd x
              -\frac1{1+t}\int_0^b e^{-t(x+c)}\,\myd x .
$$
We claim that for each $0<t\le0.501$ there is a rectangle at the cut $1$, with both endpoints in $[e^{-M_*t},e^{M_*t}]$, and a $D>0$ such that
\begin{equation}\label{seg:powers}
 \frac{4A_1(\ell,r,D)}{D(\ell+r)}>1.2734 .
\end{equation}
Here $\lambda(1)=1$ and the length primitive is $ts^{1/t}$.

For $0<t\le0.01$ take endpoints $a_*=e^{-M_*t}$ and $2^t$, with $D=2t$. The whole rectangle is allowed and the quotient equals
$$
 2\frac{1-2^{-t}}t\,\frac{1-a_*}{1-a_*/2^t}
 \ge\frac{2\log2\,(1-0.005\log2)}{1+(\log2)/M_*}>1.38.
$$
Indeed $1-e^{-u}\ge u-u^2/2$ for $u\ge0$ and $a_* /(1-a_*)\le 1/(M_*t)$.

For $0.01\le t\le0.501$ take $D=E_*t$ and start with endpoints $0,B_*^t$. The rectangle has area $B_*^t-1$. Writing $x,y$ for the two endpoint coordinates of a pair, the allowed pairs satisfy $y^{1/t}-x^{1/t}\le E_*$. The area excluded is
$$
 \int_0^{(B_*-E_*)^t}\big[B_*^t-(E_*+x^{1/t})^t\big]\,\myd x
 \le (B_*-E_*)^t\frac{B_*^t-E_*^t}{1+t},
$$
by the chord bound for the concave function $(E_*+v)^t$ on $[0,B_*-E_*]$. Thus the quotient is at least $4H_{\rm pow}(t)/E_*$, as follows by writing the divided differences of exponentials as integrals.

On $[0,0.501]$ differentiation under the integrals gives
$$
 H_{\rm pow}''(t)
 \le\frac{a^3}3-b e^{-0.501(b+c)}
 \left(\frac{c^2}{1.501}+\frac{2c}{1.501^2}+\frac2{1.501^3}\right)<-0.010.
$$
By concavity it suffices to use the endpoint bounds
$$
 \frac{4H_{\rm pow}(0)}{E_*}>1.3410,\qquad
 \frac{4H_{\rm pow}(0.501)}{E_*}>1.27359 .
$$
Moving the left endpoint to $e^{-M_*t}$ removes area at most $e^{-M_*t}(B_*^t-1)$. Even keeping the old denominator the loss is at most $4a e^{-10}/E_*<0.00009$, proving \eqref{seg:powers}.

All decimal inequalities here follow by bounding $\log u$ by the first twenty terms of $2\sum_{j\ge0}v^{2j+1}/(2j+1)$, $v=(u-1)/(u+1)$, with remainder between zero and $2v^{41}/(41(1-v^2))$. For exponentials on $[-1,0]$ use the Taylor polynomials of degrees $17$ and $16$ at zero as lower and upper bounds. For $e^{-10}$ take the tenth power of the bound for $e^{-1}$.

\subsection*{Comparison at a maximum}

Suppose $Z(T)=T$ for $T_0\le T\le1.273$. Take a maximizer in \eqref{seg:relax} with $z=T$. Its total length is exactly two by testing all pairs across the midpoint. Translate the mass interval to $[0,2]$ and set $F(s)=\int_0^s\lambda\,\myd u$. Use the upper semicontinuous envelope $H$ with midpoint value raised to at least $z$ as above. Thus \eqref{seg:area} holds at each interior cut with prefactor $H$ and lengths computed using $\lambda$, and $\lambda\le H$ almost everywhere.

\notationanchor{segbarrier}Let $a_0=1/0.501-1<1$, $L=3/2$ and, for $0<s<L$, put
$$
 P_\eta(s)=s^{a_0}\big(1-(s/L)^\eta\big)^{-1/\eta^2},
 \qquad \gamma_\eta(s)=\frac{sP_\eta'(s)}{P_\eta(s)}
      =a_0+\frac{(s/L)^\eta}{\eta(1-(s/L)^\eta)}.
$$
For sufficiently small $\eta>0$, write $\gamma=\gamma_\eta(s)$ and $t=1/(1+\gamma)\le0.501$. Uniformly in $s$ we have
\begin{equation}\label{seg:powercompare}
 se^v<L,\qquad
 \frac{P_\eta(se^v)}{P_\eta(s)}
       \le e^{\gamma v+C_{M_*}\eta}\qquad (|v|\le M_*t).
\end{equation}
Indeed the derivative with respect to $\log s$ satisfies
$$
 \dot\gamma_\eta=\eta(\gamma_\eta-a_0)+\eta^2(\gamma_\eta-a_0)^2,\qquad
 0\le-\frac{\myd}{\myd\log s}\frac1{\gamma_\eta}
          \le\frac{\eta}{\gamma_\eta}+\eta^2 .
$$
To the right, $1/\gamma_\eta$ remains at least $(1-M_*(\eta+\eta^2))/\gamma$, so the interval cannot reach $L$. To the left $\gamma_\eta$ only decreases. Hence $\gamma_\eta\le 2\gamma$ throughout for small $\eta$, and the derivative formula gives $|\gamma_\eta(se^v)-\gamma|\le C_{M_*}\eta\gamma$. Integration gives \eqref{seg:powercompare}.

For $0<\delta<1$ maximize $H/P_\eta$ on $[\delta,L)$. A maximum exists since this quotient is positive at one and tends to zero at $L$. At a maximum point $s$, if $s\ge e^{M_*}\delta$, the interval $s[e^{-M_*t},e^{M_*t}]$ lies in $[\delta,L)$. Maximality and \eqref{seg:powercompare} give
$$
 \lambda(u)\le H(u)\le H(s)(u/s)^\gamma e^{C_{M_*}\eta}
$$
almost everywhere there. Multiply the endpoint coordinates of the test in \eqref{seg:powers} by $s$ and its length bound by $sH(s)e^{C_{M_*}\eta}$. Every allowed pair stays allowed. The area acquires a factor at least $s^2$ and the sum of side lengths a factor $s$. Applying \eqref{seg:area} at $s$ gives $T>1.2734 e^{-C_{M_*}\eta}$. Fixing $\eta$ so small that the right side exceeds $1.273$ yields a contradiction.

Thus $s<e^{M_*}\delta$. For small $\delta$ take masses $s$ on both sides of this cut. The whole rectangle is allowed at $D=F(2s)+\eps$ for every $\eps>0$. Letting $\eps\downarrow0$ in \eqref{seg:area} gives
$$
 T F(2s)\ge2s H(s)\ge 2s P_\eta(s)\frac{H(1)}{P_\eta(1)}
                      \ge c s^{1+a_0}.
$$
Taking $\delta=h/(2e^{M_*})$ gives $F(h)\ge c' h^{1+a_0}$ for all small $h>0$. Reflection gives the same lower bound for $2-F(2-h)$.

Finally at the midpoint take both masses equal to one and $D=2-h$. For an excluded pair $(x,y)$ we have $F(x)+2-F(y)<h$. The endpoint bounds imply that the excluded area is $O(h^{2/(1+a_0)})=o(h)$. But \eqref{seg:area} with $z=T$ bounds the allowed area by $1-h/2$. This contradiction proves the strict lower bound for $T_{\rm c}$.

\section{An interval giving equality at three halves}\label{seg:criticalUpper}

\notationanchor{segmodel}On $[-3/2,3/2]$ take the mass measure $\myd s$ and the length density
$$
 \lambda_*(s)=\min\{1,3/2-|s|\}.
$$
The interval has mass three, length two and midpoint density one. We verify \eqref{seg:area} with $T=3/2$ at every interior cut.

If $|c|\le1/2$, the density on each side of $c$ is one for an initial mass $A$ or $B$ and then decreases linearly to zero over a unit of mass. Interchange the sides so that $A\ge B$ and note that $A+B=1$. If $|c|>1/2$, use $\lambda_*(c)$ as the unit of mass and $\lambda_*(c)^2$ as the unit of length. The new density is $\lambda_*/\lambda_*(c)$ at corresponding points. Truncating it from above at one leaves its value at the cut unchanged and can only increase the area of allowed pairs. This gives the same description with $B=0$ and $A=2|c|/\lambda_*(c)\ge1$.

Write $L(u),R(v)$ for the lengths traversed from the cut through masses $u,v$ on the respective sides. In these units set $m=3D/8$. By \eqref{seg:corner} it suffices to show
$$
 \mathscr A=\big|\{(u,v)\in[m,A+1]\times[m,B+1]\mid L(u)+R(v)\le D\}\big|
      \le m^2 .
$$
\notationanchor{segcornerarea}Put $\alpha=A+1-m$, $\beta=B+1-m$ and $E=A+B+1-8m/3$. If $\beta\le0$ the area is zero, so assume $\beta>0$. Define
$$
 \psi(x)=\begin{cases} x^2/2&0\le x\le1,\\x-1/2&x\ge1,\end{cases}
 \qquad G(t)=\psi^{-1}(\max\{t,0\}).
$$
\notationanchor{segexcluded}Measuring mass from the outer endpoints gives $x=A+1-u$, $y=B+1-v$, and $L(u)=A+1/2-\psi(x)$ with the analogous formula for $R(v)$. Hence
$$
 \begin{aligned}
 \mathscr A&=\alpha\beta-\mathscr Q,\\
 \mathscr Q&=\big|\{(x,y)\in[0,\alpha]\times[0,\beta]\mid
                                  \psi(x)+\psi(y)\le E\}\big|.
 \end{aligned}
$$
The boundary level has area zero. If $E\le0$, then $m\ge3/4$. When $A+B=1$ this gives $\alpha\beta\le(3/2-m)^2\le m^2$. When $B=0$ we have $\alpha\le5m/3$, so $\alpha\beta\le(5m/3)(1-m)\le m^2$.

\subsection*{Reduction to a one-variable integral}

Consider first $B=0$, $A\ge1$. For $m\le3/10$ we have $D\le4/5$, so only the flat part of the longer side is needed. On the shorter side $R(v)=v-v^2/2\ge v/2$. Thus $v\ge10m/3$ contributes no area. Substituting $v=mt$ and using $m\le3/10$ gives
$$
 \begin{aligned}
 \mathscr A&\le\int_m^1(5m/3-v+v^2/2)_+\,\myd v\\
 &\le m^2\int_1^{10/3}(5/3-t+3t^2/20)\,\myd t
   =\frac{343}{540}m^2 .
 \end{aligned}
$$
The quadratic in the last integral is nonnegative. If $m>3/10$, then $\alpha\ge1$ and $E<\psi(\alpha)$, giving
\begin{equation}\label{seg:slice}
 \mathscr Q=\int_0^\beta G(E-\psi(y))\,\myd y .
\end{equation}
At fixed $m$, increasing $A$ increases $\alpha$ and $E$ by the same amount and leaves $\beta=1-m$ fixed. On $0<E\le\psi(\beta)$ the excluded region is a quarter disk, so $\mathscr Q=\pi E/2$. On $E\ge\psi(\beta)$ the arguments of $G$ in \eqref{seg:slice} are nonnegative and every secant slope of $G$ there is at least one. Thus for $E>0$ the increase in $\mathscr Q$ is at least $\beta$ times the increase in $E$. Thus the allowed area $\mathscr A$ is nonincreasing in the plateau width $A$ on this range. By continuity and the case $E\le0$, it remains to treat $A=1$.

Now assume $A+B=1$ and $E>0$. Fix $m$ and vary $d=A-B\in[0,1]$. If $E>\psi(\alpha)$ and $\mathscr A>0$, put $h(t)=G(E-\psi(t))$. Computing the change of area along the two moving edges gives
$$
 2\frac{\myd\mathscr A}{\myd d}
      =\beta-h(\alpha)-\alpha+h(\beta)\ge0.
$$
Indeed, positivity gives $\alpha>h(\beta)$. Where $t\ge h(t)>0$, convexity of $\psi$ gives $h'(t)=-\psi'(t)/\psi'(h(t))\le-1$. Thus $t+h(t)$ is nonincreasing from $\max\{\beta,h(\beta)\}$ to $\alpha$. At the left endpoint its value is $\beta+h(\beta)$ since $h(h(\beta))=\beta$. This proves the sign. We may therefore increase $d$ until $E=\psi(\alpha)$ or $d=1$. In the latter case $A=1$, $B=0$ and $E\ge\psi(\alpha)$ imply $m\le3/10$, already treated.

\notationanchor{segshort}It remains to prove the estimate when $A+B=1$ and $0<E\le\psi(\alpha)$. Put $b=3/4+3E/8$. Since $m=3(2-E)/8$, $\alpha=b+d/2$ and $\beta=b-d/2$, we need
\begin{equation}\label{seg:remainingarea}
 \mathscr Q=\int_0^\beta G(E-\psi(y))\,\myd y
          \ge\alpha\beta-m^2=\frac{9E}8-\frac{d^2}4 .
\end{equation}

\subsection*{The integral bound}

Put $v=\sqrt{2E}$. If $E\le\psi(\beta)$, then $\alpha\ge\beta\ge v$ since $\psi(x)\le x^2/2$. The quarter disk gives $\mathscr Q\ge\pi E/2>9E/8$. If $\beta\ge1$ and $E\ge1$, integration up to one gives $\mathscr Q\ge E+1/3\ge9E/8$ since $E\le2$. For $\beta\ge1$ and $1/2\le E\le1$ use $G(z)\ge\sqrt{2z}$ for $z\ge0$ to get
$$
 \mathscr Q\ge\int_0^1\sqrt{v^2-y^2}\,\myd y
            \ge v-\frac1{3v}\ge\frac{9v^2}{16}.
$$
The middle bound follows from $\sqrt{1-u}\ge1-u$ on $[0,1]$. The difference in the last inequality is concave in $v$ on $[1,\sqrt2]$ and positive at both endpoints.

\notationanchor{segintegral}We are left with $\beta<\min\{1,v\}$. For $b-1/2\le t\le\min\{1,v\}$ define
$$
 P_E(t)=\int_0^tG(E-y^2/2)\,\myd y+(b-t)^2-\frac{9E}8.
$$
Then \eqref{seg:remainingarea} is $P_E(\beta)\ge0$. The estimates just obtained for the integral give nonnegativity at the right endpoint. If the minimum occurs at $t=b-1/2$, then $P_E'(t)\ge0$ implies $G(E-t^2/2)\ge1$. The integral uses only the linear part of $G$, so substituting $t=1/4+3E/8$ gives
$$
 6P_E(t)=-t^3+16t^2-19t+6>0.
$$
The polynomial is convex on $[0,1]$ and its tangent at $5/8$ is bounded below there by $17/256$.

At an interior minimum $q=2(b-t)=G(E-t^2/2)$ satisfies $0<q<1$ and $2E=t^2+q^2$. Hence $r=t/q\ge1/(4q)+3q/16\ge7/16$. Integrating the circular arc yields
$$
 \frac{P_E(t)}E+\frac98
 \ge\frac{\displaystyle\int_0^t\sqrt{2E-y^2}\,\myd y+q^2/4}{E}
 =\arctan r+\frac{r+1/2}{1+r^2}>\frac98 .
$$
Indeed the derivative of the last function is $(2-r)/(1+r^2)^2$. Its limit at infinity is $\pi/2$ and its value at $7/16$ exceeds $9/8$ by $\arctan r\ge r-r^3/3$. This proves \eqref{seg:remainingarea} and completes the area estimate.

\subsection*{The limiting ratio}

Remove mass $\eps\in(0,1)$ at each end of the original interval. At each retained cut the domain in \eqref{seg:corner} can only shrink, so the same inequality holds. The truncated density is continuous and bounded below by $\eps$. The remaining mass is $3-2\eps$ and the length is $2-\eps^2$. After linear normalization the midpoint gives
$$
 Z(3/2)\ge\frac{3-2\eps}{2-\eps^2}\longrightarrow\frac32.
$$
Thus $Z(3/2)=3/2$. By the comparison of $Z(T)/T$ at different parameters and the realization by smooth approximations, $\mathcal C(T)=T$ for all $T\ge3/2$. This proves \eqref{seg:bounds} and completes the proof of Theorem~\ref{seg:transition}.

\section{Computing the transition constant from both sides}

The lower bounds $b_n$ in Theorem~\ref{seg:transition} come from relaxing the area inequalities on a grid. For upper bounds we need to satisfy them at every cut and on every scale.

\begin{maintheorem}\label{seg:algorithm}
\notationanchor{algaseq}There is a nonincreasing sequence of rational numbers $d_n$, each computable by finitely many real algebraic tests, such that
$$
 b_n\le T_{\rm c}\le d_n,\qquad d_n-b_n\longrightarrow0 .
$$
Hence $T_{\rm c}$ can be computed to any prescribed positive rational error.
\end{maintheorem}

\subsection*{Two area inequalities}

\notationanchor{algatests}Write $f$ for the length density $\lambda$ in mass coordinates on $[-1,1]$. We use $F_c,A_c$ as in \eqref{seg:area}, computed with the density under discussion. For a nonnegative integrable $f$ let $\mathcal S(f)$ be the least constant $P$ (possibly infinite) for which
\begin{equation}\label{seg:allcuts}
 4 f(c) A_c(\ell,r,D)\le P D(\ell+r)
\end{equation}
\notationanchor{algaquant}at almost every $c$ simultaneously for all $0<\ell\le1+c$, $0<r\le1-c$ and $D>0$. Multiplication of $f$ by a positive constant leaves $\mathcal S(f)$ unchanged. \notationanchor{algamargin}With $\int_{-1}^1 f=2$, denote by $\mathcal M(\delta)$ the condition
\begin{equation}\label{seg:midarea}
 4 A_0(\ell,r,D)\le D_\delta(\ell+r),\qquad
 D_\delta=D-\delta\min\{D,2-D\},\quad 0<D\le2
\end{equation}
for all $0<\ell,r\le1$. Here $0\le\delta<1$. If $\mathcal S(f)\le P<\infty$, the full rectangle with $D=2$ gives $(1-c^2)f(c)\le P$ almost everywhere, so a locally bounded representative exists. By the characterization \eqref{seg:relax}, if $\mathcal S(f)\le P$ and $\mathcal M(0)$ holds, we can assign the value $P$ at the midpoint in \eqref{seg:allcuts}, so $T_{\rm c}\le P$ for $T_0\le P\le2$. Conversely the compactness argument for $b_n$ gives such a density for $P=T_{\rm c}$. Its total length, initially at most two, must be two by testing the full square at any positive $D$ at least the total length.

Fix $T_{\rm c}<T<2$ and choose
$$
 T_{\rm c}<P_1<P_2<P_3<T .
$$
We will construct a continuous $f$, positive in the interior, with $\mathcal S(f)<T$, $f(0)>T_0$ and $\mathcal M(\delta)$ for some $\delta>0$. Near the two ends $f$ will be an exact power of the distance in mass coordinates from that end. The powers will allow a finite verification even for $D$ arbitrarily close to two.

\subsection*{The midpoint and the two ends}

\notationanchor{algaend}Start with the density at $T_{\rm c}$. Let $H_i(s)$ be the length of the interval of mass $s$ from end $i$, numbered from left to right, and put
$$
 X_i(h)=\max\{s\in[0,1]\mid H_i(s)\le h\}.
$$
At $D=2-h$, $0<h<2$, the full square in \eqref{seg:midarea} omits area at least $h/2$. With $x=1-u$, $y=1-v$, every omitted pair satisfies $H_1(x)+H_2(y)<h$. Consequently
\begin{equation}\label{seg:initialends}
 X_1(h)X_2(h)\ge h/2,\qquad H_i(s)\le2s\quad(0\le s\le1),
\end{equation}
since each $X_i(h)\le1$. In the coordinate $s$ from either end, the full rectangle with sides $s,s$ and $D$ decreasing to $H_i(2s)$ gives $2sf(s)\le T_{\rm c}H_i(2s)$ for almost every $s\le1/2$. In the original coordinate $c$, taking both full sides and $D=2$ gives $f(c)\le T_{\rm c}/(1-c^2)$ almost everywhere. Together with \eqref{seg:initialends} these estimates give global essential boundedness. We choose a representative satisfying the bounds everywhere in the interior by setting it to zero on the exceptional null set. Near the midpoint $f\le8/5$ almost everywhere since $T_{\rm c}\le3/2$. The two intervals of masses $s$ and $s/2$ on opposite sides of zero have combined length at least $4s/3$ by $\mathcal M(0)$ applied to the full rectangle at any positive threshold at least that length. Thus each interval of sufficiently small mass $s$ starting at zero has length at least $a s$ with $a=1/2$.

Multiply $f$ on $|c|\le r_0$ by $1+\eps$ and denote the length increase by $2\alpha$. Next multiply by
$$
 p(c)=\min\{1,((1-|c|)/r_e)^\eta\}.
$$
Together these changes increase $\mathcal S$ by at most a factor
$$
 (1+\eps)(1-\sigma)^{-2}\sigma^{-\eta},\qquad 0<\sigma<1 .
$$
Indeed the first change increases lengths. For the second, shrink $u,v$ by a factor $1-\sigma$ about the cut. On the shortened interval the multiplier is at least $\sigma^\eta p(c)$, and the corresponding set of pairs has area $(1-\sigma)^2$ times the original area. This proves the bound using \eqref{seg:allcuts} at length $D/(\sigma^\eta p(c))$. Choose $\eps,\sigma$ small, then $\eta>0$ small, so the new constant is less than $P_1$. Take $r_0$ so small that $0<\alpha<a\eps/16$ and then $r_e$ so small that the length loss is less than $\alpha$. The total length is now $2(1+\alpha')$ with $\alpha/2\le\alpha'\le\alpha$.

After normalization to length two, $\mathcal M(\delta)$ holds for
$$
 0<\delta<\min\{1/2,\ a\eps/4-\alpha,\ \alpha/2\}.
$$
Indeed by \eqref{seg:corner} it suffices, for $u,v\ge D_\delta/4$, to show that new length at most $D$ implies old length at most $D_\delta$. If $D\le8r_0$, a segment of this length cannot reach either endpoint modification. To ensure this, first fix a small mass on either side of zero with positive length and take $8r_0(1+\alpha)$ below both lengths. Each side of the segment includes mass at least $D/8$ in the central band. Thus the old length is at most $(1+\alpha')D-a\eps D/4$. If $D\ge8r_0$, the segment contains the entire central band. Its complement has old length at least its modified length before normalization, hence at least $(1+\alpha')(2-D)$. Both bounds give the claim.

Use $H_i,X_i$ from now on for the modified density and superscript $o$ for the original one. For some $\xi>0$ and all sufficiently small $s,h>0$ we have
\begin{equation}\label{seg:endgain}
 H_i(s)\le C s^{1+\eta},\qquad X_1(h)X_2(h)\ge c_{\rm end} h^{1-\xi}.
\end{equation}
In fact $H_i(s)\le Cs^\eta H_i^o(s)$ near each end. Thus \eqref{seg:initialends} gives the first estimate and $X_i(h)\ge c_{\rm end}h^{1/(1+\eta)}$. Choose $0<\theta<1-1/(1+\eta)$ and $0<\zeta<\theta\eta$. Then
$$
 X_i(h)\ge\min\{X_i^o(h^{1-\zeta}),h^\theta\}
$$
by evaluating $H_i$ at the minimum. When both minima take the first value use \eqref{seg:initialends}. Otherwise use the bound $c_{\rm end}h^{1/(1+\eta)}$ at the other end. In each case the resulting exponent is less than one.

\subsection*{Stability of the midpoint inequality}

We record three consequences of \eqref{seg:midarea} for subsequent changes of the density. Throughout we normalize to length two. Uniform convergence of primitives to the primitive of a density satisfying $\mathcal M(\delta)$ gives $\mathcal M(\delta/2)$ on every fixed compact subinterval of $0<D<2$ for all sufficiently close approximations. Indeed the limiting test can use $D+o(1)$ in place of $D$, uniformly in the rectangle. Near zero the same conclusion holds if the approximating density dominates $1-o(1)$ times the original one in a fixed neighborhood of zero of positive length on both sides. All sufficiently short segments through zero then stay there, and one can use $D(1+o(1))$.

Near two, it suffices that $X_1(h)X_2(h)/h\to\infty$ whenever $h\downarrow0$ along the approximations. Indeed put $h=2-D$. In the square $u,v\ge D_{\delta/2}/4$ of \eqref{seg:corner} the omitted area is at least
$$
 \prod_{i=1}^2\min\{1/2,X_i(h/4)\}\ge X_1(h/4)X_2(h/4)/4 .
$$
This exceeds the required area $1-D_{\delta/2}/2$ for small $h$. The test at $D=2$ holds automatically.

\section{Power densities and bounds at the ends}

\notationanchor{algapower}For $b\ge0$ use the locally integrable density $f(s)=s^b$ on the positive half-line and put
$$
 J(b)=\sup_{0<\ell\le1,\ r,D>0}\frac{4 A_1(\ell,r,D)}{D(\ell+r)} .
$$
Scaling any positive cut to one gives the same supremum. This ratio is at most $4/D$ since $A_1\le\ell r$ and $\ell\le1$. As $J(b)\ge T_0$ by small rectangles, it suffices to use $D\le4$. The density on the right is at least one, so we may truncate $r$ at four. Truncating $\ell$ at $1-\sigma$ costs at most a fraction $\sigma$ of the area because the set of admissible pairs is decreasing in each variable. On $[\sigma,5]$ nearby powers are uniformly close in relative error. Comparing lengths in both directions, using the unrestricted supremum for the comparison power, and then sending $\sigma$ to zero proves continuity of $J$.

For any bounded density under consideration let $f^*(s)$ be the limit of the essential suprema on shrinking neighborhoods of $s$ in the end coordinate. This upper semicontinuous function may be used as the prefactor at every interior cut in \eqref{seg:allcuts}, keeping $f$ in the integrals. Indeed approximate by good cuts attaining the value in the limit, first shortening the rectangle slightly and enlarging $D$, then restoring the rectangle and decreasing the threshold to $D$. The integral errors tend uniformly to zero by continuity of the primitive.

We first arrange, keeping \eqref{seg:endgain} and $\mathcal M(\delta)$ with possibly smaller positive constants, that $\mathcal S(f)\le P_2$ and
\begin{equation}\label{seg:endlower}
 H_i(s)\ge c_{\rm end}s^B\qquad (0<s<s_0)
\end{equation}
for some finite $B$. There are two cases.

\subsection*{Arbitrarily large powers with $J(b)\le P_2$}

Choose such a $b>\eta$ with $(1+b)^{-1}+(1+\eta)^{-1}<1$. Suppress the end index. Take $0<r_1<r_2<R<1$ with $H(r_1)<H(r_2)<H(R)$, possible by continuity and the positive length on this side of the midpoint. For small $\lambda_{\rm aux}>0$ set $Q(s)=\lambda_{\rm aux}s^{1+b}/(1+b)$ and minimize $H-Q$ over $[r_1,R]$ at $R_0$. Then $R_0<r_2$ by the strict gap between $H(r_1)$ and $H(r_2)$. On $[0,R_0]$ replace $f$ by $\max\{f,Q'\}$. Do this at both ends in disjoint intervals.

At unchanged cuts lengths only increase. At a cut where the new factor is $Q'$, segments ending within $[0,R]$ have length at least their length for $Q'$. Up to $R_0$ this is pointwise, and beyond it we have
$$
 H(s)-H(R_0)\ge Q(s)-Q(R_0)\qquad(R_0\le s\le R).
$$
If some admissible segment goes beyond $R$, then $D\ge H(R)-H(r_2)>0$ and the ratio is at most $4\lambda_{\rm aux}/(H(R)-H(r_2))$, which tends to zero. This proves the required bound on $\mathcal S$.

The new primitive at the end is at least $Q(s)$ up to $r_1$ before normalization, and the increase is at most $Q(s)$ everywhere on that side. This gives \eqref{seg:endlower}, retains the first estimate of \eqref{seg:endgain} and yields
$$
 X_i^{\rm new}(h)\ge
 \min\{X_i(h/2),c_{\rm end}h^{1/(1+b)}\}
$$
with $c_{\rm end}>0$ independent of small $\lambda_{\rm aux}$. If either minimum takes the second value, the other end has the uniform lower bound $c_{\rm end} h^{1/(1+\eta)}$. Our choice of $b$ gives the product estimate of \eqref{seg:endgain} uniformly, also after normalization. The changes before normalization are confined to fixed end intervals disjoint from a neighborhood of the midpoint. Their integrals tend to zero, so midpoint stability applies. Fix a sufficiently small $\lambda_{\rm aux}$.

\subsection*{All sufficiently large powers have $J(b)>P_2$}

In this case the current density already satisfies, at each end,
\begin{equation}\label{seg:endgrowth}
 H(S)\le C(S/s)^{1+b_0}H(s)\qquad(0<s<S\le1/2)
\end{equation}
for some large $b_0$, and we will prove \eqref{seg:endlower} as well. The key is that the tests witnessing $J(b)>P_2$ can be localized uniformly as $b$ grows.

Put $t_b=(1+b)^{-1}$ and write $D=t_b E$ at cut one. An admissible right endpoint is at most $(1+E)^{t_b}$. The test ratio is therefore at most
$$
 4\,\frac{(1+E)^{t_b}-1}{t_b E}
 \le 8\,\frac{\sqrt{1+E}-1}{E}\qquad (t_b\le1/2)
$$
by convexity in $t_b$. Hence a ratio above $P_2$ forces $E\le C_0$. Trimming unused right endpoints gives $r\le C_1 t_b$. Now truncate $\ell$ at $M t_b$. If $\ell>M t_b$, the area retains at least a fraction $M t_b/\ell$ by monotonicity, so the ratio retains at least a fraction $(1+C_1/M)^{-1}$. Fix $M$ large enough that the resulting ratio exceeds $(P_1+P_2)/2$. Increase $b_0\ge1$ so that $M t_b\le1/2$ and $J(b)>P_2$ for $b\ge b_0$. Thus for every such $b$ a test with ratio greater than $(P_1+P_2)/2$ lies wholly in
$$
 [\exp(-Kt_b),\exp(Kt_b)]
$$
for a fixed $K$.

For $0<L<2$ and a small parameter $\nu_*>0$ put
$$
 W(s)=s^{b_0}(1-(s/L)^{\nu_*})^{-1/\nu_*^2},\qquad
 b(s)=\frac{\myd\log W}{\myd\log s}
      =b_0+\frac{(s/L)^{\nu_*}}{\nu_*(1-(s/L)^{\nu_*})}
 \quad(0<s<L).
$$
If $|v|\le K/(1+b(s))$, then
\begin{equation}\label{seg:barrierpower}
 se^v<L,\qquad W(se^v)/W(s)\le\exp\big(b(s)v+C_K\nu_*\big).
\end{equation}
Indeed $\myd b/\myd\log s=\nu_*(b-b_0)+\nu_*^2(b-b_0)^2$. To the right the decrease in $1/b$ is at most $(\nu_*/b(s)+\nu_*^2)K/(1+b(s))$. Thus $1/b$ stays positive, precluding the point $L$, and $b$ increases by at most a factor $1+O_K(\nu_*)$. To the left $b$ does not increase, so the derivative formula directly bounds its change by $O_K(\nu_*)b(s)$. Integrating the logarithmic slope proves \eqref{seg:barrierpower}.

Maximize $f^*/W$ on $[\rho,L)$, $0<\rho<L$. The maximum exists by boundedness of $f^*$ and divergence of $W$ at $L$. If positive, a maximizing point $w$ must satisfy $w<e^K\rho$. Otherwise the localized test for $b(w)$ scaled by $w$ lies in $[\rho,L)$, where
$$
 f(wu)\le f^*(w)u^{b(w)}e^{C_K\nu_*}\qquad\text{a.e.}
$$
by \eqref{seg:barrierpower} and maximality. Scaling both sides of the rectangle by $w$ and its length threshold by $wf^*(w)e^{C_K\nu_*}$ keeps every scaled admissible pair. The test at $w$ with prefactor $f^*(w)$ forces
$$
 P_1\ge e^{-C_K\nu_*}(P_1+P_2)/2 ,
$$
which contradicts a sufficiently small fixed choice of $\nu_*$. Here $\mathcal S(f)\le P_1$ because no changes were made in this case.

For $2e^K\rho\le1$ the full rectangle at $w$ of sides $w,w$ gives $wf^*(w)\le P_1H(2w)$. Hence for each fixed $0<q<1$,
$$
 f^*(u)\le C_q H(2e^K\rho)\rho^{-1-b_0}u^{b_0}
 \qquad(\rho\le u\le qL).
$$
This follows by comparing $W(u)$ and $W(w)$ and holds also for a zero maximum. Put $\rho=s/(2e^K)$ and first fix $qL<1$ with $H(qL)>0$. Integrating from $\rho$ to $qL$ and adding $H(\rho)\le H(s)$ gives \eqref{seg:endlower} with $B=1+b_0$. Taking $L=2S$ and $q=1/2$ in the same calculation gives \eqref{seg:endgrowth}.

\section{Choosing the two powers at a common length scale}

We now have $\mathcal S(f)\le P_2$, $\mathcal M(\delta)$ for some $\delta>0$, and both \eqref{seg:endgain} and \eqref{seg:endlower}. The exponents at the two ends must be chosen together to preserve the midpoint test near total length two.

\subsection*{Limits of the inverse functions}

\notationanchor{algainverse}For $t>0$ let $Y_{i,n}(t)=-n^{-1}\log X_i(e^{-nt})$. The functions are nondecreasing and locally uniformly bounded. By monotone selection take a common subsequence converging at continuity points of nondecreasing limits $Y_i$. With right continuous representatives the bounds on $H_i,X_i$ give
$$
 t/B\le Y_i(t)\le t/(1+\eta),\qquad
 Y_1(t)+Y_2(t)\le(1-\xi)t .
$$
By monotonicity $\int_0^1(Y_1^\prime+Y_2^\prime)\,\myd t\le (Y_1+Y_2)(1-)-(Y_1+Y_2)(0+)\le1-\xi$, allowing for singular parts. Choose a common differentiability point $t$ there with
\begin{equation}\label{seg:twoderivs}
 y_i=Y_i(t)>0,\qquad \beta_i=Y_i'(t)\ge0,\qquad \beta_1+\beta_2<1 .
\end{equation}
In the second case of the preceding section, \eqref{seg:endgrowth} gives $\beta_i\ge1/(1+b_0)$. Indeed apply it to $S=X_i(e^{-nt_1})$, $s=X_i(e^{-nt_2})$ for continuity points $0<t_1<t_2$, using $H_i(X_i(h))=h$ for small $h$. Taking logarithms and dividing by $n$ gives the asserted slope bound in the limit.

We claim that
\begin{equation}\label{seg:tangentpower}
 J(1/\beta_i-1)\le P_2\qquad\text{if }\beta_i>0 .
\end{equation}
Omit the index $i$ and set $b=1/\beta-1>0$. Along a further sequence $\rho\downarrow0$, $n\to\infty$, $n\rho\to\infty$ we have
\begin{equation}\label{seg:inversewindow}
 -n^{-1}\log H(e^{-nx})
   =t+(x-y)/\beta+o(\rho)\qquad (|x-y|\le2\rho)
\end{equation}
uniformly. To see this fix $C>3/\beta$. On $[t-C\rho,t+C\rho]$ choose a finite mesh of continuity points of $Y$ of spacing $o(\rho)$, extending slightly past both ends. Differentiability at $t$ and convergence for sufficiently large $n$ give
$$
 Y_n(v)=y+\beta(v-t)+o(\rho)
$$
on the mesh, hence throughout by monotonicity. For $x>Y_n(v)$ we have $H(e^{-nx})\le e^{-nv}$, and for $x<Y_n(v)$ we have $H(e^{-nx})>e^{-nv}$. Bracketing $t+(x-y)/\beta$ by values of $v$ differing from it by more than the uniform error divided by $\beta$ but still by $o(\rho)$ proves \eqref{seg:inversewindow}. This works also when $H$ has constant subintervals.

For $|x-y|\le\rho$, use $sf^*(s)\le P_2H(2s)$ at $s=e^{-nx}$ in \eqref{seg:inversewindow}. Since $\log(2)/n=o(\rho)$,
$$
 n^{-1}\log f^*(e^{-nx})\le -t+y-b(x-y)+o(\rho),
$$
with $\log0=-\infty$. On the other hand
$$
 H(e^{-ny})-H(e^{-n(y+\rho/4)})=\exp\{-n(t+o(\rho))\}.
$$
Indeed the second term divided by the first tends to zero by \eqref{seg:inversewindow}. Dividing by the interval length shows that for some $x\in[y,y+\rho/4]$ we have $n^{-1}\log f^*(e^{-nx})\ge-t+y+o(\rho)$.

Take $\omega\downarrow0$ sufficiently slowly that the two errors are $o(\omega\rho)$ and put
$$
 V(e^{-nx})=\exp\{-n[t-y+b(x-y)-\omega(x-y)^2/\rho]\}.
$$
At the point of the last lower bound, $n^{-1}\log(f^*/V)$ is at least $-\omega\rho/16+o(\omega\rho)$, whereas for $\rho/2\le |x-y|\le\rho$ it is at most $-\omega\rho/4+o(\omega\rho)$. A maximizer $s=e^{-nx_*}$ of $f^*/V$ on $|x-y|\le\rho$ thus has $|x_*-y|<\rho/2$. For any compact subinterval of $0<u<\infty$ we obtain uniformly
$$
 \log\frac{V(su)}{V(s)}
 =b\log u-\frac{2\omega(x_*-y)}{\rho}\log u
        +\frac{\omega(\log u)^2}{n\rho}
 =b\log u+o(1).
$$
Here $n\rho\to\infty$ ensures that $su$ remains in the maximizing interval. Hence $f(su)\le f^*(s)u^b(1+o(1))$ almost everywhere there. Scale any fixed test for the power $b$ with left endpoint positive by $s$, as in the proof of \eqref{seg:endgrowth}. Its ratio is at most $P_2(1+o(1))$. First let $n\to\infty$ and then approximate a zero left endpoint from inside. This proves \eqref{seg:tangentpower}.

\subsection*{Joining the powers to the density}

\notationanchor{algasplice}If $\beta_i=0$, the second case was excluded by \eqref{seg:endgrowth}, so arbitrarily large $b$ have $J(b)\le P_2$. Combining this fact with \eqref{seg:twoderivs}, \eqref{seg:tangentpower} and continuity of $J$, choose rational $p_i>1$ such that
\begin{equation}\label{seg:powerchoice}
 D_i=1/p_i>\beta_i,\qquad D_1+D_2<1,\qquad J(p_i-1)<P_3 .
\end{equation}
Choose $k_i>p_i$ with $k_i\beta_i<1$ and $1<\kappa_i<k_i/p_i$. Take $\rho\downarrow0$ so that $t\pm k_i\rho$ are continuity points of $Y_i$. By differentiability and the common subsequence convergence we can choose $n$ with $n\rho\to\infty$ such that simultaneously
\begin{equation}\label{seg:joinbracket}
 \begin{aligned}
 H_i(e^{-n(y_i+\rho)})&\le e^{-n(t+k_i\rho)},\\
 H_i(e^{-n(y_i-\rho)})&\ge e^{-n(t-k_i\rho)} .
 \end{aligned}
\end{equation}
Indeed $Y_{i,n}(t+k_i\rho)<y_i+\rho$ and $Y_{i,n}(t-k_i\rho)>y_i-\rho$, including when $\beta_i=0$.

Put
$$
 Q_i(s)=e^{-nt}(s/e^{-ny_i})^{p_i},\qquad U_i=e^{-n(y_i-\kappa_i\rho)}.
$$
Let $R_i$ minimize $H_i-Q_i$ on $[0,U_i]$. At $s=e^{-n(y_i+\rho)}$ the difference is at most $-Q_i(s)/2$ for large $n$, by \eqref{seg:joinbracket}. On $[e^{-n(y_i-\rho)},U_i]$ it is positive because $k_i>p_i\kappa_i$. Thus
$$
 2^{-1/p_i}e^{-n(y_i+\rho)}\le R_i\le e^{-n(y_i-\rho)},\qquad
 R_i/U_i\longrightarrow0 .
$$
On each $[0,R_i]$ in the end coordinate replace $f$ by $Q_i'$. At cuts outside the two replacement intervals no distance from the cut decreases. For a point at $s\le R_i$ the change in length to the cut is precisely
$$
 H_i(s)-Q_i(s)-[H_i(R_i)-Q_i(R_i)]\ge0.
$$
For a cut $c<R_i$ measured from end $i$, segments staying within $[0,U_i]$ have length at least the model length for $Q_i'$. For the portion beyond $R_i$ this is the minimizing property again. If some admissible segment crosses $U_i$, then $D\ge Q_i(U_i)-Q_i(R_i)$. Since $\ell\le c$ in this orientation, the ratio is at most
$$
 \frac{4p_i Q_i(R_i)}{Q_i(U_i)-Q_i(R_i)}\longrightarrow0.
$$
This proves $\mathcal S<P_3$ for the modified density by \eqref{seg:powerchoice}.

\subsection*{The midpoint inequality across the two changes}

The increase in total length at each end is at most $Q_i(R_i)=\exp(-nt+o(n))$, which also bounds the change of its primitive on $[0,1]$ since $H_i(R_i)\le Q_i(R_i)$. Let $\widetilde X_i$ denote the new inverses before normalization. Fix $0<\tau<t-y_1-y_2$. If $h\ge e^{-n(t-\tau)}$, then $\widetilde X_i(h)\ge X_i(h/2)$ for large $n$. For $0<h\le e^{-n(t-\tau)}$, the exact powers give
$$
 \begin{aligned}
 \widetilde X_i(h)&\ge\min\{R_i,e^{-ny_i}(he^{nt})^{D_i}\}\\
   &\ge 2^{-1/p_i}e^{-n(y_i+\rho)}\min\{1,(he^{nt})^{D_i}\}.
 \end{aligned}
$$
After multiplication and division by $h$, the lower bound on $(0,e^{-nt}]$ is smallest at $e^{-nt}$ by $D_1+D_2<1$. On $[e^{-nt},e^{-n(t-\tau)}]$ it is smallest at the right endpoint. Throughout both intervals the quotient is therefore at least
$$
 \tfrac14\exp\{n(t-\tau-y_1-y_2-2\rho)\}\longrightarrow\infty .
$$
With \eqref{seg:endgain} on the remaining range, this proves divergence of the quotient whenever $n\to\infty$ and $h\downarrow0$. Normalizing changes the argument of each inverse by a common factor tending to one. The density near the midpoint was unchanged before normalization. By midpoint stability fix one sufficiently late modification retaining $\mathcal M(\delta)$ for some $\delta>0$.

\section{Continuous approximation preserving the two powers}

Choose $0<a<1/10$ such that both ends have exact power densities up to mass $4a$. At distance at least $a$ from both ends replace $f$ by $\max\{f,b\}$ for a small $b>0$ below both power minima on $[a,4a]$. At unchanged cuts lengths only increase. At a cut raised to $b$, if all admissible segments stay in the modified region, comparison with the constant $b$ gives the bound $T_0$. Otherwise some admissible segment crosses an entire interval $[a,2a]$ in an end coordinate, so $D$ has a fixed positive lower bound and the ratio is $O(b)$. As $b\downarrow0$ the increase in length tends to zero. The fixed powers imply $X_1(h)X_2(h)/h\to\infty$ uniformly by \eqref{seg:powerchoice}, and near the midpoint the normalized density dominates $(1-o(1))f$. Midpoint stability therefore gives, after fixing the change and renormalizing,
$$
 \mathcal S(f)<P_3,\quad \mathcal M(\delta)\ \text{for some }\delta>0,\quad
 f\le B,\quad f\ge b>0\ \text{on }[-1+a,1-a],
$$
with adjusted constants.

\subsection*{Smoothing the interior}

\notationanchor{algasmoothed}Use the same dilated smooth probability kernels $\nu_h$ as before, with $h<a/4$, and take a large finite $q$. At distance at least $a$ from both ends define
$$
 g_h(c)=\left(\int f(c+y)^q\,\myd\nu_h(y)\right)^{1/q}.
$$
Take $w_h=g_h$ at distance at least $2a$ from both ends and $w_h=f$ at distance at most $a$ from either end. Interpolate in between with a continuous cutoff. The resulting continuous $w_h$ converges in $L^1$ to $f$ for fixed $q$. On the two end intervals of mass $3a$, $w_h/f\to1$ uniformly, extending the ratio by one at the ends. This follows from the exact powers there and uniform convergence of the averages away from the endpoints.

For cuts at distance at least $3a/2$ from both ends fix $d>0$ so small that $D\le d$ forces all admissible segments to stay at distance at least $5a/4$ from the ends, by the uniform positive lower bound there. Shorten the sides of the rectangle accordingly, losing no admissible pairs. On this region $w_h/g_h=1+o(1)$ uniformly. For the test using $g_h$ let $E$ be the set of admissible pairs. Minkowski's integral inequality gives
$$
 \|F_{c+y}(u,v)\|_{L^q(\nu_h)}\le D \qquad ((u,v)\in E),
$$
where $F$ uses $f$. Under the probability $\myd\mathbb P=f(c+y)^q\,\myd\nu_h(y)/g_h(c)^q$, each pair in $E$ satisfies
$$
 \mathbb P\left(F_{c+y}(u,v)>(1+\eps)D f(c+y)/g_h(c)\right)
 \le(1+\eps)^{-q}.
$$
Integrate over $E$ and apply \eqref{seg:allcuts} to almost every translated cut at the displayed threshold. This gives
$$
 4 g_h(c)|E|\le\frac{(1+\eps)P_3}{1-(1+\eps)^{-q}}D(\ell+r).
$$
First take $\eps$ small and then $q$ large to make the coefficient strictly less than $T$, leaving room for the uniform relative error.

For $D\ge d$, choose a good cut $c'$ within $h$ of $c$ with $f(c')\ge w_h(c)-o(1)$ uniformly, by the local essential supremum for the average and uniform continuity on the transition intervals. Trim the two sides to fit at $c'$, losing area at most $h(\ell+r)$. The length of each remaining interval computed with $f$ at $c'$ exceeds its length for $w_h$ at $c$ by at most $\|w_h-f\|_1+2Bh$. Thus the ratio is at most $P_3+o(1)$ uniformly, since $\ell r/(\ell+r)\le1$.

At cuts closer than $3a/2$ to an end, if all admissible segments stay within mass $3a$ of that end, compare directly with the power using \eqref{seg:powerchoice} and the uniform relative error. Otherwise $D$ is bounded below by a positive constant from the intervening power segment. The preceding comparison at large $D$ then works with $c'=c$, since $f$ is continuous there. Hence $\limsup_{h\downarrow0}\mathcal S(w_h)<T$.

\subsection*{Small scales at the midpoint}

\notationanchor{algamidpoint}Choose $T_0<L<T$ and put
$$
 v_h(c)=\max\{w_h(c),L(1+|c|/h)^{-\gamma}\}\qquad(|c|\le1/4),
$$
retaining $w_h$ elsewhere. With fixed $\gamma>0$, any change occurs at $|c|\le C_\gamma h$ by the positive lower bound in the middle. Thus $v_h$ is continuous for small $h$ and its total length tends to two. We may decrease $b$ to have $w_h\ge b$ on $[-1+a,1-a]$.

At unchanged cuts the area test can only improve. At cuts where the second term is used, fix a large $K$. For $D\le K(h+|c|)$ all admissible segments stay within $D/b$ of $c$ for small $h$, so their density is at least $v_h(c)(1+K/b)^{-\gamma}$. The ratio is bounded by $T_0(1+K/b)^\gamma$.

For $D>K(h+|c|)$ first truncate each side at one, at cost at most $|c|(\ell+r)$ in area. For $D\le d$, decreasing $d$ if necessary, admissible segments are in the central region where $v_h\ge g_h\ge\int f(\cdot+y)\,\myd\nu_h(y)$. Translating the remaining segments to zero gives
$$
 F_0(u,v)\le D+2B(h+|c|)\le (1+2B/K)D
$$
for the original $f$. For $D>d$ use $L^1$ convergence and $|c|=O_\gamma(h)$ to get $F_0(u,v)\le D+o(1)$. The original midpoint estimate with $\delta=0$ is automatic above length two. Since $v_h(c)\le L$ at the cuts in question, the resulting ratio is at most
$$
 L\big(1+2B/K+4/K+o(1)\big).
$$

It remains to check \eqref{seg:midarea} for $v_h$ after normalization. Before normalization, for $D\le Kh$ admissible segments through zero have density at least $L(1+K/b)^{-\gamma}$. For $Kh<D\le d$ use the preceding translation estimate at $c=0$ with the original $\mathcal M(\delta)$ and take $(1+2B/K)d<1$. We get
$$
 4 A_0(\ell,r,D)\le (1-\delta)(1+2B/K)D(\ell+r)
$$
for $v_h$. Choose $K$ large enough that the last coefficient is less than one and $L(1+2B/K+4/K)<T$. Then choose $\gamma>0$ small enough that
$$
 T_0(1+K/b)^\gamma<T,\qquad L(1+K/b)^{-\gamma}>T_0 .
$$
Thus the constant density test for $D\le Kh$ also gives a strict relative improvement in \eqref{seg:midarea}. Normalizing changes these small-scale constants and length thresholds by factors tending to one. On compact subintervals of $(0,2)$ use uniform convergence of primitives, and near two use the unchanged powers up to normalization. This proves that for sufficiently small $h$ the normalized continuous density has $\mathcal S<T$, value greater than $T_0$ at zero and $\mathcal M(\delta')$ for some $\delta'>0$, with the powers in \eqref{seg:powerchoice}.

\section{Finite tests for upper bounds}

\notationanchor{algacandidate}Fix a rational $T\in(T_0,2)$. We use continuous densities given by finitely many rational data. From each end take a rational width $0<r_i<1$ and choose rational powers $p_i>1$ with $1/p_1+1/p_2<1$. On the remaining interval interpolate linearly between rational nodes with positive rational values, including the two junctions. At end $i$ use
$$
 f(s)=a_i(s/r_i)^{p_i-1},\qquad 0\le s\le r_i,
$$
where $a_i$ is the adjacent node value. Normalize the total length to two and use $a_i$ henceforth for the normalized height. The normalizing factor is rational. The end primitive is $H_i(s)=a_i r_i(s/r_i)^{p_i}/p_i$. \notationanchor{algaendmass}Write $x_i(h)$ for the mass at this end of length $h/4$ when it lies in the power interval. The primitive on each linear piece is a polynomial of degree at most two with its constant fixed by continuity. Thus $f$ and its primitive are semialgebraic, since nonnegative rational powers have semialgebraic graphs.

When $T>T_{\rm c}$, some such density satisfies
\begin{equation}\label{seg:candidate}
 \mathcal S(f)<T,\qquad f(0)>T_0,\qquad
 \mathcal M(\delta)\ \text{for some }\delta>0,\qquad J(p_i-1)<T .
\end{equation}
Indeed, take rational junctions inside the exact powers just constructed, retaining their exponents. The remaining compact interval has a positive minimum, so rational linear interpolation gives arbitrarily small uniform relative error there and hence throughout the interior, even after normalization. If the relative error is at most $\eps<1$, the area test constant increases by a factor at most $(1+\eps)/(1-\eps)$ by comparing lengths and cut values. The midpoint test persists by stability, using the fixed powers with coefficients bounded above near total length two.

\subsection*{Upper estimates of areas}

\notationanchor{algagrid}Divide each side of a rectangle into $N$ equal parts and count the cells whose lower left vertices pass the length test. This gives
$$
 \begin{aligned}
 A^+_{c,N}(\ell,r,D)
 &=\frac{\ell r}{N^2}\sum_{i,j=0}^{N-1}
    \mathbf1_{\{F_c(i\ell/N,jr/N)\le D\}},\\
 0&\le A^+_{c,N}(\ell,r,D)-A_c(\ell,r,D)\le 2\ell r/N .
 \end{aligned}
$$
Indeed, counting upper right vertices gives a lower estimate. Each counted lower left vertex outside the first row and column is an upper right vertex of another cell. If $D$ is bounded below by a positive constant and sides and prefactors are bounded above, the error in the ratio is uniformly $O(N^{-1})$ because $\ell r/(\ell+r)$ is bounded. With fixed $N$, replacing $A_c$ by $A^+_{c,N}$ in a test for every rectangle, threshold and cut in a specified semialgebraic range gives a sentence over the real closed field of the reals. Each indicator can be handled by its two possible values. Quantifier elimination decides the sentence.

\subsection*{The power tests}

For each exponent we use sufficient tests for $J(p_i-1)\le T$. Failure discards only the current parameter tuple and need not imply that the inequality fails. As shown above, we need only the cut one, $0<\ell\le1$, $0<r\le4$ and $0<D\le4$. Choose rational $0<\sigma<1$ and $m>0$ with
$$
 s^{p_i-1}\ge m\quad(1-\sigma\le s\le1+\sigma),\qquad T_0/m<T .
$$
If $D<m\sigma$, all admissible segments lie in this neighborhood, so comparison with the constant $m$ proves the test. For $m\sigma\le D\le4$ use $A^+_{1,N}$ for the power. If $J(p_i-1)<T$, the choices exist by continuity and the uniform error estimate for large $N$.

\subsection*{All cuts of the candidate}

Choose rational $0<\rho_i<r_i$. In the coordinate from end $i$ require
$$
 4cf(c)\le T[H_i(r_i)-H_i(c)]\qquad(0<c\le\rho_i).
$$
This holds for sufficiently small $\rho_i$. For such a cut the power test applies whenever all admissible segments stay inside the power interval. In the other case $D\ge H_i(r_i)-H_i(c)$ and $A_c/(\ell+r)\le c$, so the displayed bound suffices.

For all remaining cuts choose rational $\sigma,m,b>0$ with $T_0/m<T$ so that $[c-\sigma,c+\sigma]$ is interior and
$$
 f(x)\ge m f(c),\qquad f(x)\ge b\qquad(|x-c|\le\sigma).
$$
These choices exist by continuity and compactness. For $D<b\sigma$ use the constant density comparison. For $b\sigma\le D\le2$ require \eqref{seg:allcuts} with $P=T$ and $A^+_{c,N}$ in place of $A_c$. Larger $D$ follow from $D=2$. Under \eqref{seg:candidate} sufficiently fine grids work because continuity extends the strict uniform bound on $\mathcal S$ to every interior cut.

\subsection*{The assigned midpoint value}

Require $f(0)>T_0$ and choose rational $0<\sigma<1$ and $m>T_0$ with $m\sigma<1$ and $f\ge m$ on $[-\sigma,\sigma]$. For $D<m\sigma$ the constant density comparison gives \eqref{seg:midarea} with $\delta=0$. Choose rational $0<h_0<1$ and, for $0<h=2-D\le h_0$, put
$$
 x_i(h)=r_i\left(\frac{hp_i}{4a_i r_i}\right)^{1/p_i}.
$$
Require $x_i(h)\le\min\{r_i,1/2\}$ and $x_1(h)x_2(h)\ge h/2$ throughout this range. Then $H_i(x_i(h))=h/4$. In the square $u,v\ge D/4$ the rectangle with $1-u\le x_1(h)$ and $1-v\le x_2(h)$ is omitted. Its area is at least $h/2=1-D/2$, as required by \eqref{seg:corner}. The choice of $h_0$ is possible by $1/p_1+1/p_2<1$. At $D=2$ there is nothing to check. On $m\sigma\le D\le2-h_0$ use \eqref{seg:midarea} with $\delta=0$ and $A^+_{0,N}$. Under \eqref{seg:candidate} the positive margin on this compact interval ensures success for sufficiently large $N$.

\begin{proof}[Proof of Theorem~\ref{seg:algorithm}]
Enumerate the rational $T$, candidate data, auxiliary rational thresholds and integer grid sizes together, for instance by increasing total encoding length with ties in lexicographic order. Apply the preceding finite tests to each tuple. Every success gives $\mathcal S(f)\le T$ and $\mathcal M(0)$, so $T_{\rm c}\le T$. For each rational $T\in(T_{\rm c},2)$, \eqref{seg:candidate} provides a candidate for which some finite choices succeed.

Let $d_n$ be the minimum of $3/2$ and the values of $T$ from successful tests among the first $n$ tuples. Then $d_n\downarrow T_{\rm c}$. Given a rational $\eps>0$, compute the two sequences until $d_n-b_n<\eps$ and return $[b_n,d_n]$. Theorem~\ref{seg:transition} guarantees termination.
\end{proof}

\hypersetup{bookmarksdepth=0}

\chapter{Splitting a prescribed line as a Euclidean factor}\label{ch:line-factors}
\hypersetup{bookmarksdepth=1}

Cheeger and Colding \cite[Appendix~2, p.~477]{CheegerColdingI} observe that a flow by translations can preserve distances even when the metric does not split. For the synthetic splitting theorem under the $\RCD(0,N)$ condition see \S\ref{earlier:synthetic}. Here we impose no curvature condition. Given a line $\gamma:\R\to X$, when is there an onto isometry $\Phi:X\to\R\times Y$ carrying $\gamma(t)$ to $(t,y_0)$? A line is an isometric embedding and
$$
 d_{\R\times Y}((s,y),(t,z))^2=(s-t)^2+d_Y(y,z)^2.
$$
We say that $\gamma$ splits when such a map exists. In a complete length space a three-point inequality suffices. In a normed space a single direction in the parallelogram law suffices once the line is affine.

\section{A three-point criterion}\label{line:metric}

\notationanchor{lineheight}For a line in any metric space put
$$
 b_\gamma(x)=\lim_{R\to\infty}\big(R-d(x,\gamma(R))\big),\qquad
 \rho_\gamma(x,y)=\sqrt{d(x,y)^2-(b_\gamma(x)-b_\gamma(y))^2}.
$$
The expression in the limit is nondecreasing and is bounded above by $d(x,\gamma(0))$. This Busemann function is $1$-Lipschitz and $b_\gamma(\gamma(t))=t$. Lytchak and Schroeder \cite[Theorem~5.1]{LytchakSchroeder} use an analogous formula for normalized affine maps from $\mathrm{CAT}(\kappa)$ spaces to Hilbert spaces.

\begin{maintheorem}\label{line:three}
Let $X$ be a complete length space. The line $\gamma$ splits if and only if $\rho_\gamma$ satisfies the triangle inequality. More generally, suppose for some $K\ge1$ that
\begin{equation}\label{line:tri}
 \rho_\gamma(x,z)\le K\big(\rho_\gamma(x,y)+\rho_\gamma(y,z)\big)
 \qquad(x,y,z\in X).
\end{equation}
Then there is a $K^2$-bi-Lipschitz bijection from $X$ to $\R\times b_\gamma^{-1}(0)$ taking $\gamma(t)$ to $(t,\gamma(0))$. The zero level has the restricted distance.
\end{maintheorem}

\begin{proof}
In a product the limit gives the real coordinate and $\rho_\gamma$ is the distance of the second coordinates. Conversely, assume \eqref{line:tri}. Since $\rho_\gamma$ vanishes on pairs of points of the line, $\rho_\gamma(x,\gamma(t))\le K\rho_\gamma(x,\gamma(0))$. For $\sigma=\pm1$ and $R>|b_\gamma(x)|$, rationalization gives
$
 0\le d(x,\gamma(\sigma R))-(R-\sigma b_\gamma(x))
 \le\frac{K^2\rho_\gamma(x,\gamma(0))^2}{2(R-|b_\gamma(x)|)}.
$
Thus
\begin{equation}\label{line:ends}
 d(x,\gamma(\sigma R))=R-\sigma b_\gamma(x)+O_x(R^{-1}).
\end{equation}

\notationanchor{lineproj}We claim that for every $s\in\R$ there is a unique point $P_s^\gamma x$ with height $s$ and $\rho_\gamma(x,P_s^\gamma x)=0$. For $s=b_\gamma(x)$ take $x$. Otherwise set $h=|s-b_\gamma(x)|$ and $\sigma=\operatorname{sign}(s-b_\gamma(x))$. On a curve from $x$ to $\gamma(\sigma j)$ of length at most the distance plus $1/j$, take the point $z_j$ at arclength $h$ for each sufficiently large $j$. By \eqref{line:ends},
$$
 j-\sigma b_\gamma(z_j)\le d(z_j,\gamma(\sigma j))
 \le j-\sigma b_\gamma(x)-h+o(1),\qquad d(x,z_j)\le h .
$$
The Lipschitz bound implies $b_\gamma(z_j)\to s$ and $\rho_\gamma(x,z_j)\to0$. By \eqref{line:tri}, $\rho_\gamma(z_i,z_j)\to0$ as $i,j\to\infty$. Thus $(z_j)$ is Cauchy for $d$ and its limit has the required properties. Any two candidates have equal heights and zero $\rho_\gamma$ between them, hence coincide.

The relation $\rho_\gamma=0$ is an equivalence relation. Thus $P_t^\gamma P_s^\gamma=P_t^\gamma$ and $P_s^\gamma\gamma(t)=\gamma(s)$. The maps
$$
 x\longmapsto(b_\gamma(x),P_0^\gamma x),\qquad
 (t,y)\longmapsto P_t^\gamma y
$$
are inverse bijections. Two applications of \eqref{line:tri} in each direction give
$$
 K^{-2}\rho_\gamma(x,y)\le d(P_0^\gamma x,P_0^\gamma y)\le K^2\rho_\gamma(x,y).
$$
Squaring and restoring the squared height difference proves the estimate.
\end{proof}

For any metric space $X$, the triangle inequality for $\rho_\gamma$ holds if and only if there is an isometric embedding $X\to\R\times Y$ for some metric space $Y$, carrying $\gamma(t)$ to $(t,y_0)$. Indeed, take $Y$ to be the metric quotient by $\rho_\gamma=0$ and send $x$ to $(b_\gamma(x),[x])$. The embedding is onto this product precisely when for every $x,s$ some $z$ satisfies $b_\gamma(z)=s$ and $d(x,z)=|b_\gamma(x)-s|$. The Euclidean plane with one point off the chosen line removed, with the restricted distance, illustrates the distinction.

\section{A prescribed Hilbert space}

\begin{cor}\label{line:hilbert}
Let $\iota:H\to X$ embed a real Hilbert space isometrically into a complete length space, and fix any orthonormal basis $(e_i)_{i\in I}$. There is an onto isometry to $H\times Y$ taking $\iota(u)$ to $(u,y_0)$ if and only if \eqref{line:tri} holds with $K=1$ for every $\gamma_i(t)=\iota(te_i)$.
\end{cor}

\begin{proof}
Necessity follows from the product formula. \notationanchor{hilbproj}Write $P_s^i=P_s^{\gamma_i}$. On the embedded space $b_{\gamma_i}(\iota(u))=\langle u,e_i\rangle$. In the splitting for $i$, the entire $j$th axis, $j\ne i$, lies at height zero. For $(t,y)$, replacing $t$ by $s$ changes the squared distance to $\gamma_j(R)$ by $s^2-t^2$. The difference of distances tends to zero, so $b_{\gamma_j}$ is independent of $t$. Its projection $P_r^j$ preserves $t$, since the motion in the second factor already costs at least $|r-b_{\gamma_j}(x)|$ and this is the whole distance moved. By uniqueness this motion in the second factor is independent of $t$. Thus the projections for distinct indices commute.

For finite $J\subset I$ set $P_J=\prod_{i\in J}P_0^i$. Successively splitting the coordinates gives
$$
 d(x,y)^2=\sum_{i\in J}|b_{\gamma_i}(x)-b_{\gamma_i}(y)|^2+d(P_Jx,P_Jy)^2 .
$$
Taking $y=\iota(0)$ shows that $B_H(x)=(b_{\gamma_i}(x))_{i\in I}\in\ell^2(I)\cong H$ via the chosen basis. For finite $J,J'$ the squared distance between $P_Jx$ and $P_{J'}x$ is the sum of $|b_{\gamma_i}(x)|^2$ over their symmetric difference, by the same formula with $J\cup J'$. This sum is arbitrarily small once both sets contain a sufficiently large finite subset of $I$. Thus the net over finite subsets ordered by inclusion converges to a point $P_Hx$ in $Y=\bigcap_i b_{\gamma_i}^{-1}(0)$. Passing to the limit shows that $(B_H,P_H)$ is an isometric embedding. Setting finitely many coordinates of a point of $Y$ gives every pair with first coordinate of finite support. Completeness makes the image closed, hence full. On $\iota(H)$ each projection sets the corresponding coordinate to its prescribed value by uniqueness. Thus $P_H\iota(u)=\iota(0)$.
\end{proof}

\section{A single direction in the parallelogram law}

Let $(V,F)$ be any real normed space. Lines need not be affine. For example, $t\mapsto(t,|t|)$ is a line for the maximum norm on $\R^2$.

In a real Banach space, Aizpuru, Garc\'ia-Pacheco and Rambla \cite[Corollary~2.4]{AGR} proved that the parallelogram identity in a single unit direction $e$ is equivalent to $\R e$ being an $L^2$-summand. We give a direct proof for arbitrary real normed spaces, starting with a metric line and deriving its affinity from the splitting.

\begin{maintheorem}\label{line:exact}
Set $a=\gamma(0)$ and $e=\gamma(1)-a$. The line $\gamma$ splits if and only if $\gamma(t)=a+te$ for all $t\in\R$ and
\begin{equation}\label{line:parallel}
 F(v+e)^2+F(v-e)^2=2F(v)^2+2\qquad(v\in V).
\end{equation}
The first coordinate of the splitting is unique. The second factor is isometric to a closed linear hyperplane of $V$.
\end{maintheorem}

\begin{proof}
On the axis of a Euclidean product the midpoint of two points is unique. Its first coordinate must be the mean of their coordinates, so there is no displacement in the second factor. Arithmetic means in $V$ are metric midpoints. Thus $\gamma$ preserves midpoints and continuity gives $\gamma(t)=a+te$. If $\Phi(a+v)=(s,y)$, then
$$
 F(v-te)^2=(s-t)^2+d_Y(y,y_0)^2.
$$
Evaluation at $0,\pm1$ proves \eqref{line:parallel} and gives $s=(F(v+e)^2-F(v-e)^2)/4$.

\notationanchor{linedirs}Conversely, homogeneity extends \eqref{line:parallel} to $he$ with constant $2h^2$. Applying this identity at $v+te$ shows that $t\mapsto F(v+te)^2-t^2$ satisfies the midpoint equation. It is continuous, so
\begin{equation}\label{line:quadratic}
 F(v+te)^2=F(v)^2+2t B_e(v)+t^2,\qquad
 B_e(v)=\lim_{t\to\infty}(F(te+v)-t).
\end{equation}
The limit follows by rationalizing. It is convex in $v$ with $|B_e(v)|\le F(v)$. The squared identity gives oddness, hence linearity, and $B_e(e)=1$. Therefore $(t,w)\mapsto a+te+w$ is an onto isometry from $\R\times\ker B_e$ by applying \eqref{line:quadratic} to differences. The first coordinate computed above identifies the zero fiber in every splitting.
\end{proof}

For real Banach spaces the simultaneous decomposition below is due to Aizpuru and Garc\'ia-Pacheco \cite[Theorems~4.1--4.3]{AGP}. We derive it from \eqref{line:quadratic}.

Let $E_F$ consist of zero and all real multiples of splitting directions. For $u\in E_F$ put $B_u(v)=(F(v+u)^2-F(v-u)^2)/4$. We have $B_u\in V^*$ and
$$
 F(v+u)^2=F(v)^2+2B_u(v)+F(u)^2,\qquad |B_u(v)|\le F(u)F(v).
$$
For $u,w\in E_F$, expansion of $F(u+w)^2$ in either order gives $B_u(w)=B_w(u)$. Expanding $F(v+u+w)^2$ twice and subtracting the identity at $v=0$ shows that $u+w$ also satisfies this formula with $B_u+B_w$. Applying it at $v$ and $-v$ yields the scaled parallelogram identity. Hence $E_F$ is linear and $B_{u+w}=B_u+B_w$. The identity is closed under limits, and $\langle u,w\rangle=B_u(w)$ induces $F$ on $E_F$.

Now assume that $V$ is complete. Then $E_F$ is a Hilbert space. The Riesz representation of $u\mapsto B_u(v)$ gives a linear projection $\Pi_F:V\to E_F$ with
$$
 F(v)^2=F(\Pi_Fv)^2+F(v-\Pi_Fv)^2.
$$
Thus all Euclidean directions split simultaneously.

\section{Estimates using supporting functionals}

\notationanchor{finsler}Let $F(e)=1$, write $G_F=F^2/2$ and denote the dual norm by $F^*$. Define
$$
 J_F(v)=\{\xi\in V^*:F^*(\xi)=F(v),\ \xi(v)=F(v)^2\}.
$$
These sets are nonempty by Hahn--Banach, with $J_F(0)=\{0\}$. Each $\xi\in J_F(v)$ satisfies $G_F(u)\ge G_F(v)+\xi(u-v)$ by the dual norm inequality. Fix $\ell_e\in J_F(e)$, set $W_{\ell_e}=\ker\ell_e$ and put
\begin{equation}\label{line:defect}
 \delta_F(e,\ell_e)=\sup_{F(v)=1}\ \sup_{\xi\in J_F(v)}|\xi(e)-\ell_e(v)|\in[0,2].
\end{equation}
In a smooth real Banach space $J_F(v)=\{DG_F(v)\}$ with $D$ denoting the G\^ateaux derivative. In this case the criterion $\delta_F(e,\ell_e)=0$ for splitting is due to Aizpuru and Garc\'ia-Pacheco \cite[Theorem~3.2]{AGP}. We allow nonsmooth norms and also estimate the distortion when the defect is positive.

The value is unchanged if one selects just one supporting functional at each unit vector in the inner supremum. Indeed, let $d_0$ be the bound from such a selection extended by homogeneity. For arbitrary $\xi\in J_F(v)$ and the selected $\xi_h\in J_F(v+he)$, the two supporting inequalities imply $h(\xi_h(e)-\xi(e))\ge0$. For $h>0$ this gives $\xi(e)\le\ell_e(v+he)+d_0 F(v+he)$. For $h<0$ it gives the corresponding lower bound. Let $h\to0$. Here $\ell_e$ is held fixed.

\begin{maintheorem}\label{line:bounds}
Write $\delta=\delta_F(e,\ell_e)$. The line $te$ splits exactly when $\delta=0$. For $w\in W_{\ell_e}$ and $t\in\R$ set $A=F(w+te)$ and $B=(F(w)^2+t^2)^{1/2}$. Then
$$
 |A-B|\le\delta |t|,\qquad (1+\delta)^{-1} B\le A\le(1+\delta)B,
 \qquad |A^2-B^2|\le2\delta B^2.
$$
\end{maintheorem}

\begin{proof}
The function $s\mapsto G_F(w+se)$ is locally absolutely continuous. Wherever its derivative exists, both one-sided difference quotients show that the derivative equals $\xi(e)$ for every $\xi\in J_F(w+se)$. Since $\ell_e(w+se)=s$, integration and convexity give
$$
 |A^2-B^2|\le2\delta|t|\int_0^1 F(w+\theta te)\,\myd\theta
 \le\delta|t|(F(w)+A)\le\delta|t|(B+A).
$$
Cancel $A+B$ when positive and use $|t|\le\min(A,B)$. Using the bound with $F(w)+A$ and $A\le F(w)+|t|$ gives $|A^2-B^2|\le\delta(2|t|F(w)+t^2)\le2\delta B^2$. At zero defect the product map is isometric. Conversely, in a splitting, \eqref{line:quadratic} gives $\xi(e)=B_e(v)$ for every $\xi\in J_F(v)$ by differentiation along $e$. Differentiation of $G_F(e+sv)$ at zero gives $\ell_e(v)=B_e(v)$.
\end{proof}

\section{The optimal bi-Lipschitz constant}

\notationanchor{linedist}For $0\le\eta\le2$, let $\mathcal D(\eta)$ be the least common bound on the Lipschitz constants of $(t,w)\mapsto te+w$ and its inverse for all $(V,F,e,\ell_e)$ with $\delta_F(e,\ell_e)\le\eta$. The product uses the specified $W_{\ell_e}$ with the restricted norm. By linearity the two ratios to estimate are $A/B$ and $B/A$ for nonzero vectors.

\begin{maintheorem}\label{line:sharp}
We have $\mathcal D(0)=1$. For $0<\eta\le2$, put $m_-(u)=\max\{-1,u-\eta\}$. Then
\begin{equation}\label{line:optimal}
 \mathcal D(\eta)^2=
 \max_{0\le u\le1}\left\{u^2+
 \exp\left(-2\int_0^u\frac{m_-(v)}{1-vm_-(v)}\,\myd v\right)\right\}.
\end{equation}
A norm on the plane attains this bound. The least uniform bound is unchanged when restricted to smooth strongly convex norms on the plane. In particular $\mathcal D(2)=\sqrt5$.
\end{maintheorem}

\begin{proof}
Theorem~\ref{line:bounds} treats $\eta=0$. Fix $\eta>0$ and write $M^2$ for the right side of \eqref{line:optimal}. Define
\notationanchor{lineprofiles}
$$
 m_+(u)=\min\{1,u+\eta\},\qquad
 P_\pm(u)=\exp\left(-\int_0^u\frac{m_\pm(v)}{1-vm_\pm(v)}\,\myd v\right)
 \quad(0\le u<1).
$$
The continuous extensions satisfy $P_-(1)>0$ and $P_+(1)=0$ since $P_+$ is proportional to $1-u$ near one. For $\eta=2$, $P_-(u)=1+u$, giving the stated endpoint.

\smallskip\noindent\emph{The two ratios.}
The case $w=0$ is immediate. By scaling and changing the sign of the whole vector, take $F(w)=1$, $t\ge0$. For $s\ge0$ set $R(s)=F(w+se)$ and $u(s)=s/R(s)$. Then $R(s)\ge s$ and $R$ is $1$-Lipschitz. At differentiability points $R(s)R'(s)=\xi(e)$ for $\xi\in J_F(w+se)$. As $\ell_e(w+se)=s$, homogeneity in \eqref{line:defect} gives $|R'-u|\le\eta$. Thus $m_-(u)\le R'\le m_+(u)$ almost everywhere. Where $R(s)>s$,
$$
 \frac{\myd}{\myd s}\log(R(s)P_\pm(u(s)))
 =\frac{R'(s)-m_\pm(u(s))}{R(s)(1-u(s)m_\pm(u(s)))} .
$$
Since $R(0)=1$ and $R(s)-s$ is nonincreasing, integration up to the first contact with $R(s)=s$, or to any finite $s$ if there is no contact, gives
\begin{equation}\label{line:profileineq}
 P_+(u)\le R(s)^{-1}\le P_-(u),\qquad
 \frac{1+s^2}{R(s)^2}\le u^2+P_-(u)^2\le M^2 .
\end{equation}

For the reciprocal bound set $a(u)=m_+(u)$. We claim that
$$
 \frac{P_+(u)P_-(a(u))}{1-ua(u)}=P_-(a(0))\ge1\qquad(0\le u<1).
$$
The logarithmic derivative of the left side is
$$
 a'(u)\left(\frac{u}{1-ua(u)}-\frac{m_-(a(u))}{1-a(u)m_-(a(u))}\right)=0
$$
almost everywhere, since either $a'=0$ or $m_-(a(u))=u$. Also $m_-\le0$ on $[0,a(0)]$. Thus by Cauchy--Schwarz and \eqref{line:profileineq},
$$
 1\le ua(u)+P_+(u)P_-(a(u))
 \le\sqrt{u^2+P_+(u)^2}\,M\le\frac{\sqrt{1+s^2}}{R(s)}M .
$$
At a first contact both bounds hold by continuity. Thereafter $R(s)=s$ and $\sqrt{1+s^2}/s$ decreases to one.

\smallskip\noindent\emph{A planar extremizer.}
\notationanchor{linebody}Set $p_\eta(t)=P_-(t)$ for $0\le t\le1$ and $p_\eta(t)=P_+(-t)$ for $-1\le t<0$. Define
$$
 K_\eta=\{(x,t): |t|\le1,\ -p_\eta(-t)\le x\le p_\eta(t)\}.
$$
Both one-sided derivatives at zero are $\min\{1,\eta\}$. On each smooth piece,
$P_\pm''/P_\pm=-m_\pm'/(1-um_\pm)^2\le0$, and the first derivatives match at the interior break points. Thus $p_\eta$ is concave and $K_\eta$ is a centrally symmetric convex body containing the origin in its interior. For its norm $F$, take $e=(0,1)$, $\ell_e(x,t)=t$. Then $\ell_e\in J_F(e)$ and $F(1,0)=1$.

For $|t|<1$ we have $p_\eta(t)-tp_\eta'(t)=P_\pm(u)/(1-um_\pm(u))>0$, using $u=|t|$ and the minus sign for $t\ge0$, the plus sign otherwise. At $(p_\eta(t),t)$ implicit differentiation of $x=F(x,y)p_\eta(y/F(x,y))$ yields
$$
 D F(p_\eta(t),t)[e]=\frac{-p_\eta'(t)}{p_\eta(t)-tp_\eta'(t)}
 =\begin{cases}m_-(t)&t\ge0,\\-m_+(-t)&t<0.\end{cases}
$$
The result differs from $t$ by at most $\eta$. Central symmetry treats the left boundary. On the top and bottom choose $\ell_e$ and $-\ell_e$, respectively. The selection argument following \eqref{line:defect} gives $\delta_F(e,\ell_e)\le\eta$, and $t\uparrow1$ gives equality. The points $(P_-(u),u)$ have $A=1$ and $B^2=P_-(u)^2+u^2$, so the bound is attained.

\smallskip\noindent\emph{Smooth strongly convex norms.}
Fix $0<\eta_0<\eta$ and take the preceding norm for $\eta_0$, with profiles now computed at $\eta_0$. Its upper face contains $[0,P_-(1)]\times\{1\}$. Let $Q_\theta$ denote clockwise rotation through $\theta$, so $Q_\theta e=(\sin\theta,\cos\theta)$. Let $\zeta_j$ be smooth probability densities supported in $(1/(2j),1/j)$. Define
$$
 F_j(v)^2=\int F(Q_\theta v)^2\zeta_j(\theta)\,\myd\theta+j^{-1}|v|^2 .
$$
Angular convolution and homogeneity give smoothness off zero. The integral is convex, the last summand makes the Hessian positive definite and the resulting norms converge locally uniformly to $F$.

Choosing angles on only one side of zero fixes the limiting supporting functional. Indeed, for all large $j$ and all angles in the support, $0<\tan\theta<P_-(1)$. Thus $F(Q_\theta v)=\ell_e(Q_\theta v)$ in a neighborhood of $e$ common to these angles for each fixed $j$. With $e_j=e/F_j(e)$ and $\ell_{e_j}=D(F_j^2/2)(e_j)$, differentiation gives $\ell_{e_j}\to\ell_e$. The unit vectors and their norming covectors are uniformly bounded in Euclidean coordinates. Any limit of such pairs is a unit vector and a norming covector for $F$, by passing to the limit in the supporting inequalities. Applying this to maximizers in \eqref{line:defect} proves
$\limsup_j\delta_{F_j}(e_j,\ell_{e_j})\le\eta_0<\eta$.

Fix $v=(P_-(u),u)$ and take $t_j=\ell_{e_j}(v)$ and $w_j=v-t_je_j$. The ratios $(F_j(w_j)^2+t_j^2)/F_j(v)^2$ tend to $P_-(u)^2+u^2$. Let $\eta_0\uparrow\eta$. The denominators in the integral defining $P_-$ are uniformly positive near each fixed $\eta>0$. Maximizing over $u$ proves sharpness in the smooth class.
\end{proof}

\section{The maximizing parameter}

\notationanchor{lineparam}For $0<\eta\le2$ write
$$
 I_\eta(u)=\int_0^u\frac{\myd v}{1-v^2+\eta v},\qquad
 S_\eta(u)=u^2+P_-(u)^2 .
$$
For $\eta\ge1$, $m_-\le0$, so $S_\eta$ increases and attains its maximum at one. For $0<\eta<1$, $m_-(u)=u-\eta$. Integration gives
$$
 P_-(u)^2=(1-u^2+\eta u)\exp(\eta I_\eta(u)),\qquad
 \tfrac12 S_\eta'(u)=u-(u-\eta)\exp(\eta I_\eta(u)).
$$
The derivative is positive up to $\eta$. Beyond $\eta$ the critical point equation is
\begin{equation}\label{line:stationary}
 I_\eta(u)=-\eta^{-1}\log(1-\eta/u).
\end{equation}
The left side is strictly increasing in $u$ and the right side strictly decreasing from infinity. Thus an interior solution $u_\eta$ is the unique maximizer and $\mathcal D(\eta)^2=u_\eta/(u_\eta-\eta)$. Otherwise $u_\eta=1$. The transition occurs at the unique $\eta_*\in(0,1)$ with $I_{\eta_*}(1)=-\eta_*^{-1}\log(1-\eta_*)$. As $\eta$ increases from zero to one the left side at $u=1$ decreases from infinity to a finite value, while the right side increases from one to infinity. Hence $u_\eta<1$ exactly for $0<\eta<\eta_*$.

Near $\eta=0$ equation \eqref{line:stationary} extends smoothly at the unique interior solution of $u_0\operatorname{arctanh}u_0=1$. The derivative in $u$ of the difference of the two sides is positive. The implicit function theorem gives $u_\eta=u_0+O(\eta)$, whence
$$
 \mathcal D(\eta)=1+\frac{\eta}{2u_0}+O(\eta^2).
$$
In particular $\eta_*\simeq0.377796$ and $1/(2u_0)\simeq0.599839$. Theorem~\ref{line:sharp} shows that even for smooth strongly convex norms the linear coefficient is optimal. The table gives values to six decimal places, using \eqref{line:stationary} below $\eta_*$ and \eqref{line:optimal} at $u=1$ otherwise.
\begin{center}
\begin{tabular}{c|ccccc}
 $\eta$ & $0.01$ & $0.1$ & $0.5$ & $1$ & $2$\\ \hline
 $u_\eta$ & $0.837508$ & $0.874146$ & $1$ & $1$ & $1$\\
 $\mathcal D(\eta)$ & $1.006024$ & $1.062626$ & $1.372014$ & $1.834419$ & $2.236068$
\end{tabular}
\end{center}

\section{From tangent norms to a global splitting}

\begin{cor}\label{line:taylor}
If $G_F$ has a second-order Taylor expansion at a splitting unit vector $e$, then $F$ is induced by an inner product.
\end{cor}
\begin{proof}
Write $G_F(e+h)=G_F(e)+L(h)+\tfrac12 Q(h,h)+o(F(h)^2)$ with $L$ linear and $Q$ continuous, symmetric and bilinear. For $h=\pm tw$, the sum of the two expansions is $1+t^2Q(w,w)+o(t^2)$. By evenness and \eqref{line:parallel} this sum equals $1+t^2 F(w)^2$. Hence $F(w)^2=Q(w,w)$ for every $w$.
\end{proof}

This excludes every direction for the smooth strongly convex norm on $\R^m$, $m\ge2$, given for small $\eps>0$ by
$$
 F(v)^2=|v|^2+\eps\,\frac{v_1^4}{|v|^2}\quad(v\ne0),\qquad F(0)=0 .
$$
The perturbation has bounded Hessian on the unit sphere and degree-zero Hessian elsewhere. Thus $G_F$ has positive definite Hessian off zero. Convexity across zero follows by restriction to lines, and the symmetric convex unit ball gives a norm. At the first two basis vectors the two sides of the parallelogram law are $4+\eps$ and $4+2\eps$. Nevertheless every unit vector generates isometric translations, $DG_F(e)$ has dual norm one and $t-F(te-v)$ tends to $DG_F(e)[v]$. The contraction $z\mapsto x+s(z-x)$, $0<s<1$, scales Lebesgue measure by $s^m$. Even this exact volume scaling does not force a Euclidean factor.

\begin{maintheorem}\label{line:finsler}
Let $(M,F)$ be a connected smooth strongly convex Finsler manifold without boundary, both forward and backward complete. Let $\gamma:\R\to M$ be a forward line, so $d_F(\gamma(s),\gamma(t))=t-s$ for $s<t$. Even in the nonreversible case the splitting must preserve the distance for every ordered pair, with the symmetric product distance on the target. The line splits if and only if both conditions hold.
\begin{enumerate}
\item Every $F_x^2$ is quadratic, defining a Riemannian metric $g$.
\item The function $b_\gamma$ for this metric is $C^2$ and $\hess_g b_\gamma=0$.
\end{enumerate}
\end{maintheorem}

\begin{proof}
Write $d=d_F$ for the forward distance. Suppose first that the product exists. For any $x$ let $\sigma$ be the inverse image of the real axis through $\Phi(x)$, translated to satisfy $\sigma(0)=x$ and oriented in the increasing direction. Then
\begin{equation}\label{line:axis}
 d(y,\sigma(r))^2+d(y,\sigma(-r))^2=2d(y,x)^2+2r^2.
\end{equation}
In coordinates centered at $x$, uniformly for bounded $u,v$ as $r\downarrow0$,
$$
 r^{-1}d(ru,rv)=F_x(v-u)+o(1).
$$
Indeed on sufficiently small coordinate balls the norms are bounded above and below by factors arbitrarily close to one times $F_x$. Straight segments give the upper bound. Curves leaving a fixed small ball have length bounded below independently of $r$, and curves staying inside satisfy the lower bound by the triangle inequality for $F_x$. The comparison holds for the forward distance. Symmetry of the product distance now forces $F_x(w)=F_x(-w)$.

The coordinates of $\sigma(\pm r)$ are $O(r)$. Along a subsequence their quotients by $r$ converge to $e_\pm$ with $F_x(e_\pm)=1$ and $F_x(e_+-e_-)=2$. Strict convexity forces $e_-=-e_+$. Substitute $y=rv$ in \eqref{line:axis}, divide by $r^2$ and pass to the limit. This is precisely \eqref{line:parallel} at $e_+$. The Taylor calculation in Corollary~\ref{line:taylor} makes $F_x^2$ quadratic. Polarization in local frames gives a smooth metric $g$.

The first product coordinate is $b_\gamma$. Fix small $r>0$ so that $x$ and $\sigma(\pm r)$ lie in a strongly convex normal neighborhood. There
$$
 b_\gamma(y)-b_\gamma(x)=
 \frac{d(y,\sigma(-r))^2-d(y,\sigma(r))^2}{4r},
$$
so $b_\gamma$ is smooth. The real coordinate along every constant-speed minimizing segment in a Euclidean product is affine, by equality in the triangle inequality for the two component distances and in the Euclidean triangle inequality. Thus the second derivative along every local geodesic is zero.

Conversely, $\nabla b_\gamma$ is parallel. Since $b_\gamma(\gamma(t))=t$ and $b_\gamma$ is $1$-Lipschitz, this field agrees with $\dot\gamma$ along $\gamma$ and is unit everywhere. Completeness gives a flow $\varphi_t$ for all times. It preserves the metric because $\mathcal L_{\nabla b_\gamma}g=2\hess_g b_\gamma=0$. Moreover $b_\gamma(\varphi_t x)=b_\gamma(x)+t$. Hence $(t,y)\mapsto\varphi_t y$ from $\R\times b_\gamma^{-1}(0)$ is bijective with pullback metric $\myd t^2+g|_{b_\gamma^{-1}(0)}$ and carries the axis through $\gamma(0)$ to $\gamma$.
\end{proof}

\section{Curvature and the global condition}

Let $(M,F)$ as in Theorem~\ref{line:finsler} be forward and backward complete, of dimension $n\ge2$, with a smooth positive measure and a forward line. If $\Ric_N\ge0$ for some $n\le N<\infty$, Ohta \cite[\S\,4, Corollary~4.4]{OhtaSplit} gives a measure-preserving diffeomorphism onto a product with $\R$. We ask when the product distance is preserved as well.

If the Finsler Ricci curvature is nonnegative, the first condition of Theorem~\ref{line:finsler} suffices. Once the metric is Riemannian, the proof of the Cheeger--Gromoll splitting theorem \cite[Theorem~2]{CGsplit} gives a parallel Busemann gradient for the given line. Thus in this class, assuming there is a line, one line splits exactly when the metric is Riemannian, and then every line splits. The same conclusion holds with a smooth positive measure and $\Ric_N\ge0$ for some $n\le N<\infty$. Indeed, after the first condition is verified, the measure has the form $e^{-\phi}\vol_g$ and for $N>n=\dim M$ the hypothesis becomes
$$
 \Ric_g+\hess_g\phi-\frac{\myd\phi\otimes\myd\phi}{N-n}\ge0 .
$$
Apply \cite[Lemmas~2.6--2.7]{FLZsplit} to the two rays of $\gamma$. At $N=n$, a direction $v$ with $\myd\phi(v)\ne0$ would have $\Ric_n(v)=-\infty$ by \cite[Definition~2.4]{OhtaSplit}. Hence the density is constant.

Without a curvature sign consider $\R\times S^1$ with metric
$$
 g=\myd t^2+(2+\sin t)^2\myd\theta^2,\qquad \gamma(t)=(t,0).
$$
This metric is complete by comparison with the standard cylinder and $\gamma$ realizes all height differences. If $\alpha\in[0,\pi]$ is the short angular distance between $\theta$ and $\phi$, comparison from below and simultaneous constant-speed motion in both coordinates give
$$
 (t-s)^2+\alpha^2\le d((t,\theta),(s,\phi))^2\le(t-s)^2+9\alpha^2.
$$
Consequently $b_\gamma(t,\theta)=t$. All tangent norms are Euclidean, but $\hess_g b_\gamma(\partial_\theta,\partial_\theta)=(2+\sin t)\cos t$ is nonzero at $t=0$.

The same example tests \eqref{line:tri} directly. Put $x=(\pi/2,0)$, $y=(-\pi/2,0)$ and let $x_h,y_h$ have the same respective heights and angle $h$. We have $\rho_\gamma(x,y)=\rho_\gamma(x_h,y_h)=0$, while $\rho_\gamma(y,y_h)=|h|$ for $|h|<\pi$ and $\rho_\gamma(x,x_h)/|h|\to3$ by the tangent norm. The triangle inequality along $x,y,y_h,x_h$ would give $\rho_\gamma(x,x_h)\le|h|$. On the other hand $\alpha\le\rho_\gamma\le3\alpha$, so \eqref{line:tri} holds with $K=3$.
\hypersetup{bookmarksdepth=0}

\chapter{Angle deficits and quantitative singular strata}\label{ch:angle-deficits}
\hypersetup{bookmarksdepth=1}

Cheeger and Naber \cite{ChNQuant} introduced quantitative stratification for lower Ricci bounds. Cheeger, Jiang and Naber \cite{CJN} obtained sharp volume estimates for the strata at each fixed threshold. All references to \cite{CJN} in this chapter use the published numbering. We study how the estimate changes as the threshold tends to zero.

Naber \cite[Corollary~2.23]{NaberQuestions} asked for an effective bound on the size of the top quantitative singular stratum under noncollapse. His proposed curvature measure identity would imply such a bound. The example in \chapref{curvature-measures} rules out the identity. For the estimates it suffices to know how much scalar curvature must accumulate near a singular point.

\section{The angle integral and the quantitative strata}

\notationanchor{strata}Let $(M_i^n,g_i,p_i)\pGH(X,d,p)$ be a noncollapsed limit of complete smooth manifolds without boundary, with $n\ge2$, $\Ric_{g_i}\ge-\lambda g_i$, $\lambda\ge0$ and $\HH^n(B_1(p))\ge v>0$. Throughout this chapter put
$$
 k=n-2,\qquad \sigma_{\mathrm{ref}}=\HH^k\!\llcorner B_1(p),\qquad
 \eps_j=2^{-j}\quad(j\ge0).
$$
We use $\omega_0=1$ and counting measure in dimension zero. Write $\sing^k_\eps$ for the set of points $x$ at which, for every $0<r\le1$, the pointed closed unit ball about $x$ in $(X,r^{-1}d)$ has pointed Gromov--Hausdorff distance at least $\eps$ from every closed unit ball at a vertex of $\R^{n-1}\times C(Z)$. Here $Z$ is compact and the cone formula truncates angles at $\pi$. Two points at distance $\pi$ give $C(Z)=\R$, so the family includes $\R^n$. The sets are Borel. Indeed at each fixed scale the distance to this family is continuous in the center by geodesicity. The infimum over the scales is upper semicontinuous.

The estimates below also hold for the convention of \cite[Definitions~1.3 and~1.5]{CJN}. Forgetting the marked points makes the approximation condition weaker, so the exceptional sets can only shrink. A strict approximation at radius one persists at nearby smaller radii by radial truncation. For either convention,
$$
 \sing^k_{\eps_j}\subseteq\sing^k_{\eps_{j+1}} .
$$
The differences printed in \cite[Corollary~2.23]{NaberQuestions} are therefore empty. We use the reverse order to measure the new points at each threshold.

For Alexandrov spaces Li and Naber \cite[Corollary~1.4 and Conjectures~1.1--1.2]{LiNaber} prove a fixed-threshold estimate and propose a sharp dependence on the threshold together with dyadic summability. In codimension two the proposed exponent is $-1$ and the weight for the difference above is $\eps_{j+1}=\eps_j/2$.

\notationanchor{angle}With $\Theta$ the volume density, define
$$
 \angdef(x)=1-\Theta(x),\qquad
 \mathcal D_{\rm ang}(p)=\int_{B_1(p)}\angdef\,\myd\HH^k .
$$
Volume comparison and volume convergence give $0<\Theta\le1$ and measurability. Outside one $\HH^k$-null set the tangent is unique and of the form
$$
 \R^k\times C(S^1_\alpha),\qquad
 g_{C(S^1_\alpha)}=\myd r^2+\alpha^2 r^2\myd\theta^2,\qquad
 0<\alpha\le1 ,
$$
\notationanchor{anglelength}where $S^1_\alpha$ has length $2\pi\alpha$ and $\theta$ has period $2\pi$. This is \cite[Theorem~1.15]{CJN}, after a constant rescaling if needed. Volume convergence gives $\Theta(x)=\alpha$ there. Thus $\angdef$ is the transverse angle deficit divided by $2\pi$ and vanishes on the regular set.

\begin{maintheorem}\label{angle-deficits:first}
For $0<\eps\le1$ we have
$$
 \eps\,\sigma_{\mathrm{ref}}(\sing^k_\eps)\le\pi\mathcal D_{\rm ang}(p).
$$
The two series
$$
 \sum_{j\ge0}\eps_j\,\sigma_{\mathrm{ref}}
    (\sing^k_{\eps_{j+1}}\setminus\sing^k_{\eps_j}),
 \qquad
 \sum_{j\ge0}\eps_j\,\sigma_{\mathrm{ref}}(\sing^k_{\eps_j})
$$
are each at most $2\pi\mathcal D_{\rm ang}(p)$.
\end{maintheorem}

\begin{proof}
Use the same axial and polar coordinates on the tangent unit ball and the Euclidean unit ball. For a shorter angular difference $t\in[0,\pi]$, the two transverse distances are $|r-r'e^{\mathrm i\alpha t}|$ and $|r-r'e^{\mathrm i t}|$. Their difference in absolute value is at most $\pi(1-\alpha)$. Adding the axial component in quadrature does not enlarge this error. This correspondence preserves the center and is onto. Tangent convergence therefore gives, off the same null set and for every $\eps$,
\begin{equation}\label{angle:pointwise}
 x\in\sing^k_\eps\quad\Longrightarrow\quad\eps\le\pi\angdef(x).
\end{equation}
Integrate for a single threshold. The differences are disjoint and on the $j$th difference $\eps_j=2\eps_{j+1}\le2\pi\angdef(x)$. For the second sum use
$$
 \sum_{j\ge0}\eps_j\mathbf1_{\sing^k_{\eps_j}}(x)
 \le\sum_{\{j\mid 2^{-j}\le\pi\angdef(x)\}}2^{-j}
 \le2\pi\angdef(x)
$$
and monotone convergence. The same pointwise argument applies to the convention with unmarked balls.
\end{proof}

On a complete convex polyhedral graph in $\R^3$ of finitely many faces, the integral is bounded by two, since the deficits are the areas of the disjoint interiors of the vertex normal polygons divided by $2\pi$. This elementary identity follows by spherical duality since the interior angles of the normal polygon are $\pi$ minus the corresponding face angles. The same argument with a Euclidean product gives a uniform bound in that product class by slicing the singular flats.

\section{A lower estimate at every radius}

		\begin{lem}\label{angle-deficits:four}
\notationanchor{absolute}There are absolute $\tau,c>0$ with the following property. Suppose a complete convex polyhedral surface has at a vertex $o$ angular deficit $\angtotal$, and its pointed ball of radius $r$ is within $\tau r$ of a Euclidean disk of radius $r$. Its unmarked Gromov--Hausdorff distance from any radius $r$ ball centered at the vertex of a one-symmetric cone is at least $c\angtotal r$.
		\end{lem}

		\begin{proof}
Rescale to $r=1$. Write the comparison cone as $\R\times C(Z)$ and suppose the unmarked distance is less than $\eps$. It suffices to treat small absolute $\eps$ since $\angtotal\le2\pi$. The model ball is then within $\tau+\eps$ of the unit disk.

For $\tau+\eps$ sufficiently small there are unit transverse directions, and for every such direction $\xi$ there is another $\zeta$ at chord distance greater than $3/2$. Indeed, along a sequence converging to the disk, pass to a limit of the two axial endpoints. They give a diameter. Points approximating its perpendicular diameter have axial coordinates tending to zero by subtraction of squared distances to the axial endpoints, and transverse radii tending to one. This gives existence by radial normalization. If unit transverse directions $\xi$ violating the assertion existed along a sequence, their images would converge along a subsequence to one of the perpendicular endpoints since both axial distances are $\sqrt2$. Lifting the opposite endpoint and normalizing gives a transverse direction at chord distance tending to two, a contradiction.

Take a correspondence of distortion at most $3\eps$ and let $(w,t\xi)$ correspond to the vertex $o$ of the given surface. Distances from this point to every point of the model ball are at most $1+3\eps$. The farther axial endpoint gives $|w|\le3\eps$. If $t>0$, use the direction $\zeta$ just found. The squared distance to $(0,\zeta)$ is at least $w^2+1+t^2+t/4$ by the cone formula, since the cosine of the angle is less than $-1/8$. Thus $t\le C\eps$. The correspondence therefore controls the distances from the two centers up to $C\eps$ as well.

Use the two axial endpoints and a transverse pair as above. Each mixed distance is exactly $\sqrt2$, the axial distance is two and the transverse distance is greater than $3/2$. Transfer the four points to the given ball with errors at most $C\eps$ in all distances including radii. Join each to $o$ by a minimizing segment. The angular distance between each pair of initial directions is at least its Euclidean comparison angle by nonnegative curvature of a convex polyhedral surface. Since the radii are $1+O(\eps)$ and all six distances are at least $\sqrt2-C\eps$, the cosine rule bounds every comparison cosine above by $C\eps$. Each angle is therefore at least $\pi/2-C'\eps$. The four cyclic gaps on the circle of directions therefore sum to at least $2\pi-4C\eps$. Its length is $2\pi-\angtotal$, proving the result.
		\end{proof}

		\section{Sharpness on convex graphs}
\begin{maintheorem}\label{angle:sharp}
For each integer $m\ge1$ there exists a complete noncollapsed two-dimensional Ricci limit with nonnegative lower bound, a common positive unit ball volume lower bound and
$$
 \mathcal H^0(\sing^0_{c_0/m}\cap B_1(p))\ge m
$$
for one absolute $c_0>0$.
		\end{maintheorem}

		\begin{proof}
Choose distinct $x_j\in(-1/4,1/4)$ and fix a small positive $h$. Use the convex graph of
$$
 F(x,y)=h\left(|y|+\frac1m\sum_{j=1}^m|x-x_j|\right).
$$
Projection is bi-Lipschitz with inverse constant at most $\sqrt{1+2h^2}$. Hence at every center and every radius the scaled balls are $O(h^2)$-close to disks, using radial truncation in the projected disk. Fix $h$ small enough for Lemma~\ref{angle-deficits:four}. Take $p$ over the origin. The $m$ vertices over $(x_j,0)$ lie in the unit ball. Each subgradient rectangle has sides $2h$ and $2h/m$. Its image under the unit normal map $v\mapsto(-v,1)/\sqrt{1+|v|^2}$ has area at least $4h^2/(m(1+2h^2)^{3/2})$ by the area formula. This is the angular deficit. The preceding lemma now applies simultaneously at all radii.

For completeness smooth each absolute value by replacing $|t|$ with $\sqrt{t^2+\delta^2}$. The graphs are complete convex surfaces of nonnegative curvature with the same slope bound. Intrinsic distances converge locally uniformly. On each fixed planar segment the lifted lengths converge by dominated convergence, including segments in a crease, where the corresponding argument is constant. A shortest path on the polyhedral graph can be approximated in length by finitely many face segments, giving the upper bound. The lower bound follows by compactness of bounded length paths and lower semicontinuity of length in ambient space. Equicontinuity upgrades this to local uniform convergence. The uniform projection bound gives noncollapse.
		\end{proof}

\section{Total angle deficit under noncollapse}

\begin{maintheorem}\label{angle:total}
Using Theorem~\ref{ya:main}, we obtain for every noncollapsed limit as above
\begin{equation}\label{angle:integral}
 \mathcal D_{\rm ang}(p)\le C(n,\lambda,v).
\end{equation}
In particular for $0<\eps\le1$,
\begin{equation}\label{angle:quantitative}
\begin{aligned}
 \eps\,\sigma_{\mathrm{ref}}(\sing^k_\eps)
 &+\sum_{j\ge0}\eps_j\,\sigma_{\mathrm{ref}}
       (\sing^k_{\eps_{j+1}}\setminus\sing^k_{\eps_j})\\
 &+\sum_{j\ge0}\eps_j\,\sigma_{\mathrm{ref}}(\sing^k_{\eps_j})
 \le C(n,\lambda,v).
\end{aligned}
\end{equation}
The power of $\eps$ in the single-threshold estimate is optimal already in dimension two.
\end{maintheorem}

\notationanchor{angmass}We use the proposed scalar curvature bound of Theorem~\ref{ya:main} only in the last step of our argument. Write
$$
 \myd\mu_i^{\rm sc}=(\Scal_{g_i}+n\lambda)\,\myd\vol_{g_i}.
$$
Independently of the integral upper bound of \chapref{curvature-integral}, we prove
\begin{equation}\label{angle:transfer}
 \mathcal D_{\rm ang}(p)\le C(n,\lambda,v)
       +C(n)\liminf_{i\to\infty}\mu_i^{\rm sc}(B_2(p_i)).
\end{equation}
The first term controls points with angle deficit above a fixed dimensional threshold. For smaller deficits we obtain the second term by slicing near a product cone and applying Gauss--Bonnet on disks. The lower bound allows additional curvature measure on the regular set, as in \chapref{curvature-measures}.

\section{A scalar curvature lower bound near a product cone}

\begin{prop}\label{angle:local}
\notationanchor{angthreshold}There is $\delta_{\rm cone}=\delta_{\rm cone}(n)\in(0,1/2)$ with the following property. Let $(M_i^n,g_i,p_i)$ be complete smooth manifolds without boundary with $\Ric_{g_i}\ge-\kappa_i g_i$, $0\le\kappa_i\to0$, converging without collapse to $\R^k\times C(S^1_\alpha)$ based at the origin of the axis. If $1-\alpha<\delta_{\rm cone}$, then
\begin{equation}\label{angle:lower}
 \liminf_{i\to\infty}\int_{B_1(p_i)}\Scal_{g_i}\,\myd\vol_{g_i}
 \ge4\pi\omega_k(1-\alpha).
\end{equation}
\end{prop}

The coefficient is twice the angular deficit in radians times the volume of the unit axial disk, since $\Scal=2K$ on a surface. Adding $n\kappa_i$ to the integrand changes the integral by $o(1)$ by volume comparison. We prove Proposition~\ref{angle:local} in this and the next two sections, using $B_t=B_t(p_i)$ and $\myd V_i=\myd\vol_{g_i}$ on the approximants.

\subsection*{Harmonic coordinates on the approximating manifolds}

\notationanchor{angchart}Put $\beta=1/\alpha$ and on the limit cone take
$$
 F_\alpha=(z,V_\alpha),\qquad V_\alpha=r^\beta(\cos\theta,\sin\theta),
 \qquad z\in\R^k .
$$
The polar Laplacian gives harmonicity off the axis. Integrating by parts on $r>t$ against a compactly supported Lipschitz function, the transverse flux is $O(t^\beta)$ and the axial flux is zero. Thus all components are weakly harmonic across the axis. Almost everywhere
\begin{equation}\label{angle:conegram}
 \Gr(F_\alpha)=\operatorname{diag}(I_k,\beta^2r^{2\beta-2}I_2).
\end{equation}

\notationanchor{angharmonic}We construct harmonic $F_i=(u_i,v_i)$ converging to these particular functions. For a component $w$ of degree $m=1$ or $\beta$, write $\rho=(|z|^2+r^2)^{1/2}$. Take a smooth radial cutoff $\xi$ equal to one up to radius $24$ and zero beyond $30$. Homogeneity gives
$$
 \Delta(\xi w)=\big(\xi''+(n-1+2m)\xi'/\rho\big)w .
$$
Both sides have compact support and the right side is Lipschitz, including at the axis since $\beta\ge1$. By \cite[Lemma~4.30]{CJN} applied on a larger ball we have functions $W_i$ with $W_i\to w$ and $\Delta W_i\to0$ uniformly on $\cb_{20}$. The normalization of volume in that lemma does not affect the Laplacian.

Take the harmonic replacement of $W_i$ on a smooth domain between $\cb_{17}$ and $B_{18}$. The difference has zero trace, so we extend it by zero to the outer ball. Testing its equation against itself and using the Dirichlet Poincar\'e inequality on $B_{20}$ after a fixed rescaling \cite[Theorem~4.24]{CJN} bounds its $L^2$ norm by $C\|\Delta W_i\|_{L^2(B_{18})}=o(1)$. Thus the replacement converges in $L^2$ to $w$ on $B_{17}$. Interior mean value and gradient bounds for harmonic functions give local uniform convergence and a uniform gradient bound on $B_{16}$. Subtracting the values at $p_i$ gives $F_i(p_i)=0$.

For every fixed linear combination $w_i$ of the resulting components, \cite[Proposition~4.29(1),(3)]{CJN} gives convergence of the second and fourth moments of $|\myd w_i|$ on interior balls. Here the gradients are uniformly bounded, the Laplacians vanish, and volume convergence permits the use of $\myd V_i$. In detail, realize the convergence on compact balls in a common metric space. Each weak limit of $|\myd w_i|^2\myd V_i$ has bounded density relative to the limit volume. Its integrals on balls agree with those of $|\myd w|^2$ by the second moment assertion applied also at moving centers. Ball differentiation identifies the density. Convergence of the fourth moments gives convergence of the $L^2$ norms of these squares. By polarization,
\begin{equation}\label{angle:gram}
 \Gr(F_i)\longrightarrow\Gr(F_\alpha)\quad
       \text{strongly in }L^2\text{ on }B_{10}.
\end{equation}
The entries on the right have continuous representatives by \eqref{angle:conegram}, so one may equally compare with continuous extensions in the common realization.

\notationanchor{angjac}Bochner's identity for a harmonic component $w_i$ gives
$$
 \tfrac12\Delta|\myd w_i|^2
 \ge|\hess w_i|^2-\kappa_i|\myd w_i|^2 .
$$
Testing against interior cutoffs with uniformly bounded Laplacian \cite[Section~4]{CJN} gives $\|\hess F_i\|_{L^2(B_{12})}\le C$. For an axial component $u_i^a$ subtract one from its squared gradient before pairing with the Laplacian of the cutoff inside $B_{10}$. Equations \eqref{angle:conegram} and \eqref{angle:gram} then give $\|\hess u_i\|_{L^2(B_3)}=o(1)$. The positive part of $|\myd u_i^a|^2-1$ has Laplacian bounded below by $-C\kappa_i$ in distributions. The mean value inequality and Hadamard's inequality imply
\begin{equation}\label{angle:axial}
 J_i=|\myd u_i^1\wedge\cdots\wedge\myd u_i^k|,\qquad
 \sup_{B_3} J_i\le1+o(1),\qquad J_i\to1\ \text{in }L^2(B_3).
\end{equation}
The last conclusion follows also from the axial Gram matrices. For $k=0$ the axial terms are absent. Set $J_i=1$, take the axial cutoff identically one and interpret integration in $z$ as evaluation at the single point of $\R^0$.

\subsection*{Why the slices are disks}

For $1-\alpha$ sufficiently small depending only on $n$, $F_i$ is eventually a diffeomorphism of $B_2$ onto its image. Otherwise choose $\alpha_j\to1$ with a counterexample sequence for each $\alpha_j$. In the $j$th sequence choose a failing index so late that $\kappa_i<1/j$, the pointed $10$-ball is within $1/j$ of the corresponding cone ball and the squared Gram error from the identity has integral within $1/j$ of its limit. This is possible by \eqref{angle:gram}. The resulting diagonal sequence converges on that ball to the Euclidean ball and its Gram error tends to zero by \eqref{angle:conegram} and dominated convergence. Lemma~\ref{ya:coordinates} gives a contradiction. The same proof works in dimension two. The doubling of mean squared gradients there uses the Euclidean blow-up and interior harmonic estimates. Its iteration excludes critical points and the normalized maps at any shrinking scales limit to orthogonal maps, excluding two distinct points with the same image. Fix $\delta_{\rm cone}$ accordingly.

Fix $0<b<1$ and then $a>0$ with $b^2+a^{2/\beta}<1$. The closed cylinder
$$
 \{(z,v)\in\R^k\times\R^2\mid |z|\le b,\ |v|\le a\}
$$
misses $F_\alpha(\partial B_1)$ by a positive distance. It therefore misses $F_i(\partial B_1)$ for large $i$. This last set contains the boundary of the open image $F_i(B_1)$ by compactness and local invertibility. The cylinder is connected and contains $F_i(p_i)=0$, hence lies in $F_i(B_1)$ and its inverse image in the chart is compactly contained in $B_1$. For every $|z|\le b$ and $0<t\le a$, the portion of $\{u_i=z\}$ with $|v_i|\le t$ in this chart is a smooth closed disk.

\section{Scalar curvature on the harmonic slices}

Suppress the index $i$ in the local calculations. Write $\Sigma=\{u=z\}$, $H=(T\Sigma)^\perp$, $T=\Ric+\kappa_i g$ and $J=J_i$. Use $\mathrm{II}$ for the second fundamental form of the slice, $K_\Sigma$ for its intrinsic Gaussian curvature and $R_H$ for twice the sum of the sectional curvatures of the coordinate planes in an orthonormal basis of $H$.

\begin{lem}\label{angle:slicetrace}
For any nonnegative smooth functions $\phi=\phi_i$ supported in $B_{3/2}$ with uniformly bounded values and first derivatives,
\begin{equation}\label{angle:slicelimit}
 \int \phi J\Scal\,\myd V
       =2\int\phi J K_\Sigma\,\myd V+o(1).
\end{equation}
\end{lem}

\begin{proof}
For $k=0$ this is the identity $\Scal=2K_\Sigma$. For $k\ge1$ we use the local identities in the proof of Lemma~\ref{ya:weighted}. At fixed $\alpha<1$ only the axial Hessians are known to tend to zero. We give the estimates for this situation.

At a given point rotate the axial components by a constant orthogonal transformation and take an orthonormal frame with $\nabla u^a=s_a e_a$ for $1\le a\le k$. The $s_a$ are positive and bounded above. In \eqref{ya:lap-jac} the sum of squares dominates $|\mathrm{II}|^2$ because
$$
 \ip{\mathrm{II}(e_\gamma,e_\nu)}{e_a}
       =-\hess u^a(e_\gamma,e_\nu)/s_a\qquad(\gamma,\nu>k).
$$
Multiplication by $J$ bounds the absolute value of the remaining quadratic sum by $C|\hess u|^2$, since $J/(s_as_b)$ is bounded for distinct indices. Also $|\myd J|\le C|\hess u|$. Integration by parts gives
\begin{equation}\label{angle:second}
 \begin{aligned}
 0\le\int\phi J(\tr_H T+|\mathrm{II}|^2)\,\myd V
 &\le C\int\big(|\myd\phi|\,|\hess u|
      +\phi|\hess u|^2+\kappa_i\phi J\big)\,\myd V\\
 &=o(1).
 \end{aligned}
\end{equation}

If $k=1$ then $R_H=0$. For $k\ge2$, use the curvature contraction $C_A$ of \chapref{curvature-integral} with $A=\myd u$. In the singular frame the inverse on a normal pair contributes $(s_a^2+s_b^2)^{-1}$. As proved before \eqref{ya:commute}, if $s\le t$ are the smallest two singular values, $|C_A|\le Cs$ and $|\nabla C_A|\le C|\hess u|$. The factor $s$ absorbs the possible growth of the derivative of the normal projection. Commuting derivatives by \eqref{ya:commute} and integrating by parts as in the first inequality of \eqref{ya:normal-sec} yields
$$
 \left|\int\phi J R_H\,\myd V\right|
 \le C\int\big(|\myd\phi|\,|\hess u|+\phi|\hess u|^2\big)\,\myd V=o(1).
$$
Finally, the Gauss equation gives
$$
 \Scal=2\tr_H\Ric-R_H+2K_\Sigma-|\tr\mathrm{II}|^2+|\mathrm{II}|^2 .
$$
Use \eqref{angle:second}, $|\tr\mathrm{II}|^2\le2|\mathrm{II}|^2$ and $\kappa_i\to0$ to conclude.
\end{proof}

\section{Boundary curvature of the disks}

\notationanchor{angweights}Take $0\le\eta\le1$ smooth with compact support in $B_b^k$ and a smooth nonincreasing $\psi$ equal to one near zero and zero on a neighborhood of $[a,\infty)$. In the chart write
$$
 L=|v_i|,\qquad \chi=\eta(u)\psi(L),\qquad
 f_{\partial}=\eta(u)(-\psi'(L)).
$$
Extend both weights by zero. They are supported in $B_1$ and have uniformly bounded gradients for fixed cutoffs. On the support of $f_{\partial}$, $L$ is bounded below by a fixed positive number.

On a slice let $\tau$ be a unit tangent to the curve $L=t>0$. Its signed geodesic curvature, with the sign positive for a Euclidean circle bounding a disk, is $\hess_\Sigma L(\tau,\tau)/|\nabla_\Sigma L|$. The denominator is nonzero by the coordinate property. Apply Gauss--Bonnet to the disk $L\le t$, integrate against $-\psi'(t)\,\myd t$ and then against $\eta(z)\,\myd z$. Coarea for $L$ on each slice cancels the denominator. Coarea for $u$ gives
\begin{equation}\label{angle:gb}
 \int\chi J K_\Sigma\,\myd V
   =2\pi\int_{\R^k}\eta\,\myd z
       -\int f_{\partial}J\,\hess_\Sigma L(\tau,\tau)\,\myd V .
\end{equation}
Here the Euler characteristic is one for every disk and $\int_0^a-\psi'(t)\,\myd t=1$. We can replace $\hess_\Sigma L$ in the last integral by the ambient Hessian at cost $o(1)$. Indeed the restriction formula bounds the error by $C\int_{B_1}J|\mathrm{II}|\,\myd V$, which tends to zero by \eqref{angle:second} with a larger cutoff and Cauchy--Schwarz.

\subsection*{Evaluation from the first derivatives}

\notationanchor{angradial}On an annulus in $B_{3/2}$ containing the support of $f_{\partial}$ and separated from $L=0$, set
$$
 Y_a=\nabla u^a,\qquad Z_L=\nabla L,\qquad
 q_\alpha(L)=\beta^2 L^{2-2/\beta},\qquad
 E_L=|Z_L|^2-q_\alpha(L).
$$
Write $q=q_\alpha(L)$ and $q'=q_\alpha'(L)$. By \eqref{angle:gram}, $E_L$, $\ip{Z_L}{Y_a}$ and $|\myd v_i|^2-2q$ tend to zero in $L^2$ there. The squared norm of $\myd v_i$ is the sum for the two components. Their harmonicity gives
$$
 \Delta L=\frac{|\myd v_i|^2-|Z_L|^2}{L}
        =\frac qL+o_{L^2}(1),\qquad
 \|\Delta L\|_\infty+\|\hess L\|_2\le C .
$$
For the Hessian bound differentiate $|v_i|$ twice, using the uniform gradient bounds and the $L^2$ bounds on $\hess v_i$.

On the same annulus we have the tensor identity up to a strong $L^2$ error
\begin{equation}\label{angle:project}
 J\tau\otimes\tau
    =g^{-1}-\sum_{a=1}^k Y_a\otimes Y_a
           -q^{-1}Z_L\otimes Z_L+o_{L^2}(1).
\end{equation}
Indeed $\tau\otimes\tau$ projects onto the orthogonal complement of the displayed vectors. Their Gram matrix tends in $L^2$ to $\operatorname{diag}(I_k,q)$ in the sense that the difference tends to zero on the approximants. Where the difference is small, the projection formula is uniformly Lipschitz in the matrix because $q$ has a positive lower bound. The complementary set has volume tending to zero and both tensors are bounded there. Now use $J\to1$ from \eqref{angle:axial}.

Pair \eqref{angle:project} with $\hess L$ and integrate with weight $f_{\partial}$. The $L^2$ error contributes $o(1)$. As $\Div Y_a=0$, the axial terms satisfy
$$
\begin{aligned}
 \int f_{\partial}\hess L(Y_a,Y_a)\,\myd V
  &=-\int\big(Y_a(f_{\partial})\ip{Z_L}{Y_a}
       +f_{\partial}\hess u^a(Y_a,Z_L)\big)\,\myd V\\
  &=o(1).
\end{aligned}
$$
For the radial term, $2\hess L(Z_L,Z_L)=Z_L(E_L)+q'|Z_L|^2$ yields
$$
\begin{aligned}
 2\int\frac{f_{\partial}}q\hess L(Z_L,Z_L)\,\myd V
 &=\int\frac{f_{\partial}}q q'|Z_L|^2\,\myd V
       -\int E_L\Div\left(\frac{f_{\partial}}q Z_L\right)\,\myd V\\
 &=\int f_{\partial}q'\,\myd V+o(1).
\end{aligned}
$$
The divergence is uniformly bounded by the bounds on $\Delta L$, the cutoffs and $q^{-1}$. Consequently the boundary term in \eqref{angle:gb} equals
\begin{equation}\label{angle:boundary}
 \int f_{\partial}\left(\frac qL-\frac{q'}2\right)\,\myd V+o(1)
 \longrightarrow 2\pi\alpha\int_{\R^k}\eta(z)\,\myd z .
\end{equation}
Indeed the weights converge uniformly on the interior cylinder and vanish near its outer boundary. In the limit $L=r^\beta$, the expression in parentheses is $\beta r^{\beta-2}$, the volume element is $\alpha r\,\myd r\,\myd\theta\,\myd z$, and
$$
 \int_0^\infty(-\psi'(r^\beta))\beta r^{\beta-1}\,\myd r=1 .
$$

\begin{proof}[Conclusion of the proof of Proposition~\ref{angle:local}]
Equations \eqref{angle:slicelimit}, \eqref{angle:gb} and \eqref{angle:boundary} give
$$
 \lim_i\int\chi_iJ_i\Scal_{g_i}\,\myd V_i
    =4\pi(1-\alpha)\int_{\R^k}\eta\,\myd z .
$$
Since $0\le\chi_iJ_i\le1+o(1)$ and $\Scal_{g_i}+n\kappa_i\ge0$, the right side is at most the lower limit of the unweighted integrals of $\Scal_{g_i}+n\kappa_i$ on $B_1(p_i)$. Exhaust $B_b^k$ by the axial cutoffs and then let $b\uparrow1$, choosing $a$ for each $b$ before taking the limit in $i$. This proves \eqref{angle:lower}.
\end{proof}

\section{Points with a fixed positive angle deficit}

Return to the original noncollapsed limit. We first show that the region not covered by Proposition~\ref{angle:local} has bounded $\HH^k$ measure. The same argument gives finiteness at every fixed positive threshold.

\begin{lem}\label{angle:threshold}
\notationanchor{anglarge}For $0<d_*<1$ put
$$
 E_{\rm ang}(d_*)=\{x\in B_1(p)\mid\angdef(x)\ge d_*\}.
$$
Then $\HH^k(E_{\rm ang}(d_*))\le C(n,\lambda,v,d_*)$.
\end{lem}

\begin{proof}
Put $K=-\lambda/(n-1)$ and let $V_K(t)$ denote the volume of a ball of radius $t$ in the simply connected $n$-dimensional space form of curvature $K$. For $x\in E_{\rm ang}(d_*)$ and $0<t\le1$, Bishop--Gromov comparison yields
\begin{equation}\label{angle:comparison}
 \frac{v}{V_K(2)}\le\frac{\HH^n(B_t(x))}{V_K(t)}
     \le\Theta(x)\le1-d_* .
\end{equation}

We claim there are $\rho,\tau>0$ depending only on $n,\lambda,v,d_*$ such that no ball $B_t(x)$ at these points is $(n-1,\tau)$-symmetric in the sense of \cite[Definition~1.3]{CJN} for $0<t\le\rho$. Otherwise choose a sequence of such centers, allowing the spaces to vary, with scales $t_j\downarrow0$ and symmetry errors tending to zero in units of $t_j$. In those units pass to a pointed limit $(Y,o)$. The lower bound in \eqref{angle:comparison} ensures noncollapse. By choosing a sufficiently late smooth approximant at each stage we obtain a noncollapsed Ricci limit with lower bound zero. For every $0<s<1$, volume convergence and \eqref{angle:comparison} give
$$
 \HH^n(B_s^Y(o))\le(1-d_*)\omega_n s^n .
$$

The closed unit ball in $Y$ is a limit of unit vertex balls in products $\R^{n-1}\times C(Z_j)$. We describe the part of these products that survives in $Y$. In the unmarked correspondences, a point $(w_j,\zeta_j)$ corresponding to $o$ has distances at most $1+o(1)$ to the two opposite axial endpoints $\pm e_1$. Averaging their squares gives
$$
 1+|w_j|^2+d_{C(Z_j)}(\zeta_j,o_{Z_j})^2\le1+o(1),
$$
where $o_{Z_j}$ is the cone vertex. Hence the vertices converge to $o$. Mark a countable dense set in the axial disk of radius $1/2$ including its center. After a diagonal passage their mutual distances give an isometric embedding of the entire closed disk into $Y$.

At a marked point, every closed ball of radius $s<1/4$ in the product is isometric by translation to the corresponding ball about the vertex. These subballs converge to the full closed $s$-balls about the limiting points. Indeed they lie in the interior of the unit balls, and an excess of $o(1)$ in distance to the subball center can be removed by moving radially in the product about its axial point, or along a minimizing segment in $Y$. The same isometries of balls hold at every point of the embedded disk by continuity in the center. The density bound at $o$ therefore makes the entire disk singular. This contradicts $\dim_{\HH}\sing(Y)\le n-2$ by \cite[(1.7)]{CJN}. The claim follows.

Shrink $\rho$ so that $\rho\le1$ and $\lambda\rho^2\le n-1$. Cover $B_1(p)$ by a bounded number of $\rho$-balls centered in $B_1(p)$ using volume comparison. In units of $\rho$, the unit balls about these centers have volumes bounded below by $v V_K(\rho)/(\rho^n V_K(2))$. Half this lower bound holds on sufficiently late smooth approximants. In each rescaled ball the points under consideration belong to the quantitative $k$-stratum with parameter $\tau$ at all scales up to one. Apply \cite[Theorem~1.9, formula~(1.15)]{CJN}, multiply by $\rho^k$ and sum.
\end{proof}

\section{Summing the small deficits on one approximating sequence}

Outside a Borel $\HH^k$-null set the product tangent description holds. Fix such a point $x$ with $0<\angdef(x)<\delta_{\rm cone}$, and any $x_i\in M_i$ converging to $x$ in a common realization. Then
\begin{equation}\label{angle:double}
 \liminf_{r\downarrow0}\liminf_{i\to\infty}
       \frac{\mu_i^{\rm sc}(B_r(x_i))}{\omega_k r^k}
       \ge4\pi\angdef(x).
\end{equation}
If this failed, we could choose $r_j\downarrow0$ with the inner lower limit below the right side by a fixed positive amount. For each $j$ choose an arbitrarily late $i(j)$ retaining half that gap, with the smooth ball of radius $j$ in units of $r_j$ within $1/j$ of the corresponding rescaled ball in $X$ centered at $x$. These smooth rescalings converge on every fixed ball to the unique tangent at $x$. Their lower bound parameter is $\lambda r_j^2$ and the shifted scalar curvature integral scales by $r_j^{-k}$. This contradicts Proposition~\ref{angle:local}. The order of the limits in \eqref{angle:double} is essential. At a fixed smooth index the displayed ratio tends to zero as $r\downarrow0$.

\begin{proof}[Proof of \eqref{angle:transfer}]
\notationanchor{anglayers}Let $E_m$ consist of the preceding points in $B_1(p)$ with
$$
 2^{-m-1}<\angdef(x)\le2^{-m},\qquad m\ge0 .
$$
These Borel layers have finite $\HH^k$ measure by Lemma~\ref{angle:threshold}. No bound uniform in $m$ is needed here. Fix finitely many layers and compact subsets $K_m\subset E_m$. Omit empty sets and take $0<\gamma<1/4$ smaller than one third of every distance between distinct compact sets in the family.

At every $x\in K_m$ take arbitrarily small radii $r<\gamma$ such that
$$
 \liminf_i\mu_i^{\rm sc}(B_{r/2}(x_i))\ge c(n)2^{-m}r^k
$$
by \eqref{angle:double}. The fivefold covering lemma on each compact set gives disjoint balls $B_{r_l}(x_l)$ whose fivefold dilates cover it. The selected balls from different layers are disjoint as well. Write $m_l$ for the layer of $x_l$.

Fix any finite subfamily. As $X$ is geodesic, distances between distinct centers are at least the sums of their radii. Thus the corresponding half-radius balls in $M_i$ are eventually disjoint and lie in $B_2(p_i)$, simultaneously for all members of the subfamily. Positivity gives
$$
 c(n)\sum_l 2^{-m_l}r_l^k
 \le\sum_l\liminf_i\mu_i^{\rm sc}(B_{r_l/2}(x_{l,i}))
 \le\liminf_i\mu_i^{\rm sc}(B_2(p_i)).
$$
Taking the supremum over finite subfamilies gives the same bound for the whole sum. Use the fivefold balls of diameter at most $10\gamma$ in the definition of Hausdorff measure, then let $\gamma\downarrow0$. This yields
$$
 \sum_m2^{-m}\HH^k(K_m)\le C(n)\liminf_i\mu_i^{\rm sc}(B_2(p_i)).
$$
By inner regularity on each of the finitely many layers we may replace $K_m$ by $E_m$. Increase the number of layers and apply monotone convergence. For $k=0$ the argument counts points. Finally,
$$
 \mathcal D_{\rm ang}(p)\le
 \HH^k(E_{\rm ang}(\delta_{\rm cone}))
       +\sum_{m\ge0}2^{-m}\HH^k(E_m).
$$
Lemma~\ref{angle:threshold} at the dimensional threshold completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{angle:total}]
Volume convergence gives $\vol_{g_i}B_1(p_i)\ge v/2$ for large $i$. For $\widehat g_i=g_i/4$ the Ricci lower bound parameter is $4\lambda$, and the unit ball has volume at least $2^{-n-1}v$. Apply Theorem~\ref{ya:main} to this ball and use its Bishop--Gromov volume upper bound. Returning to the original metric gives
$$
 \mu_i^{\rm sc}(B_2^{g_i}(p_i))
 =2^{n-2}\int_{B_1^{\widehat g_i}(p_i)}
   (\Scal_{\widehat g_i}+4n\lambda)\,\myd\vol_{\widehat g_i}
 \le C(n,\lambda,v).
$$
Now \eqref{angle:transfer} gives \eqref{angle:integral} and Theorem~\ref{angle-deficits:first} gives \eqref{angle:quantitative}. Sharpness follows from Theorem~\ref{angle:sharp}.
\end{proof}
\hypersetup{bookmarksdepth=0}

\chapter{Measure contraction and the Bochner inequality}\label{ch:directional-comparison}

Cheeger and Colding \cite[Appendix~2, pp.~471--477]{CheegerColdingI} discuss how to prove rigidity under synthetic curvature hypotheses. They emphasize the role of Bochner's formula in splitting. For the finite-dimensional $\RCD$ splitting theorem see \S\ref{earlier:synthetic}, and for its almost splitting formulation see \cite[Theorems~1.4--1.5]{GS}. The question here is a separate implication suggested by that discussion.

\notationanchor{mcp}For $s>1$, the measure contraction property $\mathrm{MCP}(0,s)$ compares a set with its contraction toward one point. In the examples below the contraction at time $t$ is unique almost everywhere and injective there for $0<t\le1$. Its weighted Jacobian must be at least $t^s$. Does this comparison, together with quadratic Cheeger energy and $\Lt_\mu d_p\le (s-1)\mu/d_p$ off every pole $p$, imply any Bochner lower bound?

The limitation of these hypotheses is already visible on the sub-Riemannian Heisenberg group with Haar measure. In dimension three it satisfies $\mathrm{MCP}(0,5)$ \cite{Juillet}. Its energy is quadratic, it satisfies the distance comparison, and despite containing a line it admits no isometric splitting \cite[Corollary~4.19 and Remark~7.2]{CavMondino}. Below we test the Bochner inequality directly in dimension one. Even the segment inequality survives on the interval.

\section{The weighted interval}

For $a=1$ the density below is the translate of the symmetric model on $[0,2]$ in Han and Milman \cite[Definition~4.4 and Remark~4.5]{HanMilman}. It occurs, up to normalization, in Cavalletti and Santarcangelo \cite[(3.2) and Lemma~3.4]{CavSan}, who show that the model fails the corresponding curvature-dimension condition. We compute the negative atom that excludes every curvature lower bound, including on small neighborhoods of the midpoint.

\begin{maintheorem}\label{interval:bochner}
\notationanchor{weighted}Let $X=[-1,1]$ with the Euclidean distance and $\myd\mu=w\,\myd x$, where
$$
 w(x)=1+a|x|,\qquad 0<a\le1 .
$$
For every $p\in X$, every Borel set $A\subset X$ and $0<t\le1$,
$$
 \mu((1-t)p+tA)\ge t^2\mu(A),\qquad
 \Lt_\mu d_p\le\frac{1}{d_p}\,\mu\quad\text{on }X\setminus\{p\}.
$$
The second inequality holds as an inequality of measures. The Dirichlet energy is quadratic. Nevertheless the integrated Bochner inequality fails for every $K\in\R$ and every $1\le N\le\infty$, even on arbitrarily small neighborhoods of zero.
\end{maintheorem}

\begin{proof}
Write $z=(1-t)p+tx$. The triangle inequality gives
$$
 w(z)-tw(x)\ge(1-t)(1-a|p|)\ge0 .
$$
Multiplying by the Jacobian $t$ and integrating over $A$ proves measure contraction with parameters $(0,2)$.

Since $1\le w\le2$, the weighted and unweighted Sobolev norms are equivalent. On Lipschitz functions the metric slope equals the absolute derivative almost everywhere. Smooth approximation and weak lower semicontinuity therefore identify the relaxed energy with the quadratic form
$$
 \int_X |f'|^2\,\myd\mu,\qquad f\in W^{1,2}([-1,1]).
$$
\notationanchor{weightedlap}For $d_p(x)=|x-p|$, integration by parts against tests supported off $p$ gives
$$
 \Lt_\mu d_p
 =\operatorname{sign}(x-p)w'(x)\,\myd x
     -w(-1)\delta_{-1}-w(1)\delta_1
 \quad\text{on }X\setminus\{p\},
$$
with any term at $p$ omitted. Continuity of $w$ excludes an additional atom at zero when $p\ne0$. The endpoint terms are nonpositive and the interior density relative to $\mu$ is bounded above by
$$
 \frac{a}{1+a|x|}\le\frac{1}{1+|x|}\le\frac{1}{d_p(x)} .
$$

\noindent\notationanchor{generator}\textit{Failure of the Bochner inequality.}
Write $L_w u=w^{-1}(wu')'$ for the generator with Neumann boundary conditions and $\Gamma(u)=|u'|^2$. The integrated inequality with parameters $K,N$ would give
\begin{equation}\label{interval:weak}
 \frac12\int_X\Gamma(u)L_w\phi\,\myd\mu
 -\int_X\phi u'(L_wu)'\,\myd\mu
 \ge\int_X\phi\left(K\Gamma(u)+\frac{(L_wu)^2}{N}\right)\myd\mu
\end{equation}
for $u\in D(L_w)$ with $L_wu\in W^{1,2}(X,\mu)$ and bounded nonnegative $\phi\in D(L_w)$ with bounded $L_w\phi$.

Fix any open interval $I$ containing zero with $\overline I\subset(-1,1)$. Choose $\eta\in C_c^\infty(I)$ equal to one near zero and put
$$
 u(x)=\eta(x)\int_0^x\frac{\myd s}{w(s)} .
$$
On a smaller interval about zero, $wu'=1$ and $L_wu=0$. Away from zero the function is smooth. Thus $u$ is Lipschitz, belongs to the generator domain and has $L_wu\in C_c^\infty(I)$. Take $\phi\in C_c^\infty(I)$ with $0\le\phi\le1$, equal to one near zero and supported in the interior of $\{\eta=1\}$. Then $L_w\phi$ is also smooth and compactly supported in $I$.

On the support of $\phi$ we have $\Gamma(u)=w^{-2}$. The flux
$$
 w(w^{-2})'=-\frac{2a\operatorname{sign}(x)}{w^2}
$$
has a jump of $-4a$ at zero. Integrating by parts on the two sides of zero gives
$$
 \frac12\int_X \Gamma(u)L_w\phi\,\myd\mu
 =\int_X\phi\,\frac{2a^2}{w^3}\,\myd x-2a\phi(0).
$$
All terms involving $L_wu$ in \eqref{interval:weak} vanish on the support of $\phi$. Consequently \eqref{interval:weak} would imply
$$
 \int_X\phi\,\frac{2a^2}{w^3}\,\myd x-2a
 \ge K\int_X\frac{\phi}{w}\,\myd x .
$$
As the supports of the tests shrink to zero the two integrals tend to zero, leaving $-2a\ge0$. This contradiction also excludes the inequality with $N=\infty$, in which the squared Laplacian term is omitted.
\end{proof}

\section{The segment inequality}

Cheeger and Colding \cite[pp.~473--474]{CheegerColdingI} discuss the segment inequality and a spectral gap on compact spaces. Under a symmetry hypothesis on the choice of geodesics, von Renesse \cite{Renesse} obtains a segment inequality from measure contraction.

The same interval satisfies a segment inequality. For an interval $J\subset X$ of length $D_J$ and a nonnegative Borel function $g$, put $z_t=(1-t)x+ty$. For fixed $x\in J$ and $t\ge1/2$, measure contraction gives
$$
 \int_J g(z_t)\,\myd\mu(y)\le t^{-2}\int_J g\,\myd\mu .
$$
Reversing the endpoints for $t\le1/2$ and using $\int_{1/2}^1t^{-2}\,\myd t=1$ gives
$$
 \int_{J\times J}\int_{[x,y]}g\,\myd s\,\myd\mu(x)\,\myd\mu(y)
 \le2D_J\,\mu(J)\int_Jg\,\myd\mu .
$$

\section{Failure on every open arc}

\begin{prop}
For each $s>1$ the unit-length circle admits a positive density $w$ of class $C^{1,\alpha}$ for every $0<\alpha<1$ such that $\mu=w\,\myd x$ satisfies $\mathrm{MCP}(0,s)$ and
$$
 \Lt_\mu d_p\le (s-1)d_p^{-1}\mu\quad\text{off }p
$$
for every $p$. Its energy is quadratic. On no nonempty open arc does \eqref{interval:weak} hold for any $K\in\R$ and $1\le N\le\infty$.
\end{prop}

\begin{proof}
\notationanchor{circleweight}Write the circle as $\R/\Z$. Choose a singular probability measure $\sigma$ of full support with $\sigma(J)\le C_\alpha |J|^\alpha$ for every arc $J$ and every $0<\alpha<1$. To construct it on $[0,1]$, start with the full interval and keep the two end intervals of length $\ell_j=2^{-j}/(j+1)$ in each interval of generation $j-1$. Give each interval of generation $j$ mass $2^{-j}$. The total length tends to zero. An interval of length $r$ with $\ell_{j+1}<r\le\ell_j$ meets at most two generation $j$ intervals, so its mass is at most $2^{1-j}\le C_\alpha r^\alpha$. Project to the circle and sum translates by a dense sequence of rotations with weights $2^{-i}$, $i\ge1$. The union of the translated null sets is null, and the arc bound persists.

Choose a periodic $V$ with distributional second derivative $V''=c(\sigma-\myd x)$, $c>0$. Indeed the primitive of this measure is periodic and $\alpha$-H\"older for every $\alpha<1$. Subtract its mean before integrating once more. Take $c$ small enough that $\|V'\|_\infty\le 2(s-1)$ and set $w=e^V$. As on the interval the energy is quadratic. Off $p$ the absolutely continuous part of $\Lt_\mu d_p$ has density $\pm V'$ relative to $\mu$, and the atom at the antipode is negative. Since $d_p\le1/2$, this proves the comparison. In signed arclength $x$ centered at $p$, contraction sends $x$ to $tx$ except for the null ambiguity at the antipode. Put $w_p(x)=w(p+x\bmod 1)$. For $0<t\le1$,
$$
 t\,w_p(tx)/w_p(x)\ge t e^{-(s-1)(1-t)}\ge t^s .
$$
The map is injective off the antipode, so integration proves measure contraction.

In any proper open arc use the coordinate $h(x)=\int_{x_0}^x w(y)^{-1}\,\myd y$. Take $u=\zeta(h)$ with $\zeta$ smooth, compactly supported in the coordinate interval and equal to the identity on a smaller interval. Such tests have $L_wu=\zeta''(h)/w^2\in C^1$. Test inside the smaller interval with nonnegative $\phi=\psi(h)$ of the same regularity and compact support. There $L_wu=0$, and integration by parts gives
$$
 \tfrac12\big(w(w^{-2})'\big)'
 =-\big(V'/w\big)'=\frac{(V')^2+c}{w}\,\myd x-\frac{c}{w}\,\sigma .
$$
The derivative is a measure. Nonnegative tests of the stated form approximate every nonnegative continuous function of compact support uniformly with supports in a common compact subarc, by smoothing in $h$. Thus \eqref{interval:weak} would bound this measure below by $K w^{-1}\myd x$. Its negative singular part charges every open subarc, a contradiction.
\end{proof}

\chapter{The Cayley plane and smooth approximation}\label{ch:alexandrov}

Cheeger and Colding \cite[Appendix~2, p.~470]{CheegerColdingI} ask whether every Alexandrov space $X$ of curvature at least $H$ is a Gromov--Hausdorff limit of smooth manifolds of some fixed finite dimension $N(X)$ with sectional curvature at least $c(X)H>-\infty$. Both the dimension and the lower bound may depend on $X$. We give a proposed negative answer using one compact space.

\notationanchor{caymodel}Let $Q=\mathbb O P^2$ be the Cayley projective plane with its symmetric metric of minimum sectional curvature one. It has diameter $\pi/2$. Its spherical suspension $X=\operatorname{Susp}(Q)$ has dimension $17$ and Alexandrov curvature at least one \cite[\S\,4]{BGP}. For this example Petersen, Wilhelm and Zhu \cite[Theorem~3]{PWZ} exclude every fixed lower bound $\kappa>1/4$. Kapovitch \cite[Theorem~1.5(b) and Remark~1.6]{KapCollapse} shows that even with an arbitrary finite lower bound one needs $N\ge25$.

\begin{maintheorem}\label{cay:main}
For every positive integer $N$ and every $\kappa\in\R$, there is no sequence of complete connected smooth Riemannian $N$-manifolds without boundary satisfying
$$
 \sec_{M_i}\ge\kappa,\qquad M_i\xrightarrow{\mathrm{GH}}\operatorname{Susp}(Q).
$$
In fact the vertex of $C(Q)$ cannot be the base point of a pointed limit isometric to this cone under the same dimension and curvature bounds.
\end{maintheorem}

\section{Reduction to three geometric assertions}

We write $\mathrm{CBB}(\kappa)$ for the Alexandrov lower curvature bound. All Alexandrov spaces under consideration are finite dimensional and complete unless an open subset is specified. Thus closed bounded subsets are compact. A short map is $1$-Lipschitz. A set is totally convex if every minimizing segment between its points lies in the set. For a closed totally convex set the restricted metric agrees with its intrinsic metric, and its boundary will mean its intrinsic Alexandrov boundary. We use the compactness, comparison, dimension and splitting theorems of Alexandrov geometry \cite{BGP,AKP}.

\notationanchor{cayprod}Fix $N$. Call a pointed space \emph{realizable} if it is a pointed limit of manifolds as in Theorem~\ref{cay:main} of this dimension with $\sec_{M_i}\ge-\eta_i$ for some $\eta_i\downarrow0$. It is $\mathrm{CBB}(0)$ and has dimension at most $N$. Write $r^{-1}Y$ for the space with distances divided by $r$. Put
$$
 X_k=\R^k\times C(Q),\qquad O=(0,o),\qquad k\ge0,
$$
where $o$ denotes the cone vertex. Realizability is preserved by change of base point, fixed rescaling and pointed limits. Indeed choose approximating points for the new base point. Dividing distances by $r$ multiplies sectional curvature by $r^2$. For a sequence of pointed limits choose one manifold from the $j$th sequence with curvature at least $-1/j$ and error less than $1/j$ on the pointed closed ball of radius $j$. This suffices on each smaller fixed ball by shortening minimizing segments at its boundary. In particular, tangent cones and asymptotic cones of realizable spaces are realizable.

At a pole of the suspension the distance is given by
$$
 \cos d_X((r,a),(s,b))=\cos r\cos s+\sin r\sin s\cos d_Q(a,b).
$$
Replacing $r,s$ by $\lambda r,\lambda s$ and dividing the squared distance by $\lambda^2$ gives the limit $r^2+s^2-2rs\cos d_Q(a,b)$ uniformly on bounded radial intervals. Thus the tangent cone is $C(Q)$. If the suspension or the pointed cone were approximable as in the theorem, take $\lambda_j\downarrow0$ and then an approximant with error below $\lambda_j/j$ on the ball of radius $j\lambda_j$ about the chosen point. The new lower bound $\lambda_j^2\kappa$ tends to zero. Hence $X_0$ would be realizable.

We first give the argument using three assertions proved below.
\begin{itemize}
\item By Proposition~\ref{cay:dimension}, realizable metric cones converging at their vertices to $X_k$ eventually have dimension $17+k$.
\item By Proposition~\ref{cay:link}, a compact $16$-dimensional $\mathrm{CBB}(1)$ space sufficiently close to $Q$ is isometric to $Q$ if a closed subset maps onto $Q$ by a short map.
\item By Theorem~\ref{cay:rigidity}, if a complete $\mathrm{CBB}(0)$ space $Y^n$ has asymptotic cone $C(Q)$, then $n\ge17$. Equality gives $Y\cong C(Q)$ isometrically. For $n>17$ a tangent cone or an iterated tangent cone is isometric to $X_{n-17}$. Boundary is allowed.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{cay:main}]
Assume the three assertions above and suppose that $X_0$ is realizable. Choose the largest $k$ for which $X_k$ is realizable. Such a $k$ exists since $17+k\le N$. Take a realizing sequence $(M_i,d_i,p_i^0)\pGH (X_k,O)$.

\smallskip\noindent\textit{Locating the center.}
Choose a frame $a,b,c\in Q$, meaning three points at pairwise distance $\pi/2$. No point is at distance $\pi/2$ from all three, as we verify in Section~\ref{cay:plane}. Mark points $x_i^y$ approximating $(0,1,y)$ for $y$ in a countable dense subset of $Q$ containing the frame. Also mark points approximating $(\pm e_j,o)$ for the standard basis of $\R^k$. Use the same approximations for all marks. On $\cb_{1/4}(p_i^0)$ take a maximum point $p_i$ of
$$
 \Phi_i(q)=\tfrac13\sum_{y\in\{a,b,c\}}d_i(q,x_i^y)-d_i(q,p_i^0)^2.
$$
If $q_i\to(v,r,z)$, each distance in the sum is at most $\sqrt{1+|v|^2+r^2}+o(1)$ since $\cos d_Q(y,z)\ge0$. Thus the limiting excess over $\Phi_i(p_i^0)$ is at most $-(|v|^2+r^2)/2$. Consequently $\delta_i=d_i(p_i,p_i^0)\to0$. For any $r_i\downarrow0$ and $d_i(q,p_i)\le Rr_i$ with $R$ fixed, maximality gives for large $i$
\begin{equation}\label{cay:center}
 \tfrac13\sum_{y\in\{a,b,c\}}
 \frac{d_i(q,x_i^y)-d_i(p_i,x_i^y)}{r_i}
 \le 2R\delta_i+R^2r_i .
\end{equation}

\smallskip\noindent\textit{The first departure from the cone.}
\notationanchor{cayerror}Let $\mathcal B(Y,p)$ denote the pointed closed unit ball with the restricted distance. Define
$$
 \delta_i^{\rm GH}(r)=d_{\mathrm{GH}}^*\big(\mathcal B(r^{-1}M_i,p_i),\mathcal B(X_k,O)\big),
$$
where the star denotes pointed distance. Continuity in $r>0$ follows by moving points along minimizing segments. We have $\delta_i^{\rm GH}(1)\to0$. At fixed $i$ the limit as $r\downarrow0$ is the distance $d_0$ of the pointed Euclidean $N$-ball from the model ball. It is positive by the local homology at $O$ in \eqref{cay:axis}. Fix $0<\eps<d_0$. For large $i$ take the largest $r_i\le1$ with $\delta_i^{\rm GH}(r_i)=\eps$. By homogeneity of the model, a positive subsequential limit of $r_i$ would give zero error, so $r_i\to0$. Extract a pointed limit $(P,p)$ of $(M_i,\widetilde d_i,p_i)$, where $\widetilde d_i=d_i/r_i$. This limit is realizable and for every $R\ge1$
\begin{equation}\label{cay:departure}
 d_{\mathrm{GH}}^*\big(\mathcal B(R^{-1}P,p),\mathcal B(X_k,O)\big)
 \le\eps,\qquad\text{with equality at }R=1 .
\end{equation}
Indeed $r_i\le Rr_i\le1$ eventually.

\smallskip\noindent\textit{Retention of the Euclidean directions.}
For any sequence $u_i\to u$ at the new scale, the points $u_i$ converge to $O$ at the original scale. Segments from $u_i$ to the marks subconverge simultaneously on compact time intervals to rays from $u$. If the limiting distance between two marks at the original scale is $2\sin(\alpha/2)$, their comparison angle $\theta_i$ at $u_i$ in curvature $-\eta_i$ tends to $\alpha$. The comparison distance $b_i$ at time $tr_i$ satisfies
$$
 \sinh(\sqrt{\eta_i}\,b_i/2)=\sinh(\sqrt{\eta_i}\,tr_i)\sin(\theta_i/2)
$$
with the Euclidean interpretation at $\eta_i=0$. Triangle comparison before rescaling gives
\begin{equation}\label{cay:marks}
 d(\gamma(t),\sigma(t))\ge 2t\sin(\alpha/2).
\end{equation}
This estimate needs no control of the original approximation error relative to $r_i$.

Take $u_i=p_i$. Opposite marks yield distance $2t$, hence a line. Split off the line. At time $t$ a remaining ray of line coordinate $s$ has squared distances $2t^2\mp2ts$ to its two points at parameters $\pm t$. Both are at least $2t^2$, so $s=0$. Repetition gives
$$
 (P,p)\cong(\R^k\times Y,(0,p_Y)),
$$
with all rays marked by $Q$ in the second factor.

\smallskip\noindent\textit{Identification of the asymptotic cone.}
By Lemma~\ref{cay:asymptotic} the asymptotic cone of $Y$ is $C(Z_\eps)$. Divide \eqref{cay:marks} by $t$ and let $t\to\infty$. The endpoints $z_y$ satisfy $d_{Z_\eps}(z_y,z_{y'})\ge d_Q(y,y')$. Thus $z_y\mapsto y$ extends to a short surjection from the closure of the marked endpoints onto $Q$.

Now repeat the construction for $\eps\downarrow0$. First let $R\to\infty$ in \eqref{cay:departure}. By homogeneity the realizable cones $\R^k\times C(Z_\eps)$ converge to $X_k$ at the vertices. The transverse cones have uniform covering bounds on bounded balls by inclusion in the products. For any pointed subsequential limit $(V,v)$ there is a pointed isometry $\R^k\times V\cong X_k$. A line through $O$ projects to a constant in $C(Q)$ since $Q$ has no antipodes at distance $\pi$. Hence the isometry takes $\R^k\times\{v\}$ onto the entire Euclidean axis. The points whose nearest point on that axis is the base point form exactly the transverse factor. Thus $V\cong C(Q)$, also when $k=0$. Radial adjustment gives convergence of the unit spheres in chord distance, and $d\mapsto2\arcsin(d/2)$ gives $Z_\eps\to Q$ in angle distance.

Proposition~\ref{cay:dimension} applied to the \emph{product} cones gives $\dim Z_\eps=16$ eventually. The link is then a compact $\mathrm{CBB}(1)$ space, so Proposition~\ref{cay:link} gives $Z_\eps\cong Q$. Fix such a positive $\eps$.

\smallskip\noindent\textit{The final alternatives.}
If $n=\dim Y>17$, apply Theorem~\ref{cay:rigidity} in the product, retaining the Euclidean factor and changing base point as needed. This realizes $X_{k+n-17}$, contrary to maximality. In the remaining case $Y\cong C(Q)$, but the position of $p_Y$ still matters.

Choose $u_i$ converging at the new scale to $O$ under this identification. By \eqref{cay:center} with $q=u_i$,
$$
 \liminf_i\sum_{y\in\{a,b,c\}}\big(\widetilde d_i(p_i,x_i^y)
                       -\widetilde d_i(u_i,x_i^y)\big)\ge0 .
$$
Construct the marked rays again, now from $u_i$. By \eqref{cay:marks} the $k$ lines span the Euclidean axis through $O$ and the three remaining rays are radial in the cone. Their directions $a',b',c'$ form a frame by the same inequality and the diameter bound. If $p_Y=(t,z)$ with $t>0$, pass through the point at rescaled time $R$ on the segment from $u_i$ to $x_i^y$. The triangle inequality gives
$$
 \limsup_i\big(\widetilde d_i(p_i,x_i^y)-\widetilde d_i(u_i,x_i^y)\big)
 \le \sqrt{R^2+t^2-2Rt\cos d_Q(z,y')}-R .
$$
Let $R\to\infty$. The three upper bounds $-t\cos d_Q(z,y')$ are nonpositive and at least one is negative. This contradicts the lower bound on the sum. Hence $p_Y=o$, contradicting equality in \eqref{cay:departure} at $R=1$.
\end{proof}

\section{Geometry of the Cayley plane}\label{cay:plane}

\notationanchor{cayline}Write $a\perp b$ if $d_Q(a,b)=\pi/2$, and set $L_a=\{b:b\perp a\}$. We use the Jordan model of $Q=F_4/\operatorname{Spin}(9)$ \cite[\S\,3]{AtiyahBerndt}. In the algebra of Hermitian $3$ by $3$ octonionic matrices put
$$
 A\circ B=(AB+BA)/2,\qquad (A,B)_J=\tr(A\circ B).
$$
The points of $Q$ are the idempotents of trace one, with metric induced by half the trace inner product. The group $F_4$ preserves the product and trace and acts transitively, with isotropy transitive on unit tangent vectors.

At $a=\operatorname{diag}(1,0,0)$ identify $T_aQ$ isometrically with $\mathbb O^2$ using the first column below the diagonal. For a unit column $u=(x,y)^t$ the geodesic with initial direction $u$ is
\begin{equation}\label{cay:polar}
 P_a(t,u)=
 \begin{pmatrix}
  \cos^2 t & \sin t\cos t\,u^*\\
  \sin t\cos t\,u & \sin^2t\,uu^*
 \end{pmatrix}.
\end{equation}
Indeed, for $w=(\cos t,x\sin t,y\sin t)^t$ the calculation takes place in the associative subalgebra generated by $x,y$. We have $P=ww^*$, $|P'|=1$ and $P''=2(w'w'^*-P)$. The last two matrices lie in the zero and one eigenspaces of the self-adjoint operator $P\circ(\cdot)$. Differentiating the idempotent equation puts the tangent space in the $1/2$ eigenspace. Thus the acceleration is normal. The first diagonal entry determines length on $[0,\pi/2]$, excluding a shorter segment, and the first column determines $u$ in the interior. Beyond $\pi/2$ use $P_a(t,u)=P_a(\pi-t,-u)$. Transitivity gives
\begin{equation}\label{cay:trace}
 (p,q)_J=\cos^2 d_Q(p,q).
\end{equation}

The lower block for a point of $L_a$ has the form
$$
 \tfrac12\begin{pmatrix}1+s&\bar z\\z&1-s\end{pmatrix},
 \qquad s^2+|z|^2=1.
$$
By \eqref{cay:trace} the restricted distance is half the unit sphere distance. Hence $L_a$ is a totally geodesic round $8$-sphere of radius $1/2$, called a projective line. For $q=P_a(t,u)\ne a$, $0<t\le\pi/2$, the intersection $L_q\cap L_a$ consists of the point antipodal in this sphere to $uu^*$. By symmetry of perpendicularity two distinct points determine one line. A frame has no common perpendicular since $L_a\cap L_b=\{c\}$. Extending a minimizing arc from $a$ through $q$ and using the triangle inequality yields
\begin{equation}\label{cay:distance}
 d_Q(q,L_a)=\pi/2-d_Q(q,a),\qquad
 \max_{b\in L_a}\cos d_Q(q,b)=\sin d_Q(q,a).
\end{equation}

\notationanchor{cayhopf}The map $\pi_a:S^{15}\to L_a$ at the cut time sends $u$ to $uu^*$. Its fibers are the unit spheres $S(H_b)$ of real eight-planes. For $x\ne0$ the matrix $uu^*$ determines and is determined by $z=yx^{-1}$. Thus the planes are
$$
 0\oplus\mathbb O,\qquad \{(v,zv):v\in\mathbb O\}\quad(z\in\mathbb O).
$$
For a frame $a,b,c$ we may take $H_b,H_c$ to be the two coordinate axes. Then $H_b=T_aL_c$ and $H_c=T_aL_b$. In particular every minimizing arc from $a$ to $b$ lies in $L_c$. If $H_b$ is the first axis, projection of a graph plane onto it is an orthogonal isomorphism times $(1+|z|^2)^{-1/2}=\cos d_Q(b,b')$, where $b'$ labels the graph. The other axis projects to zero. By symmetry, whenever $d_Q(b,b')<\pi/2$,
$$
 A_{b'b}=\frac{\operatorname{pr}_{H_{b'}}|_{H_b}}{\cos d_Q(b,b')}
 \quad\text{is orthogonal},\qquad A_{bb'}=A_{b'b}^{-1}.
$$

For $u\in S(H_b)$ split $w\in T_uS^{15}$ into its components $w_V,w_H$ in $H_b$ and $H_b^\perp$. Differentiating $\pi_a$ at $(1,0)$ and using transitivity gives $|d\pi_a(w)|=|w_H|$. Angular differentiation of \eqref{cay:polar} gives a Jacobi field with
$$
 |J_w(t)|^2=\sin^2t\cos^2t\,|w_V|^2+\sin^2t\,|w_H|^2 .
$$
Comparison of the fourth-order coefficients gives $\ip{R(w,u)u}{w}=4|w_V|^2+|w_H|^2$. In particular $1\le\sec_Q\le4$. In the cone the corresponding tangential curvature is $r^{-2}(\sec_Q-1)$, zero when $w\perp H_b$.

Finally the exponential coordinates attach the closed $16$-ball to $L_a$ by $\pi_a$, giving cells of dimensions $0,8,16$. The middle integral intersection form has rank one and is unimodular by Poincar\'e duality, so $H^*(Q;\Z)=\Z[\xi]/(\xi^3)$ with $|\xi|=8$. At any $x$ on the axis $\R^k\times\{o\}$, local homology gives
\begin{equation}\label{cay:axis}
 H_{k+9}(X_k,X_k\setminus\{x\};\mathbb F_2)
 \cong \widetilde H_8(Q;\mathbb F_2)\ne0 .
\end{equation}
Off the axis $X_k$ is a smooth $(k+17)$-manifold. The axis is therefore exactly its set of nonmanifold points.

\section{Dimension of nearby realizable cones}

\begin{prop}\label{cay:dimension}
Fix $N$ and $k$. Suppose that realizable metric cones $(Z_j,o_j)$, pointed at their vertices, converge in the pointed Gromov--Hausdorff sense to $(X_k,O)$. Then $\dim Z_j=17+k$ for all sufficiently large $j$.
\end{prop}

On each realizing manifold normalize the volume measure $m_i$ so that the unit ball about the base point has mass one. We call any pointed measured subsequential limit $m$ of these measures a realizing measure. Bishop--Gromov comparison gives local mass bounds and a positive lower bound for the masses of balls of each fixed radius with centers in a bounded region. Hence such limits exist and have full support. They satisfy
\begin{equation}\label{cay:dimcomparison}
 m([z,A]_t)\ge t^N m(A),\qquad
 m(B_R(z))\le (R/r)^N m(B_r(z)),
 \quad 0<t<1,\quad 0<r<R,
\end{equation}
where $[z,A]_t$ consists of all points at fraction $t$ along minimizing segments from $z$ to a compact set $A$. Indeed, use a common proper metric space for the convergence and choose $z_i\to z$. On the approximants, radial contraction from $z_i$ on a bounded neighborhood of $A$ has volume Jacobian at least $t^N-o(1)$ off the cut locus, by polar volume comparison with curvature $-\eta_i$. For any $\delta>0$ the contractions of a sufficiently small open neighborhood of $A$ lie in the closed $\delta$-neighborhood of $[z,A]_t$ for all large $i$, by compactness of segments. Apply weak convergence to these open and closed neighborhoods and let $\delta\downarrow0$. Ball comparison passes to the limit first at continuity radii and then from below at all radii. It implies that every sphere of positive radius has zero mass.

\begin{lem}\label{cay:dimdensity}
\notationanchor{caydensity}On a smooth Riemannian open subset $(U,g)$ of a realizable space, each realizing measure has the form $m=\rho\,\myd V_g$ with $\rho>0$ and $\ell_\rho=\log\rho$ locally Lipschitz. Write $K_g(V,W)=\ip{R_g(V,W)W}{V}$. If at every $x\in U$
\begin{equation}\label{cay:dimspan}
 \operatorname{span}\{V\wedge W: V,W\in T_xU,\ K_g(V,W)=0\}
       =\Lambda^2 T_xU,
\end{equation}
then $\hess_g\ell_\rho\le0$ in the sense of distributions.
\end{lem}

\begin{proof}[Proof of Proposition~\ref{cay:dimension}]
Put $d=17+k$. Lower semicontinuity of Alexandrov dimension gives $\dim Z_j\ge d$ eventually. Suppose along a subsequence that $\dim Z_j\ge d+1$.

\smallskip\noindent\textit{An upper bound at the vertex.}
For any realizable cone $(Z,o_Z)$ of dimension $h\ge1$ and realizing measure $\mu$, choose a point $z\ne o_Z$ such that $\mu(B_r(z))\le C_z r^h$ for all sufficiently small $r$. Indeed, differentiation of measures relative to the locally doubling measure $\HH^h$ gives a finite density at $\HH^h$-almost every point, and $\HH^h(B_r(z))\le C_h r^h$. Let $2z$ denote the point twice as far along the same ray. Every midpoint between $2z$ and $y$ has distance $d_Z(o_Z,y)/2$ from $z$. This follows by developing the sector containing the segment into the plane, or by collinearity if it passes through the vertex. Applying \eqref{cay:dimcomparison} to compact subsets of $B_r(o_Z)$ gives
$$
 \mu(B_r(o_Z))\le 2^N\mu(B_r(z))\le C'_z r^h .
$$

Take realizing measures $\mu_j$ on $Z_j$ and put $\beta=d+1/2$. The continuous function $r^{-\beta}\mu_j(B_r(o_j))$ tends to zero at zero, so it attains its maximum over $0<r\le1$ at some $r_j$. Divide distances by $r_j$ and mass by $\mu_j(B_{r_j}(o_j))$. Identifying the rescaled cone with $Z_j$ gives a measure $\nu_j$ with
$$
 \nu_j(B_t(o_j))\le t^\beta \qquad (0<t\le1).
$$
A subsequential limit $m$ is a realizing measure on $X_k$. Indeed, for each fixed $j$, rescale the sequence realizing $\mu_j$ by $r_j^{-1}$. Sphere nullity gives convergence after the new unit ball normalization. Take one member with measured approximation error below $1/j$ on the radius $j$ ball and sectional curvature at least $-1/j$. This diagonal sequence realizes $m$, so $m(B_t(O))\le t^\beta$ for $0<t\le1$.

\smallskip\noindent\textit{A lower bound off the axis.}
On $X_k\setminus(\R^k\times\{o\})$, planes containing a Euclidean factor direction or the radial direction have zero curvature. To check \eqref{cay:dimspan} on the remaining factor, write a two-form annihilating the zero-curvature bivectors as $\omega(v,w)=\ip{Jv}{w}$ in the octonionic coordinates of Section~\ref{cay:plane}. For each $v\ne0$, the cone plane has zero curvature if $w$ is perpendicular to the Hopf plane containing $v$. Thus $J$ preserves both coordinate axes and every graph $x\mapsto zx$. Writing $J=B\oplus C$ gives $C(zx)=zB(x)$. Taking $z=1$ and then $x=1$ yields $C=B$, $B(x)=xb$ and $(zx)b=z(xb)$ for all $z,x$. This forces $b$ to be real. Indeed, write $\mathbb O=\mathbb H\oplus\mathbb H e$ with
$$
 (u+ve)(p+qe)=(up-\bar q v)+(qu+v\bar p)e .
$$
Taking $z=\mathbf i$, $x=\mathbf j$ forces the second component of $b$ to vanish. Taking $z=e$ and $x\in\mathbb H$ makes the first component commute with all quaternions. Skew symmetry now gives $J=0$.

By Lemma~\ref{cay:dimdensity}, $\ell_\rho$ is concave along geodesics in this smooth region. Indeed, in a relatively compact coordinate chart, convolution with a nonnegative mollifier of radius $\eps$ commutes with ordinary second derivatives and gives a Christoffel symbol error bounded by $C\eps\norm{\nabla\ell_\rho}_\infty$. Pass to the limit along compact geodesic segments. For $|v|\le1$, $0<r<1$ and $y\in Q$, take any unit speed geodesic $\sigma$ in $Q$ through $\sigma(0)=y$. The curve
$$
 s\longmapsto\bigl(v,\sqrt{r^2+s^2},\sigma(\arctan(s/r))\bigr),
 \qquad |s|\le\sqrt{1-r^2},
$$
is a unit-speed Riemannian geodesic in the smooth region, by the polar coordinate formula in the plane. It stays off the axis and has both endpoints at radius one. Hence $\ell_\rho(v,r,y)$ is bounded below by the minimum on the compact set $\{|v|\le1,\ r=1\}$. Integrating off the axis and using homogeneity of Riemannian volume gives $m(B_t(O))\ge c t^d$ for $0<t<1/2$ with $c>0$. This contradicts the upper bound as $t\downarrow0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cay:dimdensity}]
\textit{Density and generator.}
Write $D=\dim U$. In a small ball inside a convex normal neighborhood, extend the segment $xy$ to $z$ so that $d(x,z)=R$ for a fixed small $R>2d(x,y)$. All the relevant ambient segments stay in the neighborhood. Contraction about $z$ at fraction $1-d(x,y)/R$ sends $x$ to $y$ and has Lipschitz constant at most $1+Cd(x,y)$ near $x$, by smooth dependence on the fraction and the identity at one. Thus for small $r$,
$$
 m(B_{(1+Cd(x,y))r}(y))\ge(1-d(x,y)/R)^N m(B_r(x)).
$$
Fix $x$ and integrate in $y$ over the small ball against $\myd V_g$. Fubini bounds the left integral by $C'r^D$ times the mass of a slightly larger ball. The resulting bound $m(B_r(x))\le C''r^D$ gives $m=\rho\,\myd V_g$ there. At Lebesgue points divide the displayed inequality by the Euclidean $r$-ball volume, let $r\downarrow0$ and interchange $x,y$. This gives
$$
 e^{-C_1d(x,y)}\rho(x)\le\rho(y)\le e^{C_1d(x,y)}\rho(x).
$$
Full support gives a positive density at some such point, hence a locally Lipschitz representative of $\ell_\rho=\log\rho$.

Use $\Delta=\Div\nabla$. The realizing manifolds have a common Ricci lower bound, so the limit has quadratic Cheeger energy by \cite[Theorem~7.2]{GMS}. On $U$ its local expression is $\frac12\int |\nabla f|^2\,\myd m$. Indeed the density is locally bounded above and away from zero, so smooth approximation and weak lower semicontinuity of the weighted gradient norm give both inequalities in the relaxation. By integration by parts, $f\in C^\infty_c(U)$ extended by zero belongs to the domain of the generator, with
$$
 Lf=\Delta_g f+\ip{\nabla\ell_\rho}{\nabla f}.
$$

\smallskip\noindent\textit{Lifting functions and controlling gradients.}
In a common proper metric space, weak $L^2$ convergence means uniform bounds on norms and convergence against compactly supported continuous functions. Strong convergence also requires convergence of norms. Approximation by continuous functions gives convergence of strong--weak pairings and strong convergence of products of uniformly bounded strongly convergent functions.

Choose uniformly bounded $a_i\in C^\infty_c(M_i)$ converging strongly in $L^2$ to $(1-L)f$, by continuous approximation, truncation and smoothing. Set $f_i=(1-\Delta_i)^{-1}a_i$. The resolvent convergence in \cite[Corollary~6.10]{GMS} gives
$$
 f_i\to f,\qquad \Delta_i f_i=f_i-a_i\to Lf\quad\text{strongly in }L^2,
 \qquad \int \Gamma_i\,\myd m_i\to\int \Gamma\,\myd m,
$$
where $\Gamma_i=|\nabla f_i|^2$ and $\Gamma=|\nabla f|^2$. Both $f_i$ and $\Delta_i f_i$ are uniformly bounded by resolvent contraction. For $\Ric_i\ge-Cg_i$ the heat semigroups $P^i_t$ satisfy
$$
 |\nabla P^i_t u|^2\le e^{2Ct}P^i_t|\nabla u|^2,\qquad
 \norm{\nabla P^i_t u}_\infty\le C't^{-1/2}\norm{u}_\infty
 \quad(0<t\le1).
$$
The second estimate follows by integrating the first in the derivative of $P^i_s((P^i_{t-s}u)^2)$ over $0<s<t$. Apply the second bound to
$f_i=P^i_t f_i-\int_0^t P^i_s\Delta_i f_i\,\myd s$ at $t=1$. This gives a uniform gradient bound and hence local uniform convergence of $f_i$ by full support. Applying the first bound to $P^i_t f_i$ instead gives
$$
 |\nabla f_i|\le e^{Ct}(P^i_t \Gamma_i)^{1/2}+C''\sqrt t .
$$

For $\phi\in C^\infty_c(U)$ with the same choice of lifting procedure, integration by parts gives
$$
 \int\phi_i\Gamma_i\,\myd m_i
 =-\int\phi_i f_i\Delta_i f_i\,\myd m_i
   +\tfrac12\int f_i^2\Delta_i\phi_i\,\myd m_i
 \longrightarrow \int\phi \Gamma\,\myd m .
$$
This uses the global energy identity with $\phi_i f_i$ and $f_i^2$ in the energy domain. The $\Gamma_i$ are bounded in $L^2$ by their $L^1$ and $L^\infty$ bounds, so this identifies their weak limit on $U$. Take a continuous cutoff $0\le\zeta\le1$ equal to one on $\supp \Gamma$ with compact support meeting the limit only in $U$. Convergence of the total integrals gives $\int(1-\zeta)\Gamma_i\,\myd m_i\to0$. Uniform boundedness now gives $(1-\zeta)\Gamma_i\to0$ strongly in $L^2$, so $\Gamma_i\rightharpoonup \Gamma$ globally.

For fixed $t>0$, self-adjointness and strong heat flow convergence on test functions \cite[Theorem~6.11]{GMS} give $P^i_t \Gamma_i\rightharpoonup P_t \Gamma$. Equicontinuity and full support give local uniform convergence. Since $L\Gamma$ is bounded, $\norm{P_t \Gamma-\Gamma}_\infty\le t\norm{L\Gamma}_\infty$. Letting $i\to\infty$ and then $t\downarrow0$ in the gradient estimate proves
\begin{equation}\label{cay:dimgrad}
 \limsup_{i\to\infty} \Gamma_i(x_i)\le \Gamma(x)\qquad (x_i\to x\in U).
\end{equation}
On compact subsets, extend $\Gamma$ continuously to the ambient space. The positive part of $\Gamma_i-\Gamma$ tends uniformly to zero there. Testing with cutoffs and using weak convergence gives local $L^1$ convergence and hence local strong $L^p$ convergence for all finite $p\ge1$. Polarization gives the same conclusion for inner products of lifted gradients.

\smallskip\noindent\textit{Components in a coordinate frame.}
\notationanchor{caygram}Take $f^a\in C^\infty_c(U)$ equal to coordinates in a smaller neighborhood. Write $V_a=\nabla f^a$ and $G^{ab}=\ip{V_a}{V_b}$. Subscripts $i$ denote the analogous objects formed from the lifts. Lift the smooth entries of $G$ separately to form a symmetric matrix $\widehat G_i$. On any relatively compact smaller region
\begin{equation}\label{cay:dimgram}
 D_i=\widehat G_i-G_i\longrightarrow0\quad\text{strongly in }L^2,
 \qquad D_i\ge-\eps_i I,\quad \eps_i\to0 .
\end{equation}
The uniform inequality follows by applying \eqref{cay:dimgrad} to constant linear combinations with the corresponding combinations of the lifts, using compactness of the unit coefficient sphere and the uniform gradient bounds.

On such regions we also have
\begin{equation}\label{cay:dimbochner}
 \int \bigl(|\hess_i f_i|^2+|\Ric_i(\nabla f_i,\nabla f_i)|+
                   |\nabla \Gamma_i|^2\bigr)\,\myd m_i\le C .
\end{equation}
Indeed, multiply Bochner's formula by a squared compactly supported Lipschitz cutoff $\zeta^2$. The integral of $\zeta^2(|\hess_i f_i|^2+\Ric_i(\nabla f_i,\nabla f_i))$ equals
$$
 -\int\zeta\ip{\nabla\zeta}{\nabla \Gamma_i}\,\myd m_i
 +\int\Delta_i f_i\bigl(\zeta^2\Delta_i f_i
                  +2\zeta\ip{\nabla\zeta}{\nabla f_i}\bigr)\,\myd m_i.
$$
Use $|\nabla \Gamma_i|\le2|\nabla f_i||\hess_i f_i|$ to absorb half the Hessian term. The negative part of the Ricci term is bounded. Polarization gives local $L^2$ bounds for $\nabla G_i^{ab}$ and $\nabla D_i^{ab}$.

Given a smooth test $\chi$ compactly supported in the smaller region, multiply its lift by a fixed Lipschitz cutoff supported there and equal to one near $\supp\chi$, and denote the result by $\chi_i$. The original lift and its gradient tend strongly to zero on the transition region. Thus $\chi_i$ converge uniformly with bounded Lipschitz constants, and $V_{a,i}\chi_i\to V_a\chi$ strongly in $L^2$. For nonnegative tests we may first use $\chi=\psi^2$ with $\chi_i=\psi_i^2$, then approximate a general nonnegative $\chi$ by $\zeta^2(\chi+\delta)$ with $\zeta=1$ near its support. Integration by parts gives
$$
 \int\chi_i V_{a,i}G_i^{bc}\,\myd m_i
 =-\int G_i^{bc}(V_{a,i}\chi_i+\chi_i\Delta_i f_i^a)\,\myd m_i
 \longrightarrow \int\chi V_a G^{bc}\,\myd m .
$$
The $L^2$ bounds give local weak $L^2$ convergence of $V_{a,i}G_i^{bc}$, and likewise $V_{a,i}D_i^{bc}\rightharpoonup0$. The same argument works with any lifted gradient acting on the matrix entries. The identity
$$
 2\hess f^a(V_b,V_c)=V_bG^{ac}+V_cG^{ab}-V_aG^{bc}
$$
and its counterpart on $M_i$ give weak convergence of the Hessian components on these gradients.

\smallskip\noindent\textit{The curvature identity.}
Take $V=\nabla f$ and $W=\nabla h$ with constant coefficients $v,w$ in the frame $V_a$. Put
$$
 \begin{gathered}
 A=\nabla_V V,\quad B=\nabla_W W,\quad C=\nabla_V W,\quad E=\nabla_W V,\\
 T=\tfrac12(C-E),\qquad U_0=\ip{A}{B}-\tfrac14|C+E|^2 .
 \end{gathered}
$$
Using $R(V,W)=[\nabla_V,\nabla_W]-\nabla_{[V,W]}$, integrate
$\ip{\nabla_V B-\nabla_W C-\nabla_{C-E}W}{V}$ by parts against $\chi\,\myd m$.
Before symmetrization the quadratic terms are
$-\ip{A}{B}+2\ip{C}{E}-|C|^2$ times $\chi$. Interchanging $V,W$ and averaging gives
\begin{equation}\label{cay:dimcurvature}
 \begin{aligned}
 \int\chi K_g(V,W)\,\myd m
   &=\tfrac12\int\bigl(J(V,W)+J(W,V)\bigr)\,\myd m\\
   &\quad-\int\chi(U_0+3|T|^2)\,\myd m ,\\
 J(V,W)&=-(V\chi+\chi Lf)\ip{B}{V}+(W\chi+\chi Lh)\ip{C}{V}.
 \end{aligned}
\end{equation}
This uses only one derivative of $\rho$. The same formula holds on $M_i$ with $\Delta_i$ in place of $L$. Both terms involving $J$ converge by strong--weak pairing with the Hessian components.

\smallskip\noindent\textit{The Gram matrices.}
Use indices $11,12,22$ for restriction of matrices to the coefficient pair $v,w$. Since $2A,2B,C+E$ are the gradients of $|V|^2,|W|^2,\ip{V}{W}$, we have
$$
 4U_i=\ip{\nabla G_i^{11}}{\nabla G_i^{22}}-|\nabla G_i^{12}|^2 .
$$
Insert $G_i=\widehat G_i-D_i$. The terms in $\widehat G_i$ alone converge by polarization. The mixed terms tend to zero by moving the derivative off $D_i$, since $\widehat G_i$ has bounded gradients and Laplacians. For the remaining terms integrate by parts in both orders and average. Terms with a derivative of the test are bounded by $C\norm{D_i}_2\norm{\nabla D_i}_2=o(1)$ on its support. Using $\Delta_i D_i=\Delta_i\widehat G_i-\Delta_i G_i$ gives
\begin{align*}
 &\int\chi_i U_i\,\myd m_i-\int\chi U_0\,\myd m\\
 &\qquad=\tfrac18\int\chi_i
  \bigl(D_i^{11}\Delta_i G_i^{22}+D_i^{22}\Delta_i G_i^{11}
                       -2D_i^{12}\Delta_i G_i^{12}\bigr)\,\myd m_i+o(1).
\end{align*}
Set $\Ric_i^+=\Ric_i+(N-1)\eta_i g_i$ and, on the full coefficient space, set
$$
 \mathcal B_i^{ab}=\ip{\hess_i f_i^a}{\hess_i f_i^b}+\Ric_i^+(V_{a,i},V_{b,i}) .
$$
This matrix is positive semidefinite with locally bounded trace integral by \eqref{cay:dimbochner}. Polarizing Bochner's formula gives
$$
 \Delta_i G_i^{ab}=2\mathcal B_i^{ab}+V_{a,i}\Delta_i f_i^b+
             V_{b,i}\Delta_i f_i^a-2(N-1)\eta_i G_i^{ab}.
$$
After multiplication by $\chi_i D_i^{cd}$ and integration, the third derivatives contribute $o(1)$. For example, integrating $V_{a,i}$ by parts pairs the strongly convergent $\Delta_i f_i^b$ with the negative of
$$
 \chi_i V_{a,i}D_i^{cd}
       +D_i^{cd}(V_{a,i}\chi_i+\chi_i\Delta_i f_i^a),
$$
which converges weakly to zero. Thus we may replace $\Delta_i G_i$ by $2\mathcal B_i$ in the integral.

The trace bound permits replacing $D_i$ by $D_i+\eps_i I$ at cost $o(1)$ even if $\mathcal B_i$ concentrates. By \eqref{cay:dimgram} factor $D_i+\eps_i I$ and $\mathcal B_i$ as $\sum_\alpha d_\alpha\otimes d_\alpha$ and $\sum_\beta b_\beta\otimes b_\beta$, respectively, using rows of their positive square roots. The difference of integrals becomes
$$
 \int\chi_i U_i\,\myd m_i-\int\chi U_0\,\myd m
 =\tfrac14\int\chi_i\sum_{\alpha,\beta}
             \bigl((d_\alpha\wedge b_\beta)(v,w)\bigr)^2\,\myd m_i+o(1).
$$
\notationanchor{caydefects}The sum of squares defines a positive semidefinite form on $\Lambda^2\R^D$. Its entries multiplied by $\tfrac14\myd m_i$ have locally bounded total variation by uniform boundedness of $D_i$ and the trace bound. Pass to a weak limit $\mathcal D_1$ of these matrix-valued measures.

\smallskip\noindent\textit{The Lie brackets.}
For each basis pair lift the smooth coefficients of $[V_a,V_b]/2$ in the frame $V_c$, after a cutoff, and use them with $V_{c,i}$. Extend by alternating bilinearity to get $\widehat T_i(v,w)$. Weak convergence of Hessian components gives
$\ip{T_i-\widehat T_i}{V_{c,i}}\rightharpoonup0$ in local $L^2$. Consequently
$$
 \int\chi_i |T_i|^2\,\myd m_i-\int\chi|T|^2\,\myd m
      =\int\chi_i |T_i-\widehat T_i|^2\,\myd m_i+o(1).
$$
\notationanchor{caybracket}This squared norm is again a positive semidefinite form on bivectors. By \eqref{cay:dimbochner} we can take a further subsequence with matrix-valued limit $\mathcal D_2$ after multiplication by $\myd m_i$.

\smallskip\noindent\textit{Zero sectional curvatures.}
For fixed $V_i$ the form
$K_i^+(V_i,W_i)=K_i(V_i,W_i)+\eta_i|V_i\wedge W_i|^2$
is positive semidefinite in $W_i$ with trace $\Ric_i^+(V_i,V_i)$. Thus
$$
 0\le K_i^+(V_i,W_i)\le |W_i|^2\Ric_i^+(V_i,V_i).
$$
By \eqref{cay:dimbochner} the curvature measures have locally bounded total variation, so the uniformly convergent tests suffice for weak convergence. Equation~\eqref{cay:dimcurvature} gives, for $\xi=v\wedge w$ and $\mathcal D=\mathcal D_1+3\mathcal D_2$,
$$
 K_i(V_i,W_i)\,\myd m_i\rightharpoonup
 K_g(V,W)\,\myd m-\mathcal D(\xi,\xi),\qquad
 0\le\mathcal D(\xi,\xi)\le K_g(V,W)\,\myd m .
$$
The subsequence was taken for finitely many matrix entries. In a basis of simple bivectors the diagonal measures are absolutely continuous with respect to $m$, hence so are all entries by positivity. Take rational coefficient pairs on a common set of full measure and then use continuity. At almost every point every simple bivector of zero sectional curvature belongs to the kernel of the positive semidefinite density of $\mathcal D$. By \eqref{cay:dimspan} these span the entire space. Thus $\mathcal D=0$. Since this argument applies to every subsequence, curvature convergence holds on the original sequence.

\smallskip\noindent\textit{Taking the trace.}
Choose a smooth orthonormal frame $e_j=\sum_a c_j^a V_a$ and form $E_{j,i}$ with uniformly convergent lifts of the coefficients and the gradients $V_{a,i}$. For the linear map $\mathcal A_i$ with columns $E_{j,i}$, \eqref{cay:dimgram} gives $\mathcal A_i^*\mathcal A_i\le(1+o(1))I$ uniformly. Hence also $\mathcal A_i \mathcal A_i^*\le(1+o(1))I$. It follows that
\begin{align*}
 \Ric_i^+(V_i,V_i)&\ge(1+o(1))^{-1}\sum_j K_i^+(V_i,E_{j,i}),\\
 \sum_{j,l}|\hess_i f_i(E_{j,i},E_{l,i})|^2
       &\le(1+o(1))^2|\hess_i f_i|^2 .
\end{align*}
The curvature sum times $\myd m_i$ converges weakly to $\Ric_g(V,V)\,\myd m$ by polarization in the second variable and uniform coefficient convergence. The Hessian components converge weakly before squaring. Thus, for nonnegative tests, weak lower semicontinuity gives
\begin{align*}
 &\liminf_{i\to\infty}\int\chi_i
       \bigl(|\hess_i f_i|^2+\Ric_i(V_i,V_i)\bigr)\,\myd m_i\\
 &\qquad\ge\int\chi\bigl(|\hess_g f|^2+\Ric_g(V,V)\bigr)\,\myd m .
\end{align*}

The other side of Bochner's formula integrates to
$$
 -\tfrac12\int\ip{\nabla\chi_i}{\nabla |V_i|^2}\,\myd m_i
   +\int\Delta_i f_i(V_i\chi_i+\chi_i\Delta_i f_i)\,\myd m_i .
$$
The first term converges by the weak convergence of derivatives of $G_i$ along lifted gradients, and the second by strong convergence. Thus against $\chi\,\myd m$,
$$
 \tfrac12 L|V|^2-V(Lf)\ge|\hess_g f|^2+\Ric_g(V,V).
$$
Expanding $L$ by the smooth Bochner formula gives
$\langle\hess_g\ell_\rho(V,V),\rho\chi\rangle_{\myd V_g}\le0$.
For Lipschitz $\ell_\rho$ this expansion follows by smoothing in coordinates and integrating the second derivatives once by parts. The distribution acts continuously on $W^{1,1}$ tests of fixed compact support. Approximating $\phi/\rho$ there by nonnegative smooth functions allows any nonnegative smooth compactly supported $\phi$ in place of $\rho\chi$. For each fixed coefficient vector $v$ the distribution $-\hess_g\ell_\rho(V,V)$ is thus a positive measure. Polarizing and taking densities relative to the sum of the total variations of the matrix entries, first for rational coefficients and then by continuity, proves the tensor inequality.
\end{proof}

\section{Rigidity of the link}

\begin{prop}\label{cay:link}
Suppose $Z$ is a compact $16$-dimensional $\mathrm{CBB}(1)$ space sufficiently close to $Q$ in Gromov--Hausdorff distance. If $A\subset Z$ is closed and $g:A\to Q$ is a short surjection for the restricted distance, then $A=Z$ and $g$ is an isometry.
\end{prop}

\begin{proof}
Suppose counterexamples $Z_i,A_i,g_i$ exist with $Z_i\to Q$. Realize convergence in a common compact space. A Hausdorff limit of the graphs is the graph of a short surjection onto $Q$ from a closed subset of $Q$. Its domain has full volume by shortness, hence equals $Q$. This limiting self-map $h$ is an isometry. In fact its iterates are equicontinuous, so for every $\eps>0$ some $h^m,h^n$, $m>n$, are uniformly within $\eps$. By surjectivity $h^{m-n}$ is then within $\eps$ of the identity. Shortness implies $d_Q(hx,hy)\ge d_Q(x,y)-2\eps$. Composing the approximating homeomorphisms of Perelman's stability theorem \cite{KapStab} with $h$ gives homeomorphisms $\phi_i:Z_i\to Q$ with distortion tending to zero and $\sup_{A_i}d_Q(\phi_i,g_i)\to0$.

\smallskip\noindent\textit{Diameter.}
Surjectivity gives $D=\diam Z_i\ge\pi/2$. If $D>\pi/2$, choose $p,q$ realizing $D$. For large $i$ we have $3D<2\pi$. At $u\ne p,q$,
$$
 \cos d(p,u)\cos d(q,u)>\cos D .
$$
Hence the spherical comparison angle at $u$ is obtuse. The distance to $p$ strictly increases in a direction toward $q$, so $q$ is the unique maximum. On the complement of $p,q$ this distance is a proper regular map to $(0,D)$. The local fibration and bundle theorems \cite[Example~6.4 and Theorems~6.8 and 4.4]{KapStab} make it a trivial bundle over the interval. By compactness the levels shrink to the unique extrema at the ends. Thus $Z_i$ is homeomorphic to a suspension, contradicting the nonzero cup square in $Q$. It follows that $D=\pi/2$.

\smallskip\noindent\textit{Farthest sets.}
\notationanchor{cayfar}Take $p_i\in A_i$ and pass to a subsequence with $g_i(p_i)\to x$. Set $\mathcal F_i(p_i)=\{u:d(u,p_i)=\pi/2\}$ and write $D'=\mathcal F_i(p_i)$. Spherical comparison along segments and the diameter bound make $D'$ totally convex. Under $\phi_i$, $D'$ converges to $L_x$. One inclusion follows from the limiting distances, the other from $g_i^{-1}(L_{g_i(p_i)})\subset D'$ and \eqref{cay:distance}.

Put $U=Z_i\setminus D'$ and $r=d(\cdot,D')$. If $0<r(u)<\pi/2$ and $w$ is a nearest point in $D'$, the cosine of the spherical comparison angle at $u$ between $p_i$ and $w$ is
$$
 -\cot d(p_i,u)\cot r(u)<0 .
$$
Thus $r$ has positive directional derivative toward $p_i$, bounded below away from zero on each compact band $0<b\le r\le c<\pi/2$ by first variation for all such $w$. By \eqref{cay:distance}, $r=\pi/2-d_Q(\phi_i(\cdot),x)+o(1)$ uniformly. For small fixed $a>0$ and large $i$,
$$
 \{r\ge\pi/2-a\}\subset\phi_i^{-1}(B_{2a}(x))\subset U.
$$
The support of a finite reduced cycle in $U$ has $r$ bounded away from zero. The ascending gradient flow of $r$ carries it into the first set in finite time since the derivative along the flow is $|\nabla r|^2$ \cite[\S\,2]{PetrSemi}. The middle set is contractible. Thus $U$ has trivial reduced homology.

Use $\mathbb F_2$ coefficients. Since $Z_i$ is a closed topological manifold and $D'$ is compact and locally contractible, Alexander--Lefschetz duality gives $H^j(D')\cong H_{16-j}(Z_i,U)$. The exact sequence and the homology of $Q$ give a single copy of $\mathbb F_2$ in degrees zero and eight and zero otherwise. If $D'$ had intrinsic boundary it would be contractible. Indeed the sine of distance to the boundary is strictly concave in the interior by \cite[Theorem~3.3.1]{PetrSemi}. It is concave along segments up to the boundary by continuity and nonbranching in the double, and its ascending flow contracts the compact space to the unique maximum. Hence $D'$ has no boundary. Its top mod-two cohomology is nonzero \cite[Lemma~8.16]{KLP}, so it has dimension eight. Stability applied to $D'\to L_x$ yields a homeomorphism with $S^8$. Since the original sequence $p_i$ was arbitrary this holds eventually for all $p_i\in A_i$.

\smallskip\noindent\textit{Two sets of distance coordinates.}
Suppose $g_i(p_i)\perp g_i(q_i)$. The inverse image of the common perpendicular lies in $\mathcal F_i(p_i)\cap \mathcal F_i(q_i)$. If along a subsequence this intersection contains two distinct points, it contains a nonconstant segment with midpoint $m_i$. Let the images of $p_i,q_i$ tend to $x,y$. Then $\phi_i(m_i)$ tends to the unique $z\in L_x\cap L_y$.

The tangent planes $T_zL_x,T_zL_y$ are orthogonal. In each choose an orthonormal basis. Move a short equal distance from $z$ in both signs of these directions and approximate the resulting points in the respective farthest sets. For arbitrarily small strainer error, first fix the distance sufficiently small and then take $i$ sufficiently large. The comparison angles give eight strainer pairs at $m_i$ in each farthest set and sixteen pairs together in $Z_i$. Fix $1<K<2^{1/4}$. By \cite[Theorem~9.4]{BGP}, the distances to the positive marks give $K$-bi-Lipschitz charts $u,v$ on the respective sets near $m_i$, and $(u,v)$ on the ambient space there. The three distances agree on the segment by total convexity. For distinct $s,t$ sufficiently near $m_i$ on it,
$$
 2K^{-2}d(s,t)^2\le |u(s)-u(t)|^2+|v(s)-v(t)|^2\le K^2d(s,t)^2,
$$
a contradiction. Neither the segment length nor the chart radius needs a uniform lower bound.

Every point of $Q$ is the common perpendicular of two perpendicular points. Thus $g_i$ is injective for large $i$. Its inverse embeds $Q$ in $Z_i$, so invariance of domain gives $A_i=Z_i$. The inclusion $g_i^{-1}(L_{g_i(p)})\subset \mathcal F_i(p)$ between topological eight-spheres is equality for the same reason. Fix one such $i$ and drop the index.

\smallskip\noindent\textit{Directions to the farthest set.}
Fix $p\in Z$, $x=g(p)$. For $y\in L_x$ each segment from $p$ to $g^{-1}(y)$ maps to a segment of the same length $\pi/2$. Let $F_y\subset S(H_y)$ be the set of initial directions of their images. We show that for $y'\to y$ every element of $F_y$ can be approximated by elements of $F_{y'}$.

Write $u=g^{-1}(y)$, $v=g^{-1}(y')$, $l=d(u,v)$, and fix a unit-speed segment $\gamma$ from $p$ to $u$. Its reverse direction $e$ at $u$ is orthogonal to $T_u\mathcal F(p)$. Indeed constancy of $d(p,\cdot)$ there gives $\ip{e}{w}\le0$ by first variation, first on actual initial directions and then by continuity. Here $\ip{e}{w}=|w|\cos\angle(e,w)$ is the limit of $R-d_{T_u Z}(Re,w)$ as $R\to\infty$. It is convex by comparison for squared distances. Its negative is a nonnegative concave function on the boundaryless cone $T_u\mathcal F(p)$. Along complete quasigeodesics it is constant \cite[\S\,5 and Theorem~A.0.1]{PetrSemi}. Taking every initial direction at the vertex and using homogeneity gives zero.

Spherical hinge comparison at $u$ now gives
$$
 \cos d(\gamma(t),v)\ge\sin t\cos l.
$$
First variation at $p$ shows that the infimum of angles between $\gamma$ and segments to $v$ is at most $l$. Shortness of $g$ decreases these initial angles, by comparing distances at equal small times on the two segments. Since $g^{-1}$ is continuous this proves the approximation claim.

The union of the $F_y$ spans $T_xQ$. Otherwise choose octonionic coordinates making a perpendicular unit vector $(0,u_0)$. Take $(b,0)$ in the direction set for the first axis. For every unit octonion $z$ the graph planes $\{(w,tzw)\}$ approach that axis as $t\downarrow0$, so the corresponding direction sets contain $(b_t,tzb_t)\to(b,0)$. Orthogonality gives $\ip{u_0}{zb}=0$ for every such $z$, impossible since right multiplication by $b$ is orthogonal.

\smallskip\noindent\textit{Volume.}
For each $j$ cover the Euclidean regular set by countably many strainer charts with bi-Lipschitz constant $K_j=1+1/j$ and partition it measurably using the first available chart. At almost every point $p$ the derivatives $T_j=d(g\circ\varphi_j^{-1})_{\varphi_j(p)}$ exist in all the chosen charts by Rademacher's theorem, and $\|T_j\|\le K_j$. Take sixteen segments $\gamma_m$ as above whose image directions $w_m$ are independent. In chart $\varphi_j$ take a cluster point $v_{jm}$ of $(\varphi_j(\gamma_m(t))-\varphi_j(p))/t$ as $t\downarrow0$. Then $|v_{jm}|\le K_j$ and $T_jv_{jm}=w_m$. Any joint subsequential limit satisfies $\|T\|\le1$ and $1=|Tv_m|\le|v_m|\le1$. Thus $I-T^*T$ is positive semidefinite and kills the basis $v_m$. It follows that $|\det T_j|\to1$ almost everywhere.

By the area formula on the pieces and injectivity,
$$
 K_j^{-16}\int_Z|\det T_j|\,\myd\HH^{16}
 \le\HH^{16}(Q)\le K_j^{16}\int_Z|\det T_j|\,\myd\HH^{16}.
$$
The omitted null set has null image. Dominated convergence gives equal volume. Since $g$ is short and bijective, applying the volume inequality to each Borel set and its complement shows that $g$ preserves volume on every Borel set.

To prove that $g$ is an isometry, we first bound the Lipschitz constant of $g^{-1}$. For general volume rigidity results see \cite{NanLiVolume}. Every $r$-ball in $Z$, $0<r<1$, has volume at least $c_Zr^{16}$. From its center choose a minimizing segment to each point of $Z$ and take the point at fraction $r/2$ along it. These points lie in the ball since $\diam Z=\pi/2$. By triangle comparison at curvature zero the map sending each chosen point back to its endpoint is $2/r$-Lipschitz and onto $Z$. A maximal $2r$-separated subset of $g^{-1}(B_r(x))$, $x\in Q$, has bounded cardinality. Its disjoint $r$-balls lie in $g^{-1}(B_{2r}(x))$, of volume at most $Cr^{16}$. The $2r$-balls cover the connected set $g^{-1}(B_r(x))$, so its diameter is at most $C_Zr$.

At almost every $p$ in the charts above, $|\det T_j|\to1$. Hence the least singular value of $T_j$ tends to one since $\|T_j\|\le K_j\to1$. Using chart $\varphi_j$ first and then letting $j\to\infty$ gives
$$
 \limsup_{y\to g(p)}\frac{d_Z(g^{-1}(y),p)}{d_Q(y,g(p))}
 \le\lim_{j\to\infty}K_j\|T_j^{-1}\|=1.
$$
The image of the exceptional set is null. In a normal ball about any point of $Q$, polar integration shows that almost every unit-speed radial segment meets this image only for a null set of times. Its lift by $g^{-1}$ is Lipschitz and has speed at most one almost everywhere. Thus $g^{-1}$ does not increase distances along these segments, and by continuity the same holds along every radial segment. Subdividing minimizing segments in $Q$ proves that $g^{-1}$ is short, a contradiction.
\end{proof}

\section{Projective lines at infinity}

Let $Y^n$ be a complete noncompact $\mathrm{CBB}(0)$ space. For now $Y$ may have boundary. Fix $p\in Y$ and write $r=d(p,\cdot)$.

\begin{lem}\label{cay:asymptotic}
As $R\to\infty$, $(Y,d/R,p)$ converges to a metric cone $(C(Z),o)$. The initial directions of rays from $p$ form a closed subset of $\Sigma_pY$ admitting a short surjection onto $Z$, given by the endpoints at infinity. The space $Z$ is compact and is $\mathrm{CBB}(1)$ if $\dim Z\ge2$.
\end{lem}

\begin{proof}
For unit speed rays $\gamma,\sigma$ from $p$, the Euclidean comparison angle at $p$ for $\gamma(s),\sigma(t)$ is nonincreasing in each parameter. Denote its limit by $\theta$. Then
$$
 \lim_{R\to\infty} R^{-2}d(\gamma(Ru),\sigma(Rv))^2
       =u^2+v^2-2uv\cos\theta\qquad (u,v>0).
$$
In any pointed subsequential limit, mark the rescaled rays at rational times, first for a countable dense family in the compact space of rays with the topology of local uniform convergence. The images of the other rays are determined by approximation. Indeed, comparison gives
\begin{equation}\label{cay:cvchord}
 \frac{d(\gamma(t),\sigma(t))}{t}
 \le \frac{d(\gamma(s),\sigma(s))}{s}
 \le 2\sin\frac{\angle_p(\gamma,\sigma)}{2}
 \qquad (0<s\le t)
\end{equation}
also for minimizing segments with common origin. Thus closeness at a fixed time controls the rescaled distances at all later times.

Every point of the limit lies on one of the resulting rays. If $r(x_i)/R_i\to u>0$, take segments from $p$ to $x_i$ converging on bounded intervals to a ray $\gamma$. Applying \eqref{cay:cvchord} at $s=1$ gives $d(x_i,\gamma(r(x_i)))=o(R_i)$. The distance formula above now identifies $\theta$ with the angle between the limit rays. After identifying rays with $\theta=0$, the angular space $Z$ is compact by \eqref{cay:cvchord}. It is the space of directions at the vertex, since every segment from the vertex is radial by the distance formula. The cone and the identification by marked rays are independent of the subsequence. This proves convergence by pointed precompactness and gives the curvature assertion by the theorem on spaces of directions \cite{AKP}.

The endpoint map is short by \eqref{cay:cvchord}. If the initial directions $v_i$ of a sequence of rays converge to $v$, take a locally uniform limit of the rays along a subsequence. For fixed $i$, the distance at time $t$ between the $i$th ray and the limit ray is at most $2t\sin(\angle(v_i,v)/2)$. Dividing by $t$ and sending $t$ to zero shows that the limit ray has initial direction $v$.
\end{proof}

\notationanchor{caybuse}For each $y\in Z$ choose a representative ray $\gamma_y$ from $p$ and put
$$
 b_y(x)=\lim_{t\to\infty}\big(t-d(x,\gamma_y(t))\big)
       =\lim_{t\to\infty}\frac{t^2-d(x,\gamma_y(t))^2}{2t}.
$$
The first expression is nondecreasing and bounded in absolute value by $r(x)$. The difference between the two expressions is at most $r(x)^2/(2t)$. Since half the squared distance to a point is $1$-concave, $b_y$ is convex and short. A limit of minimizing segments from $x$ to $\gamma_y(t)$ gives a ray $\eta$ calibrated by $b_y$, meaning that $b_y(\eta(s))=b_y(x)+s$. The lower bound follows by using the finite parameter $t$ in the first expression, and the upper bound follows from shortness.

\begin{lem}\label{cay:cvslopelem}
Each unit speed ray $\sigma$ from any point has a unique endpoint $z\in Z$, and
\begin{equation}\label{cay:slope}
 \lim_{t\to\infty}\frac{b_y(\sigma(t))}{t}=\cos d_Z(y,z).
\end{equation}
On compact annuli of positive radii in the rescaled spaces, $b_y/R$ converges to $(u,z)\mapsto u\cos d_Z(y,z)$ uniformly in $y$ and in the choice of representatives from $p$.
\end{lem}

\begin{proof}
First let $\sigma(0)=p$ and put $\theta=d_Z(y,z)$. The finite comparison angles are at least $\theta$, so the squared distance expression gives $b_y(\sigma(t))\le t\cos\theta$. Evaluating the first expression at $At$ gives
$$
 \liminf_{t\to\infty}\frac{b_y(\sigma(t))}{t}
 \ge A-\sqrt{A^2+1-2A\cos\theta}.
$$
Let $A\to\infty$. For varying rays take subsequences converging on bounded intervals. By \eqref{cay:cvchord}, their endpoints converge and the errors at times $t$ and $At$ relative to the limiting rays are $o(t)$ for each fixed $A$. Together with the segment approximation in Lemma~\ref{cay:asymptotic}, this proves the assertion on annuli.

For general $\sigma$, convexity and shortness give a limit on the left of \eqref{cay:slope}. Since $r(\sigma(t))=t+O(1)$, all rescaled accumulation points have radius one. Their angular variable is uniquely determined by the cosines in \eqref{cay:slope}, so $d(\sigma(t),\gamma_z(t))=o(t)$. In particular a ray calibrated by $b_y$ ends at $y$. Thus every point admits rays to all endpoints. The sublinear error also shows that changing base point preserves the angular distances at infinity.
\end{proof}

Assume henceforth that $\partial Y=\varnothing$ and $Z=Q$, so $n\ge17$. The next step gives an upper bound on the codimension of a totally convex set for each projective line.

\begin{prop}\label{cay:convex}
\notationanchor{cayta}For each $a\in Q$ there is a nonempty closed totally convex set $T_a\subset Y$ without intrinsic boundary, of dimension at least $n-8$, whose set of endpoints at infinity is $L_a$. Every ambient ray starting in $T_a$ and ending in $L_a$ stays in $T_a$.
\end{prop}

\begin{proof}
Fix $a$ and write $L=L_a$. Set
$$
 D=\{b_a\le1\},\qquad h=\sup_{y\in L} b_y,\qquad E_{>t}=E\cap\{h>t\}.
$$
Along a ray ending in $L$, the convex function $b_a$ has asymptotic slope zero and hence is nonincreasing. Thus $D$ has the ray property in the proposition. Along sequences tending to infinity with angular limit $z$, Lemma~\ref{cay:cvslopelem} and \eqref{cay:distance} give
\begin{equation}\label{cay:cvlimit}
 b_a/r\longrightarrow\sin d_Q(z,L),\qquad
 h/r\longrightarrow\cos d_Q(z,L).
\end{equation}
In $D$ such sequences can have angular limits only in $L$, and $h/r\to1$ there.

\smallskip
\noindent\textit{Deformations preserving the superlevel sets.}
On a complete totally convex set the ascending gradient flow of a Lipschitz geodesically concave function $u$ is distance nonincreasing. Along a flow curve $\zeta$ one has
$$
 (u\circ\zeta)'_+=|\nabla u|^2,\qquad
 \frac12\frac{\myd^+}{\myd t}d(\zeta(t),z)^2\le u(\zeta(t))-u(z).
$$
These facts hold also with intrinsic boundary \cite[Chapter~16]{AKP}. Suppose the set has the ray property above and $u$ is nondecreasing along rays ending in $L$. At the current point take a ray $\eta$ calibrated by $b_y$ for $y\in L$ and let $v$ be its initial direction. First variation of the lower support $b_y(\eta(s))-d(\cdot,\eta(s))$ and the gradient inequality give
$$
 \myd b_y(\nabla u)\ge\ip{v}{\nabla u}\ge\myd u(v)\ge0.
$$
Thus every such $b_y$, and hence $h$, is nondecreasing along the flow.

Apply this on $Y$ to $u=-b_a$ and stop the flow on first entering $D$. While $b_a\ge1/2$, comparison with $p$ shows that $r$ is nonincreasing and $|\nabla u|\ge1/(2r)$. The hitting time is finite and continuous, including its extension by zero on $D$, since the speed of decrease of $b_a$ across level one has a uniform positive lower bound for starting points in a bounded neighborhood. This gives a strong deformation retraction onto $D$.

Whenever $u$ attains its maximum, the flow retracts the space onto its maximum set. Indeed the distance to any maximizer is nonincreasing. A persistent positive gap in values would give a positive lower bound on $|\nabla u|$ by comparison with that maximizer. Thus the bounded trajectory has a maximizing accumulation point, and monotonicity of distance to that point gives convergence. The flow is short, so convergence is uniform on compact sets. Reparametrizing time gives the strong deformation retraction.

\smallskip
\noindent\textit{Reduction to cohomology at infinity.}
Use $\mathbb F_2$ coefficients. For closed $A\subset B$ write $H^i_A(B)=H^i(B,B\setminus A)$. On every closed totally convex $E\subset D$ the sublevel sets of $h$ are compact and cofinal among compact subsets. Hence
$$
 H^i_c(E)=\varinjlim_{t\to\infty} H^i(E,E_{>t}).
$$
Suppose $E$ is nonempty, has the ray property and has nonempty intrinsic boundary. Then $u=d_E(\cdot,\partial E)$ is concave on the interior \cite[Theorem~3.3.1]{PetrSemi}. This extends to all segments. Indeed if an interior parameter of a segment meets the boundary and one side contains an interior point of $E$, reflect that side into the other copy in the double. The new segment is still minimizing since folding is short. It branches from the original one, contradicting nonbranching in the double. Thus the open segment lies entirely in the interior or the whole segment lies in the boundary. A nonnegative concave function on a ray is nondecreasing, so the flow preserves every $E_{>t}$.

If $u$ has no maximum, compare on each nonempty compact set $E\setminus E_{>t}$ with a point of strictly larger value than its maximum there. This bounds $|\nabla u|$ below by a positive constant on that compact set. After a common finite time the whole space maps into $E_{>t}$, so $H^i(E,E_{>t})=0$. If $u$ has a maximum, its maximum set still has the ray property. The retraction preserves the superlevel sets even at the limiting time because $h$ is nondecreasing. Thus the maximum set has the same compactly supported cohomology. Its dimension is strictly smaller. Otherwise it has positive measure in the dimension of $E$, hence a common regular point with $E$. Invariance of domain in manifold charts gives an open set of maxima, impossible since $u$ decreases immediately towards a closest boundary point.

It therefore suffices to prove $H^{n-8}_c(D)\ne0$. Successive maximum sets must then have dimension at least $n-8$ and the procedure stops with empty intrinsic boundary. Equation~\eqref{cay:cvlimit} and the ray property give exactly the endpoint set $L$.

First, $H^{n-9}(D)=0$. Indeed $\sup_{y\in Q}b_y$ is convex and its ratio to $r$ tends to one. Retract $Y$ onto its compact minimum set, then successively retract onto maxima of the intrinsic boundary distance. This gives a compact boundaryless totally convex $S_0$ homotopy equivalent to $Y$ and to $D$. Every ambient Busemann function is constant on $S_0$. Along a complete forward quasigeodesic in $S_0$ it is convex and bounded above. Such curves exist in every initial direction \cite[\S5 and Appendix~A]{PetrSemi}, so every directional derivative is nonpositive. Testing from both ends of any segment gives constancy.

At an intrinsic regular point $x$ of $S_0$ the tangent cone $T_xY$ splits off $T_xS_0=\R^\ell$, where $\ell=\dim S_0$. For every ray from $x$ with initial direction $v$, use its own Busemann function and the preceding lower support in the directions $\pm w\in\R^\ell$. This gives $0\ge\ip{v}{\pm w}$, so all ray directions lie in the other factor. Lemma~\ref{cay:asymptotic} gives $n-\ell-1\ge16$. Thus $\ell<n-9$, proving the vanishing. Taking the direct limit of the exact sequences of pairs gives an injection
\begin{equation}\label{cay:cvinject}
 \varinjlim_{t\to\infty} H^{n-9}(D_{>t})\ \hookrightarrow\ H^{n-8}_c(D).
\end{equation}
We will construct a compatible family of nonzero classes on the left.

\smallskip
\noindent\textit{A product defined by seventeen distances.}
Fix $q\in L$. On $\{r>r_0\}$ we construct a continuous map $(s,\Psi)$ to $(0,\infty)\times Q$ asymptotic to the polar coordinates of the cone. Over $(R,\infty)\times B_\delta(q)$ it will be a trivial bundle for suitable $R,\delta$.

First obtain a continuous angular map $\Phi$. In the Jordan model choose finitely many $y_j\in Q$ spanning the linear span of $Q$. The map $P\mapsto ((P,y_j)_J)_j$ has a linear left inverse on this span, and $(P,y_j)_J=\cos^2d_Q(P,y_j)$ for $P\in Q$. Apply the left inverse to $((b_{y_j}/r)^2)_j$ and project to $Q$ in a tubular neighborhood. Lemma~\ref{cay:cvslopelem} shows that the projection is defined for large $r$ and that $\Phi$ converges to the angular coordinate uniformly on rescaled compact annuli away from the vertex.

\notationanchor{caypolar}In $T_qQ$ choose the unit vertices $v_1,\ldots,v_{17}$ of a regular simplex with pairwise inner products $-1/16$. Take $\theta>0$ sufficiently small and put $z_i=\exp_q(\theta v_i)$. Consider
$$
 A(x)=\big(d(x,\gamma_{z_i}([0,\infty)))\big)_i,\qquad
 A_\infty(u,z)=\big(u\sin d_Q(z,z_i)\big)_i .
$$
The second map gives distances to the corresponding radial rays for $z$ near $q$. The rows of its differential at $(1,q)$ are $(\sin\theta,-\cos\theta\,v_i^*)$, which are independent. It has a smooth inverse on the image of a small angular neighborhood times all positive radii. Indeed the normalization $A_\infty(1,z)/|A_\infty(1,z)|$ is locally invertible at $q$ by this differential and homogeneity, and the norm then determines the radius.

At $(1,q)$ the feet on the rays are $(\cos\theta,z_i)$. For two different feet the cosine of the Euclidean comparison angle at $(1,q)$ is
$$
 1-2\cot^2\theta\,\sin^2\!\big(d_Q(z_i,z_j)/2\big)
 \longrightarrow -1/16\qquad(\theta\downarrow0).
$$
For each foot paired with $(2,q)$ the cosine is $-\sin\theta$. The angles remain strictly obtuse on a neighborhood of $(1,q)$. At $x\in Y$ every nearest point on a chosen ray has parameter at most $2r(x)$ since the ray contains $p$. After rescaling by $1/r(x)$ all such minimizers converge along subsequences to the unique corresponding feet at the limiting angle. Hence for large $r$ and $\Phi$ near $q$ we have $A/r=A_\infty(1,\Phi)+o(1)$ uniformly, and all comparison angles remain strictly obtuse, using $\gamma_q(2r)$ as the extra point. The rays are closed sets at positive distance from $x$ in this region. Angle comparison and the regular distance map theorem \cite[Definition~5.1, Example~6.4 and Theorem~6.8]{KapStab} give local product neighborhoods with projection $A$.

\notationanchor{caybundle}Write $(s',\Psi')=A_\infty^{-1}A$ there. We have $|\log(s'/r)|+d_Q(\Psi',\Phi)=o(1)$. Replace $(r,\Phi)$ by $(s',\Psi')$ near $q$, interpolating in log radius and local angular coordinates on a slightly larger neighborhood with a cutoff in $\Phi$. The resulting $(s,\Psi)$ satisfies $1/2<s/r<2$ after increasing $r_0$. For sufficiently small $\delta>0$ and large $R>2r_0$ the open set
$$
 V=(s,\Psi)^{-1}\big((R,\infty)\times B_\delta(q)\big)
$$
lies entirely where the replacement is exact. There the map is proper over this base since preimages of compact sets are bounded and stay away from $r=r_0$. Its image is open by the local products, closed by properness and nonempty by considering $\gamma_q$. The fibers are compact and locally conically stratified by the same local product theorem. Identifying the base with $\R^{17}$, the bundle criterion \cite[Theorem~4.4]{KapStab} and contractibility of the base give
\begin{equation}\label{cay:cvbundle}
 V\cong F\times (R,\infty)\times B_\delta(q),\qquad (s,\Psi)=\operatorname{pr}_{2,3}.
\end{equation}
The fiber over $(S,q)$ has diameter $o(S)$ as $S\to\infty$ since it rescales to $(1,q)$. For $S$ large every segment between points of that fiber stays in $V$ by the same convergence. As each component meets the fiber, $V$ is connected.

\smallskip
\noindent\textit{The cup product along one fiber.}
For connected nonempty open sets $O\subset O'$ in $Y$, extension by zero gives
$$
 H_c^n(O)\ \xrightarrow{\ \cong\ }\ H_c^n(O')\cong\mathbb F_2.
$$
\notationanchor{caymanifold}Write $Y_{\rm man}$ for the open manifold part of $Y$. The regular points, those with Euclidean tangent cone, form a dense convex set by \cite[Corollary~6.10 and the observation following it]{KLP}. They belong to $Y_{\rm man}$ by the conical neighborhood theorem \cite[Theorem~8.2]{KLP}. Join two regular points of $O$ by a finite chain of overlapping balls $B_r(x)$ with $B_{3r}(x)\subset O$, allowing the radii to vary. Such a chain exists by connectedness. Choose a regular point in each successive overlap. Consecutive points lie in a common $B_r(x)$ of the chain, so a minimizing segment between them stays in $B_{3r}(x)$ and consists of regular points. Every point of $O\cap Y_{\rm man}$ can be joined to a regular point in a small coordinate ball contained in $O$. Thus $O\cap Y_{\rm man}$ is connected, and the same holds for $O'$.

Since $\partial Y=\varnothing$, the topological stratification of $Y$ has no strata of dimensions $n-1$ or $n-2$, and its top stratum is open \cite[8.17--8.18]{KLP}. Each lower stratum is a countable union of compact subsets of coordinate charts. Intersecting these with $Y\setminus Y_{\rm man}$ and applying the countable closed sum theorem gives covering dimension at most $n-3$ for this complement. Thus $H_c^{n-1}$ and $H_c^n$ vanish on $O\setminus Y_{\rm man}$. The exact sequence for compact supports identifies $H_c^n(O\cap Y_{\rm man})$ with $H_c^n(O)$ by extension by zero, and likewise for $O'$. One may use sheaf cohomology here, which agrees with singular cohomology on the locally contractible open sets. The class of a single coordinate ball in $O\cap Y_{\rm man}$ generates the top compactly supported cohomology of both connected manifolds over $\mathbb F_2$. This proves the asserted isomorphism.

By \eqref{cay:cvbundle} and the K\"unneth formula, $H^{n-17}(F)\cong H_c^n(V)\cong\mathbb F_2$. Here $F$ is locally contractible by restricting local contractions in the product and projecting to $F$. Let $\alpha\in H^{n-17}(V)$ be the pullback of the generator from $F$.

Fix $\eps>0$ sufficiently small and take $t$ large. The open set
$$
 P_t=\{h>t,\ b_a<\eps h\}
$$
contains $D_{>t}$ for $t>1/\eps$ and retracts onto it by the stopped flow of $-b_a$, since $h$ does not decrease. On $P_t$, $r\ge h>t$, and \eqref{cay:cvlimit} gives $d_Q(\Psi,L)<2\eps$. Let $\pi_L$ be the tubular projection to $L$. The relatively closed set
$$
 C_t=\{x\in P_t:\pi_L\Psi(x)=q\}
$$
lies in $V$, taking $2\eps<\delta$ and $t>2R$. Pull back the local class in $H^8_{\{q\}}(L)$ by $\pi_L\Psi$, restrict to $P_t\cap V$ and take the cup product with $\alpha$. By excision this defines a class in $H^{n-9}_{C_t}(P_t)$. Write $w_t\in H^{n-9}(P_t)$ for its image on forgetting supports. These classes are compatible under restriction as $t$ increases.

For fixed $t$ and sufficiently large $S$, pull back the degree nine Thom class of $\{S\}\times L$ by $(s,\Psi)$. Its support
$$
 K=\{s=S,\ \Psi\in L\}
$$
is compact and contained in $P_t$ since $r/S\to1$, $h/r\to1$ and $b_a/r\to0$ there as $S\to\infty$. The cup product of $w_t$ with this compactly supported class is nonzero in $H^n_c(P_t)$. Indeed, first take the relative product, supported on
$C_t\cap K=F\times\{(S,q)\}$.
In a small product neighborhood of this compact fiber inside $P_t\cap V$, the eight tangential coordinates pulled back from $L$, the radial coordinate and the eight normal coordinates give the point class of the seventeen-dimensional base. Its product with $\alpha$ generates the top compactly supported cohomology of the neighborhood by \eqref{cay:cvbundle}. Extension by zero to the component of $P_t$ preserves this generator. Enlarging supports from $C_t\cap K$ to $K$ and passing to compact supports gives exactly the asserted cup product by naturality.

Consequently the restrictions of $w_t$ to $D_{>t}$ are compatible nonzero classes. By \eqref{cay:cvinject}, $H^{n-8}_c(D)\ne0$, which completes the construction of $T_a$.
\end{proof}

\section{Flat strips and normal directions}

Let $Y^n$ be complete, without boundary, with curvature at least zero and asymptotic cone $C(Q)$. Fix $a\in Q$ and write $L=L_a$ and $T=T_a$ as in Proposition~\ref{cay:convex}. We will show that $T$ has codimension eight and that every Busemann function for a ray ending at $a$ agrees with the distance to $T$ up to a constant.

\notationanchor{caycal}Let $\beta$ be one such Busemann function. By \eqref{cay:slope} every ray calibrated by $\beta$ ends at $a$. We first claim that
\begin{equation}\label{cay:rayorth}
 \beta|_T=c_\beta,\qquad v\perp T_xT
\end{equation}
for the initial direction $v$ of any ray calibrated by $\beta$ starting at $x\in T$. Here orthogonality means that $\ip{v}{w}=|v|\,|w|\cos\angle(v,w)$ vanishes for every $w\in T_xT$.

Indeed, $\beta$ has sublinear growth on $T$. Join a fixed point of $T$ to any sequence escaping to infinity in $T$. Along a subsequence the segments converge to a ray in $T$. At the respective terminal radii $r$ the distances from the endpoints to the corresponding points of the ray are $o(r)$ by comparison from their common origin. The ray ends in $L$, so its slope for $\beta$ is zero. This gives the asserted growth along every such sequence.

In a complete Alexandrov space without boundary there is a unit speed quasigeodesic defined on all of $\R$ with any prescribed initial direction. A $\lambda$-concave function remains $\lambda$-concave along it \cite[\S5 and Theorem~A.0.1]{PetrSemi}. Along each forward quasigeodesic in $T$, the restriction of $\beta$ is convex and grows sublinearly, so its initial derivative is nonpositive. This derivative depends only on the initial direction, by the differential of $-\beta|_T$. Testing at both ends of any minimizing segment in $T$ proves constancy.

For a calibrated ray $\xi$ starting at $x$ with initial direction $v$, the lower support $\beta(x)+t-d(\cdot,\xi(t))$ and first variation give $0\ge\ip{v}{w}$, first for directions of segments in $T$ and then on $T_xT$. Total convexity embeds $T_xT$ isometrically in $T_xY$. On the ambient cone
$$
 \ip{v}{w}=\lim_{R\to\infty}\bigl(R-d_{T_xY}(Rv,w)\bigr)
$$
is convex. Its negative is nonnegative and concave on the boundaryless cone $T_xT$, hence constant along every complete quasigeodesic there. Its derivative at the vertex therefore vanishes in every direction. Homogeneity proves \eqref{cay:rayorth}.

\begin{lem}\label{cay:raystrip}
Let $\sigma$ be a unit speed minimizing segment of length $D$ in $T$ or a ray in $T$ with $D=\infty$. If $\xi$ starts at $x=\sigma(0)$ and is calibrated by $\beta$, there is an isometric embedding of $[0,D]\times[0,\infty)$ into $Y$ satisfying
$$
 F(s,0)=\sigma(s),\qquad F(0,t)=\xi(t),\qquad
 \beta(F(s,t))=c_\beta+t.
$$
For a ray the domain is the entire closed quadrant.
\end{lem}

\begin{proof}
For $s,t>0$ put $h=d(\xi(t),\sigma(s))$. Shortness of $\beta$ gives $h\ge t$, and the right angle at $x$ gives $h^2\le t^2+s^2$ by hinge comparison. Let $\theta$ be the angle at $\xi(t)$ between the backward direction and a minimizing segment to $\sigma(s)$. The forward and backward directions split off a line in the tangent cone, so the forward angle is $\pi-\theta$. The lower support using $\xi(t+\tau)$ for $\tau>0$ bounds the initial derivative of $\beta$ along this segment below by $-\cos\theta$. Convexity and angle comparison give
$$
 c_\beta\ge c_\beta+t-h\cos\theta,\qquad
 \cos\theta\le\frac{t^2+h^2-s^2}{2th}.
$$
It follows that $h^2=t^2+s^2$.

A shortest arc in $\Sigma_xY$ between the initial directions spans a Euclidean quadrant in $T_xY$. Restrict the gradient exponential at $x$ to the indicated strip in it. This map is short and agrees with the two given curves on the axes \cite[\S3.1]{PetrSemi}. By the distance equality just proved it preserves every segment joining the axes. Given two interior points $(s_i,t_i)$, draw the lines from $(0,R)$ through them to the bottom edge. For large $R$ the intercepts $s_iR/(R-t_i)$ lie in $[0,D]$. If they coincide we have one distance-preserving segment. Otherwise the intercepts and $(0,R)$ form a triangle all of whose sides map to minimizing segments of the same lengths. Triangle comparison bounds the image distance below by the original one. Shortness and continuity give the isometry on the closed strip. Finally
$$
 R-\sqrt{s^2+(R-t)^2}\le\beta(F(s,t))-c_\beta\le t.
$$
Let $R$ tend to infinity.
\end{proof}

\noindent\textit{Transport along a projective line.}
Let $\gamma$ be a ray from $x\in T$ ending at $q\in L$. It stays in $T$ by Proposition~\ref{cay:convex}. In a quadrant as in Lemma~\ref{cay:raystrip} with base $\gamma$, the rays making angles $\theta\in[0,\pi/2]$ with the base give at infinity a unit speed minimizing arc from $q$ to $a$. Indeed their distances at equal times give exactly the Euclidean angles at infinity. In the coordinates of \eqref{cay:polar} this arc has the form
$$
 \theta\longmapsto P_a(\pi/2-\theta,u),\qquad u\in S(H_q).
$$
\notationanchor{cayquad}Denote by $\mathcal U(\gamma)$ the nonempty set of all such $u$, keeping $\beta$ fixed.

\begin{lem}\label{cay:raytransport}
If $\delta$ is a ray from any point of $T$ ending at $z\in L$ and $\alpha=d_Q(q,z)<\pi/2$, then
$$
 \mathcal U(\delta)=A_{zq}\mathcal U(\gamma),\qquad
 A_{zq}=\frac{\operatorname{pr}_{H_z}|_{H_q}}{\cos\alpha}.
$$
\end{lem}

\begin{proof}
Choose a quadrant $F$ realizing $u\in\mathcal U(\gamma)$. Join $\gamma(R)$ to $\delta(R)$ in $T$. Apply Lemma~\ref{cay:raystrip} to this segment with initial vertical ray $F(R,\cdot)$. Use the other vertical ray of the strip as the initial ray for a second strip along $\delta$ from $\delta(R)$ back to $\delta(0)$. If the first segment has zero length, use $F(R,\cdot)$ directly. Reversing the horizontal coordinate of the second strip gives a strip $J_R$ over $\delta|_{[0,R]}$ with
$$
 d(F(R,R),J_R(R,R))=d(\gamma(R),\delta(R)).
$$
By properness a subsequence of $J_R$ converges locally uniformly to a quadrant $J$ realizing some $v\in\mathcal U(\delta)$. Comparison on the diagonals from $\delta(0)$ gives
$$
 R^{-1}d(J_R(R,R),J(R,R))\le d(J_R(1,1),J(1,1))\longrightarrow0.
$$
Divide the preceding distance equality by $R$ and pass to the asymptotic cone. The two points on the left have radius $\sqrt 2$ and labels $P_a(\pi/4,u)$ and $P_a(\pi/4,v)$. Let $\omega$ be the distance in $Q$ between these labels. The cone formula gives $4(1-\cos\omega)=2(1-\cos\alpha)$. By \eqref{cay:polar} and \eqref{cay:trace},
$$
 \cos\omega=\frac{1+\cos\alpha}{2},\qquad
 \cos^2\omega=\frac{1+2\ip{u}{v}+\cos^2\alpha}{4}.
$$
Hence $\ip{u}{v}=\cos\alpha=|\operatorname{pr}_{H_z}u|$. This forces $v=A_{zq}u$. Exchange the rays and use $A_{qz}=A_{zq}^{-1}$ for the other inclusion.
\end{proof}

\begin{lem}\label{cay:rayloops}
Compositions of the $A_{zq}$ along geodesic polygons in $L$ based at $q$ with all side lengths less than $\pi/2$ act transitively on ordered pairs in $S(H_q)$ with any given angle.
\end{lem}

\begin{proof}
Choose coordinates with $H_q=\mathbb O\oplus0$. For a unit octonion $s$ put $\mathcal G_s=\{(w,sw):w\in\mathbb O\}$. The sequence of Hopf planes
$$
 H_q\longrightarrow \mathcal G_s\longrightarrow 0\oplus\mathbb O
 \longrightarrow \mathcal G_1\longrightarrow H_q
$$
corresponds to a loop with four sides of length $\pi/4$. The first two normalized projections send $(u,0)$ to $(u,su)/\sqrt2$ and then to $(0,su)$. The last two give $(su,0)$. Thus the group contains every left multiplication $\lambda_s$ by a unit octonion. In particular it is transitive on the sphere.

It suffices to prove transitivity of the stabilizer of $1$ on the imaginary unit sphere. For distinct imaginary units $u,v$ put $r=u-v$. Choose an imaginary unit $p$ along $u+v$, or perpendicular to $r$ if $u+v=0$. Choose a unit $h$ perpendicular to $1,p,r,pr$. The quaternion subalgebra spanned by $1,p,h,ph$ contains $u+v$ and is perpendicular to $r$, since $\ip{ph}{r}=-\ip{h}{pr}$. The group element
$$
 U=\lambda_{\overline{ph}}\lambda_p\lambda_h
$$
fixes this subalgebra pointwise by associativity there. For imaginary $w$, alternativity gives $\lambda_w^2=-|w|^2\Id$. By polarization $\lambda_r$ anticommutes with each of the three factors of $U$. Thus $Ur=-\lambda_r U(1)=-r$, so $Uu=v$. Moving the first member of an ordered pair to $1$ proves the claim.
\end{proof}

Choose rays from $T$ to the successive vertices of any such polygon, starting and ending with $\gamma$. Lemma~\ref{cay:raytransport} makes $\mathcal U(\gamma)$ invariant under the loop group. Consequently
\begin{equation}\label{cay:rayall}
 \mathcal U(\gamma)=S(H_q).
\end{equation}
In particular, even with the base ray fixed we can prescribe any minimizing arc from $q$ to $a$ at infinity.

\section{Distance to the convex sets and their intersection}

\noindent\textit{Eight normal directions.}
Keep $a,T,\beta,\gamma,q$ fixed. Suppose that the initial direction $e$ of $\gamma$ has an opposite in $T_xY$. Split $T_xY=\R e\times N_x$ along this line \cite{AKP}. For every $u\in S(H_q)$ choose a quadrant realizing $u$ by \eqref{cay:rayall}. Its vertical ray has initial direction $v_u\in N_x$ by \eqref{cay:rayorth}. The ray at angle $\theta$ to the base starts in direction
$$
 (\cos\theta\,e,\sin\theta\,v_u).
$$
Indeed the inner product with $e$ determines the first coordinate, and the remaining component has length and inner product with $v_u$ both equal to $\sin\theta$. Comparing the chord at infinity with the initial chord for two such rays gives
$$
 2\sin\left(\frac{d_Q(P_a(\pi/2-\theta,u),P_a(\pi/2-\theta,u'))}{2}\right)
 \le \sin\theta\,d_{N_x}(v_u,v_{u'}).
$$
By \eqref{cay:polar} the velocity at $\theta=0$ has off-diagonal blocks $u,u^*$ and zero diagonal blocks. It depends linearly and isometrically on $u$. Divide by $\sin\theta$ and let $\theta\downarrow0$ to get
\begin{equation}\label{cay:raychord}
 d_{N_x}(v_u,v_{u'})\ge |u-u'|.
\end{equation}
In particular $v_u,v_{-u}$ are opposite. This conclusion also holds at a singular point whenever the base direction has an opposite.

Now let $x$ be an intrinsic regular point of $T$, and put $m=\dim T$. Then $T_xT=\R^m$ splits off $T_xY$. A ray from $x$ to any $q\in L$ stays in $T$, so its initial direction has an opposite. Choose an orthonormal basis $u_1,\ldots,u_8$ of $H_q$. The directions $v_{\pm u_i}$ are orthogonal to $T_xT$ by \eqref{cay:rayorth}, and those with different indices make angles at least $\pi/2$ by \eqref{cay:raychord}. Splitting off one opposite pair leaves the others in the complementary factor, since their inner products with both unit vectors on the line are nonpositive. Thus $m+8\le n$. By Proposition~\ref{cay:convex}, $m\ge n-8$, whence
$$
 \dim T=n-8,\qquad T_xY=T_xT\times\R^8.
$$
Taking $u'=\pm u_i$ in \eqref{cay:raychord} gives $\ip{v_u}{v_{u_i}}=\ip{u}{u_i}$. Hence every unit normal direction starts a ray calibrated by $\beta$.

\begin{lem}\label{cay:raydistance}
\notationanchor{cayfa}Put $f_a=d(\cdot,T_a)$. Then $\beta=c_\beta+f_a$. Every $w\in Y$ lies on a ray calibrated by $\beta$ starting at its unique nearest point $\Pi_aw\in T_a$, and
\begin{equation}\label{cay:raypyth}
 d(w,z)^2=f_a(w)^2+d(\Pi_aw,z)^2\qquad(z\in T_a).
\end{equation}
\end{lem}

\begin{proof}
For $w\in T$ take any calibrated ray from $w$. Otherwise put $d_0=f_a(w)>0$. Choose a nearest point $x\in T$ by properness, and intrinsic regular points $x_j\in T$ tending to $x$. Set $d_j=d(w,x_j)$ and let $u_j$ be an initial direction from $x_j$ to $w$. For any unit $h\in T_{x_j}T$ take a forward quasigeodesic $\sigma$ in $T$ starting in direction $h$. The restriction of $\tfrac12d(w,\cdot)^2$ to $T$ is $1$-concave by total convexity. First variation and the quasigeodesic inequality give
$$
 d_0^2\le d(w,\sigma(t))^2\le d_j^2-2td_j\ip{u_j}{h}+t^2
 \qquad(t\ge0).
$$
Taking $h$ along the tangential projection of $u_j$ when it is nonzero and minimizing in $t$ bounds the length of this projection by $\sqrt{d_j^2-d_0^2}/d_j\to0$. Choose unit normals $v_j$ with $|v_j-u_j|\to0$. The calibrated rays $\xi_j$ in these directions satisfy
$d(w,\xi_j(d_j))\le d_j|u_j-v_j|$ by hinge comparison. A locally uniform subsequential limit is a calibrated ray from $x$ through $w$. Thus $\beta(w)=c_\beta+d_0$. Apply Lemma~\ref{cay:raystrip} with base a segment from $x$ to $z\in T$ to get \eqref{cay:raypyth} with $x$ in place of $\Pi_aw$. This also proves uniqueness of $x$.
\end{proof}

The function $f_a$ is therefore convex and short. Every ray ending at $a$ calibrates its own Busemann function and hence $f_a$. From $w\notin T_a$ there is exactly one such ray. Indeed, prepend the same minimizing segment from $\Pi_aw$ to $w$ to any two of them. The increase of $f_a$ equals the length along each concatenation, so both are rays. Nonbranching gives uniqueness.

\noindent\textit{Three perpendicular points.}
For $a\perp b$, the function $f_b$ is constant along every ray ending at $a$. First start the ray at $x\in T_a$. A ray from $x$ to $b$ lies in $T_a$, hence is orthogonal at $x$ to the first ray. The lower support for $f_b$ given by the second ray yields a nonnegative initial derivative along the first. Its slope at infinity is zero by \eqref{cay:slope}, so convexity gives constancy. For other starting points use Lemma~\ref{cay:raydistance} and uniqueness outside $T_a$. In particular,
$$
 f_b(\Pi_aw)=f_b(w)\qquad(a\perp b).
$$

For a frame $(a,b,c)$ write $S_{abc}=T_a\cap T_b\cap T_c$. The preceding identity gives $p=\Pi_c\Pi_b\Pi_aw\in S_{abc}$ for any $w\in Y$. Applying \eqref{cay:raypyth} three times gives
\begin{equation}\label{cay:raythree}
 d(w,s)^2=f_a(w)^2+f_b(w)^2+f_c(w)^2+d(p,s)^2
 \quad(s\in S_{abc}).
\end{equation}

\begin{lem}\label{cay:rayframe}
For every frame $(a,b,c)$ and every $y\in L_a$ one has $T_b\cap T_c\subset T_y$.
\end{lem}

\begin{proof}
Assume $y\ne b,c$. A ray from $x_0\in T_b\cap T_c$ ending at $a$ stays in this intersection. At each positive time its forward direction has an opposite. At such a point $x$ use the remaining ray as base in $T_c$. By \eqref{cay:raychord}, applied with $c$ in place of $a$, there are two rays from $x$ ending at $c$ with opposite initial directions. Both lie in $T_b$.

In the round sphere $L_a$ take the minimizing arc from $c$ through $y$ to its antipode $b$. Using each of the two rays as base in $T_b$, realize this same arc at infinity by \eqref{cay:rayall}. The ray to $y$ in each quadrant makes the acute angle $d_Q(c,y)$ with its base. These two rays to $y$ must be distinct, since a direction cannot make acute angles with both ends of a line in $T_xY$. Uniqueness outside $T_y$ forces $x\in T_y$. Letting $x\to x_0$ proves the inclusion.
\end{proof}

\notationanchor{caysoul}Consequently the common zero set $S=\bigcap_{a\in Q}T_a$ equals $S_{abc}$ for every frame. Indeed, if $s\in S_{abc}$, the lemma puts $s$ in $T_y$ for every $y\in L_a$. For $z\notin\{a\}\cup L_a$, let $L_{c'}$ be the line through $a,z$ and let $b'$ be its intersection with $L_a$. Apply the lemma to the frame $(c',a,b')$ and $s\in T_a\cap T_{b'}$ to get $s\in T_z$. Thus $S$ is nonempty, closed and totally convex. By \eqref{cay:raythree} its distance function satisfies
$$
 d_S:=d(\cdot,S)=\sqrt{f_a^2+f_b^2+f_c^2}.
$$
It is short and convex, since the Euclidean norm is convex and nondecreasing in each coordinate on the nonnegative orthant.

\section{Normal directions and endpoints at infinity}

\notationanchor{caynormal}Choose an intrinsic regular point $s$ of $S$ and write $\ell=\dim S$, allowing $\ell=0$ for a singleton. Split the orthogonal axes of $T_sS$ to write
$$
 T_sY=\R^\ell\times C(W),\qquad T_sS=\R^\ell\times\{o_W\}.
$$
The remaining factor is a cone since it consists of the vectors projecting to zero on the Euclidean factor, a condition preserved by dilations. Give its unit directions $W$ the angular distance.

\noindent\textit{Rays from $s$.}
We have $\myd_s d_S(h,\zeta)=|\zeta|$. Indeed, under rescaling at $s$ the subset $S$ converges on bounded sets to the indicated copy of $T_sS$. Fixed short segments in $S$ give a dense set of directions. Conversely, for points of $S$ tending to $s$ take a subsequence along which the initial directions of the joining segments converge in $\Sigma_sS$. Approximate their limiting direction by that of a fixed short segment. Hinge comparison bounds the error at equal radii by the radius times the initial chord distance. This proves both inclusions, with the singleton case immediate. Distances to the subsets converge as well, since for points in a ball one need only seek nearest points in the ball of twice the radius.

For each $v\in W$ take a unit speed quasigeodesic $\gamma_v$ from $s$ with initial direction $v$. Along it $d_S$ is convex and short with initial derivative one, hence $d_S(\gamma_v(t))=t$ for $t\ge0$. This forces $\gamma_v$ to be a ray, unique for that direction by hinge comparison. Conversely every ray from $s$ ending at $a$ is normal to $T_sS\subset T_sT_a$ by \eqref{cay:rayorth} and Lemma~\ref{cay:raydistance}.

Let $f:W\to Q$ send $v$ to the endpoint at infinity of $\gamma_v$. Every endpoint is attained from $s$, and the initial angle dominates the angle at infinity by Lemma~\ref{cay:asymptotic}. Thus $f$ is a short surjection. In particular $\dim W\ge16$, and the space of directions theorem gives a compact $\mathrm{CBB}(1)$ space $W$. Moreover,
\begin{equation}\label{cay:rayfibres}
 f(v)\perp f(w)\quad\Longrightarrow\quad d_W(v,w)=\pi/2 .
\end{equation}
Indeed $\gamma_w$ then lies in $T_{f(v)}$ whereas $\gamma_v$ is orthogonal to it at $s$.

\begin{lem}\label{cay:raylifts}
Every minimizing arc in $Q$ has a unique isometric lift through any given point of $W$ above its initial point.
\end{lem}

\begin{proof}
Start at $v\in W$ with $f(v)=a$. Extend the arc to length $\pi/2$ with endpoint $b$. Since $\gamma_v$ lies in $T_b$, \eqref{cay:rayall} gives a quadrant with this base realizing the extended arc at infinity. The initial directions of its rays from $s$ give the required isometric lift in $W$.

For uniqueness, first truncate to length $t<\pi/2$. Extend the arc slightly backwards so that the whole arc is still minimizing. Lift the added piece from $v$ in the reverse direction and prepend its reversal to both proposed lifts. Each path is minimizing, since its length equals the distance of the projected endpoints and $f$ is short. Nonbranching gives equality. Continuity includes the endpoint at $\pi/2$. The same uniqueness holds for the reversed arc.
\end{proof}

\begin{lem}\label{cay:rayisometry}
The endpoint map $f:W\to Q$ is an isometry.
\end{lem}

\begin{proof}
\notationanchor{caylift}Write $K_a=f^{-1}(a)$. For $x\in K_a$ lift the arcs $t\mapsto P_a(t,u)$ from $x$ to time $\pi/2$ and denote their endpoints by $g_x(u)$. Thus
$$
 g_x:S(T_aQ)\longrightarrow f^{-1}(L_a),\qquad
 f\circ g_x=\pi_a,\qquad g_x(u)=g_{x'}(u)\ \Longrightarrow\ x=x'.
$$
The last implication follows by uniqueness for the reversed arc. For each $z\in L_a$ the map $g_x$ sends $S(H_z)$ onto $K_z$. Indeed, by \eqref{cay:rayfibres} every point of $K_z$ can be joined to $x$ by a minimizing arc of length $\pi/2$. Its projection is minimizing with the same length.

The map $g_x$ is short for spherical distance. Let $\xi_u$ be the initial direction of the lift for $u$. Since $f$ is short, $\angle(\xi_u,\xi_v)\ge\angle(u,v)$. In particular $\xi_u,\xi_{-u}$ are opposite and split off a line in $T_xW$. Their angles with $\xi_v$ sum to $\pi$, as do the two lower bounds, so both inequalities are equalities. Spherical hinge comparison at time $t<\pi/2$ bounds the distance of the lifts by
$$
 \arccos\bigl(\cos^2 t+\sin^2 t\cos\angle(u,v)\bigr).
$$
Let $t\uparrow\pi/2$.

Fix $z\in L_a$. For $w\in L_a$ with $d_Q(z,w)<\pi/2$ and $u\in S(H_z)$ the spherical arc from $u$ to $A_{wz}u$ has length $d_Q(z,w)$. Both $g_x$ and $f$ are short, so $g_x$ maps this arc to the isometric lift of the unique short arc from $z$ to $w$ starting at $g_x(u)$. Apply uniqueness along successive sides of any loop as in Lemma~\ref{cay:rayloops}. Its composition $U$ satisfies
$$
 g_x(u)=g_{x'}(v)\quad\Longrightarrow\quad
 g_x(Uu)=g_{x'}(Uv)
 \qquad(u,v\in S(H_z),\ x,x'\in K_a).
$$

Fix $x,u$. For $x'\ne x$ in $K_a$, choose $v\in S(H_z)$ with $g_x(v)=g_{x'}(u)$. Then $v\ne u$. If $\theta=\angle(u,v)\in(0,\pi)$, the loops fixing $u$ imply that $g_x$ is constant on the sphere of vectors making angle $\theta$ with $u$. Their pairwise chord lengths fill $[0,2\sin\theta]$. Taking both starting points equal to $x$ in the implication above and using transitivity on ordered pairs, we see that $g_x$ takes equal values on every sufficiently close pair in $S(H_z)$. It is therefore constant on this connected sphere, contrary to $g_x(u)\ne g_{x'}(u)$.

Hence $v=-u$. Every $x'\ne x$ in $K_a$ satisfies $g_{x'}(u)=g_x(-u)$, so there is at most one such $x'$. On the other hand, starting at any point of $K_z$ and interchanging $a$ and $z$ gives a continuous surjection of $\pi_z^{-1}(a)\cong S^7$ onto $K_a$. Thus $K_a$ is connected and must be a singleton. All fibers are singletons, and isometric lifting now proves the assertion.
\end{proof}

\begin{prop}\label{cay:boundaryless}
If $Y^n$ is a complete $\mathrm{CBB}(0)$ space without boundary and its asymptotic cone is $C(Q)$, then $T_sY\cong X_{n-17}$ for some $s\in Y$. If $n=17$, then $Y$ is isometric to $C(Q)$.
\end{prop}

\begin{proof}
Lemma~\ref{cay:rayisometry} gives $W\cong Q$, so $n=\ell+17$ and the splitting at $s$ gives the required tangent cone. For $n=17$ every direction at $s$ is normal. Each minimizing segment from $s$ agrees with the ray in its initial direction, so $(r,v)\mapsto\gamma_v(r)$ maps $C(W)$ onto $Y$. For $r,t>0$ the function
$$
 \lambda\longmapsto
 \lambda^{-1}d\bigl(\gamma_v(\lambda r),\gamma_w(\lambda t)\bigr)
$$
is nonincreasing by triangle comparison. Its limits at zero and infinity are the corresponding distances in $C(W)$ and $C(Q)$. They agree by the isometry of the links. This proves the global isometry.
\end{proof}

\section{Rigidity in the presence of boundary}

\begin{maintheorem}\label{cay:rigidity}
Let $Y$ be a complete $n$-dimensional $\mathrm{CBB}(0)$ space with asymptotic cone isometric to $C(Q)$. Then $n\ge17$. Put $j=n-17$. There is a point $s\in Y$ such that
$$
 T_sY\cong X_j\quad\text{or}\quad
 T_v(T_sY)\cong X_j\ \text{ for some }v\in T_sY.
$$
If $n=17$, then $Y$ itself is isometric to $C(Q)$.
\end{maintheorem}

\begin{proof}
Dimension cannot increase in the limit at infinity. Proposition~\ref{cay:boundaryless} proves the result when $\partial Y$ is empty. Assume $B=\partial Y\ne\varnothing$ and double $Y$ across $B$. By the doubling theorem \cite[\S\,8]{KLP} the double $\widehat Y$ is boundaryless and $\mathrm{CBB}(0)$. Each copy embeds isometrically, folding is short and
$$
 d_{\widehat Y}(x^+,y^-)=\min_{b\in B}\{d_Y(x,b)+d_Y(b,y)\}.
$$
Base all rescalings at a point of $B$. If one side converges to $(Z,z_0)$, pass to a subsequence on which the rescaled boundaries converge locally to a closed set $E\subset Z$ containing $z_0$. The double converges to two copies of $Z$ glued along $E$ with the same distance formula. Indeed for points in the radius $R$ ball it suffices to minimize in the radius $3R$ ball, by comparison with the path through the base point. Compactness and approximation of points in $E$ then give both inequalities in the limiting formula.

At infinity $Z=C(Q)$. If $E=\{o\}$, segments from the first copy through $o$ to distinct points of equal radius in the other copy branch. If $x\in E\setminus\{o\}$ and $y$ is sufficiently close to $x$, extend $yx$ a little past $x$ to $z$ in the smooth part, still minimizing. The paths from $z^+$ through $x$ to $y^\pm$ are minimizing since folding preserves their lengths and gives a minimizing segment. Nonbranching implies $y^+=y^-$. Hence $E$ contains a nonempty relatively open and closed subset $E\setminus\{o\}$ of the connected punctured cone, so $E=Z$. Thus the double has the same asymptotic cone.

A nonidentity isometric involution of $X_j$ whose fixed set separates $X_j$ cannot fix the axis pointwise. Otherwise the nearest point on the axis and the distance from it show that $(u,r)$ is preserved in coordinates $(u,r,q)$. By the cone distance formula points with the same label $q$ still have the same label after applying the involution. Its action is therefore $(u,r,q)\mapsto(u,r,gq)$ for a nonidentity isometric involution $g$ of $Q$. Since a generator of the top integral cohomology is a square, $g$ preserves orientation. In exponential coordinates the fixed set is given by the $+1$ eigenspace of the derivative, with positive even codimension since an isometry fixing a point with identity derivative is the identity. By transversality $Q\setminus\operatorname{Fix}(g)$ is path connected. The complement of the full fixed set is its product with $\R^j\times(0,\infty)$, a contradiction.

Apply Proposition~\ref{cay:boundaryless} to obtain $T_s\widehat Y\cong X_j$. Off the common boundary this gives the required tangent of $Y$. At a boundary point the limiting gluing formula identifies $X_j$ with two copies of $T_sY$ glued along a closed set. If the copies coincide we are done. Otherwise the interchange involution has a separating fixed set, so some axis point is outside that set. It has a neighborhood isometric to a neighborhood of a point $v$ in one copy of $T_sY$. Every axis point has tangent $X_j$, whence $T_v(T_sY)\cong X_j$.

When $n=17$, Proposition~\ref{cay:boundaryless} also gives $\widehat Y\cong X_0$. The interchange must fix the unique nonmanifold point by \eqref{cay:axis}, contradicting the preceding observation for $j=0$. Thus $Y$ has no boundary in this case.
\end{proof}

This proves the last assertion used in Theorem~\ref{cay:main}. In the application we take tangents of the realizable product $\R^k\times Y$. Neither $Y$ on its own nor its double is assumed realizable.

\section{Positive examples with nonpositive lower bound}

The obstruction depends on the geometry of the singularities. We finish with two classes for which a fixed increase in dimension suffices.

\smallskip\noindent\textit{Convex bodies.} Petersen, Wilhelm and Zhu \cite[pp.~422--423]{PWZ} approximate compact convex bodies in $\R^n$ by closed nonnegatively curved $(n+1)$-manifolds. We give a direct construction by strictly convex hypersurfaces with an explicit distortion bound.

Distances on subsets of Euclidean space below are intrinsic unless stated otherwise.

		\begin{maintheorem}
For every compact convex body $K\subset\R^n$ with nonempty interior there are closed smooth strictly convex hypersurfaces in $\R^{n+2}$ whose intrinsic metrics converge to $K$. Their sectional curvatures are positive.
		\end{maintheorem}

		\begin{proof}
We first approximate $K$ by sublevel sets $K_j=\{F_j\le1\}$ of smooth proper strictly convex functions with positive definite Hessian and minimum zero. Here are details. Translate an interior point to zero, let $p_K$ be the Minkowski gauge of $K$ and convolve $p_K^2$ with a nonnegative mollifier of radius $1/j$. Add $|x|^2/j$ and subtract the minimum. These functions converge locally uniformly to $p_K^2$, have a uniform coercive quadratic lower bound up to constants, and have Hessian at least $2I/j$. Comparison with $(1\pm\delta)K$ proves Hausdorff convergence. Convexity identifies intrinsic and ambient distances on the bodies.

\notationanchor{convex}Fix $F=F_j$ and $\eps>0$. Consider
$$
 M_\eps=\{(x,z)\in\R^n\times\R^2\mid F(x)+|z|^2/\eps^2=1\}.
$$
The level is regular since the unique critical point is the minimum. The second fundamental form for the outward normal is positive definite by restriction of the Hessian, so Gauss gives positive sectional curvature. The projection to $K_j$ is surjective and distance nonincreasing. Its fibers are circles of radius at most $\eps$ or singletons.

For two points first rotate the normal coordinate of one at cost at most $\pi\eps$ so the two coordinates lie on the same ray. Lift the straight segment $x(t)$ between the projections along this ray. The height $\eps\sqrt{1-F(x(t))}$ is nonnegative and concave by composition, hence has total variation at most $2\eps$. The lifted length is at most the projected distance plus $2\eps$, including endpoints of zero height by rectifiability. Thus the distortion is at most $(\pi+2)\eps$, independently of $j$. Let $\eps\downarrow0$ and $j\to\infty$.
		\end{proof}

With one normal coordinate any path between the two lifts of $x\in\operatorname{int} K_j$ must meet $z=0$. Its projection reaches $\partial K_j$ and returns to $x$, so its length is at least $2\operatorname{dist}(x,\partial K_j)$. For a fixed interior point of $K$ this stays bounded away from zero as $j\to\infty$. Thus the one-coordinate projection lacks the distortion estimate just proved.

\smallskip\noindent\textit{Singular orbit spaces.}

For the collapse of group orbits see Yamaguchi \cite[Example~1.2(c)]{Yamaguchi}. We recall the construction of Petersen, Wilhelm and Zhu, in which an auxiliary group makes the diagonal action free even at singular orbits.

		\begin{prop}[Petersen, Wilhelm and Zhu {\cite[Theorem~1 and p.~423]{PWZ}}]
Let $M$ be a closed connected Riemannian manifold with sectional curvature bounded below by $H$, where $H\le0$, and let a compact Lie group $G$ act isometrically. Then $M/G$ is a limit of closed smooth manifolds of a fixed dimension with sectional curvature at least $H$.
		\end{prop}

		\begin{proof}
Embed $G$ as a closed subgroup of a connected compact Lie group $L$, for instance a unitary group via a faithful representation. Give $L$ a bi-invariant metric $h$. The action $g(x,l)=(gx,gl)$ on $M\times (L,\eps^2h)$ is free and isometric. The quotient is a smooth closed manifold of dimension $\dim M+\dim L-\dim G$. Product curvature and the Riemannian submersion formula give the same lower bound $H$. The map $[x,l]\mapsto[x]$ is onto and distance nonincreasing. Choosing a group element realizing the orbit distance in $M$ gives the upper error $\eps\operatorname{diam}(L,h)$ for the quotient distance. This proves convergence.
		\end{proof}

The group may be disconnected, and its action on $M$ need not be free. The auxiliary factor introduces mixed planes of zero curvature, so this argument gives no uniform positive lower bound for $H>0$.

\monographheading{Part II. Partial results}
\chapter{Smooth approximation of cone links}\label{ch:cone-links}

Cheeger and Colding \cite[p.~191, Proposition~3.33 and Theorem~4.85]{CheegerColdingWarped} discuss the choice of the transverse space in an almost warped product. Here we ask about the link of an exact tangent cone. In \chapref{alexandrov} the link $Q$ is already smooth and the obstruction concerns approximation of the cone itself under a sectional curvature bound. For a tangent cone $C(Y)$ of a noncollapsed $n$-dimensional limit, is $Y$ a Gromov--Hausdorff limit of closed smooth $(n-1)$-manifolds with a common Ricci lower bound and volumes bounded away from zero?

\section{The link}

For $n=3$ the answer is affirmative. The link is a topological two-sphere by \cite[Theorem~1.6 and \S\,3.2]{BruePigatiSemola}. The cone carries its Hausdorff measure, which in polar coordinates is $r^2\,\myd r\,\myd\HH^2(y)$. Ketterer's cone theorem \cite{Ketterer} gives the $\RCD(1,2)$ condition on the link. By Lytchak and Stadler \cite[Theorem~1.1]{LytStad} its Alexandrov curvature is at least one. Richard \cite[Theorem~A.1]{Richard} supplies smooth closed surfaces of Gaussian curvature at least one and area bounded away from zero converging to $Y$.

For $n=4$ see \cite[Question~1.16 and the subsequent discussion]{BruePigatiSemola}. In every dimension the following family admits an explicit approximation.

		\begin{maintheorem}
Suppose $n\ge3$ and the tangent cone is $\R^{n-2}\times C(S^1_\alpha)$, where $S^1_\alpha$ has length $2\pi\alpha$, $0<\alpha\le1$. Its unit link is a noncollapsed Gromov--Hausdorff limit of smooth metrics on $S^{n-1}$ with sectional curvature at least zero. Their volumes converge to $\alpha\vol(S^{n-1})$.
		\end{maintheorem}

In particular this treats almost every point of the highest singular stratum with respect to $\mathcal H^{n-2}$ by \cite[Theorem 1.15]{CJN}. If $n=2$ the circular link is smooth already.

		\begin{proof}
Put $k=n-2$. Parametrize the link by $0\le t\le\pi/2$ with metric
$$
 \myd t^2+\cos^2 t\,g_{S^{k-1}}+\alpha^2\sin^2 t\,\myd \phi^2 .
$$
This follows by setting the two product radii equal to $\cos t,\sin t$. For $k=1$ the $S^0$ factor denotes the two copies joined at the $\pi/2$ end.

\notationanchor{smoothlink}Choose a smooth nonincreasing function $b_\eps$ equal to one near zero and $\alpha$ from $\eps$ onwards. Replace $\alpha\sin t$ by
$$
 f_\eps(t)=\int_0^t b_\eps(s)\cos s\,\myd s .
$$
Near zero the metric is round. Near $\pi/2$ the new warping is $\alpha\sin t$ plus a constant and is even in $\pi/2-t$. The collapsing round factor has the ordinary smooth polar behavior there. The resulting metric is smooth on the sphere, including when two copies are joined.

In an adapted orthonormal frame the curvature operator is diagonal on coordinate two-planes. The base round planes have curvature one. The planes involving the last factor have curvatures $-f_\eps''/f_\eps$ and $\tan(t)f_\eps'/f_\eps$, both nonnegative. These formulas follow from the warped product curvature formulas, with the second type absent for $k=1$.

\newpage
\noindent\textit{Convergence of the distances.} The identity to the limiting link does not increase lengths. Conversely view the metric as a circle warped over the closed round hemisphere with warping zero on the boundary. For endpoints with positive warping, a path avoiding the boundary may have its angular component replaced by a monotone shortest arc traversed proportionally to its original angular variation. This does not increase length and bounds total angular travel by $\pi$. If the path meets the boundary, angular motion can be put there at zero cost for both metrics. Thus, using $0\le f_\eps-\alpha\sin t\le\eps$, the distances differ by at most $\pi\eps$. Paths approaching a collapsed endpoint are treated by continuity. Finally the volume formula is
$$
 2\pi\vol(S^{k-1})\int_0^{\pi/2}\cos^{k-1}t\,f_\eps(t)\,\myd t .
$$
Dominated convergence gives the claimed positive limit.
		\end{proof}

\section{Higher-dimensional round factors}

\notationanchor{roundsphere}The same proof works with $S^1$ replaced by the unit $S^\ell$, $\ell\ge2$, scaling its metric by $\alpha^2$. The additional sectional curvature is $(1-(f_\eps')^2)/f_\eps^2\ge0$. Angular paths can still be replaced by shortest arcs of length at most $\pi$, and the volume ratio tends to $\alpha^\ell$. This includes links of $\R^k\times C(S^\ell_\alpha)$ for any $k\ge1$. Arbitrary nonround links, for which there may be no such smooth end model, remain outside this construction.

\chapter{Earlier results on Ricci limit spaces}\label{ch:published-results}

We recall several results from the published literature that answer questions raised in \cite{CheegerColdingWarped,CheegerColdingI,CheegerColdingII,CheegerColdingIII,NaberQuestions}. We include the short deductions needed when the normalization or the formulation differs from that of the cited result.

\section{Regular points and Hausdorff dimension}\label{earlier:dimension}
Colding and Naber \cite[Theorems 1.18, 1.20 and 1.21]{ColdingNaberHolder} proved uniqueness of the essential dimension $k$, weak convexity of $\reg_k$ and the Lie group property for the full isometry group. In particular, $\reg_k$ is path connected. It is dense because the renormalized measure has full support. The inclusions $\reg_k\subset\reg\subset\overline{\reg_k}$ therefore imply connectedness of $\reg$ without any pointwise dimension theorem. Honda \cite[Theorem~1.1]{HondaLow} classified the limits of essential dimension one as lines, rays, circles and compact intervals. Chen \cite{Chen} showed that a single point of $\reg_1$ forces the entire limit to be a one-dimensional manifold, possibly with boundary.

\notationanchor{orbit}In the collapsed examples of Pan and Wei \cite{PanWei}, a smooth two-dimensional region is complemented by a singular orbit $\mathcal O$ with distance bi-Lipschitz equivalent to $|s-t|^{1/(1+\beta_{\mathrm{orb}})}$, where $\beta_{\mathrm{orb}}>0$. Thus
$$
 \reg=\reg_2,\qquad \dim_{\HH} \mathcal O=1+\beta_{\mathrm{orb}},\qquad
 \dim_{\HH} X=\max\{2,1+\beta_{\mathrm{orb}}\}.
$$
When $\beta_{\mathrm{orb}}>1$, the local Hausdorff dimensions on and off the orbit differ, and the singular set has the dimension of the whole space. The ambient dimension need not be integral. Even when it is three there need be no three-dimensional regular point.

For the relation between Hausdorff and essential dimensions see \cite[Question~1.11]{KapLi} and \cite[Open Problem~3.2]{NaberQuestions}.

The same examples decide the comparison question in \cite[Conjecture 1.34]{CheegerColdingI}. For $\beta_{\mathrm{orb}}=2$ every bounded nondegenerate orbit interval has positive finite $\HH^3$ measure. A small ball centered off the orbit has zero $\HH^3$ measure, while a larger concentric ball contains such an interval. The ratio therefore increases for every allowed model dimension between $3$ and $n$, since each model ball has positive finite volume.

\section{Tangent cones and local topology}\label{earlier:topology}
Menguy constructed nonpolar limits \cite{MenguyNonpolar} and, under collapse, a point with one tangent isometric to $\R^3$ and another not isometric to $\R^3$ \cite{MenguyWeak}. Li and Zhou \cite{LiZhou} obtained two Euclidean tangents of different dimensions at a single point of a collapsed limit. For instance, one tangent can be $\R^4$ and another $\R^5$. This point belongs to neither $\reg_4$ nor $\reg_5$, since regularity requires every tangent to be the same Euclidean space.

In the noncollapsed case a Euclidean tangent implies regularity \cite[Theorem 5.11]{CheegerColdingI}. Bru\`e, Pigati and Semola \cite{BruePigatiSemola} proved for noncollapsed limits of dimension $n\ge4$ that if every tangent at a point splits $\R^{n-4}$, the residual three-dimensional links are pairwise homeomorphic. The splitting hypothesis is essential to the comparison with \chapref{tangent-topology}. In dimension four Zhou \cite{ZhouCone} realizes each spherical space form $S^3/\Gamma$ as the link, up to a constant rescaling, of the asymptotic cone of a complete four-manifold with nonnegative Ricci curvature. The examples vary the manifold while the uniqueness question fixes the point.

Hupp, Naber and Wang \cite{HuppNaberWang} answered Naber's question about a full-measure open manifold region \cite[Open Problem~3.4]{NaberQuestions} negatively in essential dimension four. In their collapsed limit of six-manifolds every nonempty open set has infinitely generated second homology. A coordinate ball would be contractible. Hence there is no open manifold region, although almost every point is regular. For Shengxuan Zhou's extensions see \hyperref[open-manifold-history]{Open Problem~3.4} on p.~\pageref{open-manifold-history}.

This also rules out a nonempty interior for the sufficiently small $\eps$-regular region in that example. If such an open set existed, for each point $x$ there would be a dimension $k$ such that
$$
 \dgh(\cb_s(x),\cb_s(0^k))\le 2\eps s
$$
for all sufficiently small $s$, by compactness of rescalings and the definition of the region. For fixed $k$ and $j\ge1$ the points satisfying this estimate for every $s\le1/j$ form a relatively closed set by continuity of closed balls in a proper length space. These sets give a countable cover. Baire's theorem gives a ball on which the estimate holds for a single $k,j$. Restrict to a concentric ball of radius less than $1/(10j)$. The intrinsic Reifenberg theorem \cite[Appendix 1]{CheegerColdingI} would give a manifold neighborhood. Consequently no component of that interior can contain a smaller almost regular region, which always contains the regular stratum of full measure.

\section{Two-sided bounds and geometry at infinity}\label{earlier:infinity}
For noncollapsed limits of dimension $n\ge4$ with $|\Ric_{g_i}|\le n-1$, Cheeger and Naber \cite[pp.~1139--1141 of the published version]{ChN} give the pointwise inclusion $\sing\subseteq\sing^{n-4}$ in \cite[Conjecture~0.8]{CheegerColdingI}. A tangent splitting $\R^{n-3}$ is Euclidean by their symmetry theorem, and one Euclidean tangent implies regularity. Jiang and Naber \cite[Theorem 1.15]{JN} obtained countable $(n-4)$-rectifiability and the local estimate
$$
 \HH^{n-4}(\sing\cap B_1(p))\le C(n,v)
$$
under unit-ball noncollapse by $v>0$. A finite cover gives finite total measure on a compact limit. On the noncompact limit $(\R^4/\{\pm1\})\times\R$, obtained from the Eguchi--Hanson blow-down times a line, the singular line has infinite length.

\notationanchor{sphere}For a complete noncompact manifold with $\Ric\ge0$, set $D_p(r)=\diam_M\partial B_r(p)$. Under $D_p(r)=o(r)$, Cheeger and Colding \cite[Theorem 7.11]{CheegerColdingWarped} obtain cylindrical limits about moving base points at distance $r$ with distances divided by $D_p(r)$. Zhu \cite{Zhu} constructed an end with two unscaled cylindrical limits whose compact sections have different second homology groups.

To see that the distinction persists after normalization, the uniformly bounded slice diameters in Zhu's end give $d(p,\cdot)=t+O(1)$ in the height coordinate, and hence $D_p(r)=O(1)$. If $D_p(r_i)\to0$ on either subsequence, take a point one unit before the moving base point on a minimizing segment from $p$ and another at distance $r_i+1$ on a ray from $p$. Both limit points lie at distance one from the base point of the cylinder. They can be joined by a compact path avoiding it. Transferring a sufficiently fine subdivision and joining by short minimizing segments would produce a path missing the whole distance sphere of radius $r_i$, although its endpoints lie on opposite sides. Thus on each subsequence one may arrange $D_p(r_i)\to D_\infty\in(0,\infty)$. Rescaling preserves the difference in homology.

\clearpage
\section{Synthetic splitting and almost splitting}\label{earlier:synthetic}

Cheeger and Colding \cite[Appendix~2, pp.~471--477]{CheegerColdingI} sought synthetic hypotheses under which splitting could be proved without assuming an almost rigidity theorem. The finite-dimensional Riemannian curvature-dimension condition gives such a theorem. At curvature zero it combines the curvature-dimension condition for optimal transport between probability measures with quadratic Cheeger energy. The resulting spaces satisfy the weak Bochner inequality with the same curvature and dimension bounds \cite{EKS}.

Let $(X,d,\mm)$ be an $\RCD(0,N)$ space of full support, $1<N<\infty$. If $X$ contains a line, Gigli's splitting theorem \cite{GigliOverview} gives a metric measure isomorphism
$$
 (X,d,\mm)\simeq
 (\R\times Y,d_{\R\times Y},\mathcal L^1\otimes\mm_Y),
 \qquad d_{\R\times Y}((t,y),(t',y'))^2=|t-t'|^2+d_Y(y,y')^2 .
$$
Here $Y$ is a point for $N<2$ and satisfies $\RCD(0,N-1)$ for $N\ge2$.

For the metric almost splitting statement, take pointed $\RCD(-\delta_i,N)$ spaces with $\delta_i\downarrow0$. Suppose the distances from $x_i$ to $p_i$ and $q_i$ both tend to infinity and
$$
 d(p_i,x_i)+d(x_i,q_i)-d(p_i,q_i)\longrightarrow0 .
$$
Normalize the unit balls at $x_i$ to have measure one. Pointed compactness and stability \cite{DPG} give an $\RCD(0,N)$ subsequential limit. The two minimizing segments from $x_i$ converge along a further subsequence to rays. For fixed times $s,t\ge0$ the distance between the corresponding points is at most $s+t$ and at least $s+t$ minus the displayed excess. The rays therefore form a line. For each fixed $R$, the infimum of the pointed Gromov--Hausdorff distances from $\cb_R(x_i)$ to closed radius $R$ balls in products with $\R$ tends to zero by splitting the limit. Indeed, the argument gives a subsequence converging to such a ball starting from any subsequence.

Contraction toward individual points alone gives a weaker comparison. In the Heisenberg example of \cite{Juillet,CavMondino}, even quadratic energy and comparison for distance Laplacians do not restore isometric splitting. Let $M$ be a connected smooth Finsler manifold without boundary, of dimension $n\ge2$, with a smooth positive measure. Assume forward and backward completeness and $\Ric_N\ge0$ for some $n\le N<\infty$. If a geodesic $\gamma:\R\to M$ satisfies $d_F(\gamma(s),\gamma(t))=t-s$ for $s<t$, Ohta \cite[\S\,4, Corollary~4.4]{OhtaSplit} obtains a measure-preserving diffeomorphism onto a product with $\R$. Chapters~\ref{ch:line-factors} and~\ref{ch:directional-comparison} examine the product distance and the Bochner inequality separately.

\backmatter

\end{document}